\documentclass[10pt,reqno]{extarticle}
\usepackage[a4paper,hmargin=1in,vmargin=27mm,includefoot]{geometry}
\usepackage{amsthm}
\usepackage{amssymb,mathtools}
\usepackage{needspace}
\usepackage{enumerate}
\usepackage{float}
\usepackage{graphicx}
\usepackage{array}
\usepackage{longtable}
\usepackage[pdfusetitle,hidelinks]{hyperref}

\allowdisplaybreaks[1]

\newtheorem{Thm}{Theorem}[section]
\newtheorem{Lem}[Thm]{Lemma}
\newtheorem{Prop}[Thm]{Proposition}
\newtheorem{Cor}[Thm]{Corollary}

\newtheorem{Conj}[Thm]{Conjecture}

\DeclareFontEncoding{OT2}{}{}
\DeclareFontSubstitution{OT2}{cmr}{m}{n}
\DeclareFontFamily{OT2}{cmr}{\hyphenchar\font45 }
\DeclareFontShape{OT2}{cmr}{m}{n}{
<5><6><7><8><9>gen*wncyr
<10><10.95><12><14.4><17.28><20.74><24.88>wncyr10}{}
\DeclareFontShape{OT2}{cmr}{b}{n}{
<5><6><7><8><9>gen*wncyb
<10><10.95><12><14.4><17.28><20.74><24.88>wncyb10}{}
\DeclareMathAlphabet{\mathcyr}{OT2}{cmr}{m}{n}
\DeclareMathAlphabet{\mathcyb}{OT2}{cmr}{b}{n}
\SetMathAlphabet{\mathcyr}{bold}{OT2}{cmr}{b}{n}

\DeclareMathOperator{\rot}{rot}
\DeclareMathOperator{\cyc}{cyc}
\DeclareMathOperator{\dep}{dep}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\gr}{gr}

\newcommand{\F}[5]{{}_{#1}F_{#2}\left[\begin{matrix}#3\\#4\end{matrix};#5\right]}
\newcommand{\AF}[5]{{}_{#1}^{}F_{#2}^{\calA}\left[\begin{matrix}#3\\#4\end{matrix};#5\right]}
\newcommand{\BH}[4]{{}_{#1}H_{#1}\left[\begin{matrix}#2\\#3\end{matrix};#4\right]}
\newcommand{\Hp}[4]{{}_{#1}^{}H_{#1}^+\left[\begin{matrix}#2\\#3\end{matrix};#4\right]}
\newcommand{\AH}[4]{{}_{#1}^{}H_{#1}^{\calA}\left[\begin{matrix}#2\\#3\end{matrix};#4\right]}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\DD}{\mathbb{D}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\OO}{\mathbb{O}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\QQ}{\mathbb{Q}}
\renewcommand{\SS}{\mathbb{S}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\bk}{\boldsymbol{k}}
\newcommand{\bl}{\boldsymbol{l}}
\newcommand{\bh}{\boldsymbol{h}}

\newcommand{\bep}{\boldsymbol{\epsilon}}
\newcommand{\dch}{\mathrm{dch}}
\newcommand{\adm}{\mathrm{adm}}
\newcommand{\block}{\mathrm{bl}}
\newcommand{\sblock}{\overline{\mathrm{bl}}}
\newcommand{\alt}{\mathrm{alt}}
\newcommand{\sh}{\mathbin{\mathcyr{sh}}}
\newcommand{\up}{\uparrow}
\newcommand{\down}{\downarrow}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\calK}{\mathcal{K}}
\newcommand{\calKA}{\mathcal{KA}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calRS}{\mathcal{RS}}
\newcommand{\calX}{\mathcal{X}}

\newcommand{\calZ}{\mathcal{Z}}
\newcommand{\frakR}{\mathfrak{R}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\eo}{\mathrm{eo}}
\renewcommand{\oe}{\mathrm{oe}}
\newcommand{\od}{\mathrm{od}}
\newcommand{\KY}{\mathrm{KY}}
\newcommand{\bsh}{\,\widetilde{\sh}\,}
\newcommand{\ish}{\,\overline{\sh}\,}
\renewcommand{\Re}{\mathrm{Re}}
\renewcommand{\Im}{\mathrm{Im}}
\begin{document}

\title{Two-variable analogues of multiple zeta values and symmetric multiple zeta values}

\author{Takumi Maesaka}
\date{}

\begingroup
\renewcommand{\thefootnote}{}
\footnotetext[0]{%
}
\endgroup

\maketitle

\begin{abstract}
We introduce a two-variable generalization of multiple zeta values together with its symmetric and finite analogues. We derive relations among these objects using the connected sum method and iterated beta integrals.
We establish a connection with hypergeometric series and use a derivation relation and duality to prove Bailey's four-term transformation. We also give analogues of the two-one formula and the block shuffle identity, with applications to Galois descent for multiple $t$-values and alternating multiple zeta values.
We conjecture Kaneko--Zagier-type correspondences among these objects.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:introduction}

An \emph{index} is a tuple $(k_1,\dots,k_r)$ of positive integers, where $r\geq 0$.
For $r=0$ we obtain the empty index, denoted by $\varnothing$.
An index $\bk=(k_1,\dots,k_r)$ is \emph{admissible} if it is empty or satisfies $k_r\geq 2$. For an admissible index $\bk=(k_1,\dots,k_r)$, the multiple zeta value is defined by
\begin{align*}
\zeta(\bk)\coloneqq\sum_{0<n_1<\cdots<n_r}\frac 1{n_1^{k_1}\cdots n_r^{k_r}}.
\end{align*}

\subsection{Two-variable multiple zeta values}\label{subsec:intro_xi}
We introduce the two-variable multiple zeta value $\xi(\bk|x,y)$ and study its properties and those of its one-variable specializations
\[
\xi(\bk|x),\quad\lambda(\bk|x),\quad\chi(\bk|x).
\]
The two-variable function $\xi$ is defined for admissible indices $\bk$. For example, when $\bk=(2)$, we have
\[
\xi(2|x,y)=\sum_{0\leq n}\left(\frac 1{(n+1)^2}-\frac 1{(n+x)^2}-\frac 1{(n+y)^2}+\frac 1{(n+x+y)^2}\right).
\]
The three specializations arise as the limits
\begin{align*}
\lim_{y\to i\infty}\xi(\bk|x,y)&=\xi(\bk|x)\\
\lim_{y\to i\infty}\xi(\bk|y,x)&=\lambda(\bk|x)\\
\lim_{y\to i\infty}\xi(\bk|x-y,y)&=\chi(\bk|x).
\end{align*}
Each of the three functions generalizes multiple zeta values, which we recover by taking a further limit:
\[
\lim_{x\to i\infty}\xi(\bk|x)=\lim_{x\to i\infty}\lambda(\bk|x)=\lim_{x\to i\infty}\chi(\bk|x)=\zeta(\bk).
\]

Many families of relations for the two-variable function $\xi$ follow from the Kaneko--Xu--Yamamoto-type relation of Theorem \ref{thm:kxy}.
One example is duality. Write an admissible index $\bk$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1),\qquad a_1,\dots,a_s,b_1,\dots,b_s\geq 1.
\]
Its dual index $\bk^\dagger$ is defined by
\[
\bk^\dagger\coloneqq (\{1\}^{b_s-1},a_s+1,\dots,\{1\}^{b_1-1},a_1+1).
\]
Duality for multiple zeta values states that, for every admissible index $\bk$,
\[
\zeta(\bk)=\zeta(\bk^\dagger).
\]
Theorem \ref{thm:duality} gives the two-variable generalization
\[
\xi(\bk|x,y)=\xi(\bk^\dagger|y,x),
\]
whose one-variable specializations are
\[
\xi(\bk|x)=\lambda(\bk^\dagger|x),\quad \chi(\bk|x)=\chi(\bk^\dagger|x).
\]
The starting point of this work was the study of the one-variable functions $\xi,\lambda,\chi$ at $x=\frac 12$, discussed below.
The two-variable function $\xi$ gives a unified explanation of the formulas for $\xi,\lambda,\chi$.

\subsection{Symmetric and finite analogues}\label{subsec:intro_analogues}

Kaneko and Zagier \cite{kz} introduced symmetric multiple zeta values $\zeta_{\calS}$ and finite multiple zeta values $\zeta_{\calA}$ as analogues of multiple zeta values.
Their fundamental conjecture asserts that the correspondence
\[
\zeta_{\calS}(\bk)\mapsto \zeta_{\calA}(\bk)
\]
induces an isomorphism between the $\QQ$-algebras generated by the respective values. In Section \ref{sec:symmetric} we introduce the refined symmetric analogues of the two-variable function $\xi$ and the one-variable functions $\xi,\lambda,\chi$,
\[
\xi_{\calRS}(\bk|x,y),\quad\xi_{\calRS}(\bk|x),\quad\lambda_{\calRS}(\bk|x),\quad\chi_{\calRS}(\bk|x)
\]
and their images in the appropriate quotient spaces,
\[
\xi_{\calS}(\bk|x,y),\quad\xi_{\calS}(\bk|x),\quad\lambda_{\calS}(\bk|x),\quad\chi_{\calS}(\bk|x).
\]
In Section \ref{sec:finite} we introduce their finite analogues
\[
\xi_{\calA}(\bk|x,y),\quad\xi_{\calA}(\bk|x),\quad\lambda_{\calA}(\bk|x),\quad\chi_{\calA}(\bk|x).
\]
We conjecture the following Kaneko--Zagier-type correspondences:
\begin{align*}
\xi_{\calS}(\bk|x,y)&\mapsto \xi_{\calA}(\bk|x,y)\\
\xi_{\calS}(\bk|x)&\mapsto \xi_{\calA}(\bk|x)\\
\lambda_{\calS}(\bk|x)&\mapsto \lambda_{\calA}(\bk|x)\\
\chi_{\calS}(\bk|x)&\mapsto \chi_{\calA}(\bk|x).
\end{align*}

Sections \ref{sec:symmetric} and \ref{sec:finite} establish several families of relations for the two-variable functions $\xi_{\calRS},\xi_{\calA}$ and their one-variable specializations. Among them are the duality relations of Theorems \ref{thm:sym_duality} and \ref{thm:fin_duality}. For every nonempty index $\bk$, we have
\begin{align*}
\xi_{\calRS}^\star(\bk|x,y)&=(-1)^{\wt(\bk)+1}\xi_{\calRS}^\star(\overleftarrow{\bk^{\vee}}|1-x-y,y)\\
\xi_{\calA}^\star(\bk|x,y)&=(-1)^{\wt(\bk)+1}\xi_{\calA}^\star(\overleftarrow{\bk^{\vee}}|1-x-y,y).
\end{align*}

Here $\bk^{\vee}$ denotes the Hoffman dual, and $\overleftarrow{\bk}$ denotes the reversal of $\bk$. Specializing to one variable gives
\begin{align*}
\xi_{\calRS}^\star(\bk|x)&=-\chi_{\calRS}^\star(\bk^\vee|x)\\
\lambda_{\calRS}^\star(\bk|x)&=-\lambda_{\calRS}^\star(\bk^\vee|1-x)\\
\xi_{\calA}^\star(\bk|x)&=-\chi_{\calA}^\star(\bk^\vee|x)\\
\lambda_{\calA}^\star(\bk|x)&=-\lambda_{\calA}^\star(\bk^\vee|1-x).
\end{align*}

\subsection{The two-one formula and the block shuffle identity}\label{subsec:intro_block}

The one-variable functions $\xi,\lambda,\chi$ and their refined symmetric analogues have special properties at $x=\frac 12$. We write
\begin{align*}
\xi(\bk)&=\xi\left(\bk\bigg|\frac 12\right),\quad \lambda(\bk)=\lambda\left(\bk\bigg|\frac 12\right),\quad \chi(\bk)=\chi\left(\bk\bigg|\frac 12\right)\\
\xi_{\calRS}(\bk)&=\xi_{\calRS}\left(\bk\bigg|\frac 12\right),\quad \lambda_{\calRS}(\bk)=\lambda_{\calRS}\left(\bk\bigg|\frac 12\right),\quad \chi_{\calRS}(\bk)=\chi_{\calRS}\left(\bk\bigg|\frac 12\right)
\end{align*}
and study these values primarily in Section \ref{sec:specialization}.
Zhao's two-one formula \cite{z} for arbitrary admissible indices admits the following formulation. There is an invertible linear map $\rho$ on the space of formal $\QQ$-linear combinations of admissible indices such that
\[
\zeta(\bk)=2^{-\wt(\bk)}\xi(\rho(\bk)).
\]
For an index $\bk=(k_1,\dots,k_r)$, we write $\wt(\bk)=k_1+\cdots+k_r$ for its weight and $\dep(\bk)=r$ for its depth. Corollary \ref{cor:block_transform} gives the analogous identity
\[
\lambda(\bk)=\zeta(\rho(\bk)).
\]
We call $\rho$ the block transform and study its properties in Section \ref{sec:block_transform}. These identities express the values of $\xi,\lambda$ as $\QQ$-linear combinations of multiple zeta values. Theorem \ref{thm:sym_block_transform} gives an analogous map $\widehat{\rho}$ such that
\begin{align*}
\chi(\bk)&=\zeta_{\calRS}(\widehat{\rho}(\bk))\\
\zeta(\bk)&=2^{-\wt(\bk)}\lambda_{\calRS}(\widehat{\rho}(\bk)).
\end{align*}
We use this map to give a new proof of the block shuffle identity of Hirose and Sato \cite[Theorem 10]{hs1} and to prove its analogue for $\chi$ in Theorem \ref{thm:chi_block_shuffle}:
\begin{align*}
\zeta(\block(\bk\bsh\bl))&=0\\
\chi(\block(\bk\bsh\bl))&=0.
\end{align*}
Here $\bk,\bl$ are nonempty indices admissible at both ends (their first and last entries are at least $2$). Theorem \ref{thm:second_sym_block_transform} gives a second map $\widehat{\varrho}$ analogous to $\widehat{\rho}$, satisfying
\begin{align*}
\chi_{\calRS}(\bk)&=-\frac 1{\pi i}\zeta_{\calRS}(\widehat{\varrho}(\bk))\\
\overline{\zeta_{\calRS}(\bk)}&=-\frac{2^{-\wt(\bk)-1}}{\pi i}\lambda_{\calRS,2}^{\flat}(\widehat{\varrho}(\bk)).
\end{align*}
Here $\lambda_{\calRS,2}^\flat$ is a variant of $\lambda_\calRS$. As an application, Theorem \ref{thm:sym_block_shuffle} proves the period version of the conjecture of Hirose and Sato \cite[Conjecture 54]{hs1} restricted to indices admissible at both ends, and its analogue for $\chi_{\mathcal{RS}}$:
\begin{align*}
\zeta_{\calRS}(\block((\bk\bsh\bl)_{\down}))&=2\pi i\zeta(\block(\bk))\zeta(\block(\bl))\\
\chi_{\calRS}(\block((\bk\bsh\bl)_{\down}))&=0.
\end{align*}
Here $\bk,\bl$ are nonempty indices admissible at both ends. We call $\widehat{\rho},\widehat{\varrho}$ symmetric block transforms and study them in Section \ref{sec:block_transform}. Theorem \ref{thm:sym_two-one_formula} also gives analogues of the two-one formula for $\zeta_{\calRS},\lambda_{\calRS}$.

\subsection{Galois descent}\label{subsec:intro_descent}
The phenomenon whereby certain alternating multiple zeta values can be expressed in terms of multiple zeta values is called Galois descent. We study it in Section \ref{sec:galois_descent}. For an admissible index $\bk=(k_1,\dots,k_r)$, Hoffman \cite{ho4} defined the multiple $t$-value by
\[
t(\bk)\coloneqq\sum_{0\leq n_1<\cdots<n_r}\frac 1{(2n_1+1)^{k_1}\cdots (2n_r+1)^{k_r}}.
\]
Murakami \cite{murak} proved a Galois descent result for multiple $t$-values: if $\bk$ has maximal height, then $t(\bk)$ can be expressed in terms of multiple zeta values. An index has maximal height if all its entries are at least $2$. Applying the results of Section \ref{sec:specialization}, we obtain descent for linear combinations of multiple $t$-values whose indices may contain entries equal to one. For nonadmissible indices we use harmonic regularization with $t(1)=\ln 2$, in accordance with the normalization $\zeta_{\od}(1)=2\ln 2$ in Section \ref{subsec:t_descent}. Corollary \ref{cor:od_descent} shows that, for indices $\bk,\bl$ of maximal height and a positive integer $n$, the value
\[
t(\bk*(2n),1,\bl)
\]
can be expressed in terms of multiple zeta values. Here $*$ denotes the harmonic product. A related result, Theorem \ref{thm:xu-zhao_conj_od}, states that for an index $\bk$ of maximal height, positive integers $n,m$, nonnegative integers $a,b$, and an integer $l\geq 2$, the expression
\[
t(\{2n\}^a,l,\{2m\}^b,1,\bk)+(-1)^lt(\{2m\}^b,l,\{2n\}^a,1,\bk)
\]
is a linear combination of multiple zeta values. This includes the conjecture of Xu and Zhao \cite[Conjecture 10.1]{xz2}. In Section \ref{subsec:alt_descent} we apply the results of Section \ref{sec:specialization} to Galois descent for alternating multiple zeta values. Our first result includes as a special case the theorem of Glanois \cite{gl2} that, for positive integers $a,b$, the value $\zeta(\overline{2a+1},\overline{2b+1})$ can be expressed in terms of multiple zeta values. Corollary \ref{cor:xu-zhao_conj_alt} shows that for a positive integer $r$, a nonnegative integer $n$, and $k_1,\dots,k_r,l_1,\dots,l_r\in\{1,\overline{2},3,\overline{4},\dots\}$, the sums
\begin{align*}
&\sum_{\sigma,\tau\in\mathfrak{S}_r}\zeta_n^{\sh}(k_{\sigma(1)},l_{\tau(1)},\dots,k_{\sigma(r)},l_{\tau(r)}),\quad\sum_{\sigma\in\mathfrak{S}_r,\tau\in\mathfrak{S}_{r-1}}\zeta_n^{\sh}(k_{\sigma(1)},l_{\tau(1)},\dots,k_{\sigma(r-1)},l_{\tau(r-1)},k_{\sigma(r)})
\end{align*}
can likewise be expressed in terms of multiple zeta values. This is the image under the period map of the conjecture of Xu and Zhao \cite[Conjecture 1.4]{xz3}. Theorem \ref{thm:xu-zhao_conj_one_two} also proves the three identities in Conjecture 1.5 of the same paper, in which $1$ and $\overline 2$ alternate.

\subsection{Finite-sum analogues}\label{subsec:intro_finite_sum}

In Section \ref{sec:finite_sum}, for an admissible index $\bk$, we introduce $\xi_N^\diamondsuit(\bk|x)$ as a finite-sum analogue of the two-variable function $\xi(\bk|x,y)$. The limit
\[
\lim_{x\to i\infty}\xi_N^\diamondsuit(\bk|x)=\zeta^\diamondsuit_N(\bk)
\]
recovers $\zeta^{\diamondsuit}_N(\bk)$, introduced by Hirose, Maesaka, Seki, and Watanabe \cite{hmsw}. They proved that the space spanned by the families
\[
\zeta^\diamondsuit(\bk)=(\zeta_N^\diamondsuit(\bk))_N
\]
has a basis given by $\zeta^\diamondsuit(\bk)$ for $\bk$ of maximal height, and gave an algorithm for computing the coordinates in that basis. For $\xi^\diamondsuit_N(\bk|x)$ we conjecture that the correspondence
\[
\xi^\diamondsuit(\bk|x)\coloneqq (\xi_N^\diamondsuit(\bk|x))_N\mapsto \xi(\bk|x,y)
\]
induces an isomorphism between the respective $\QQ$-algebras (Conjecture \ref{conj:isom}). Section \ref{sec:finite_sum} gives several analogues of the results of Section \ref{sec:relation}. In Section \ref{sec:finite_special}, we introduce the specialization
\[
\zeta_{\calA}^{\diamondsuit}(\bk)\coloneqq (\zeta_{\frac{p+1}2}^\diamondsuit(\bk)\bmod p)_p
\]
of $\zeta^\diamondsuit$. We conjecture a Kaneko--Zagier-type correspondence with the special values of $\chi$ described above:
\[
\zeta_{\calA}^{\diamondsuit}(\bk)\mapsto \chi(\bk)\bmod\pi^2.
\]
Theorem \ref{thm:fin_block_transform} relates these finite analogues to finite multiple zeta values via the symmetric block transform $\widehat{\rho}$:
\[
\zeta_{\calA}^{\diamondsuit}(\bk)=\zeta_{\calA}(\widehat{\rho}(\bk)).
\]
For an index $\bk=(k_1,\dots,k_r)$, the finite multiple zeta value of level $2$, introduced by Kaneko, Murakami, and Yoshihara \cite{kmy}, is defined by
\[
\zeta_{\ev,\calA}(\bk)\coloneqq \left(\sum_{0<n_1<\cdots<n_r<\frac p2}\frac 1{n_1^{k_1}\cdots n_r^{k_r}}\bmod p\right)_p.
\]
As an application of the transform, Corollary \ref{cor:full_height_ev} shows that $\zeta_{\ev,\calA}(\bk)$ can be expressed in terms of finite multiple zeta values whenever $\bk$ has maximal height. This proves a conjecture of Kaneko, Murakami, and Yoshihara \cite[Conjecture 1.9 (i)]{kmy}. In Theorem \ref{thm:fin_block_shuffle} we also prove the block shuffle identity for finite multiple zeta values, for nonempty indices $\bk,\bl$ admissible at both ends:
\[
\zeta_{\calA}(\block((\bk\bsh\bl)_{\down}))=0.
\]

\subsection{Connections with hypergeometric series}\label{subsec:intro_hypergeometric}
Theorem \ref{thm:t-ohno-zagier} expresses an interpolated Ohno--Zagier-type generating function for the two-variable function $\xi$ as a shifted series ${}_7H_7^+$ associated with the general very-well-poised $2$-balanced ${}_7F_6$ of classical hypergeometric theory. This interpretation identifies several hypergeometric transformations and summation formulas with relations among generating functions for two-variable multiple zeta values and their one-variable specializations. Specializing the Kaneko--Xu--Yamamoto-type identity gives the following Ohno--Zagier-type relation for the two-variable function $\xi$ (Theorem \ref{thm:ohno-zagier}):
\begin{align*}
&\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\frac 1{uv-w}\bigg(1-\frac{\Gamma(1-u)\Gamma(1-v)\Gamma(x-\alpha+u)\Gamma(x-\beta+u)}{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x)\Gamma(x+u-v)}\\
&\qquad\qquad\qquad\cdot \frac{\Gamma(y-\alpha+v)\Gamma(y-\beta+v)\Gamma(x+y+u)\Gamma(x+y+v)}{\Gamma(y)\Gamma(y+v-u)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)}\bigg).
\end{align*}
Here $\alpha+\beta=u+v,\alpha\beta=w$, and $I_0(k,r,s)$ is the set of admissible indices of weight $k$, depth $r$, and height $s$. In Corollary \ref{cor:classical_sum} (i) we use this relation to derive Bailey's nonterminating extension of Dougall's summation formula. Theorem \ref{thm:9f8} (ii) then expresses another generating function for the two-variable function $\xi$ as the sum of two very-well-poised $2$-balanced ${}_9F_8$ series. A sum of two ${}_9F_8$ series of this form occurs in Bailey's four-term transformation. We use the derivation relation and duality for the two-variable function $\xi$ to prove this classical transformation (Theorem \ref{thm:bailey}).

\subsection{Organization of the paper}\label{subsec:intro_structure}

In Section \ref{sec:relation} we introduce the two-variable function $\xi$ and its one-variable specializations and prove the basic families of relations using the connected sum method. Sections \ref{sec:symmetric} and \ref{sec:finite} introduce the symmetric and finite analogues, respectively. Section \ref{sec:regularization} treats regularization and bilateral analogues. In Section \ref{sec:finite_sum} we introduce finite-sum analogues generalizing $\zeta^{\diamondsuit}$. Section \ref{sec:iterated_beta} develops iterated beta integrals, which we use in Section \ref{sec:specialization} to study special values at $x=\frac 12$ and the relations among them. In Section \ref{sec:finite_special} we specialize finite sums to obtain analogues of the results of Section \ref{sec:specialization}. Section \ref{sec:block_transform} studies the block transform and the symmetric block transforms. Section \ref{sec:galois_descent} gives our results on Galois descent.

\section{Two-variable multiple zeta values}\label{sec:relation}
In this section we introduce two-variable multiple zeta values and their one-variable specializations and study their properties.

\subsection{Definitions}\label{subsec:xi_definition}
Write $\ZZ_a\coloneqq \{n+a;n\in\ZZ\}$. Let $x,y\in\CC\setminus\ZZ$ satisfy $x\pm y, x+2y\notin\ZZ$. Set $\ZZ_{x,y}^+\coloneqq \ZZ\sqcup\ZZ_x\sqcup\ZZ_{-y}\sqcup\ZZ_{x+y}$ and give $\ZZ_{x,y}^+$ the total order $\prec^+$ determined by
\[
n\prec^+ n+x\prec^+ n+1-y\prec^+ n+x+y\prec^+ n+1.
\]
For $m,n\in\ZZ_{x,y}^+$, write $m\triangleleft^+ n$ if $m\prec^+ n$ or $m=n\in \ZZ_x\sqcup\ZZ_{x+y}$. Set $\ZZ_{x,y}^-\coloneqq \ZZ\sqcup\ZZ_y\sqcup\ZZ_{x+y}\sqcup\ZZ_{x+2y}$ and give $\ZZ_{x,y}^-$ the total order $\prec^-$ determined by
\[
n\prec^-n+x+2y-1\prec^-n+y\prec^- n+x+y\prec^-n+1.
\]
For $m,n\in\ZZ_{x,y}^-$, write $m\triangleleft^- n$ if $m\prec^- n$ or $m=n\in \ZZ\sqcup\ZZ_y$. For an index $\bk=(k_1,\dots,k_r)$ and $N\in\ZZ^+_{x,y}$, set
\begin{align*}
\xi^+_N(\bk|x,y)\coloneqq \sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots\triangleleft^+ n_r\prec^+ N\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}},
\end{align*}
where
\begin{align*}
\epsilon_k^+(n)\coloneqq \begin{cases}
1&n\in\ZZ\\
(-1)^{k-1}& n\in\ZZ_x\\
-\delta_{k,1}&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\end{align*}
For example, for $\bk=(1)$ we have
\begin{align*}
\xi^+(1|x,y)=\sum_{0\leq n}\left(\frac 1{n+1}+\frac 1{n+x}-\frac 1{n+1-y}-\frac 1{n+x+y}\right).
\end{align*}
Next, for an index $\bk=(k_1,\dots,k_r)$ satisfying $k_1\geq 2$ and for $N\in\ZZ^-_{x,y}$, set
\begin{align*}
\xi^-_N(\bk|x,y)\coloneqq \sum_{\substack{0\prec^- n_1\triangleleft^-\cdots\triangleleft^- n_r\prec^- N\\n_1,\dots,n_r\in\ZZ_{x,y}^-}}\prod_{i=1}^r\frac{\epsilon_{k_i}^-(n_i)}{n_i^{k_i}},
\end{align*}
where
\begin{align*}
\epsilon_k^-(n)\coloneqq \begin{cases}
1&n\in\ZZ_y\\
(-1)^{k-1}& n\in\ZZ_{x+y}\\
-\delta_{k,1}&n\in\ZZ\sqcup\ZZ_{x+2y}
\end{cases}.
\end{align*}
Taking limits, we define
\begin{align*}
\xi^{\pm}(\bk|x,y)\coloneqq \lim_{N\to\infty}\xi^{\pm}_N(\bk|x,y).
\end{align*}
For the empty index $\varnothing$, set $\xi^{\pm}(\varnothing)\coloneqq 1$. We call an index $(k_1,\dots,k_r)$ satisfying $k_r\geq 2$ admissible. For an admissible index $\bk$, define
\begin{align*}
\xi(\bk|x,y)\coloneqq \sum_{i=0}^r(-1)^{r-i}\xi^+(k_1,\dots,k_i|x,y)\xi^-(k_r,\dots,k_{i+1}|x,y).
\end{align*}

\subsection{Algebraic formulation}\label{subsec:algebraic}
Suppose that none of $x_1,\dots,x_R\in\CC$ is a negative integer and that at least one is an integer. Set $\calX\coloneqq (x_1,\dots,x_R)$ and $\ZZ_{\calX}\coloneqq \ZZ_{x_1}\sqcup\cdots\sqcup\ZZ_{x_R}$. Here $\sqcup$ denotes a formal disjoint union. For distinct $i,j$, we distinguish elements belonging to different copies even when $\ZZ_{x_i}$ and $\ZZ_{x_j}$ coincide as sets. Give $\ZZ_\calX$ the total order $\prec$ determined by
\begin{align*}
n+x_1\prec n+x_2\prec\cdots\prec n+x_R\prec n+x_1+1,\qquad n\in\ZZ.
\end{align*}
Let
\begin{align*}
\mathfrak{X}\coloneqq \QQ\langle z_{k,x_i};\ 1\leq i\leq R,\ k\geq 1\rangle
\end{align*}
denote the free noncommutative algebra on the generators $z_{k,x}$ over $\QQ$. Assigning degree $k$ to $z_{k,x}$ makes $\mathfrak{X}$ a graded $\QQ$-algebra. Write $\mathfrak{X}_k$ for its component of degree $k$. For $z_{k_1,y_1}\cdots z_{k_r,y_r}\in\mathfrak{X}$ and $N\in \ZZ_\calX$, define the mixed multiple harmonic sum $\zeta_N^{\prec}$ as a linear map on $\mathfrak{X}$ by
\begin{align*}
\zeta_N^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r})\coloneqq \sum_{\substack{0\prec n_1\prec\cdots\prec n_r\prec N\\n_1\in\ZZ_{y_1},\dots, n_r\in\ZZ_{y_r}}}\frac 1{n_1^{k_1}\cdots n_r^{k_r}}.
\end{align*}
If several of $\ZZ_{x_1},\dots,\ZZ_{x_R}$ coincide with $\ZZ$, we specify which copy of $0$ is meant by the lower endpoint $0$. For the unit $1_{\mathfrak{X}}$, define $\zeta_N^{\prec}(1_{\mathfrak{X}})\coloneqq 1$. For letters $z_{k,x},z_{l,y}\in\mathfrak{X}$, set
\begin{align*}
z_{k,x}\circ z_{l,y}\coloneqq \delta_{x,y}z_{k+l,x},
\end{align*}
where $\delta_{x,y}$ is the Kronecker delta. Define the linear map $S:\mathfrak{X}\to\mathfrak{X}$ by
\begin{align*}
S(1_{\mathfrak{X}})&\coloneqq 1_{\mathfrak{X}}\\
S(wz_{k,x})&\coloneqq S(w)z_{k,x}+S(w)\circ z_{k,x},\qquad w\in\mathfrak{X}.
\end{align*}
Similarly, for each entry $y$ of $\calX$, define the linear map $S_y:\mathfrak{X}\to\mathfrak{X}$ by
\begin{align*}
S_y(1_{\mathfrak{X}})&\coloneqq 1_{\mathfrak{X}}\\
S_y(wz_{k,x})&\coloneqq S_y(w)z_{k,x}+\delta_{x,y}S_y(w)\circ z_{k,x},\qquad w\in\mathfrak{X}.
\end{align*}
Here we use the convention
\begin{align*}
z_{k_1,y_1}\cdots z_{k_r,y_r}\circ z_{k,x}\coloneqq \begin{cases}
z_{k_1,y_1}\cdots z_{k_{r-1},y_{r-1}}(z_{k_r,y_r}\circ z_{k,x}),& r\geq 1\\
0,& r=0
\end{cases}.
\end{align*}
Put $S_{y_1,\dots,y_r}\coloneqq S_{y_1}\circ\cdots\circ S_{y_r}$. By definition this is independent of the order of $y_1,\dots,y_r$. Define the harmonic product $*:\mathfrak{X}\times\mathfrak{X}\to \mathfrak{X}$ recursively by
\begin{align*}
w*1_{\mathfrak{X}}&=1_{\mathfrak{X}}*w=w\\
wz_{k,x}*vz_{l,y}&=(wz_{k,x}*v)z_{l,y}+(w*vz_{l,y})z_{k,x}+(w*v)(z_{k,x}\circ z_{l,y}),\qquad w,v\in\mathfrak{X}.
\end{align*}
The general theory of quasi-shuffle algebras \cite{ho2,hi} gives the antipode relation
\[
\sum_{i=0}^r(-1)^iz_{k_1,y_1}\cdots z_{k_i,y_i}*S(z_{k_r,y_r}\cdots z_{k_{i+1},y_{i+1}})=\delta_{r,0}.
\]
By construction, the harmonic relation $\zeta_N^{\prec}(w)\zeta_N^{\prec}(v)=\zeta_N^{\prec}(w*v)$ holds for $w,v\in\mathfrak{X}$. More generally, define the Hurwitz-type mixed multiple harmonic sum by
\begin{align*}
\zeta_N^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r};t)\coloneqq \sum_{\substack{0\prec n_1\prec\cdots\prec n_r\prec N\\n_1\in\ZZ_{y_1},\dots, n_r\in\ZZ_{y_r}}}\frac 1{(n_1+t)^{k_1}\cdots (n_r+t)^{k_r}}.
\end{align*}
This sum also satisfies the harmonic relation $\zeta_N^{\prec}(w;t)\zeta_N^{\prec}(v;t)=\zeta_N^{\prec}(w*v;t)$. Here $t$ is any complex number for which every denominator on the right-hand side is different from $0$.

There is a unique polynomial $P(T)$ with coefficients in $\CC$ that gives the following asymptotic expansion as $N\to\infty$:
\begin{align*}
\zeta_N^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r};t)=P(\ln N+\gamma)+O\left(\frac{\ln^rN}{N}\right).
\end{align*}
Here $\gamma$ is Euler's constant. This follows from the results of Manchon--Paycha
\cite[Propositions 8 and 11]{mp}. Define the regularized value by
\begin{align*}
\zeta^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r};t)\coloneqq P(0).
\end{align*}
We similarly define $\zeta^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r})$ as the value at $t=0$. The corresponding Kawashima function is given by
\begin{align*}
\zeta^{\prec}_{\calK}(z_{k_1,y_1}\cdots z_{k_r,y_r};t)\coloneqq \sum_{i=0}^r(-1)^{r-i}\zeta^{\prec}(z_{k_1,y_1}\cdots z_{k_i,y_i})\zeta^{\prec,\star}(z_{k_r,y_r}\cdots z_{k_{i+1},y_{i+1}};t),
\end{align*}
where $\zeta^{\prec,\star}(w;t)\coloneqq \zeta^{\prec}(S(w);t)$.

Write $z_k\coloneqq z_{k,0}$. Henceforth, we identify the index $(k_1,\dots,k_r)$ with the word $z_{k_1}\cdots z_{k_r}$. In this notation, set
\begin{align*}
z_{k,x,y}^+&\coloneqq z_{k}+(-1)^{k-1}z_{k,x}-\delta_{k,1}(z_{1,1-y}+z_{1,x+y})\\
z_{k,x,y}^-&\coloneqq z_{k,y}+(-1)^{k-1}z_{k,x+y}-\delta_{k,1}(z_{1}+z_{1,x+2y}).
\end{align*}
Taking $(\ZZ_\calX,\prec)$ to be $(\ZZ_{x,y}^{\pm},\prec^\pm)$ in the respective cases gives, for $\bk=(k_1,\dots,k_r)$ with $k_1\geq 2$ in the second identity,
\begin{align*}
\xi^+(\bk|x,y)&=\zeta^{\prec^+}(S_{x,x+y}(z_{k_1,x,y}^+\cdots z_{k_r,x,y}^+))\\
\xi^-(\bk|x,y)&=\zeta^{\prec^-}(S_{0,y}(z_{k_1,x,y}^-\cdots z_{k_r,x,y}^-)).
\end{align*}
We next define a two-variable analogue of the Kawashima function. Denote by $(\ZZ_{x,y}^\calK,\prec_{\calK})$ the ordered set obtained by taking $R=4, (x_1,x_2,x_3,x_4)=(0,x,y,x+y)$ in $\ZZ_\calX$, and put
\[
z_{k,x,y}^{\calK}\coloneqq z_k+(-1)^{k-1}z_{k,x+y}-\delta_{k,1}(z_{1,x}+z_{1,y}).
\]
For an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\xi_{\calK}(\bk|x,y;t)\coloneqq \zeta^{\prec_{\calK}}_{\calK}(S_{x,x+y}(z_{k_1,x,y}^{\calK}\cdots z_{k_r,x,y}^{\calK});t).
\end{align*}
More generally, on $\mathfrak{X}$ set $(-1)^{\dep}(z_{k_1,y_1}\cdots z_{k_r,y_r})\coloneqq (-1)^rz_{k_1,y_1}\cdots z_{k_r,y_r}$. For each entry $x$ of $\calX$, one checks that $(-1)^{\dep}\circ S_x=S_x^{-1}\circ (-1)^{\dep}$. Hence
\begin{align*}
\xi_{\calK}(\bk|x,y;t)=\sum_{i=0}^r\zeta^{\prec_{\calK}}(S_{x,x+y}(z_{k_1,x,y}^{\calK}\cdots z_{k_i,x,y}^{\calK}))\zeta^{\prec_{\calK}}((S\circ(-1)^{\dep}\circ S_{x,x+y})(z_{k_r,x,y}^{\calK}\cdots z_{k_{i+1},x,y}^{\calK});t).
\end{align*}
Since $S\circ(-1)^{\dep}\circ S_{x,x+y}=S_{0,x,y,x+y}\circ S_{x,x+y}^{-1}\circ(-1)^{\dep}=S_{0,y}\circ(-1)^{\dep}$, this becomes
\begin{align*}
\xi_{\calK}(\bk|x,y;t)=\sum_{i=0}^r(-1)^{r-i}\xi^+_{\mathcal{K}}(k_1,\dots,k_i|x,y)\xi^-_{\mathcal{K}}(k_r,\dots,k_{i+1}|x,y;t),
\end{align*}
where, for an index $\bk=(k_1,\dots,k_r)$, we define
\begin{align*}
\xi^+_{\mathcal{K}}(\bk|x,y)&\coloneqq \zeta^{\prec_{\calK}}(S_{x,x+y}(z_{k_1,x,y}^{\calK}\cdots z_{k_r,x,y}^{\calK}))\\
\xi^-_{\mathcal{K}}(\bk|x,y;t)&\coloneqq \zeta^{\prec_{\calK}}(S_{0,y}(z_{k_1,x,y}^{\calK}\cdots z_{k_r,x,y}^{\calK});t).
\end{align*}

\subsection{One-variable multiple zeta values}\label{subsec:xi_one_variable}
For the ordered pair $\calX=(0,x)$, we always use the order
\[
n\prec n+x\prec n+1.
\]
We therefore omit $\prec$ from $\zeta^{\prec},\zeta^{\prec,\star}$ and write simply $\zeta,\zeta^\star$. For an index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
\xi(\bk|x)&\coloneqq \zeta(S_x((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,x})))\\
\lambda^+(\bk|x)&\coloneqq \zeta((z_{k_1}-\delta_{k_1,1}z_{1,1-x})\cdots(z_{k_r}-\delta_{k_r,1}z_{1,1-x}))\\
\chi^+(\bk|x)&\coloneqq \zeta(S_{x}((z_{k_1}-\delta_{k_1,1}z_{1,x})\cdots(z_{k_r}-\delta_{k_r,1}z_{1,x})))
\end{align*}
and, for an index $\bk=(k_1,\dots,k_r)$ satisfying $k_1\geq 2$, set
\begin{align*}
\lambda^-(\bk|x)&\coloneqq \zeta^{\star}((z_{k_1,x}-\delta_{k_1,1}z_{1})\cdots(z_{k_r,x}-\delta_{k_r,1}z_{1}))\\
\chi^-(\bk|x)&\coloneqq \zeta(S_0((z_{k_1,x}-\delta_{k_1,1}z_{1})\cdots(z_{k_r,x}-\delta_{k_r,1}z_{1}))).
\end{align*}
Each of these functions takes the value $1$ at the empty index $\varnothing$. For an admissible index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
\lambda(\bk|x)&\coloneqq \sum_{i=0}^r(-1)^{r-i}\lambda^+(k_1,\dots,k_i|x)\lambda^-(k_r,\dots,k_{i+1}|x)\\
\chi(\bk|x)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^+(k_1,\dots,k_i|x)\chi^-(k_r,\dots,k_{i+1}|x).
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$, also set
\begin{align*}
\xi_{\calK}(\bk|x;t)&\coloneqq \zeta_{\calK}(S_x((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,x}));t)\\
\lambda_{\calK}(\bk|x;t)&\coloneqq \zeta_{\calK}((z_{k_1}-\delta_{k_1,1}z_{1,1-x})\cdots(z_{k_r}-\delta_{k_r,1}z_{1,1-x});t)\\
\chi_{\calK}(\bk|x;t)&\coloneqq \zeta_{\calK}(S_{x}((z_{k_1}-\delta_{k_1,1}z_{1,x})\cdots(z_{k_r}-\delta_{k_r,1}z_{1,x}));t).
\end{align*}
By definition, these functions can be written as
\begin{align*}
\xi_{\calK}(\bk|x;t)&=\sum_{i=0}^r(-1)^{r-i}\xi(k_1,\dots,k_i|x)\xi^{\star}(k_r,\dots,k_{i+1}|x;t)\\
\lambda_{\calK}(\bk|x;t)&=\sum_{i=0}^r(-1)^{r-i}\lambda^+(k_1,\dots,k_i|x)\chi^{+,\star}(k_r,\dots,k_{i+1}|1-x;t)\\
\chi_{\calK}(\bk|x;t)&=\sum_{i=0}^r(-1)^{r-i}\chi^+(k_1,\dots,k_i|x)\lambda^{+,\star}(k_r,\dots,k_{i+1}|1-x;t).
\end{align*}
The definitions also give, for example, the following identities for indices $\bk=(k_1,\dots,k_r)$ with no consecutive entries equal to $1$:
\begin{align*}
\lambda^+(\bk|x)&=\chi^+(\bk|1-x)\\
\lambda_{\calK}(\bk|x;t)&=\chi_{\calK}(\bk|1-x;t).
\end{align*}
Here we set
\begin{align*}
\xi(\bk|x;t)&\coloneqq \zeta(S_x((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,x}));t)\\
\lambda^+(\bk|x;t)&\coloneqq \zeta((z_{k_1}-\delta_{k_1,1}z_{1,1-x})\cdots(z_{k_r}-\delta_{k_r,1}z_{1,1-x});t)\\
\chi^+(\bk|x;t)&\coloneqq \zeta(S_{x}((z_{k_1}-\delta_{k_1,1}z_{1,x})\cdots(z_{k_r}-\delta_{k_r,1}z_{1,x}));t)
\end{align*}
and
\begin{align*}
\xi^{\star}(\bk|x;t)&\coloneqq \sum_{\bl\preceq \bk}\xi(\bl|x;t)\\
\lambda^{+,\star}(\bk|x;t)&\coloneqq \sum_{\bl\preceq \bk}\lambda^{+}(\bl|x;t)\\
\chi^{+,\star}(\bk|x;t)&\coloneqq \sum_{\bl\preceq \bk}\chi^{+}(\bl|x;t).
\end{align*}
For $\bk=(k_1,\dots,k_r)$, the notation $\bl\preceq\bk$ means that $\bl$ is a coarsening of $\bk$. More precisely, there exist a nonnegative integer $s$ and a sequence of integers $0=i_0<i_1<\dots<i_s<i_{s+1}=r$ such that
\[
\bl=(k_{i_0+1}+\cdots+k_{i_1},\dots,k_{i_{s-1}+1}+\cdots+k_{i_s},k_{i_s+1}+\cdots+k_{i_{s+1}}).
\]
For the empty index we take $\varnothing\preceq \varnothing$.
\begin{Prop}\label{prop:limit}
For an admissible index $\bk$, we have
\begin{align*}
\lim_{y\to i\infty}\xi(\bk|x,y)&=\xi(\bk|x)\\
\lim_{y\to i\infty}\xi(\bk|y,x)&=\lambda(\bk|x)\\
\lim_{y\to i\infty}\xi(\bk|x-y,y)&=\chi(\bk|x)\\
\lim_{x\to i\infty}\xi(\bk|x)=\lim_{x\to i\infty}\lambda(\bk|x)&=\lim_{x\to i\infty}\chi(\bk|x)=\zeta(\bk).
\end{align*}
For any index $\bk$, we also have
\begin{align*}
\lim_{y\to i\infty}\xi_{\calK}(\bk|y,x;t)&=\lambda_{\calK}(\bk|1-x;t)\\
\lim_{y\to i\infty}\xi_{\calK}(\bk|x,y;t)&=\chi_{\calK}(\bk|x;t)\\
\lim_{y\to i\infty}\xi_{\calK}(\bk|x-y,y;t)&=\xi_{\calK}(\bk|x;t).
\end{align*}

\end{Prop}

\begin{proof}
Let $\bk=(k_1,\dots,k_r)$. The second and third identities follow term by term from
\begin{align*}
\lim_{y\to i\infty}\xi^{+}(\bk|y,x)&=\lambda^{+}(\bk|x)\\
\lim_{y\to i\infty}\xi^{-}(\bk|y,x)&=\lambda^{-}(\bk|x),\qquad k_1\geq 2\\
\lim_{y\to i\infty}\xi^{+}(\bk|x-y,y)&=\chi^{+}(\bk|x)\\
\lim_{y\to i\infty}\xi^{-}(\bk|x-y,y)&=(-1)^{k_1+\cdots+k_r-r}\chi^{-}(\bk|x),\qquad k_1\geq 2.
\end{align*}
For the first identity, use the rough estimate as $y\to i\infty$ given by
\begin{align*}
\xi^+(\bk|x,y)&=O(\ln^r|y|)\\
\xi^-(\bk|x,y)&=O\left(\frac{\ln^r|y|}{|y|}\right),\qquad k_1\geq 2.
\end{align*}
Every term involving $\xi^-$ thus tends to $0$ as $y\to i\infty$. Taking $k_r\geq 2$, we obtain term by term
\begin{align*}
\lim_{y\to i\infty}\xi(\bk|x,y)&=\lim_{y\to i\infty}\xi^+(\bk|x,y)\\
&=\xi(\bk|x).
\end{align*}
All but the last identity follow similarly by taking limits term by term. For the last identity, take the index to be $\bk=(k_1,\dots,k_r)$. As in the usual algebraic harmonic regularization, we can write
\begin{align*}
S_{x-y,x}(z_{k_1,x-y,y}^{\calK}\cdots z_{k_r,x-y,y}^{\calK})&=\sum_{i=0}^rv_i*(z_{1,x-y,y}^{\calK})^{*i}\\
S_{0,y}(z_{k_1,x-y,y}^{\calK}\cdots z_{k_r,x-y,y}^{\calK})&=\sum_{i=0}^rw_i*(z_{1,x-y,y}^{\calK})^{*i},
\end{align*}
with admissible $v_i,w_i$. Here $w$ is admissible if it is a linear combination of words of the form $z_{k_1,x_1}\cdots z_{k_r,x_r},\quad k_r\geq 2$. It remains to estimate the asymptotic behavior of $\zeta^{\prec_{\calK}}(z_{1,x-y,y}^{\calK};t)$. Denote the digamma function by $\psi$. Its asymptotic expansion gives
\begin{align*}
\zeta^{\prec_{\calK}}(z_{1,x-y,y}^{\calK};t)&=\sum_{0\leq n}\left(\frac 1{n+1+t}+\frac 1{n+x+t}-\frac 1{n+x-y+t}-\frac 1{n+y+t}\right)\\
&=\psi(x-y+t)+\psi(y+t)-\psi(1+t)-\psi(x+t)\\
&=\ln(y+t)+\ln(x-y+t)-\psi(1+t)-\psi(x+t)+O\left(\frac 1{|y|}\right),\qquad y\to i\infty\\
&=\ln(y)+\ln(-y)-\psi(1+t)-\psi(x+t)+O\left(\frac 1{|y|}\right),\qquad y\to i\infty.
\end{align*}
On the other hand, for $N\geq 0$ we have
\begin{align*}
\zeta_N(z_{1}+z_{1,x};t)&=2\ln N-\psi(1+t)-\psi(x+t)+O\left(\frac 1{N}\right),\qquad N\to\infty.
\end{align*}
Consider the words occurring in
\begin{align*}
\xi_N(\bk|x)&=\zeta_N(S_x((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,x})))\\
\xi_N^{\star}(\bk|x)&=\zeta_N(S_0((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,x})))
\end{align*}
and write them as
\begin{align*}
S_x((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,x}))&=\sum_{i=0}^rv_i'*(z_{1}+z_{1,x})^{*i}\\
S_0((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,x}))&=\sum_{i=0}^rw_i'*(z_{1}+z_{1,x})^{*i},
\end{align*}
with admissible $v_i',w_i'$. By uniqueness of the expansion, $v_i',w_i'$ are obtained from $v_i,w_i$ by removing all terms containing letters of the form $z_{k,y},z_{k,x-y}$. Admissibility gives the following estimates as $y\to i\infty$:
\begin{align*}
\zeta^{\prec_{\calK}}(v_i)&=\zeta(v_i')+O\left(\frac{\ln^r|y|}{|y|}\right)\\
\zeta^{\prec_{\calK}}(w_i;t)&=\zeta(w_i';t)+O\left(\frac{\ln^r|y|}{|y|}\right).
\end{align*}
Comparing the asymptotic expansions, with $\ln y+\ln(-y)$ corresponding to $2\ln N$, gives the following equality provided the limits exist:
\begin{align*}
\lim_{y\to i\infty}\xi_{\calK}(\bk|x-y,y;t)&=\lim_{N\to\infty}\xi_{\calK,N}(\bk|x;t).
\end{align*}
Here, for an index $\bk=(k_1,\dots,k_r)$, we set
\begin{align*}
\xi_{\calK,N}(\bk|x;t)&\coloneqq \sum_{i=0}^r(-1)^{r-i}\xi_N(k_1,\dots,k_i|x)\xi^{\star}_N(k_r,\dots,k_{i+1}|x;t),
\end{align*}
where $\xi_N,\xi^{\star}_N$ are the respective truncations of $\xi,\xi^{\star}$ at $N$. Thus, for admissible indices $\bk,\bl$ and an arbitrary nonnegative integer $m$, it suffices to show that
\begin{align*}
\sum_{i=0}^m(-1)^{m-i}
\xi_N(\bk,\{1\}^i|x)
\xi^{\star}_N(\bl,\{1\}^{m-i}|x;t)
\end{align*}
converges as $N\to\infty$. For an index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $n$, the notation $\{\bk\}^n$ denotes the index $\underbrace{\bk,\dots,\bk}_n$ consisting of $n$ copies of $\bk$, with $\{\bk\}^0$ denoting the empty index. As we shall show in the next subsection, $\xi_N(\bk|x),(-1)^{\dep(\bk)}\xi^{\star}_N(\bk|x;t)$ satisfy the harmonic relation. It therefore suffices to prove that the sum
\begin{align*}
\sum_{i=0}^m(-1)^{m-i}\xi_N(\{1\}^i|x)\xi^{\star}_N(\{1\}^{m-i}|x;t)
\end{align*}
converges as $N\to\infty$. This sum equals $\xi_{\calK,N}(\{1\}^m|x;t)$, so the harmonic relation reduces the claim to the convergence of $\xi_{\calK,N}(1|x;t)$ as $N\to\infty$. In this case the assertion follows directly from
\begin{align*}
\xi_{\calK,N}(1|x;t)&=\sum_{n=1}^{N-1}\frac 1n+\sum_{n=0}^{N-1}\frac 1{n+x}-\sum_{n=1}^{N-1}\frac 1{n+t}-\sum_{n=0}^{N-1}\frac 1{n+x+t}\\
&\to \sum_{0\leq n}\left(\frac 1{n+1}+\frac 1{n+x}-\frac 1{n+t+1}-\frac 1{n+x+t}\right),\qquad N\to\infty.
\end{align*}
Consequently, for an index $\bk$,
\begin{align*}
\lim_{N\to\infty}\xi_{\calK,N}(\bk|x;t)=\xi_{\calK}(\bk|x;t),
\end{align*}
as required.
\end{proof}

\subsection{Harmonic relations}\label{subsec:harmonic}
We say that an index has maximal height if all its entries are at least $2$. Throughout, we extend functions on indices, such as $\xi(\bk|x,y)$, by linearity to formal $\QQ$-linear combinations of indices.
\begin{Prop}\label{prop:harmonic}
The following relations hold.
\begin{enumerate}[(i)]
\item 
For an index $\bk=(k_1,\dots,k_r)$ satisfying $k_1\geq 2$, put
\begin{align*}
\widetilde{\xi}^-(\bk|x,y)\coloneqq (-1)^r\xi^-(\bk|x,y).
\end{align*}
For an index $\bk$ and an index $\bl$ of maximal height, we have
\begin{align*}
\xi^+(\bk|x,y)\xi^+(\bl|x,y)&=\xi^+(\bk*\bl|x,y)\\
\widetilde{\xi}^-(\bk|x,y)\widetilde{\xi}^-(\bl|x,y)&=\widetilde{\xi}^-(\bk*\bl|x,y),\qquad k_1\geq 2.
\end{align*}
In particular, for an admissible index $\bk$,
\begin{align*}
\xi(\bk|x,y)\xi(\bl|x,y)&=\xi(\bk*\bl|x,y).
\end{align*}

\item For an index $\bk$ and an index $\bl$ of maximal height, we have
\begin{align*}
\xi_{\calK}(\bk|x,y;t)\xi_{\calK}(\bl|x,y;t)=\xi_{\calK}(\bk*\bl|x,y;t).
\end{align*}

\item For admissible indices $\bk,\bl$, we have
\begin{align*}
\xi(\bk|x)\xi(\bl|x)=\xi(\bk*\bl|x).
\end{align*}

\item For indices $\bk,\bl$, we have
\begin{align*}
\xi_{\calK}(\bk|x;t)\xi_{\calK}(\bl|x;t)=\xi_{\calK}(\bk*\bl|x;t).
\end{align*}

\end{enumerate}
\end{Prop}

\begin{proof}
For (i) and (ii), consider $\ZZ_\calX,\mathfrak{X}$ associated with $\calX=(x_1,x_2,x_3,x_4)$ and, for an index $\bk=(k_1,\dots,k_r)$, put
\begin{align*}
z_{k,\calX}&\coloneqq z_{k,x_1}+(-1)^{k-1}z_{k,x_2}-\delta_{k,1}(z_{k,x_3}+z_{k,x_4})\\
\psi_\calX(\bk)&\coloneqq S_{x_2,x_4}(z_{k_1,\calX}\cdots z_{k_r,\calX}).
\end{align*}
For an index $\bk$ and an index $\bl$ of maximal height, it suffices to prove
\begin{align*}
\psi_\calX(\bk)*\psi_\calX(\bl)=\psi_\calX(\bk*\bl).
\end{align*}
To see this, introduce the analogue $\widetilde{*}$ of the harmonic product by replacing $\circ$ in the definition of $*$ as follows:
\begin{align*}
z_{k,x_2}\,\widetilde{\circ}\,z_{l,x_2}&\coloneqq-z_{k+l,x_2},\quad z_{k,x_4}\,\widetilde{\circ}\,z_{l,x_4}\coloneqq-z_{k+l,x_4}.
\end{align*}
Take all other products $z_{k,x_i}\,\widetilde{\circ}\,z_{l,x_j}$ to agree with those for $\circ$. For the resulting operation $\widetilde{\circ}$, the same argument as for the usual star harmonic product gives
\begin{align*}
S_{x_2,x_4}(w)*S_{x_2,x_4}(v)=S_{x_2,x_4}(w\,\widetilde{*}\,v).
\end{align*}
Thus, for an index $\bk=(k_1,\dots,k_r)$, put
\begin{align*}
\phi_\calX(\bk)\coloneqq z_{k_1,\calX}\cdots z_{k_r,\calX}.
\end{align*}
For an index $\bk$ and an index $\bl$ of maximal height, it suffices to prove
\begin{align*}
\phi_\calX(\bk)\,\widetilde{*}\,\phi_\calX(\bl)=\phi_\calX(\bk*\bl).
\end{align*}
The claim then follows from the fact that, for all $k\geq 1, l\geq 2$,
\begin{align*}
\phi_\calX(z_{k})\,\widetilde{\circ}\,\phi_\calX(z_{l})=\phi_\calX(z_{k}\circ z_{l}).
\end{align*}
For (iii) and (iv), put
\begin{align*}
\widehat{z}_{k}&\coloneqq z_{k,x_1}+(-1)^{k-1}z_{k,x_2},\quad\widehat{\psi}(\bk)\coloneqq S_{x_2}(\widehat{z}_{k_1}\cdots \widehat{z}_{k_r}).
\end{align*}
It suffices to show that, for arbitrary indices $\bk,\bl$,
\begin{align*}
\widehat{\psi}(\bk)*\widehat{\psi}(\bl)=\widehat{\psi}(\bk*\bl).
\end{align*}
By the same argument, setting $\widehat{\phi}(\bk)\coloneqq \widehat{z}_{k_1}\cdots \widehat{z}_{k_r}$ reduces this to
\begin{align*}
\widehat{\phi}(\bk)\,\widetilde{*}\,\widehat{\phi}(\bl)=\widehat{\phi}(\bk*\bl),
\end{align*}
which in turn follows since, for all $k,l\geq 1$,
\begin{align*}
\widehat{\phi}(z_{k})\,\widetilde{\circ}\,\widehat{\phi}(z_{l})=\widehat{\phi}(z_k\circ z_l).
\end{align*}

\end{proof}

\subsection{A Kaneko--Xu--Yamamoto-type identity}\label{subsec:kxy}
Summing over all coarsenings gives the star versions
\begin{align*}
\xi^{\star}(\bk|x,y)&\coloneqq \sum_{\bl\preceq \bk}\xi(\bl|x,y)\\
\xi^{\star}_{\calK}(\bk|x,y;t)&\coloneqq \sum_{\bl\preceq \bk}\xi_{\calK}(\bl|x,y;t)\\
f^{\star}(\bk|x)&\coloneqq \sum_{\bl\preceq \bk}f(\bl|x),\qquad f\in\{\xi,\lambda,\chi\}\\
f^{\star}_{\calK}(\bk|x;t)&\coloneqq \sum_{\bl\preceq \bk}f_{\calK}(\bl|x;t),\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
Write a nonempty index $\bk$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}),\qquad 0\leq s,1\leq a_1,\dots,a_{s+1},b_1,\dots,b_s.
\]
Its Hoffman dual $\bk^{\vee}$ is defined by
\[
\bk^{\vee}\coloneqq (a_1,\{1\}^{b_1-1},a_2+1,\dots,\{1\}^{b_{s-1}-1},a_s+1,\{1\}^{b_s-1},a_{s+1}).
\]
When $s=0$, we interpret the expression above as $(a_1-1)$. For an index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
\bk_{\uparrow}\coloneqq (k_1,\dots,k_{r-1},k_r+1),\quad \bk_{\to}\coloneqq (k_1,\dots,k_r,1).
\end{align*}
This arrow notation was introduced by Seki \cite{se1}. Define the rising factorial in terms of the gamma function by
\begin{align*}
(a)_n\coloneqq \frac{\Gamma(a+n)}{\Gamma(a)}
\end{align*}
and write $(a_1,\dots,a_r)_n\coloneqq (a_1)_n\cdots (a_r)_n$. For $n\in \ZZ_{x,y}^+, m\in \ZZ^{\calK}_{x,y}$, define the connector $C^+_t(n,m)$ by the following formulas, where $n,m\in\ZZ$:

\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
C^+_t(n,m)&=\frac{(x,1-y)_n}{(n-1)!(x+y)_n}\frac{(y+t)_{m-n}}{(1+t)_{m-n}}\frac{(x+y+t)_{n+m}}{(x+t)_{n+m}}\frac{(1+t,x+t)_m}{(y+t,x+y+t)_m}\\
C^+_t(n,m+x)&=C_t^+(n,m+y)=\frac{m+x+t}{n+m+x+t}C_t^+(n,m)\\
C^+_t(n,m+x+y)&=\frac{(m+x+t)(m-n+y+t)}{(m+y+t)(n+m+x+t)}C_t^+(n,m)\\
C^+_t(n+x,m)&=-\frac{(n+x)(m-n+t)}{n(n+m+x+t)}C_t^+(n,m)\\
C^+_t(n+x,m+x)&=C_t^+(n+x,m+y)=-\frac{(n+x)(m+x+t)}{n(n+m+x+t)}C_t^+(n,m)\\
C^+_t(n+x,m+x+y)&=-\frac{(n+x)(m+x+t)(n+m+x+y+t)}{n(m+y+t)(n+m+x+t)}C_t^+(n,m)\\
C^+_t(n+1-y,m)&=C_t^+(n+x+y,m)=\frac{(n+x)(n+1-y)(m-n+t)}{n(n+m+x+t)(m-n+y+t-1)}C_t^+(n,m)\\
C^+_t(n+1-y,m+x+y)&=C_t^+(n+x+y,m+x+y)\\
&=-\frac{(n+x)(n+1-y)(m+x+t)(n+m+x+y+t)}{n(m+y+t)(n+m+x+t)(n+m+x+t+1)}C_t^+(n,m)\\
C^+_t(n+1-y,m+x)&=C^+_t(n+1-y,m+y)=C^+_t(n+x+y,m+x)=C^+_t(n+x+y,m+y)=0.
\end{align*}
\endgroup

Set

\[
\Gamma_0\coloneqq \frac{\Gamma(x+y)\Gamma(x+t)\Gamma(1-y-t)\Gamma(y)\Gamma(1+t)\Gamma(x+2y+2t-1)}{\Gamma(x)\Gamma(1-y)\Gamma(-t)\Gamma(y+t)\Gamma(x+y+2t)\Gamma(x+2y+t-1)},
\]
and, for $n\in \ZZ_{x,y}^-, m\in \ZZ^{\calK}_{x,y}$, define the connector $C^-_t(n,m)$ by the following formulas, where $n,m\in\ZZ$:
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
C^-_t(n,m)&=\Gamma_0\frac{(1+t,x+y+t)_n}{(y+t,x+2y+t-1)_{n}}\frac{(y)_{n-m}}{(n-m)!}\frac{(x+2y+2t-1)_{n+m}}{(x+y+2t)_{n+m}}\frac{(1+t,x+t)_m}{(y+t,x+y+t)_m}\\
C^-_t(n,m+x)&=C_t^-(n,m+y)=0\\
C^-_t(n,m+x+y)&=-\frac{(n-m)(m+x+t)(n+m+x+2y+2t-1)}{(m+y+t)(n-m+y-1)(n+m+x+y+2t)}C_t^-(n,m)\\
C^-_t(n+y,m)&=\frac{n+m+x+2y+2t-1}{n+x+2y+t-1}C_t^-(n,m)\\
C_t^-(n+y,m+x)&=C_t^-(n+y,m+y)=\frac{(m+x+t)(n+m+x+2y+2t-1)}{(n+x+2y+t-1)(n+m+x+y+2t)}C_t^-(n,m)\\
C_t^-(n+y,m+x+y)&=-\frac{(n-m)(m+x+t)(n+m+x+2y+2t-1)}{(m+y+t)(n+x+2y+t-1)(n+m+x+y+2t)}C_t^-(n,m)\\
C_t^-(n+x+y,m)&=\frac{n-m+1}{n+t+1}C_t^-(n+1,m)\\
C_t^-(n+x+y,m+x)&=C_t^-(n+x+y,m+y)=-\frac{(n-m+1)(m+x+t)}{(n+t+1)(n-m+y)}C_t^-(n+1,m)\\
C_t^-(n+x+y,m+x+y)&=-\frac{(n-m+1)(m+x+t)(n+m+x+2y+2t)}{(n+t+1)(n-m+y)(m+y+t)}C_t^-(n+1,m).
\end{align*}
\endgroup
For all $m\in\ZZ_{x,y}^{\calK}$, set $C_t^-(n+x+2y,m)\coloneqq C_t^-(n+1,m)$. For $m,n\in\ZZ_{x,y}^+$, write $m\trianglelefteq^+ n$ if $m\prec^+ n$ or $m=n\in\ZZ\sqcup\ZZ_{x+y}$. For $m,n\in\ZZ_{x,y}^-$, write $m\trianglelefteq^- n$ if $m\prec^- n$ or $m=n\in\ZZ\sqcup\ZZ_{x+y}$. Similarly, for $m,n\in\ZZ_{x,y}^{\calK}$, write $m\trianglelefteq_{\calK}^+ n$ if $m\prec_{\calK} n$ or $m=n\in\ZZ\sqcup \ZZ_x$, and $m\trianglelefteq_{\calK}^- n$ if $m\prec_{\calK} n$ or $m=n\in\ZZ_y\sqcup \ZZ_{x+y}$. For nonempty indices $\bk=(k_1,\dots,k_r),\bl=(l_1,\dots,l_s)$, define the connected sum by
\begin{align*}
&Z^{\star}(\bk;\bl|x,y;t)\\
&\coloneqq \sum_{b=0}^s\sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+\\0\prec_{\calK} m_1\trianglelefteq_{\calK}^- \cdots\trianglelefteq_{\calK}^- m_b\\0\prec_{\calK} m_s\trianglelefteq_{\calK}^+\cdots\trianglelefteq_{\calK}^+ m_{b+1}\\m_1,\dots,m_s\in\ZZ_{x,y}^{\calK}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=1}^b\frac{-\epsilon_{l_i}^{\calK}(m_i)}{(m_i+t)^{l_i}}\right)\left(\prod_{i=b+1}^s\frac{\epsilon_{l_i}^{\calK}(m_i)}{m_i^{l_i}}\right)C^+_{t\delta_{b,s}}(n_r,m_s)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_a\\0\prec^- n_r\trianglelefteq^-\cdots\trianglelefteq^- n_{a+1}\\n_1,\dots,n_a\in\ZZ_{x,y}^+, n_{a+1},\dots,n_r\in\ZZ_{x,y}^-\\0\prec_{\calK} m_1\trianglelefteq_{\calK}^- \cdots\trianglelefteq_{\calK}^- m_s\\m_1,\dots,m_s\in\ZZ_{x,y}^{\calK}}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=a+1}^r\frac{-\epsilon_{k_i}^-(n_i)}{(n_i+t)^{k_i}}\right)\left(\prod_{i=1}^s\frac{-\epsilon_{l_i}^{\calK}(m_i)}{(m_i+t)^{l_i}}\right)C^-_{t}(n_r,m_s),
\end{align*}
where
\begin{align*}
\epsilon^{\calK}_k(n)&\coloneqq \begin{cases}
1&n\in\ZZ\\
(-1)^{k-1}&n\in\ZZ_{x+y}\\
-\delta_{k,1}&n\in\ZZ_x\sqcup\ZZ_y
\end{cases}.
\end{align*}
Seki and Yamamoto \cite{sy} introduced the connected sum method, which gives relations between multiple sums by constructing a connected sum, proving its transport relations and evaluating its boundary terms. See also Seki \cite{se1}.

For the boundary values of the connectors, put
\[
C_t^{\pm}(\infty,m)\coloneqq \lim_{n\to\infty}C_t^{\pm}(n,m),\quad C_t^{\pm}(n,\infty)\coloneqq \lim_{m\to\infty}C_t^{\pm}(n,m).
\]
We use this notation for connectors throughout. For $n,m\in\ZZ_{x,y}^+$, write $n\preceq^+m$ to mean $n\prec^+m$ or $n=m$, and define $\preceq^-, \preceq_{\calK}$ similarly. To obtain the transport relations, we need the following lemma.

\begin{Lem}\label{lem:transport}
The following relations hold.
\begin{enumerate}[(i)]
\item For every $0\preceq_{\calK} m\in\ZZ_{x,y}^{\calK}$ we have $C_t^+(\infty,m)=C_t^-(\infty,m)$. Moreover, $C_t^-(n,\infty)=0$ holds for every $n\in\ZZ_{x,y}^-$, and for every $n\in\ZZ_{x,y}^+$ the quantity $C_t^+(n,\infty)$ is independent of $t$.
\item For $0\prec^+ n\in\ZZ_{x,y}^+$, we have
\begin{align*}
\sum_{\substack{n\trianglelefteq^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}C_t^+(j,m)&=\begin{cases}
\frac 1{m+t}(C_t^+(n,m)-C_t^+(\infty,m)),&m\in\ZZ\\
-\frac 1{m+t}(C_t^+(n,m)-C_t^+(\infty,m)),& m\in\ZZ_{x+y}\\
0,&m\in\ZZ_{x}\sqcup\ZZ_y
\end{cases}.
\end{align*}

\item For $0\prec^- n\in\ZZ_{x,y}^-, 0\prec_{\calK} m\in\ZZ_{x,y}^{\calK}$, we have
\begin{align*}
-\sum_{\substack{0\prec^- j\trianglelefteq^- n\\j\in\ZZ_{x,y}^-}}\frac{\epsilon_1^-(j)}{j+t}C_t^-(j,m)&=
\begin{cases}
\frac 1{m+t}C_t^-(n,m)& m\in\ZZ\\
-\frac 1{m+t}C_t^-(n,m)& m\in\ZZ_{x+y}\\
0&m\in\ZZ_x\sqcup\ZZ_y
\end{cases}.
\end{align*}

\item For $0\prec^+n\in\ZZ_{x,y}^+$ and $0\preceq_{\calK}m\in\ZZ_{x,y}^{\calK}$, we have
\begin{align*}
-\sum_{\substack{m\trianglelefteq_{\calK}^- j\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j+t}C_t^+(n,j)&=\begin{cases}
\frac 1n(C_t^+(n,m)-C_t^+(n,\infty)),& n\in\ZZ\\
-\frac 1n(C_t^+(n,m)-C_t^+(n,\infty)),& n\in\ZZ_x\\
0,&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\end{align*}

\item For $0\prec^-n\in\ZZ_{x,y}^-$ and $0\preceq_{\calK}m\in\ZZ_{x,y}^{\calK}$, we have
\begin{align*}
-\sum_{\substack{m\trianglelefteq_{\calK}^- j\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j+t}C_t^-(n,j)&=\begin{cases}
\frac 1{n+t}C_t^-(n,m),& n\in\ZZ_y\\
-\frac 1{n+t}C_t^-(n,m),& n\in\ZZ_{x+y}\\
0,&n\in\ZZ\sqcup\ZZ_{x+2y}
\end{cases}.
\end{align*}

\end{enumerate}
\end{Lem}

\begin{proof}
To prove (i), use
\begin{align*}
\frac{(a)_n}{(b)_n}=\frac{\Gamma(b)}{\Gamma(a)}n^{a-b}(1+O(n^{-1})),\qquad (n\to\infty)
\end{align*}
to obtain, for integers $m\geq 0$,
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
C_t^+(\infty,m)&=C_t^-(\infty,m)=\frac{\Gamma(x+y)\Gamma(1-y-t)\Gamma(y+t)\Gamma(m+1+t)\Gamma(m+x+t)}{\Gamma(x)\Gamma(1-y)\Gamma(-t)\Gamma(1+t)\Gamma(m+y+t)\Gamma(m+x+y+t)}\\
C_t^+(\infty,m+x)&=C_t^-(\infty,m+x)=C_t^{+}(\infty,m+y)=C_t^-(\infty,m+y)=0\\
C_t^+(\infty,m+x+y)&=C_t^-(\infty,m+x+y)=-\frac{\Gamma(x+y)\Gamma(1-y-t)\Gamma(y+t)\Gamma(m+1+t)\Gamma(m+x+t+1)}{\Gamma(x)\Gamma(1-y)\Gamma(-t)\Gamma(1+t)\Gamma(m+y+t+1)\Gamma(m+x+y+t)}.
\end{align*}
\endgroup
In particular, $C_t^+(\infty,m)=C_t^-(\infty,m)$ for all $m\in\ZZ_{x,y}^{\calK}$. An analogous calculation gives, for integers $n\geq 0$,
\begin{align*}
C_t^+(n,\infty)&=\frac{\Gamma(x+y)\Gamma(n+x)\Gamma(n+1-y)}{\Gamma(x)\Gamma(1-y)\Gamma(n)\Gamma(n+x+y)}\\
C_t^+(n+x,\infty)&=-\frac{\Gamma(x+y)\Gamma(n+x+1)\Gamma(n+1-y)}{\Gamma(x)\Gamma(1-y)\Gamma(n+1)\Gamma(n+x+y)}\\
C_t^+(n+1-y,\infty)&=C_t^+(n+x+y,\infty)=0.
\end{align*}
Thus $C_t^+(n,\infty)$ is independent of $t$ for every $n\in\ZZ_{x,y}^+$. One checks in the same way that $C_t^-(n,\infty)=0$ for every $n\in\ZZ_{x,y}^-$. We next prove (ii) in the case $m,n\in\ZZ$. The desired identity is
\begin{align*}
&\sum_{n\leq j}\left(\frac 1{j}C_t^+(j,m)+\frac 1{j+x}C_t^+(j+x,m)-\frac 1{j+1-y}C_t^+(j+1-y,m)-\frac 1{j+x+y}C_t^+(j+x+y,m)\right)\\
&=\frac 1{m+t}(C_t^+(n,m)-C_t^+(\infty,m)).
\end{align*}
Taking differences with respect to $n$, we need only show that
\begin{align*}
&\frac 1{n}C_t^+(n,m)+\frac 1{n+x}C_t^+(n+x,m)-\frac 1{n+1-y}C_t^+(n+1-y,m)-\frac 1{n+x+y}C_t^+(n+x+y,m)\\
&=\frac 1{m+t}(C_t^+(n,m)-C_t^+(n+1,m)).
\end{align*}
This follows directly by substituting the definitions. The same calculation proves the remaining cases.
\end{proof}

The following identities are the transport relations for our connected sum.

\begin{Prop}[Transport relations]\label{prop:transport}
For nonempty indices $\bk,\bl$, we have
\begin{align*}
Z^\star(\bk_{\to};\bl|x,y;t)&=Z^\star(\bk;\bl_{\up}|x,y;t)\\
Z^\star(\bk_{\up};\bl|x,y;t)&=Z^\star(\bk;\bl_{\to}|x,y;t).
\end{align*}

\end{Prop}

\begin{proof}
It suffices to prove the following five identities.
\begin{align*}
\sum_{\substack{n\trianglelefteq^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}C_t^+(j,m)
-\sum_{\substack{0\prec^- j\\j\in\ZZ_{x,y}^-}}\frac{\epsilon_1^-(j)}{j+t}C_t^-(j,m)&=\begin{cases}
\frac 1{m+t}C_t^+(n,m),&m\in\ZZ\\
-\frac 1{m+t}C_t^+(n,m),& m\in\ZZ_{x+y}\\
0,&m\in\ZZ_{x}\sqcup\ZZ_y
\end{cases}\\
-\sum_{\substack{0\prec^- j\trianglelefteq^- n\\j\in\ZZ_{x,y}^-}}\frac{\epsilon_1^-(j)}{j+t}C_t^-(j,m)&=
\begin{cases}
\frac 1{m+t}C_t^-(n,m)& m\in\ZZ\\
-\frac 1{m+t}C_t^-(n,m)& m\in\ZZ_{x+y}\\
0&m\in\ZZ_x\sqcup\ZZ_y
\end{cases}\\
-\sum_{\substack{m\trianglelefteq_{\calK}^- j\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j+t}C_t^-(n,j)&=\begin{cases}
\frac 1{n+t}C_t^-(n,m),& n\in\ZZ_y\\
-\frac 1{n+t}C_t^-(n,m),& n\in\ZZ_{x+y}\\
0,&n\in\ZZ\sqcup\ZZ_{x+2y}
\end{cases}\\
-\sum_{\substack{m\trianglelefteq_{\calK}^- j\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j+t}C_t^+(n,j)+\sum_{\substack{0\prec_{\calK}j\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j}C_0^+(n,j)&=\begin{cases}
\frac 1nC_t^+(n,m),& n\in\ZZ\\
-\frac 1nC_t^+(n,m),& n\in\ZZ_x\\
0,&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}\\
\sum_{\substack{0\prec_{\calK} j\trianglelefteq_{\calK}^+ m\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j}C_0^+(n,j)&=\begin{cases}
\frac 1nC_0^+(n,m),& n\in\ZZ\\
-\frac 1nC_0^+(n,m),& n\in\ZZ_x\\
0,&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\end{align*}
The first follows by adding Lemma \ref{lem:transport}~(ii) to (iii) with $n\to\infty$ and using $C_t^+(\infty,m)=C_t^-(\infty,m)$. The second is Lemma \ref{lem:transport}~(iii), and the third is Lemma \ref{lem:transport}~(v). For the fourth, subtract Lemma \ref{lem:transport}~(iv) with $m=t=0$ from Lemma \ref{lem:transport}~(iv) and use $C_t^+(n,\infty)=C_0^+(n,\infty), \quad C_0^+(n,0)=0$. The fifth can be written as
\begin{align*}
\sum_{\substack{0\prec_{\calK} j\trianglelefteq_{\calK}^+ m\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j}C_0^+(n,j)
&=\sum_{\substack{0\prec_{\calK} j\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j}C_0^+(n,j)-\sum_{\substack{m\trianglelefteq_{\calK}^- j\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j}C_0^+(n,j)
\end{align*}
and follows by taking the difference between the instances of Lemma \ref{lem:transport}~(iv) specified by $t=0$.
\end{proof}

For a nonempty index $\bk=(k_1,\dots,k_r)$, put
\begin{align*}
&\xi_{\calK}^{\star,\vee}(\bk|x,y;t)\\
&\coloneqq \sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_r\\n_1,\dots,n_{r}\in\ZZ_{x,y}^+}}\left(\prod_{i=1}^{r-1}\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\frac{\epsilon_{k_r+1}^+(n_r)}{n_r^{k_r+1}}C^+_t(n_r,0)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_a\\0\prec^- n_r\trianglelefteq^-\cdots\trianglelefteq^- n_{a+1}\\n_1,\dots,n_a\in\ZZ_{x,y}^+, n_{a+1},\dots,n_{r}\in\ZZ_{x,y}^-}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=a+1}^{r-1}\frac{-\epsilon_{k_i}^-(n_i)}{(n_i+t)^{k_i}}\right)\frac{-\epsilon_{k_r+1}^-(n_r)}{(n_r+t)^{k_r+1}}C^-_{t}(n_r,0).
\end{align*}

For a nonnegative integer $n$, the connectors appearing here are given by
\begin{align*}
C_t^+(n,0)&=\frac{(x,1-y,x+y+t,-t)_n}{(x+t,1-y-t,x+y)_n(n-1)!},\qquad n\geq 1\\
C_t^+(n+x,0)&=-t\frac{(x)_{n+1}(1-y,x+y+t,1-t)_n}{(x+t)_{n+1}(1-y-t,x+y)_nn!}\\
C_t^-(n+y,0)&=\Gamma_0\frac{(1+t,y,x+y+t)_n(x+2y-1+2t)_{n+1}}{n!(y+t,x+y+2t)_n(x+2y-1+t)_{n+1}}\\
C_t^-(n+x+y,0)&=\Gamma_0\frac{(1+t)_n(x+2y-1+2t,y,x+y+t)_{n+1}}{n!(x+2y-1+t,y+t,x+y+2t)_{n+1}}.
\end{align*}
These formulas show that $\xi_{\calK}^{\star,\vee}(\bk|x,y;t)$ is holomorphic at $t=0$ and that $\xi_{\calK}^{\star,\vee}(\bk|x,y;0)=0$. For an index $\bk$, denote its expansion coefficients by
\begin{align*}
\sum_{0\leq n}\xi^{\star,\sh}(\bk_{\up},\{1\}^n|x,y)t^{n+1}\coloneqq -\xi_{\calK}^{\star,\vee}(\bk|x,y;t).
\end{align*}
In particular, taking the coefficient of $t$ for a nonempty admissible index $\bk$ gives
\begin{align*}
\xi^{\star,\sh}(\bk|x,y)=\xi^{\star}(\bk|x,y),
\end{align*}
as one checks directly from the expression for $\xi_{\calK}^{\star,\vee}$. We write $\overleftarrow{\bk}$ for the reversal of $\bk$.

\begin{Prop}[Boundary conditions]\label{prop:boundary}
For a nonempty index $\bk$, we have
\begin{align*}
Z^{\star}(\bk;1|x,y;t)&=\xi_{\calK}^{\star,\vee}(\bk|x,y;t)\\
Z^{\star}(1;\bk|x,y;t)&=-\xi^{\star}_{\calK}(\overleftarrow{\bk}|x,y;t).
\end{align*}

\end{Prop}

\begin{proof}
By Lemma \ref{lem:transport}, for $0\prec_{\calK} m$ we have
\begin{align*}
\sum_{\substack{0\prec^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}C_0^+(j,m)&=-1\\
\sum_{\substack{0\prec^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}C_t^+(j,m)-\sum_{\substack{0\prec^- j\\j\in\ZZ_{x,y}^-}}\frac{\epsilon_1^-(j)}{j+t}C_t^-(j,m)&=-1.
\end{align*}
For $0\prec^+ n$, we have
\begin{align*}
-\sum_{\substack{0\prec_{\calK} j\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j+t}C_t^+(n,j)+\sum_{\substack{0\prec_{\calK} j\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j}C_0^+(n,j)&=\begin{cases}
\frac{1}{n}C_t^+(n,0),& n\in\ZZ\\
-\frac{1}{n}C_t^+(n,0),& n\in\ZZ_x\\
0,& n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\end{align*}
For $0\prec^- n$, we have
\begin{align*}
-\sum_{\substack{0\prec_{\calK} j\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j+t}C_t^-(n,j)&=\begin{cases}
\frac{1}{n+t}C_t^-(n,0),&n\in\ZZ_y\\
-\frac{1}{n+t}C_t^-(n,0),&n\in\ZZ_{x+y}\\
0,&n\in\ZZ\sqcup\ZZ_{x+2y}
\end{cases}.
\end{align*}
These identities imply the assertion. To derive the first two explicitly, add $\frac 1xC_t^+(x,m)$ to Lemma \ref{lem:transport}~(ii) with $n=x$ to obtain
\begin{align*}
\sum_{\substack{0\prec^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^{+}(j)}{j}C_t^+(j,m)=\begin{cases}
-1-\frac{1}{m+t}C_t^+(\infty,m),&m\in\ZZ\\
-1+\frac{1}{m+t}C_t^+(\infty,m),&m\in\ZZ_{x+y}\\
-1,&m\in\ZZ_x\sqcup\ZZ_y
\end{cases}.
\end{align*}
Applying Lemma \ref{lem:transport}~(iii) with $n\to\infty$ gives
\begin{align*}
-\sum_{\substack{0\prec^- j\\j\in\ZZ_{x,y}^-}}\frac{\epsilon_1^-(j)}{j+t}C_t^-(j,m)&=\begin{cases}
\frac{1}{m+t}C_t^-(\infty,m),&m\in\ZZ\\
-\frac{1}{m+t}C_t^-(\infty,m),&m\in\ZZ_{x+y}\\
0,&m\in\ZZ_x\sqcup\ZZ_y
\end{cases}.
\end{align*}
Combining these identities proves the first two formulas. The fourth formula is Lemma \ref{lem:transport}~(v) with $m=0$. For the third, take the instance $m=0$ of Lemma \ref{lem:transport}~(iv) and subtract the instance $m=t=0$.
\end{proof}

For an index $\bk$, put $\xi^{\KY}(\bk|x,y;t)\coloneqq \xi^{\star,\vee}_{\calK}(S^{-1}(\bk)|x,y;t)$. Explicitly,
\begin{align*}
&\xi^{\KY}(\bk|x,y;t)\\
&=\sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots\triangleleft^+ n_r\\n_1,\dots,n_{r}\in\ZZ_{x,y}^+}}\left(\prod_{i=1}^{r-1}\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\frac{\epsilon_{k_r+1}^+(n_r)}{n_r^{k_r+1}}C^+_t(n_r,0)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots\triangleleft^+ n_a\\0\prec^- n_r\triangleleft^-\cdots\triangleleft^- n_{a+1}\\n_1,\dots,n_a\in\ZZ_{x,y}^+, n_{a+1},\dots,n_{r}\in\ZZ_{x,y}^-}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=a+1}^{r-1}\frac{-\epsilon_{k_i}^-(n_i)}{(n_i+t)^{k_i}}\right)\frac{-\epsilon_{k_r+1}^-(n_r)}{(n_r+t)^{k_r+1}}C^-_{t}(n_r,0).
\end{align*}
Here $\KY$ stands for Kaneko--Yamamoto. The notation comes from their regularization of multiple zeta-star values \cite{ky}. For nonempty indices $\bk=(k_1,\dots,k_r),\bl=(l_1,\dots,l_s)$, define their circled harmonic product as a bilinear map on formal $\QQ$-linear combinations of indices by
\[
\bk\circledast\bl\coloneqq ((k_1,\dots,k_{r-1})*(l_1,\dots,l_{s-1}),k_r+l_s).
\]
We need the following lemmas for the Kaneko--Xu--Yamamoto-type identity.

\begin{Lem}\label{lem:local_sum}
For $N,M\in\ZZ_{x,y}^+, 0\preceq^+ N\triangleleft^+M$, in a neighborhood of $t=0$, we have
\[
\sum_{0\leq r}t^r\sum_{\substack{N\triangleleft^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\triangleleft^+ M\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\prod_{i=1}^r\frac{\epsilon_1^+(n_i)}{n_i}=\frac{\prod_{\substack{N\triangleleft^+ n\triangleleft^+ M\\n\in\ZZ}}\left(1+\frac tn\right)\prod_{\substack{N\triangleleft^+ m\triangleleft^+ M\\m\in\ZZ_{-y}}}\left(1-\frac tm\right)}{\prod_{\substack{N\triangleleft^+ n\triangleleft^+ M\\n\in\ZZ_x}}\left(1-\frac tn\right)\prod_{\substack{N\triangleleft^+ m\triangleleft^+ M\\m\in\ZZ_{x+y}}}\left(1+\frac tm\right)}.
\]
Similarly, for $N,M\in\ZZ_{x,y}^-, 0\prec^-N\triangleleft^-M$, in a neighborhood of $t=0$, we have
\[
\sum_{0\leq r}t^r\sum_{\substack{N\triangleleft^-n_1\triangleleft^-\cdots\triangleleft^- n_r\triangleleft^- M\\n_1,\dots,n_r\in\ZZ_{x,y}^-}}\prod_{i=1}^r\frac{\epsilon_1^-(n_i)}{n_i}=\frac{\prod_{\substack{N\triangleleft^- n\triangleleft^- M\\n\in\ZZ_{x+y}}}\left(1+\frac t{n}\right)\prod_{\substack{N\triangleleft^- m\triangleleft^- M\\m\in\ZZ_{x+2y}}}\left(1-\frac t{m}\right)}{\prod_{\substack{N\triangleleft^- n\triangleleft^- M\\n\in\ZZ_{y}}}\left(1-\frac t{n}\right)\prod_{\substack{N\triangleleft^- m\triangleleft^- M\\m\in\ZZ}}\left(1+\frac t{m}\right)}.
\]
Here the term with $r=0$ is interpreted as $1$.
\end{Lem}

\begin{proof}
We prove the first identity. Decompose the sum on the left as
\begin{align*}
&\sum_{\substack{N\triangleleft^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\triangleleft^+ M\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\prod_{i=1}^r\frac{\epsilon_1^+(n_i)}{n_i}\\
&=\sum_{\substack{0\leq a,b,c,d\\a+b+c+d=r}}\sum_{\substack{N\triangleleft^+n_1^{(1)}\triangleleft^+\cdots\triangleleft^+ n_a^{(1)}\triangleleft^+ M\\N\triangleleft^+n_1^{(2)}\triangleleft^+\cdots\triangleleft^+ n_b^{(2)}\triangleleft^+ M\\N\triangleleft^+n_1^{(3)}\triangleleft^+\cdots\triangleleft^+ n_c^{(3)}\triangleleft^+ M\\N\triangleleft^+n_1^{(4)}\triangleleft^+\cdots\triangleleft^+ n_d^{(4)}\triangleleft^+ M\\n_1^{(1)},\dots,n_a^{(1)}\in\ZZ,n_1^{(2)},\dots,n_b^{(2)}\in\ZZ_x\\n_1^{(3)},\dots,n_c^{(3)}\in\ZZ_{-y},n_1^{(4)},\dots,n_d^{(4)}\in\ZZ_{x+y}}}\left(\prod_{i=1}^a\frac 1{n_i^{(1)}}\right)\left(\prod_{i=1}^b\frac{1}{n_i^{(2)}}\right)\left(\prod_{i=1}^c\frac{-1}{n_i^{(3)}}\right)\left(\prod_{i=1}^d\frac{-1}{n_i^{(4)}}\right).
\end{align*}
Indeed, partition each $(n_1,\dots,n_r)$ into $4$ subsequences according to the lattices $\ZZ,\ZZ_x,\ZZ_{-y},\ZZ_{x+y}$ containing the entries. If their respective lengths are $a,b,c,d$, then $a+b+c+d=r$. Conversely, the $4$ subsequences uniquely determine the original sequence by arranging their entries in the total order $\prec^+$. Hence
\begin{align*}
&\sum_{0\leq r}t^r\sum_{\substack{N\triangleleft^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\triangleleft^+ M\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\prod_{i=1}^r\frac{\epsilon_1^+(n_i)}{n_i}\\
&=\left(\sum_{0\leq r}t^r\sum_{\substack{N\triangleleft^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\triangleleft^+ M\\n_1,\dots,n_r\in\ZZ}}\prod_{i=1}^r\frac{1}{n_i}\right)\left(\sum_{0\leq r}t^r\sum_{\substack{N\triangleleft^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\triangleleft^+ M\\n_1,\dots,n_r\in\ZZ_x}}\prod_{i=1}^r\frac{1}{n_i}\right)\\
&\qquad\cdot\left(\sum_{0\leq r}(-t)^r\sum_{\substack{N\triangleleft^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\triangleleft^+ M\\n_1,\dots,n_r\in\ZZ_{-y}}}\prod_{i=1}^r\frac{1}{n_i}\right)\left(\sum_{0\leq r}(-t)^r\sum_{\substack{N\triangleleft^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\triangleleft^+ M\\n_1,\dots,n_r\in\ZZ_{x+y}}}\prod_{i=1}^r\frac{1}{n_i}\right)\\
&=\frac{\prod_{\substack{N\triangleleft^+ n\triangleleft^+ M\\n\in\ZZ}}\left(1+\frac tn\right)\prod_{\substack{N\triangleleft^+ m\triangleleft^+ M\\m\in\ZZ_{-y}}}\left(1-\frac tm\right)}{\prod_{\substack{N\triangleleft^+ n\triangleleft^+ M\\n\in\ZZ_x}}\left(1-\frac tn\right)\prod_{\substack{N\triangleleft^+ m\triangleleft^+ M\\m\in\ZZ_{x+y}}}\left(1+\frac tm\right)}.
\end{align*}
The second identity follows similarly.
\end{proof}

\begin{Lem}\label{lem:circ_harmonic}
For a nonempty index $\bk$, in a neighborhood of $t=0$, we have
\begin{align*}
\sum_{0\leq n}(-1)^n\xi(\bk\circledast \{1\}^{n+1}|x,y)t^{n+1}=-\xi^{\KY}(\bk|x,y-t;t).
\end{align*}

\end{Lem}

\begin{proof}
First, for nonempty indices $\bk=(k_1,\dots,k_r)$ we can write
\begin{align*}
&\sum_{0\leq n}(-1)^n\xi(\bk\circledast \{1\}^{n+1}|x,y)t^{n+1}\\
&=t\sum_{0\leq n}(-t)^n\xi((k_1,\dots,k_{r-1})*(\{1\}^n),k_r+1|x,y)\\
&=t\sum_{j_1,\dots,j_{r-1}\in\{0,1\}}(-t)^{j_1+\cdots+j_{r-1}}\\
&\qquad\cdot\sum_{0\leq a_1,\dots,a_r}(-t)^{a_1+\cdots+a_r}\xi(\{1\}^{a_1},j_1+k_1,\dots,\{1\}^{a_{r-1}},j_{r-1}+k_{r-1},\{1\}^{a_r},k_r+1|x,y).
\end{align*}
Writing $(j_1+k_1,\dots,j_{r-1}+k_{r-1},k_r+1)$ as $(l_1,\dots,l_r)$, we obtain
\begin{align*}
&\sum_{0\leq a_1,\dots,a_r}(-t)^{a_1+\cdots+a_r}\xi(\{1\}^{a_1},l_1,\dots,\{1\}^{a_{r-1}},l_{r-1},\{1\}^{a_r},l_r|x,y)\\
&=\sum_{0\leq a_1,\dots,a_r}(-t)^{a_1+\cdots+a_r}\xi^+(\{1\}^{a_1},l_1,\dots,\{1\}^{a_r},l_r|x,y)\\
&\qquad+\sum_{i=0}^{r-1}(-1)^{r-i}\sum_{0\leq a_1,\dots,a_{i+1}}(-t)^{a_1+\cdots+a_{i+1}}\xi^+(\{1\}^{a_1},l_1,\dots,\{1\}^{a_i},l_i,\{1\}^{a_{i+1}}|x,y)\\
&\qquad\cdot\sum_{0\leq b_{i+1},\dots,b_r}t^{b_{i+1}+\cdots+b_r}\xi^-(l_r,\{1\}^{b_r},\dots,l_{i+1},\{1\}^{b_{i+1}}|x,y).
\end{align*}
Applying the first identity of Lemma \ref{lem:local_sum} to the part $\{1\}^{a_i}, 1\leq i\leq r$, we obtain
\begin{align*}
&\sum_{0\leq a_1,\dots,a_r}(-t)^{a_1+\cdots+a_r}\xi^+(\{1\}^{a_1},l_1,\dots,\{1\}^{a_r},l_r|x,y)\\
&=\sum_{\substack{0=n_0\prec^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\left(\prod_{i=1}^r\frac{\epsilon_{l_i}^+(n_i)}{n_i^{l_i}}\right)\prod_{i=0}^{r-1}\frac{\prod_{\substack{n_i\triangleleft^+ n\triangleleft^+ n_{i+1}\\n\in\ZZ}}\left(1-\frac tn\right)\prod_{\substack{n_i\triangleleft^+ m\triangleleft^+ n_{i+1}\\m\in\ZZ_{-y}}}\left(1+\frac tm\right)}{\prod_{\substack{n_i\triangleleft^+ n\triangleleft^+ n_{i+1}\\n\in\ZZ_x}}\left(1+\frac tn\right)\prod_{\substack{n_i\triangleleft^+ m\triangleleft^+ n_{i+1}\\m\in\ZZ_{x+y}}}\left(1-\frac tm\right)}\\
&=\sum_{\substack{0\prec^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\left(\prod_{i=1}^{r-1}\frac{\epsilon_{l_i}^+(n_i)}{n_i^{l_i-1}(n_i+\eta^+(n_i)t)}\right)\frac{\epsilon_{l_r}^+(n_r)}{n_r^{l_r}}\frac{\prod_{\substack{0\triangleleft^+ n\triangleleft^+ n_r\\n\in\ZZ}}\left(1-\frac tn\right)\prod_{\substack{0\triangleleft^+ m\triangleleft^+ n_r\\m\in\ZZ_{-y}}}\left(1+\frac tm\right)}{\prod_{\substack{0\triangleleft^+ n\triangleleft^+ n_r\\n\in\ZZ_x}}\left(1+\frac tn\right)\prod_{\substack{0\triangleleft^+ m\triangleleft^+ n_r\\m\in\ZZ_{x+y}}}\left(1-\frac tm\right)},
\end{align*}
where
\[
\eta^+(n)\coloneqq \begin{cases}
1,&n\in\ZZ_x\sqcup\ZZ_{-y}\\
-1&n\in\ZZ\sqcup\ZZ_{x+y}
\end{cases}.
\]
The explicit formulas for the connectors give
\begin{align*}
\frac{\prod_{\substack{0\triangleleft^+ n\triangleleft^+ n_r\\n\in\ZZ}}\left(1-\frac tn\right)\prod_{\substack{0\triangleleft^+ m\triangleleft^+ n_r\\m\in\ZZ_{-y}}}\left(1+\frac tm\right)}{\prod_{\substack{0\triangleleft^+ n\triangleleft^+ n_r\\n\in\ZZ_x}}\left(1+\frac tn\right)\prod_{\substack{0\triangleleft^+ m\triangleleft^+ n_r\\m\in\ZZ_{x+y}}}\left(1-\frac tm\right)}=-\frac 1t\widetilde{C}_t^+(n_r,0),\qquad n_r\in\ZZ\sqcup\ZZ_x.
\end{align*}
Here $\widetilde{C}_t^+$ is obtained from $C_t^+$ by replacing $y$ with $y-t$. Hence
\begin{align*}
&t\sum_{j_1,\dots,j_{r-1}\in\{0,1\}}(-t)^{j_1+\cdots+j_{r-1}}\sum_{0\leq a_1,\dots,a_r}(-t)^{a_1+\cdots+a_r}\xi^+(\{1\}^{a_1},l_1,\dots,\{1\}^{a_r},l_r|x,y)\\
&=-\sum_{j_1,\dots,j_{r-1}\in\{0,1\}}(-t)^{j_1+\cdots+j_{r-1}}\sum_{\substack{0\prec^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\left(\prod_{i=1}^{r-1}\frac{\epsilon_{j_i+k_i}^+(n_i)}{n_i^{j_i+k_i-1}(n_i+\eta^+(n_i)t)}\right)\frac{\epsilon_{k_r+1}^+(n_r)}{n_r^{k_r+1}}\widetilde{C}_t^+(n_r,0)\\
&=-\sum_{\substack{0\prec^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\left.\left(\prod_{i=1}^{r-1}\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\frac{\epsilon_{k_r+1}^+(n_r)}{n_r^{k_r+1}}C_t^+(n_r,0)\right|_{y\to y-t}.
\end{align*}
A similar calculation gives, for $0\leq i<r$,
\begin{align*}
&t\sum_{j_1,\dots,j_i\in\{0,1\}}(-t)^{j_1+\cdots+j_i}\sum_{0\leq a_1,\dots,a_{i+1}}(-t)^{a_1+\cdots+a_{i+1}}\xi^+(\{1\}^{a_1},l_1,\dots,\{1\}^{a_i},l_i,\{1\}^{a_{i+1}}|x,y)\\
&=-\sum_{\substack{0\prec^+n_1\triangleleft^+\cdots\triangleleft^+ n_i\\n_1,\dots,n_i\in\ZZ_{x,y}^+}}\left.\left(\prod_{j=1}^{i}\frac{\epsilon_{k_j}^+(n_j)}{n_j^{k_j}}\right)C_t^+(\infty,0)\right|_{y\to y-t}.
\end{align*}
Using the second identity of Lemma \ref{lem:local_sum} in the same calculation gives the following result, where $\widetilde{C}_t^-$ is obtained from $C_t^-$ by replacing $y,n$ with $y-t,n-t$, respectively:
\begin{align*}
&\sum_{0\leq b_{i+1},\dots,b_r}t^{b_{i+1}+\cdots+b_r}\xi^-(l_r,\{1\}^{b_r},\dots,l_{i+1},\{1\}^{b_{i+1}}|x,y)\\
&=\frac 1{\widetilde{C}_t^-(\infty,0)}\sum_{\substack{0\prec^- n_r\triangleleft^-\cdots\triangleleft^- n_{i+1}\\n_{i+1},\dots,n_r\in\ZZ_{x,y}^-}}\left(\prod_{a=i+1}^{r-1}\frac{\epsilon_{l_a}^-(n_a)}{n_a^{l_a-1}(n_a+\eta^-(n_a)t)}\right)\frac{\epsilon_{l_r}^-(n_r)}{n_r^{l_r}}\widetilde{C}_t^-(n_r,0).
\end{align*}
Here
\[
\eta^-(n)\coloneqq \begin{cases}
1,&n\in\ZZ\sqcup\ZZ_{x+y}\\
-1&n\in\ZZ_y\sqcup\ZZ_{x+2y}
\end{cases}.
\]
It follows that
\begin{align*}
&\sum_{j_{i+1},\dots,j_{r-1}\in\{0,1\}}(-t)^{j_{i+1}+\cdots+j_{r-1}}\sum_{0\leq b_{i+1},\dots,b_r}t^{b_{i+1}+\cdots+b_r}\xi^-(l_r,\{1\}^{b_r},\dots,l_{i+1},\{1\}^{b_{i+1}}|x,y)\\
&=\frac 1{\widetilde{C}_t^-(\infty,0)}\sum_{j_{i+1},\dots,j_{r-1}\in\{0,1\}}(-t)^{j_{i+1}+\cdots+j_{r-1}}\\
&\qquad\cdot\sum_{\substack{0\prec^- n_r\triangleleft^-\cdots\triangleleft^- n_{i+1}\\n_{i+1},\dots,n_r\in\ZZ_{x,y}^-}}\left(\prod_{a=i+1}^{r-1}\frac{\epsilon_{j_a+k_a}^-(n_a)}{n_a^{j_a+k_a-1}(n_a+\eta^-(n_a)t)}\right)\frac{\epsilon_{k_r+1}^-(n_r)}{n_r^{k_r+1}}\widetilde{C}_t^-(n_r,0)\\
&=\frac 1{C_t^-(\infty,0)}\sum_{\substack{0\prec^- n_r\triangleleft^-\cdots\triangleleft^- n_{i+1}\\n_{i+1},\dots,n_r\in\ZZ_{x,y}^-}}\left.\left(\prod_{a=i+1}^{r-1}\frac{\epsilon_{k_a}^-(n_a)}{(n_a+t)^{k_a}}\right)\frac{\epsilon_{k_r+1}^-(n_r)}{(n_r+t)^{k_r+1}}C_t^-(n_r,0)\right|_{y\to y-t}.
\end{align*}
The identity in Lemma \ref{lem:transport}~(i) gives $C_t^+(\infty,0)=C_t^-(\infty,0)$. Combining this with the preceding formulas gives the desired identity.
\end{proof}

Write $\wt(\bk)\coloneqq k_1+\cdots+k_r$ and put $\bk^{\star}\coloneqq S(\bk)$. The following theorem generalizes the Kaneko--Xu--Yamamoto identity \cite[Theorem 3.1]{kxy}.
\begin{Thm}[Kaneko--Xu--Yamamoto-type identity] \label{thm:kxy}
The following relations hold.
\begin{enumerate}[(i)]
\item For a nonempty index $\bk$, in a neighborhood of $t=0$, we have
\begin{align*}
\sum_{0\leq n}\xi^{\star,\sh}((\bk^{\vee})_{\up},\{1\}^n|x,y)t^{n+1}=\xi^{\star}_{\calK}(\bk|x,y;t).
\end{align*}

\item For a nonempty index $\bk$, in a neighborhood of $t=0$, we have
\begin{align*}
\sum_{0\leq n}(-1)^n\xi((\bk^{\vee})^{\star}\circledast \{1\}^{n+1}|x,y)t^{n+1}=\xi^{\star}_{\calK}(\bk|x,y-t;t).
\end{align*}

\end{enumerate}
\end{Thm}

\begin{proof}
To prove (i), apply Proposition \ref{prop:transport} a total of $\wt(\bk)-1$ times to obtain
\begin{align*}
Z^{\star}(\bk;1|x,y;t)=Z^{\star}(1;\overleftarrow{\bk^{\vee}}|x,y;t).
\end{align*}
By Proposition \ref{prop:boundary}, we have
\begin{align*}
\xi_{\calK}^{\star,\vee}(\bk|x,y;t)=-\xi^{\star}_{\calK}(\bk^{\vee}|x,y;t).
\end{align*}
Replace $\bk$ with $\bk^{\vee}$, multiply both sides by $-1$ and expand the left-hand side to obtain the desired identity. For (ii), taking $\bk\mapsto (\bk^{\vee})^{\star}$ in Lemma \ref{lem:circ_harmonic} gives
\[
\sum_{0\leq n}(-1)^n\xi((\bk^{\vee})^{\star}\circledast \{1\}^{n+1}|x,y)t^{n+1}=-\xi^{\star,\vee}_{\calK}(\bk^{\vee}|x,y-t;t)
\]
and (i) gives
\[
\xi^{\star,\vee}_{\calK}(\bk^{\vee}|x,y-t;t)=-\xi^{\star}_{\calK}(\bk|x,y-t;t).
\]
The claim follows.
\end{proof}
For an index $\bk$, set
\begin{align*}
\xi^{\star,\vee}_{\calK}(\bk|x;t)&\coloneqq \lim_{y\to i\infty}\xi^{\star,\vee}_{\calK}(\bk|x,y;t)\\
\lambda^{\star,\vee}_{\calK}(\bk|x;t)&\coloneqq \lim_{y\to i\infty}\xi^{\star,\vee}_{\calK}(\bk|y,x;t)\\
\chi^{\star,\vee}_{\calK}(\bk|x;t)&\coloneqq \lim_{y\to i\infty}\xi^{\star,\vee}_{\calK}(\bk|x-y,y;t).
\end{align*}
These limits exist by the same argument as in Proposition \ref{prop:limit}. Explicitly, they are given by
\begin{align*}
&\xi^{\star,\vee}_{\calK}(\bk|x;t)=\sum_{\substack{0\prec n_1\trianglelefteq\cdots\trianglelefteq n_r\\n_1,\dots,n_{r}\in\ZZ_{0,x}}}\left(\prod_{i=1}^{r-1}\frac{\epsilon_{k_i}^\xi(n_i)}{n_i^{k_i}}\right)\frac{\epsilon_{k_r+1}^\xi(n_r)}{n_r^{k_r+1}}C^{\xi}_t(n_r,0)\\
&\lambda^{\star,\vee}_{\calK}(\bk|x;t)\\
&=\sum_{\substack{0\prec n_1\trianglelefteq\cdots\trianglelefteq n_r\\n_1,\dots,n_{r}\in\ZZ_{0,1-x}}}\left(\prod_{i=1}^{r-1}\frac{\epsilon_{k_i}^{\lambda,+}(n_i)}{n_i^{k_i}}\right)\frac{\epsilon_{k_r+1}^{\lambda,+}(n_r)}{n_r^{k_r+1}}C^{\lambda,+}_t(n_r,0)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0\prec n_1\trianglelefteq\cdots\trianglelefteq n_a\\0\prec n_r\trianglelefteq\cdots\trianglelefteq n_{a+1}\\n_1,\dots,n_a\in\ZZ_{0,1-x}, n_{a+1},\dots,n_{r}\in\ZZ_{0,x}}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^{\lambda,+}(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=a+1}^{r-1}\frac{-\epsilon_{k_i}^{\lambda,-}(n_i)}{(n_i+t)^{k_i}}\right)\frac{-\epsilon_{k_r+1}^{\lambda,-}(n_r)}{(n_r+t)^{k_r+1}}C^{\lambda,-}_{t}(n_r,0)\\
&\chi^{\star,\vee}_{\calK}(\bk|x;t)\\
&=\sum_{\substack{0\prec n_1\preceq\cdots\preceq n_r\\n_1,\dots,n_{r}\in\ZZ_{0,x}}}\left(\prod_{i=1}^{r-1}\frac{\epsilon_{k_i}^{\chi,+}(n_i)}{n_i^{k_i}}\right)\frac{\epsilon_{k_r+1}^{\chi,+}(n_r)}{n_r^{k_r+1}}C^{\chi,+}_t(n_r,0)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0\prec n_1\preceq\cdots\preceq n_a\\0\prec n_r\preceq\cdots\preceq n_{a+1}\\n_1,\dots,n_{r}\in\ZZ_{0,x}}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^{\chi,+}(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=a+1}^{r-1}\frac{-\epsilon_{k_i}^{\chi,-}(n_i)}{(n_i+t)^{k_i}}\right)\frac{-\epsilon_{k_r+1}^{\chi,-}(n_r)}{(n_r+t)^{k_r+1}}C^{\chi,-}_{t}(n_r,0).
\end{align*}
Here $\ZZ_{0,x}\coloneqq \ZZ_0\sqcup\ZZ_x$. On $\ZZ_{0,x},\ZZ_{0,1-x}$, the relation $\trianglelefteq$ allows equality in $\ZZ$, while $\preceq$ allows equality in both $\ZZ,\ZZ_x$. The signs are given by
\begin{align*}
\epsilon_k^{\xi}(n)&=\begin{cases}
1,&n\in\ZZ\\
(-1)^{k-1},&n\in\ZZ_x\\
\end{cases},\quad\epsilon_k^{\lambda,+}(n)=\begin{cases}
1,&n\in\ZZ\\
-\delta_{k,1},&n\in\ZZ_{1-x}\\
\end{cases}\\
\epsilon_k^{\lambda,-}(n)&=\begin{cases}
-\delta_{k,1},&n\in\ZZ\\
1,&n\in\ZZ_{x}\\
\end{cases},\quad \epsilon_k^{\chi,+}(n)=\begin{cases}
1,&n\in\ZZ\\
-\delta_{k,1},&n\in\ZZ_{x}\\
\end{cases}\\
\epsilon_k^{\chi,-}(n)&=\begin{cases}
-\delta_{k,1},&n\in\ZZ\\
(-1)^{k-1},&n\in\ZZ_{x}\\
\end{cases}
\end{align*}
and the connectors by
\begin{align*}
C_t^{\xi}(n,0)&\coloneqq \frac{(x,-t)_n}{(x+t)_n(n-1)!},\quad C_t^{\xi}(n+x,0)\coloneqq -t\frac{(x)_{n+1}(1-t)_n}{(x+t)_{n+1}n!}\\
C_t^{\lambda,+}(n,0)&\coloneqq \frac{(1-x,-t)_n}{(1-x-t)_n(n-1)!},\quad C_t^{\lambda,-}(n+x,0)\coloneqq \frac{\Gamma(x)\Gamma(1+t)\Gamma(1-x-t)}{\Gamma(x+t)\Gamma(-t)\Gamma(1-x)}\frac{(1+t,x)_n}{n!(x+t)_n}\\
C_t^{\chi,+}(n,0)&\coloneqq \frac{(x+t,-t)_n}{(x)_n(n-1)!},\quad C_t^{\chi,-}(n+x,0)\coloneqq \frac{\Gamma(x)\Gamma(1+t)}{\Gamma(-t)\Gamma(x+2t)}\frac{(1+t)_n(x+t)_{n+1}}{n!(x+2t)_{n+1}}.
\end{align*}
The common limit of $\xi_{\mathcal{K}}^{\star,\vee}(\bk|x;t), \lambda_{\mathcal{K}}^{\star,\vee}(\bk|x;t),\chi_{\mathcal{K}}^{\star,\vee}(\bk|x;t)$ as $x\to i\infty$ is the Kawashima function. For an index $\bk=(k_1,\dots,k_r)$, we denote it by
\begin{align*}
\zeta_{\calK}^{\star,\vee}(\bk;t)&\coloneqq \sum_{0<n_1\leq\cdots\leq n_r}\frac 1{n_1^{k_1}\cdots n_r^{k_r}}\frac{(-t)_{n_r}}{n_r!}.
\end{align*}
As above, for a nonempty index $\bk$ define the expansion coefficients by
\begin{align*}
\sum_{0\leq n}f^{\star,\sh}(\bk_{\up},\{1\}^n|x)t^{n+1}&\coloneqq -f_{\calK}^{\star,\vee}(\bk|x;t),\qquad f\in\{\xi,\lambda,\chi\}\\
\sum_{0\leq n}\zeta^{\star,\sh}(\bk_{\up},\{1\}^n)t^{n+1}&\coloneqq -\zeta_{\calK}^{\star,\vee}(\bk;t).
\end{align*}
Here $\zeta^{\star,\sh}$ is the regularized multiple zeta-star value studied by Kaneko and Yamamoto \cite{ky}. For an admissible index $\bk$, we have
\begin{align*}
f^{\star,\sh}(\bk|x)&=f^{\star}(\bk|x),\quad \zeta^{\star,\sh}(\bk)=\zeta^{\star}(\bk),\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
Taking limits in Theorem \ref{thm:kxy} gives the following result.
\begin{Cor}\label{cor:kxy}
The following relations hold.
\begin{enumerate}[(i)]
\item For a nonempty index $\bk$, in a neighborhood of $t=0$, we have
\begin{align*}
\sum_{0\leq n}\xi^{\star,\sh}((\bk^{\vee})_{\up},\{1\}^n|x)t^{n+1}&=\chi^{\star}_{\calK}(\bk|x;t)\\
\sum_{0\leq n}\lambda^{\star,\sh}((\bk^{\vee})_{\up},\{1\}^n|x)t^{n+1}&=\lambda^{\star}_{\calK}(\bk|1-x;t)\\
\sum_{0\leq n}\chi^{\star,\sh}((\bk^{\vee})_{\up},\{1\}^n|x)t^{n+1}&=\xi^{\star}_{\calK}(\bk|x;t)\\
\sum_{0\leq n}(-1)^n\xi((\bk^{\vee})^{\star}\circledast (\{1\}^{n+1})|x)t^{n+1}&=\chi^{\star}_{\calK}(\bk|x;t)\\
\sum_{0\leq n}(-1)^n\lambda((\bk^{\vee})^{\star}\circledast (\{1\}^{n+1})|x)t^{n+1}&=\lambda^{\star}_{\calK}(\bk|1-x+t;t)\\
\sum_{0\leq n}(-1)^n\chi((\bk^{\vee})^{\star}\circledast (\{1\}^{n+1})|x)t^{n+1}&=\xi^{\star}_{\calK}(\bk|x-t;t).
\end{align*}

\item Let $\bk=(k_1,\dots,k_r)$ be a nonempty admissible index with entries at most $3$ and with $k_1\leq 2$. For $n\geq 0$, we have
\begin{align*}
\xi^{\star,\sh}(\bk,\{1\}^n|x)=\lambda^{\star,\sh}(\bk,\{1\}^n|x).
\end{align*}
In particular, taking $n=0$ gives, for every such index $\bk$,
\begin{align*}
\xi^{\star}(\bk|x)=\lambda^{\star}(\bk|x).
\end{align*}

\item Let $\bk=(k_1,\dots,k_r)$ be a nonempty admissible index with entries at most $2$ and with $k_1=1$. For $n\geq 0$, we have
\begin{align*}
\xi^{\star,\sh}(\bk,\{1\}^n|x,y)&=\chi^{\star,\sh}(\bk,\{1\}^n|x+y)\\
\xi^{\star,\sh}(\bk,\{1\}^n|x)&=\lambda^{\star,\sh}(\bk,\{1\}^n|x)=\zeta^{\star,\sh}(\bk,\{1\}^n).
\end{align*}
In particular, taking $n=0$ gives, for every such index $\bk$,
\begin{align*}
\xi^{\star}(\bk|x,y)&=\chi^{\star}(\bk|x+y)\\
\xi^{\star}(\bk|x)&=\lambda^{\star}(\bk|x)=\zeta^{\star}(\bk).
\end{align*}

\item For a nonempty index $\bk$ and a nonnegative integer $n$, we have
\begin{align*}
\xi^{\star,\sh}(\bk_{\up},\{1\}^n|x,y)&=\sum_{j=0}^n\frac{(-1)^{n-j}}{j!}\left(\frac{\partial}{\partial y}\right)^j\xi(\bk^{\star}\circledast\{1\}^{n-j+1}|x,y)\\
\xi^{\star,\sh}(\bk_{\up},\{1\}^n|x)&=(-1)^n\xi(\bk^{\star}\circledast\{1\}^{n+1}|x)\\
\lambda^{\star,\sh}(\bk_{\up},\{1\}^n|x)&=\sum_{j=0}^n\frac{(-1)^{n-j}}{j!}\left(\frac{d}{dx}\right)^j\lambda(\bk^{\star}\circledast\{1\}^{n-j+1}|x)\\
\chi^{\star,\sh}(\bk_{\up},\{1\}^n|x)&=\sum_{j=0}^n\frac{(-1)^{n-j}}{j!}\left(\frac{d}{dx}\right)^j\chi(\bk^{\star}\circledast\{1\}^{n-j+1}|x).
\end{align*}
\end{enumerate}
\end{Cor}

\begin{proof}
Part (i) follows by taking limits in Theorem \ref{thm:kxy}. For (ii), apply (i) and note that if $\bk$ has no consecutive entries equal to $1$, then $\lambda_{\calK}^{\star}(\bk|1-x;t)=\chi_{\calK}^{\star}(\bk|x;t)$. Moreover, as $\bk$ runs over the nonempty indices with no consecutive entries equal to $1$, $(\bk^\vee)_{\up}$ runs over precisely the admissible indices whose entries are at most $3$ and whose first entry is at most $2$. For (iii), use (i) and Theorem \ref{thm:kxy}~(i) to see that if $\bk$ has maximal height, then
\begin{align*}
\xi_{\calK}^{\star}(\bk|x,y;t)&=\xi_{\calK}^{\star}(\bk|x+y;t),\quad \lambda_{\calK}^{\star}(\bk|x;t)=\chi_{\calK}^{\star}(\bk|x;t)=\zeta_{\calK}^{\star}(\bk;t)\coloneqq \zeta_{\calK}(\bk^{\star};t).
\end{align*}
As $\bk$ runs over the nonempty indices of maximal height, $(\bk^\vee)_{\up}$ runs over precisely the admissible indices whose entries are at most $2$ and whose first entry is $1$. This proves (iii). For the two-variable function $\xi$, (iv) follows by comparing parts (i) and (ii) of Theorem \ref{thm:kxy}. For the one-variable functions $\xi,\lambda,\chi$, compare the first and second sets of identities in (i).
\end{proof}

Write $\bk\star \bl\coloneqq S^{-1}(S(\bk)*S(\bl))$ for the star harmonic product. Throughout, we extend duality and the arrow operations on indices by linearity to formal $\QQ$-linear combinations of indices. The following theorem is an analogue of Kawashima's relation \cite[Corollary 5.4]{kaw}.
\begin{Thm}[Kawashima-type relations]\label{thm:kawashima}
The following relations hold.
\begin{enumerate}[(i)]
\item For $n\geq 1$, a nonempty index $\bk$ and a nonempty index $\bl$ of maximal height, we have
\begin{align*}
\sum_{\substack{1\leq i,j\\i+j=n}}\xi^{\star,\sh}((\bk^{\vee})_{\up},\{1\}^{i-1}|x,y)\xi^{\star,\sh}((\bl^{\vee})_{\up},\{1\}^{j-1}|x,y)&=\xi^{\star,\sh}(((\bk\star\bl)^{\vee})_{\up},\{1\}^{n-1}|x,y)\\
\sum_{\substack{1\leq i,j\\i+j=n}}\xi^{\star,\sh}((\bk^{\vee})_{\up},\{1\}^{i-1}|x)\xi^{\star,\sh}((\bl^{\vee})_{\up},\{1\}^{j-1}|x)&=\xi^{\star,\sh}(((\bk\star\bl)^{\vee})_{\up},\{1\}^{n-1}|x)\\
\sum_{\substack{1\leq i,j\\i+j=n}}\lambda^{\star,\sh}((\bk^{\vee})_{\up},\{1\}^{i-1}|x)\lambda^{\star,\sh}((\bl^{\vee})_{\up},\{1\}^{j-1}|x)&=\lambda^{\star,\sh}(((\bk\star\bl)^{\vee})_{\up},\{1\}^{n-1}|x)\\
\sum_{\substack{1\leq i,j\\i+j=n}}\xi((\bk^{\vee})^{\star}\circledast \{1\}^i|x,y)\xi((\bl^{\vee})^{\star}\circledast \{1\}^j|x,y)&=-\xi(((\bk\star\bl)^{\vee})^{\star}\circledast \{1\}^n|x,y)\\
\sum_{\substack{1\leq i,j\\i+j=n}}\xi((\bk^{\vee})^{\star}\circledast \{1\}^i|x)\xi((\bl^{\vee})^{\star}\circledast \{1\}^j|x)&=-\xi(((\bk\star\bl)^{\vee})^{\star}\circledast \{1\}^n|x)\\
\sum_{\substack{1\leq i,j\\i+j=n}}\lambda((\bk^{\vee})^{\star}\circledast \{1\}^i|x)\lambda((\bl^{\vee})^{\star}\circledast \{1\}^j|x)&=-\lambda(((\bk\star\bl)^{\vee})^{\star}\circledast \{1\}^n|x).
\end{align*}

\item For $n\geq 1$ and nonempty indices $\bk,\bl$, we have
\begin{align*}
\sum_{\substack{1\leq i,j\\i+j=n}}\chi^{\star,\sh}((\bk^{\vee})_{\up},\{1\}^{i-1}|x)\chi^{\star,\sh}((\bl^{\vee})_{\up},\{1\}^{j-1}|x)&=\chi^{\star,\sh}(((\bk\star\bl)^{\vee})_{\up},\{1\}^{n-1}|x)\\
\sum_{\substack{1\leq i,j\\i+j=n}}\chi((\bk^{\vee})^{\star}\circledast \{1\}^i|x)\chi((\bl^{\vee})^{\star}\circledast \{1\}^j|x)&=-\chi(((\bk\star\bl)^{\vee})^{\star}\circledast \{1\}^n|x).
\end{align*}

\end{enumerate}
\end{Thm}

\begin{proof}
For a nonempty index $\bk$ and a nonempty index $\bl$ of maximal height, Theorem \ref{thm:kxy} and Proposition \ref{prop:harmonic}~(ii) give
\begin{align*}
&\sum_{1\leq i}\xi^{\star,\sh}((\bk^{\vee})_{\up},\{1\}^{i-1}|x,y)t^{i}\sum_{1\leq j}\xi^{\star,\sh}((\bl^{\vee})_{\up},\{1\}^{j-1}|x,y)t^{j}\\
&=\sum_{1\leq i}\xi^{\star,\sh}(((\bk\star \bl)^{\vee})_{\up},\{1\}^{i-1}|x,y)t^{i}\\
&\sum_{1\leq i}(-1)^{i-1}\xi((\bk^{\vee})^{\star}\circledast(\{1\}^{i})|x,y)t^{i}\sum_{1\leq j}(-1)^{j-1}\xi((\bl^{\vee})^{\star}\circledast(\{1\}^{j})|x,y)t^{j}\\
&=\sum_{1\leq i}(-1)^{i-1}\xi(((\bk\star \bl)^{\vee})^{\star}\circledast(\{1\}^{i})|x,y)t^{i}.
\end{align*}
Comparing the coefficients of $t^n$ gives the first identity of (i). The remaining identities of (i) follow by taking limits using Proposition \ref{prop:limit}. Part (ii) follows similarly from Corollary \ref{cor:kxy} and Proposition \ref{prop:harmonic}~(iv).
\end{proof}

\begingroup
\rightskip=0pt plus 1em
We use the Hoffman algebra formulation in $\mathfrak{H}\coloneqq \QQ\langle X,Y\rangle$, identifying the index $\bk$ with $YX^{k_1-1}\cdots YX^{k_r-1}$, as in Hoffman's work \cite{ho1}. Let $\mathfrak{F}$ be the space spanned by the indices of maximal height, and use $\phi(X)\coloneqq Y+X, \phi(Y)\coloneqq -Y$ to define the isomorphism $\phi:\mathfrak{H}\to \mathfrak{H}$. We can now rewrite Theorem \ref{thm:kawashima} in the case $n=1$ as follows. This generalizes the family known as the linear part of Kawashima's relation \cite[Corollary 5.5]{kaw}. For this reformulation see also Tanaka's exposition \cite{t2}.\par\endgroup
\begin{Cor}\label{cor:kawashima}
For $v,w\in Y\mathfrak{H}$, we have
\begin{align*}
\xi(\phi(v*w)X|x,y)&=0,\qquad  w\in\mathfrak{F}\\
\xi(\phi(v*w)X|x)&=0,\qquad  w\in\mathfrak{F}\\
\lambda(\phi(v*w)X|x)&=0,\qquad w\in\mathfrak{F}\\
\chi(\phi(v*w)X|x)&=0.
\end{align*}

\end{Cor}

\subsection{Duality}\label{subsec:duality}
Write an admissible index $\bk$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1),\qquad 0\leq s, 1\leq a_1,\dots,a_s,b_1,\dots,b_s.
\]
Its dual index $\bk^{\dagger}$ is defined by
\[
\bk^\dagger=(\{1\}^{b_s-1},a_s+1,\dots,\{1\}^{b_1-1},a_1+1).
\]
The following theorem generalizes duality for multiple zeta values.
\begin{Thm}[Duality]\label{thm:duality}
For an admissible index $\bk$, we have
\begin{align*}
\xi(\bk|x,y)&=\xi(\bk^{\dagger}|y,x)\\
\xi(\bk|x)&=\lambda(\bk^{\dagger}|x)\\
\chi(\bk|x)&=\chi(\bk^{\dagger}|x).
\end{align*}

\end{Thm}

\begin{proof}
By Proposition \ref{prop:limit}, the remaining identities follow from the first by taking limits. To prove the first identity, let $\bk=(k_1,\dots,k_r)$ be a nonempty index and write
\begin{align*}
\xi_{\calK}(\bk|x,y;t)=\zeta_{\calK}(S_{x,x+y}(z_{k_1,x,y}^{\calK}\cdots z_{k_r,x,y}^{\calK});t).
\end{align*}
On the right, $\zeta_{\calK}$ is a homomorphism for the harmonic product, so the antipode relation gives
\begin{align*}
\sum_{i=0}^r\zeta_{\calK}(S_{x,x+y}(z_{k_1,x,y}^{\calK}\cdots z_{k_i,x,y}^{\calK});t)\zeta_{\calK}((S\circ(-1)^{\dep}\circ S_{x,x+y})(z_{k_r,x,y}^{\calK}\cdots z_{k_{i+1},x,y}^{\calK});t)&=0.
\end{align*}
If $w$ has no constant term, the antipode relation shows that the constant term of $\zeta_{\calK}(w;t)$ in $t$ equals $0$. Compare the coefficients of $t$ in the preceding identity, writing $\zeta_{\calK,1}(w), \xi_{\calK,1}(\bk|x,y)$ for the respective coefficients of $t$ in $\zeta_{\calK}(w;t),\xi_{\calK}(\bk|x,y;t)$. Only the first and last terms contribute, giving
\begin{align*}
\zeta_{\calK,1}(S_{x,x+y}(z_{k_1,x,y}^{\calK}\cdots z_{k_r,x,y}^{\calK}))+\zeta_{\calK,1}((S\circ(-1)^{\dep}\circ S_{x,x+y})(z_{k_r,x,y}^{\calK}\cdots z_{k_1,x,y}^{\calK}))&=0.
\end{align*}
The first term is $\xi_{\calK,1}(\bk|x,y)$. To evaluate the second, write
\begin{align*}
\zeta_{\calK}((S\circ(-1)^{\dep}\circ S_{x,x+y})(z_{k_r,x,y}^{\calK}\cdots z_{k_1,x,y}^{\calK});t)&=(-1)^r\zeta_{\calK}(S_{0,y}(z_{k_r,x,y}^{\calK}\cdots z_{k_1,x,y}^{\calK});t)\\
&=(-1)^r\xi_{\calK}^{\star}(\overleftarrow{\bk}|y,x;t).
\end{align*}
Hence
\begin{align*}
\xi_{\calK,1}(\bk|x,y)=(-1)^{r-1}\xi_{\calK,1}^{\star}(\overleftarrow{\bk}|y,x).
\end{align*}
Equivalently,
\begin{align*}
\xi_{\calK,1}^{\star}(\bk|x,y)=(-1)^{r-1}\xi_{\calK,1}^{\star}(\overleftarrow{\bk}^{-\star}|y,x),
\end{align*}
where $\bk^{-\star}\coloneqq S^{-1}(\bk)$. Comparing the coefficients of $t$ in Theorem \ref{thm:kxy} now gives, for a nonempty index $\bk$,
\begin{align*}
\xi^{\star}((\bk^{\vee})_{\up}|x,y)=(-1)^{r-1}\xi^{\star}(((\overleftarrow{\bk}^{-\star})^{\vee})_{\up}|y,x).
\end{align*}
Here we have
\[
(((\bk^{\vee})_{\up})^{\star})^{\dagger}=(-1)^{r-1}(((\overleftarrow{\bk}^{-\star})^{\vee})_{\up})^{\star}.
\]
Indeed, in the Hoffman algebra $\QQ\langle X,Y\rangle$ we identify $\bk=(k_1,\dots,k_r)$ with $YX^{k_1-1}\cdots YX^{k_r-1}$. Under this identification, $(((\bk^{\vee})_{\up})^{\star})^{\dagger}$ becomes
\begin{align*}
((Y^{k_1}XY^{k_2-1}\cdots XY^{k_r-1}X)^{\star})^{\dagger}&=(Y(Y+X)^{k_1-1}X(Y+X)^{k_2-1}\cdots X(Y+X)^{k_r-1}X)^{\dagger}\\
&=Y(Y+X)^{k_r-1}Y(Y+X)^{k_{r-1}-1}\cdots Y(Y+X)^{k_1-1}X
\end{align*}
and $(-1)^{r-1}(((\overleftarrow{\bk}^{-\star})^{\vee})_{\up})^{\star}$ becomes
\begin{align*}
&(-1)^{r-1}(((YX^{k_r-1}(Y-X)X^{k_{r-1}-1}\cdots (Y-X)X^{k_1-1})^{\vee})_{\up})^{\star}\\
&=(Y^{k_r}(Y-X)Y^{k_{r-1}-1}\cdots (Y-X)Y^{k_1-1}X)^{\star}\\
&=Y(Y+X)^{k_r-1}Y(Y+X)^{k_{r-1}-1}\cdots Y(Y+X)^{k_1-1}X.
\end{align*}
As $\bk$ ranges over nonempty indices, the elements $((\bk^{\vee})_{\up})^{\star}$ span the space generated by the nonempty admissible indices. The empty case is immediate.
\end{proof}

\subsection{Derivation relations}\label{subsec:derivation}
For multiple zeta values, Tanaka \cite{t1} explains how the derivation relations follow from the linear part of Kawashima's relation. Since $\xi(\bk|x,y)$ does not satisfy this linear part in full generality, we derive the relations from the Kaneko--Xu--Yamamoto-type identity in Theorem \ref{thm:kxy}.

For $n\geq 1$, define the derivation $\partial_n$ on $\mathfrak{H}$ by prescribing its values on the generators $X,Y$ as
\[
\partial_n(X)\coloneqq Y(Y+X)^{n-1}X,\quad \partial_n(Y)\coloneqq-Y(Y+X)^{n-1}X.
\]
This derivation $\partial_n$ was introduced by Ihara, Kaneko and Zagier \cite[\S 6]{ikz}. We first need a lemma.

\begin{Lem}\label{lem:phi}
For $n\geq 1, w\in Y\mathfrak{H}$, we have
\begin{align*}
\partial_n(wX)=-\phi(\phi(w)*YX^{n-1})X.
\end{align*}

\end{Lem}

\begin{proof}
Since $\phi\circ\phi$ is the identity on $Y\mathfrak{H}$, it suffices to prove, for $w=YX^{k_1-1}\cdots YX^{k_r-1}\in Y\mathfrak{H}$, that
\begin{align*}
\partial_n(\phi(w)X)&=-\phi(w*YX^{n-1})X.
\end{align*}
This follows directly from the derivation property of $\partial_n$ and the identity
\begin{align*}
\partial_n(X)&=-\phi(YX^{n-1})X\\
\partial_n(\phi(YX^{k-1}))&=-\phi(YX^{n+k-1})-\phi(YX^{n-1}YX^{k-1}).
\end{align*}

\end{proof}

\begin{Lem}\label{lem:harmonic_y}
For $w\in Y\mathfrak{H}$, we have
\begin{align*}
\xi_{\calK}(w*Y|x,y;t)=\xi_{\calK}(w|x,y;t)\xi_{\calK}(Y|x,y;t)+\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)\xi_{\calK}(w|x,y;t).
\end{align*}

\end{Lem}

\begin{proof}
Use the notation of the proof of Proposition \ref{prop:harmonic}. Specializing $x_1,x_2,x_3,x_4$ to $0,x+y,y,x$ in the definition of $\widetilde{\circ}$ gives
\begin{align*}
z_{k,x,y}^{\calK}\widetilde{\circ}z_{1,x,y}^{\calK}=z_{k+1,x,y}^{\calK}-\delta_{k,1}(z_{2,x}-z_{2,y}).
\end{align*}
On the other hand, $\frac{\partial}{\partial x}-\frac{\partial}{\partial y}$ acts naturally on words as the derivation determined by
\begin{align*}
z_{k,x,y}^{\calK}\mapsto \delta_{k,1}(z_{2,x}-z_{2,y}).
\end{align*}
Hence
\begin{align*}
\xi_{\calK}(w|x,y;t)\xi_{\calK}(Y|x,y;t)=\xi_{\calK}(w*Y|x,y;t)-\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)\xi_{\calK}(w|x,y;t),
\end{align*}
which gives the required identity.
\end{proof}

The following theorem generalizes the derivation relations of Ihara, Kaneko and Zagier \cite[Corollary 6]{ikz}.
\begin{Thm}[Derivation relations]\label{thm:derivation}
Let $w\in Y\mathfrak{H}X$. For every integer $n\geq 1$, we have
\begin{align*}
\xi(\partial_n(w)|x,y)&=\delta_{n,1}\left(\frac{\partial}{\partial y}-\frac{\partial}{\partial x}\right)\xi(w|x,y)\\
\xi(\partial_n(w)|x)&=-\delta_{n,1}\frac d{dx}\xi(w|x)\\
\lambda(\partial_n(w)|x)&=\delta_{n,1}\frac d{dx}\lambda(w|x)\\
\chi(\partial_n(w)|x)&=0.
\end{align*}

\end{Thm}

\begin{proof}
Using Lemma \ref{lem:phi}, we obtain the desired identity for $n\geq 2$ from Corollary \ref{cor:kawashima}. Now suppose $w\in Y\mathfrak{H}$. For $n=1$, Theorem \ref{thm:kxy} gives
\begin{align*}
\xi(\partial_1(wX)|x,y)&=\xi_{\calK,1}(\phi(w)*Y|x,y).
\end{align*}
Using Lemma \ref{lem:harmonic_y}, we can rewrite this as
\begin{align*}
\xi_{\calK,1}(\phi(w)*Y|x,y)&=\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)\xi_{\calK,1}(\phi(w)|x,y).
\end{align*}
Applying Theorem \ref{thm:kxy} to the last expression gives the desired identity. Here we used the fact that $\xi_{\calK}$ vanishes at $t=0$ on nonempty words, so the coefficient of $t$ in the product vanishes.
\end{proof}

This theorem shows that the family of two-variable functions $\xi$ is closed under the operator $\frac{\partial}{\partial y}-\frac{\partial}{\partial x}$. In particular, the family of one-variable functions $\xi,\lambda$ is closed under differentiation with respect to $x$. This property fails for $\chi$. Indeed,
\[
\frac d{dx}\chi(2|x)=2\chi(3|x)-2\zeta(3),
\]
and duality gives $\chi(1,2|x)=\chi(3|x)$. The right-hand side therefore cannot be expressed in terms of $\chi$ of weight $3$.

Working with formal power series in $u$, define the map $\Delta_u:\mathfrak{H}\to \mathfrak{H}[[u]]$ by
\begin{align*}
\Delta_u\coloneqq \exp\left(\sum_{0<n}\frac{\partial_n}{n}(-u)^n\right).
\end{align*}
By Ihara, Kaneko and Zagier \cite[Corollary 3]{ikz}, the values of the map on the generators $X,Y$ of $\Delta_u$ are
\begin{align*}
\Delta_u(X)&=\frac 1{1+Yu}X,\quad \Delta_u(Y)=\frac{Y}{1+Yu}(1+(X+Y)u)
\end{align*}
and those of its inverse are
\begin{align*}
\Delta_u^{-1}(X)&=(1+(X+Y)u)\frac{X}{1+Xu},\quad \Delta_u^{-1}(Y)=Y\frac 1{1+Xu}.
\end{align*}

The following theorem generalizes the derivation relations of Ihara, Kaneko and Zagier \cite[Corollary 6]{ikz}.
\begin{Thm}[Derivation relations]\label{thm:delta_derivation}
Let $w\in Y\mathfrak{H}X$. As a formal power series in $u$, we have
\begin{align*}
\xi(\Delta_u(w)|x,y)&=\xi(w|x+u,y-u).
\end{align*}
In particular,
\begin{align*}
\xi(\Delta_u(w)|x)&=\xi(w|x+u)\\
\lambda(\Delta_u(w)|x)&=\lambda(w|x-u)\\
\chi(\Delta_u(w)|x)&=\chi(w|x).
\end{align*}

\end{Thm}

\begin{proof}
By Theorem \ref{thm:derivation}, for $w\in Y\mathfrak{H}X$ we have
\begin{align*}
\xi(\Delta_u(w)|x,y)&=\xi\left(\exp\left(\sum_{0<n}\frac{\partial_n}{n}(-u)^n\right)(w)\bigg|x,y\right)\\
&=\exp\left(u\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)\right)\xi(w|x,y)\\
&=\xi(w|x+u,y-u),
\end{align*}
as claimed.
\end{proof}
Define the set of admissible indices of weight $k$ and depth $r$ by
\[
I_0(k,r)\coloneqq \{(k_1,\dots,k_r); k_1+\cdots+k_r=k,\quad k_r\geq 2\}
\]
and the set of admissible indices of weight $k$, depth $r$ and height $s$ by
\[
I_0(k,r,s)\coloneqq \{(k_1,\dots,k_r)\in I_0(k,r); \#\{1\leq i\leq r;k_i\geq 2\}=s\}.
\]
The following theorem generalizes the Ohno--Zagier relation for multiple zeta values \cite[Theorem 1]{oza}.

\begin{Thm}[Ohno--Zagier-type relation]\label{thm:ohno-zagier}
Let $\alpha+\beta=u+v, \alpha\beta=w$. As formal power series in $u,v,w$, we have
\begin{align*}
&\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\frac 1{uv-w}\bigg(1-\frac{\Gamma(1-u)\Gamma(1-v)\Gamma(x-\alpha+u)\Gamma(x-\beta+u)}{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x)\Gamma(x+u-v)}\\
&\qquad\qquad\qquad\cdot \frac{\Gamma(y-\alpha+v)\Gamma(y-\beta+v)\Gamma(x+y+u)\Gamma(x+y+v)}{\Gamma(y)\Gamma(y+v-u)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)}\bigg)\\
&\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\frac 1{uv-w}\left(1-\frac{\Gamma(1-u)\Gamma(1-v)\Gamma(x-\alpha+u)\Gamma(x-\beta+u)}{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x)\Gamma(x+u-v)}\right)\\
&\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\lambda(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\frac 1{uv-w}\left(1-\frac{\Gamma(1-u)\Gamma(1-v)\Gamma(x-\alpha+v)\Gamma(x-\beta+v)}{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x)\Gamma(x+v-u)}\right)\\
&\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\chi(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}=\frac 1{uv-w}\left(1-\frac{\Gamma(1-u)\Gamma(1-v)\Gamma(x+u)\Gamma(x+v)}{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x+\alpha)\Gamma(x+\beta)}\right).
\end{align*}

\end{Thm}

\begin{proof}
The remaining identities follow from the first by taking limits. To prove the first, rewrite the left-hand side as
\begin{align*}
&\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\sum_{0<s}\left(\sum_{\substack{0\leq a_1,\dots,a_s\\0\leq b_1,\dots,b_s}}\xi(Y^{a_1+1}X^{b_1+1}\cdots Y^{a_s+1}X^{b_s+1}|x,y)u^{b_1+\cdots+b_s}v^{a_1+\cdots+a_s}\right)w^{s-1}\\
&=\sum_{0<s}\xi\left(\left(\frac{Y}{1-Yv}\frac{X}{1-Xu}\right)^s\bigg|x,y\right)w^{s-1}.
\end{align*}
Here
\begin{align*}
\frac{Y}{1-Yv}\frac{X}{1-Xu}=\Delta_{-v}\left(YX\frac 1{(1-Xu)(1-Xv)+YXuv}\right),
\end{align*}
so Theorem \ref{thm:delta_derivation} gives
\begin{align*}
\xi\left(\left(\frac{Y}{1-Yv}\frac{X}{1-Xu}\right)^s\bigg|x,y\right)&=\xi\left(\left(YX\frac 1{(1-Xu)(1-Xv)+YXuv}\right)^s\bigg|x-v,y+v\right).
\end{align*}
Substituting this expression gives
\begin{align*}
&\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\sum_{0<s}\xi\left(\left(YX\frac 1{(1-Xu)(1-Xv)+YXuv}\right)^s\bigg|x-v,y+v\right)w^{s-1}\\
&=\xi\left(YX\frac 1{(1-Xu)(1-Xv)+YXuv}\frac 1{1-YX\frac 1{(1-Xu)(1-Xv)+YXuv}w}\bigg|x-v,y+v\right)\\
&=\xi\left(YX\frac 1{(1-Xu)(1-Xv)-YX(w-uv)}\bigg|x-v,y+v\right)\\
&=\sum_{0<s}\xi\left(\left(YX\frac 1{(1-Xu)(1-Xv)}\right)^s\bigg|x-v,y+v\right)(w-uv)^{s-1}.
\end{align*}
It follows that
\begin{align*}
&1+(w-uv)\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\sum_{0\leq s}\xi\left(\left(YX\frac 1{(1-Xu)(1-Xv)}\right)^s\bigg|x-v,y+v\right)(w-uv)^s.
\end{align*}
Let $\exp_*$ denote the exponential for the harmonic product. A result of Ihara, Kaneko and Zagier \cite[Corollary 1]{ikz} implies the algebraic identity
\begin{align*}
&\sum_{0\leq s}\left(YX\frac 1{(1-Xu)(1-Xv)}\right)^s (w-uv)^s\\
&=\exp_*\left(\sum_{0<n}\frac{(-1)^{n-1}}{n}(w-uv)^n \left(YX\frac 1{(1-Xu)(1-Xv)}\right)^{\circ n}\right)\\
&=\exp_*\left(\sum_{0<n}\frac{(-1)^{n-1}}{n}(w-uv)^nYX^{2n-1}\frac 1{(1-Xu)^n(1-Xv)^n}\right).
\end{align*}
Combining this with Proposition \ref{prop:harmonic} gives
\begin{align*}
&\sum_{0\leq s}\xi\left(\left(YX\frac 1{(1-Xu)(1-Xv)}\right)^s\bigg|x-v,y+v\right)(w-uv)^s\\
&=\exp\left(\sum_{0<n}\frac{(-1)^{n-1}}{n}(w-uv)^n\xi\left(YX^{2n-1}\frac 1{(1-Xu)^n(1-Xv)^n}\bigg| x-v,y+v\right)\right).
\end{align*}
A calculation from the definitions gives
\begin{align*}
&\xi\left(YX^{2n-1}\frac 1{(1-Xu)^n(1-Xv)^n}\bigg| x-v,y+v\right)\\
&=\sum_{0\leq j,k}\binom{n+j-1}ju^j\binom{n+k-1}kv^k\xi(2n+j+k| x-v,y+v)\\
&=\sum_{0\leq j,k}\binom{n+j-1}ju^j\binom{n+k-1}kv^k\\
&\qquad\cdot\sum_{0\leq l}\left(\frac 1{(l+1)^{2n+j+k}}+\frac{(-1)^{j+k-1}}{(l+x-v)^{2n+j+k}}-\frac 1{(l+y+v)^{2n+j+k}}-\frac{(-1)^{j+k-1}}{(l+x+y)^{2n+j+k}}\right)\\
&=\sum_{0\leq l}\bigg(\frac 1{(l+1-u)^n(l+1-v)^n}-\frac{1}{(l+x+u-v)^n(l+x)^n}\\
&\qquad\qquad-\frac 1{(l+y+v-u)^n(l+y)^n}+\frac{1}{(l+x+y+u)^n(l+x+y+v)^n}\bigg).
\end{align*}
Substituting this expression and simplifying with $\sum_{0<n}\frac{(-1)^{n-1}}{n}t^n=\ln(1+t)$ gives
\begin{align*}
&\sum_{0\leq s}\xi\left(\left(YX\frac 1{(1-Xu)(1-Xv)}\right)^s\bigg|x-v,y+v\right)(w-uv)^s\\
&=\prod_{0\leq l}\frac{\left(1+\frac{w-uv}{(l+1-u)(l+1-v)}\right)\left(1+\frac{w-uv}{(l+x+y+u)(l+x+y+v)}\right)}{\left(1+\frac{w-uv}{(l+x)(l+x+u-v)}\right)\left(1+\frac{w-uv}{(l+y)(l+y+v-u)}\right)}\\
&=\prod_{0\leq l}\frac{(l+1-\alpha)(l+1-\beta)(l+x)(l+x+u-v)}{(l+1-u)(l+1-v)(l+x+u-\alpha)(l+x+u-\beta)}\\
&\qquad\cdot\frac{(l+y)(l+y+v-u)(l+x+y+\alpha)(l+x+y+\beta)}{(l+y+v-\alpha)(l+y+v-\beta)(l+x+y+u)(l+x+y+v)}\\
&=\frac{\Gamma(1-u)\Gamma(1-v)\Gamma(x-\alpha+u)\Gamma(x-\beta+u)\Gamma(y-\alpha+v)\Gamma(y-\beta+v)\Gamma(x+y+u)\Gamma(x+y+v)}{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x)\Gamma(x+u-v)\Gamma(y)\Gamma(y+v-u)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)},
\end{align*}
which proves the desired identity.
\end{proof}

For an admissible index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\zeta(\bk|x)&\coloneqq \sum_{0\leq n_1<\cdots<n_r}\frac 1{(n_1+x)^{k_1}\cdots (n_r+x)^{k_r}}.
\end{align*}
In the expression in the proof of Theorem \ref{thm:ohno-zagier}, take $w\to uv$ to obtain
\begin{align*}
&\sum_{0<k,r}\left(\sum_{\bk\in I_0(k,r)}\xi(\bk|x,y)\right)u^{k-r-1}v^{r-1}\\
&=\sum_{0\leq l}\bigg(\frac 1{(l+1-u)(l+1-v)}-\frac{1}{(l+x+u-v)(l+x)}\\
&\qquad\qquad-\frac 1{(l+y+v-u)(l+y)}+\frac{1}{(l+x+y+u)(l+x+y+v)}\bigg).
\end{align*}
Comparing the coefficients of $u^{k-r-1}v^{r-1}$ gives the following sum formula.
\begin{Cor}[Sum formula]\label{cor:sum_formula}
For $k>r\geq 1$, we have
\begin{align*}
\sum_{\bk\in I_0(k,r)}\xi(\bk|x,y)&=\zeta(k)+(-1)^{k-r}\binom{k-2}{r-1}\zeta(k|x)+(-1)^r\binom{k-2}{r-1}\zeta(k|y)+(-1)^k\zeta(k|x+y)\\
\sum_{\bk\in I_0(k,r)}\xi(\bk|x)&=\zeta(k)+(-1)^{k-r}\binom{k-2}{r-1}\zeta(k|x)\\
\sum_{\bk\in I_0(k,r)}\lambda(\bk|x)&=\zeta(k)+(-1)^r\binom{k-2}{r-1}\zeta(k|x)\\
\sum_{\bk\in I_0(k,r)}\chi(\bk|x)&=\zeta(k)+(-1)^k\zeta(k|x).
\end{align*}

\end{Cor}
These identities generalize the sum formula for multiple zeta values proved by Granville \cite{gr},
\[
\sum_{\bk\in I_0(k,r)}\zeta(\bk)=\zeta(k).
\]

\subsection{The cyclic sum formula}\label{subsec:cyclic}
Tanaka and Wakabayashi \cite{tw} derived the cyclic sum formula from the linear part of Kawashima's relation for multiple zeta values. We use analogous algebraic identities and Theorem \ref{thm:kxy} to prove the cyclic sum formula for $\xi(\bk|x,y)$. Write $\mathfrak{X}_+$ for the positive-degree part of $\mathfrak{X}$. Throughout this subsection, in the notation $\calX$ of the proof of Proposition \ref{prop:harmonic}, choose $(0,x+y,y,x)$ for $(x_1,x_2,x_3,x_4)$ and use the corresponding $\psi_\calX$.
\begin{Lem}\label{lem:algebraic_cyclic}
For an index $\bk=(k_1,\dots,k_r)$ with at least one entry greater than or equal to $2$, we have
\begin{align*}
\sum_{j=1}^rz_{k_{j+1},x,y}^{\calK}\cdots z_{k_r,x,y}^{\calK}z_{k_1,x,y}^{\calK}\cdots z_{k_j,x,y}^{\calK}\equiv (-1)^{r-1}z_{k_1+\cdots+k_r,x,y}^{\calK}\pmod{\mathfrak{X}_+\,\widetilde{*}\,\mathfrak{X}_+}.
\end{align*}
Moreover,
\begin{align*}
\sum_{j=1}^r\psi_\calX(k_{j+1},\dots,k_r,k_1,\dots,k_j)\equiv (-1)^{r-1}\psi_\calX(k_1+\cdots+k_r)\pmod{\mathfrak{X}_+*\mathfrak{X}_+}.
\end{align*}

\end{Lem}

\begin{proof}
Applying the lemma of Tanaka and Wakabayashi \cite{tw} to the quasi-shuffle product $\widetilde{*}$ gives
\begin{align*}
\sum_{j=1}^rz_{k_{j+1},x,y}^{\calK}\cdots z_{k_r,x,y}^{\calK}z_{k_1,x,y}^{\calK}\cdots z_{k_j,x,y}^{\calK}&\equiv (-1)^{r-1}(z_{k_1,x,y}^{\calK}\,\widetilde{\circ}\,\cdots\,\widetilde{\circ}\,z_{k_r,x,y}^{\calK}) \pmod{\mathfrak{X}_+\,\widetilde{*}\,\mathfrak{X}_+}\\
&= (-1)^{r-1}z_{k_1+\cdots+k_r,x,y}^{\calK}\pmod{\mathfrak{X}_+\,\widetilde{*}\,\mathfrak{X}_+}.
\end{align*}
The last equality uses the fact that some $k_i$ is greater than $1$. Applying $S_{x,x+y}$ to the first identity gives the second.
\end{proof}

The following theorem generalizes the cyclic sum formulas for multiple zeta values and multiple zeta-star values proved by Hoffman and Ohno \cite[Theorem 2.3]{ho} and by Ohno and Wakabayashi \cite[Theorem 1]{ow}, respectively.
\begin{Thm}[Cyclic sum formula]\label{thm:cyclic}
For an index $\bk=(k_1,\dots,k_r)$ with at least one entry greater than or equal to $2$, we have
\begin{align*}
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x,y)\\
&=\sum_{i=1}^r\xi(k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i+1|x,y)+(-1)^rk((-1)^k\zeta(k+1|x)-\zeta(k+1|y))\\
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi^{\star}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x,y)=k(\zeta(k+1)+(-1)^{k+1}\zeta(k+1|x+y)),
\end{align*}
where $k\coloneqq \wt(\bk)$.
\end{Thm}

\begin{proof}
By Lemma \ref{lem:algebraic_cyclic},
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\sum_{i=1}^r\xi_{\calK,1}(k_{i+1},\dots,k_r,k_1,\dots,k_i|x,y)&=(-1)^{r-1}\xi_{\calK,1}(k|x,y)=(-1)^{r-1}k(\zeta(k+1)+(-1)^{k+1}\zeta(k+1|x+y)).
\end{align*}
\endgroup
By Theorem \ref{thm:kxy}, this can be written as
\begin{align*}
\sum_{i=1}^r\xi(\phi(k_{i+1},\dots,k_r,k_1,\dots,k_i)X|x,y)&=(-1)^{r}k(\zeta(k+1)+(-1)^{k+1}\zeta(k+1|x+y)).
\end{align*}
For $W,u_1,\dots,u_r\in \{X,Y\}$, define the linear map $C_W:\mathfrak{H}\to \mathfrak{H}$ by
\[
C_W(u_1\cdots u_r)\coloneqq \sum_{\substack{1\leq i\leq r\\u_i=W}}Yu_{i+1}\cdots u_ru_1\cdots u_{i-1}X.
\]
Then, for $w=YX^{k_1-1}\cdots YX^{k_r-1}$, the preceding identity is equivalent to
\begin{align*}
\xi((C_X-C_Y)(\phi(w))|x,y)&=(-1)^{r-1}k(\zeta(k+1)+(-1)^{k+1}\zeta(k+1|x+y)).
\end{align*}
By duality, we have
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\xi((C_X-C_Y)(\phi(Y^k))|x,y)&=(-1)^{k+1}k\xi(\{1\}^{k-1},2|x,y)\\
&=(-1)^{k+1}k\xi(k+1|y,x)\\
&=(-1)^{k+1}k(\zeta(k+1)-\zeta(k+1|x)+(-1)^k\zeta(k+1|y)+(-1)^{k+1}\zeta(k+1|x+y)).
\end{align*}
\endgroup
Combining these identities gives, for $w=YX^{k_1-1}\cdots YX^{k_r-1}$,
\begin{align*}
&\xi((C_X-C_Y)(w)|x,y)\\
&=(-1)^r\xi((C_X-C_Y)(\phi(Y(Y+X)^{k_1-1}\cdots Y(Y+X)^{k_r-1}))|x,y)\\
&=(-1)^r\xi((C_X-C_Y)(\phi(Y(Y+X)^{k_1-1}\cdots Y(Y+X)^{k_r-1}-Y^k))|x,y)\\
&\qquad+(-1)^r\xi((C_X-C_Y)(\phi(Y^k))|x,y)\\
&=\sum_{j=0}^{k-r-1}\binom{k-r}{j}(-1)^{j-1} k(\zeta(k+1)+(-1)^{k+1}\zeta(k+1|x+y))\\
&\qquad+(-1)^{r+k+1}k(\zeta(k+1)-\zeta(k+1|x)+(-1)^k\zeta(k+1|y)+(-1)^{k+1}\zeta(k+1|x+y))\\
&=(-1)^{r+k}k(\zeta(k+1)+(-1)^{k+1}\zeta(k+1|x+y))\\
&\qquad+(-1)^{r+k+1}k(\zeta(k+1)-\zeta(k+1|x)+(-1)^k\zeta(k+1|y)+(-1)^{k+1}\zeta(k+1|x+y))\\
&=(-1)^rk((-1)^k\zeta(k+1|x)-\zeta(k+1|y)).
\end{align*}
Writing out the left-hand side gives the first identity. For the second, define the isomorphism $\sigma:\mathfrak{H}\to \mathfrak{H}$ by $\sigma(X)\coloneqq X,\sigma(Y)\coloneqq Y+X$ and note that $S\circ C_X=(C_X-C_Y)\circ \sigma$. The preceding identity then gives, for $w=YX^{k_1-1}\cdots YX^{k_r-1}$,
\begin{align*}
\xi^{\star}(C_X(w)|x,y)&=\xi((C_X-C_Y)(\sigma(w))|x,y)\\
&=\xi((C_X-C_Y)((Y+X)X^{k_1-1}\cdots (Y+X)X^{k_r-1})|x,y)\\
&=\xi((C_X-C_Y)(\phi(X(Y+X)^{k_1-1}\cdots X(Y+X)^{k_r-1}))|x,y)\\
&=\sum_{j=1}^{k-r}\binom{k-r}{j}(-1)^{j-1}k(\zeta(k+1)+(-1)^{k+1}\zeta(k+1|x+y))\\
&=k(\zeta(k+1)+(-1)^{k+1}\zeta(k+1|x+y)).
\end{align*}
The penultimate equality uses $(C_X-C_Y)(\phi(X^k))=(C_X-C_Y)((Y+X)^k)=0$.
\end{proof}

Taking limits also gives cyclic sum formulas for $\xi(\bk|x),\lambda(\bk|x),\chi(\bk|x)$ and their star versions. We omit the nearly identical expressions. The right-hand side of the cyclic sum formula for $\xi^{\star}$ has the compact form
\begin{align*}
k(\zeta(k+1)+(-1)^{k+1}\zeta(k+1|x+y))=k\chi(k+1|x+y).
\end{align*}
In particular, specializing to $\bk=(\{\{1\}^{k-2},2\}^r)$ gives the following corollary.
\begin{Cor}
For $k\geq 2, r\geq 1$, we have
\[
\xi^{\star}(1,\{\{1\}^{k-2},2\}^r|x,y)=k\chi(kr+1|x+y).
\]
In particular,
\[
\xi^{\star}(1,\{2\}^r|x,y)=2\chi(2r+1|x+y).
\]

\end{Cor}
We conjecture the following generalization of the second identity. It extends the two-one formula for multiple zeta values conjectured by Ohno and Zudilin \cite{ozu} and proved by Zhao \cite{z}.
\begin{Conj}[Two-one formula]\label{conj:two-one}
For an index $\bk=(k_1,\dots,k_r)$, we conjecture that
\begin{align*}
\xi^{\star}(1,\{2\}^{k_1},\dots,1,\{2\}^{k_r}|x,y)=\sum_{\bl\preceq(2k_1+1,\dots,2k_r+1)}2^{\dep(\bl)}\chi(\bl|x+y).
\end{align*}

\end{Conj}

By Corollary \ref{cor:kxy}~(iii), the left-hand side can be written as
\begin{align*}
\xi^{\star}(1,\{2\}^{k_1},\dots,1,\{2\}^{k_r}|x,y)=\chi^{\star}(1,\{2\}^{k_1},\dots,1,\{2\}^{k_r}|x+y).
\end{align*}
Thus the conjecture is equivalent to the following assertion.
For an index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
\chi^{\star}(1,\{2\}^{k_1},\dots,1,\{2\}^{k_r}|x)\overset{\text{?}}=\sum_{\bl\preceq(2k_1+1,\dots,2k_r+1)}2^{\dep(\bl)}\chi(\bl|x).
\end{align*}

On the set of all indices, consider the equivalence relation generated by
\[
(k_1,\dots,k_r)\sim(k_r,k_1,\dots,k_{r-1}).
\]
We call its equivalence classes cyclic classes. Since the relation preserves weight and depth, the common weight and depth of the indices in a class $\alpha$ are called the weight and depth of $\alpha$. For a negative integer $n$, we adopt the summation convention
\[
\sum_{j=0}^n\coloneqq \begin{cases}
0,&n=-1\\
-\sum_{j=n+1}^{-1},&n\leq -2
\end{cases}.
\]
We conjecture the following generalization of Theorem \ref{thm:cyclic}.
\begin{Conj}\label{conj:general_cyclic}
Let $k,r$ be positive integers. Let $\alpha$ be a cyclic class of weight $k$ and depth $r$ with $k\neq r$. Then for an admissible index $\bl=(l_1,\dots,l_s)$,
\begin{align*}
&\sum_{\bk\in\alpha}\left(\xi(\bk_{\up},\bl|x,y)+\sum_{i=0}^{s-1}\sum_{j=0}^{l_{i+1}-2}\xi(l_1,\dots,l_i,j+1,\bk,l_{i+1}-j,l_{i+2},\dots,l_s|x,y)\right)\\
&=\sum_{\bk=(k_1,\dots,k_r)\in\alpha}\sum_{i=1}^s\sum_{j=0}^{k_r-l_i-1}\xi(l_1,\dots,l_{i-1},j+l_i+1,k_1,\dots,k_{r-1},k_r-j,l_{i+1},\dots,l_s|x,y)\\
&\qquad+\sum_{\bk=(k_1,\dots,k_r)\in\alpha}\sum_{i=0}^s\sum_{j=0}^{k_r-2}\xi(l_1,\dots,l_i,j+1,k_1,\dots,k_{r-1},k_r-j,l_{i+1},\dots,l_s|x,y)\\
&\qquad+(-1)^{r-1}\frac{k|\alpha|}r\xi(\bl|x,y)(\xi(k+1|x,y)-\chi(k+1|x+y)).
\end{align*}

\end{Conj}
By Proposition \ref{prop:limit}, taking first $y\to i\infty$ and then $x\to i\infty$ in Conjecture \ref{conj:general_cyclic} gives the sandwiched cyclic sum formula for multiple zeta values of Hirose and Sato \cite[Theorem 1.1 and Remark 1.2]{hs4} in the case $k\ne r$. Indeed, the last term vanishes in this limit, and summing over the $r$ labelled rotations of a representative of $\alpha$ counts each element of $\alpha$ exactly $\frac {r}{|\alpha|}$ times. The case $\bl=\varnothing$ of this conjecture recovers Theorem \ref{thm:cyclic}.

\subsection{Block shuffle identities}\label{subsec:block_shuffle}

Let $\bk=(k_1,\dots,k_r)$ be a nonempty index satisfying $k_1\geq 2$. If $\wt(\bk)$ and $\dep(\bk)$ have opposite parity, there are unique $s\geq 0,a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ such that
\[
YX^{k_1-1}\cdots YX^{k_r-1}=YXY^{a_1-1}XY^{b_1-1}X\cdots Y^{a_s-1}XY^{b_s-1}XY^{a_{s+1}-1}.
\]
In this case, set
\begin{align*}
\block(\bk)\coloneqq (-1)^{a_1+\cdots+a_{s+1}-1}(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1})
\end{align*}
and define $\block(1)\coloneqq 0$. If $\wt(\bk)$ and $\dep(\bk)$ have the same parity, set $\block(\bk)\coloneqq 0$. Our definition differs from the block notation used by Charlton \cite{c}. Define the product $\widetilde{\sh}$ on $\QQ 1_{\mathfrak{H}}\oplus Y\mathfrak{H}$ recursively for words $w,v$ by
\begin{align*}
w\bsh 1_{\mathfrak{H}}&=1_{\mathfrak{H}}\bsh w=w\\
wYX^{k-1}\bsh vYX^{l-1}&=(w\bsh vYX^{l-1})YX^{k-1}+(wYX^{k-1}\bsh v)YX^{l-1}-\begin{cases}
0,&w,v\in\QQ1_{\mathfrak{H}}\\
(w\bsh v)X^{k+l},&\mathrm{otherwise}
\end{cases}.
\end{align*}

We say that an index $\bk=(k_1,\dots,k_r)$ with $k_1,k_r\geq 2$, or the empty index $\varnothing$, is admissible at both ends.

Hirose and Sato \cite[Theorem 10]{hs1} proved the block shuffle identity for multiple zeta values. The following is an analogue.

\begin{Conj}
Let $\bk$ and $\bl$ be nonempty indices admissible at both ends, with all entries of the latter odd. Then
\[
\chi(\block(\bk\bsh \bl)|x)=0.
\]

\end{Conj}

Write the word corresponding to the index $\bk$ as
\[
Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s}Y^{a_{s+1}-1},\qquad s\geq 0, a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1
\]
and define
\[
\mu^{-1}(\bk)\coloneqq \begin{cases}
Y^{a_1-1}XY^{b_1-1}X\cdots Y^{a_s-1}XY^{b_s-1}XY^{a_{s+1}-1},& a_1\geq 2\\
Y^{b_1}XY^{a_2-1}XY^{b_2-1}X\cdots Y^{a_s-1}XY^{b_s-1}XY^{a_{s+1}-1},& a_1=1
\end{cases},
\]
with the following convention when $s=0$:
\[
\mu^{-1}(\{1\}^{a_1-1})\coloneqq(\{1\}^{a_1-1}).
\]
Under the identification of words with indices, this gives a bijection between indices. For an index $\bk$ we define $\mu(\bk)$ by the inverse bijection. We conjecture the following star versions of the block shuffle identity.
\begin{Conj}
The following relations hold.
\begin{enumerate}[(i)] 
\item For an admissible index $\bk$ and an index $\bl$ of maximal height with all entries odd, we have
\begin{align*}
\xi^{\star}(\mu(\bk\bsh\bl)|x,y)=\xi^{\star}(\mu(\bk)|x,y)\xi^{\star}(\mu(\bl)|x,y).
\end{align*}

\item For an admissible index $\bk$ and an admissible index $\bl$ with all entries odd, we have
\begin{align*}
\lambda^{\star}(\mu(\bk\bsh\bl)|x)=\lambda^{\star}(\mu(\bk)|x)\lambda^{\star}(\mu(\bl)|x).
\end{align*}

\end{enumerate}
\end{Conj}

In Section \ref{sec:specialization} we prove the specialization of this conjecture to multiple zeta values as Theorem \ref{thm:star_block_shuffle}.

\subsection{Interpolated Ohno--Zagier-type relations}\label{subsec:t-ohno-zagier}
For an indeterminate $t$ and an index $\bk=(k_1,\dots,k_r)$, define the following two-variable analogues of the interpolated multiple zeta values introduced by Yamamoto \cite{y}:
\begin{align*}
\xi^{+,t}(\bk|x,y)&\coloneqq \sum_{\bl\preceq \bk}t^{\dep(\bk)-\dep(\bl)}\xi^+(\bl|x,y)\\
\xi^{-,t}(\bk|x,y)&\coloneqq \sum_{\bl\preceq \bk}t^{\dep(\bk)-\dep(\bl)}\xi^-(\bl|x,y),\qquad k_1\geq 2\\
\xi^t(\bk|x,y)&\coloneqq \sum_{\bl\preceq \bk}t^{\dep(\bk)-\dep(\bl)}\xi(\bl|x,y),\qquad k_r\geq 2.
\end{align*}
Define the one-variable functions $\xi^t,\lambda^{t},\lambda^{\pm,t},\chi^{t},\chi^{\pm,t}$ and $\zeta^t$ similarly. On indices, define the algebraic interpolation map by
\[
S^t(\bk)\coloneqq\sum_{\bl\preceq \bk}t^{\dep(\bk)-\dep(\bl)}\bl
\]
and extend it $\QQ$-linearly to formal $\QQ$-linear combinations of indices. By definition $S^t\circ(-1)^{\dep}=(-1)^{\dep}\circ S^{-t}, S^t\circ(-1)^{\wt}=(-1)^{\wt}\circ S^t$, so for an admissible index $\bk=(k_1,\dots,k_r)$,
\begin{align*}
\xi^t(\bk|x,y)&=\sum_{i=0}^r(-1)^{r-i}\xi^{+,t}(k_1,\dots,k_i|x,y)\xi^{-,-t}(k_r,\dots,k_{i+1}|x,y)\\
\lambda^t(\bk|x)&=\sum_{i=0}^r(-1)^{r-i}\lambda^{+,t}(k_1,\dots,k_i|x)\lambda^{-,-t}(k_r,\dots,k_{i+1}|x)\\
\chi^t(\bk|x)&=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^{+,t}(k_1,\dots,k_i|x)\chi^{-,t}(k_r,\dots,k_{i+1}|x).
\end{align*}
For a nonnegative integer $r$, define the hypergeometric series by
\begin{align*}
\F{r+1}r{a_1,\dots,a_{r+1}}{b_1,\dots,b_r}{z}&\coloneqq \sum_{0\leq n}\frac{(a_1,\dots,a_{r+1})_n}{n!(b_1,\dots,b_r)_n}z^n,\qquad |z|\leq 1\\
\Hp{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{z}&\coloneqq \sum_{0\leq n}\frac{(a_1,\dots,a_{r})_n}{(b_1,\dots,b_r)_n}z^n,\qquad |z|=1\\
\BH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{z}&\coloneqq \sum_{n\in\ZZ}\frac{(a_1,\dots,a_{r})_n}{(b_1,\dots,b_r)_n}z^n,\qquad |z|=1.
\end{align*}
Here $a_1,\dots,a_{r+1},b_1,\cdots,b_r$ are complex numbers or formal variables for which the expressions above are well defined. Denote by $I(k,r)$ the set of indices of weight $k$ and depth $r$. For nonnegative integers $k,r,s$, set
\begin{align*}
I(k,r,s)&\coloneqq \{(k_1,\dots,k_r)\in I(k,r);\#\{1\leq i\leq r;k_i\geq 2\}=s\}\\
I_1(k,r,s)&\coloneqq \{(k_1,\dots,k_r)\in I(k,r,s);k_1\geq 2\}.
\end{align*}
We take $I(0,0,0)\coloneqq \{\varnothing\}$. Define the Ohno--Zagier-type generating functions by
\begin{align*}
\Phi^{+,t}_{\xi}(u,v,w|x,y)&\coloneqq \sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}\xi^{+,t}(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s}\\
\Phi^{+,t}_{\xi,0}(u,v,w|x,y)&\coloneqq \sum_{1\leq k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi^{+,t}(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
\Phi^{-,t}_{\xi,1}(u,v,w|x,y)&\coloneqq \sum_{1\leq k,r,s}\left(\sum_{\bk\in I_1(k,r,s)}\xi^{-,t}(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
\Phi^{t}_{\xi,0}(u,v,w|x,y)&\coloneqq \sum_{1\leq k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi^{t}(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}.
\end{align*}

The following theorem generalizes to two variables the hypergeometric expressions of Li and Qin \cite[Theorem 3.5]{lq} for the Ohno--Zagier-type generating functions of interpolated multiple zeta values.
\begin{Thm}\label{thm:t-ohno-zagier}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad\alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}

\begin{enumerate}[(i)]
\item The following identity holds as a formal power series in $u,v,w$:
\begin{align*}
\Phi^{+,t}_{\xi}(u,v,w|x,y)&=\frac{\Gamma(x+\gamma)\Gamma(x+\delta)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-y)\Gamma(x+y+v)}{\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(1-\gamma)\Gamma(1-\delta)\Gamma(1-y-v)\Gamma(x+y)}.
\end{align*}

\item The following identity holds as a formal power series in $u,v,w$:
\begin{align*}
&\Phi^{+,t}_{\xi,0}(u,v,w|x,y)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\Hp7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,x+y+v,1-y}1-1\right).
\end{align*}

\item The following identity holds as a formal power series in $u,v,w$:
\begin{align*}
&\Phi^{-,-t}_{\xi,1}(u,-v,-w|x,y)\\
&=\frac{(x+\gamma+\delta)\Gamma(x+2y+1)\Gamma(y-\gamma)\Gamma(y-\delta)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(1-v)}{\Gamma(x+2y+v)\Gamma(1+y-\alpha)\Gamma(1+y-\beta)\Gamma(1+x+y+\gamma)\Gamma(1+x+y+\delta)}\\
&\qquad\cdot \F76{x+2y,1+\frac{x+2y}2,y-\gamma,y-\delta,x+y+\alpha,x+y+\beta,1-v}{\frac{x+2y}2,1+x+y+\gamma,1+x+y+\delta,1+y-\alpha,1+y-\beta,x+2y+v}1.
\end{align*}

\item The following identity holds as a formal power series in $u,v,w$:
\begin{align*}
&\Phi^{t}_{\xi,0}(u,v,w|x,y)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\Hp7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,x+y+v,1-y}1-1\right)\\
&\qquad-\frac{\Gamma(x+\gamma)\Gamma(x+\delta)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-y)\Gamma(x+y+v)}{\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(1-\gamma)\Gamma(1-\delta)\Gamma(1-y-v)\Gamma(x+y)}\\
&\qquad\cdot \frac{(x+\gamma+\delta)\Gamma(x+2y+1)\Gamma(y-\gamma)\Gamma(y-\delta)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(1-v)}{\Gamma(x+2y+v)\Gamma(1+y-\alpha)\Gamma(1+y-\beta)\Gamma(1+x+y+\gamma)\Gamma(1+x+y+\delta)}\\
&\qquad\cdot \F76{x+2y,1+\frac{x+2y}2,y-\gamma,y-\delta,x+y+\alpha,x+y+\beta,1-v}{\frac{x+2y}2,1+x+y+\gamma,1+x+y+\delta,1+y-\alpha,1+y-\beta,x+2y+v}1.
\end{align*}

\end{enumerate}
\end{Thm}

\begin{proof}
For the left-hand side of (i), set
\[
c_k\coloneqq \begin{cases}
v,&k=1\\
wu^{k-2},&k\geq 2
\end{cases}.
\]
Then
\begin{align*}
&\Phi_{\xi}^{+,t}(u,v,w|x,y)\\
&=\sum_{0\leq r,1\leq k_1,\dots,k_r}c_{k_1}\cdots c_{k_r}\xi^{+,t}(k_1,\dots,k_r|x,y)\\
&=\sum_{0\leq r,1\leq k_1,\dots,k_r}c_{k_1}\cdots c_{k_r}\sum_{(l_1,\dots,l_s)\preceq (k_1,\dots,k_r)}t^{r-s}\xi^{+}(l_1,\dots,l_s|x,y)\\
&=\sum_{0\leq s, 1\leq l_1,\dots,l_s}\sum_{\bk_1\in I(l_1),\dots,\bk_s\in I(l_s)}c_{\bk_1}\cdots c_{\bk_s}t^{\dep(\bk_1)+\cdots+\dep(\bk_s)-s}\xi^{+}(l_1,\dots,l_s|x,y)\\
&=\sum_{0\leq s}\sum_{\bk_1,\dots,\bk_s\in I_+}c_{\bk_1}\cdots c_{\bk_s}t^{\dep(\bk_1)+\cdots+\dep(\bk_s)-s}\xi^{+}(\wt(\bk_1),\dots,\wt(\bk_s)|x,y).
\end{align*}
Here $I_+$ denotes the set of nonempty indices and $I(k)$ the set of indices of weight $k$. For an index $\bk=(k_1,\dots,k_r)$, we write
\[
c_{\bk}\coloneqq c_{k_1}\cdots c_{k_r}.
\]
For $0\prec^+n\in\ZZ_{x,y}^+$, a calculation gives
\begin{align*}
\sum_{\bk\in I_+}c_{\bk}t^{\dep(\bk)-1}\frac{\epsilon_{\wt(\bk)}^+(n)}{n^{\wt(\bk)}}
&=\sum_{1\leq r}t^{r-1}\sum_{1\leq r,k_1,\dots,k_r}c_{k_1}\cdots c_{k_r}\frac{\epsilon_{k_1+\cdots+k_r}^+(n)}{n^{k_1+\cdots+k_r}}\\
&=\begin{cases}
\displaystyle\sum_{1\leq r}t^{r-1}\left(\frac{v}{n}+\sum_{2\leq k}\frac{wu^{k-2}}{n^k}\right)^r,& n\in\ZZ\\
\displaystyle\sum_{1\leq r}(-t)^{r-1}\left(\frac vn-\sum_{2\leq k}\frac{(-1)^kwu^{k-2}}{n^k}\right)^r,&n\in\ZZ_x\\
\displaystyle-\frac{v}{n},&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}\\
\end{cases}\\
&=\begin{cases}
\displaystyle \frac{vn+w-uv}{n^2-(u+tv)n+t(uv-w)},& n\in\ZZ\\
\displaystyle \frac{vn+uv-w}{n^2+(u+tv)n+t(uv-w)},&n\in\ZZ_x\\
\displaystyle -\frac{v}{n},&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\end{align*}
Denote the resulting piecewise expression by $f(n)$. The same argument as for Lemma \ref{lem:local_sum} then gives
\begin{align*}
\Phi_{\xi}^{+,t}(u,v,w|x,y)&=\sum_{0\leq s}\sum_{\substack{0\prec^+n_1\triangleleft^+\cdots \triangleleft^+n_s\\n_1,\dots,n_s}}f(n_1)\cdots f(n_s)\\
&=\lim_{N\to\infty}\frac{\prod_{\substack{0\prec^+n\prec^+N\\n\in\ZZ}}\left(1+\frac{vn+w-uv}{n^2-(u+tv)n+t(uv-w)}\right)\prod_{\substack{0\prec^+ m\prec^+N\\m\in\ZZ_{-y}}}\left(1-\frac{v}{m}\right)}{\prod_{\substack{0\prec^+ n\prec^+N\\n\in\ZZ_x}}\left(1-\frac{vn+uv-w}{n^2+(u+tv)n+t(uv-w)}\right)\prod_{\substack{0\prec^+ m\prec^+N\\m\in\ZZ_{x+y}}}\left(1+\frac{v}{m}\right)}\\
&=\lim_{N\to\infty}\frac{\prod_{\substack{0\prec^+n\prec^+N\\n\in\ZZ}}\frac{(n-\gamma)(n-\delta)}{(n-\alpha)(n-\beta)}\prod_{\substack{0\prec^+ m\prec^+N\\m\in\ZZ_{-y}}}\frac{m-v}m}{\prod_{\substack{0\prec^+ n\prec^+N\\n\in\ZZ_x}}\frac{(n+\gamma)(n+\delta)}{(n+\alpha)(n+\beta)}\prod_{\substack{0\prec^+ m\prec^+N\\m\in\ZZ_{x+y}}}\frac{m+v}m}\\
&=\lim_{N\to\infty}\frac{(1-\gamma,1-\delta)_{N-1}(x+\alpha,x+\beta,1-y-v,x+y)_N}{(1-\alpha,1-\beta)_{N-1}(x+\gamma,x+\delta,1-y,x+y+v)_N}\\
&=\frac{\Gamma(x+\gamma)\Gamma(x+\delta)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-y)\Gamma(x+y+v)}{\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(1-\gamma)\Gamma(1-\delta)\Gamma(1-y-v)\Gamma(x+y)},
\end{align*}
proving the desired identity. For (ii), denote the set of nonempty admissible indices by $I_{+,0}$. As in the proof of (i),

\begin{align*}
\Phi_{\xi,0}^{+,t}(u,v,w|x,y)&=\frac 1w\sum_{1\leq s}\sum_{\bk_1,\dots,\bk_{s-1}\in I_+,\bk_s\in I_{+,0}}c_{\bk_1}\cdots c_{\bk_s}t^{\dep(\bk_1)+\cdots+\dep(\bk_s)-s}\xi^{+}(\wt(\bk_1),\dots,\wt(\bk_s)|x,y).
\end{align*}
For $n\in\ZZ\sqcup \ZZ_x$, we have
\begin{align*}
\frac 1w\sum_{\bk\in I_{+,0}}c_{\bk}t^{\dep(\bk)-1}\frac{\epsilon_{\wt(\bk)}^+(n)}{n^{\wt(\bk)}}
&=\frac 1w\sum_{1\leq r}t^{r-1}\sum_{1\leq r,k_1,\dots,k_{r-1},2\leq k_r}c_{k_1}\cdots c_{k_r}\frac{\epsilon_{k_1+\cdots+k_r}^+(n)}{n^{k_1+\cdots+k_r}}\\
&=\begin{cases}
\displaystyle\sum_{1\leq r}t^{r-1}\left(\frac{v}{n}+\sum_{2\leq k}\frac{wu^{k-2}}{n^k}\right)^{r-1}\sum_{2\leq k}\frac{u^{k-2}}{n^k},& n\in\ZZ\\
\displaystyle-\sum_{1\leq r}(-t)^{r-1}\left(\frac vn-\sum_{2\leq k}\frac{(-1)^kwu^{k-2}}{n^k}\right)^{r-1}\sum_{2\leq k}\frac{(-1)^ku^{k-2}}{n^k},&n\in\ZZ_x\\
\end{cases}\\
&=\begin{cases}
\displaystyle \frac{1}{n^2-(u+tv)n+t(uv-w)},& n\in\ZZ\\
\displaystyle -\frac{1}{n^2+(u+tv)n+t(uv-w)},&n\in\ZZ_x
\end{cases}.
\end{align*}
Using this expression and the function $f$ from the proof of (i), we obtain
\begin{align*}
&\Phi_{\xi,0}^{+,t}(u,v,w|x,y)\\
&=\sum_{1\leq s}\sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots \triangleleft^+ n_{s-1}\triangleleft^+n_s\\n_1,\dots,n_{s-1}\in\ZZ_{x,y}^+, n_s\in\ZZ}}f(n_1)\cdots f(n_{s-1})\frac{1}{n_s^2-(u+tv)n_s+t(uv-w)}\\
&\qquad-\sum_{1\leq s}\sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots \triangleleft^+ n_{s-1}\triangleleft^+n_s\\n_1,\dots,n_{s-1}\in\ZZ_{x,y}^+, n_s\in\ZZ_x}}f(n_1)\cdots f(n_{s-1})\frac{1}{n_s^2+(u+tv)n_s+t(uv-w)}\\
&=\sum_{\substack{0\prec^+ n\\n\in\ZZ}}\frac{\prod_{\substack{0\prec^+j\triangleleft^+n\\j\in\ZZ}}\frac{(j-\gamma)(j-\delta)}{(j-\alpha)(j-\beta)}\prod_{\substack{0\prec^+ k\triangleleft^+n\\k\in\ZZ_{-y}}}\frac{k-v}k}{\prod_{\substack{0\prec^+ j\triangleleft^+n\\j\in\ZZ_x}}\frac{(j+\gamma)(j+\delta)}{(j+\alpha)(j+\beta)}\prod_{\substack{0\prec^+ k\triangleleft^+n\\k\in\ZZ_{x+y}}}\frac{k+v}k}\frac{1}{(n-\alpha)(n-\beta)}\\
&\qquad-\sum_{\substack{0\prec^+ n\\n\in\ZZ_x}}\frac{\prod_{\substack{0\prec^+j\triangleleft^+n\\j\in\ZZ}}\frac{(j-\gamma)(j-\delta)}{(j-\alpha)(j-\beta)}\prod_{\substack{0\prec^+ k\triangleleft^+n\\k\in\ZZ_{-y}}}\frac{k-v}k}{\prod_{\substack{0\prec^+ j\triangleleft^+n\\j\in\ZZ_x}}\frac{(j+\gamma)(j+\delta)}{(j+\alpha)(j+\beta)}\prod_{\substack{0\prec^+ k\triangleleft^+n\\k\in\ZZ_{x+y}}}\frac{k+v}k}\frac{1}{(n+\alpha)(n+\beta)}\\
&=\sum_{0<n}\frac{(1-\gamma,1-\delta,x+\alpha,x+\beta,1-y-v,x+y)_n}{(1-\alpha,1-\beta,x+\gamma,x+\delta,1-y,x+y+v)_n}\frac 1{(n-\gamma)(n-\delta)}\\
&\qquad-\sum_{0\leq n}\frac{(1-\gamma,1-\delta,x+\alpha,x+\beta,1-y-v,x+y)_n}{(1-\alpha,1-\beta,x+\gamma,x+\delta,1-y,x+y+v)_n}\frac 1{(n+x+\gamma)(n+x+\delta)}\\
&=\sum_{0\leq n}\frac{(1-\gamma,1-\delta,x+\alpha,x+\beta,1-y-v,x+y)_n}{(1-\alpha,1-\beta,x+\gamma,x+\delta,1-y,x+y+v)_n}\left(\frac 1{(n-\gamma)(n-\delta)}-\frac 1{(n+x+\gamma)(n+x+\delta)}\right)-\frac 1{\gamma\delta}.
\end{align*}
Here we have
\begin{align*}
\frac 1{(n-\gamma)(n-\delta)}-\frac 1{(n+x+\gamma)(n+x+\delta)}&=\frac{(2n+x)(x+\gamma+\delta)}{(n-\gamma)(n-\delta)(n+x+\gamma)(n+x+\delta)}.
\end{align*}
Substituting this identity and rewriting the result in terms of ${}_7^{}H_7^+$ proves the assertion. To prove (iii), let $I_{+,1}$ be the set of nonempty indices whose first entry is at least $2$. As in (i),
\begin{align*}
&\Phi^{-,-t}_{\xi,1}(u,-v,-w|x,y)\\
&=\frac 1w\sum_{1\leq s}(-1)^{s-1}\sum_{\bk_1\in I_{+,1},\bk_2,\dots,\bk_s\in I_+}c_{\bk_1}\cdots c_{\bk_s}t^{\dep(\bk_1)+\cdots+\dep(\bk_s)-s}\xi^{-}(\wt(\bk_1),\dots,\wt(\bk_s)|x,y).
\end{align*}
For $n\in\ZZ_{x,y}^-$, the argument of (i) gives
\begin{align*}
\sum_{\bk\in I_+}c_{\bk}t^{\dep(\bk)-1}\frac{\epsilon_{\wt(\bk)}^-(n)}{n^{\wt(\bk)}}&=\begin{cases}
\frac{vn+w-uv}{(n-\alpha)(n-\beta)},&n\in\ZZ_y\\
\frac{vn+uv-w}{(n+\alpha)(n+\beta)},&n\in\ZZ_{x+y}\\
-\frac vn,&n\in\ZZ\sqcup\ZZ_{x+2y}
\end{cases}.
\end{align*}
Denote the right-hand side by $g(n)$. For $n\in\ZZ_y\sqcup\ZZ_{x+y}$, the argument of (ii) gives

\begin{align*}
\frac 1w\sum_{\bk\in I_{+,1}}c_{\bk}t^{\dep(\bk)-1}\frac{\epsilon_{\wt(\bk)}^-(n)}{n^{\wt(\bk)}}&=\begin{cases}
\frac 1{(n-\alpha)(n-\beta)},&n\in\ZZ_y\\
-\frac 1{(n+\alpha)(n+\beta)},&n\in\ZZ_{x+y}
\end{cases}.
\end{align*}
Combining these expressions gives
\begin{align*}
\Phi^{-,-t}_{\xi,1}(u,-v,-w|x,y)
&=\sum_{1\leq s}(-1)^{s-1}\sum_{\substack{0\prec^- n_1\triangleleft^-\dots\triangleleft^-n_s\\n_1\in\ZZ_y,n_2,\dots,n_s\in\ZZ_{x,y}^-}}\frac 1{(n_1-\alpha)(n_1-\beta)}g(n_2)\cdots g(n_s)\\
&\qquad-\sum_{1\leq s}(-1)^{s-1}\sum_{\substack{0\prec^- n_1\triangleleft^-\dots\triangleleft^-n_s\\n_1\in\ZZ_{x+y},n_2,\dots,n_s\in\ZZ_{x,y}^-}}\frac 1{(n_1+\alpha)(n_1+\beta)}g(n_2)\cdots g(n_s)\\
&=\lim_{N\to\infty}\sum_{\substack{0\prec^- n\prec^-N\\n\in\ZZ_y}}\frac 1{(n-\alpha)(n-\beta)}\frac{\prod_{\substack{n\triangleleft^- j\prec^-N\\j\in\ZZ_{x+y}}}\frac{(j+\gamma)(j+\delta)}{(j+\alpha)(j+\beta)}\prod_{\substack{n\triangleleft^- k\prec^-N\\k\in\ZZ_{x+2y}}}\frac{k+v}{k}}{\prod_{\substack{n\triangleleft^- j\prec^-N\\j\in\ZZ_y}}\frac{(j-\gamma)(j-\delta)}{(j-\alpha)(j-\beta)}\prod_{\substack{n\triangleleft^- k\prec^-N\\k\in\ZZ}}\frac{k-v}k}\\
&\qquad-\lim_{N\to\infty}\sum_{\substack{0\prec^- n\prec^-N\\n\in\ZZ_{x+y}}}\frac 1{(n+\alpha)(n+\beta)}\frac{\prod_{\substack{n\triangleleft^- j\prec^-N\\j\in\ZZ_{x+y}}}\frac{(j+\gamma)(j+\delta)}{(j+\alpha)(j+\beta)}\prod_{\substack{n\triangleleft^- k\prec^-N\\k\in\ZZ_{x+2y}}}\frac{k+v}{k}}{\prod_{\substack{n\triangleleft^- j\prec^-N\\j\in\ZZ_{y}}}\frac{(j-\gamma)(j-\delta)}{(j-\alpha)(j-\beta)}\prod_{\substack{n\triangleleft^- k\prec^-N\\k\in\ZZ}}\frac{k-v}k}\\
&=\frac{\Gamma(x+2y)\Gamma(y-\gamma)\Gamma(y-\delta)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(1-v)}{\Gamma(x+2y+v)\Gamma(1+y-\alpha)\Gamma(1+y-\beta)\Gamma(1+x+y+\gamma)\Gamma(1+x+y+\delta)}\\
&\qquad\cdot\sum_{0\leq n}\frac{(y-\gamma,y-\delta)_{n+1}(x+2y,x+y+\alpha,x+y+\beta,1-v)_n}{n!(1+x+y+\gamma,1+x+y+\delta)_{n-1}(1+y-\alpha,1+y-\beta,x+2y+v)_n}\\
&\qquad\cdot\left(\frac 1{(n+y-\gamma)(n+y-\delta)}-\frac 1{(n+x+y+\gamma)(n+x+y+\delta)}\right)\\
&=\frac{(x+\gamma+\delta)\Gamma(x+2y+1)\Gamma(y-\gamma)\Gamma(y-\delta)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(1-v)}{\Gamma(x+2y+v)\Gamma(1+y-\alpha)\Gamma(1+y-\beta)\Gamma(1+x+y+\gamma)\Gamma(1+x+y+\delta)}\\
&\qquad\cdot \F76{x+2y,1+\frac{x+2y}2,y-\gamma,y-\delta,x+y+\alpha,x+y+\beta,1-v}{\frac{x+2y}2,1+x+y+\gamma,1+x+y+\delta,1+y-\alpha,1+y-\beta,x+2y+v}1,
\end{align*}
as required. Part (iv) follows from the identity
\[
\Phi_{\xi,0}^t(u,v,w|x,y)=\Phi_{\xi,0}^{+,t}(u,v,w|x,y)-\Phi_{\xi}^{+,t}(u,v,w|x,y)\Phi_{\xi,1}^{-,-t}(u,-v,-w|x,y)
\]
together with (i), (ii) and (iii).
\end{proof}

In this subsection we write $\gamma_{\mathrm{E}}$ for Euler's constant to distinguish it from the variable $\gamma$. As formal power series in $u,v,w$, set
\begin{align*}
\Phi^{t}_{\xi}(u,v,w|x)&\coloneqq \sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}\xi^{t}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s}\\
\Phi^{+,t}_f(u,v,w|x)&\coloneqq \sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}f^{+,t}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s},\qquad f\in\{\lambda,\chi\}\\
\Phi^{+,t}_{f,0}(u,v,w|x)&\coloneqq \sum_{1\leq k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}f^{+,t}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1},\qquad f\in\{\lambda,\chi\}\\
\Phi^{-,t}_{f,1}(u,v,w|x)&\coloneqq \sum_{1\leq k,r,s}\left(\sum_{\bk\in I_1(k,r,s)}f^{-,t}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1},\qquad f\in\{\lambda,\chi\}\\
\Phi^{t}_{f,0}(u,v,w|x)&\coloneqq \sum_{1\leq k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}f^{t}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1},\qquad f\in\{\xi, \lambda,\chi\}\\
\Phi^{t}_{0}(u,v,w)&\coloneqq \sum_{1\leq k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\zeta^{t}(\bk)\right)u^{k-r-s}v^{r-s}w^{s-1}.
\end{align*}
Taking limits and regularized limits in Theorem \ref{thm:t-ohno-zagier} gives the following result.

\begin{Cor}\label{cor:t-ohno-zagier}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad\alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}

\begin{enumerate}[(i)]
\item The following identities hold as formal power series in $u,v,w$:
\begin{align*}
\Phi^{t}_{\xi}(u,v,w|x)&=e^{-2\gamma_{\mathrm{E}}v}\frac{\Gamma(x+\gamma)\Gamma(x+\delta)\Gamma(1-\alpha)\Gamma(1-\beta)}{\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(1-\gamma)\Gamma(1-\delta)}\\
\Phi^{+,t}_{\lambda}(u,v,w|x)&=\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-x)}{\Gamma(1-\gamma)\Gamma(1-\delta)\Gamma(1-x-v)}\\
\Phi^{+,t}_{\chi}(u,v,w|x)&=\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x+v)}{\Gamma(1-\gamma)\Gamma(1-\delta)\Gamma(x)}.
\end{align*}

\item The following identities hold as formal power series in $u,v,w$:
\begin{align*}
\Phi^{+,t}_{\lambda,0}(u,v,w|x)&=\frac{1-x-v}{(1-x)(1-\alpha)(1-\beta)}\Hp3{1-\gamma,1-\delta,2-x-v}{2-\alpha,2-\beta,2-x}1\\
\Phi^{+,t}_{\chi,0}(u,v,w|x)&=\frac{x}{(x+v)(1-\alpha)(1-\beta)}\Hp3{1-\gamma,1-\delta,1+x}{2-\alpha,2-\beta,1+x+v}1.
\end{align*}

\item The following identities hold as formal power series in $u,v,w$:
\begin{align*}
\Phi^{-,-t}_{\lambda,1}(u,-v,-w|x)&=\frac{\Gamma(x-\gamma)\Gamma(x-\delta)\Gamma(1-v)}{\Gamma(1+x-\alpha)\Gamma(1+x-\beta)}\F32{x-\gamma,x-\delta,1-v}{1+x-\alpha,1+x-\beta}1\\
\Phi^{-,t}_{\chi,1}(u,v,w|x)&=\frac{\Gamma(x-\alpha)\Gamma(x-\beta)\Gamma(1+v)}{\Gamma(1+x-\gamma)\Gamma(1+x-\delta)}\F32{x-\alpha,x-\beta,1+v}{1+x-\gamma,1+x-\delta}1.
\end{align*}

\item The following identities hold as formal power series in $u,v,w$:
\begin{align*}
&\Phi^{t}_{\xi,0}(u,v,w|x)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\Hp5{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta}1-1\right)\\
&\Phi^{t}_{\lambda,0}(u,v,w|x)\\
&=\frac{1-x-v}{(1-x)(1-\alpha)(1-\beta)}\Hp3{1-\gamma,1-\delta,2-x-v}{2-\alpha,2-\beta,2-x}1\\
&\qquad-\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-x)\Gamma(x-\gamma)\Gamma(x-\delta)\Gamma(1-v)}{\Gamma(1-\gamma)\Gamma(1-\delta)\Gamma(1-x-v)\Gamma(1+x-\alpha)\Gamma(1+x-\beta)}\F32{x-\gamma,x-\delta,1-v}{1+x-\alpha,1+x-\beta}1\\
&\Phi^{t}_{\chi,0}(u,v,w|x)\\
&=\frac{x}{(x+v)(1-\alpha)(1-\beta)}\Hp3{1-\gamma,1-\delta,1+x}{2-\alpha,2-\beta,1+x+v}1\\
&\qquad+\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x+v)\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(1-v)}{\Gamma(1-\gamma)\Gamma(1-\delta)\Gamma(x)\Gamma(1+x+\gamma)\Gamma(1+x+\delta)}\F32{x+\alpha,x+\beta,1-v}{1+x+\gamma,1+x+\delta}1.
\end{align*}

\end{enumerate}
\end{Cor}

At $t=1$ we replace the superscript $1$ by $\star$. Thus the functions $\Phi_{\xi}^{+,t}(u,v,w|x,y),\dots,\Phi_{\chi,0}^t(u,v,w|x)$ are denoted by $\Phi_{\xi}^{+,\star}(u,v,w|x,y),\dots,\Phi_{\chi,0}^{\star}(u,v,w|x)$. Taking $t\to 1$ in Theorem \ref{thm:t-ohno-zagier} and Corollary \ref{cor:t-ohno-zagier} gives the following analogues of the hypergeometric formulas of Aoki, Kombu and Ohno \cite[Proposition 3.1]{ako} for the Ohno--Zagier-type generating functions of multiple zeta-star values.
\begin{Cor}\label{cor:aoki-kombu-ohno}
Let $u,v,w$ be indeterminates and let $\alpha,\beta$ satisfy $\alpha+\beta=u+v, \alpha\beta=uv-w$.
\begin{enumerate}[(i)]
\item The following identities hold as formal power series in $u,v,w$:
\begin{align*}
\Phi_{\xi}^{+,\star}(u,v,w|x,y)&=\frac{\Gamma(x)\Gamma(x+u)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-y)\Gamma(x+y+v)}{\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(1-u)\Gamma(1-y-v)\Gamma(x+y)}\\
\Phi_{\xi}^{\star}(u,v,w|x)&=e^{-2\gamma_{\mathrm{E}} v}\frac{\Gamma(x)\Gamma(x+u)\Gamma(1-\alpha)\Gamma(1-\beta)}{\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(1-u)}\\
\Phi_{\lambda}^{+,\star}(u,v,w|x)&=\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-x)}{\Gamma(1-u)\Gamma(1-x-v)}\\
\Phi_{\chi}^{+,\star}(u,v,w|x)&=\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x+v)}{\Gamma(1-u)\Gamma(x)}.
\end{align*}

\item The following identities hold as formal power series in $u,v,w$:
\begin{align*}
\Phi_{\xi,0}^{+,\star}(u,v,w|x,y)&=-\frac 1{x(x+u)}+\frac{(x+2)(x+\alpha)(x+\beta)(1-y-v)(x+y)}{x(x+1)(x+u+1)(1-\alpha)(1-\beta)(1-y)(x+y+v)}\\
&\qquad\cdot \Hp7{\frac{x+4}2,1+x+\alpha,1+x+\beta,1,1-u,2-y-v,1+x+y}{\frac{x+2}2,2-\alpha,2-\beta,x+2,x+u+2,1+x+y+v,2-y}1\\
\Phi_{\lambda,0}^{+,\star}(u,v,w|x)&=\frac{1-x-v}{(1-x)(1-\alpha)(1-\beta)}\Hp3{1,1-u,2-x-v}{2-\alpha,2-\beta,2-x}1\\
\Phi_{\chi,0}^{+,\star}(u,v,w|x)&=\frac{x}{(x+v)(1-\alpha)(1-\beta)}\Hp3{1,1-u,1+x}{2-\alpha,2-\beta,1+x+v}1.
\end{align*}

\item The following identities hold as formal power series in $u,v,w$:
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\Phi_{\xi,1}^{-,-1}(u,-v,-w|x,y)&=\frac{(x+u)\Gamma(x+2y+1)\Gamma(y)\Gamma(y-u)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(1-v)}{\Gamma(x+2y+v)\Gamma(1+y-\alpha)\Gamma(1+y-\beta)\Gamma(1+x+y)\Gamma(1+x+y+u)}\\
&\qquad\cdot\F76{x+2y,1+\frac{x+2y}2,y,y-u,x+y+\alpha,x+y+\beta,1-v}{\frac{x+2y}2,1+x+y,1+x+y+u,1+y-\alpha,1+y-\beta,x+2y+v}1\\
\Phi_{\lambda,1}^{-,-1}(u,-v,-w|x)&=\frac{\Gamma(x)\Gamma(x-u)\Gamma(1-v)}{\Gamma(1+x-\alpha)\Gamma(1+x-\beta)}\F32{x,x-u,1-v}{1+x-\alpha,1+x-\beta}1\\
\Phi_{\chi,1}^{-,\star}(u,v,w|x)&=\frac{\Gamma(x-\alpha)\Gamma(x-\beta)\Gamma(1+v)}{\Gamma(1+x)\Gamma(1+x-u)}\F32{x-\alpha,x-\beta,1+v}{1+x,1+x-u}1.
\end{align*}
\endgroup

\item The following identities hold as formal power series in $u,v,w$:
\begin{align*}
&\Phi_{\xi,0}^{\star}(u,v,w|x,y)\\
&=-\frac 1{x(x+u)}+\frac{(x+2)(x+\alpha)(x+\beta)(1-y-v)(x+y)}{x(x+1)(x+u+1)(1-\alpha)(1-\beta)(1-y)(x+y+v)}\\
&\qquad\cdot \Hp7{\frac{x+4}2,1+x+\alpha,1+x+\beta,1,1-u,2-y-v,1+x+y}{\frac{x+2}2,2-\alpha,2-\beta,x+2,x+u+2,1+x+y+v,2-y}1\\
&\qquad-\frac{\Gamma(x)\Gamma(x+u+1)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-y)\Gamma(x+y+v)}{\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(1-u)\Gamma(1-y-v)\Gamma(x+y)}\\
&\qquad\cdot\frac{\Gamma(x+2y+1)\Gamma(y)\Gamma(y-u)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(1-v)}{\Gamma(x+2y+v)\Gamma(1+y-\alpha)\Gamma(1+y-\beta)\Gamma(1+x+y)\Gamma(1+x+y+u)}\\
&\qquad\cdot\F76{x+2y,1+\frac{x+2y}2,y,y-u,x+y+\alpha,x+y+\beta,1-v}{\frac{x+2y}2,1+x+y,1+x+y+u,1+y-\alpha,1+y-\beta,x+2y+v}1\\
&\Phi_{\xi,0}^{\star}(u,v,w|x)\\
&=-\frac 1{x(x+u)}+\frac{(x+2)(x+\alpha)(x+\beta)}{x(x+1)(x+u+1)(1-\alpha)(1-\beta)}\Hp5{\frac{x+4}2,1+x+\alpha,1+x+\beta,1,1-u}{\frac{x+2}2,2-\alpha,2-\beta,x+2,x+u+2}1\\
&\Phi_{\lambda,0}^{\star}(u,v,w|x)\\
&=\frac{1-x-v}{(1-x)(1-\alpha)(1-\beta)}\Hp3{1,1-u,2-x-v}{2-\alpha,2-\beta,2-x}{1}\\
&\qquad-\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-x)\Gamma(x)\Gamma(x-u)\Gamma(1-v)}{\Gamma(1-u)\Gamma(1-x-v)\Gamma(1+x-\alpha)\Gamma(1+x-\beta)}\F32{x,x-u,1-v}{1+x-\alpha,1+x-\beta}1\\
&\Phi_{\chi,0}^{\star}(u,v,w|x)\\
&=\frac{x}{(x+v)(1-\alpha)(1-\beta)}\Hp3{1,1-u,1+x}{2-\alpha,2-\beta,1+x+v}1\\
&\qquad+\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x+v)\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(1-v)}{\Gamma(1-u)\Gamma(x)\Gamma(1+x)\Gamma(1+x+u)}\F32{x+\alpha,x+\beta,1-v}{1+x,1+x+u}1.
\end{align*}

\end{enumerate}
\end{Cor}

At $t=0$ we omit the superscript $0$. Thus the functions $\Phi_{\xi}^{+,t}(u,v,w|x,y),\dots,\Phi_{\chi,0}^t(u,v,w|x)$ are denoted by $\Phi_{\xi}^{+}(u,v,w|x,y),\dots,\Phi_{\chi,0}(u,v,w|x)$. Taking $t\to 0$ in Theorem \ref{thm:t-ohno-zagier} and Corollary \ref{cor:t-ohno-zagier} and relabeling $(\alpha,\beta,\gamma,\delta)$ as $(0,u,\alpha-v,\beta-v)$ gives the following analogues of the hypergeometric formulas of Ohno and Zagier \cite{oza} for the generating functions of multiple zeta values.

\Needspace{8\baselineskip}
\begin{Cor}\label{cor:ohno-zagier}
\setlength{\jot}{2pt}
Let $u,v,w$ be indeterminates and let $\alpha,\beta$ satisfy $\alpha+\beta=u+v, \alpha\beta=w$.
\begin{enumerate}[(i)]
\item The following identities hold as formal power series in $u,v,w$:
\begin{align*}
\Phi^+_{\xi}(u,v,w|x,y)&=\frac{\Gamma(x+\alpha-v)\Gamma(x+\beta-v)\Gamma(1-u)\Gamma(1-y)\Gamma(x+y+v)}{\Gamma(x)\Gamma(x+u)\Gamma(1+v-\alpha)\Gamma(1+v-\beta)\Gamma(1-y-v)\Gamma(x+y)}\\
\Phi_{\xi}(u,v,w|x)&=e^{-2\gamma_{\mathrm{E}}v}\frac{\Gamma(x+\alpha-v)\Gamma(x+\beta-v)\Gamma(1-u)}{\Gamma(x)\Gamma(x+u)\Gamma(1+v-\alpha)\Gamma(1+v-\beta)}\\
\Phi_{\lambda}^+(u,v,w|x)&=\frac{\Gamma(1-u)\Gamma(1-x)}{\Gamma(1+v-\alpha)\Gamma(1+v-\beta)\Gamma(1-x-v)}\\
\Phi_{\chi}^+(u,v,w|x)&=\frac{\Gamma(1-u)\Gamma(x+v)}{\Gamma(1+v-\alpha)\Gamma(1+v-\beta)\Gamma(x)}.
\end{align*}

\item The following identities hold as formal power series in $u,v,w$:
\begingroup
\thinmuskip=2mu\medmuskip=2.5mu\thickmuskip=3.5mu
\begin{align*}
&\Phi_{\xi,0}^+(u,v,w|x,y)\\
&=\frac 1{uv-w}\left(1-\frac{x(x+u-v)}{(x+\alpha-v)(x+\beta-v)}\F76{x,1+\frac x2,x+u,v-\alpha,v-\beta,1-y-v,x+y}{\frac x2,1-u,1+x+\alpha-v,1+x+\beta-v,x+y+v,1-y}{1}\right)\\
&\Phi_{\lambda,0}^+(u,v,w|x)=\frac 1{uv-w}\left(1-\F32{v-\alpha,v-\beta,1-x-v}{1-u,1-x}1\right)\\
&\Phi_{\chi,0}^+(u,v,w|x)=\frac 1{uv-w}\left(1-\F32{v-\alpha,v-\beta,x}{1-u,x+v}1\right).
\end{align*}
\endgroup

\item The following identities hold as formal power series in $u,v,w$:
\begin{align*}
&\Phi_{\xi,1}^-(u,-v,-w|x,y)\\
&=\frac{(x+u-v)\Gamma(x+2y+1)\Gamma(y+v-\alpha)\Gamma(y+v-\beta)\Gamma(x+y)\Gamma(x+y+u)\Gamma(1-v)}{\Gamma(x+2y+v)\Gamma(1+y)\Gamma(1+y-u)\Gamma(1+x+y+\alpha-v)\Gamma(1+x+y+\beta-v)}\\
&\qquad\cdot\F76{x+2y,1+\frac{x+2y}2,y+v-\alpha,y+v-\beta,x+y,x+y+u,1-v}{\frac{x+2y}2,1+x+y+\alpha-v,1+x+y+\beta-v,1+y,1+y-u,x+2y+v}1\\
&\Phi_{\lambda,1}^-(u,-v,-w|x)=\frac{\Gamma(x+v-\alpha)\Gamma(x+v-\beta)\Gamma(1-v)}{\Gamma(1+x)\Gamma(1+x-u)}\F32{x+v-\alpha,x+v-\beta,1-v}{1+x,1+x-u}1\\
&\Phi_{\chi,1}^-(u,v,w|x)=\frac{\Gamma(x)\Gamma(x-u)\Gamma(1+v)}{\Gamma(1+x+v-\alpha)\Gamma(1+x+v-\beta)}\F32{x,x-u,1+v}{1+x+v-\alpha,1+x+v-\beta}1.
\end{align*}

\item The following identities hold as formal power series in $u,v,w$:
\begingroup
\thinmuskip=2mu\medmuskip=2.5mu\thickmuskip=3.5mu
\begin{align*}
&\Phi_{\xi,0}(u,v,w|x,y)\\
&=\frac 1{uv-w}\left(1-\frac{x(x+u-v)}{(x+\alpha-v)(x+\beta-v)}\F76{x,1+\frac x2,x+u,v-\alpha,v-\beta,1-y-v,x+y}{\frac x2,1-u,1+x+\alpha-v,1+x+\beta-v,x+y+v,1-y}{1}\right)\\
&\qquad-\frac{\Gamma(x+\alpha-v)\Gamma(x+\beta-v)\Gamma(1-u)\Gamma(1-y)\Gamma(x+y+v)}{\Gamma(x)\Gamma(x+u)\Gamma(1+v-\alpha)\Gamma(1+v-\beta)\Gamma(1-y-v)\Gamma(x+y)}\\
&\qquad\cdot\frac{(x+u-v)\Gamma(x+2y+1)\Gamma(y+v-\alpha)\Gamma(y+v-\beta)\Gamma(x+y)\Gamma(x+y+u)\Gamma(1-v)}{\Gamma(x+2y+v)\Gamma(1+y)\Gamma(1+y-u)\Gamma(1+x+y+\alpha-v)\Gamma(1+x+y+\beta-v)}\\
&\qquad\cdot\F76{x+2y,1+\frac{x+2y}2,y+v-\alpha,y+v-\beta,x+y,x+y+u,1-v}{\frac{x+2y}2,1+x+y+\alpha-v,1+x+y+\beta-v,1+y,1+y-u,x+2y+v}1\\
&\Phi_{\xi,0}(u,v,w|x)=\frac 1{uv-w}\left(1-\frac{x(x+u-v)}{(x+\alpha-v)(x+\beta-v)}\F54{x,1+\frac x2,x+u,v-\alpha,v-\beta}{\frac x2,1-u,1+x+\alpha-v,1+x+\beta-v}1\right)\\
&\Phi_{\lambda,0}(u,v,w|x)\\
&=\frac 1{uv-w}\left(1-\F32{v-\alpha,v-\beta,1-x-v}{1-u,1-x}1\right)\\
&\qquad-\frac{\Gamma(1-u)\Gamma(1-x)\Gamma(x+v-\alpha)\Gamma(x+v-\beta)\Gamma(1-v)}{\Gamma(1+v-\alpha)\Gamma(1+v-\beta)\Gamma(1-x-v)\Gamma(1+x)\Gamma(1+x-u)}\F32{x+v-\alpha,x+v-\beta,1-v}{1+x,1+x-u}1\\
&\Phi_{\chi,0}(u,v,w|x)\\
&=\frac 1{uv-w}\left(1-\F32{v-\alpha,v-\beta,x}{1-u,x+v}1\right)\\
&\qquad+\frac{\Gamma(1-u)\Gamma(1-v)\Gamma(x+u)\Gamma(x+v)}{\Gamma(1+v-\alpha)\Gamma(1+v-\beta)\Gamma(1+x+\alpha-v)\Gamma(1+x+\beta-v)}\F32{x,x+u,1-v}{1+x+\alpha-v,1+x+\beta-v}1.
\end{align*}
\endgroup

\end{enumerate}
\end{Cor}

Comparing Theorem \ref{thm:ohno-zagier} with Corollary \ref{cor:ohno-zagier} and relabeling the parameters gives the following four hypergeometric summation formulas.
\begin{Cor}\label{cor:classical_sum}
The following relations hold.
\begin{enumerate}[(i)]
\item If $1+2a=b+c+d+e+f$, then
\begin{align*}
&\F76{a,1+\frac a2,b,c,d,e,f}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f}1\\
&-\frac{\Gamma(1+a-b)\Gamma(1+a-c)\Gamma(1+a-d)\Gamma(1+a-e)\Gamma(1+a-f)}{\Gamma(1+a)\Gamma(1+b-a)\Gamma(1+b-c)\Gamma(1+b-d)\Gamma(1+b-e)\Gamma(1+b-f)}\\
&\qquad\cdot\frac{\Gamma(b+c-a)\Gamma(b+d-a)\Gamma(b+e-a)\Gamma(b+f-a)\Gamma(1+2b-a)}{\Gamma(c)\Gamma(d)\Gamma(e)\Gamma(f)}\\
&\qquad\cdot\F76{2b-a,1+\frac{2b-a}2,b,b+c-a,b+d-a,b+e-a,b+f-a}{\frac{2b-a}2,1+b-a,1+b-c,1+b-d,1+b-e,1+b-f}{1}\\
&=\frac{\Gamma(1+a-c)\Gamma(1+a-d)\Gamma(1+a-e)\Gamma(1+a-f)}{\Gamma(1+a)\Gamma(1+a-c-d)\Gamma(1+a-c-e)\Gamma(1+a-c-f)}\\
&\qquad\cdot\frac{\Gamma(b+c-a)\Gamma(b+d-a)\Gamma(b+e-a)\Gamma(b+f-a)}{\Gamma(1+a-d-e)\Gamma(1+a-d-f)\Gamma(1+a-e-f)\Gamma(b-a)}.
\end{align*}
\item For $\Re(1+a-b-c-d)>0$, we have
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\F54{a,1+\frac a2,b,c,d}{\frac a2,1+a-b,1+a-c,1+a-d}1&=\frac{\Gamma(1+a-b)\Gamma(1+a-c)\Gamma(1+a-d)\Gamma(1+a-b-c-d)}{\Gamma(1+a)\Gamma(1+a-b-c)\Gamma(1+a-b-d)\Gamma(1+a-c-d)}.
\end{align*}
\endgroup
\item If $1+a+b+c=d+e$, then
\begingroup
\thinmuskip=2mu\medmuskip=2.5mu\thickmuskip=3.5mu
\begin{align*}
&\F32{a,b,c}{d,e}1+\frac{\Gamma(d-1)\Gamma(1+a-d)\Gamma(1+b-d)\Gamma(1+c-d)\Gamma(e)}{\Gamma(1-d)\Gamma(a)\Gamma(b)\Gamma(c)\Gamma(1+e-d)}\F32{1+a-d,1+b-d,1+c-d}{2-d,1+e-d}1\\
&=\frac{\Gamma(1+a-d)\Gamma(1+b-d)\Gamma(1+c-d)\Gamma(e)}{\Gamma(1-d)\Gamma(e-a)\Gamma(e-b)\Gamma(e-c)}.
\end{align*}
\endgroup
\item If $1+a+b+c=d+e$, then
\begin{align*}
&\F32{a,b,c}{d,e}1+\frac{\Gamma(d)\Gamma(e)\Gamma(1+a-d)\Gamma(1+a-e)}{\Gamma(b)\Gamma(c)\Gamma(1+a-b)\Gamma(1+a-c)}\F32{a,1+a-d,1+a-e}{1+a-b,1+a-c}1\\
&=\frac{\Gamma(d)\Gamma(e)\Gamma(1+a-d)\Gamma(1+a-e)}{\Gamma(d-b)\Gamma(e-b)\Gamma(d-c)\Gamma(e-c)}.
\end{align*}
\end{enumerate}
\end{Cor}

Part (i) is Bailey's nonterminating extension of Dougall's ${}_7F_6$ summation \cite[\S6.6, Eq. (3)]{ba}. Part (ii) is Dougall's ${}_5F_4$ summation \cite[\S4.4, Eq. (1)]{ba}. Part (iii) is Bailey's nonterminating extension of the Saalschütz summation \cite[Eq. (2.4.4.4)]{sl}. Part (iv) is a limiting case of (i) and appears explicitly in Wei \cite[Theorem 1]{w}.

\subsection{A Li-type theorem}\label{subsec:li}
To obtain the following lemma from \cite[Corollary 6.1]{ma2}, replace $(b,c,d,e,f,g)$ with $(e,f,g,b,c,d)$, set $m=0$, and let $M\to\infty$.
\begin{Lem}[Contiguous relation]\label{lem:contiguous}
Suppose $1+3a=b+c+d+e+f+g$ and put
\[
\Omega(a|b,c,d,e,f,g)\coloneqq a\Hp7{1+\frac a2,b,c,d,e,f,g}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g}1.
\]
Then
\begin{align*}
\Omega(a|b,c,d,e,f,g)&=\frac{(b+c+d-a)(a-b)(a-c)(a-d)}{(b+c-a)(b+d-a)(c+d-a)}\\
&\qquad-\frac{\Gamma(1+a-b)\Gamma(1+a-c)\Gamma(1+a-d)\Gamma(1+a-e)\Gamma(1+a-f)\Gamma(1+a-g)}{(b+c-a)(b+d-a)(c+d-a)\Gamma(b)\Gamma(c)\Gamma(d)\Gamma(e)\Gamma(f)\Gamma(g)}\\
&\qquad+\frac{bcd(1+a-e-f)(1+a-e-g)(1+a-f-g)}{(b+c-a)(b+d-a)(c+d-a)(1+a-e)(1+a-f)(1+a-g)}\\
&\qquad\qquad\cdot\Omega(a+1|b+1,c+1,d+1,e,f,g).
\end{align*}

\end{Lem}

Applying this relation to the expressions in Theorem \ref{thm:t-ohno-zagier} gives the following result.

\begin{Prop}\label{prop:xi_contiguous}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad\alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then
\begin{align*}
&1+(x+y+v+\gamma)(x+y+v+\delta)\Phi_{\xi,0}^t(u,v,w|x+1,y)\\
&=\frac{(x+y+v)(x+y+\alpha)(x+y+\beta)(x+\alpha+\beta)}{(x+y)(x+\alpha)(x+\beta)(x+\gamma+\delta)}(1+(x+\gamma)(x+\delta)\Phi_{\xi,0}^t(u,v,w|x,y))\\
&1+(x+y+v+\gamma)(x+y+v+\delta)\Phi_{\xi,0}^t(u,v,w|x,y+1)\\
&=\frac{(x+y+v)(x+y+\alpha)(x+y+\beta)(y+v)}{(x+y)y(y+v-\alpha)(y+v-\beta)}(1+(y-\gamma)(y-\delta)\Phi_{\xi,0}^t(u,v,w|x,y))\\
&\frac{(x+\alpha)(x+\beta)(x+\gamma+\delta)}{x+\alpha+\beta}\Phi_{\xi,0}^t(u,v,w|x+1)=1+(x+\gamma)(x+\delta)\Phi_{\xi,0}^t(u,v,w|x)\\
&\frac{x(x+v-\alpha)(x+v-\beta)}{x+v}\Phi_{\lambda,0}^t(u,v,w|x+1)=1+(x-\gamma)(x-\delta)\Phi_{\lambda,0}^t(u,v,w|x)\\
&\frac{(x+v)(x+\alpha)(x+\beta)}{x}\Phi_{\chi,0}^t(u,v,w|x)=1+(x+v+\gamma)(x+v+\delta)\Phi_{\chi,0}^t(u,v,w|x+1).
\end{align*}

\end{Prop}

The following is the classical limit of a formula of Rahman and Suslov.
\begin{Lem}[Rahman--Suslov {\cite[(3.19)]{rs}}]\label{lem:rahman-suslov}
If $a+b+c+d+e=f+4$, then
\begin{align*}
&\BH7{1+\alpha,1+\alpha-a,1+\alpha-b,1+\alpha-c,1+\alpha-d,1+\alpha-e,\alpha+f}{\alpha,\alpha+a,\alpha+b,\alpha+c,\alpha+d,\alpha+e,1+\alpha-f}1\\
&=\frac{\Gamma(\alpha+a)\Gamma(\alpha+b)\Gamma(\alpha+c)\Gamma(\alpha+d)\Gamma(\alpha+e)\Gamma(a-\alpha)\Gamma(b-\alpha)\Gamma(c-\alpha)\Gamma(d-\alpha)\Gamma(e-\alpha)}{\Gamma(1+2\alpha)\Gamma(1-2\alpha)\Gamma(\alpha+f)\Gamma(f-\alpha)\Gamma(a+b-1)\Gamma(a+c-1)\Gamma(a+d-1)\Gamma(a+e-1)}\\
&\qquad\cdot\frac{\Gamma(1+f-a)\Gamma(1+f-b)\Gamma(1+f-c)\Gamma(1+f-d)\Gamma(1+f-e)}{\Gamma(b+c-1)\Gamma(b+d-1)\Gamma(b+e-1)\Gamma(c+d-1)\Gamma(c+e-1)\Gamma(d+e-1)}\\
&\qquad+\left(1-\frac{\sin\pi(\alpha+a)\sin\pi(\alpha+b)\sin\pi(\alpha+c)\sin\pi(\alpha+d)\sin\pi(\alpha+e)\sin\pi(f-\alpha)}{\sin\pi(a-\alpha)\sin\pi(b-\alpha)\sin\pi(c-\alpha)\sin\pi(d-\alpha)\sin\pi(e-\alpha)\sin\pi(\alpha+f)}\right)\\
&\qquad\cdot\frac{\Gamma(\alpha+a)\Gamma(\alpha+b)\Gamma(\alpha+c)\Gamma(\alpha+d)\Gamma(\alpha+e)\Gamma(1+\alpha-f)}{2\alpha\Gamma(1+\alpha-a)\Gamma(1+\alpha-b)\Gamma(1+\alpha-c)\Gamma(1+\alpha-d)\Gamma(1+\alpha-e)\Gamma(\alpha+f)}\\
&\qquad\cdot\frac{\Gamma(1+f-a)\Gamma(1+f-b)\Gamma(1+f-c)\Gamma(1+f-d)\Gamma(1+f-e)\Gamma(1+2f)}{\Gamma(a+f)\Gamma(b+f)\Gamma(c+f)\Gamma(d+f)\Gamma(e+f)}\\
&\qquad\cdot\F76{2f,f+1,1+f-a,1+f-b,1+f-c,1+f-d,1+f-e}{f,a+f,b+f,c+f,d+f,e+f}{1}.
\end{align*}

\end{Lem}

These lemmas give the following theorem.
\begin{Thm}\label{thm:t-li}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad\alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then, as formal power series in $u,v,w$,
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\gamma\delta\Phi_{\xi,0}^t(u,v,w|x,y)+\frac{\alpha\beta y(y+v-\alpha)(y+v-\beta)}{(y+v)(y-\gamma)(y-\delta)}\Phi_{\xi,0}^{1-t}(-u,v,-w|1-x,x+y)\\
&=\frac{\Gamma(x+\gamma)\Gamma(x+\delta)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1+\gamma)\Gamma(1+\delta)\Gamma(1-x-\alpha)\Gamma(1-x-\beta)}{\Gamma(x)\Gamma(1-x)\Gamma(x+\gamma+\delta)\Gamma(1+\gamma-\alpha)\Gamma(1+\delta-\alpha)\Gamma(1+\gamma-\beta)\Gamma(1+\delta-\beta)\Gamma(1-x-\alpha-\beta)}\\
&\qquad\cdot\frac{\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(x+y+v)\Gamma(y-\gamma)\Gamma(y-\delta)\Gamma(y+v)\Gamma(1-v)}{\Gamma(x+y)\Gamma(y)\Gamma(y+v-\alpha)\Gamma(y+v-\beta)\Gamma(x+y+v+\gamma)\Gamma(x+y+v+\delta)}-1-\frac{\alpha\beta y}{(y+v)(y-\gamma)(y-\delta)}\\
&\gamma\delta\Phi_{\xi,0}^t(u,v,w|x)+\alpha\beta\Phi_{\xi,0}^{1-t}(-u,v,-w|1-x)\\
&=\frac{\Gamma(1-v)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1+\gamma)\Gamma(1+\delta)\Gamma(x+\gamma)\Gamma(x+\delta)\Gamma(1-x-\alpha)\Gamma(1-x-\beta)}{\Gamma(1+\gamma-\alpha)\Gamma(1+\gamma-\beta)\Gamma(1+\delta-\alpha)\Gamma(1+\delta-\beta)\Gamma(x)\Gamma(1-x)\Gamma(x+\gamma+\delta)\Gamma(1-x-\alpha-\beta)}-1\\
&\gamma\delta\Phi_{\chi,0}^t(u,v,w|x)+\alpha\beta\Phi_{\lambda,0}^{1-t}(-u,v,-w|x)\\
&=\frac{\Gamma(1-v)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1+\gamma)\Gamma(1+\delta)\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(x+v)}{\Gamma(1+\gamma-\alpha)\Gamma(1+\gamma-\beta)\Gamma(1+\delta-\alpha)\Gamma(1+\delta-\beta)\Gamma(x)\Gamma(x+v+\gamma)\Gamma(x+v+\delta)}-1\\
&\gamma\delta\Phi_{0}^t(u,v,w)+\alpha\beta\Phi_{0}^{1-t}(-u,v,-w)=\frac{\Gamma(1-v)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1+\gamma)\Gamma(1+\delta)}{\Gamma(1+\gamma-\alpha)\Gamma(1+\gamma-\beta)\Gamma(1+\delta-\alpha)\Gamma(1+\delta-\beta)}-1.
\end{align*}
\endgroup

\end{Thm}

\begin{proof}
The remaining identities follow from the first by taking limits. To prove the first, apply Theorem \ref{thm:t-ohno-zagier} to each term to obtain
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\gamma\delta\Phi_{\xi,0}^t(u,v,w|x,y)+\frac{\alpha\beta y(y+v-\alpha)(y+v-\beta)}{(y+v)(y-\gamma)(y-\delta)}\Phi_{\xi,0}^{1-t}(-u,v,-w|1-x,x+y)\\
&=\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\Hp7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,x+y+v,1-y}1-1\\
&\qquad-\frac{\Gamma(x+\gamma)\Gamma(x+\delta)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-y)\Gamma(x+y+v)}{\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(-\gamma)\Gamma(-\delta)\Gamma(1-y-v)\Gamma(x+y)}\\
&\qquad\cdot \frac{(x+\gamma+\delta)\Gamma(x+2y+1)\Gamma(y-\gamma)\Gamma(y-\delta)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(1-v)}{\Gamma(x+2y+v)\Gamma(1+y-\alpha)\Gamma(1+y-\beta)\Gamma(1+x+y+\gamma)\Gamma(1+x+y+\delta)}\\
&\qquad\cdot \F76{x+2y,1+\frac{x+2y}2,y-\gamma,y-\delta,x+y+\alpha,x+y+\beta,1-v}{\frac{x+2y}2,1+x+y+\gamma,1+x+y+\delta,1+y-\alpha,1+y-\beta,x+2y+v}1\\
&\qquad+\frac{y(y+v-\alpha)(y+v-\beta)}{(y+v)(y-\gamma)(y-\delta)}\\
&\qquad\cdot\left(\frac{(1-x)(1-x-\alpha-\beta)}{(1-x-\alpha)(1-x-\beta)}\Hp7{1+\frac{1-x}2,1-x-\gamma,1-x-\delta,\alpha,\beta,1-x-y-v,1+y}{\frac{1-x}2,1+\delta,1+\gamma,2-x-\alpha,2-x-\beta,1+y+v,1-x-y}1-1\right)\\
&\qquad-\frac{(y+v-\alpha)(y+v-\beta)\Gamma(1-x-\alpha)\Gamma(1-x-\beta)\Gamma(1+\gamma)\Gamma(1+\delta)\Gamma(1-x-y)\Gamma(y+v)}{\Gamma(1-x-\gamma)\Gamma(1-x-\delta)\Gamma(\alpha)\Gamma(\beta)\Gamma(1-x-y-v)\Gamma(y)}\\
&\qquad\cdot \frac{(1-x-\alpha-\beta)\Gamma(x+2y+2)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(y-\gamma)\Gamma(y-\delta)\Gamma(1-v)}{\Gamma(x+2y+v+1)\Gamma(1+x+y+\gamma)\Gamma(1+x+y+\delta)\Gamma(2+y-\alpha)\Gamma(2+y-\beta)}\\
&\qquad\cdot \F76{x+2y+1,1+\frac{x+2y+1}2,x+y+\alpha,x+y+\beta,1+y-\gamma,1+y-\delta,1-v}{\frac{x+2y+1}2,2+y-\alpha,2+y-\beta,1+x+y+\gamma,1+x+y+\delta,x+2y+v+1}1.
\end{align*}
\endgroup
Here the second term is obtained by replacing $(t,u,w,x,y)$ with $(1-t,-u,-w,1-x,x+y)$ in Theorem \ref{thm:t-ohno-zagier}, under which $(\alpha,\beta,\gamma,\delta)$ becomes $(-\gamma,-\delta,-\alpha,-\beta)$. Substituting $(a,b,c,d,e,f,g)=(-x,-x-\gamma,-x-\delta,y,\alpha,\beta,1-x-y-v)$ into Lemma~\ref{lem:contiguous} gives
\begin{align*}
&\frac{y(y+v-\alpha)(y+v-\beta)}{(y+v)(y-\gamma)(y-\delta)}\frac{(1-x)(1-x-\alpha-\beta)}{(1-x-\alpha)(1-x-\beta)}\\
&\qquad\cdot\Hp7{1+\frac{1-x}2,1-x-\gamma,1-x-\delta,\alpha,\beta,1-x-y-v,1+y}{\frac{1-x}2,1+\delta,1+\gamma,2-x-\alpha,2-x-\beta,1+y+v,1-x-y}1\\
&=-\frac{x+\gamma+\delta}{(x+\gamma)(x+\delta)}\Omega(-x|-x-\gamma,-x-\delta,y,\alpha,\beta,1-x-y-v)\\
&\qquad+\frac{\gamma\delta(x+y)(y-x-\gamma-\delta)}{(x+\gamma)(x+\delta)(y-\gamma)(y-\delta)}\\
&\qquad+\frac{\Gamma(1+\gamma)\Gamma(1+\delta)\Gamma(1-x-y)\Gamma(1-x-\alpha)\Gamma(1-x-\beta)\Gamma(y+v)}{(y-\gamma)(y-\delta)\Gamma(1-x-\gamma)\Gamma(1-x-\delta)\Gamma(y)\Gamma(\alpha)\Gamma(\beta)\Gamma(1-x-y-v)}\\
&=\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\sum_{n=-\infty}^{-1}\frac{(2n+x)(x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y)_n}{x(1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,x+y+v,1-y)_n}\\
&\qquad+\frac{y(y-\gamma-\delta)}{(y-\gamma)(y-\delta)}+\frac{\Gamma(1+\gamma)\Gamma(1+\delta)\Gamma(1-x-y)\Gamma(1-x-\alpha)\Gamma(1-x-\beta)\Gamma(y+v)}{(y-\gamma)(y-\delta)\Gamma(1-x-\gamma)\Gamma(1-x-\delta)\Gamma(y)\Gamma(\alpha)\Gamma(\beta)\Gamma(1-x-y-v)},
\end{align*}
where the second equality follows from
\begin{align*}
&\Omega(-x|-x-\gamma,-x-\delta,y,\alpha,\beta,1-x-y-v)\\
&=-x-x\sum_{n=-\infty}^{-1}\frac{(2n+x)(x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y)_n}{x(1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,x+y+v,1-y)_n}\\
&\frac{(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\left(x+\frac{\gamma\delta(x+y)(y-x-\gamma-\delta)}{(x+\gamma+\delta)(y-\gamma)(y-\delta)}\right)=\frac{y(y-\gamma-\delta)}{(y-\gamma)(y-\delta)}.
\end{align*}
Substituting $(a,b,c,d,e,f,g)=(x+2y,y-\gamma,y-\delta,x+2y,x+y+\alpha,x+y+\beta,1-v)$ into Lemma \ref{lem:contiguous} also gives
\begin{align*}
&\F76{x+2y+1,1+\frac{x+2y+1}2,x+y+\alpha,x+y+\beta,1+y-\gamma,1+y-\delta,1-v}{\frac{x+2y+1}2,2+y-\alpha,2+y-\beta,1+x+y+\gamma,1+x+y+\delta,x+2y+v+1}1\\
&=\frac{\Gamma(1+x+y+\gamma)\Gamma(1+x+y+\delta)}{(1-x-\alpha-\beta)(y+v-\alpha)(y+v-\beta)\Gamma(1+y-\gamma)\Gamma(1+y-\delta)}\\
&\qquad\cdot\frac{\Gamma(2+y-\alpha)\Gamma(2+y-\beta)\Gamma(x+2y+v+1)}{\Gamma(x+2y+2)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(1-v)}\\
&\qquad-\frac{(x+\gamma+\delta)(1+y-\alpha)(1+y-\beta)(x+2y+v)}{(x+2y+1)(1-x-\alpha-\beta)(y+v-\alpha)(y+v-\beta)}\\
&\qquad\cdot\F76{x+2y,1+\frac{x+2y}2,y-\gamma,y-\delta,x+y+\alpha,x+y+\beta,1-v}{\frac{x+2y}2,1+x+y+\gamma,1+x+y+\delta,1+y-\alpha,1+y-\beta,x+2y+v}1.
\end{align*}
Substituting these expressions into the preceding formula and simplifying gives
\begin{align*}
&\gamma\delta\Phi_{\xi,0}^t(u,v,w|x,y)+\frac{\alpha\beta y(y+v-\alpha)(y+v-\beta)}{(y+v)(y-\gamma)(y-\delta)}\Phi_{\xi,0}^{1-t}(-u,v,-w|1-x,x+y)\\
&=\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\BH7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,x+y+v,1-y}1\\
&\qquad-\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\left(1-\frac{\sin\pi\alpha\sin\pi\beta\sin\pi(x+\gamma)\sin\pi(x+\delta)\sin\pi(x+y+v)\sin\pi y}{\sin\pi(x+\alpha)\sin\pi(x+\beta)\sin\pi\gamma\sin\pi\delta\sin\pi(y+v)\sin\pi(x+y)}\right)\\
&\qquad\cdot\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1+x+\gamma)\Gamma(1+x+\delta)\Gamma(1-y)\Gamma(x+y+v)}{x\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(-\gamma)\Gamma(-\delta)\Gamma(1-y-v)\Gamma(x+y)}\\
&\qquad\cdot\frac{\Gamma(x+2y+1)\Gamma(y-\gamma)\Gamma(y-\delta)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(1-v)}{\Gamma(x+2y+v)\Gamma(1+y-\alpha)\Gamma(1+y-\beta)\Gamma(1+x+y+\gamma)\Gamma(1+x+y+\delta)}\\
&\qquad\cdot\F76{x+2y,1+\frac{x+2y}2,y-\gamma,y-\delta,x+y+\alpha,x+y+\beta,1-v}{\frac{x+2y}2,1+x+y+\gamma,1+x+y+\delta,1+y-\alpha,1+y-\beta,x+2y+v}1\\
&\qquad-1-\frac{\alpha\beta y}{(y+v)(y-\gamma)(y-\delta)}.
\end{align*}
Apply Lemma \ref{lem:rahman-suslov} to all but the last line, taking $(\alpha,a,b,c,d,e,f)$ to be
\[
\left(\frac x2,1-\frac x2-\alpha,1-\frac x2-\beta,1+\frac x2+\gamma,1+\frac x2+\delta,\frac x2+y+v,\frac x2+y\right).
\]
This gives the desired identity.
\end{proof}

The last identity of this theorem also follows by combining the theorem of Li and Qin \cite[Theorem 3.5]{lq} with Dougall's ${}_2H_2$ summation \cite[Eq. (6.1.2.1)]{sl}, although it does not appear to have been stated explicitly before.
\begin{Lem}\label{lem:t-derivative}
As a formal power series in $u,v,w$, we have
\begin{align*}
&u\left.\frac{\partial}{\partial t}\Phi_{\xi,0}^t(u,v,w|x,y)\right|_{t=0}-v\left.\frac{\partial}{\partial t}\Phi_{\xi,0}^t(v,u,w|y,x)\right|_{t=0}\\
&=\left((uv-w)\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)+w\left(\frac{\partial}{\partial u}-\frac{\partial}{\partial v}\right)-(u-v)w\frac{\partial}{\partial w}\right)\Phi_{\xi,0}(u,v,w|x,y).
\end{align*}

\end{Lem}
\begin{proof}
First, in $\mathfrak{H}$ we have
\begin{align*}
\sum_{1\leq k,r,s}\sum_{\bk\in I_0(k,r,s)}YX^{k_1-1}\cdots YX^{k_r-1}u^{k-r-s}v^{r-s}w^{s-1}&=\sum_{1\leq s}\left(\frac{Y}{1-Yv}\frac{X}{1-Xu}\right)^sw^{s-1}\\
&=\frac{Y}{1-Yv}\frac 1{1-w\frac{X}{1-Xu}\frac{Y}{1-Yv}}\frac{X}{1-Xu}\\
&=Y\frac 1{(1-Xu)(1-Yv)-wXY}X.
\end{align*}
Define the derivations $d_X,d_Y$ on $\mathfrak{H}$ by
\begin{align*}
d_X(X)&\coloneqq Y,\quad d_X(Y)\coloneqq 0,\quad d_Y(X)\coloneqq 0,\quad d_Y(Y)\coloneqq X.
\end{align*}
The definition gives, for $w\in \mathfrak{H}$,
\[
\left.\frac{d}{dt}S^t(Yw)\right|_{t=0}=Yd_Y(w).
\]
Using Theorem \ref{thm:duality} as well gives
\begin{align*}
&u\left.\frac{\partial}{\partial t}\Phi_{\xi,0}^t(u,v,w|x,y)\right|_{t=0}-v\left.\frac{\partial}{\partial t}\Phi_{\xi,0}^t(v,u,w|y,x)\right|_{t=0}\\
&=u\xi\left(Yd_Y\left(\frac 1{(1-Xu)(1-Yv)-wXY}\right)X|x,y\right)-v\xi\left(Yd_Y\left(\frac 1{(1-Xv)(1-Yu)-wXY}\right)X|y,x\right)\\
&=\xi\left(Y(ud_Y-vd_X)\left(\frac 1{(1-Xu)(1-Yv)-wXY}\right)X|x,y\right).
\end{align*}
Direct calculation gives the algebraic identity
\begin{align*}
&Y(ud_Y-vd_X)\left(\frac 1{(1-Xu)(1-Yv)-wXY}\right)X\\
&=\left(-(uv-w)\partial_1+w\left(\frac{\partial}{\partial u}-\frac{\partial}{\partial v}\right)-(u-v)w\frac{\partial}{\partial w}\right)Y\frac 1{(1-Xu)(1-Yv)-wXY}X.
\end{align*}
The desired identity now follows from the case $n=1$ of Theorem \ref{thm:derivation}.
\end{proof}
The following theorem generalizes a result conjectured by Kaneko and Ohno \cite{kano} and proved by Li \cite[Theorem 2.2]{l}.
\begin{Thm}\label{thm:li}
Let $\alpha+\beta=u+v,\alpha\beta=w$. Then, as formal power series in $u,v,w$, we have
\begin{align*}
&u\Phi_{\xi,0}^{\star}(-u,v,-w|x,y)-v\Phi_{\xi,0}^{\star}(-v,u,-w|1-x-y,y)\\
&=\frac{v-u}{uv-w}-\frac{\pi\Gamma(1-u)\Gamma(1-v)\Gamma(1-x+u-\alpha)\Gamma(1-x+u-\beta)}{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-x)\Gamma(1-x+u-v)}\\
&\qquad\cdot \frac{\Gamma(x+y+v-\alpha)\Gamma(x+y+v-\beta)\Gamma(y+u)\Gamma(y+v)}{\Gamma(x+y)\Gamma(x+y+v-u)\Gamma(y+\alpha)\Gamma(y+\beta)}\\
&\qquad\cdot(\cot\pi(u-\alpha)+\cot\pi(u-\beta)+\cot\pi(x-u)-\cot\pi x+\cot\pi(x+y+v)-\cot\pi(x+y))\\
&u\Phi_{\xi,0}^{\star}(-u,v,-w|x)-v\Phi_{\chi,0}^{\star}(-v,u,-w|1-x)\\
&=\frac{v-u}{uv-w}-\frac{\pi\Gamma(1-u)\Gamma(1-v)\Gamma(1-x+u-\alpha)\Gamma(1-x+u-\beta)}{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-x)\Gamma(1-x+u-v)}\\
&\qquad\cdot\left(\cot\pi(u-\alpha)+\cot\pi(u-\beta)+\cot\pi(x-u)-\cot\pi x\right)\\
&u\Phi_{\lambda,0}^{\star}(-u,v,-w|x)-v\Phi_{\lambda,0}^{\star}(-v,u,-w|x)\\
&=\frac{v-u}{uv-w}-\frac{\pi\Gamma(1-u)\Gamma(1-v)\Gamma(x+u)\Gamma(x+v)}{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x+\alpha)\Gamma(x+\beta)}(\cot\pi(u-\alpha)+\cot\pi(u-\beta)).
\end{align*}

\end{Thm}

\begin{proof}
The remaining identities follow from the first by taking limits. To prove the first, multiply the first identity of Theorem \ref{thm:t-li} by $\frac 1{uv-w}$, differentiate with respect to the interpolation parameter at $t=0$ and relabel the remaining $\gamma,\delta$ as $\alpha-v,\beta-v$. This gives
\begin{align*}
&\Phi_{\xi,0}(u,v,w|x,y)-\left.\frac{\partial}{\partial t}\Phi_{\xi,0}^t(u,v,w|x,y)\right|_{t=0}+\frac{y(y+v-u)}{(y+v-\alpha)(y+v-\beta)}\Phi_{\xi,0}^\star(-u,v,-w|1-x,x+y)\\
&=\frac{G(u,v,w|x,y)}{uv-w}\bigg(\frac wu(-\psi(1-u)+\psi(1-\alpha)+\psi(1-\beta)+\psi(x+y+u)+\psi(y+v-u))\\
&\qquad+\frac{uv-w}{u}(\gamma_{\mathrm{E}}-\psi(1-x)+\psi(1+u-\alpha)+\psi(1+u-\beta)+\psi(1-x-u)+\psi(x+y)+\psi(y+v))\\
&\qquad+\frac{\alpha(u-\alpha)}{\beta-\alpha}(\psi(x+u-\alpha)-\psi(1-\alpha)-\psi(y+v-\beta)-\psi(x+y+\beta))\\
&\qquad+\frac{\beta(u-\beta)}{\alpha-\beta}(\psi(x+u-\beta)-\psi(1-\beta)-\psi(y+v-\alpha)-\psi(x+y+\alpha))-v\psi(x+u-v)\bigg)\\
&\qquad-\frac{y}{(y+v)(y+v-\alpha)(y+v-\beta)}.
\end{align*}
Here we have set
\begin{align*}
&G(u,v,w|x,y)\\
&\coloneqq \frac{\Gamma(1-u)\Gamma(1-v)\Gamma(x+u-\alpha)\Gamma(x+u-\beta)\Gamma(y+v-\alpha)\Gamma(y+v-\beta)\Gamma(x+y+u)\Gamma(x+y+v)}{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x)\Gamma(x+u-v)\Gamma(y)\Gamma(y+v-u)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)}.
\end{align*}
Multiply the identity by $u$ and subtract the identity obtained by interchanging $(x,u),(y,v)$. Simplifying the left-hand side gives
\begin{align*}
&u\Phi_{\xi,0}(u,v,w|x,y)-v\Phi_{\xi,0}(v,u,w|y,x)-u\left.\frac{\partial}{\partial t}\Phi_{\xi,0}^t(u,v,w|x,y)\right|_{t=0}+v\left.\frac{\partial}{\partial t}\Phi_{\xi,0}^t(v,u,w|y,x)\right|_{t=0}\\
&\qquad+\frac{uy(y+v-u)}{(y+v-\alpha)(y+v-\beta)}\Phi_{\xi,0}^{\star}(-u,v,-w|1-x,x+y)\\
&\qquad-\frac{vx(x+u-v)}{(x+u-\alpha)(x+u-\beta)}\Phi_{\xi,0}^{\star}(-v,u,-w|1-y,x+y)\\
&=\frac 1{uv-w}\left((uv-w)\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)+w\left(\frac{\partial}{\partial u}-\frac{\partial}{\partial v}\right)-(u-v)w\frac{\partial}{\partial w}-u+v\right)G(u,v,w|x,y)\\
&\qquad-\pi G(u,v,w|x,y)(\cot\pi(u-\alpha)+\cot\pi(u-\beta)-\cot\pi(x+u)+\cot\pi x+\cot\pi(y+v)-\cot\pi y)\\
&\qquad-\frac{uy}{(y+v)(y+v-\alpha)(y+v-\beta)}+\frac{vx}{(x+u)(x+u-\alpha)(x+u-\beta)}.
\end{align*}
By Theorem \ref{thm:ohno-zagier}, we have
\[
\Phi_{\xi,0}(u,v,w|x,y)=\Phi_{\xi,0}(v,u,w|y,x)=\frac 1{uv-w}(1-G(u,v,w|x,y)).
\]
Using this and Lemma \ref{lem:t-derivative}, we see that subtracting the first line on the left from the first line on the right gives $\frac{v-u}{uv-w}$. Hence
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\frac{uy(y+v-u)}{(y+v-\alpha)(y+v-\beta)}\Phi_{\xi,0}^{\star}(-u,v,-w|1-x,x+y)-\frac{vx(x+u-v)}{(x+u-\alpha)(x+u-\beta)}\Phi_{\xi,0}^{\star}(-v,u,-w|1-y,x+y)\\
&=\frac{v-u}{uv-w}-\frac{uy}{(y+v)(y+v-\alpha)(y+v-\beta)}+\frac{vx}{(x+u)(x+u-\alpha)(x+u-\beta)}\\
&\qquad-\pi G(u,v,w|x,y)(\cot\pi(u-\alpha)+\cot\pi(u-\beta)-\cot\pi(x+u)+\cot\pi x+\cot\pi(y+v)-\cot\pi y).
\end{align*}
\endgroup
By Proposition \ref{prop:xi_contiguous} we can write
\begin{align*}
&\frac{x(x+u-v)}{(x+u-\alpha)(x+u-\beta)}\Phi_{\xi,0}^{\star}(-v,u,-w|1-y,x+y)\\
&=\frac{y(y+v-u)}{(y+v-\alpha)(y+v-\beta)}\Phi_{\xi,0}^{\star}(-v,u,-w|-y,x+y)\\
&\qquad+\frac{y+v-u}{(y+v)(y+v-\alpha)(y+v-\beta)}-\frac{x}{(x+u)(x+u-\alpha)(x+u-\beta)}.
\end{align*}
Substituting this expression gives
\begin{align*}
&\frac{y(y+v-u)}{(y+v-\alpha)(y+v-\beta)}(u\Phi_{\xi,0}^{\star}(-u,v,-w|1-x,x+y)-v\Phi_{\xi,0}^{\star}(-v,u,-w|-y,x+y))\\
&=(v-u)\left(\frac 1{uv-w}+\frac 1{(y+v-\alpha)(y+v-\beta)}\right)\\
&\qquad-\pi G(u,v,w|x,y)(\cot\pi(u-\alpha)+\cot\pi(u-\beta)-\cot\pi(x+u)+\cot\pi x+\cot\pi(y+v)-\cot\pi y).
\end{align*}
Since
\[
\frac 1{uv-w}+\frac 1{(y+v-\alpha)(y+v-\beta)}=\frac{y(y+v-u)}{(uv-w)(y+v-\alpha)(y+v-\beta)},
\]
dividing both sides by $\frac{y(y+v-u)}{(y+v-\alpha)(y+v-\beta)}$ and relabeling $1-x,x+y$ as $x,y$ gives the desired identity.
\end{proof}

\subsection{An Aoki--Ohno-type relation}\label{subsec:aoki_ohno}

The following result is known as Bailey's four-term transformation.
\begin{Thm}[Bailey's four-term transformation {\cite[\S6.8, Eq. (3)]{ba}}]\label{thm:bailey}
Suppose that
\[
w=1+2a-c-d-e,\quad 2+3a=b+c+d+e+f+g+h.
\]
Then
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\F98{a,1+\frac a2,b,c,d,e,f,g,h}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g,1+a-h}{1}\\
&\qquad+\frac{\Gamma(1+2b-a)\Gamma(a-b)\Gamma(1+a-c)\Gamma(1+a-d)\Gamma(1+a-e)\Gamma(1+a-f)\Gamma(1+a-g)\Gamma(1+a-h)}{\Gamma(1+a)\Gamma(b-a)\Gamma(c)\Gamma(d)\Gamma(e)\Gamma(f)\Gamma(g)\Gamma(h)}\\
&\qquad\cdot\frac{\Gamma(b+c-a)\Gamma(b+d-a)\Gamma(b+e-a)\Gamma(b+f-a)\Gamma(b+g-a)\Gamma(b+h-a)}{\Gamma(1+b-c)\Gamma(1+b-d)\Gamma(1+b-e)\Gamma(1+b-f)\Gamma(1+b-g)\Gamma(1+b-h)}\\
&\qquad\cdot\F98{2b-a,1+\frac{2b-a}2,b,b+c-a,b+d-a,b+e-a,b+f-a,b+g-a,b+h-a}{\frac{2b-a}2,1+b-a,1+b-c,1+b-d,1+b-e,1+b-f,1+b-g,1+b-h}1\\
&=\frac{\Gamma(1+w)\Gamma(b-w)\Gamma(1+a-f)\Gamma(1+a-g)\Gamma(1+a-h)\Gamma(b+f-a)\Gamma(b+g-a)\Gamma(b+h-a)}{\Gamma(1+a)\Gamma(b-a)\Gamma(1+w-f)\Gamma(1+w-g)\Gamma(1+w-h)\Gamma(b+f-w)\Gamma(b+g-w)\Gamma(b+h-w)}\\
&\qquad\cdot\F98{w,1+\frac w2,b,w+c-a,w+d-a,w+e-a,f,g,h}{\frac w2,1+w-b,1+a-c,1+a-d,1+a-e,1+w-f,1+w-g,1+w-h}{1}\\
&\qquad+\frac{\Gamma(1+2b-w)\Gamma(w-b)\Gamma(1+a-c)\Gamma(1+a-d)\Gamma(1+a-e)\Gamma(1+a-f)\Gamma(1+a-g)\Gamma(1+a-h)}{\Gamma(1+a)\Gamma(b-a)\Gamma(f)\Gamma(g)\Gamma(h)\Gamma(1+b-f)\Gamma(1+b-g)\Gamma(1+b-h)}\\
&\qquad\cdot\frac{\Gamma(b+c-a)\Gamma(b+d-a)\Gamma(b+e-a)\Gamma(b+f-a)\Gamma(b+g-a)\Gamma(b+h-a)}{\Gamma(w+c-a)\Gamma(w+d-a)\Gamma(w+e-a)\Gamma(1+a+b-w-c)\Gamma(1+a+b-w-d)\Gamma(1+a+b-w-e)}\\
&\qquad\cdot\F98{\begin{gathered}2b-w,1+\frac{2b-w}2,b,b+c-a,b+d-a,\\[-2pt]b+e-a,b+f-w,b+g-w,b+h-w\end{gathered}}{[4pt]\begin{gathered}\frac{2b-w}2,1+b-w,1+a+b-w-c,1+a+b-w-d,\\[-2pt]1+a+b-w-e,1+b-f,1+b-g,1+b-h\end{gathered}}1.
\end{align*}
\endgroup

\end{Thm}
In this subsection we use this transformation to prove an Aoki--Ohno-type relation. In the next subsection we prove the transformation itself using duality and the derivation relations for $\xi(\bk|x,y)$.

\begin{Thm}\label{thm:t-aoki-ohno}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad\alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then, as formal power series in $u,v,w$, we have
\begin{align*}
&\Phi^t_{\xi,0}(u,v,w|x,y)\\
&=-\frac 1{\gamma\delta}+\frac{\Gamma(1-\alpha-\beta)\Gamma(x+y+\alpha+\beta)\Gamma(x+y+v)\Gamma(1-v)}{\gamma\delta\Gamma(x)\Gamma(x+\gamma+\delta)\Gamma(y)\Gamma(y-\gamma-\delta)}\\
&\qquad\cdot\frac{\Gamma(x+\gamma)\Gamma(x+\delta)\Gamma(y-\gamma)\Gamma(y-\delta)}{\Gamma(1-\alpha-\beta+\gamma)\Gamma(1-\alpha-\beta+\delta)\Gamma(x+y+\alpha+\beta-\gamma)\Gamma(x+y+\alpha+\beta-\delta)}\\
&\qquad\cdot\F98{-\alpha-\beta,1-\frac{\alpha+\beta}2,x+y,-\alpha,-\beta,1-x-\alpha-\beta,-\gamma,-\delta,1-y-v}{-\frac{\alpha+\beta}2,1-x-y-\alpha-\beta,1-\beta,1-\alpha,x,1-\alpha-\beta+\gamma,1-\alpha-\beta+\delta,y-\gamma-\delta}1\\
&\qquad-\frac{\alpha\beta y(x+\gamma+\delta)\Gamma(1+2x+2y+\alpha+\beta)\Gamma(1-x-y-\alpha-\beta)\Gamma(1-v)}{(x+y+\alpha+\beta)(x+y+\alpha)(x+y+\beta)\Gamma(1-x-\alpha-\beta)\Gamma(2x+y+\alpha+\beta)}\\
&\qquad\cdot\frac{\Gamma(x+\gamma)\Gamma(x+\delta)\Gamma(y-\gamma)\Gamma(y-\delta)\Gamma(x+y+v)}{\Gamma(1-\gamma)\Gamma(1-\delta)\Gamma(1+x+y+\gamma)\Gamma(1+x+y+\delta)\Gamma(1-y-v)\Gamma(x+2y+v)}\\
&\qquad\cdot\F98{2x+2y+\alpha+\beta,1+x+y+\frac{\alpha+\beta}2,x+y,x+y+\alpha,x+y+\beta,\\1+y,x+y+\alpha+\beta-\gamma,x+y+\alpha+\beta-\delta,1+x+\gamma+\delta}{x+y+\frac{\alpha+\beta}2,1+x+y+\alpha+\beta,1+x+y+\beta,1+x+y+\alpha,\\2x+y+\alpha+\beta,1+x+y+\gamma,1+x+y+\delta,x+2y+v}1.
\end{align*}

\end{Thm}

\begin{proof}
Apply Bailey's four-term transformation to the right-hand side of Theorem \ref{thm:t-ohno-zagier}~(iv), taking $(a,b,c,d,e,f,g,h)$ to be
\[
(x,x+y,x+\alpha,x+\beta,1,-\gamma,-\delta,1-y-v).
\]
This proves the assertion.
\end{proof}

This gives the following result.
\begin{Cor}\label{cor:xi_aoki-ohno}
As a formal power series in $u,v,w$, we have
\begin{align*}
&\Phi_{\xi,0}^{\star}(u,v,w|x,y)-\Phi_{\xi,0}^{\star}(u,v,uv|x,y)\\
&=-(w-uv)\sum_{0<n}\frac{(1-u)_{n-1}(1-y-v,x+y,1-x-u-v)_n}{(1-v,y-u,x,1-x-y-u-v)_n}\frac{2n-u-v}{n(n-u-v)((n-u)(n-v)-w)}\\
&\qquad+(w-uv)\frac{\Gamma(x)\Gamma(1+x+u)\Gamma(1+y)\Gamma(y-u)}{\Gamma(1-u)\Gamma(1-y-v)\Gamma(x+y)\Gamma(x+2y+v)}\\
&\qquad\cdot \frac{\Gamma(1-v)\Gamma(x+y+v)\Gamma(1-x-y-u-v)\Gamma(2x+2y+u+v)}{\Gamma(1+x+y+u)\Gamma(2x+y+u+v)\Gamma(1-x-u-v)}\\
&\qquad\cdot\sum_{0\leq n}\frac{(1+y,2x+2y+u+v,1+x+u,x+y+v)_n}{n!(2x+y+u+v,1+x+y+u,x+2y+v)_n}\\
&\qquad\cdot\frac{2x+2y+2n+u+v}{(n+x+y)(n+x+y+u+v)((n+x+y+u)(n+x+y+v)-w)}.
\end{align*}

\end{Cor}

\begin{proof}
Take the limit $t\to 1$ in Theorem \ref{thm:t-aoki-ohno} and use the following identity, which follows from Corollary \ref{cor:sum_formula}:
\begin{align*}
\Phi_{\xi,0}^{\star}(u,v,uv|x,y)&=\frac 1u\bigg(\psi(x)-\psi(x+u)+\psi(y-u)-\psi(y)\\
&\qquad\qquad+\psi(1-v)-\psi(1-u-v)+\psi(x+y+u+v)-\psi(x+y+v)\bigg).
\end{align*}

\end{proof}
In the one-variable case the formulas simplify as follows.
\begin{Cor}\label{cor:aoki-ohno}
If $0<\Re(x)<1$, then, as formal power series in $u,v,w$,
\begin{align*}
\Phi_{\xi,0}^{\star}(u,v,w|x)&=-\sum_{0<n}\frac{(2n-u-v)(1-u)_{n-1}(1-x-u-v)_n}{(1-v,x)_n}\frac 1{(n-u)(n-v)-w}\\
\Phi_{\lambda,0}^{\star}(u,v,w|x)&=-\sum_{0<n}\frac{(2n-u-v)(1-u)_{n-1}(1-x-v)_n}{(1-v,x-u)_n}\frac 1{(n-u)(n-v)-w}\\
\Phi_{\chi,0}^{\star}(u,v,w|x)&=-\sum_{0<n}\frac{(2n-u-v)(1-u)_{n-1}(x)_n}{(1-v,1-x-u-v)_n}\frac 1{(n-u)(n-v)-w}\\
&\qquad+\frac{\Gamma(1-v)\Gamma(x+v)\Gamma(1-x-u-v)\Gamma(2x+u+v)}{\Gamma(1-u)\Gamma(x)\Gamma(1+x+u)}\\
&\qquad\cdot\sum_{0\leq n}\frac{(2n+2x+u+v)(2x+u+v,x+v)_n}{n!(1+x+u)_n}\frac 1{(n+x+u)(n+x+v)-w}.
\end{align*}

\end{Cor}

\begin{proof}
We prove the first formula. Taking $y\to i\infty$ in Corollary \ref{cor:xi_aoki-ohno}, with $x$ sufficiently large, we see that the second term tends to $0$. Hence
\begin{align*}
&\Phi_{\xi,0}^{\star}(u,v,w|x)-\Phi_{\xi,0}^{\star}(u,v,uv|x)\\
&=-(w-uv)\sum_{0<n}\frac{(1-u)_{n-1}(1-x-u-v)_n}{(1-v,x)_n}\frac{2n-u-v}{n(n-u-v)((n-u)(n-v)-w)}\\
&=-\sum_{0<n}\frac{(2n-u-v)(1-u)_{n-1}(1-x-u-v)_n}{(1-v,x)_n}\left(\frac 1{(n-u)(n-v)-w}-\frac 1{(n-u)(n-v)-uv}\right).
\end{align*}
This means that
\[
\Phi_{\xi,0}^{\star}(u,v,w|x)+\sum_{0<n}\frac{(2n-u-v)(1-u)_{n-1}(1-x-u-v)_n}{(1-v,x)_n}\frac 1{(n-u)(n-v)-w}
\]
is independent of $w$. Its second term tends to $0$ as $w\to -\infty$, so it suffices to show that, after analytic continuation, its first term tends to $0$ as $w\to -\infty$. Use the expression from Corollary \ref{cor:aoki-kombu-ohno},
\begin{align*}
\Phi^\star_{\xi,0}(u,v,w|x)&=-\frac 1{x(x+u)}+\sum_{0<n}\frac{(2n+x)(n-1)!(1-u)_{n-1}(x+\alpha,x+\beta)_n}{x(1+x,1+x+u,1-\alpha,1-\beta)_n}
\end{align*}
and take $w\to -\infty$ to obtain
\begin{align*}
\lim_{w\to -\infty}\Phi^\star_{\xi,0}(u,v,w|x)&=-\frac 1{x(x+u)}+\sum_{0<n}\frac{(2n+x)(n-1)!(1-u)_{n-1}}{x(1+x,1+x+u)_n}\\
&=-\frac 1{x(x+u)}+\frac 1{x(x+u)}\sum_{0<n}\left(\frac{(n-1)!(1-u)_{n-1}}{(1+x,1+x+u)_{n-1}}-\frac{n!(1-u)_n}{(1+x,1+x+u)_n}\right)\\
&=0,
\end{align*}
which proves the assertion. The cases $\lambda,\chi$ follow similarly. For $x$ in a suitable range, each term consisting of a gamma factor times ${}_3H_3^+,{}_3F_2$ tends to $0$ as $w\to-\infty$.
\end{proof}

Taking $x\to i\infty$ in Corollary \ref{cor:aoki-ohno}, specializing to $u=v$ and comparing the coefficients of $u^{k-2s}w^{s-1}$ on both sides gives the formula of Aoki and Ohno \cite[Theorem 1]{ao}.

\Needspace{14\baselineskip}
\subsection{Bailey's four-term transformation}\label{subsec:bailey}

In this subsection we prove Theorem \ref{thm:bailey} using relations for $\xi(\bk|x,y)$ obtained from the derivation relations and duality.
\begin{Thm}\label{thm:9f8}
Let $\alpha,\beta,\gamma,\delta$ satisfy
\[
\alpha+\beta=s,\quad\alpha\beta=u,\quad \gamma+\delta=t,\quad\gamma\delta=v.
\]

\begin{enumerate}[(i)]
\item As formal power series in $s,t,u,v,w$, we have
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\xi^+\left(\left(Y\frac 1{1+Xw+Y(w-s)}X\right)^n\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\\
&=\frac{x(x-s)}{(x-\alpha)(x-\beta)}\frac{\Gamma(1+w)\Gamma(1+w-t)\Gamma(x-w+\gamma)\Gamma(x-w+\delta)}{\Gamma(1+w-\gamma)\Gamma(1+w-\delta)\Gamma(x-w)\Gamma(x-w+t)}\\
&\qquad\cdot \F98{x,1+\frac x2,\alpha,\beta,x-w+\gamma,x-w+\delta,1+w-t,1-y+w-s,x+y}{\frac x2,1+x-\alpha,1+x-\beta,1+w-\gamma,1+w-\delta,x-w+t,x+y+s-w,1-y}{1}.
\end{align*}

\item As formal power series in $s,t,u,v,w$, we have
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\xi\left(\left(Y\frac 1{1+Xw+Y(w-s)}X\right)^n\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\\
&=\frac{x(x-s)}{(x-\alpha)(x-\beta)}\frac{\Gamma(1+w)\Gamma(1+w-t)\Gamma(x-w+\gamma)\Gamma(x-w+\delta)}{\Gamma(1+w-\gamma)\Gamma(1+w-\delta)\Gamma(x-w)\Gamma(x-w+t)}\\
&\qquad\cdot\frac{\Gamma(y+w-\gamma)\Gamma(y+w-\delta)\Gamma(x+y-w)\Gamma(x+y-w+t)}{\Gamma(y+w)\Gamma(y+w-t)\Gamma(x+y-w+\gamma)\Gamma(x+y-w+\delta)}\\
&\qquad\cdot \F98{x,1+\frac x2,\alpha,\beta,x-w+\gamma,x-w+\delta,1+w-t,1-y+w-s,x+y}{\frac x2,1+x-\alpha,1+x-\beta,1+w-\gamma,1+w-\delta,x-w+t,x+y+s-w,1-y}{1}\\
&\qquad+\frac{(x-s)(y+w-t)}{(y+w-\gamma)(y+w-\delta)}\frac{\Gamma(-y)\Gamma(1+x+2y)\Gamma(1+w)\Gamma(1+w-s)\Gamma(x-\alpha)\Gamma(x-\beta)}{\Gamma(x)\Gamma(y)\Gamma(y+w)\Gamma(1-y+w-s)\Gamma(\alpha)\Gamma(\beta)}\\
&\qquad\cdot\frac{\Gamma(y+\alpha)\Gamma(y+\beta)\Gamma(x+y-w)\Gamma(x+y+s-w)}{\Gamma(1+x+y-\alpha)\Gamma(1+x+y-\beta)\Gamma(x-w)\Gamma(x+2y+s-w)}\\
&\qquad\cdot\F98{\begin{gathered}x+2y,1+\frac{x+2y}2,x+y,y+\alpha,y+\beta,\\[-2pt]1+w-s,x+y-w+\gamma,x+y-w+\delta,1+y+w-t\end{gathered}}{[4pt]\begin{gathered}\frac{x+2y}2,1+y,1+x+y-\alpha,1+x+y-\beta,\\[-2pt]x+2y+s-w,1+y+w-\gamma,1+y+w-\delta,x+y-w+t\end{gathered}}1.
\end{align*}

\end{enumerate}
\end{Thm}

\begin{proof}
We prove (i) first. Observe that
\begin{align*}
\sum_{0\leq n}u^n\left(Y\frac 1{1+Xw+Y(w-s)}X\right)^n&=1+uY\frac 1{1+Xw+Y(w-s)}X\frac 1{1-uY\frac 1{1+Xw+Y(w-s)}X}\\
&=1+uY\frac 1{1+Xw+Y(w-s)}\frac 1{1-uXY\frac 1{1+Xw+Y(w-s)}}X\\
&=1+uY\frac 1{1+Xw+Y(w-s)-uXY}X\\
&=1+uY\frac 1{1+\frac 1{1+Xw}Y(w-s)-uX\frac 1{1+Xw}Y}X\frac{1}{1+Xw}\\
&=1+u\frac 1{1+Y\frac 1{1+Xw}(w-s)-uYX\frac 1{1+Xw}}YX\frac{1}{1+Xw}\\
&=1+u\sum_{0\leq r}\left(uYX\frac 1{1+Xw}-(w-s)Y\frac 1{1+Xw}\right)^rYX\frac 1{1+Xw}.
\end{align*}
Thus, for $n\in\ZZ_{x,y}^+$,
\[
\eta^+(n)\coloneqq \begin{cases}
1,&n\in\ZZ\\
-1,&n\in\ZZ_x\\
0,&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\]
Then
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\xi^+\left(\left(Y\frac 1{1+Xw+Y(w-s)}X\right)^n\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\\
&=\sum_{0\leq m}v^m\xi^+\left(\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\\
&\qquad+u\sum_{0\leq r,m}v^m\xi^+\left(\left(uYX\frac 1{1+Xw}-(w-s)Y\frac 1{1+Xw}\right)^r\right.\\*
&\qquad\qquad\left.\cdot YX\frac{1}{1+Xw}\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\\
&=\frac{\prod_{\substack{0\prec ^+ j\\j\in\ZZ}}\left(1+\frac{v}{(j+w-t)(j+w)}\right)}{\prod_{\substack{0\prec^+ j\\j\in\ZZ_x}}\left(1+\frac{v}{(j-w+t)(j-w)}\right)}\\
&\qquad+u\sum_{0\leq r,m}v^m\sum_{\substack{0\prec^+l_1\triangleleft^+\cdots\triangleleft^+l_r\triangleleft^+n\triangleleft^+n_1\triangleleft^+\cdots\triangleleft^+n_{m}\\l_1,\dots,l_r,n,n_1,\dots,n_m\in\ZZ_{x,y}^+}}\prod_{i=1}^r\left(\frac{u\epsilon_2^+(l_i)}{l_i(l_i+\eta^+(l_i)w)}-\frac{(w-s)\epsilon_1^+(l_i)}{l_i+\eta^+(l_i)w}\right)\\
&\qquad\qquad\cdot\frac{\epsilon_2^+(n)}{n(n+\eta^+(n)w)}\prod_{i=1}^{m}\frac{\epsilon_2^+(n_i)}{(n_i+\eta^+(n_i)(w-t))(n_i+\eta^+(n_i)w)}\\
&=\frac{\prod_{\substack{0\prec ^+ j\\j\in\ZZ}}\left(1+\frac{v}{(j+w-t)(j+w)}\right)}{\prod_{\substack{0\prec^+ j\\j\in\ZZ_x}}\left(1+\frac{v}{(j-w+t)(j-w)}\right)}+u\sum_{\substack{0\prec^+n\\n\in\ZZ_{x,y}^+}}\frac{\prod_{\substack{0\prec^+j\triangleleft^+ n\\j\in\ZZ}}\left(1+\frac{u}{j(j+w)}-\frac{w-s}{j+w}\right)\prod_{\substack{0\prec^+k\triangleleft^+ n\\k\in\ZZ_{-y}}}\left(1+\frac{w-s}k\right)}{\prod_{\substack{0\prec^+j\triangleleft^+ n\\j\in\ZZ_x}}\left(1+\frac{u}{j(j-w)}+\frac{w-s}{j-w}\right)\prod_{\substack{0\prec^+k\triangleleft^+ n\\k\in\ZZ_{x+y}}}\left(1-\frac{w-s}k\right)}\\
&\qquad\qquad\cdot\frac{\epsilon_2^+(n)}{n(n+\eta^+(n)w)}\frac{\prod_{\substack{n\triangleleft^+ j\\j\in\ZZ}}\left(1+\frac{v}{(j+w-t)(j+w)}\right)}{\prod_{\substack{n\triangleleft^+ j\\j\in\ZZ_x}}\left(1+\frac{v}{(j-w+t)(j-w)}\right)}.
\end{align*}
Put
\[
C\coloneqq \frac{\prod_{\substack{0\prec ^+ j\\j\in\ZZ}}\left(1+\frac{v}{(j+w-t)(j+w)}\right)}{\prod_{\substack{0\prec^+ j\\j\in\ZZ_x}}\left(1+\frac{v}{(j-w+t)(j-w)}\right)}=\frac{\Gamma(1+w)\Gamma(1+w-t)\Gamma(x-w+\gamma)\Gamma(x-w+\delta)}{\Gamma(1+w-\gamma)\Gamma(1+w-\delta)\Gamma(x-w)\Gamma(x-w+t)}.
\]
Then
\begin{align*}
&\sum_{\substack{0\prec^+n\\n\in\ZZ_{x,y}^+}}\frac{\prod_{\substack{0\prec^+j\triangleleft^+ n\\j\in\ZZ}}\left(1+\frac{u}{j(j+w)}-\frac{w-s}{j+w}\right)\prod_{\substack{0\prec^+k\triangleleft^+ n\\k\in\ZZ_{-y}}}\left(1+\frac{w-s}k\right)}{\prod_{\substack{0\prec^+j\triangleleft^+ n\\j\in\ZZ_x}}\left(1+\frac{u}{j(j-w)}+\frac{w-s}{j-w}\right)\prod_{\substack{0\prec^+k\triangleleft^+ n\\k\in\ZZ_{x+y}}}\left(1-\frac{w-s}k\right)}\frac{\epsilon_2^+(n)}{n(n+\eta^+(n)w)}\frac{\prod_{\substack{n\triangleleft^+ j\\j\in\ZZ}}\left(1+\frac{v}{(j+w-t)(j+w)}\right)}{\prod_{\substack{n\triangleleft^+ j\\j\in\ZZ_x}}\left(1+\frac{v}{(j-w+t)(j-w)}\right)}\\
&=C\sum_{\substack{0<n}}\frac{\prod_{\substack{0\prec^+j\triangleleft^+ n\\j\in\ZZ}}\frac{(j+\alpha)(j+\beta)}{j(j+w)}\prod_{\substack{0\prec^+k\triangleleft^+ n\\k\in\ZZ_{-y}}}\frac{k+w-s}k}{\prod_{\substack{0\prec^+j\triangleleft^+ n\\j\in\ZZ_x}}\frac{(j-\alpha)(j-\beta)}{j(j-w)}\prod_{\substack{0\prec^+k\triangleleft^+ n\\k\in\ZZ_{x+y}}}\frac{k-w+s}{k}}\frac{1}{n(n+w)}\frac{(1+w-t,1+w,x-w+\gamma,x-w+\delta)_n}{(1+w-\gamma,1+w-\delta,x-w+t,x-w)_n}\\
&\qquad-C\sum_{\substack{0\leq n}}\frac{\prod_{\substack{0\prec^+j\triangleleft^+ n+x\\j\in\ZZ}}\frac{(j+\alpha)(j+\beta)}{j(j+w)}\prod_{\substack{0\prec^+k\triangleleft^+n+x\\k\in\ZZ_{-y}}}\frac{k+w-s}k}{\prod_{\substack{0\prec^+j\triangleleft^+ n+x\\j\in\ZZ_x}}\frac{(j-\alpha)(j-\beta)}{j(j-w)}\prod_{\substack{0\prec^+k\triangleleft^+ n+x\\k\in\ZZ_{x+y}}}\frac{k-w+s}{k}}\frac{1}{(n+x)(n+x-w)}\\
&\qquad\qquad\qquad\cdot\frac{(1+w-t,1+w,x-w+\gamma,x-w+\delta)_n}{(1+w-\gamma,1+w-\delta,x-w+t,x-w)_n}\\
&=C\sum_{\substack{0<n}}\frac{(1+\alpha,1+\beta)_{n-1}(x,1-y+w-s,x+y,1+w-t,x-w+\gamma,x-w+\delta)_n}{n!(x-\alpha,x-\beta,1-y,x+y+s-w,1+w-\gamma,1+w-\delta,x-w+t)_n}\\
&\qquad-C\sum_{\substack{0\leq n}}\frac{(1+\alpha,1+\beta,x,1-y+w-s,x+y,1+w-t,x-w+\gamma,x-w+\delta)_n}{n!(x-\alpha,x-\beta)_{n+1}(1-y,x+y+s-w,1+w-\gamma,1+w-\delta,x-w+t)_n}.
\end{align*}
Substituting into the preceding expression gives
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\xi^+\left(\left(Y\frac 1{1+Xw+Y(w-s)}X\right)^n\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\\
&=Cu\sum_{\substack{0\leq n}}\frac{(1+\alpha,1+\beta,x,1-y+w-s,x+y,1+w-t,x-w+\gamma,x-w+\delta)_n}{n!(x-\alpha,x-\beta,1-y,x+y+s-w,1+w-\gamma,1+w-\delta,x-w+t)_n}\\
&\qquad\cdot\left(\frac 1{(n+\alpha)(n+\beta)}-\frac 1{(n+x-\alpha)(n+x-\beta)}\right)\\
&=\frac{x(x-s)}{(x-\alpha)(x-\beta)}C\\
&\qquad\cdot\F98{x,1+\frac x2,\alpha,\beta,x-w+\gamma,x-w+\delta,1+w-t,1-y+w-s,x+y}{\frac x2,1+x-\alpha,1+x-\beta,1+w-\gamma,1+w-\delta,x-w+t,x+y+s-w,1-y}{1},
\end{align*}
which proves (i). The last equality uses
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
u\left(\frac 1{(n+\alpha)(n+\beta)}-\frac 1{(n+x-\alpha)(n+x-\beta)}\right)&=\frac{x(x-s)}{(x-\alpha)(x-\beta)}\frac{(2n+x)\alpha\beta(x-\alpha)(x-\beta)}{x(n+\alpha)(n+\beta)(n+x-\alpha)(n+x-\beta)}.
\end{align*}
\endgroup
For (ii), the initial identity gives
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\xi\left(\left(Y\frac 1{1+Xw+Y(w-s)}X\right)^n\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\\
&=\sum_{0\leq m}v^m\xi\left(\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\\
&\qquad+u\sum_{0\leq r,m}v^m\xi\left(\left(uYX\frac 1{1+Xw}-(w-s)Y\frac 1{1+Xw}\right)^r\right.\\*
&\qquad\qquad\left.\cdot YX\frac{1}{1+Xw}\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\\
&=\sum_{0\leq m}v^m\xi^+\left(\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\sum_{0\leq n}(-v)^n\xi^-\left(\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^n\bigg|x,y\right)\\
&\qquad+u\sum_{0\leq r,m}v^m\xi^+\left(\left(uYX\frac 1{1+Xw}-(w-s)Y\frac 1{1+Xw}\right)^r\right.\\*
&\qquad\qquad\left.\cdot YX\frac{1}{1+Xw}\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\\
&\qquad\cdot\sum_{0\leq n}(-v)^n\xi^-\left(\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^n\bigg|x,y\right)\\
&\qquad-u\sum_{0\leq n}\xi^+\left(\left(uYX\frac 1{1+Xw}-(w-s)Y\frac 1{1+Xw}\right)^n\bigg|x,y\right)\\
&\qquad\cdot\sum_{0\leq r,m}(-v)^m\xi^-\left(\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\right.\\*
&\qquad\qquad\left.\cdot YX\frac{1}{1+Xw}\left((w-s)Y\frac 1{1+Xw}-uYX\frac 1{1+Xw}\right)^r\bigg|x,y\right)\\
&=\sum_{0\leq n,m}u^nv^m\xi^+\left(\left(Y\frac 1{1+Xw+Y(w-s)}X\right)^n\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\\
&\qquad\cdot\sum_{0\leq n}(-v)^n\xi^-\left(\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^n\bigg|x,y\right)\\
&\qquad-u\sum_{0\leq n}\xi^+\left(\left(uYX\frac 1{1+Xw}-(w-s)Y\frac 1{1+Xw}\right)^n\bigg|x,y\right)\\
&\qquad\cdot\sum_{0\leq r,m}(-v)^m\xi^-\left(\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\right.\\*
&\qquad\qquad\left.\cdot YX\frac{1}{1+Xw}\left((w-s)Y\frac 1{1+Xw}-uYX\frac 1{1+Xw}\right)^r\bigg|x,y\right).
\end{align*}
\endgroup
The argument used in (i) gives
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\sum_{0\leq n}\xi^+\left(\left(uYX\frac 1{1+Xw}-(w-s)Y\frac 1{1+Xw}\right)^n\bigg|x,y\right)\\
&=\frac{\Gamma(1+w)\Gamma(x-\alpha)\Gamma(x-\beta)\Gamma(1-y)\Gamma(x+y+s-w)}{\Gamma(1+\alpha)\Gamma(1+\beta)\Gamma(x)\Gamma(x-w)\Gamma(1-y+w-s)\Gamma(x+y)}\\
&\sum_{0\leq n}(-v)^n\xi^-\left(\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^n\bigg|x,y\right)\\
&=\frac{\Gamma(y+w-\gamma)\Gamma(y+w-\delta)\Gamma(x+y-w)\Gamma(x+y-w+t)}{\Gamma(y+w)\Gamma(y+w-t)\Gamma(x+y-w+\gamma)\Gamma(x+y-w+\delta)}\\
&\sum_{0\leq r,m}(-v)^m\xi^-\left(\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^mYX\frac{1}{1+Xw}\left((w-s)Y\frac 1{1+Xw}-uYX\frac 1{1+Xw}\right)^r\bigg|x,y\right)\\
&=\frac{(x-s)(y+w-t)}{(y+w-\gamma)(y+w-\delta)}\frac{\Gamma(1+x+2y)\Gamma(1+w-s)\Gamma(x+y)\Gamma(y+\alpha)\Gamma(y+\beta)\Gamma(x+y-w)}{\Gamma(1+y)\Gamma(y+w)\Gamma(1+x+y-\alpha)\Gamma(1+x+y-\beta)\Gamma(x+2y+s-w)}\\
&\qquad\cdot\F98{\begin{gathered}x+2y,1+\frac{x+2y}2,x+y,y+\alpha,y+\beta,\\[-2pt]1+w-s,x+y-w+\gamma,x+y-w+\delta,1+y+w-t\end{gathered}}{[4pt]\begin{gathered}\frac{x+2y}2,1+y,1+x+y-\alpha,1+x+y-\beta,\\[-2pt]x+2y+s-w,1+y+w-\gamma,1+y+w-\delta,x+y-w+t\end{gathered}}1.
\end{align*}
\endgroup
Substituting these expressions and using (i) proves the desired identity.
\end{proof}

Define the anti-automorphism $\tau:\mathfrak{H}\to \mathfrak{H}$ by $\tau(X)\coloneqq Y, \tau(Y)\coloneqq X$. We need the following lemma to derive Bailey's four-term transformation.
\begin{Lem}\label{lem:bailey}
For nonnegative integers $m,n$, the following identity holds as a formal power series in $s,t,u,v,w$:
\begin{align*}
&\tau\Delta_w\left(\left(Y\frac 1{1+Xw+Y(w-s)}X\right)^n\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\right)\\
&=\left(Y\frac 1{1+Xw+Y(w-t)}X\right)^m\left(YX\frac 1{1+X(w-s)}\frac 1{1+Xw}\right)^n.
\end{align*}

\end{Lem}

\begin{proof}
A direct calculation gives
\begin{align*}
\tau\Delta_w\left(Y\frac 1{1+Xw+Y(w-s)}X\right)=YX\frac 1{1+X(w-s)}\frac 1{1+Xw}.
\end{align*}
Using this identity and $\tau\Delta_w=\Delta_w^{-1}\tau$, we interchange $s,t$ to obtain
\begin{align*}
\tau\Delta_w\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)=Y\frac 1{1+Xw+Y(w-t)}X.
\end{align*}
This gives the desired identity.
\end{proof}

We can now prove Bailey's four-term transformation.
\begin{proof}[Proof of Theorem \ref{thm:bailey}]
Apply Theorem \ref{thm:duality} and Theorem \ref{thm:delta_derivation} to Lemma \ref{lem:bailey}, multiply the resulting identities by $u^nv^m$ and sum to obtain
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\xi\left(\left(Y\frac 1{1+Xw+Y(w-s)}X\right)^n\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m\bigg|x,y\right)\\
&=\sum_{0\leq n,m}u^nv^m\xi\left(\left(Y\frac 1{1+Xw+Y(w-t)}X\right)^m\left(YX\frac 1{1+X(w-s)}\frac 1{1+Xw}\right)^n\bigg|y+w,x-w\right).
\end{align*}
Applying Theorem \ref{thm:9f8} to both sides expresses them in terms of ${}_9F_8$. Set
\[
(a,b,c,d,e,f,g,h)=(x,x+y,\alpha,\beta,1-y+w-s,x-w+\gamma,x-w+\delta,1+w-t)
\]
and rewrite the result in terms of $a,b,c,d,e,f,g,h$. These parameters range over all tuples satisfying the balancing condition in Theorem \ref{thm:bailey}, which proves the transformation.
\end{proof}

Taking limits in Theorem \ref{thm:9f8} gives the following result.
\begin{Cor}\label{cor:hyp}
Let $\alpha,\beta,\gamma,\delta$ satisfy
\[
\alpha+\beta=s,\quad\alpha\beta=u,\quad \gamma+\delta=t,\quad\gamma\delta=v.
\]
Also put
\[
W(s,t,u,v,w)\coloneqq \sum_{0\leq n,m}u^nv^m\left(Y\frac 1{1+Xw+Y(w-s)}X\right)^n\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m.
\]

\begin{enumerate}[(i)]
\item As formal power series in $s,t,u,v,w$, we have
\begin{align*}
\lambda^+\left(W(s,t,u,v,w)|x\right)&=\frac{\Gamma(1+w)\Gamma(1+w-t)}{\Gamma(1+w-\gamma)\Gamma(1+w-\delta)}\F43{\alpha,\beta,1+w-t,1-x+w-s}{1+w-\gamma,1+w-\delta,1-x}1\\
\chi^+(W(s,t,u,v,w)|x)&=\frac{\Gamma(1+w)\Gamma(1+w-t)}{\Gamma(1+w-\gamma)\Gamma(1+w-\delta)}\F43{\alpha,\beta,1+w-t,x}{1+w-\gamma,1+w-\delta,x+s-w}1.
\end{align*}

\item As formal power series in $s,t,u,v,w$, we have
\begin{align*}
&\xi(W(s,t,u,v,w)|x)\\
&=\frac{x(x-s)}{(x-\alpha)(x-\beta)}\frac{\Gamma(1+w)\Gamma(1+w-t)\Gamma(x-w+\gamma)\Gamma(x-w+\delta)}{\Gamma(1+w-\gamma)\Gamma(1+w-\delta)\Gamma(x-w)\Gamma(x-w+t)}\\
&\qquad\cdot\F76{x,1+\frac x2,\alpha,\beta,x-w+\gamma,x-w+\delta,1+w-t}{\frac x2,1+x-\alpha,1+x-\beta,1+w-\gamma,1+w-\delta,x-w+t}1\\
&\lambda(W(s,t,u,v,w)|x)\\
&=\frac{\Gamma(1+w)\Gamma(1+w-t)\Gamma(x+w-\gamma)\Gamma(x+w-\delta)}{\Gamma(1+w-\gamma)\Gamma(1+w-\delta)\Gamma(x+w)\Gamma(x+w-t)}\F43{\alpha,\beta,1+w-t,1-x+w-s}{1+w-\gamma,1+w-\delta,1-x}1\\
&\qquad+\frac{x+w-t}{(x+w-\gamma)(x+w-\delta)}\frac{\Gamma(-x)\Gamma(1+w)\Gamma(1+w-s)\Gamma(x+\alpha)\Gamma(x+\beta)}{\Gamma(x)\Gamma(x+w)\Gamma(1-x+w-s)\Gamma(\alpha)\Gamma(\beta)}\\
&\qquad\cdot\F43{x+\alpha,x+\beta,1+w-s,1+x+w-t}{1+x,1+x+w-\gamma,1+x+w-\delta}1\\
&\chi(W(s,t,u,v,w)|x)\\
&=\frac{\Gamma(1+w)\Gamma(1+w-t)\Gamma(x-w)\Gamma(x-w+t)}{\Gamma(1+w-\gamma)\Gamma(1+w-\delta)\Gamma(x-w+\gamma)\Gamma(x-w+\delta)}\F43{\alpha,\beta,1+w-t,x}{1+w-\gamma,1+w-\delta,x+s-w}1\\
&\qquad+\frac{\Gamma(1+w)\Gamma(1+w-s)\Gamma(x-w)\Gamma(x+s-w)}{\Gamma(\alpha)\Gamma(\beta)\Gamma(1+x-\alpha)\Gamma(1+x-\beta)}\F43{x,1+w-s,x-w+\gamma,x-w+\delta}{1+x-\alpha,1+x-\beta,x-w+t}1\\
&\zeta(W(s,t,u,v,w))=\frac{\Gamma(1+w)\Gamma(1+w-t)}{\Gamma(1+w-\gamma)\Gamma(1+w-\delta)}\F32{\alpha,\beta,1+w-t}{1+w-\gamma,1+w-\delta}1.
\end{align*}

\end{enumerate}
\end{Cor}

\subsection{Algebraic structure}\label{subsec:algebra}
Let $k$ be a nonnegative integer. Write $I_0(k)$ for the set of admissible indices of weight $k$ and put
\begin{align*}
\calZ_k^{x,y}&\coloneqq \mathrm{span}_\QQ\{\xi(\bk|x,y);\bk\in I_0(k)\}\\
\calZ_k^{f,x}&\coloneqq \mathrm{span}_\QQ\{f(\bk|x);\bk\in I_0(k)\},\qquad f\in\{\xi,\lambda,\chi\}\\
\calZ_k&\coloneqq \mathrm{span}_\QQ\{\zeta(\bk);\bk\in I_0(k)\}.
\end{align*}
Define the formal direct sums
\begin{align*}
\calZ^{x,y}&\coloneqq \bigoplus_{0\leq k}\calZ_k^{x,y},\quad \calZ^{f,x}\coloneqq \bigoplus_{0\leq k}\calZ_k^{f,x},\qquad f\in\{\xi,\lambda,\chi\}\\
\calZ&\coloneqq \bigoplus_{0\leq k}\calZ_k.
\end{align*}
Here
\[
\xi(\bk|x,y),\quad f(\bk|x),\qquad f\in\{\xi,\lambda,\chi\}
\]
are regarded as functions of $x,y$ or $x$, as appropriate. Duality gives $\calZ_k^{\xi,x}=\calZ_k^{\lambda,x}$. In the one-variable case we have the following result.
\begin{Prop}
For $f\in\{\xi,\lambda,\chi\}$, the space $\calZ^{f,x}$ is a graded $\QQ$-algebra. In other words, for nonnegative integers $k,l$,
\[
\calZ_k^{f,x}\calZ_l^{f,x}\subset \calZ_{k+l}^{f,x}.
\]

\end{Prop}

\begin{proof}
For $\xi$ the claim follows from Proposition \ref{prop:harmonic}. For $\lambda$ it follows from $\calZ_k^{\xi,x}=\calZ_k^{\lambda,x}$. For $\chi$, the case $n=2$ of Theorem \ref{thm:kawashima}~(ii) gives, for indices $\bk,\bl$,
\[
\chi^{\star}((\bk^{\vee})_{\up}|x)\chi^{\star}((\bl^{\vee})_{\up}|x)=-\chi(((\bk\star\bl)^{\vee})^{\star}\circledast (1,1)|x),
\]
which proves the claim.
\end{proof}

We conjecture the following generalization.
\begin{Conj}\label{conj:algebra}
The space $\calZ^{x,y}$ is a graded $\QQ$-algebra. In other words, for nonnegative integers $k,l$,
\[
\calZ_k^{x,y}\calZ_l^{x,y}\subset \calZ_{k+l}^{x,y}.
\]

\end{Conj}

Zagier's dimension conjecture for multiple zeta values \cite{za} asserts that the generating function for the dimensions of $\calZ_k$ is
\[
\sum_{0\leq k}(\dim_{\QQ}\calZ_k)t^k=\frac 1{1-t^2-t^3}.
\]
Numerical experiments suggest that the dimensions are given by
\begin{align*}
\sum_{0\leq k}(\dim_{\QQ}\calZ_k^{\xi,x})t^k&\overset{\text{?}}=1+t^2+2t^3+3t^4+5t^5+9t^6+14t^7+24t^8+39t^9+64t^{10}+105t^{11}+170t^{12}\\
&\qquad+279t^{13}+453t^{14}+735t^{15}+1195t^{16}+1939t^{17}+3143t^{18}+5097t^{19}+8258t^{20}\\
&\qquad\qquad+13378t^{21}+21668t^{22}+35086t^{23}+56807t^{24}+\cdots\\
\sum_{0\leq k}(\dim_{\QQ}\calZ_k^{\chi,x})t^k&\overset{\text{?}}=1+t^2+t^3+2t^4+3t^5+5t^6+8t^7+13t^8+21t^9\\
&\qquad+34t^{10}+55t^{11}+89t^{12}+144t^{13}+233t^{14}+377t^{15}+610t^{16}+\cdots\\
\sum_{0\leq k}(\dim_{\QQ}\calZ_k^{x,y})t^k&\overset{\text{?}}=1+t^2+2t^3+3t^4+5t^5+10t^6+16t^7+30t^8+51t^9\\
&\qquad+90t^{10}+158t^{11}+277t^{12}+482t^{13}+847t^{14}+1476t^{15}+\cdots.
\end{align*}
Put
\[
\OO(u)\coloneqq \frac{u^3}{1-u^2},\quad\SS(u)\coloneqq \frac{u^{12}}{(1-u^4)(1-u^6)}.
\]
We make the following conjecture for the one-variable functions $\xi$ and $\chi$.
\begin{Conj}\label{conj:chi_dim}
As a formal power series in $t$, we have
\begin{align*}
\sum_{0\leq k}(\dim_{\QQ}\calZ_k^{\xi,x})t^k&=\frac{1-t^2+t^4}{(1+t)(1-t-t^2)(1-\OO(t)+\SS(t))}\\
\sum_{0\leq k}(\dim_{\QQ}\calZ_k^{\chi,x})t^k&=\frac{1-t}{1-t-t^2}.
\end{align*}
\end{Conj}
By duality, the first identity also gives the dimension generating function for $\calZ_k^{\lambda,x}$.
It agrees through weight~$24$ with the totals in Tables~\ref{tab:xi-x-depth-dimensions} and~\ref{tab:lambda-x-depth-dimensions}.
The second identity is suggested by the correspondence between $\chi$ and $\zeta^{\diamondsuit}$ in Section~\ref{sec:finite_sum}.
The following conjecture concerns the relations for the two-variable function $\xi(\bk|x,y)$.

\begin{Conj}\label{conj:all_relations}
For a positive integer $n$ and a nonempty index $\bk$, put
\[
A_n(\bk)\coloneqq (\bk^{\vee})^{\star}\circledast(\{1\}^n).
\]
Let $\calI_0$ be the $\QQ$-algebra of formal $\QQ$-linear combinations of admissible indices equipped with the harmonic product, and let its symmetric algebra be
\[
\calT_0\coloneqq \mathrm{Sym}_{\QQ}(\calI_0).
\]
For admissible indices $\bk_1,\dots,\bk_r$, set
\[
\partial_1(\bk_1\otimes\cdots\otimes\bk_r)=\sum_{i=1}^r\bk_1\otimes\cdots\otimes \partial_1(\bk_i)\otimes\cdots\otimes \bk_r.
\]
This defines a derivation $\partial_1$ and makes $\calT_0$ a differential algebra. Here $\partial_1$ acts on indices via the identification of indices with words. In $\calT_0$, consider the elements indexed by an admissible index $\bk$ and an index $\bl$ of maximal height,
\begin{align*}
&\bk\otimes \bl-\bk*\bl,\quad \bk^{\dagger}\otimes \bl^\dagger-(\bk*\bl)^{\dagger}
\end{align*}
together with the following elements indexed by a nonempty index $\bk$ and a nonempty index $\bl$ of maximal height:
\[
A_1(\bk\star \bl), \quad A_1(\bk)\otimes A_1(\bl)+A_2(\bk\star\bl).
\]
Let $\frakR$ denote the differential ideal generated by these elements. Then
\[
\ker \xi(\cdot|x,y)=\frakR\cap \calI_0.
\]
The map $\xi(\cdot|x,y)$ in this equality has domain $\calI_0$.
\end{Conj}

For $f\in\{\xi,\lambda\}$ and $0\leq d\leq k$, let
$\calF_d\calZ_k^{f,x}$ be the $\QQ$-vector space spanned by the functions
$f(\bk|x)$ at admissible indices of weight $k$ and depth at most $d$. Put
\[
\gr_d\calZ_k^{f,x}\coloneqq
\calF_d\calZ_k^{f,x}/\calF_{d-1}\calZ_k^{f,x},
\qquad
\calF_{-1}\calZ_k^{f,x}\coloneqq 0.
\]

Rank computations over finite fields give estimates for $\dim_\QQ\gr_d\calZ_k^{f,x}$ listed in Tables \ref{tab:xi-x-depth-dimensions} and \ref{tab:lambda-x-depth-dimensions}.

\section{Symmetric analogues}\label{sec:symmetric}
For an index $\bk$, let $\zeta^*(\bk;T)$ be the harmonic regularization polynomial with $\zeta^*(1;T)\coloneqq T$. For an index $\bk=(k_1,\dots,k_r)$, we define the refined symmetric multiple zeta value by
\[
\zeta_{\mathcal{RS}}(\bk)\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\zeta^*(k_1,\dots,k_i;T-\pi i)\zeta^*(k_r,\dots,k_{i+1};T).
\]
These values first appeared, in essence, in the work of Bachmann--Takeyama--Tasaka \cite{btt} as a refinement of the symmetric multiple zeta values introduced by Kaneko--Zagier \cite{kz}. Our notation $\zeta_{\mathcal{RS}}$ follows Hirose \cite{hi1}. The definition is independent of $T$ \cite[Corollary 12]{hi1}.
\subsection{Definitions}\label{subsec:sym_definition}
We retain the notation $\ZZ_{x,y}^+,\prec^+$ from Section \ref{sec:relation}. Set $\ZZ_{x,y}^{\calS,-}\coloneqq \ZZ\sqcup\ZZ_{-x}\sqcup\ZZ_y\sqcup\ZZ_{-x-y}$ and define the total order $\prec_{\calS}^-$ on $\ZZ_{x,y}^{\calS,-}$ by requiring that, for each $n\in\ZZ$,
\begin{align*}
n\prec_{\calS}^- n+1-x-y\prec_{\calS}^- n+y\prec_{\calS}^- n+1-x\prec_{\calS}^- n+1.
\end{align*}
Let $\triangleleft_{\calS}^-$ denote the relation obtained by allowing equality on $\ZZ_{-x}\sqcup\ZZ_{-x-y}$. For an index $\bk=(k_1,\dots,k_r)$, we define
\begin{align*}
\xi_{\mathcal{RS}}^-(\bk|x,y)&\coloneqq \zeta^{\prec_{\calS}^-}(S_{-x,-x-y}(z_{k_1,x,y}^{\calS,-}\cdots z_{k_r,x,y}^{\calS,-}))=\sum_{\substack{0\triangleleft_{\calS}^- n_1\triangleleft_{\calS}^-\cdots\triangleleft_{\calS}^- n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^{\calS,-}}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\calS,-}(n_i)}{n_i^{k_i}}\\
\xi_{\mathcal{RS}}(\bk|x,y)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\xi^+(k_1,\dots,k_i|x,y)\xi^-_{\mathcal{RS}}(k_r,\dots,k_{i+1}|x,y),
\end{align*}
where
\begin{align*}
z_{k,x,y}^{\calS,-}&\coloneqq z_k+(-1)^{k-1}z_{k,-x}-\delta_{k,1}(z_{k,y}+z_{k,-x-y})\\
\epsilon_k^{\calS,-}(n)&\coloneqq \begin{cases}
1,& n\in\ZZ\\
(-1)^{k-1} &n\in\ZZ_{-x}\\
-\delta_{k,1}&n\in\ZZ_y\sqcup\ZZ_{-x-y}
\end{cases}.
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$, we define
\begin{align*}
\xi_{\mathcal{RS}}(\bk|x)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\xi(k_1,\dots,k_i|x)\xi(k_r,\dots,k_{i+1}|1-x)\\
\lambda_{\mathcal{RS}}(\bk|x)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\lambda^+(k_1,\dots,k_i|x)\lambda^+(k_r,\dots,k_{i+1}|1-x)\\
\chi_{\mathcal{RS}}(\bk|x)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^+(k_1,\dots,k_i|x)\chi^+(k_r,\dots,k_{i+1}|1-x).
\end{align*}
These definitions give the reversal formulas
\begin{align*}
\xi_{\mathcal{RS}}(\overleftarrow{\bk}|x)&=(-1)^{\wt(\bk)}\xi_{\mathcal{RS}}(\bk|1-x)\\
\lambda_{\mathcal{RS}}(\overleftarrow{\bk}|x)&=(-1)^{\wt(\bk)}\lambda_{\mathcal{RS}}(\bk|1-x)\\
\chi_{\mathcal{RS}}(\overleftarrow{\bk}|x)&=(-1)^{\wt(\bk)}\chi_{\mathcal{RS}}(\bk|1-x).
\end{align*}
In two variables the corresponding reversal identity can fail, as the following inequality indicates.
\begin{align*}
\xi_{\mathcal{RS}}(\overleftarrow{\bk}|x,y)&\neq (-1)^{\wt(\bk)}\xi_{\mathcal{RS}}(\bk|1-x,1-y).
\end{align*}
\begin{Prop}\label{prop:limit_rs}
For an index $\bk$, we have
\begin{align*}
\lim_{y\to i\infty}\xi_{\mathcal{RS}}(\bk|x,y)&=\xi_{\mathcal{RS}}(\bk|x)\\
\lim_{y\to i\infty}\xi_{\mathcal{RS}}(\bk|y,x)&=\lambda_{\mathcal{RS}}(\bk|x)\\
\lim_{y\to i\infty}\xi_{\mathcal{RS}}(\bk|x-y,y)&=\chi_{\mathcal{RS}}(\bk|x)\\
\lim_{x\to i\infty}\xi_{\mathcal{RS}}(\bk|x)=\lim_{x\to i\infty}\lambda_{\mathcal{RS}}(\bk|x)&=\zeta_{\mathcal{RS}}(\bk)\\
\lim_{x\to i\infty}\chi_{\mathcal{RS}}(\bk|x)&=\overline{\zeta_{\mathcal{RS}}(\bk)}.
\end{align*}
\end{Prop}

\begin{proof}
The first three identities follow as in Proposition \ref{prop:limit}. For the fourth, first suppose that $\bk$ is admissible. Passing to the limit term by term gives
\begin{align*}
\lim_{x\to i\infty}\xi(\bk|x)&=\zeta(\bk).
\end{align*}
For $\bk=(1)$, the asymptotic behavior as $x\to i\infty$ is given by
\begin{align*}
\xi(1|x)&=\sum_{0\leq n}\left(\frac 1{n+x}-\frac 1{n+1}\right)=-\gamma-\psi(x)=-\gamma-\ln x+O\left(\frac 1x\right).
\end{align*}
Since $\xi(\bk|x)$ satisfies the harmonic relations, for an arbitrary index $\bk$ we obtain
\begin{align*}
\xi(\bk|x)&=\zeta^*(\bk;-\gamma-\ln x)+O\left(\frac{\ln^r x}x\right).
\end{align*}
Making the substitution $x\mapsto 1-x$ gives
\begin{align*}
\xi(\bk|1-x)&=\zeta^*(\bk;-\gamma-\ln(-x))+O\left(\frac{\ln^r x}x\right).
\end{align*}
Here $x$ lies in the upper half-plane, so $\ln(-x)=\ln x-\pi i$. Thus, for an index $\bk=(k_1,\dots,k_r)$, as $x\to i\infty$ we obtain
\begin{align*}
\xi_{\mathcal{RS}}(\bk|x)&=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\zeta^*(k_1,\dots,k_i;-\gamma-\ln x)\zeta^*(k_r,\dots,k_{i+1};-\gamma-\ln x+\pi i)+O\left(\frac{\ln^r x}x\right)\\
&=\zeta_{\mathcal{RS}}(\bk)+O\left(\frac{\ln^r x}x\right),
\end{align*}
as claimed. For the fifth and sixth identities, we likewise have, as $x\to i\infty$,
\begin{align*}
\lambda^+(1|x)&=\gamma+\psi(1-x)=\gamma+\ln(-x)+O\left(\frac{1}{x}\right)\\
\chi^+(1|x)&=\gamma+\psi(x)=\gamma+\ln x+O\left(\frac{1}{x}\right),
\end{align*}
which gives
\begin{align*}
\lambda^+(\bk|x)&=\zeta^*(\bk;\gamma+\ln(-x))+O\left(\frac{\ln^r x}x\right)\\
\chi^+(\bk|x)&=\zeta^*(\bk;\gamma+\ln x)+O\left(\frac{\ln^r x}x\right).
\end{align*}
The same argument now proves both identities.
\end{proof}

The argument of Proposition \ref{prop:harmonic} and Lemma \ref{lem:harmonic_y} gives the following harmonic relations.
\begin{Prop}[Harmonic relations]\label{prop:sym_harmonic}
The following statements hold.
\begin{enumerate}[(i)]
\item For an index $\bk$ and an index $\bl$ of maximal height, we have
\begin{align*}
\xi_{\mathcal{RS}}(\bk|x,y)\xi_{\mathcal{RS}}(\bl|x,y)&=\xi_{\mathcal{RS}}(\bk*\bl|x,y)\\
\lambda_{\mathcal{RS}}(\bk|x)\lambda_{\mathcal{RS}}(\bl|x)&=\lambda_{\mathcal{RS}}(\bk*\bl|x)\\
\chi_{\mathcal{RS}}(\bk|x)\chi_{\mathcal{RS}}(\bl|x)&=\chi_{\mathcal{RS}}(\bk*\bl|x).
\end{align*}
\item For indices $\bk,\bl$, we have
\begin{align*}
\xi_{\mathcal{RS}}(\bk|x)\xi_{\mathcal{RS}}(\bl|x)&=\xi_{\mathcal{RS}}(\bk*\bl|x).
\end{align*}
\item For an index $\bk$, we have
\begin{align*}
\xi_{\mathcal{RS}}(\bk|x,y)\xi_{\mathcal{RS}}(1|x,y)&=\xi_{\mathcal{RS}}(\bk*(1)|x,y)-\frac{\partial}{\partial y}\xi_{\calRS}(\bk|x,y)\\
\lambda_{\mathcal{RS}}(\bk|x)\lambda_{\mathcal{RS}}(1|x)&=\lambda_{\mathcal{RS}}(\bk*(1)|x)-\frac{d}{dx}\lambda_{\calRS}(\bk|x)\\
\chi_{\mathcal{RS}}(\bk|x)\chi_{\mathcal{RS}}(1|x)&=\chi_{\mathcal{RS}}(\bk*(1)|x)-\frac{d}{dx}\chi_{\calRS}(\bk|x).
\end{align*}
\end{enumerate}
\end{Prop}

For an index $\bk$, we have
\begin{align*}
\xi_{\mathcal{RS}}^{\star}(\bk|x,y)&\coloneqq \sum_{\bl\preceq\bk}\xi_{\mathcal{RS}}(\bl|x,y)\\
f_{\mathcal{RS}}^{\star}(\bk|x)&\coloneqq \sum_{\bl\preceq\bk}f_{\mathcal{RS}}(\bl|x),\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
Although $\lambda_{\calRS},\chi_{\calRS}$ and the two-variable function $\xi_{\calRS}$ do not respect the harmonic product for arbitrary indices, they satisfy the following relations.
\begin{Prop}\label{prop:sym_antipode}
For an index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
\sum_{i=0}^r(-1)^i\xi_{\calRS}(k_1,\dots,k_i|x,y)\xi_{\calRS}^{\star}(k_r,\dots,k_{i+1}|x,1-x-y)=\delta_{r,0}\\
\sum_{i=0}^r(-1)^i\lambda_{\calRS}(k_1,\dots,k_i|x)\chi_{\calRS}^{\star}(k_r,\dots,k_{i+1}|1-x)=\delta_{r,0}.
\end{align*}
Moreover, if $\bk$ has no consecutive ones, then
\begin{align*}
\xi_\calRS(\bk|x,y)&=\xi_\calRS(\bk|x,1-x-y)\\
\lambda_\calRS(\bk|x)&=\chi_\calRS(\bk|1-x).
\end{align*}
\end{Prop}

\begin{proof}
It suffices to prove the two-variable identities, since the one-variable identities follow by taking limits. For the first assertion, it suffices to prove
\begin{align*}
\sum_{i=0}^r(-1)^i\xi^+(k_1,\dots,k_i|x,y)\xi^{+,\star}(k_r,\dots,k_{i+1}|x,1-x-y)&=\delta_{r,0}\\
\sum_{i=0}^r(-1)^i\xi_{\calRS}^-(k_1,\dots,k_i|x,y)\xi_{\calRS}^{-,\star}(k_r,\dots,k_{i+1}|x,1-x-y)&=\delta_{r,0}.
\end{align*}
The first identity follows from the algebraic identity
\begin{align*}
S((-1)^{\dep}S_{x,x+y}(z_{k_1,x,y}^+\cdots z_{k_r,x,y}^+))&=(-1)^rS_{0,1-y}(z_{k_1,x,y}^+\cdots z_{k_r,x,y}^+)\\
&=(-1)^r\sum_{(l_1,\dots,l_s)\preceq(k_1,\dots,k_r)}S_{x,1-y}(z_{l_1,x,1-x-y}^+\cdots z_{l_s,x,1-x-y}^+),
\end{align*}
and the proof of the second is similar. For the second assertion, suppose that $\bk$ has no consecutive ones. In the sum over $\ZZ_{x,y}^+$, allowing equality on $\ZZ_{-y},\ZZ_{x+y}$ has no effect, and hence
\[
\xi^+(\bk|x,y)=\xi^+(\bk|x,1-x-y).
\]
Similarly,
\[
\xi_{\calRS}^-(\bk|x,y)=\xi_{\calRS}^-(\bk|x,1-x-y),
\]
and the desired identity follows.
\end{proof}

Let $k$ be a nonnegative integer. Denote by $I(k)$ the set of all indices of weight $k$, and set
\begin{align*}
\calZ_{\calRS,k}^{x,y}&\coloneqq \mathrm{span}_\QQ\{\xi_{\calRS}(\bk|x,y);\bk\in I(k)\}\\
\calZ_{\calRS,k}^{f,x}&\coloneqq \mathrm{span}_\QQ\{f_{\calRS}(\bk|x);\bk\in I(k)\},\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
Here we regard
\begin{align*}
\xi_{\calRS}(\bk|x,y),\quad f_{\calRS}(\bk|x),\qquad f\in\{\xi,\lambda,\chi\}
\end{align*}
as functions of $x,y$ and of $x$, respectively. For a nonnegative integer $k$, set
\begin{align*}
\calJ_{\calRS,k}^{x,y}&\coloneqq \sum_{n=1}^{\lfloor\frac k2\rfloor}\pi^{2n}\calZ_{\calRS,k-2n}^{x,y}\\
\calJ_{\calRS,k}^{f,x}&\coloneqq \pi^{2}\calZ_{\calRS,k-2}^{f,x},\qquad f\in\{\xi,\lambda,\chi\},
\end{align*}
with $\calZ_{\calRS,k}^{f,x}\coloneqq 0$ for negative integers $k$. Since
\begin{align*}
\lambda_{\calRS}(2|x)=\chi_{\calRS}(2|x)=\frac{\pi^2}3,
\end{align*}
the harmonic relations give, for each index $\bk$,
\begin{align*}
\frac{\pi^2}{3}\lambda_{\calRS}(\bk|x)&=\lambda_{\calRS}(\bk*(2)|x)\\
\frac{\pi^2}{3}\chi_{\calRS}(\bk|x)&=\chi_{\calRS}(\bk*(2)|x).
\end{align*}
Together with Theorem \ref{thm:sym_duality}, proved below, this yields
\[
\calJ_{\calRS,k}^{f,x}\subset \calZ_{\calRS,k}^{f,x},\qquad f\in\{\xi,\lambda,\chi\}.
\]
For an index $\bk$ of nonnegative weight $k$, set
\begin{align*}
\xi_{\calS}(\bk|x,y)&\coloneqq (\xi_{\calRS}(\bk|x,y)\bmod \calJ_{\calRS,k}^{x,y})\in \calZ_{\calS,k}^{x,y}\coloneqq \frac{\calZ_{\calRS,k}^{x,y}}{\calZ_{\calRS,k}^{x,y}\cap \calJ_{\calRS,k}^{x,y}}\\
f_{\calS}(\bk|x)&\coloneqq (f_{\calRS}(\bk|x)\bmod \calJ_{\calRS,k}^{f,x})\in \calZ_{\calS,k}^{f,x}\coloneqq \frac{\calZ_{\calRS,k}^{f,x}}{\calJ_{\calRS,k}^{f,x}},\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
These are analogues of the usual symmetric multiple zeta value
\begin{align*}
\zeta_{\calS}(\bk)&\coloneqq \zeta_{\calRS}(\bk)\bmod \pi i.
\end{align*}
If $F(x,y)\in \calJ_{\calRS,k}^{x,y}$, then Proposition \ref{prop:limit_rs} gives
\begin{align*}
\lim_{y\to i\infty}F(x,y)\in \calJ_{\calRS,k}^{\xi,x}.
\end{align*}
Thus the operation $\lim_{y\to i\infty}$ induces the map
\begin{align*}
\xi_{\calS}(\bk|x,y)\mapsto \xi_{\calS}(\bk|x).
\end{align*}
Specialization to $\lambda_{\calS},\chi_{\calS}$ by taking limits works in the same way. To specialize the one-variable function $\xi_{\calS}$ to $\zeta_{\calS}$, take the corresponding limit to obtain
\begin{align*}
\xi_{\calS}(\bk|x)\mapsto \zeta_{\calRS}(\bk)\bmod{\pi^2},
\end{align*}
and it then suffices to reduce $\mathrm{mod}\,\pi i$. Specialization from $\lambda_{\calS},\chi_{\calS}$ works in the same way.

\subsection{Duality}\label{subsec:sym_duality}

We define the connectors used to prove duality for $\xi_{\mathcal{RS}}(\bk|x,y)$. First, for $n\in\ZZ_{x,y}^+,m\in\ZZ_{1-x-y,y}^+$, define $C^{++}_{x,y}(n,m)$ as follows. For integers $n,m\geq 0$, set
\begin{align*}
C^{++}_{x,y}(n,m)&=\frac{(n+m-1)!}{(n-1)!(m-1)!}\frac{(x)_n(x)_{-m}}{(x)_{n-m}}\\
&\qquad\cdot \frac{(1-x-y)_{-n}(1-x-y)_m}{(1-x-y)_{m-n}}\frac{(1-y)_n(1-y)_m}{(1-y)_{n+m}}\\
C^{++}_{x,y}(n,m+1-x-y)&=\frac{(m+1-x-y)(n+m)}{m(m-n+1-x-y)}C_{x,y}^{++}(n,m)\\
C^{++}_{x,y}(n,m+1-y)&=C^{++}_{x,y}(n,m+1-x)\\
&=\frac{(m+1-x-y)(m+1-y)(n+m)}{m(m-n+1-x-y)(n+m+1-y)}C_{x,y}^{++}(n,m)\\
C^{++}_{x,y}(n+x,m)&=\frac{(n+x)(n+m)}{n(n-m+x)}C^{++}_{x,y}(n,m)\\
C^{++}_{x,y}(n+1-y,m)&=C_{x,y}^{++}(n+x+y,m)=\frac{(n+x)(n+1-y)(n+m)}{n(n+x-m)(n+m+1-y)}C_{x,y}^{++}(n,m)\\
C^{++}_{x,y}(n+x,m+1-x-y)&=-\frac{(n+x)(m+1-x-y)(n+m)}{nm(n+m+1-y)}C_{x,y}^{++}(n,m)\\
C^{++}_{x,y}(n+x,m+1-y)&=C_{x,y}^{++}(n+x,m+1-x)\\
&=-\frac{(n+x)(m+1-x-y)(m+1-y)(n+m)}{nm(m-n+1-x-y)(n+m+1-y)}C_{x,y}^{++}(n,m)\\
C^{++}_{x,y}(n+1-y,m+1-x-y)&=C_{x,y}^{++}(n+x+y,m+1-x-y)\\
&=-\frac{(n+x)(n+1-y)(m+1-x-y)(n+m)}{nm(n-m+x)(n+m+1-y)}C_{x,y}^{++}(n,m)\\
C^{++}_{x,y}(n+1-y,m+1-y)&=C^{++}_{x,y}(n+1-y,m+1-x)=0\\
&=C^{++}_{x,y}(n+x+y,m+1-y)\\
&=C^{++}_{x,y}(n+x+y,m+1-x)=0.
\end{align*}
The definition gives the symmetry $C_{x,y}^{++}(n,m)=C_{1-x-y,y}^{++}(m,n)$ for all $n\in\ZZ_{x,y}^+,m\in\ZZ_{1-x-y,y}^+$.

For $n\in\ZZ_{x,y}^{\calS,-},m\in\ZZ_{1-x-y,y}^+$, define $C^{-+}_{x,y}(n,m)$ by the following formulas.

\begin{align*}
C^{-+}_{x,y}(n,m)&=\frac{n!}{(n-m)!(m-1)!}\frac{(1-x-y)_n(1-x-y)_m}{(1-x-y)_{n+m}}\\
&\qquad\cdot\frac{(y)_{n-m}(1-y)_m}{(y)_n}\frac{(1-x)_{n+m}}{(1-x)_n(1-x)_m}\\
C^{-+}_{x,y}(n,m+1-x-y)&=\frac{(m+1-x-y)(m-n)}{m(n+m+1-x-y)}C_{x,y}^{-+}(n,m)\\
C^{-+}_{x,y}(n,m+1-y)&=C^{-+}_{x,y}(n,m+1-x)\\
&=\frac{(m+1-x-y)(m+1-y)(m-n)}{m(n+m+1-x-y)(m-n+1-y)}C_{x,y}^{-+}(n,m)\\
C^{-+}_{x,y}(n+1-x-y,m)&=C^{-+}_{x,y}(n+y,m)=\frac{n+1-x-y}{n+m+1-x-y}C^{-+}_{x,y}(n,m)\\
C^{-+}_{x,y}(n+1-x-y,m+1-x-y)&=C^{-+}_{x,y}(n+y,m+1-x-y)\\
&=-\frac{(n+1-x-y)(m+1-x-y)}{m(n+m+1-x-y)}C_{x,y}^{-+}(n,m)\\
C^{-+}_{x,y}(n+1-x-y,m+1-y)&=C^{-+}_{x,y}(n+1-x-y,m+1-x)\\
&=C^{-+}_{x,y}(n+y,m+1-y)\\
&=C^{-+}_{x,y}(n+y,m+1-x)=0\\
C^{-+}_{x,y}(n+1-x,m)&=\frac{(n+1-x-y)(n-m+y)}{(n+y)(n+m+1-x-y)}C^{-+}_{x,y}(n,m)\\
C^{-+}_{x,y}(n+1-x,m+1-x-y)&=-\frac{(n+1-x-y)(m+1-x-y)(n+m+1-x)}{m(n+y)(n+m+1-x-y)}C^{-+}_{x,y}(n,m)\\
C^{-+}_{x,y}(n+1-x,m+1-y)&=C^{-+}_{x,y}(n+1-x,m+1-x)\\
&=-\frac{(n+1-x-y)(m+1-x-y)}{m(n+y)}\\
&\qquad\cdot\frac{(m+1-y)(n+m+1-x)}{(n+m+1-x-y)(n+m+2-x-y)}C^{-+}_{x,y}(n,m).
\end{align*}
For $n\in\ZZ_{x,y}^+, m\in\ZZ_{1-x-y,y}^{\calS,-}$, set $C^{+-}_{x,y}(n,m)\coloneqq C^{-+}_{1-x-y,y}(m,n)$. If $0$ occurs in the denominator of a connector, we express the factorials in terms of the gamma function and take the limit. Let $\trianglelefteq_{\calS}^-$ denote the relation obtained from $\prec_{\calS}^-$ by allowing equality on $\ZZ\sqcup\ZZ_{-x-y}$. Below we also use $\ZZ_{1-x-y,y}^+, \ZZ_{1-x-y,y}^{\calS,-}$, with the same notation for the orders and signs $\epsilon$ as for $\ZZ_{x,y}^+, \ZZ_{x,y}^{\calS,-}$.

For nonempty indices $\bk=(k_1,\dots,k_r),\bl=(l_1,\dots,l_s)$, define the connected sum by
\begin{align*}
&Z^{\star}_{\mathcal{RS}}(\bk;\bl|x,y)\\
&\coloneqq \sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_r\\0\prec^+ m_1\trianglelefteq^+\cdots\trianglelefteq^+ m_s\\n_1,\dots,n_r\in\ZZ_{x,y}^+\\m_1,\dots,m_s\in\ZZ_{1-x-y,y}^+}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^{+}(m_i)}{m_i^{l_i}}\right)C^{++}_{x,y}(n_r,m_s)\\
&\qquad+\sum_{b=0}^{s-1}\sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_r\\0\prec^+ m_1\trianglelefteq^+\cdots\trianglelefteq^+ m_b\\0\prec_{\calS}^- m_s\trianglelefteq^-_{\calS}\cdots \trianglelefteq^-_{\calS} m_{b+1}\\n_1,\dots,n_r\in\ZZ_{x,y}^+\\m_1,\dots,m_b\in\ZZ_{1-x-y,y}^+\\m_{b+1},\dots,m_s\in\ZZ_{1-x-y,y}^{\calS,-}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=1}^b\frac{\epsilon_{l_i}^+(m_i)}{m_i^{l_i}}\right)\left(\prod_{i=b+1}^s\frac{(-1)^{l_i}\epsilon_{l_i}^{\calS,-}(m_i)}{m_i^{l_i}}\right)C^{+-}_{x,y}(n_r,m_s)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_a\\0\prec^-_{\calS} n_r\trianglelefteq^-_{\calS}\cdots\trianglelefteq^-_{\calS} n_{a+1}\\0\prec^+ m_1\trianglelefteq^+ \cdots\trianglelefteq^+ m_s\\n_1,\dots,n_a\in\ZZ_{x,y}^+\\n_{a+1},\dots,n_r\in\ZZ_{x,y}^{\calS,-}\\m_1,\dots,m_s\in\ZZ_{1-x-y,y}^+}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=a+1}^r\frac{(-1)^{k_i}\epsilon_{k_i}^{\calS,-}(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^+(m_i)}{m_i^{l_i}}\right)C^{-+}_{x,y}(n_r,m_s).
\end{align*}
The definition gives the symmetry
\[
Z^{\star}_{\mathcal{RS}}(\bk;\bl|x,y)=Z^{\star}_{\mathcal{RS}}(\bl;\bk|1-x-y,y).
\]
To derive the transport relations, we use the following lemma.
\begin{Lem}\label{lem:sym_transport}
\begin{enumerate}[(i)]
\item For $0\prec^+m\in\ZZ_{1-x-y,y}^+$ we have $C_{x,y}^{++}(\infty,m)=C_{x,y}^{-+}(\infty,m)$, and for $0\prec^-_{\calS} n\in\ZZ_{x,y}^{\calS,-}$ we have $C_{x,y}^{-+}(n,\infty)=0$.
\item For $0\prec^+ n\in\ZZ_{x,y}^+,0\prec^+m\in\ZZ_{1-x-y,y}^+$, we have
\[
\sum_{\substack{n\trianglelefteq^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}C_{x,y}^{++}(j,m)=\begin{cases}
-\frac 1m(C_{x,y}^{++}(n,m)-C_{x,y}^{++}(\infty,m)),&m\in\ZZ\\
\frac 1m(C_{x,y}^{++}(n,m)-C_{x,y}^{++}(\infty,m)),&m\in\ZZ_{-x-y}\\
0,&m\in\ZZ_{-x}\sqcup\ZZ_{-y}\\
\end{cases}.
\]
\item For $0\prec_{\calS}^- n\in\ZZ_{x,y}^{\calS,-},0\prec^+m\in\ZZ_{1-x-y,y}^+$, we have
\[
\sum_{\substack{0\prec_{\calS}^- j \trianglelefteq^-_{\calS}n\\j\in\ZZ_{x,y}^{\calS,-}}}\frac{\epsilon_1^{\calS,-}(j)}{j}C_{x,y}^{-+}(j,m)=\begin{cases}
\frac 1mC_{x,y}^{-+}(n,m),&m\in\ZZ\\
-\frac 1mC_{x,y}^{-+}(n,m),&m\in\ZZ_{-x-y}\\
0,&m\in\ZZ_{-x}\sqcup\ZZ_{-y}\\
\end{cases}.
\]
\item For $0\prec^+ n\in\ZZ_{x,y}^+,0\prec^-_{\calS}m\in\ZZ_{1-x-y,y}^{\calS,-}$, we have
\[
\sum_{\substack{n\trianglelefteq^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}C_{x,y}^{+-}(j,m)=\begin{cases}
\frac 1mC_{x,y}^{+-}(n,m),&m\in\ZZ\\
-\frac 1mC_{x,y}^{+-}(n,m),&m\in\ZZ_{x+y}\\
0,&m\in\ZZ_{x}\sqcup\ZZ_{y}\\
\end{cases}.
\]
\end{enumerate}
\end{Lem}

\begin{proof}
For (i), direct calculation gives, for $m\geq 1$,
\begin{align*}
C_{x,y}^{++}(\infty,m)&=C_{x,y}^{-+}(\infty,m)=\frac{(1-x-y,1-y)_m}{(m-1)!(1-x)_m},
\end{align*}
and, for $m\geq 0$,
\begin{align*}
C_{x,y}^{++}(\infty,m+1-x-y)&=C_{x,y}^{-+}(\infty,m+1-x-y)=-\frac{(1-x-y)_{m+1}(1-y)_m}{m!(1-x)_m}\\
C_{x,y}^{++}(\infty,m+1-y)&=C_{x,y}^{-+}(\infty,m+1-y)=0\\
C_{x,y}^{++}(\infty,m+1-x)&=C_{x,y}^{-+}(\infty,m+1-x)=0.
\end{align*}
The same calculation gives $C_{x,y}^{-+}(n,\infty)=0$. For (ii)--(iv), proceed as in Lemma \ref{lem:transport}. The defining formulas show that the differences with respect to $n$ agree. Summing the differences and using the boundary values in (i) gives the identities.
\end{proof}

\begin{Prop}[Transport relations]\label{prop:sym_transport}
For nonempty indices $\bk,\bl$, we have
\begin{align*}
Z^{\star}_{\mathcal{RS}}(\bk_{\to};\bl|x,y)&=-Z^{\star}_{\mathcal{RS}}(\bk;\bl_{\up}|x,y)\\
Z^{\star}_{\mathcal{RS}}(\bk_{\up};\bl|x,y)&=-Z^{\star}_{\mathcal{RS}}(\bk;\bl_{\to}|x,y).
\end{align*}
\end{Prop}

\begin{proof}
By symmetry of the connected sum, it suffices to prove the first identity. Subtract (iii) with $n\to\infty$ from Lemma \ref{lem:sym_transport} (ii) and use $C_{x,y}^{++}(\infty,m)=C_{x,y}^{-+}(\infty,m)$. This gives, for $0\prec^+n\in\ZZ_{x,y}^+,0\prec^+m\in\ZZ_{1-x-y,y}^+$,
\begin{align*}
\sum_{\substack{n\trianglelefteq^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon^+_1(j)}{j}C_{x,y}^{++}(j,m)-\sum_{\substack{0\prec_{\calS}^- j\\j\in\ZZ_{x,y}^{\calS,-}}}\frac{\epsilon^{\calS,-}_1(j)}{j}C_{x,y}^{-+}(j,m)&=\begin{cases}
-\frac{1}{m}C_{x,y}^{++}(n,m),&m\in\ZZ\\
\frac{1}{m}C_{x,y}^{++}(n,m),&m\in\ZZ_{-x-y}\\
0,&m\in\ZZ_{-x}\sqcup\ZZ_{-y}
\end{cases}.
\end{align*}
Combining this with Lemma \ref{lem:sym_transport} (iii) and (iv) proves the claim.
\end{proof}

\begin{Prop}[Boundary conditions]\label{prop:boundary_sym}
For a nonempty index $\bk$, we have
\begin{align*}
Z^{\star}_{\mathcal{RS}}(\bk;1|x,y)&=-\xi^{\star}_{\mathcal{RS}}(\bk|x,y)\\
Z^{\star}_{\mathcal{RS}}(1;\bk|x,y)&=-\xi^{\star}_{\mathcal{RS}}(\bk|1-x-y,y).
\end{align*}
\end{Prop}

\begin{proof}
By symmetry of the connected sum, it suffices to prove the second identity. For $0\prec^+ m\in\ZZ_{1-x-y,y}^+$, adding $\frac 1xC_{x,y}^{++}(x,m)$ to Lemma \ref{lem:sym_transport} (ii) with $n=x$ gives
\begin{align*}
\sum_{\substack{0\prec^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}C_{x,y}^{++}(j,m)&=\begin{cases}
-1+\frac 1mC_{x,y}^{++}(\infty,m),&m\in\ZZ\\
-1-\frac 1mC_{x,y}^{++}(\infty,m),&m\in\ZZ_{-x-y}\\
-1&m\in\ZZ_{-x}\sqcup\ZZ_{-y}
\end{cases}.
\end{align*}
Subtracting Lemma \ref{lem:sym_transport} (iii) with $n\to\infty$ gives, for $0\prec^+ m\in\ZZ_{1-x-y,y}^+$,
\begin{align*}
\sum_{\substack{0\prec^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}C_{x,y}^{++}(j,m)-\sum_{\substack{0\prec_{\calS}^- j\\j\in\ZZ_{x,y}^{\calS,-}}}\frac{\epsilon_1^{\calS,-}(j)}{j}C_{x,y}^{-+}(j,m)=-1.
\end{align*}
We combine this with the identity obtained, for $0\prec_{\calS}^- m\in\ZZ_{1-x-y,y}^{\calS,-}$, by adding $\frac 1xC_{x,y}^{+-}(x,m)$ to Lemma \ref{lem:sym_transport} (iv) with $n=x$, namely,
\begin{align*}
\sum_{\substack{0\prec^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}C_{x,y}^{+-}(j,m)=-1,
\end{align*}
to obtain the desired result.
\end{proof}

The following result generalizes Hoffman duality for refined symmetric multiple zeta values.
\begin{Thm}[Duality]\label{thm:sym_duality}
For a nonempty index $\bk$, we have
\begin{align*}
\xi_{\mathcal{RS}}^{\star}(\bk|x,y)&=(-1)^{\wt(\bk)+1}\xi_{\mathcal{RS}}^{\star}(\overleftarrow{\bk}^{\vee}|1-x-y,y)\\\xi_{\mathcal{RS}}^{\star}(\bk|x)&=(-1)^{\wt(\bk)+1}\chi_{\mathcal{RS}}^{\star}(\overleftarrow{\bk}^{\vee}|1-x)\\
\lambda_{\mathcal{RS}}^{\star}(\bk|x)&=(-1)^{\wt(\bk)+1}\lambda_{\mathcal{RS}}^{\star}(\overleftarrow{\bk}^{\vee}|x).
\end{align*}
\end{Thm}

\begin{proof}
We prove the first identity. Applying Proposition \ref{prop:sym_transport} a total of $\wt(\bk)-1$ times gives
\[
Z^{\star}_{\mathcal{RS}}(\bk;1|x,y)=(-1)^{\wt(\bk)+1}Z^{\star}_{\mathcal{RS}}(1;\overleftarrow{\bk}^{\vee}|x,y).
\]
Now apply Proposition \ref{prop:boundary_sym} to obtain the desired identity. The remaining identities follow from the first by taking limits.
\end{proof}

By the reversal formulas, the second and third duality identities in Theorem \ref{thm:sym_duality} can be written, for a nonempty index $\bk$, as
\begin{align*}
\xi_{\mathcal{RS}}^{\star}(\bk|x)&=-\chi_{\mathcal{RS}}^{\star}(\bk^{\vee}|x)\\
\lambda_{\mathcal{RS}}^{\star}(\bk|x)&=-\lambda_{\mathcal{RS}}^{\star}(\bk^{\vee}|1-x).
\end{align*}
In terms of words, these dualities can also be written, for $w\in Y\mathfrak{H}$, as
\begin{align*}
\xi_{\mathcal{RS}}(\phi(w)|x,y)&=\xi_{\mathcal{RS}}((-1)^{\wt}\overleftarrow{w}|1-x-y,y)\\
\xi_{\mathcal{RS}}(\phi(w)|x)&=\chi_{\mathcal{RS}}(w|x)\\
\lambda_{\mathcal{RS}}(\phi(w)|x)&=\lambda_{\mathcal{RS}}(w|1-x).
\end{align*}
Hoffman \cite{ho3} uses such a reformulation. Here $\overleftarrow{w}$ reverses the index corresponding to the word, and $(-1)^{\wt}$ is defined on a word $w$ of weight $k$ by $(-1)^{\wt}w\coloneqq (-1)^k w$.

\begin{Cor}\label{cor:duality}
Let $r$ be an integer greater than or equal to $2$, and suppose that the index $\bk=(k_1,\dots,k_r)$ satisfies $k_1,k_r\leq 2, k_2,\dots,k_{r-1}\leq 3$. Then
\[
\xi_{\calRS}^{\star}(\bk|x)=\lambda_{\calRS}^{\star}(\bk|x).
\]
\end{Cor}

\begin{proof}
Under these hypotheses, the index $\bk^{\vee}$ has no consecutive entries equal to $1$. Hence duality gives
\[
\xi_{\calRS}^{\star}(\bk|x)=-\chi^{\star}_{\calRS}(\bk^{\vee}|x)=-\lambda^{\star}_{\calRS}(\bk^{\vee}|1-x)=\lambda_{\calRS}^{\star}(\bk|x),
\]
as claimed.
\end{proof}

\subsection{Derivation relations}\label{subsec:sym_derivation}

For symmetric multiple zeta values, Murahara \cite{mu1} proved the derivation relations using duality and the harmonic relations. Horikawa--Murahara--Oyama \cite{homo} subsequently organized this argument. We similarly use Theorem \ref{thm:sym_duality} and the harmonic relations to derive the derivation relations for $\xi_{\mathcal{RS}}(\bk|x,y)$.

\begin{Thm}[Derivation relations]\label{thm:sym_derivation}
For $w\in \QQ 1_{\mathfrak{H}}\oplus Y\mathfrak{H}, n\geq 1$, we have
\begin{align*}
\xi_{\mathcal{RS}}(\partial_n(wX)X^{-1}|x,y)&=(-1)^{n+1}\xi_{\mathcal{RS}}(n|1-x-y,y)\xi_{\mathcal{RS}}(w|x,y)+\delta_{n,1}\left(\frac{\partial}{\partial y}-\frac{\partial}{\partial x}\right)\xi_{\mathcal{RS}}(w|x,y)\\
\xi_{\mathcal{RS}}(\partial_n(wX)X^{-1}|x)&=(-1)^{n+1}\chi_{\mathcal{RS}}(n|1-x)\xi_{\mathcal{RS}}(w|x)-\delta_{n,1}\frac{d}{dx}\xi_{\mathcal{RS}}(w|x)\\
\lambda_{\mathcal{RS}}(\partial_n(wX)X^{-1}|x)&=(-1)^{n+1}\lambda_{\mathcal{RS}}(n|x)\lambda_{\mathcal{RS}}(w|x)+\delta_{n,1}\frac{d}{dx}\lambda_{\mathcal{RS}}(w|x)\\
\chi_{\mathcal{RS}}(\partial_n(wX)X^{-1}|x)&=(-1)^{n+1}\xi_{\mathcal{RS}}(n|1-x)\chi_{\mathcal{RS}}(w|x).
\end{align*}
Here $X^{-1}$ denotes the formal inverse of $X$. For $w\in \mathfrak{H}X$, the expression $wX^{-1}$ means that we remove the final $X$ from $w$.
\end{Thm}

\begin{proof}
We prove the first identity. In the case $w=1_{\mathfrak{H}}$, it follows from Theorem \ref{thm:sym_duality}, which gives
\[
\xi_{\mathcal{RS}}(Y(X+Y)^{n-1}|x,y)=(-1)^{n+1}\xi_{\mathcal{RS}}(n|1-x-y,y).
\]
For a word $w$ and $n\geq 1$, Proposition \ref{prop:sym_harmonic} (i) and (iii) give
\begin{align*}
\xi_{\mathcal{RS}}(w*YX^{n-1}|x,y)=\xi_{\mathcal{RS}}(n|x,y)\xi_{\mathcal{RS}}(w|x,y)+\delta_{n,1}\frac{\partial}{\partial y}\xi_{\mathcal{RS}}(w|x,y).
\end{align*}
Next, Lemma \ref{lem:phi} gives
\[
\partial_n(wX)X^{-1}=-\phi(\phi(w)*YX^{n-1}).
\]
Combining this with duality for $\xi_{\mathcal{RS}}(w|x,y)$ gives, for homogeneous $w$ of weight $k\geq 1$,
\begin{align*}
&\xi_{\mathcal{RS}}(\partial_n(wX)X^{-1}|x,y)\\
&=-\xi_{\mathcal{RS}}(\phi(\phi(w)*YX^{n-1})|x,y)\\
&=(-1)^{n+k+1}\xi_{\mathcal{RS}}(\overleftarrow{\phi(w)*YX^{n-1}}|1-x-y,y)\\
&=(-1)^{n+k+1}\xi_{\mathcal{RS}}(\overleftarrow{\phi(w)}*YX^{n-1}|1-x-y,y)\\
&=(-1)^{n+k+1}\left(\xi_{\mathcal{RS}}(n|1-x-y,y)\xi_{\mathcal{RS}}(\overleftarrow{\phi(w)}|1-x-y,y)+\delta_{n,1}\left(\frac{\partial}{\partial y}-\frac{\partial}{\partial x}\right)\xi_{\mathcal{RS}}(\overleftarrow{\phi(w)}|1-x-y,y)\right)\\
&=(-1)^{n+1}\xi_{\mathcal{RS}}(n|1-x-y,y)\xi_{\mathcal{RS}}(w|x,y)+\delta_{n,1}\left(\frac{\partial}{\partial y}-\frac{\partial}{\partial x}\right)\xi_{\mathcal{RS}}(w|x,y),
\end{align*}
as claimed. The remaining identities follow from the first by taking limits.
\end{proof}

In particular, the definition gives, for $n\geq 2$,
\[
\lambda_{\calRS}(n|x)=\chi_{\calRS}(n|x)=(1+(-1)^n)\zeta(n),
\]
and hence
\[
\lambda_{\calS}(n|x)=\chi_{\calS}(n|x)=0.
\]
It follows that for $w\in \QQ 1_{\mathfrak{H}}\oplus Y\mathfrak{H}, n\geq 2$,
\begin{align*}
\xi_{\mathcal{S}}(\partial_n(wX)X^{-1}|x)&=0\\
\lambda_{\mathcal{S}}(\partial_n(wX)X^{-1}|x)&=0.
\end{align*}
The derivation relations also admit the following formulation.
\begin{Thm}[Derivation relations]\label{sym_delta_derivation}
For $w\in \QQ 1_{\mathfrak{H}}\oplus Y\mathfrak{H}$, the following identities hold as formal power series in $u$.
\begin{align*}
\xi_{\mathcal{RS}}(\Delta_u(wX)X^{-1}|x,y)&=\xi_{\mathcal{RS}}(w|x+u,y-u)\xi_{\mathcal{RS}}\left(\frac 1{1+Yu}\bigg|x,y\right)\\
\xi_{\mathcal{RS}}(\Delta_u(wX)X^{-1}|x)&=\xi_{\mathcal{RS}}(w|x+u)\xi_{\mathcal{RS}}\left(\frac 1{1+Yu}\bigg|x\right)\\
\lambda_{\mathcal{RS}}(\Delta_u(wX)X^{-1}|x)&=\lambda_{\mathcal{RS}}(w|x-u)\lambda_{\mathcal{RS}}\left(\frac 1{1+Yu}\bigg|x\right)\\
\chi_{\mathcal{RS}}(\Delta_u(wX)X^{-1}|x)&=\chi_{\mathcal{RS}}(w|x)\chi_{\mathcal{RS}}\left(\frac 1{1+Yu}\bigg|x\right).
\end{align*}
\end{Thm}

\begin{proof}
We prove the first identity. By Theorem \ref{thm:sym_derivation}, we have
\begin{align*}
\xi_{\mathcal{RS}}\left(\sum_{0<n}\frac{\partial_n}{n}(-u)^n(wX)X^{-1}\bigg|x,y\right)&=\left(-\sum_{0<n}\frac{u^n}{n}\xi_{\mathcal{RS}}(n|1-x-y,y)+u\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)\right)\xi_{\mathcal{RS}}(w|x,y).
\end{align*}
Iterating this identity and exponentiating as a formal power series in $u$ gives
\begin{align*}
\xi_{\mathcal{RS}}(\Delta_u(wX)X^{-1}|x,y)&=\exp\left(A_u(x,y)+u\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)\right)\xi_{\mathcal{RS}}(w|x,y),
\end{align*}
where
\[
A_u(x,y)\coloneqq -\sum_{0<n}\frac{u^n}{n}\xi_{\mathcal{RS}}(n|1-x-y,y).
\]
We use the operator identity
\begin{align*}
\exp\left(A_u(x,y)+u\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)\right)=\exp\left(\int_0^1A_u(x+su,y-su)\,ds\right)\exp\left(u\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)\right).
\end{align*}
Indeed, the identity
\begin{align*}
\exp\left(t\left(A_u(x,y)+u\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)\right)\right)=\exp\left(\int_0^tA_u(x+su,y-su)\,ds\right)\exp\left(tu\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)\right)
\end{align*}
holds because the two sides satisfy the same differential equation in $t$ with the same initial condition. Setting $t=1$ gives the operator identity above. Consequently,
\begin{align*}
\xi_{\mathcal{RS}}(\Delta_u(wX)X^{-1}|x,y)&=B_u(x,y)\xi_{\mathcal{RS}}(w|x+u,y-u),
\end{align*}
where
\begin{align*}
B_u(x,y)\coloneqq \exp\left(\int_0^1A_u(x+su,y-su)\,ds\right).
\end{align*}
Substituting $w=1_{\mathfrak{H}}$ gives
\begin{align*}
\xi_{\mathcal{RS}}\left(\frac 1{1+Yu}\bigg|x,y\right)&=B_u(x,y).
\end{align*}
Substitution now proves the desired identity. The other identities follow from the first by taking limits.
\end{proof}

\subsection{Kawashima-type relations}\label{subsec:sym_kawashima}
Assume $2x+y\notin\ZZ$, and for a nonempty index $\bk=(k_1,\dots,k_r)$, put ${}_{\down}\bk\coloneqq (k_1-1,k_2,\dots,k_r),\bk_{\down}\coloneqq (k_1,\dots,k_{r-1},k_r-1)$. Let $\ZZ_{x,y}^{\vee,+}\coloneqq \ZZ\sqcup\ZZ_x\sqcup\ZZ_{x+y}\sqcup\ZZ_{2x+y}$ and define the total order $\prec^{\vee,+}$ on this set by requiring that, for $n\in\ZZ$,
\[
n\prec^{\vee,+} n+2x+y-1\prec^{\vee,+} n+x\prec^{\vee,+} n+x+y\prec^{\vee,+} n+1.
\]
Similarly, set $\ZZ_{x,y}^{\vee,-}\coloneqq \ZZ\sqcup\ZZ_{-x}\sqcup\ZZ_{-x-y}\sqcup\ZZ_{-2x-y}$ and define the total order $\prec^{\vee,-}$ on this set by requiring that, for $n\in\ZZ$,

\[
n\prec^{\vee,-} n+1-x-y\prec^{\vee,-} n+1-x\prec^{\vee,-} n+2-2x-y\prec^{\vee,-}n+1.
\]
For an index $\bk=(k_1,\dots,k_r)$, we now define
\begin{align*}
z_{k,x,y}^{\vee,+}&\coloneqq z_{k,x+y}+(-1)^{k-1}z_{k,x}-\delta_{k,1}(z_1+z_{1,2x+y})\\
z_{k,x,y}^{\vee,-}&\coloneqq z_{k,-x-y}+(-1)^{k-1}z_{k,-x}-\delta_{k,1}(z_1+z_{1,-2x-y})\\
\xi_{\mathcal{RS}}^{\vee,+}(\bk|x,y)&\coloneqq \zeta^{\prec^{\vee,+}}(S_{0,x}(z_{k_1,x,y}^{\vee,+}\cdots z_{k_r,x,y}^{\vee,+})),\qquad k_1\geq 2\\
\xi_{\mathcal{RS}}^{\vee,-}(\bk|x,y)&\coloneqq \zeta^{\prec^{\vee,-}}(S_{0,-x}(z_{k_1,x,y}^{\vee,-}\cdots z_{k_r,x,y}^{\vee,-})),\qquad k_1\geq 2\\
\xi_{\mathcal{RS}}^{\vee}(\bk|x,y)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\xi_{\mathcal{RS}}^{\vee,+}(k_1,\dots,k_i|x,y)\xi_{\mathcal{RS}}^{\vee,-}(k_r,\dots,k_{i+1}|x,y),\qquad k_1,k_r\geq 2.
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$ admissible at both ends, we set
\begin{align*}
\chi_{\mathcal{RS}}^{\vee}(\bk|x)&\coloneqq \lim_{y\to i\infty}\xi_{\mathcal{RS}}^{\vee}(\bk|x-y,y)\\
&=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^{\vee,+}_{\mathcal{RS}}(k_1,\dots,k_i|x)\chi^{\vee,+}_{\mathcal{RS}}(k_r,\dots,k_{i+1}|1-x).
\end{align*}
Here, for an index $\bk=(k_1,\dots,k_r)$ satisfying $k_1\geq 2$, the function $\chi^{\vee,+}_{\mathcal{RS}}$ is given by
\begin{align*}
\chi^{\vee,+}_{\mathcal{RS}}(\bk|x)&\coloneqq \zeta(S_{0}((z_{k_1,x}-\delta_{k_1,1}z_1)\cdots (z_{k_r,x}-\delta_{k_r,1}z_1))).
\end{align*}
It follows that
\begin{align*}
\lim_{y\to i\infty}\xi_{\mathcal{RS}}^{\vee}(\bk|x,y)&=(-1)^{\wt(\bk)-r}\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^{\vee,+,\star}_{\mathcal{RS}}(k_1,\dots,k_i|x)\chi^{\vee,+,\star}_{\mathcal{RS}}(k_r,\dots,k_{i+1}|1-x)\\
&=(-1)^{\wt(\bk)-r}\chi^{\vee,\star}_{\mathcal{RS}}(\bk|x),
\end{align*}
where
\begin{align*}
\chi^{\vee,+,\star}_{\mathcal{RS}}(\bk|x)&\coloneqq \sum_{\bl\preceq\bk}\chi^{\vee,+}_{\mathcal{RS}}(\bl|x),\quad \chi^{\vee,\star}_{\mathcal{RS}}(\bk|x)\coloneqq \sum_{\bl\preceq\bk}\chi^{\vee}_{\mathcal{RS}}(\bl|x).
\end{align*}
For a nonempty index $\bk$ admissible at both ends, we also have
\begin{align*}
\lim_{y\to i\infty}\xi_{\mathcal{RS}}^{\vee}(\bk|y,x)&=0.
\end{align*}
As in Proposition \ref{prop:harmonic}, the following holds.

\begin{Prop}\label{prop:vee_harmonic}
For an index $\bk$ admissible at both ends and an index $\bl$ of maximal height, we have
\begin{align*}
\xi^{\vee}_{\mathcal{RS}}(\bk|x,y)\xi^{\vee}_{\mathcal{RS}}(\bl|x,y)&=\xi^{\vee}_{\mathcal{RS}}(\bk*\bl|x,y)\\
\chi^{\vee}_{\mathcal{RS}}(\bk|x)\chi^{\vee}_{\mathcal{RS}}(\bl|x)&=\chi^{\vee}_{\mathcal{RS}}(\bk*\bl|x).
\end{align*}
\end{Prop}

We formally take the Hoffman dual of $(0)$ to be $\varnothing$. For example, $({}_{\down}(2)_{\down})^{\vee}=(0)^{\vee}=\varnothing$. We now define a connected sum to prove the Kawashima-type relation for $\xi_{\mathcal{RS}}$. For $n\in\ZZ_{x,y}^+, m\in\ZZ_{x,y}^{\vee,-}$, we define the connector $D^{+-}(n,m)$ as follows. For integers $n,m\geq 0$, set
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
D^{+-}(n,m)&\coloneqq \frac{n!(1-y,2x+y-m-1,m)_n}{(x,x+y,x-m,1-x-y+m)_n}\\
D^{+-}(n,m+1-2x-y)&=D^{+-}(n,m)\\
D^{+-}(n,m-x-y)&=D^{+-}(n,m-x)=D^{+-}(n+x,m-x-y)\\
&=D^{+-}(n+x,m-x)=\frac{(m-x)(m-n+1-2x-y)}{(m+1-2x-y)(m-n-x)}D^{+-}(n,m)\\
D^{+-}(n+x,m+1-2x-y)&=D^{+-}(n+x,m)=\frac{(n+m)(m-n+1-2x-y)}{(n+m+1-x-y)(m-n-x)}D^{+-}(n,m)\\
D^{+-}(n+1-y,m-x-y)&=D^{+-}(n+x+y,m-x-y)\\
&=\frac{(n+1-y)(n-m+2x+y)(m-x)(m-n+1-2x-y)}{(n+x)(n-m+1+x)(m+1-2x-y)(m-n-x)}D^{+-}(n,m)\\
D^{+-}(n+1-y,m-x)&=D^{+-}(n+x+y,m-x)\\
&=\frac{(n+1-y)(n+m)(m-x)(m-n+1-2x-y)}{(n+x)(n+m+1-x-y)(m+1-2x-y)(m-n-x)}D^{+-}(n,m)\\
D^{+-}(n+1-y,m+1-2x-y)&=D^{+-}(n+x+y,m+1-2x-y)\\
&=D^{+-}(n+1-y,m)=D^{+-}(n+x+y,m)\\
&=\frac{(n+1-y)(n+m)(m-n+1-2x-y)}{(n+x)(n+m+1-x-y)(m-n-x)}D^{+-}(n,m).
\end{align*}
\endgroup
Next, for $n\in\ZZ_{x,y}^{\calS,-}, m\in\ZZ_{x,y}^{\vee,-}$, we define the connector $D^{--}(n,m)$ as follows. For integers $n,m\geq 0$, set
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
D^{--}(n,m)&\coloneqq \left(\frac{\pi^2}{\sin^2\pi(x+y)}-\frac{\pi^2}{\sin^2\pi x}\right)\\
&\qquad\cdot\frac{(-1)^m(1-x,1-x-y,1-x+m,x+y-m)_n}{(n-1)!(n-m)!(m-1)!(y,2-2x-y+m)_n}\\
D^{--}(n,m+1-2x-y)&=D^{--}(n,m)\\
D^{--}(n,m-x-y)&=D^{--}(n,m-x)=D^{--}(n-x,m-x-y)\\
&=D^{--}(n-x,m-x)=\frac{(m-x)(n+m+1-2x-y)}{(m+1-2x-y)(n+m-x)}D^{--}(n,m)\\
D^{--}(n-x,m+1-2x-y)&=D^{--}(n-x,m)=\frac{(m-n)(n+m+1-2x-y)}{(m-n+1-x-y)(n+m-x)}D^{--}(n,m)\\
D^{--}(n+y,m-x-y)&=D^{--}(n+1-x-y,m-x-y)\\
&=\frac{(n+y)(n+m+1-2x-y)(m-x)(n+m+2-2x-y)}{(n+1-x)(n+m-x)(m+1-2x-y)(n+m+1-x)}D^{--}(n+1,m)\\
D^{--}(n+y,m-x)&=D^{--}(n+1-x-y,m-x)\\
&=\frac{(n+y)(m-n-1)(m-x)(n+m+2-2x-y)}{(n+1-x)(m-n-x-y)(m+1-2x-y)(n+m+1-x)}D^{--}(n+1,m)\\
D^{--}(n+y,m+1-2x-y)&=D^{--}(n+1-x-y,m+1-2x-y)\\
&=D^{--}(n+y,m)=D^{--}(n+1-x-y,m)\\
&=\frac{(n+y)(m-n-1)(n+m+2-2x-y)}{(n+1-x)(m-n-x-y)(n+m+1-x)}D^{--}(n+1,m).
\end{align*}
\endgroup
Here a term with the factorial of a negative integer in its denominator is understood to be $0$. Next, for $n\in\ZZ_{x,y}^+, m\in\ZZ_{x,y}^{\vee,+}$, we define the connector $D^{++}(n,m)$ as follows. For integers $n,m\geq 0$, set
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
D^{++}(n,m)&\coloneqq \frac{n!(1-y,2x+y+m-1,-m)_n}{(x,x+y,x+m,1-x-y-m)_n}\\
D^{++}(n,m+2x+y-1)&=D^{++}(n,m)\\
D^{++}(n,m+x+y)&=D^{++}(n,m+x)=D^{++}(n+x,m+x+y)\\
&=D^{++}(n+x,m+x)=\frac{(m+x)(n+m+2x+y-1)}{(m+2x+y-1)(n+m+x)}D^{++}(n,m)\\
D^{++}(n+x,m+2x+y-1)&=D^{++}(n+x,m)=\frac{(n-m)(n+m+2x+y-1)}{(n-m+1-x-y)(n+m+x)}D^{++}(n,m)\\
D^{++}(n+1-y,m+x+y)&=D^{++}(n+x+y,m+x+y)\\
&=\frac{(n+1-y)(n+m+2x+y)(m+x)(n+m+2x+y-1)}{(n+x)(n+m+1+x)(m+2x+y-1)(n+m+x)}D^{++}(n,m)\\
D^{++}(n+1-y,m+x)&=D^{++}(n+x+y,m+x)\\
&=\frac{(n+1-y)(n-m)(m+x)(n+m+2x+y-1)}{(n+x)(n-m+1-x-y)(m+2x+y-1)(n+m+x)}D^{++}(n,m)\\
D^{++}(n+1-y,m+2x+y-1)&=D^{++}(n+x+y,m+2x+y-1)\\
&=D^{++}(n+1-y,m)=D^{++}(n+x+y,m)\\
&=\frac{(n+1-y)(n-m)(n+m+2x+y-1)}{(n+x)(n-m+1-x-y)(n+m+x)}D^{++}(n,m).
\end{align*}
\endgroup

Let $\triangleleft^{\vee,-}$ denote the relation obtained from $\prec^{\vee,-}$ by allowing equality on $\ZZ\sqcup\ZZ_{-x}$, and let $\triangleleft^{\vee,+}$ denote the relation obtained from $\prec^{\vee,+}$ by allowing equality on $\ZZ\sqcup\ZZ_{x}$.

With this notation, for nonempty indices $\bk=(k_1,\dots,k_r),\bl=(l_1,\dots,l_s)$, define the connected sum by
\begin{align*}
&Z^{\vee}(\bk;\bl|x,y)\\
&\coloneqq\sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots\triangleleft^+ n_r\\0\prec^{\vee,-} m_1\triangleleft^{\vee,-}\cdots\triangleleft^{\vee,-} m_s\\n_1,\cdots,n_r\in\ZZ_{x,y}^+\\m_1,\dots,m_s\in\ZZ_{x,y}^{\vee,-}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^{\vee,-}(m_i)}{m_i^{l_i}}\right)D^{+-}(n_r,m_s)\\
&\qquad+\sum_{b=0}^{s-1}\sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots\triangleleft^+ n_r\\0\prec^{\vee,-} m_1\triangleleft^{\vee,-}\cdots\triangleleft^{\vee,-} m_b\\0\prec^{\vee,+} m_s\triangleleft^{\vee,+}\cdots\triangleleft^{\vee,+} m_{b+1}\\n_1,\cdots,n_r\in\ZZ_{x,y}^+\\m_1,\dots,m_b\in\ZZ_{x,y}^{\vee,-}\\
m_{b+1},\dots,m_s\in\ZZ_{x,y}^{\vee,+}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=1}^b\frac{\epsilon_{l_i}^{\vee,-}(m_i)}{m_i^{l_i}}\right)\left(\prod_{i=b+1}^s\frac{(-1)^{l_i}\epsilon_{l_i}^{\vee,+}(m_i)}{m_i^{l_i}}\right)D^{++}(n_r,m_s)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots\triangleleft^+ n_a\\0\prec_{\calS}^- n_r\triangleleft_{\calS}^-\cdots\triangleleft_{\calS}^- n_{a+1}\\0\prec^{\vee,-} m_1\triangleleft^{\vee,-}\cdots\triangleleft^{\vee,-} m_s\\n_1,\cdots,n_a\in\ZZ_{x,y}^+\\n_{a+1},\dots,n_r\in\ZZ_{x,y}^{\calS,-}\\m_1,\dots,m_s\in\ZZ_{x,y}^{\vee,-}}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=a+1}^r\frac{(-1)^{k_i}\epsilon_{k_i}^{\calS,-}(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^{\vee,-}(m_i)}{m_i^{l_i}}\right)D^{--}(n_r,m_s),
\end{align*}
where
\begin{align*}
\epsilon_k^{\vee,+}(n)&\coloneqq \begin{cases}
1,&n\in\ZZ_{x+y}\\
(-1)^{k-1},&n\in\ZZ_{x}\\
-\delta_{k,1},&n\in\ZZ\sqcup\ZZ_{2x+y}
\end{cases},\quad \epsilon_k^{\vee,-}(n)\coloneqq \begin{cases}
1,&n\in\ZZ_{-x-y}\\
(-1)^{k-1},&n\in\ZZ_{-x}\\
-\delta_{k,1},&n\in\ZZ\sqcup\ZZ_{-2x-y}
\end{cases}.
\end{align*}

\begin{Lem}\label{lem:vee_transport}
\begin{enumerate}[(i)]
\item The following identities hold.
\begin{align*}
D^{+-}(\infty,m)&=D^{--}(\infty,m),\qquad 0\prec^{\vee,-}m\in\ZZ_{x,y}^{\vee,-}\\
D^{+-}(n,\infty)&=D^{++}(n,\infty),\qquad 0\prec^+n\in\ZZ_{x,y}^+\\
D^{--}(n,\infty)&=0,\qquad 0\prec_{\calS}^-n\in\ZZ_{x,y}^{\calS,-}\\
D^{++}(\infty,m)&=0,\qquad 0\prec^{\vee,+}m\in\ZZ_{x,y}^{\vee,+}.
\end{align*}
\item For $0\prec^+n\in\ZZ_{x,y}^+, 0\prec^{\vee,-} m\in\ZZ_{x,y}^{\vee,-}$, we have
\[
\sum_{\substack{n\triangleleft^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}D^{+-}(j,m)=\begin{cases}
\frac 1m(D^{+-}(n,m)-D^{+-}(\infty,m)),& m\in\ZZ_{-x-y}\\
-\frac 1m(D^{+-}(n,m)-D^{+-}(\infty,m)),& m\in\ZZ_{-x}\\
0,& m\in\ZZ\sqcup\ZZ_{-2x-y}
\end{cases}.
\]
\item For $0\prec_{\calS}^-n\in\ZZ_{x,y}^{\calS,-}, 0\prec^{\vee,-} m\in\ZZ_{x,y}^{\vee,-}$, we have
\[
-\sum_{\substack{0\prec_{\calS}^-j\triangleleft_{\calS}^-n\\j\in\ZZ_{x,y}^{\calS,-}}}\frac{\epsilon_1^{\calS,-}(j)}{j}D^{--}(j,m)=\begin{cases}
\frac 1mD^{--}(n,m),& m\in\ZZ_{-x-y}\\
-\frac 1mD^{--}(n,m),& m\in\ZZ_{-x}\\
0,& m\in\ZZ\sqcup\ZZ_{-2x-y}
\end{cases}.
\]
\item For $0\prec^+n\in\ZZ_{x,y}^+, 0\prec^{\vee,+} m\in\ZZ_{x,y}^{\vee,+}$, we have
\[
\sum_{\substack{n\triangleleft^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}D^{++}(j,m)=\begin{cases}
-\frac 1mD^{++}(n,m),& m\in\ZZ_{x+y}\\
\frac 1mD^{++}(n,m),& m\in\ZZ_{x}\\
0,& m\in\ZZ\sqcup\ZZ_{2x+y}
\end{cases}.
\]

\item For $0\prec^{\vee,-}m\in\ZZ_{x,y}^{\vee,-}, 0\prec^+n\in\ZZ_{x,y}^+$, we have
\[
\sum_{\substack{m\triangleleft^{\vee,-}j\\j\in\ZZ_{x,y}^{\vee,-}}}\frac{\epsilon_1^{\vee,-}(j)}{j}D^{+-}(n,j)=\begin{cases}
\frac 1n(D^{+-}(n,m)-D^{+-}(n,\infty)),& n\in\ZZ\\
-\frac 1n(D^{+-}(n,m)-D^{+-}(n,\infty)),& n\in\ZZ_{x}\\
0,& n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\]
\item For $0\prec^{\vee,-}m\in\ZZ_{x,y}^{\vee,-},0\prec_{\calS}^- n\in\ZZ_{x,y}^{\calS,-}$, we have
\[
\sum_{\substack{m\triangleleft^{\vee,-}j\\j\in\ZZ_{x,y}^{\vee,-}}}\frac{\epsilon_1^{\vee,-}(j)}{j}D^{--}(n,j)=\begin{cases}
-\frac 1nD^{--}(n,m),& n\in\ZZ\\
\frac 1nD^{--}(n,m),& n\in\ZZ_{-x}\\
0,& n\in\ZZ_{y}\sqcup\ZZ_{-x-y}
\end{cases}.
\]
\item For $0\prec^{\vee,+}m\in\ZZ_{x,y}^{\vee,+}, 0\prec^+n\in\ZZ_{x,y}^+$, we have
\[
-\sum_{\substack{0\prec^{\vee,+}j\triangleleft^{\vee,+}m\\j\in\ZZ_{x,y}^{\vee,+}}}\frac{\epsilon_1^{\vee,+}(j)}{j}D^{++}(n,j)=\begin{cases}
\frac 1nD^{++}(n,m),& n\in\ZZ\\
-\frac 1nD^{++}(n,m),& n\in\ZZ_{x}\\
0,& n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\]
\end{enumerate}
\end{Lem}

\begin{proof}
The proof follows the argument of Lemma \ref{lem:transport} and is omitted.
\end{proof}

\begin{Prop}[Transport relations]\label{prop:vee_transport}
For nonempty indices $\bk,\bl$, we have
\begin{align*}
Z^{\vee}(\bk_{\to};\bl|x,y)&=Z^{\vee}(\bk;\bl_{\up}|x,y)\\
Z^{\vee}(\bk_{\up};\bl|x,y)&=Z^{\vee}(\bk;\bl_{\to}|x,y).
\end{align*}
\end{Prop}

\begin{proof}
In addition to (iii), (iv), (vi), and (vii) of Lemma \ref{lem:vee_transport}, it suffices to establish the following two identities.
\begin{align*}
\sum_{\substack{n\triangleleft^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}D^{+-}(j,m)-\sum_{\substack{0\prec_{\calS}^-j\\j\in\ZZ_{x,y}^{\calS,-}}}\frac{\epsilon_1^{\mathcal{S},-}(j)}{j}D^{--}(j,m)&=\begin{cases}
\frac 1mD^{+-}(n,m),&m\in\ZZ_{-x-y}\\
-\frac 1mD^{+-}(n,m),&m\in\ZZ_{-x}\\
0,&m\in\ZZ\sqcup\ZZ_{-2x-y}\\
\end{cases}\\
\sum_{\substack{m\triangleleft^{\vee,-}j\\j\in\ZZ_{x,y}^{\vee,-}}}\frac{\epsilon_1^{\vee,-}(j)}{j}D^{+-}(n,j)-\sum_{\substack{0\prec^{\vee,+}j\\j\in\ZZ_{x,y}^{\vee,+}}}\frac{\epsilon_1^{\vee,+}(j)}{j}D^{++}(n,j)&=\begin{cases}
\frac 1nD^{+-}(n,m),&n\in\ZZ\\
-\frac 1nD^{+-}(n,m),&n\in\ZZ_x\\
0,&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\end{align*}
The first follows by adding Lemma \ref{lem:vee_transport} (ii) to (iii) with $n\to\infty$ and using $D^{+-}(\infty,m)=D^{--}(\infty,m)$. The second follows by adding Lemma \ref{lem:vee_transport} (v) to (vii) with $m\to\infty$ and using $D^{+-}(n,\infty)=D^{++}(n,\infty)$.
\end{proof}

\begin{Prop}[Boundary conditions]\label{prop:vee_boundary}
For a nonempty index $\bk=(k_1,\dots,k_r)$ satisfying either $\bk=(1)$ or $k_1\geq 2$, we have
\begin{align*}
Z^{\vee}(1;\bk|x,y)&=(-1)^{\wt(\bk)+1}\xi_{\mathcal{RS}}^{\vee}(\overleftarrow{(\bk_{\up})}|x,y).
\end{align*}
Moreover, for an index $\bk$, we have
\begin{align*}
Z^{\vee}(\bk_{\to};1|x,y)&=\left(\frac{\pi^2}{\sin^2\pi(x+y)}-\frac{\pi^2}{\sin^2\pi x}\right)\xi_{\mathcal{RS}}(\bk|x,y).
\end{align*}
\end{Prop}

\begin{proof}
To prove the first identity we need the relations
\begin{align*}
\sum_{\substack{0\prec^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}D^{+-}(j,m)-\sum_{\substack{0\prec_{\calS}^- j\\j\in\ZZ_{x,y}^{\calS,-}}}\frac{\epsilon_1^{\calS,-}(j)}{j}D^{--}(j,m)&=\begin{cases}\frac 1m,&m\in\ZZ_{-x-y}\\
-\frac 1m,&m\in\ZZ_{-x}\\
0,&m\in\ZZ\sqcup\ZZ_{-2x-y}
\end{cases}\\
\sum_{\substack{0\prec^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}D^{++}(j,m)&=\begin{cases}-\frac 1m,&m\in\ZZ_{x+y}\\
\frac 1m,&m\in\ZZ_{x}\\
0,&m\in\ZZ\sqcup\ZZ_{2x+y}
\end{cases}.
\end{align*}
The first is obtained by setting $n=x$ in the first identity in the proof of Proposition \ref{prop:vee_transport}. The second is Lemma \ref{lem:vee_transport} (iv) with $n=x$. To prove the second identity of the proposition, set
\begin{align*}
B^+(n)&\coloneqq \begin{cases}
\left(\frac 1n+\frac 1{1-x-y}\right)D^{+-}(n,1-x-y),& n\in\ZZ\\
\left(-\frac 1n+\frac 1{1-x-y}\right)D^{+-}(n,1-x-y),& n\in\ZZ_x\\
\frac 1{1-x-y}D^{+-}(n,1-x-y),& n\in\ZZ_{-y}\sqcup\ZZ_{x+y}\\
\end{cases}\\
B^-(n)&\coloneqq \begin{cases}
\left(-\frac 1n+\frac 1{1-x-y}\right)D^{--}(n,1-x-y),& n\in\ZZ\\
\left(\frac 1n+\frac 1{1-x-y}\right)D^{--}(n,1-x-y),& n\in\ZZ_{-x}\\
\frac 1{1-x-y}D^{--}(n,1-x-y),& n\in\ZZ_{y}\sqcup\ZZ_{-x-y}\\
\end{cases}.
\end{align*}
Then
\begin{align*}
\sum_{\substack{0\prec^{\vee,-}j\\j\in\ZZ_{x,y}^{\vee,-}}}\frac{\epsilon_1^{\vee,-}(j)}{j}D^{+-}(n,j)-\sum_{\substack{0\prec^{\vee,+}j\\j\in\ZZ_{x,y}^{\vee,+}}}\frac{\epsilon_1^{\vee,+}(j)}{j}D^{++}(n,j)&=B^+(n),\qquad n\in\ZZ_{x,y}^+\\
\sum_{\substack{0\prec^{\vee,-}j\\j\in\ZZ_{x,y}^{\vee,-}}}\frac{\epsilon_1^{\vee,-}(j)}{j}D^{--}(n,j)&=B^-(n),\qquad n\in\ZZ^{\calS,-}_{x,y}.
\end{align*}
To obtain the first of these formulas, add Lemma \ref{lem:vee_transport} (vii) with $m\to\infty$ to (v) with $m=1-x-y$, use $D^{+-}(n,\infty)=D^{++}(n,\infty)$, and then add $\frac 1{1-x-y}D^{+-}(n,1-x-y)$. For the second formula, add $\frac 1{1-x-y}D^{--}(n,1-x-y)$ to Lemma \ref{lem:vee_transport} (vi) with $m=1-x-y$. Thus, for an index $\bk$, we have
\begin{align*}
Z^{\vee}(\bk;1|x,y)&=\sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots\triangleleft^+ n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)B^+(n_r)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0\prec^+n_1\triangleleft^+\cdots\triangleleft^+ n_a\\0\prec_{\calS}^- n_r\triangleleft_{\calS}^-\cdots\triangleleft_{\calS}^- n_{a+1}\\n_1,\dots,n_a\in\ZZ_{x,y}^+\\n_{a+1},\dots,n_r\in\ZZ_{x,y}^{\calS,-}}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=a+1}^r\frac{(-1)^{k_i}\epsilon_{k_i}^{\calS,-}(n_i)}{n_i^{k_i}}\right)B^-(n_r).
\end{align*}
It therefore suffices to establish the following two identities
\begin{align*}
\sum_{\substack{n\triangleleft^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}B^+(j)-\sum_{\substack{0\prec_{\calS}^- j\\j\in\ZZ^{\calS,-}_{x,y}}}\frac{\epsilon_1^{\calS,-}(j)}{j}B^-(j)&=\frac{\pi^2}{\sin^2\pi(x+y)}-\frac{\pi^2}{\sin^2\pi x},\qquad n\in\ZZ_{x,y}^+\\
-\sum_{\substack{0\prec_{\calS}^- j\triangleleft_{\calS}^-n\\j\in\ZZ^{\calS,-}_{x,y}}}\frac{\epsilon_1^{\calS,-}(j)}{j}B^-(j)&=\frac{\pi^2}{\sin^2\pi(x+y)}-\frac{\pi^2}{\sin^2\pi x},\qquad n\in\ZZ_{x,y}^{\calS,-}.
\end{align*}
First, direct calculation gives, for integers $j\geq 0$,
\begin{align*}
\frac{B^+(j+x)}{j+x}&=\frac{B^+(j+1-y)}{j+1-y},\quad \frac{B^+(j+x+y)}{j+x+y}=\frac{B^+(j+1)}{j+1}.
\end{align*}
The terms in each pair cancel, and the explicit formula for the connector gives $\frac{B^+(j)}j=O\left(\frac 1j\right)$. Thus, for $n=0$ or $0\prec^+n\in\ZZ_{x,y}^+$,
\begin{align*}
\sum_{\substack{n\triangleleft^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^{+}(j)}{j}B^+(j)=0.
\end{align*}
The first identity therefore follows from the second by taking $n\to\infty$. Next, direct calculation gives, for integers $j\geq 0$,
\begin{align*}
\frac{B^-(j+1-x)}{j+1-x}&=\frac{B^-(j+y)}{j+y}\\
\frac{B^-(j)}{j}&=\frac{B^-(j+1-x-y)}{j+1-x-y},\qquad j\geq 1.
\end{align*}
The terms cancel in pairs except for the initial term at $j=1-x-y$, giving
\begin{align*}
-\sum_{\substack{0\prec_{\calS}^- j\triangleleft_{\calS}^- n}}\frac{\epsilon_1^{\calS,-}(j)}{j}B^-(j)=\frac{B^-(1-x-y)}{1-x-y}=\frac{\pi^2}{\sin^2\pi(x+y)}-\frac{\pi^2}{\sin^2\pi x}.
\end{align*}
This proves the second identity as well.

\end{proof}

\begin{Thm}\label{thm:vee_duality}
For a nonempty index $\bk$ admissible at both ends, we have
\begin{align*}
\left(\frac{\pi^2}{\sin^2\pi(x+y)}-\frac{\pi^2}{\sin^2\pi x}\right)\xi_{\mathcal{RS}}(({}_{\down}\bk_{\down})^{\vee}|x,y)&=(-1)^{\wt(\bk)}\xi_{\mathcal{RS}}^{\vee}(\bk|x,y)\\
-\frac{\pi^2}{\sin^2\pi x}\xi_{\mathcal{RS}}(({}_{\down}\bk_{\down})^{\vee}|x)&=(-1)^r\chi_{\mathcal{RS}}^{\vee,\star}(\bk|x)\\
\frac{\pi^2}{\sin^2\pi x}\chi_{\mathcal{RS}}(({}_{\down}\bk_{\down})^{\vee}|x)&=(-1)^{\wt(\bk)}\chi_{\mathcal{RS}}^{\vee}(\bk|x).
\end{align*}
\end{Thm}

\begin{proof}
Applying Proposition \ref{prop:vee_transport} a total of $\wt(\bk)-2$ times gives
\begin{align*}
Z^{\vee}((({}_{\down}\bk_{\down})^{\vee})_{\to};1|x,y)=Z^{\vee}(1;\overleftarrow{({}_{\down}\bk)}|x,y).
\end{align*}
Applying Proposition \ref{prop:vee_boundary} to both sides proves the identity.
\end{proof}

The following is an analogue of Hirose's Kawashima-type formula for refined symmetric multiple zeta values \cite[Theorem 9]{hi2}.
\begin{Cor}\label{cor:sym_kawashima}
For a nonempty index $\bk$ admissible at both ends and a nonempty index $\bl$ of maximal height, we have
\begin{align*}
\xi_{\mathcal{RS}}(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x,y)&=\left(\frac{\pi^2}{\sin^2\pi(x+y)}-\frac{\pi^2}{\sin^2\pi x}\right)\xi_{\mathcal{RS}}(({}_{\down}\bk_{\down})^{\vee}|x,y)\xi_{\mathcal{RS}}(({}_{\down}\bl_{\down})^{\vee}|x,y)\\
\xi_{\mathcal{RS}}(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)&=-\frac{\pi^2}{\sin^2\pi x}\xi_{\mathcal{RS}}(({}_{\down}\bk_{\down})^{\vee}|x)\xi_{\mathcal{RS}}(({}_{\down}\bl_{\down})^{\vee}|x)\\
\lambda_{\mathcal{RS}}(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)&=0\\
\chi_{\mathcal{RS}}(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)&=\frac{\pi^2}{\sin^2\pi x}\chi_{\mathcal{RS}}(({}_{\down}\bk_{\down})^{\vee}|x)\chi_{\mathcal{RS}}(({}_{\down}\bl_{\down})^{\vee}|x).
\end{align*}
\end{Cor}

\begin{proof}
For the first identity, apply Theorem \ref{thm:vee_duality} to Proposition \ref{prop:vee_harmonic}. The remaining identities follow by taking limits.
\end{proof}

This yields the following cyclic sum formulas. The author proved the second identity in \cite[Corollary 1.6]{ma1}.
\begin{Cor}\label{cor:lamrs_cyclic}
For a nonempty index $\bk=(k_1,\dots,k_r)$ of maximal height, we have
\begin{align*}
\sum_{i=1}^r\lambda_{\mathcal{RS}}(({}_{\down}(k_{i+1},\dots,k_r,k_1,\dots,k_i)_{\down})^{\vee}|x)&=(-1)^{r-1}\lambda_{\mathcal{RS}}(\{1\}^{k-2}|x)\\
\sum_{i=1}^r\zeta_{\mathcal{RS}}(({}_{\down}(k_{i+1},\dots,k_r,k_1,\dots,k_i)_{\down})^{\vee})&=(-1)^{r-1}\zeta_{\mathcal{RS}}(\{1\}^{k-2}),
\end{align*}
where $k=\wt(\bk)$.
\end{Cor}

\begin{proof}
For a nonempty index $\bk=(k_1,\dots,k_r)$ of maximal height, combine the lemma of Tanaka--Wakabayashi \cite{tw},
\[
\sum_{i=1}^r(k_{i+1},\dots,k_r,k_1,\dots,k_i)\equiv (-1)^{r-1}(k_1+\cdots+k_r)\pmod{\mathfrak{F}_+*\mathfrak{F}_+},
\]
with Corollary \ref{cor:sym_kawashima}. Here $\mathfrak{F}_+$ denotes the space spanned by all nonempty indices of maximal height.
\end{proof}

For $\lambda_{\mathcal{RS}}$, the result in Corollary \ref{cor:sym_kawashima} admits the following strengthening.
\begin{Thm}\label{thm:sym_kawashima}
For nonempty indices $\bk,\bl$ admissible at both ends, we have
\begin{align*}
\lambda_{\mathcal{RS}}(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)&=0.
\end{align*}
\end{Thm}

This generalizes a result of Hirose \cite[Theorem 9]{hi2}. We give the proof in Section \ref{subsec:bilateral}.

\subsection{Cyclic sum formula}\label{subsec:sym_cyclic}
Hirose--Murahara--Ono \cite[Theorems 2.4 and 6.1]{himo} proved the cyclic sum formula for symmetric multiple zeta values in the more general setting of $t$-adic symmetric multiple zeta values. Takeyama--Tasaka \cite[Corollary 5.8]{tt} proved the cyclic sum formula for refined symmetric multiple zeta values. We conjecture the following extension to $\xi_{\mathcal{RS}}(\bk|x,y)$.

\begin{Conj}\label{conj:sym_cyclic}
If $\bk=(k_1,\dots,k_r)$ is an index with at least one entry greater than or equal to $2$, then
\begin{align*}
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi_{\mathcal{RS}}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x,y)\\
&=\sum_{i=1}^r(\xi_{\mathcal{RS}}(k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i+1|x,y)+\xi_{\mathcal{RS}}(k_i+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1}|x,y))\\
&\qquad+\sum_{i=1}^r\xi_{\mathcal{RS}}(1,k_{i+1},\dots,k_r,k_1,\dots,k_i|x,y)+(-1)^rk((-1)^k\zeta(k+1|x)-\zeta(k+1|1-x))\\
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi_{\mathcal{RS}}^{\star}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x,y)\\
&=\sum_{i=1}^r\xi_{\mathcal{RS}}^{\star}(1,k_{i+1},\dots,k_r,k_1,\dots,k_i|x,y)+k(1-(-1)^k)\zeta(k+1),
\end{align*}
where $k\coloneqq \wt(\bk)$.
\end{Conj}

The argument of Hirose--Murahara--Ono \cite{himo} shows that these two conjectural identities are equivalent. We propose the following generalization. In this conjecture, we use the summation convention of Section \ref{subsec:cyclic} for sums with a negative upper limit.

\begin{Conj}\label{conj:sym_general_cyclic}
Let $k,r$ be positive integers. Let $\alpha$ be a cyclic equivalence class of weight $k$ and depth $r$ satisfying $k\neq r$. Then, for an index $\bl=(l_1,\dots,l_s)$, we have
\begin{align*}
&\sum_{\bk\in\alpha}\bigg(\xi_{\calRS}(\bl,1,\bk|x,y)+\xi_{\calRS}(\bl,{}_{\up}\bk|x,y)+\xi_{\calRS}(\bk_{\up},\bl|x,y)\\
&\qquad+\sum_{i=0}^{s-1}\sum_{j=0}^{l_{i+1}-2}\xi_{\calRS}(l_1,\dots,l_i,j+1,\bk,l_{i+1}-j,l_{i+2},\dots,l_s|x,y)\bigg)\\
&=\sum_{\bk=(k_1,\dots,k_r)\in\alpha}\sum_{i=1}^s\sum_{j=0}^{k_r-l_i-1}\xi_{\calRS}(l_1,\dots,l_{i-1},j+l_i+1,k_1,\dots,k_{r-1},k_r-j,l_{i+1},\dots,l_s|x,y)\\
&\qquad+\sum_{\bk=(k_1,\dots,k_r)\in\alpha}\sum_{i=0}^s\sum_{j=0}^{k_r-2}\xi_{\calRS}(l_1,\dots,l_i,j+1,k_1,\dots,k_{r-1},k_r-j,l_{i+1},\dots,l_s|x,y)\\
&\qquad+(-1)^{r-1}\frac{k|\alpha|}{r}\xi_{\calRS}(\bl|x,y)((-1)^k\zeta(k+1|x)-\zeta(k+1|1-x)).
\end{align*}
\end{Conj}

By Proposition \ref{prop:limit_rs}, taking first $y\to i\infty$
and then $x\to i\infty$ in Conjecture \ref{conj:sym_general_cyclic}
gives the sandwiched cyclic sum formula for refined symmetric
multiple zeta values obtained by Hirose and Sato
\cite[Theorem 1.5 and Example 1.1]{hs4},
with the same convention on rotations as in
Section \ref{subsec:cyclic}.
For $\bl=\varnothing$, this recovers the corresponding limit
of the first identity in Conjecture \ref{conj:sym_cyclic}.

\subsection{Interpolated Ohno--Zagier-type relations}\label{subsec:sym_t-ohno-zagier}

Fujita--Komori \cite{fk} gave an Ohno--Zagier-type relation for symmetric multiple zeta values. Hirose--Murahara--Saito \cite{hms} generalized it to interpolated symmetric multiple zeta values. For an index $\bk$, put
\begin{align*}
\xi_{\calRS}^{-,t}(\bk|x,y)&\coloneqq \sum_{\bl\preceq \bk}t^{\dep(\bk)-\dep(\bl)}\xi_{\calRS}^{-}(\bl|x,y)\\
\xi_{\calRS}^{t}(\bk|x,y)&\coloneqq \sum_{\bl\preceq \bk}t^{\dep(\bk)-\dep(\bl)}\xi_{\calRS}(\bl|x,y)\\
f_{\calRS}^{t}(\bk|x)&\coloneqq \sum_{\bl\preceq \bk}t^{\dep(\bk)-\dep(\bl)}f_{\calRS}(\bl|x),\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
As formal power series in $u,v,w$, define
\begin{align*}
\Phi_{\calRS,\xi}^{-,t}(u,v,w|x,y)&\coloneqq \sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}\xi_{\calRS}^{-,t}(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^s\\
\Phi_{\calRS,\xi}^{t}(u,v,w|x,y)&\coloneqq \sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}\xi_{\calRS}^{t}(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^s\\
\Phi_{\calRS,\xi,1}^{-,t}(u,v,w|x,y)&\coloneqq \sum_{0< k,r,s}\left(\sum_{\bk\in I_1(k,r,s)}\xi_{\calRS}^{-,t}(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
\Phi_{\calRS,\xi,0}^{t}(u,v,w|x,y)&\coloneqq \sum_{0< k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_{\calRS}^{t}(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
\Phi_{\calRS,f}^{t}(u,v,w|x)&\coloneqq \sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}f_{\calRS}^{t}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s},\qquad f\in\{\xi,\lambda,\chi\}\\
\Phi_{\calRS,f,0}^{t}(u,v,w|x)&\coloneqq \sum_{0< k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}f_{\calRS}^{t}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1},\qquad f\in\{\xi,\lambda,\chi\}\\
\Phi_{\calRS,f,1}^{-,t}(u,v,w|x)&\coloneqq \sum_{0< k,r,s}\left(\sum_{\bk\in I_1(k,r,s)}f^{+,t}(\bk|1-x)\right)u^{k-r-s}v^{r-s}w^{s-1},\qquad f\in\{\lambda,\chi\}\\
\Phi_{\calRS,\xi,1}^{-,t}(u,v,w|x)&\coloneqq \sum_{0< k,r,s}\left(\sum_{\bk\in I_1(k,r,s)}\xi^{t}(\bk|1-x)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
\Phi_{\calRS,f}^{-,t}(u,v,w|x)&\coloneqq \Phi_f^{+,t}(u,v,w|1-x),\qquad f\in\{\lambda,\chi\}\\
\Phi_{\calRS,\xi}^{-,t}(u,v,w|x)&\coloneqq \Phi_{\xi}^{t}(u,v,w|1-x).
\end{align*}
\begin{Thm}\label{thm:sym_t-ohno-zagier}
Let $t,u,v,w$ be indeterminates, and choose $\alpha,\beta,\gamma,\delta$ satisfying
\begin{align*}
&\alpha+\beta=u+tv,\quad \alpha\beta=t(uv-w)\\
&\gamma+\delta=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
\begin{enumerate}[(i)]
\item As formal power series in $u,v,w$, we have
\begin{align*}
\Phi_{\calRS,\xi}^{-,t}(u,v,w|x,y)&=\frac{\Gamma(1-x+\gamma)\Gamma(1-x+\delta)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(y)\Gamma(1-x-y+v)}{\Gamma(1-x+\alpha)\Gamma(1-x+\beta)\Gamma(1-\gamma)\Gamma(1-\delta)\Gamma(y-v)\Gamma(1-x-y)}\\
\Phi_{\calRS,\xi}^t(u,v,w|x,y)&=\frac{\alpha\beta\sin\pi\gamma\sin\pi\delta\sin\pi(x+\alpha)\sin\pi(x+\beta)\sin\pi(y+v)\sin\pi(x+y)}{\gamma\delta\sin\pi\alpha\sin\pi\beta\sin\pi(x+\gamma)\sin\pi(x+\delta)\sin\pi y\sin\pi(x+y+v)}\\
\Phi_{\calRS,\xi}^{-,t}(u,v,w|x)&=e^{-2\gamma_{\mathrm{E}}v}\frac{\Gamma(1-x+\gamma)\Gamma(1-x+\delta)\Gamma(1-\alpha)\Gamma(1-\beta)}{\Gamma(1-x+\alpha)\Gamma(1-x+\beta)\Gamma(1-\gamma)\Gamma(1-\delta)}\\
\Phi_{\calRS,\xi}^{t}(u,v,w|x)&=\frac{\alpha\beta\sin\pi\gamma\sin\pi\delta\sin\pi(x+\alpha)\sin\pi(x+\beta)}{\gamma\delta\sin\pi\alpha\sin\pi\beta\sin\pi(x+\gamma)\sin\pi(x+\delta)}\\
\Phi_{\calRS,\lambda}^{-,t}(u,v,w|x)&=\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(x)}{\Gamma(1-\gamma)\Gamma(1-\delta)\Gamma(x-v)}\\
\Phi_{\calRS,\lambda}^{t}(u,v,w|x)&=\frac{\alpha\beta\sin\pi\gamma\sin\pi\delta\sin\pi(x+v)}{\gamma\delta\sin\pi\alpha\sin\pi\beta\sin\pi x}\\
\Phi_{\calRS,\chi}^{-,t}(u,v,w|x)&=\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-x+v)}{\Gamma(1-\gamma)\Gamma(1-\delta)\Gamma(1-x)}\\
\Phi_{\calRS,\chi}^{t}(u,v,w|x)&=\frac{\alpha\beta\sin\pi\gamma\sin\pi\delta\sin\pi x}{\gamma\delta\sin\pi\alpha\sin\pi\beta\sin\pi(x+v)}.
\end{align*}
\item As formal power series in $u,v,w$, we have
\begin{align*}
\Phi_{\calRS,\xi,1}^{-,t}(u,v,w|x,y)
&=\frac{y(2-x)(\gamma+\delta-x)(1-x-y+v)}{(1-\gamma)(1-\delta)(1-x+\alpha)(1-x+\beta)(y-v)(1-x-y)}
\Phi_{\calRS,\xi}^{-,t}(u,v,w|x,y)\\
&\qquad\cdot\Hp7{2-\frac x2,1-\alpha,1-\beta,1-x+\gamma,1-x+\delta,1+y,2-x-y+v}{1-\frac x2,2-\gamma,2-\delta,2-x+\alpha,2-x+\beta,1+y-v,2-x-y}1\\
\Phi_{\calRS,\xi,1}^{-,t}(u,v,w|x)&=\frac{(2-x)(\gamma+\delta-x)}{(1-\gamma)(1-\delta)(1-x+\alpha)(1-x+\beta)}\Phi_{\calRS,\xi}^{-,t}(u,v,w|x)\\
&\qquad\cdot\Hp5{2-\frac x2,1-\alpha,1-\beta,1-x+\gamma,1-x+\delta}{1-\frac x2,2-\gamma,2-\delta,2-x+\alpha,2-x+\beta}1\\
\Phi_{\calRS,\lambda,1}^{-,t}(u,v,w|x)&=\frac{x}{(x-v)(1-\gamma)(1-\delta)}\Phi_{\calRS,\lambda}^{-,t}(u,v,w|x)\Hp3{1-\alpha,1-\beta,1+x}{2-\gamma,2-\delta,1+x-v}1\\
\Phi_{\calRS,\chi,1}^{-,t}(u,v,w|x)&=\frac{1-x+v}{(1-x)(1-\gamma)(1-\delta)}\Phi_{\calRS,\chi}^{-,t}(u,v,w|x)\Hp3{1-\alpha,1-\beta,2-x+v}{2-\gamma,2-\delta,2-x}1.
\end{align*}
\item As formal power series in $u,v,w$, we have
\begin{align*}
&\Phi^t_{\calRS,\xi,0}(u,v,w|x,y)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\Hp7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,x+y+v,1-y}1-1\right)\\
&\qquad-\frac{y(2-x)(x+\gamma+\delta)(1-x-y-v)}{(1+\gamma)(1+\delta)(1-x-\alpha)(1-x-\beta)(y+v)(1-x-y)}
\Phi_{\calRS,\xi}^t(u,v,w|x,y)\\
&\qquad\cdot\Hp7{2-\frac x2,1+\alpha,1+\beta,1-x-\gamma,1-x-\delta,1+y,2-x-y-v}{1-\frac x2,2+\gamma,2+\delta,2-x-\alpha,2-x-\beta,1+y+v,2-x-y}1\\
&\Phi^t_{\calRS,\xi,0}(u,v,w|x)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\Hp5{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta}1-1\right)\\
&\qquad-\frac{(2-x)(x+\gamma+\delta)}{(1+\gamma)(1+\delta)(1-x-\alpha)(1-x-\beta)}\Phi_{\calRS,\xi}^t(u,v,w|x)\\
&\qquad\cdot \Hp5{2-\frac x2,1+\alpha,1+\beta,1-x-\gamma,1-x-\delta}{1-\frac x2,2+\gamma,2+\delta,2-x-\alpha,2-x-\beta}1\\
&\Phi^t_{\calRS,\lambda,0}(u,v,w|x)\\
&=\frac{1-x-v}{(1-x)(1-\alpha)(1-\beta)}\Hp3{1-\gamma,1-\delta,2-x-v}{2-\alpha,2-\beta,2-x}1\\
&\qquad+\frac{x}{(x+v)(1+\gamma)(1+\delta)}\Phi_{\calRS,\lambda}^{t}(u,v,w|x)\Hp3{1+\alpha,1+\beta,1+x}{2+\gamma,2+\delta,1+x+v}1\\
&\Phi^t_{\calRS,\chi,0}(u,v,w|x)\\
&=\frac{x}{(x+v)(1-\alpha)(1-\beta)}\Hp3{1-\gamma,1-\delta,1+x}{2-\alpha,2-\beta,1+x+v}{1}\\
&\qquad+\frac{1-x-v}{(1-x)(1+\gamma)(1+\delta)}\Phi_{\calRS,\chi}^t(u,v,w|x)\Hp3{1+\alpha,1+\beta,2-x-v}{2+\gamma,2+\delta,2-x}1.
\end{align*}
\end{enumerate}
\end{Thm}
\begin{proof}
The proof is the same as that of Theorem \ref{thm:t-ohno-zagier} and is omitted.
\end{proof}

Combining this theorem with Proposition \ref{prop:xi_contiguous} gives the following contiguous relations.
\begin{Prop}\label{prop:sym_xi_contiguous}
Let $t,u,v,w$ be indeterminates, and choose $\alpha,\beta,\gamma,\delta$ satisfying
\begin{align*}
\alpha+\beta&=u+tv,\quad\alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then
\begin{align*}
&1+(x+y+v+\gamma)(x+y+v+\delta)\Phi_{\calRS,\xi,0}^t(u,v,w|x+1,y)\\
&=\frac{(x+y+v)(x+y+\alpha)(x+y+\beta)(x+\alpha+\beta)}{(x+y)(x+\alpha)(x+\beta)(x+\gamma+\delta)}(1+(x+\gamma)(x+\delta)\Phi_{\calRS,\xi,0}^t(u,v,w|x,y))\\
&\qquad-\frac{y(x+y+v)(2x+y+\alpha+\beta)}{(x+y)(x+\alpha)(x+\beta)}\Phi_{\calRS,\xi}^t(u,v,w|x,y)\\
&1+(x+y+v+\gamma)(x+y+v+\delta)\Phi_{\calRS,\xi,0}^t(u,v,w|x,y+1)\\
&=\frac{(x+y+v)(x+y+\alpha)(x+y+\beta)(y+v)}{(x+y)y(y+v-\alpha)(y+v-\beta)}(1+(y-\gamma)(y-\delta)\Phi_{\calRS,\xi,0}^t(u,v,w|x,y))\\
&\qquad-\frac{(x+y+v)(x+2y+v)(x+\gamma+\delta)}{(x+y)(y+v-\alpha)(y+v-\beta)}\Phi_{\calRS,\xi}^t(u,v,w|x,y)\\
&\frac{(x+\alpha)(x+\beta)(x+\gamma+\delta)}{x+\alpha+\beta}\Phi_{\calRS,\xi,0}^t(u,v,w|x+1)\\
&=1+(x+\gamma)(x+\delta)\Phi_{\calRS,\xi,0}^t(u,v,w|x)-\frac{x+\gamma+\delta}{x+\alpha+\beta}\Phi_{\calRS,\xi}^t(u,v,w|x)\\
&\frac{x(x+v-\alpha)(x+v-\beta)}{x+v}\Phi_{\calRS,\lambda,0}^t(u,v,w|x+1)\\
&=1+(x-\gamma)(x-\delta)\Phi_{\calRS,\lambda,0}^t(u,v,w|x)-\frac{x}{x+v}\Phi_{\calRS,\lambda}^t(u,v,w|x)\\
&\frac{(x+v)(x+\alpha)(x+\beta)}{x}\Phi_{\calRS,\chi,0}^t(u,v,w|x)\\
&=1+(x+v+\gamma)(x+v+\delta)\Phi_{\calRS,\chi,0}^t(u,v,w|x+1)-\frac{x+v}{x}\Phi_{\calRS,\chi}^t(u,v,w|x).
\end{align*}
\end{Prop}

The following result is a two-variable generalization of Corollary 3.1 of Hirose--Murahara--Saito \cite{hms}.
\begin{Thm}\label{thm:hms}
Let $t,u,v,w$ be indeterminates, and choose $\alpha,\beta,\gamma,\delta$ satisfying
\begin{align*}
&\alpha+\beta=u+tv,\quad \alpha\beta=t(uv-w)\\
&\gamma+\delta=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
\begin{enumerate}[(i)]
\item As formal power series in $u,v,w$, we have
\begin{align*}
&\Phi_{\calRS,\xi,0}^t(u,v,w|x,y)\\
&=\Phi_{\xi,0}^t(u,v,w|x,y)\\
&\qquad+\frac{y\Phi_{\calRS,\xi}^t(u,v,w|x,y)}{(y+v)(y-\gamma)(y-\delta)}(1+(y+v-\alpha)(y+v-\beta)\Phi_{\xi,0}^{1-t}(-u,v,-w|1-x,x+y))\\
&\Phi_{\calRS,\xi,0}^t(u,v,w|x)=\Phi_{\xi,0}^t(u,v,w|x)+\Phi_{\calRS,\xi}^t(u,v,w|x)\Phi_{\xi,0}^{1-t}(-u,v,-w|1-x)\\
&\Phi_{\calRS,\lambda,0}^t(u,v,w|x)=\Phi_{\lambda,0}^t(u,v,w|x)+\Phi_{\calRS,\lambda}^t(u,v,w|x)\Phi_{\chi,0}^{1-t}(-u,v,-w|x)\\
&\Phi_{\calRS,\chi,0}^t(u,v,w|x)=\Phi_{\chi,0}^t(u,v,w|x)+\Phi_{\calRS,\chi}^t(u,v,w|x)\Phi_{\lambda,0}^{1-t}(-u,v,-w|x).
\end{align*}
\item As formal power series in $u,v,w$, we have
\begin{align*}
&(y-\gamma)(y-\delta)\Phi_{\calRS,\xi,0}^t(u,v,w|x,y)\\
&\qquad-\frac{y(y+v-\alpha)(y+v-\beta)}{y+v}\Phi_{\calRS,\xi}^t(u,v,w|x,y)\Phi_{\calRS,\xi,0}^{1-t}(-u,v,-w|1-x,x+y)\\
&=\frac{y}{y+v}\Phi^t_{\calRS,\xi}(u,v,w|x,y)-1\\
&\Phi_{\calRS,\xi,0}^t(u,v,w|x)=\Phi_{\calRS,\xi}^t(u,v,w|x)\Phi_{\calRS,\xi,0}^{1-t}(-u,v,-w|1-x)\\
&\Phi_{\calRS,\lambda,0}^t(u,v,w|x)=\Phi_{\calRS,\lambda}^t(u,v,w|x)\Phi_{\calRS,\chi,0}^{1-t}(-u,v,-w|x)\\
&\Phi_{\calRS,\chi,0}^t(u,v,w|x)=\Phi_{\calRS,\chi}^t(u,v,w|x)\Phi_{\calRS,\lambda,0}^{1-t}(-u,v,-w|x).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
We prove the first identity in (i). By Theorem \ref{thm:t-ohno-zagier} (iv), we have
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\Phi_{\xi,0}^t(u,v,w|x,y)+\frac{y\Phi_{\calRS,\xi}^t(u,v,w|x,y)}{(y+v)(y-\gamma)(y-\delta)}(1+(y+v-\alpha)(y+v-\beta)\Phi_{\xi,0}^{1-t}(-u,v,-w|1-x,x+y))\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\Hp7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,x+y+v,1-y}1-1\right)\\
&\qquad-\frac{\Gamma(x+\gamma)\Gamma(x+\delta)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1-y)\Gamma(x+y+v)}{\Gamma(x+\alpha)\Gamma(x+\beta)\Gamma(1-\gamma)\Gamma(1-\delta)\Gamma(1-y-v)\Gamma(x+y)}\\
&\qquad\cdot \frac{(x+\gamma+\delta)\Gamma(x+2y+1)\Gamma(y-\gamma)\Gamma(y-\delta)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(1-v)}{\Gamma(x+2y+v)\Gamma(1+y-\alpha)\Gamma(1+y-\beta)\Gamma(1+x+y+\gamma)\Gamma(1+x+y+\delta)}\\
&\qquad\cdot \F76{x+2y,1+\frac{x+2y}2,y-\gamma,y-\delta,x+y+\alpha,x+y+\beta,1-v}{\frac{x+2y}2,1+x+y+\gamma,1+x+y+\delta,1+y-\alpha,1+y-\beta,x+2y+v}1\\
&\qquad+\frac{y\Phi_{\calRS,\xi}^t(u,v,w|x,y)}{(y+v)(y-\gamma)(y-\delta)}+\frac{y(y+v-\alpha)(y+v-\beta)\Phi_{\calRS,\xi}^t(u,v,w|x,y)}{(y+v)(y-\gamma)(y-\delta)}\\
&\qquad\cdot\frac 1{\alpha\beta}\left(\frac{(1-x)(1-x-\alpha-\beta)}{(1-x-\alpha)(1-x-\beta)}\Hp7{1+\frac{1-x}2,1-x-\gamma,1-x-\delta,\alpha,\beta,1-x-y-v,y+1}{\frac{1-x}2,1+\gamma,1+\delta,2-x-\alpha,2-x-\beta,1+y+v,1-x-y}1-1\right)\\
&\qquad-\frac{y(y+v-\alpha)(y+v-\beta)\Phi_{\calRS,\xi}^t(u,v,w|x,y)}{(y+v)(y-\gamma)(y-\delta)}\\
&\qquad\cdot \frac{\Gamma(1-x-\alpha)\Gamma(1-x-\beta)\Gamma(1+\gamma)\Gamma(1+\delta)\Gamma(1-x-y)\Gamma(1+y+v)}{\Gamma(1-x-\gamma)\Gamma(1-x-\delta)\Gamma(1+\alpha)\Gamma(1+\beta)\Gamma(1-x-y-v)\Gamma(1+y)}\\
&\qquad\cdot \frac{(1-x-\alpha-\beta)\Gamma(x+2y+2)\Gamma(x+y+\alpha)\Gamma(x+y+\beta)\Gamma(1+y-\gamma)\Gamma(1+y-\delta)\Gamma(1-v)}{\Gamma(1+x+2y+v)\Gamma(1+x+y+\gamma)\Gamma(1+x+y+\delta)\Gamma(2+y-\alpha)\Gamma(2+y-\beta)}\\
&\qquad\cdot \F76{x+2y+1,1+\frac{x+2y+1}2,x+y+\alpha,x+y+\beta,1+y-\gamma,1+y-\delta,1-v}{\frac{x+2y+1}2,2+y-\alpha,2+y-\beta,1+x+y+\gamma,1+x+y+\delta,1+x+2y+v}1.
\end{align*}
\endgroup
To the second ${}_7^{}H_7^+$ in this expression, apply Lemma \ref{lem:contiguous} with $(a,b,c,d,e,f,g)$ given by
\[
(-x,-x-\gamma,-x-\delta,y,\alpha,\beta,1-x-y-v).
\]
To the second ${}_7F_6$, apply Lemma \ref{lem:contiguous} with $(a,b,c,d,e,f,g)$ given by
\[
(x+2y,y-\gamma,y-\delta,x+2y,x+y+\alpha,x+y+\beta,1-v).
\]
On simplification the ${}_7F_6$ terms cancel, and the result agrees with the expression in Theorem \ref{thm:sym_t-ohno-zagier} (iii). Next we prove the first identity in (ii). By Theorem \ref{thm:sym_t-ohno-zagier} (i), we have
\[
\Phi_{\calRS,\xi}^{1-t}(-u,v,-w|1-x,x+y)=\frac 1{\Phi_{\calRS,\xi}^t(u,v,w|x,y)}.
\]
Using this in the first identity in (i) gives
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&(y-\gamma)(y-\delta)\Phi_{\calRS,\xi,0}^t(u,v,w|x,y)\\
&\qquad-\frac{y(y+v-\alpha)(y+v-\beta)}{y+v}\Phi_{\calRS,\xi}^t(u,v,w|x,y)\Phi_{\calRS,\xi,0}^{1-t}(-u,v,-w|1-x,x+y)\\
&=(y-\gamma)(y-\delta)\Phi_{\xi,0}^t(u,v,w|x,y)\\
&\qquad+\frac{y\Phi_{\calRS,\xi}^t(u,v,w|x,y)}{y+v}(1+(y+v-\alpha)(y+v-\beta)\Phi_{\xi,0}^{1-t}(-u,v,-w|1-x,x+y))\\
&\qquad-\frac{y(y+v-\alpha)(y+v-\beta)}{y+v}\Phi_{\calRS,\xi}^t(u,v,w|x,y)\Phi_{\xi,0}^{1-t}(-u,v,-w|1-x,x+y)\\
&\qquad-\frac{y(y+v-\alpha)(y+v-\beta)(x+y)}{(y+v)(x+y+v)(x+y+\alpha)(x+y+\beta)}(1+(x+y+v+\gamma)(x+y+v+\delta)\Phi_{\xi,0}^t(u,v,w|x,y+1))\\
&=(y-\gamma)(y-\delta)\Phi_{\xi,0}^t(u,v,w|x,y)\\
&\qquad-\frac{y(y+v-\alpha)(y+v-\beta)(x+y)}{(y+v)(x+y+v)(x+y+\alpha)(x+y+\beta)}(1+(x+y+v+\gamma)(x+y+v+\delta)\Phi_{\xi,0}^t(u,v,w|x,y+1))\\
&\qquad+\frac{y}{y+v}\Phi_{\calRS,\xi}^t(u,v,w|x,y).
\end{align*}
\endgroup
Applying Proposition \ref{prop:xi_contiguous} to the last expression gives the desired identity. The remaining identities follow by taking limits and applying Proposition \ref{prop:xi_contiguous} where necessary.
\end{proof}

\subsection{A Li-type theorem}\label{subsec:sym_li}
Following the notation of Section \ref{subsec:t-ohno-zagier}, we write $\Phi_{\calRS,\xi},\Phi_{\calRS,\xi}^{\star}$ for $\Phi_{\calRS,\xi}^0,\Phi_{\calRS,\xi}^1$ in the cases $t=0,1$, respectively, and similarly for the other functions. The following is a two-variable generalization of Sakurada's Li-type theorem \cite{sa}.
\begin{Thm}\label{thm:sym_li}
Let $\alpha,\beta$ satisfy $\alpha+\beta=u+v,\alpha\beta=w$.

\begin{enumerate}[(i)]
\item As formal power series in $u,v,w$, we have
\begin{align*}
&\frac{u\Phi_{\calRS,\xi,0}(u,v,w|x,y)}{\Phi_{\calRS,\xi}(u,v,w|x,y)}-\frac{v\Phi_{\calRS,\xi,0}(v,u,w|y,x)}{\Phi_{\calRS,\xi}(v,u,w|y,x)}\\
&=\frac{v-u}{uv-w}-\pi(\cot\pi(u-\alpha)+\cot\pi(u-\beta)-\cot\pi(x+u)+\cot\pi x+\cot\pi(y+v)-\cot\pi y)\\
&\frac{u\Phi_{\calRS,\xi,0}(u,v,w|x)}{\Phi_{\calRS,\xi}(u,v,w|x)}-\frac{v\Phi_{\calRS,\lambda,0}(v,u,w|x)}{\Phi_{\calRS,\lambda}(v,u,w|x)}\\
&=\frac{v-u}{uv-w}-\pi(\cot\pi(u-\alpha)+\cot\pi(u-\beta)-\cot\pi(x+u)+\cot\pi x)\\
&\frac{u\Phi_{\calRS,\chi,0}(u,v,w|x)}{\Phi_{\calRS,\chi}(u,v,w|x)}-\frac{v\Phi_{\calRS,\chi,0}(v,u,w|x)}{\Phi_{\calRS,\chi}(v,u,w|x)}=\frac{v-u}{uv-w}-\pi(\cot\pi(u-\alpha)+\cot\pi(u-\beta)).
\end{align*}
\item As formal power series in $u,v,w$, we have
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&u\Phi_{\calRS,\xi,0}^{\star}(-u,v,-w|x,y)-v\Phi_{\calRS,\xi,0}^{\star}(-v,u,-w|1-x-y,y)\\
&=\frac{v-u}{uv-w}-\pi(\cot\pi(u-\alpha)+\cot\pi(u-\beta)+\cot\pi(x-u)-\cot\pi x+\cot\pi(x+y+v)-\cot\pi(x+y))\\
&u\Phi^{\star}_{\calRS,\xi,0}(-u,v,-w|x)-v\Phi_{\calRS,\chi,0}^{\star}(-v,u,-w|1-x)\\
&=\frac{v-u}{uv-w}-\pi(\cot\pi(u-\alpha)+\cot\pi(u-\beta)+\cot\pi(x-u)-\cot\pi x)\\
&u\Phi^{\star}_{\calRS,\lambda,0}(-u,v,-w|x)-v\Phi_{\calRS,\lambda,0}^{\star}(-v,u,-w|x)\\
&=\frac{v-u}{uv-w}-\pi(\cot\pi(u-\alpha)+\cot\pi(u-\beta)).
\end{align*}
\endgroup
\end{enumerate}
\end{Thm}

\begin{proof}
We prove the first identity in (i). Set $t=0$ in Theorem \ref{thm:hms} (i) and rename the remaining $\gamma,\delta$ as $\alpha-v,\beta-v$. This gives
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\Phi_{\calRS,\xi,0}(u,v,w|x,y)\\
&=\Phi_{\xi,0}(u,v,w|x,y)+\frac{y\Phi_{\calRS,\xi}(u,v,w|x,y)}{(y+v)(y+v-\alpha)(y+v-\beta)}(1+(y+v)(y+v-u)\Phi^{\star}_{\xi,0}(-u,v,-w|1-x,x+y)),
\end{align*}
\endgroup
and hence
\begin{align*}
&\frac{u\Phi_{\calRS,\xi,0}(u,v,w|x,y)}{\Phi_{\calRS,\xi}(u,v,w|x,y)}-\frac{v\Phi_{\calRS,\xi,0}(v,u,w|y,x)}{\Phi_{\calRS,\xi}(v,u,w|y,x)}\\
&=\frac{u\Phi_{\xi,0}(u,v,w|x,y)}{\Phi_{\calRS,\xi}(u,v,w|x,y)}-\frac{v\Phi_{\xi,0}(v,u,w|y,x)}{\Phi_{\calRS,\xi}(v,u,w|y,x)}\\
&\qquad+\frac{uy}{(y+v)(y+v-\alpha)(y+v-\beta)}(1+(y+v)(y+v-u)\Phi^{\star}_{\xi,0}(-u,v,-w|1-x,x+y))\\
&\qquad-\frac{vx}{(x+u)(x+u-\alpha)(x+u-\beta)}(1+(x+u)(x+u-v)\Phi^{\star}_{\xi,0}(-v,u,-w|1-y,x+y)).
\end{align*}
In the last expression, Theorem \ref{thm:ohno-zagier} gives
\[
\Phi_{\xi,0}(u,v,w|x,y)=\Phi_{\xi,0}(v,u,w|y,x)=\frac 1{uv-w}(1-G(u,v,w|x,y)).
\]
Using this and the identity obtained in the proof of Theorem \ref{thm:li}, we simplify the expression to obtain
\begin{align*}
&\frac{u\Phi_{\calRS,\xi,0}(u,v,w|x,y)}{\Phi_{\calRS,\xi}(u,v,w|x,y)}-\frac{v\Phi_{\calRS,\xi,0}(v,u,w|y,x)}{\Phi_{\calRS,\xi}(v,u,w|y,x)}\\
&=\frac{v-u}{uv-w}+\frac{1-G(u,v,w|x,y)}{uv-w}\left(\frac{u}{\Phi_{\calRS,\xi}(u,v,w|x,y)}-\frac{v}{\Phi_{\calRS,\xi}(v,u,w|y,x)}\right)\\
&\qquad-\pi G(u,v,w|x,y)(\cot\pi(u-\alpha)+\cot\pi(u-\beta)-\cot\pi(x+u)+\cot\pi x+\cot\pi(y+v)-\cot\pi y).
\end{align*}
Simplifying by Theorem \ref{thm:sym_t-ohno-zagier} (i), we see that the coefficient of $G(u,v,w|x,y)-1$ vanishes, proving the desired identity. For (ii), set $t=0$ in Theorem \ref{thm:hms} (ii) and rename the remaining $\gamma,\delta$ as $\alpha-v,\beta-v$ to obtain
\begin{align*}
&\frac{y(y+v-u)}{(y+v-\alpha)(y+v-\beta)}\Phi_{\calRS,\xi,0}^{\star}(-u,v,-w|1-x,x+y)\\
&=\frac{\Phi_{\calRS,\xi,0}(u,v,w|x,y)}{\Phi_{\calRS,\xi}(u,v,w|x,y)}+\frac 1{(y+v-\alpha)(y+v-\beta)}\left(\frac 1{\Phi_{\calRS,\xi}(u,v,w|x,y)}-\frac{y}{y+v}\right).
\end{align*}
Substituting this into (i) and simplifying by Proposition \ref{prop:sym_xi_contiguous} proves (ii). The remaining identities follow by taking limits.
\end{proof}

Part (ii) of Theorem \ref{thm:sym_li} can also be proved by Sakurada's duality argument \cite{sa}. We use this approach for the finite analogue in Section \ref{subsec:fin_li}.

\subsection{Sum formula}\label{subsec:sym_sum}
For integers $1\leq i\leq r<k$, set
\[
I_i(k,r)\coloneqq \{(k_1,\dots,k_r)\in I(k,r);k_i\geq 2\}.
\]
Sum formulas involving sums over all indices of this kind are called $i$-admissible sum formulas. Murahara \cite[Theorem 1.2]{mu2} proved the $i$-admissible sum formula for symmetric multiple zeta values. As formal power series in $u,v,w$, define
\begin{align*}
\Psi_{\calRS,\xi}(u,v|x,y)&\coloneqq \Phi_{\calRS,\xi}(u,v,uv|x,y)\\
\Psi_{\calRS,f}(u,v|x)&\coloneqq \Phi_{\calRS,f}(u,v,uv|x),\qquad f\in\{\xi,\lambda,\chi\}\\
\Psi_{\xi}^+(u,v|x,y)&\coloneqq \Phi_{\xi}^+(u,v,uv|x,y)\\
\Psi_{\xi}(u,v|x)&\coloneqq \Phi_{\xi}(u,v,uv|x)\\
\Psi_{f}^+(u,v|x)&\coloneqq \Phi_f^+(u,v,uv|x),\qquad f\in\{\lambda,\chi\}\\
\Psi_{\calRS,\xi}^-(u,v|x,y)&\coloneqq \Phi_{\calRS,\xi}^-(u,v,uv|x,y)\\
\Psi_{\calRS,\xi}(u,v,w|x,y)&\coloneqq \sum_{1\leq i\leq r<k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}\xi_{\calRS}(\bk|x,y)\\
\Psi_{\calRS,f}(u,v,w|x)&\coloneqq \sum_{1\leq i\leq r<k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}f_{\calRS}(\bk|x),\qquad f\in\{\xi,\lambda,\chi\}\\
\Psi_{\xi}^+(u,v,w|x,y)&\coloneqq \sum_{1\leq i\leq r<k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}\xi^+(\bk|x,y)\\
\Psi_{\xi}(u,v,w|x)&\coloneqq \sum_{1\leq i\leq r<k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}\xi(\bk|x)\\
\Psi_{f}^+(u,v,w|x)&\coloneqq \sum_{1\leq i\leq r<k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}f^+(\bk|x),\qquad f\in\{\lambda,\chi\}\\
\Psi_{\calRS,\xi}^-(u,v,w|x,y)&\coloneqq \sum_{1\leq i\leq r<k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}\xi_{\calRS}^-(\bk|x,y).
\end{align*}
\begin{Thm}\label{thm:sym_i-adm_hyp}
Let $u,v,w$ be indeterminates.
\begin{enumerate}[(i)]
\item As formal power series in $u,v$, we have
\begin{align*}
\Psi_{\xi}^+(u,v|x,y)&=\frac{\Gamma(1-u)\Gamma(x+u-v)\Gamma(1-y)\Gamma(x+y+v)}{\Gamma(1-u+v)\Gamma(x+u)\Gamma(1-y-v)\Gamma(x+y)}\\
\Psi_{\calRS,\xi}^-(u,v|x,y)&=\frac{\Gamma(1-u)\Gamma(1-x+u-v)\Gamma(y)\Gamma(1-x-y+v)}{\Gamma(1-u+v)\Gamma(1-x+u)\Gamma(y-v)\Gamma(1-x-y)}\\
\Psi_{\calRS,\xi}(u,v|x,y)&=\frac{u\sin\pi(u-v)\sin\pi(x+u)\sin\pi(y+v)\sin\pi(x+y)}{(u-v)\sin\pi u\sin\pi(x+u-v)\sin\pi y\sin\pi(x+y+v)}\\
\Psi_{\xi}(u,v|x)&=e^{-2\gamma_{\mathrm{E}}v}\frac{\Gamma(1-u)\Gamma(x+u-v)}{\Gamma(1-u+v)\Gamma(x+u)}\\
\Psi_{\calRS,\xi}(u,v|x)&=\frac{u\sin\pi(u-v)\sin\pi(x+u)}{(u-v)\sin\pi u\sin\pi(x+u-v)}\\
\Psi_{\lambda}^+(u,v|x)&=\frac{\Gamma(1-u)\Gamma(1-x)}{\Gamma(1-u+v)\Gamma(1-x-v)}\\
\Psi_{\calRS,\lambda}(u,v|x)&=\frac{u\sin\pi(u-v)\sin\pi(x+v)}{(u-v)\sin\pi u\sin\pi x}\\
\Psi_{\chi}^+(u,v|x)&=\frac{\Gamma(1-u)\Gamma(x+v)}{\Gamma(1-u+v)\Gamma(x)}\\
\Psi_{\calRS,\chi}(u,v|x)&=\frac{u\sin\pi(u-v)\sin\pi x}{(u-v)\sin\pi u\sin\pi(x+v)}.
\end{align*}
\item As formal power series in $u,v,w$, we have
\begin{align*}
\Psi_{\xi}^+(u,v,w|x,y)
&=\Psi_{\xi}^+(u,w|x,y)\left(-\frac 1{x(x+u-v)}\right.\\*
&\qquad\left.+\frac 1{v-u}\sum_{0<n}\frac{2n+x}{n(n+x)}\frac{(v-u,1-y-v,x+u-w,x+y+w)_n}{(1+x+u-v,x+y+v,1-u+w,1-y-w)_n}\right)\\
\Psi_{\xi}(u,v,w|x)&=\Psi_{\xi}(u,w|x)\left(-\frac 1{x(x+u-v)}+\frac 1{v-u}\sum_{0<n}\frac{2n+x}{n(n+x)}\frac{(v-u,x+u-w)_n}{(1+x+u-v,1-u+w)_n}\right)\\
\Psi_{\lambda}^+(u,v,w|x)&=\frac{\Psi_{\lambda}^+(u,w|x)}{v-u}\sum_{0<n}\frac{(v-u,1-x-v)_n}{n(1-u+w,1-x-w)_n}\\
\Psi_{\chi}^+(u,v,w|x)&=\frac{\Psi_{\chi}^+(u,w|x)}{v-u}\sum_{0<n}\frac{(v-u,x+w)_n}{n(1-u+w,x+v)_n}.
\end{align*}

\item As formal power series in $u,v,w$, we have
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\Psi_{\calRS,\xi}^-(u,v,w|x,y)&=\frac{\Psi_{\calRS,\xi}^-(u,w|x,y)}{v-u}\sum_{0<n}\frac{2n-x}{n(n-x)}\frac{(v-u,y-v,1-x-y+w,-x+u-w)_n}{(1-x-y+v,1-x+u-v,1-u+w,y-w)_n}.
\end{align*}
\endgroup
\item As formal power series in $u,v,w$, we have
\begin{align*}
\Psi_{\calRS,\xi}(u,v,w|x,y)
&=\Psi_{\calRS,\xi}(u,w|x,y)\left(-\frac 1{x(x+u-v)}\right.\\*
&\qquad\left.+\frac 1{v-u}\sum_{0<n}\frac{2n+x}{n(n+x)}\frac{(v-u,1-y-v,x+u-w,x+y+w)_n}{(1+x+u-v,x+y+v,1-u+w,1-y-w)_n}\right)\\
&\qquad+\frac{\Psi_{\calRS,\xi}(u,v|x,y)}{u-w}\\
&\qquad\qquad\cdot\sum_{0<n}\frac{2n-x}{n(n-x)}\frac{(u-w,y+w,1-x-y-v,-x-u+v)_n}{(1-x-y-w,1-x-u+w,1+u-v,y+v)_n}\\
\Psi_{\calRS,\xi}(u,v,w|x)
&=\Psi_{\calRS,\xi}(u,w|x)\\
&\qquad\cdot\left(-\frac 1{x(x+u-v)}+\frac 1{v-u}\sum_{0<n}\frac{2n+x}{n(n+x)}\frac{(v-u,x+u-w)_n}{(1+x+u-v,1-u+w)_n}\right)\\
&\qquad+\frac{\Psi_{\calRS,\xi}(u,v|x)}{u-w}\sum_{0<n}\frac{2n-x}{n(n-x)}\frac{(u-w,-x-u+v)_n}{(1-x-u+w,1+u-v)_n}\\
\Psi_{\calRS,\lambda}(u,v,w|x)&=\frac{\Psi_{\calRS,\lambda}(u,w|x)}{v-u}\sum_{0<n}\frac{(v-u,1-x-v)_n}{n(1-u+w,1-x-w)_n}\\
&\qquad+\frac{\Psi_{\calRS,\lambda}(u,v|x)}{u-w}\sum_{0<n}\frac{(u-w,x+w)_n}{n(1+u-v,x+v)_n}\\
\Psi_{\calRS,\chi}(u,v,w|x)&=\frac{\Psi_{\calRS,\chi}(u,w|x)}{v-u}\sum_{0<n}\frac{(v-u,x+w)_n}{n(1-u+w,x+v)_n}\\
&\qquad+\frac{\Psi_{\calRS,\chi}(u,v|x)}{u-w}\sum_{0<n}\frac{(u-w,1-x-v)_n}{n(1+u-v,1-x-w)_n}.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
Part (i) follows by setting $t=0, w=uv$ in Theorem \ref{thm:t-ohno-zagier} (i), Corollary \ref{cor:t-ohno-zagier} (i), and Theorem \ref{thm:sym_t-ohno-zagier} (i). We prove the first identity in (ii). For $0\prec^+n\in\ZZ_{x,y}^+$, set
\[
f(n)\coloneqq \begin{cases}
\frac 1{n-u},&n\in\ZZ\\
\frac 1{n+u},&n\in\ZZ_x\\
-\frac 1n,&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\]
Then the argument of Lemma \ref{lem:local_sum} gives
\begin{align*}
\Psi_{\xi}^+(u,v,w|x,y)
&=\sum_{1\leq i\leq r}v^{i-1}w^{r-i}\sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots\triangleleft^+ n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}f(n_1)\cdots f(n_{i-1})\frac{\epsilon_2^+(n_i)f(n_i)}{n_i}f(n_{i+1})\cdots f(n_r)\\
&=\lim_{N\to\infty}\sum_{\substack{0\prec^+ n\triangleleft^+N\\n\in\ZZ}}\frac{\prod_{\substack{0\prec^+ j\triangleleft^+ n\\j\in\ZZ}}\left(1+\frac{v}{j-u}\right)\prod_{\substack{0\prec^+ k\triangleleft^+ n\\k\in\ZZ_{-y}}}\left(1-\frac{v}{k}\right)}{\prod_{\substack{0\prec^+ j\triangleleft^+ n\\j\in\ZZ_x}}\left(1-\frac{v}{j+u}\right)\prod_{\substack{0\prec^+ k\triangleleft^+ n\\k\in\ZZ_{x+y}}}\left(1+\frac{v}{k}\right)}\frac 1{n(n-u)}\\
&\qquad\qquad\qquad\qquad\qquad\cdot\frac{\prod_{\substack{n\triangleleft^+ j\triangleleft^+ N\\j\in\ZZ}}\left(1+\frac{w}{j-u}\right)\prod_{\substack{n\triangleleft^+ k\triangleleft^+ N\\k\in\ZZ_{-y}}}\left(1-\frac{w}{k}\right)}{\prod_{\substack{n\triangleleft^+ j\triangleleft^+ N\\j\in\ZZ_x}}\left(1-\frac{w}{j+u}\right)\prod_{\substack{n\triangleleft^+ k\triangleleft^+ N\\k\in\ZZ_{x+y}}}\left(1+\frac{w}{k}\right)}\\
&\qquad-\lim_{N\to\infty}\sum_{\substack{0\prec^+ n\triangleleft^+N\\n\in\ZZ_x}}\frac{\prod_{\substack{0\prec^+ j\triangleleft^+ n\\j\in\ZZ}}\left(1+\frac{v}{j-u}\right)\prod_{\substack{0\prec^+ k\triangleleft^+ n\\k\in\ZZ_{-y}}}\left(1-\frac{v}{k}\right)}{\prod_{\substack{0\prec^+ j\triangleleft^+ n\\j\in\ZZ_x}}\left(1-\frac{v}{j+u}\right)\prod_{\substack{0\prec^+ k\triangleleft^+ n\\k\in\ZZ_{x+y}}}\left(1+\frac{v}{k}\right)}\frac 1{n(n+u)}\\
&\qquad\qquad\qquad\qquad\qquad\qquad\cdot\frac{\prod_{\substack{n\triangleleft^+ j\triangleleft^+ N\\j\in\ZZ}}\left(1+\frac{w}{j-u}\right)\prod_{\substack{n\triangleleft^+ k\triangleleft^+ N\\k\in\ZZ_{-y}}}\left(1-\frac{w}{k}\right)}{\prod_{\substack{n\triangleleft^+ j\triangleleft^+ N\\j\in\ZZ_x}}\left(1-\frac{w}{j+u}\right)\prod_{\substack{n\triangleleft^+ k\triangleleft^+ N\\k\in\ZZ_{x+y}}}\left(1+\frac{w}{k}\right)}\\
&=\Psi_{\xi}^+(u,w|x,y)\sum_{\substack{0<n}}\frac{(1+v-u)_{n-1}(x+u,1-y-v,x+y)_n}{(1-u)_{n-1}(x+u-v,1-y,x+y+v)_n}\frac 1{n(n-u)}\\
&\qquad\qquad\qquad\qquad\qquad\cdot\frac{(1-u,x+u-w,1-y,x+y+w)_n}{(1+w-u,x+u,1-y-w,x+y)_n}\\
&\qquad-\Psi_{\xi}^+(u,w|x,y)\sum_{\substack{0\leq n}}\frac{(1+v-u)_n(x+u)_{n+1}(1-y-v,x+y)_n}{(1-u)_n(x+u-v)_{n+1}(1-y,x+y+v)_n}\frac1{(n+x)(n+x+u)}\\
&\qquad\qquad\qquad\qquad\qquad\qquad\cdot\frac{(1-u,x+u-w,1-y,x+y+w)_n}{(1+w-u,x+u,1-y-w,x+y)_n}.
\end{align*}
Simplifying the last expression gives the desired identity. The first identity in (iii) follows similarly. To obtain the first identity in (iv), use
\[
\Psi_{\calRS,\xi}(u,v,w|x,y)=\Psi_{\xi}^+(u,v,w|x,y)\Psi_{\calRS,\xi}^-(-u,-w|x,y)+\Psi_{\xi}^+(u,v|x,y)\Psi_{\calRS,\xi}^-(-u,-w,-v|x,y)
\]
together with (i) and the first identities in (ii) and (iii). The remaining identities follow by taking limits.
\end{proof}

Making the substitutions $a\mapsto a+b,f\mapsto f+b$ in Corollary \ref{cor:classical_sum} (i), differentiating in the shift parameter and evaluating at $b=0$, and simplifying gives the following result.
\begin{Lem}\label{lem:limit_dougall}
If $1+2a=c+d+e+f$, then
\begin{align*}
&\sum_{0<n}\frac{2n+a}{n(n+a)}\frac{(c,d,e,f)_n}{(1+a-c,1+a-d,1+a-e,1+a-f)_n}\\
&\qquad-\frac{\sin\pi c\sin\pi d\sin\pi e\sin\pi f}{\sin\pi(c-a)\sin\pi(d-a)\sin\pi(e-a)\sin\pi(f-a)}\sum_{0<n}\frac{2n-a}{n(n-a)}\frac{(c-a,d-a,e-a,f-a)_n}{(1-c,1-d,1-e,1-f)_n}\\
&=\psi(1+a-c)+\psi(1+a-d)+\psi(1+a-e)+\psi(f-a)\\
&\qquad-\psi(1+a)-\psi(1+a-c-d)-\psi(1+a-c-e)-\psi(1+a-d-e)\\
&\qquad+\frac{\sin\pi c\sin\pi d\sin\pi e\sin\pi f}{\sin\pi(c-a)\sin\pi(d-a)\sin\pi(e-a)\sin\pi(f-a)}\\
&\qquad\cdot\bigg(\psi(1-a)-\psi(1-c)-\psi(1-d)-\psi(1-e)-\psi(f)\\
&\qquad\qquad +\psi(1+a-c-d)+\psi(1+a-c-e)+\psi(1+a-d-e)\bigg).
\end{align*}
\end{Lem}

Kawamura--Maesaka--Ono \cite[Proposition 5.6, (5.3)]{kmo} gave a generating function form of the $i$-admissible sum formula for refined symmetric multiple zeta values. The following generalizes their formula.
\begin{Thm}\label{thm:sym_i-admissible}
As formal power series in $u,v,w$, we have
\begin{align*}
\Psi_{\calRS,\xi}(u,v,w|x,y)&=\frac{\Psi_{\calRS,\xi}(u,w|x,y)}{v-u}\bigg(\psi(u-w)+\psi(x+u-v)+\psi(x+y+v)+\psi(1-y-w)\\
&\qquad\qquad-\psi(x)-\psi(x+y+u)-\psi(1-y+u-v-w)-\psi(v-w)\bigg)\\
&\qquad+\frac{\Psi_{\calRS,\xi}(u,v|x,y)}{w-u}\bigg(\psi(1-x)-\psi(1+u-v)-\psi(y+v)-\psi(1-x-y-w)\\
&\qquad\qquad-\psi(x+u-w)+\psi(x+y+u)+\psi(1-y+u-v-w)+\psi(v-w)\bigg)\\
\Psi_{\calRS,\xi}(u,v,w|x)&=\frac{\Psi_{\calRS,\xi}(u,w|x)}{v-u}(\psi(u-w)+\psi(x+u-v)-\psi(x)-\psi(v-w))\\
&\qquad+\frac{\Psi_{\calRS,\xi}(u,v|x)}{w-u}(\psi(1-x)-\psi(1+u-v)-\psi(x+u-w)+\psi(v-w))\\
\Psi_{\calRS,\lambda}(u,v,w|x)
&=\frac{\Psi_{\calRS,\lambda}(u,w|x)}{v-u}(\psi(u-w)+\psi(1-x-w)-\psi(1-x+u-v-w)-\psi(v-w))\\
&\qquad+\frac{\Psi_{\calRS,\lambda}(u,v|x)}{w-u}(-\psi(1+u-v)-\psi(x+v)+\psi(1-x+u-v-w)+\psi(v-w))\\
\Psi_{\calRS,\chi}(u,v,w|x)
&=\frac{\Psi_{\calRS,\chi}(u,w|x)}{v-u}(\psi(u-w)+\psi(x+v)-\psi(x+u)-\psi(v-w))\\
&\qquad+\frac{\Psi_{\calRS,\chi}(u,v|x)}{w-u}(-\psi(1+u-v)-\psi(1-x-w)+\psi(x+u)+\psi(v-w)).
\end{align*}
\end{Thm}

\begin{proof}
It suffices to prove the first identity, since the rest follow by taking limits. By Theorem \ref{thm:sym_i-adm_hyp} (i) and (iv), we have
\begin{align*}
&\Psi_{\calRS,\xi}(u,v,w|x,y)\\
&=-\frac{\Psi_{\calRS,\xi}(u,w|x,y)}{x(x+u-v)}+\frac{\Psi_{\calRS,\xi}(u,w|x,y)}{v-u}\\
&\qquad\cdot \bigg(\sum_{0<n}\frac{2n+x}{n(n+x)}\frac{(v-u,1-y-v,x+u-w,x+y+w)_n}{(1+x+u-v,x+y+v,1-u+w,1-y-w)_n}\\
&\qquad\qquad-\frac{(u-v)\Psi_{\calRS,\xi}(u,v|x,y)}{(u-w)\Psi_{\calRS,\xi}(u,w|x,y)}\sum_{0<n}\frac{2n-x}{n(n-x)}\frac{(u-w,y+w,1-x-y-v,-x-u+v)_n}{(1-x-y-w,1-x-u+w,1+u-v,y+v)_n} \bigg).
\end{align*}
Now
\begin{align*}
\frac{(u-v)\Psi_{\calRS,\xi}(u,v|x,y)}{(u-w)\Psi_{\calRS,\xi}(u,w|x,y)}=\frac{\sin\pi(u-v)\sin\pi(x+u-w)\sin\pi(y+v)\sin\pi(x+y+w)}{\sin\pi(u-w)\sin\pi(x+u-v)\sin\pi(y+w)\sin\pi(x+y+v)},
\end{align*}
so setting $(a,c,d,e,f)=(x,v-u,1-y-v,x+y+w,x+u-w)$ in Lemma \ref{lem:limit_dougall} gives
\begin{align*}
\Psi_{\calRS,\xi}(u,v,w|x,y)
&=-\frac{\Psi_{\calRS,\xi}(u,w|x,y)}{x(x+u-v)}+\frac{\Psi_{\calRS,\xi}(u,w|x,y)}{v-u}\\
&\qquad\cdot\bigg(\psi(1+x+u-v)+\psi(x+y+v)+\psi(1-y-w)+\psi(u-w)\\
&\qquad\qquad-\psi(1+x)-\psi(x+y+u)-\psi(1-y+u-v-w)-\psi(v-w)\bigg)\\
&\qquad+\frac{\Psi_{\calRS,\xi}(u,v|x,y)}{w-u}\bigg(\psi(1-x)-\psi(1+u-v)-\psi(y+v)-\psi(1-x-y-w)\\
&\qquad\qquad-\psi(x+u-w)+\psi(x+y+u)+\psi(1-y+u-v-w)+\psi(v-w)\bigg).
\end{align*}
The recurrence for the digamma function gives
\[
\psi(1+x+u-v)=\psi(x+u-v)+\frac 1{x+u-v},\quad \psi(1+x)=\psi(x)+\frac 1x.
\]
Using these two identities gives the desired formula.

\end{proof}

\subsection{Block shuffle identities}\label{subsec:sym_block_shuffle}
The second identity of Theorem \ref{thm:sym_block_shuffle} proves the period version of the conjectural block shuffle identity of Hirose--Sato \cite[Conjecture 54]{hs1} for refined symmetric multiple zeta values, restricted to indices admissible at both ends. We conjecture the following analogue.
\begin{Conj}
Let $\bk$ and $\bl$ be nonempty indices admissible at both ends, with all entries of the latter odd. Then the following statements hold.
\begin{enumerate}[(i)]
\item We have
\begin{align*}
\chi_{\calRS}(\block((\bk\bsh \bl)_{\down})|x)=0.
\end{align*}
\item If $\bl$ is of maximal height, then
\begin{align*}
\lambda_{\calRS}(\block((\bk\bsh \bl)_{\down})|x)=0.
\end{align*}
\end{enumerate}
\end{Conj}

We conjecture the following star version.
\begin{Conj}
Let $\bk$ and $\bl$ be nonempty indices, with all entries of the latter odd. Then
\begin{align*}
\lambda_{\calRS}^\star(\mu((\bk\bsh \bl)_{\up})|x)&=\lambda_{\calRS}^\star(\mu(\bk\bsh \bl,1)|x)=0.
\end{align*}
\end{Conj}

The case $x=\frac 12$ of this conjecture holds for arbitrary nonempty indices $\bk,\bl$, as we prove in Section \ref{sec:specialization}, Corollary \ref{cor:sym_star_block_shuffle}.

\subsection{Algebraic structure}\label{subsec:sym_algebra}
For a nonnegative integer $k$, set
\[
\calZ_{\calRS,k}\coloneqq \mathrm{span}_\QQ\{\zeta_{\calRS}(\bk);\bk\in I(k)\}.
\]
Taking formal direct sums, define
\begin{align*}
\calZ_{\calRS}^{x,y}&\coloneqq \bigoplus_{0\leq k}\calZ_{\calRS,k}^{x,y},\quad \calZ_{\calRS}^{f,x}\coloneqq \bigoplus_{0\leq k}\calZ_{\calRS,k}^{f,x},\qquad f\in\{\xi,\lambda,\chi\}\\
\calZ_{\calRS}&\coloneqq \bigoplus_{0\leq k}\calZ_{\calRS,k}.
\end{align*}
For the space of ordinary refined symmetric multiple zeta values and a nonnegative integer $k$, we have
\[
\calZ_{\calRS,k}=\calZ_k\oplus \pi i\calZ_{k-1},
\]
as shown by Hirose \cite[Proposition 16]{hi1}. Here we take $\calZ_{n}\coloneqq 0$ for negative integers $n$. The displayed decomposition follows from a theorem of Yasuda \cite{yas}. The dimension conjecture for refined symmetric multiple zeta values thus reduces to the dimension conjecture for multiple zeta values. For the two-variable function and its one-variable specializations $\xi_{\calRS},\lambda_{\calRS},\chi_{\calRS}$, duality first gives $\calZ_{\calRS,k}^{\xi,x}=\calZ_{\calRS,k}^{\chi,x}$. The harmonic relations for the one-variable function $\xi_{\calRS}$ then imply the following.

\begin{Prop}
For $f\in\{\xi,\chi\}$, the space $\calZ_{\calRS}^{f,x}$ is a graded $\QQ$-algebra. Explicitly, for nonnegative integers $k,l$,
\[
\calZ_{\calRS,k}^{f,x}\calZ_{\calRS,l}^{f,x}\subset\calZ_{\calRS,k+l}^{f,x}.
\]
\end{Prop}

This fails for $\lambda_{\calRS}$. Indeed,
\[
\pi^2\cot^2\pi x=\lambda_{\calRS}(1|x)^2\notin \calZ_{\calRS,2}^{\lambda,x}=\QQ\lambda_{\calRS}(2|x)=\QQ\pi^2.
\]
Thus the space for the two-variable function $\xi_{\calRS}$ is also not closed under multiplication. We conjecture the following dimensions.

\begin{align*}
&\sum_{0\leq k}(\dim_{\QQ}\calZ_{\calRS,k}^{\xi,x})t^k\\
&\overset{\text{?}}=1+t+2t^2+3t^3+5t^4+9t^5+14t^6+24t^7+39t^8+64t^9+105t^{10}+171t^{11}+278t^{12}\\
&\qquad+453t^{13}+736t^{14}+1195t^{15}+1939t^{16}+3144t^{17}+5097t^{18}+8259t^{19}+13379t^{20}+\cdots\\
&\sum_{0\leq k}(\dim_{\QQ}\calZ_{\calRS,k}^{\lambda,x})t^k\\
&\overset{\text{?}}=1+t+t^2+2t^3+2t^4+5t^5+6t^6+11t^7+17t^8+27t^9+44t^{10}+70t^{11}+112t^{12}\\
&\qquad+181t^{13}+292t^{14}+470t^{15}+759t^{16}+1224t^{17}+1978t^{18}+3195t^{19}\\
&\qquad\qquad+5163t^{20}+8346t^{21}+13493t^{22}+21817t^{23}+35283t^{24}+\cdots\\
&\sum_{0\leq k}(\dim_{\QQ}\calZ_{\calRS,k}^{x,y})t^k\\
&\overset{\text{?}}=1+t+2t^2+4t^3+7t^4+13t^5+23t^6+42t^7+74t^8+132t^9\\
&\qquad+233t^{10}+412t^{11}+724t^{12}+1274t^{13}+2237t^{14}+3924t^{15}+\cdots.
\end{align*}
We make the following conjecture for the one-variable refined symmetric analogues.
\begin{Conj}
As formal power series in $t$, we have
\begin{align*}
\sum_{0\leq k}(\dim_{\QQ}\calZ_{\calRS,k}^{\xi,x})t^k&=\frac{1-t^3}{(1-t-t^2)(1-\OO(t)+\SS(t))}\\
\sum_{0\leq k}(\dim_{\QQ}\calZ_{\calRS,k}^{\lambda,x})t^k&=\frac{(1-2t^2)(1-t^3)}{(1-t^2)(1-t-t^2)(1-\OO(t)+\SS(t))}.
\end{align*}
\end{Conj}
The first identity also gives the dimension generating function for $\calZ_{\calRS,k}^{\chi,x}$,
since $\calZ_{\calRS,k}^{\xi,x}=\calZ_{\calRS,k}^{\chi,x}$ by duality.

For $f\in\{\xi,\lambda,\chi\}$ and $0\leq d\leq k$, let
$\calF_d\calZ_{\calRS,k}^{f,x}$ be the $\QQ$-vector space spanned by the functions
$f_{\calRS}(\bk|x)$ at indices of weight $k$ and depth at most $d$. Put
\[
\gr_d\calZ_{\calRS,k}^{f,x}\coloneqq
\calF_d\calZ_{\calRS,k}^{f,x}/\calF_{d-1}\calZ_{\calRS,k}^{f,x},
\qquad
\calF_{-1}\calZ_{\calRS,k}^{f,x}\coloneqq 0.
\]

Rank computations over finite fields give estimates for $\dim_\QQ\gr_d\calZ_{\calRS,k}^{f,x}$ listed in Tables \ref{tab:xi-rs-x-depth-dimensions}--\ref{tab:chi-rs-x-depth-dimensions}.
\subsection{A common generalization}\label{subsec:unified_generalization}
Let $x_1,x_2,x_3,x_4\in\CC$. Assume that none is a negative integer and at least one is an integer. Put $\calX\coloneqq (x_1,x_2,x_3,x_4)$. Define the total orders $\prec^+,\prec^-$ on $\ZZ_\calX$ by requiring that, for $n\in\ZZ$,
\begin{align*}
&n+x_1\prec^+n+x_2\prec^+n+x_3\prec^+n+x_4\prec^+ n+x_1+1\\
&n+x_4\prec^-n+x_3\prec^-n+x_2\prec^-n+x_1\prec^- n+x_4+1.
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$, we now define
\begin{align*}
z_{k,\calX}&\coloneqq z_{k,x_1}+(-1)^{k-1}z_{k,x_2}-\delta_{k,1}(z_{k,x_3}+z_{k,x_4})\\
\zeta^{\pm}_N(\bk|\calX;t)&\coloneqq \zeta^{\pm}_N(\bk|x_1,x_2,x_3,x_4;t)\coloneqq \zeta^{\prec^{\pm}}_N(S_{x_2,x_4}(z_{k_1,\calX}\cdots z_{k_r,\calX});t)\\
\zeta^{\pm}(\bk|\calX;t)&\coloneqq \zeta^{\pm}(\bk|x_1,x_2,x_3,x_4;t)\coloneqq \zeta^{\prec^{\pm}}(S_{x_2,x_4}(z_{k_1,\calX}\cdots z_{k_r,\calX});t)\\
\zeta^{\pm}_N(\bk|\calX)&\coloneqq \zeta^{\pm}_N(\bk|x_1,x_2,x_3,x_4)\coloneqq \zeta^{\pm}_N(\bk|\calX;0)\\
\zeta^{\pm}(\bk|\calX)&\coloneqq \zeta^{\pm}(\bk|x_1,x_2,x_3,x_4)\coloneqq \zeta^{\pm}(\bk|\calX;0).
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
\xi^+(\bk|x,y)&=\zeta^+(\bk|0,x,1-y,x+y)\\
\xi^-(\bk|x,y)&=(-1)^{\wt(\bk)-\dep(\bk)}\zeta^-(\bk|x+y,y,x+2y-1,0),\qquad k_1\geq 2\\
\xi_{\mathcal{RS}}^-(\bk|x,y)&=\zeta^-(\bk|1,1-x,y,1-x-y)\\
\xi_{\mathcal{RS}}^{\vee,+}(\bk|x,y)&=\zeta^-(\bk|x+y,x,2x+y-1,0),\qquad k_1\geq 2\\
\xi_{\mathcal{RS}}^{\vee,-}(\bk|x,y)&=\zeta^+(\bk|-x-y,-x,1-2x-y,0),\qquad k_1\geq 2\\
\xi_{\mathcal{K}}^+(\bk|x,y)&=\zeta^-(\bk|1,x+y,y,x)\\
\xi_{\mathcal{K}}^-(\bk|x,y;t)&=(-1)^{\wt(\bk)-\dep(\bk)}\zeta^+(\bk|x+y,1,1+x,1+y;t).
\end{align*}
The four-variable functions $\zeta^\pm(\bk|\calX)$ may thus provide a common framework for the dualities above and for the connectors and connected sums used to prove them.

\section{Finite analogues}\label{sec:finite}
Throughout this section $p$ is a prime. For a nonempty index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $N$, define the multiple harmonic sum by
\begin{align*}
\zeta_N(\bk)\coloneqq \sum_{0<n_1<\cdots<n_r<N}\frac 1{n_1^{k_1}\cdots n_r^{k_r}},
\end{align*}
with $\zeta_N(\varnothing)\coloneqq 1$ for the empty index. The finite multiple zeta value is defined by
\begin{align*}
\zeta_{\calA}(\bk)&\coloneqq \left(\zeta_p(\bk)\bmod p\right)_p\in\mathcal{A}\coloneqq \frac{\prod_{p:\text{prime}}\FF_p}{\bigoplus_{p:\text{prime}}\FF_p}.
\end{align*}
For a nonnegative integer $k$, define the vector space over $\QQ$ spanned by the finite multiple zeta values of that weight by
\begin{align*}
\mathcal{Z}_{\calA,k}&\coloneqq \mathrm{span}_\QQ\{\zeta_{\calA}(k_1,\dots,k_r);(k_1,\dots,k_r)\in I(k)\},
\end{align*}
and form the formal direct sum
\[
\mathcal{Z}_{\calA}\coloneqq\bigoplus_{0\leq k}\mathcal{Z}_{\calA,k}.
\]
For an index $\bk$ of weight $k$, define the symmetric multiple zeta value by
\begin{align*}
\zeta_{\calS}(\bk)\coloneqq (\zeta_{\mathcal{RS}}(\bk)\bmod {\pi i\mathcal{Z}_{\calRS,k-1}})\in\calZ_{\calS,k}\coloneqq \calZ_{\calRS,k}/\pi i\calZ_{\calRS,k-1},
\end{align*}
where $\calZ_{\calRS,-1}\coloneqq 0$. Taking the formal direct sum, set
\[
\calZ_{\calS}\coloneqq\bigoplus_{0\leq k}\calZ_{\calS,k}.
\]
The Kaneko--Zagier conjecture \cite{kz} asserts that the correspondence given on indices $\bk$ by
\begin{align*}
\zeta_{\calA}(\bk)\mapsto \zeta_{\calS}(\bk)
\end{align*}
induces a well-defined $\QQ$-algebra isomorphism
\begin{align*}
\calZ_\calA\simeq \calZ_\calS.
\end{align*}
In Section \ref{sec:symmetric} we studied the refined symmetric analogue $\xi_{\calRS}(\bk|x,y)$ of $\xi(\bk|x,y)$. We now introduce the finite analogue $\xi_{\calA}(\bk|x,y)$ of $\xi(\bk|x,y)$ and study its properties. The $\boldsymbol{p}$-adic finite multiple zeta values introduced by Rosen \cite{r} and Seki \cite{se2} extend finite multiple zeta values by allowing reduction modulo arbitrary powers of $p$. There is also an extensive literature on these values, which we shall not discuss in detail here.

\subsection{Definitions}\label{subsec:fin_definition}
For indeterminates $x,y$, a nonnegative integer $N$, and a nonempty
index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
\xi_N^+(\bk|x,y)&=\zeta_N^{\prec^+}\bigl(S_{x,x+y}(z_{k_1,x,y}^+\cdots z_{k_r,x,y}^+)\bigr)\\
\xi_N(\bk|x)&\coloneqq \zeta_N\bigl(S_x((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,x}))\bigr)\\
\lambda_N^+(\bk|x)&\coloneqq \zeta_N\bigl((z_{k_1}-\delta_{k_1,1}z_{1,1-x})\cdots(z_{k_r}-\delta_{k_r,1}z_{1,1-x})\bigr)\\
\chi_N^+(\bk|x)&\coloneqq \zeta_N\bigl(S_x((z_{k_1}-\delta_{k_1,1}z_{1,x})\cdots(z_{k_r}-\delta_{k_r,1}z_{1,x}))\bigr).
\end{align*}
For the empty index, all four sums equal $1$.
Taking $N=p$ and reducing modulo $p$, we define
\begin{align*}
\xi_{\calA}(\bk|x,y)&\coloneqq \left(\xi_p^+(\bk|x,y)\bmod p\right)_p\in\mathcal{A}_{x,y}\coloneqq \frac{\prod_{p:\text{prime}}\FF_p(x,y)}{\bigoplus_{p:\text{prime}}\FF_p(x,y)}\\
\xi_{\calA}(\bk|x)&\coloneqq \left(\xi_p(\bk|x)\bmod p\right)_p\in\mathcal{A}_{x}\coloneqq \frac{\prod_{p:\text{prime}}\FF_p(x)}{\bigoplus_{p:\text{prime}}\FF_p(x)}\\
\lambda_{\calA}(\bk|x)&\coloneqq \left(\lambda_p^+(\bk|x)\bmod p\right)_p\in\mathcal{A}_{x}\\
\chi_{\calA}(\bk|x)&\coloneqq \left(\chi_p^+(\bk|x)\bmod p\right)_p\in\mathcal{A}_{x}.
\end{align*}
As in the reversal formula for ordinary finite multiple zeta values, the substitution $n\mapsto p-n$ gives, for an index $\bk$, the reversal formulas
\begin{align*}
\xi_{\calA}(\overleftarrow{\bk}|x)&=(-1)^{\wt(\bk)}\xi_{\calA}(\bk|1-x)\\
\lambda_{\calA}(\overleftarrow{\bk}|x)&=(-1)^{\wt(\bk)}\lambda_{\calA}(\bk|1-x)\\
\chi_{\calA}(\overleftarrow{\bk}|x)&=(-1)^{\wt(\bk)}\chi_{\calA}(\bk|1-x).
\end{align*}
For $f(x)\in \FF_p(x)$, set $g(t)\coloneqq f\left(\frac 1t\right)$. If $g(t)$ has no pole at $t=0$, define
\begin{align*}
\ev_{x=\infty}f(x)\coloneqq g(0).
\end{align*}
The two-variable case is defined similarly. This corresponds formally to taking $x\to\infty$. We thus obtain the following analogue of Proposition \ref{prop:limit}
\begin{align*}
\ev_{y=\infty}\xi_{\calA}(\bk|x,y)&=\xi_{\calA}(\bk|x)\\
\ev_{y=\infty}\xi_{\calA}(\bk|y,x)&=\lambda_{\calA}(\bk|x)\\
\ev_{y=\infty}\xi_{\calA}(\bk|x-y,y)&=\chi_{\calA}(\bk|x)\\
\ev_{x=\infty}\xi_{\calA}(\bk|x)=\ev_{x=\infty}\lambda_{\calA}(\bk|x)&=\ev_{x=\infty}\chi_{\calA}(\bk|x)=\zeta_{\calA}(\bk).
\end{align*}
The argument in the proof of Proposition \ref{prop:harmonic} gives the following harmonic relations.

\begin{Prop}[Harmonic relations]\label{prop:fin_harmonic}
The following statements hold.
\begin{enumerate}[(i)]
\item For an index $\bk$ and an index $\bl$ of maximal height, we have
\begin{align*}
\xi_{\calA}(\bk|x,y)\xi_{\calA}(\bl|x,y)&=\xi_{\calA}(\bk*\bl|x,y)\\
\lambda_{\calA}(\bk|x)\lambda_{\calA}(\bl|x)&=\lambda_{\calA}(\bk*\bl|x)\\
\chi_{\calA}(\bk|x)\chi_{\calA}(\bl|x)&=\chi_{\calA}(\bk*\bl|x).
\end{align*}
\item For indices $\bk,\bl$, we have
\begin{align*}
\xi_{\calA}(\bk|x)\xi_{\calA}(\bl|x)&=\xi_{\calA}(\bk*\bl|x).
\end{align*}
\end{enumerate}
\end{Prop}

For an index $\bk$, define the star versions by
\begin{align*}
\xi_{\calA}^{\star}(\bk|x,y)&\coloneqq \sum_{\bl\preceq\bk}\xi_{\calA}(\bl|x,y)\\
f_{\calA}^{\star}(\bk|x)&\coloneqq \sum_{\bl\preceq\bk}f_{\calA}(\bl|x),\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
For each index $\bk=(k_1,\dots,k_r)$, the functions $\lambda_{\calA},\chi_{\calA}$ satisfy the antipode relation
\[
\sum_{i=0}^r(-1)^i\lambda_{\calA}(k_1,\dots,k_i|x)\chi_{\calA}^{\star}(k_r,\dots,k_{i+1}|1-x)=\delta_{r,0}.
\]

\subsection{A Kaneko--Zagier-type conjecture}\label{subsec:fin_kz}
For a nonnegative integer $k$, set
\begin{align*}
\calZ_{\calA,k}^{x,y}&\coloneqq \mathrm{span}_\QQ\{\xi_{\calA}(\bk|x,y);\bk\in I(k)\}\\
\calZ_{\calA,k}^{f,x}&\coloneqq \mathrm{span}_\QQ\{f_{\calA}(\bk|x);\bk\in I(k)\},\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
The following is an analogue of the Kaneko--Zagier conjecture.
\begin{Conj}
Let $k$ be a nonnegative integer. For indices $\bk$ of weight $k$, the correspondence
\begin{align*}
\xi_{\calA}(\bk|x,y)\mapsto \xi_{\calS}(\bk|x,y)
\end{align*}
induces a well-defined $\QQ$-linear isomorphism
\begin{align*}
\calZ_{\calA,k}^{x,y}\simeq \calZ_{\calS,k}^{x,y}.
\end{align*}
Moreover, for $f\in\{\xi,\lambda,\chi\}$, the correspondence
\begin{align*}
f_{\calA}(\bk|x)\mapsto f_{\calS}(\bk|x)
\end{align*}
induces a well-defined $\QQ$-linear isomorphism
\begin{align*}
\calZ_{\calA,k}^{f,x}\simeq \calZ_{\calS,k}^{f,x}.
\end{align*}
\end{Conj}

The conjecture asserts that the two families satisfy the same rational linear relations in each weight. We now prove finite analogues of several families of relations.

\subsection{Duality}\label{subsec:fin_duality}
Using the connector $C^{++}_{x,y}(n,m)$ from Section \ref{subsec:sym_duality}, define the connected sum $Z_p^{\star}(\bk;\bl|x,y)$ for nonempty indices $\bk=(k_1,\dots,k_r),\bl=(l_1,\dots,l_s)$ and a prime $p$ by

\begin{align*}
&Z^{\star}_p(\bk;\bl|x,y)\coloneqq \sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_r\prec^+p\\0\prec^+ m_1\trianglelefteq^+\cdots\trianglelefteq^+ m_s\prec^+p\\n_1,\dots,n_r\in\ZZ_{x,y}^+\\m_1,\dots,m_s\in\ZZ_{1-x-y,y}^+}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^{+}(m_i)}{m_i^{l_i}}\right)C^{++}_{x,y}(n_r,m_s),
\end{align*}
and set
\begin{align*}
Z_{\calA}^{\star}(\bk;\bl|x,y)\coloneqq \left(Z_p^{\star}(\bk;\bl|x,y)\bmod p\right)_p\in\calA_{x,y}.
\end{align*}
For $n\in\ZZ_{x,y}^+,m\in\ZZ_{1-x-y,y}^+$, the symmetry $C_{x,y}^{++}(n,m)=C_{1-x-y,y}^{++}(m,n)$ of the connector gives the corresponding symmetry of the connected sum,
\[
Z_{\calA}^{\star}(\bk;\bl|x,y)=Z_{\calA}^{\star}(\bl;\bk|1-x-y,y).
\]
\begin{Prop}[Transport relations]\label{prop:fin_transport}
For nonempty indices $\bk,\bl$, we have
\begin{align*}
Z^{\star}_\calA(\bk_{\to};\bl|x,y)&= -Z_\calA^{\star}(\bk;\bl_{\up}|x,y)\\
Z^{\star}_\calA(\bk_{\up};\bl|x,y)&= -Z_\calA^{\star}(\bk;\bl_{\to}|x,y).
\end{align*}
\end{Prop}

\begin{proof}
By symmetry of the connected sum, it suffices to prove the first identity. Subtract the two instances of Lemma \ref{lem:sym_transport} (ii) at $n\in\ZZ_{x,y}^+$ and $p$ to obtain
\begin{align*}
\sum_{\substack{n\trianglelefteq^+ j\prec^+p\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}C_{x,y}^{++}(j,m)&=\begin{cases}
-\frac 1m(C_{x,y}^{++}(n,m)-C_{x,y}^{++}(p,m)),&m\in\ZZ\\
\frac 1m(C_{x,y}^{++}(n,m)-C_{x,y}^{++}(p,m)),&m\in\ZZ_{-x-y}\\
0,&m\in\ZZ_{-x}\sqcup\ZZ_{-y}
\end{cases},
\end{align*}
where
\begin{align*}
C^{++}_{x,y}(p,m)\equiv 0\pmod p.
\end{align*}
This follows from the explicit formula for the connector and the identity, for integers $1\leq m\leq p-1$,
\begin{align*}
\frac{(p+m-1)!}{(p-1)!(m-1)!}\equiv 0\pmod p.
\end{align*}
It follows that
\begin{align*}
\sum_{\substack{n\trianglelefteq^+ j\prec^+p\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}C_{x,y}^{++}(j,m)&\equiv\begin{cases}
-\frac 1mC_{x,y}^{++}(n,m),&m\in\ZZ\\
\frac 1mC_{x,y}^{++}(n,m),&m\in\ZZ_{-x-y}\\
0,&m\in\ZZ_{-x}\sqcup\ZZ_{-y}
\end{cases}\pmod p,
\end{align*}
and hence
\begin{align*}
Z_p^{\star}(\bk_{\to};\bl|x,y)&\equiv -Z^{\star}_p(\bk;\bl_{\up}|x,y)\pmod p.
\end{align*}
Taking the components for all primes gives the desired identity.
\end{proof}

\begin{Prop}[Boundary conditions]\label{prop:fin_boundary}
For a nonempty index $\bk$, we have
\begin{align*}
Z^{\star}_\calA(\bk;1|x,y)&= -\xi_{\calA}^{\star}(\bk|x,y)\\
Z^{\star}_\calA(1;\bk|x,y)&= -\xi_{\calA}^{\star}(\bk|1-x-y,y).
\end{align*}
\end{Prop}

\begin{proof}
By symmetry of the connected sum, it suffices to prove the second identity. Take the difference of Lemma \ref{lem:sym_transport} (ii) at $n=x$ and $n=p$ and add $\frac 1xC_{x,y}^{++}(x,m)$. This gives
\begin{align*}
\sum_{\substack{0\prec^+j\prec^+p\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}C_{x,y}^{++}(j,m)&=\frac 1xC_{x,y}^{++}(x,m)+\begin{cases}
-\frac 1m(C_{x,y}^{++}(x,m)-C_{x,y}^{++}(p,m)),&m\in\ZZ\\
\frac 1m(C_{x,y}^{++}(x,m)-C_{x,y}^{++}(p,m)),&m\in\ZZ_{-x-y}\\
0,&m\in\ZZ_{-x}\sqcup\ZZ_{-y}
\end{cases}\\
&\equiv -1\pmod p.
\end{align*}
The last congruence uses $C_{x,y}^{++}(p,m)\equiv 0\pmod p$, as noted in the proof of Proposition \ref{prop:fin_transport}. The desired identity follows.
\end{proof}

\begin{Thm}[Duality]\label{thm:fin_duality}
For a nonempty index $\bk$, we have
\begin{align*}
\xi_{\calA}^{\star}(\bk|x,y)&=(-1)^{\wt(\bk)+1}\xi_{\calA}^{\star}(\overleftarrow{\bk}^{\vee}|1-x-y,y)\\
\xi_{\calA}^{\star}(\bk|x)&=(-1)^{\wt(\bk)+1}\chi_{\calA}^{\star}(\overleftarrow{\bk}^{\vee}|1-x)\\
\lambda_{\calA}^{\star}(\bk|x)&=(-1)^{\wt(\bk)+1}\lambda_{\calA}^{\star}(\overleftarrow{\bk}^{\vee}|x).
\end{align*}
\end{Thm}

\begin{proof}
We prove the first identity. Applying Proposition \ref{prop:fin_transport} a total of $\wt(\bk)-1$ times gives
\begin{align*}
Z_{\calA}^{\star}(\bk;1|x,y)&=(-1)^{\wt(\bk)+1}Z_{\calA}^{\star}(1;\overleftarrow{\bk}^{\vee}|x,y).
\end{align*}
Now apply Proposition \ref{prop:fin_boundary} to obtain the desired identity. The remaining identities are specializations of the first under the evaluation maps.
\end{proof}

In one variable, the reversal formulas allow us to rewrite duality as
\begin{align*}
\xi_{\calA}^{\star}(\bk|x)&=-\chi_{\calA}^{\star}({\bk}^{\vee}|x)\\
\lambda_{\calA}^{\star}(\bk|x)&=-\lambda_{\calA}^{\star}({\bk}^{\vee}|1-x).
\end{align*}

\subsection{Derivation relations}\label{subsec:fin_derivation}
Murahara \cite{mu1} proved the derivation relations for finite multiple zeta values. The following generalizes them.
\begin{Thm}[Derivation relations]\label{fin_derivation}
For $n\geq 1$ and $w\in\QQ 1_{\mathfrak{H}}\oplus Y\mathfrak{H}$, we have
\begin{align*}
\xi_{\calA}(\partial_n(wX)X^{-1}|x,y)&=(-1)^{n+1}\xi_{\calA}(n|1-x-y,y)\xi_{\calA}(w|x,y)+\delta_{n,1}\left(\frac{\partial}{\partial y}-\frac{\partial}{\partial x}\right)\xi_{\calA}(w|x,y)\\
\xi_{\calA}(\partial_n(wX)X^{-1}|x)&=(-1)^{n+1}\chi_{\calA}(n|1-x)\xi_{\calA}(w|x)-\delta_{n,1}\frac{d}{dx}\xi_{\calA}(w|x)\\
\lambda_{\calA}(\partial_n(wX)X^{-1}|x)&=(-1)^{n+1}\lambda_{\calA}(n|x)\lambda_{\calA}(w|x)+\delta_{n,1}\frac{d}{dx}\lambda_{\calA}(w|x)\\
\chi_{\calA}(\partial_n(wX)X^{-1}|x)&=(-1)^{n+1}\xi_{\calA}(n|1-x)\chi_{\calA}(w|x).
\end{align*}
\end{Thm}

By definition, if $n\geq 2$, then
\begin{align*}
\lambda_{\calA}(n|x)=\chi_{\calA}(n|x)=\zeta_{\calA}(n)=0.
\end{align*}
Hence, for $n\geq 2, w\in \QQ 1_{\mathfrak{H}}\oplus Y\mathfrak{H}$, we have
\begin{align*}
\xi_{\calA}(\partial_n(wX)X^{-1}|x)&=\lambda_{\calA}(\partial_n(wX)X^{-1}|x)=0.
\end{align*}

\begin{Thm}[Derivation relations]\label{fin_delta_derivation}
For $w\in \QQ 1_{\mathfrak{H}}\oplus Y\mathfrak{H}$, the following identities hold as formal power series in $u$.
\begin{align*}
\xi_{\calA}(\Delta_u(wX)X^{-1}|x,y)&=\xi_{\calA}(w|x+u,y-u)\xi_{\calA}\left(\frac 1{1+Yu}\bigg|x,y\right)\\
\xi_{\calA}(\Delta_u(wX)X^{-1}|x)&=\xi_{\calA}(w|x+u)\xi_{\calA}\left(\frac 1{1+Yu}\bigg|x\right)\\
\lambda_{\calA}(\Delta_u(wX)X^{-1}|x)&=\lambda_{\calA}(w|x-u)\lambda_{\calA}\left(\frac 1{1+Yu}\bigg|x\right)\\
\chi_{\calA}(\Delta_u(wX)X^{-1}|x)&=\chi_{\calA}(w|x)\chi_{\calA}\left(\frac 1{1+Yu}\bigg|x\right).
\end{align*}
\end{Thm}

These theorems follow from Theorem \ref{thm:fin_duality} by the argument of Section \ref{subsec:sym_derivation}. We omit the proofs.
\subsection{Kawashima-type relations}\label{subsec:fin_kawashima}
With the notation of Section \ref{subsec:sym_kawashima}, for a prime $p$ and an index $\bk=(k_1,\dots,k_r)$ admissible at both ends, define
\begin{align*}
\xi_p^{\vee,+}(\bk|x,y)&\coloneqq \zeta_p^{\prec^{\vee,+}}(S_{0,x}(z_{k_1,x,y}^{\vee,+}\cdots z_{k_r,x,y}^{\vee,+}))\\
\chi_p^{\vee,+}(\bk|x)&\coloneqq \zeta_p(S_0((z_{k_1,x}-\delta_{k_1,1}z_1)\cdots(z_{k_r,x}-\delta_{k_r,1}z_1)))\\
\xi_{\calA}^{\vee}(\bk|x,y)&\coloneqq (\xi_p^{\vee,+}(\bk|x,y)\bmod p)_p\\
\chi_{\calA}^{\vee}(\bk|x)&\coloneqq (\chi_p^{\vee,+}(\bk|x)\bmod p)_p\\
\chi_{\calA}^{\vee,\star}(\bk|x)&\coloneqq \sum_{\bl\preceq \bk}\chi_{\calA}^{\vee}(\bl|x).
\end{align*}
By definition, if $\bk$ is admissible at both ends, then
\begin{align*}
\ev_{y=\infty}\xi_{\calA}^{\vee}(\bk|x,y)&=(-1)^{\wt(\bk)-\dep(\bk)}\chi_{\calA}^{\vee,\star}(\bk|x)\\
\ev_{y=\infty}\xi_{\calA}^{\vee}(\bk|y,x)&=0,\qquad \bk\neq \varnothing\\
\ev_{y=\infty}\xi_{\calA}^{\vee}(\bk|x-y,y)&=\chi_{\calA}^{\vee}(\bk|x).
\end{align*}
As in Proposition \ref{prop:harmonic}, we obtain the following harmonic relations.
\begin{Prop}
For an index $\bk$ admissible at both ends and an index $\bl$ of maximal height, we have
\begin{align*}
\xi_{\calA}^{\vee}(\bk|x,y)\xi_{\calA}^{\vee}(\bl|x,y)&=\xi_{\calA}^{\vee}(\bk*\bl|x,y)\\
\chi_{\calA}^{\vee}(\bk|x)\chi_{\calA}^{\vee}(\bl|x)&=\chi_{\calA}^{\vee}(\bk*\bl|x).
\end{align*}
\end{Prop}

To prove a finite analogue of Theorem \ref{thm:vee_duality}, we define a connected sum. For a prime $p$ and nonempty indices $\bk=(k_1,\dots,k_r),\bl=(l_1,\dots,l_s)$, set
\begin{align*}
Z^{\vee}_p(\bk;\bl|x,y)&\coloneqq \sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots\triangleleft^+ n_r\prec^+p\\0\prec^{\vee,-} m_1\triangleleft^{\vee,-}\cdots\triangleleft^{\vee,-} m_s\prec^{\vee,-} p\\n_1,\cdots,n_r\in\ZZ_{x,y}^+\\m_1,\dots,m_s\in\ZZ_{x,y}^{\vee,-}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^{\vee,-}(m_i)}{m_i^{l_i}}\right)D^{+-}(n_r,m_s)
\end{align*}
and put
\begin{align*}
Z^{\vee}_\calA(\bk;\bl|x,y)\coloneqq (Z^{\vee}_p(\bk;\bl|x,y)\bmod p)_p.
\end{align*}

\begin{Prop}[Transport relations]\label{prop:fin_vee_transport}
For nonempty indices $\bk,\bl$, we have
\begin{align*}
Z^{\vee}_\calA(\bk_{\to};\bl|x,y)&=Z^{\vee}_\calA(\bk;\bl_\up|x,y)\\
Z^{\vee}_\calA(\bk_{\up};\bl|x,y)&=Z^{\vee}_\calA(\bk;\bl_\to|x,y).
\end{align*}
\end{Prop}

\begin{proof}
Taking the difference of Lemma \ref{lem:vee_transport} (ii) at $n$ and $p$ gives
\begin{align*}
\sum_{\substack{n\triangleleft^+j\prec^+p\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}D^{+-}(j,m)&=\begin{cases}
\frac 1m(D^{+-}(n,m)-D^{+-}(p,m)),&m\in\ZZ_{-x-y}\\
-\frac 1m(D^{+-}(n,m)-D^{+-}(p,m)),&m\in\ZZ_{-x}\\
0,&m\in\ZZ\sqcup\ZZ_{-2x-y}
\end{cases}.
\end{align*}
For $m\in\ZZ_{x,y}^{\vee,-}$ satisfying $0\prec^{\vee,-}m\prec^{\vee,-}p$, the explicit formulas for the connectors give
\begin{align*}
D^{+-}(p,m)\equiv 0\pmod p,
\end{align*}
and therefore
\begin{align*}
\sum_{\substack{n\triangleleft^+j\prec^+p\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}D^{+-}(j,m)&\equiv\begin{cases}
\frac 1mD^{+-}(n,m),&m\in\ZZ_{-x-y}\\
-\frac 1mD^{+-}(n,m),&m\in\ZZ_{-x}\\
0,&m\in\ZZ\sqcup\ZZ_{-2x-y}
\end{cases}\pmod p.
\end{align*}
This proves the first identity. Similarly, taking the difference of Lemma \ref{lem:vee_transport} (v) at $m$ and $p$ gives
\begin{align*}
\sum_{\substack{m\triangleleft^{\vee,-} j\prec^{\vee,-}p\\j\in\ZZ_{x,y}^{\vee,-}}}\frac{\epsilon_1^{\vee,-}(j)}{j}D^{+-}(n,j)&=\begin{cases}
\frac 1n(D^{+-}(n,m)-D^{+-}(n,p)),&n\in\ZZ\\
-\frac 1n(D^{+-}(n,m)-D^{+-}(n,p)),&n\in\ZZ_x\\
0,&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\end{align*}
For $n\in\ZZ_{x,y}^+$ satisfying $0\prec^+n\prec^+p$, the explicit formulas for the connectors give
\begin{align*}
D^{+-}(n,p)\equiv 0\pmod p,
\end{align*}
and therefore
\begin{align*}
\sum_{\substack{m\triangleleft^{\vee,-} j\prec^{\vee,-}p\\j\in\ZZ_{x,y}^{\vee,-}}}\frac{\epsilon_1^{\vee,-}(j)}{j}D^{+-}(n,j)&\equiv\begin{cases}
\frac 1nD^{+-}(n,m),&n\in\ZZ\\
-\frac 1nD^{+-}(n,m),&n\in\ZZ_x\\
0,&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}\pmod p,
\end{align*}
which proves the second.
\end{proof}

For an index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
\zeta_{\calA}(\bk|x)\coloneqq \left(\sum_{0\leq n_1<\cdots<n_r<p}\frac 1{(n_1+x)^{k_1}\cdots(n_r+x)^{k_r}}\bmod p\right)_p\in \calA_x.
\end{align*}

\begin{Prop}[Boundary conditions]\label{prop:fin_vee_boundary}
For a nonempty index $\bk=(k_1,\dots,k_r)$ satisfying either $\bk=(1)$ or $k_1\geq 2$, we have
\begin{align*}
Z^{\vee}_\calA(1;\bk|x,y)&=(-1)^{\wt(\bk)+1}\xi_{\calA}^{\vee}(\overleftarrow{(\bk_{\up})}|x,y).
\end{align*}
Moreover, for an index $\bk$, we have
\begin{align*}
Z^{\vee}_\calA(\bk_{\to};1|x,y)&=(\zeta_{\calA}(2|x+y)-\zeta_{\calA}(2|x))\xi_{\calA}(\bk|x,y).
\end{align*}
\end{Prop}

\begin{proof}
We first prove the first identity. Take the difference of Lemma \ref{lem:vee_transport} (ii) at $n=x$ and $n=p$ and reduce modulo $p$. As in the proof of Proposition \ref{prop:fin_vee_transport}, we obtain
\begin{align*}
\sum_{\substack{0\prec^+j\prec^+p\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}D^{+-}(j,m)&\equiv\begin{cases}
\frac 1m,&m\in\ZZ_{-x-y}\\
-\frac 1m,&m\in\ZZ_{-x}\\
0,&m\in\ZZ\sqcup\ZZ_{-2x-y}
\end{cases}\pmod p.
\end{align*}
It follows that
\begin{align*}
Z_p^{\vee}(1;\bk|x,y)&\equiv \sum_{\substack{0\prec^{\vee,-}m_1\triangleleft^{\vee,-}\cdots\triangleleft^{\vee,-} m_r\prec^{\vee,-}p\\m_1,\dots,m_r\in\ZZ_{x,y}^{\vee,-}}}\left(\prod_{i=1}^{r-1}\frac{\epsilon_{k_i}^{\vee,-}(m_i)}{m_i^{k_i}}\right)\frac{\epsilon_{k_r+1}^{\vee,-}(m_r)}{m_r^{k_r+1}}.
\end{align*}
Here, for $1\leq i\leq r$, put $n_i=p-m_{r+1-i}$. For $k\geq 1$ we have
\begin{align*}
\frac{\epsilon_k^{\vee,-}(m)}{m^k}\equiv (-1)^k\frac{\epsilon_k^{\vee,+}(p-m)}{(p-m)^k}\pmod p,
\end{align*}
and hence
\begin{align*}
Z_p^{\vee}(1;\bk|x,y)&\equiv (-1)^{\wt(\bk)+1}\xi_p^{\vee,+}(\overleftarrow{(\bk_{\up})}|x,y)\pmod p.
\end{align*}
Taking the components for all primes gives the first identity. For the second, we use $B^+(n)$ from the proof of Proposition \ref{prop:vee_boundary}. Take the difference of Lemma \ref{lem:vee_transport} (v) at $m=1-x-y$ and $m=p$, add $\frac 1{1-x-y}D^{+-}(n,1-x-y)$, and use $D^{+-}(n,p)\equiv 0\pmod p$. This gives
\begin{align*}
\sum_{\substack{0\prec^{\vee,-}j\prec^{\vee,-}p\\j\in\ZZ_{x,y}^{\vee,-}}}\frac{\epsilon_1^{\vee,-}(j)}{j}D^{+-}(n,j)&\equiv B^+(n)\pmod p.
\end{align*}
The explicit formulas for the connectors give, for integers $j\geq 0$,
\begin{align*}
\frac{B^+(j+x)}{j+x}=\frac{B^+(j+1-y)}{j+1-y},\quad \frac{B^+(j+x+y)}{j+x+y}=\frac{B^+(j+1)}{j+1}.
\end{align*}
These terms therefore cancel, and for every $n$ with $0\preceq^+ n\prec^+ p$ we have
\begin{align*}
\sum_{\substack{n\triangleleft^+j\prec^+p\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}B^+(j)=-\frac{B^+(p)}{p}.
\end{align*}
The explicit formula for the connector gives
\begin{align*}
D^{+-}(p,1-x-y)&=\frac{p!^2(1-y,2x+y-1)_p}{(x)_p^2(x+y,2-x-y)_p},
\end{align*}
and hence
\begin{align*}
-\frac{B^+(p)}{p}=-\frac{(p-1)!^2(1-y,2x+y-1)_p}{(x)_p^2(x+y,1-x-y)_p}.
\end{align*}
Using Wilson's theorem and the identity $(t)_p\equiv t^p-t\pmod p$ for an indeterminate $t$, we obtain
\begin{align*}
-\frac{B^+(p)}{p}&\equiv-\frac{(y^p-y)(2(x^p-x)+(y^p-y))}{(x^p-x)^2((x+y)^p-(x+y))^2}\\
&\equiv\frac 1{((x+y)^p-(x+y))^2}-\frac 1{(x^p-x)^2}\pmod p.
\end{align*}
Substituting the classical formula
\begin{align*}
\zeta_p(2|t)=\sum_{j=0}^{p-1}\frac 1{(j+t)^2}\equiv \frac 1{(t^p-t)^2}\pmod p
\end{align*}
gives
\begin{align*}
\sum_{\substack{n\triangleleft^+j\prec^+p\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j}B^+(j)\equiv \zeta_p(2|x+y)-\zeta_p(2|x)\pmod p.
\end{align*}
Combining these results yields
\begin{align*}
Z_p^{\vee}(\bk_\to;1|x,y)&\equiv (\zeta_p(2|x+y)-\zeta_p(2|x))\xi_p^+(\bk|x,y)\pmod p.
\end{align*}
Taking the components for all primes gives the required identity.
\end{proof}

\begin{Thm}\label{thm:fin_vee_duality}
For a nonempty index $\bk$ admissible at both ends, we have
\begin{align*}
(\zeta_{\calA}(2|x+y)-\zeta_{\calA}(2|x))\xi_{\calA}(({}_{\down}\bk_{\down})^{\vee}|x,y)&=(-1)^{\wt(\bk)}\xi_{\calA}^{\vee}(\bk|x,y)\\
-\zeta_{\calA}(2|x)\xi_{\calA}(({}_{\down}\bk_{\down})^{\vee}|x)&=(-1)^{\dep(\bk)}\chi_{\calA}^{\vee,\star}(\bk|x)\\
\zeta_{\calA}(2|x)\chi_{\calA}(({}_{\down}\bk_{\down})^{\vee}|x)&=(-1)^{\wt(\bk)}\chi_{\calA}^{\vee}(\bk|x).
\end{align*}
\end{Thm}

\begin{proof}
Applying Proposition \ref{prop:fin_vee_transport} a total of $\wt(\bk)-2$ times gives
\[
Z^{\vee}_\calA((({}_{\down}\bk_{\down})^{\vee})_{\to};1|x,y)=Z^{\vee}_\calA(1;\overleftarrow{({}_{\down}\bk)}|x,y).
\]
Applying Proposition \ref{prop:fin_vee_boundary} to both sides yields the desired identity.
\end{proof}

The following is a two-variable analogue of the Kawashima-type formula for finite multiple zeta values proved by the author in \cite[Corollary 1.3]{ma1}.
\begin{Cor}\label{cor:fin_kawashima}
For a nonempty index $\bk$ admissible at both ends and a nonempty index $\bl$ of maximal height, we have
\begin{align*}
\xi_{\calA}(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x,y)&=(\zeta_{\calA}(2|x+y)-\zeta_{\calA}(2|x))\xi_{\calA}(({}_{\down}\bk_{\down})^{\vee}|x,y)\xi_{\calA}(({}_{\down}\bl_{\down})^{\vee}|x,y)\\
\xi_{\calA}(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)&=-\zeta_{\calA}(2|x)\xi_{\calA}(({}_{\down}\bk_{\down})^{\vee}|x)\xi_{\calA}(({}_{\down}\bl_{\down})^{\vee}|x)\\
\lambda_{\calA}(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)&=0\\
\chi_{\calA}(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)&=\zeta_{\calA}(2|x)\chi_{\calA}(({}_{\down}\bk_{\down})^{\vee}|x)\chi_{\calA}(({}_{\down}\bl_{\down})^{\vee}|x).
\end{align*}
\end{Cor}

This yields the following formulas of cyclic sum type.
\begin{Cor}\label{cor:fin_vee_cyclic}
For a nonempty index $\bk=(k_1,\dots,k_r)\neq (2)$ of maximal height, we have
\begin{align*}
\sum_{i=1}^r\lambda_{\mathcal{A}}(({}_{\down}(k_{i+1},\dots,k_r,k_1,\dots,k_i)_{\down})^{\vee}|x)&=(-1)^{r-1}\lambda_{\mathcal{A}}(\{1\}^{k-2}|x)\\
\sum_{i=1}^r\zeta_{\mathcal{A}}(({}_{\down}(k_{i+1},\dots,k_r,k_1,\dots,k_i)_{\down})^{\vee})&=0,
\end{align*}
where $k=\wt(\bk)$.
\end{Cor}

The author proved the second identity in \cite[Theorem 3.3]{ma1}. For $\lambda_{\mathcal{A}}$, the result in Corollary \ref{cor:fin_kawashima} admits the following strengthening.

\begin{Thm}\label{thm:fin_kawashima}
For nonempty indices $\bk,\bl$ admissible at both ends, we have
\begin{align*}
\lambda_{\mathcal{A}}(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)&=0.
\end{align*}
\end{Thm}

We give the proof in Section \ref{subsec:reg_duality}. Specialization under the evaluation maps gives the following corollary.
\begin{Cor}[Maesaka {\cite[Corollary 1.3]{ma1}}]\label{cor:fin_zeta_kawashima}
For nonempty indices $\bk,\bl$ admissible at both ends, we have
\begin{align*}
\zeta_{\mathcal{A}}(({}_{\down}(\bk*\bl)_{\down})^{\vee})&=0.
\end{align*}
\end{Cor}

\subsection{Cyclic sum formula}\label{subsec:fin_cyclic}
Kawasaki--Oyama \cite{kawo} proved the cyclic sum formula for finite multiple zeta values. We conjecture the following generalization.

\begin{Conj}
If $\bk=(k_1,\dots,k_r)$ is an index with at least one entry greater than or equal to $2$, then
\begin{align*}
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi_{\calA}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x,y)\\
&=\sum_{i=1}^r(\xi_{\calA}(k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i+1|x,y)+\xi_{\calA}(k_i+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1}|x,y))\\
&\qquad+\sum_{i=1}^r\xi_{\calA}(1,k_{i+1},\dots,k_r,k_1,\dots,k_i|x,y)+(-1)^rk\xi_{\calA}(k+1|x,y)\\
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi_{\calA}^{\star}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x,y)\\
&=\sum_{i=1}^r\xi_{\calA}^{\star}(1,k_{i+1},\dots,k_r,k_1,\dots,k_i|x,y),
\end{align*}
where $k\coloneqq \wt(\bk)$.
\end{Conj}

In the following conjecture, we use the summation convention of Section \ref{subsec:cyclic} for sums with a negative upper limit. We propose the following generalization of this conjecture, corresponding to Conjecture \ref{conj:sym_general_cyclic}.

\begin{Conj}
Let $k,r$ be positive integers. Let $\alpha$ be a cyclic equivalence class of weight $k$ and depth $r$ satisfying $k\neq r$. Then, for an index $\bl=(l_1,\dots,l_s)$, we have
\begin{align*}
&\sum_{\bk\in\alpha}\bigg(\xi_{\calA}(\bl,1,\bk|x,y)+\xi_{\calA}(\bl,{}_{\up}\bk|x,y)+\xi_{\calA}(\bk_{\up},\bl|x,y)\\
&\qquad+\sum_{i=0}^{s-1}\sum_{j=0}^{l_{i+1}-2}\xi_{\calA}(l_1,\dots,l_i,j+1,\bk,l_{i+1}-j,l_{i+2},\dots,l_s|x,y)\bigg)\\
&=\sum_{\bk=(k_1,\dots,k_r)\in\alpha}\sum_{i=1}^s\sum_{j=0}^{k_r-l_i-1}\xi_{\calA}(l_1,\dots,l_{i-1},j+l_i+1,k_1,\dots,k_{r-1},k_r-j,l_{i+1},\dots,l_s|x,y)\\
&\qquad+\sum_{\bk=(k_1,\dots,k_r)\in\alpha}\sum_{i=0}^s\sum_{j=0}^{k_r-2}\xi_{\calA}(l_1,\dots,l_i,j+1,k_1,\dots,k_{r-1},k_r-j,l_{i+1},\dots,l_s|x,y)\\
&\qquad+(-1)^{r-1}\frac{k|\alpha|}{r}\xi_{\calA}(\bl|x,y)\xi_{\calA}(k+1|x,y).
\end{align*}
\end{Conj}

\subsection{Interpolated Ohno--Zagier-type relations}\label{subsec:fin_t-ohno-zagier}
Murahara--Ono \cite{mo} studied the interpolation of finite multiple zeta values. In this section we consider its two-variable generalization. For an index $\bk$, set
\begin{align*}
\xi_{\calA}^t(\bk|x,y)&\coloneqq \sum_{\bl\preceq \bk}t^{\dep(\bk)-\dep(\bl)}\xi_{\calA}(\bl|x,y)\\
f_{\calA}^t(\bk|x)&\coloneqq \sum_{\bl\preceq \bk}t^{\dep(\bk)-\dep(\bl)}f_{\calA}(\bl|x),\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
Define their generating functions as formal power series in $u,v,w$ by
\begin{align*}
\Phi_{\calA,\xi}^t(u,v,w|x,y)&\coloneqq \sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}\xi_{\calA}^t(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^s\\
\Phi_{\calA,\xi,0}^t(u,v,w|x,y)&\coloneqq \sum_{0< k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_{\calA}^t(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
\Phi_{\calA,f}^t(u,v,w|x)&\coloneqq \sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}f_{\calA}^t(\bk|x)\right)u^{k-r-s}v^{r-s}w^s,\qquad f\in\{\xi,\lambda,\chi\}\\
\Phi_{\calA,f,0}^t(u,v,w|x)&\coloneqq \sum_{0< k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}f_{\calA}^t(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1},\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
For indeterminates $x_1,\dots,x_r$, write
\[
\calA_{x_1,\dots,x_r}\coloneqq \frac{\prod_{p:\mathrm{prime}}\FF_p(x_1,\dots,x_r)}{\bigoplus_{p:\mathrm{prime}}\FF_p(x_1,\dots,x_r)}.
\]
For indeterminates $a_1,\dots,a_{r+1},b_1,\dots,b_r,z$, define the $\calA$-analogues of the hypergeometric series by
\begin{align*}
\AF{r+1}r{a_1,\dots,a_{r+1}}{b_1,\dots,b_r}z&\coloneqq \left(\sum_{n=0}^{p-1}\frac{(a_1,\dots,a_{r+1})_n}{n!(b_1,\dots,b_r)_n}z^n\bmod p\right)_p\in\calA_{a_1,\dots,a_{r+1},b_1,\dots,b_r,z}\\
\AH r{a_1,\dots,a_r}{b_1,\dots,b_r}z&\coloneqq \left(\sum_{n=0}^{p-1}\frac{(a_1,\dots,a_r)_n}{(b_1,\dots,b_r)_n}z^n\bmod p\right)_p\in\calA_{a_1,\dots,a_r,b_1,\dots,b_r,z}.
\end{align*}
Define the $\calA$-analogue of the Artin--Schreier map by
\begin{align*}
\wp_p(x)&\coloneqq x^p-x\\
\wp_{\calA}(x)&\coloneqq (\wp_p(x)\bmod p)_p\in \calA_{x}.
\end{align*}
Additivity, in particular $\wp_{\calA}(x+y)=\wp_{\calA}(x)+\wp_{\calA}(y)$, follows from the definition.

\begin{Thm}\label{thm:fin_t-ohno-zagier}
Let $t,u,v,w$ be indeterminates, and choose $\alpha,\beta,\gamma,\delta$ satisfying
\begin{align*}
&\alpha+\beta=u+tv,\quad \alpha\beta=t(uv-w)\\
&\gamma+\delta=u+(t-1)v,\quad \gamma\delta=(t-1)(uv-w).
\end{align*}
\begin{enumerate}[(i)]
\item As formal power series in $u,v,w$, we have
\begin{align*}
\Phi_{\calA,\xi}^t(u,v,w|x,y)&=\frac{\wp_{\calA}(x+\alpha)\wp_{\calA}(x+\beta)\wp_{\calA}(y+v)\wp_{\calA}(x+y)}{\wp_{\calA}(x+\gamma)\wp_{\calA}(x+\delta)\wp_\calA(y)\wp_\calA(x+y+v)}\\
\Phi_{\calA,\xi}^t(u,v,w|x)&=\frac{\wp_{\calA}(x+\alpha)\wp_{\calA}(x+\beta)}{\wp_{\calA}(x+\gamma)\wp_{\calA}(x+\delta)}\\
\Phi_{\calA,\lambda}^t(u,v,w|x)&=\frac{\wp_\calA(x+v)}{\wp_\calA(x)}\\
\Phi_{\calA,\chi}^t(u,v,w|x)&=\frac{\wp_\calA(x)}{\wp_\calA(x+v)}.
\end{align*}
\item As formal power series in $u,v,w$, we have
\begin{align*}
&\Phi_{\calA,\xi,0}^t(u,v,w|x,y)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\AH7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,1-y,x+y+v}1-1\right)\\
&\Phi_{\calA,\xi,0}^t(u,v,w|x)=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\AH5{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta}1-1\right)\\
&\Phi_{\calA,\lambda,0}^t(u,v,w|x)=\frac 1{\gamma\delta}\left(\AH3{-\gamma,-\delta,1-x-v}{1-\alpha,1-\beta,1-x}1-1\right)\\
&\Phi_{\calA,\chi,0}^t(u,v,w|x)=\frac 1{\gamma\delta}\left(\AH3{-\gamma,-\delta,x}{1-\alpha,1-\beta,x+v}1-1\right).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
By the argument used to prove the first identity of Theorem \ref{thm:t-ohno-zagier} (i), we obtain
\begin{align*}
\Phi_{\calA,\xi}^t(u,v,w|x,y)=\left(\frac{(1-\gamma,1-\delta)_{p-1}(x+\alpha,x+\beta,1-y-v,x+y)_p}{(1-\alpha,1-\beta)_{p-1}(x+\gamma,x+\delta,1-y,x+y+v)_p}\bmod p\right)_p.
\end{align*}
For an indeterminate $x$, we have
\begin{align*}
((x)_p\bmod p)_p=(x^p-x\bmod p)_p=\wp_\calA(x).
\end{align*}
We also have the identity
\begin{align*}
((1-\gamma)_{p-1}\bmod p)_p=(\gamma^{p-1}-1\bmod p)_p,
\end{align*}
in which the contribution of $\gamma^{p-1}$ to any fixed degree vanishes for sufficiently large $p$. These observations give the first identity in (i). The first identity in (ii) follows as in Theorem \ref{thm:t-ohno-zagier} (ii), and we omit its proof. The remaining identities follow by specialization under the evaluation maps.
\end{proof}

To obtain the following lemma from the author's paper \cite[Corollary 6.1]{ma2},
replace $(b,c,d,e,f,g)$ by $(e,f,g,b,c,d)$,
set $m=0$ and $M=p$, reduce the resulting identity modulo the prime $p$, and use
\[
(x)_p\equiv x^p-x\pmod p.
\]
\begin{Lem}[Contiguous relation]\label{lem:fin_contiguous}
Assume $1+3a=b+c+d+e+f+g$ and put
\[
\Omega_{\calA}(a|b,c,d,e,f,g)\coloneqq a\AH7{1+\frac a2,b,c,d,e,f,g}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g}1.
\]
Then
\begin{align*}
\Omega_\calA(a|b,c,d,e,f,g)
&=\frac{(b+c+d-a)(a-b)(a-c)(a-d)}{(b+c-a)(b+d-a)(c+d-a)}\\
&\qquad\cdot\left(1-\frac{\wp_\calA(b)\wp_\calA(c)\wp_\calA(d)\wp_\calA(e)\wp_\calA(f)\wp_\calA(g)}{\wp_\calA(a-b)\wp_\calA(a-c)\wp_\calA(a-d)\wp_\calA(a-e)\wp_\calA(a-f)\wp_\calA(a-g)}\right)\\
&\qquad+\frac{bcd(1+a-e-f)(1+a-e-g)(1+a-f-g)}{(b+c-a)(b+d-a)(c+d-a)(1+a-e)(1+a-f)(1+a-g)}\\
&\qquad\qquad\cdot\Omega_\calA(a+1|b+1,c+1,d+1,e,f,g).
\end{align*}
\end{Lem}

Combining this lemma with Theorem \ref{thm:fin_t-ohno-zagier} gives the following contiguous relations.
\begin{Prop}\label{prop:fin_xi_contiguous}
Let $t,u,v,w$ be indeterminates, and choose $\alpha,\beta,\gamma,\delta$ satisfying
\begin{align*}
\alpha+\beta&=u+tv,\quad\alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then
\begin{align*}
&1+(x+y+v+\gamma)(x+y+v+\delta)\Phi_{\calA,\xi,0}^t(u,v,w|x+1,y)\\
&=\frac{(x+y+v)(x+y+\alpha)(x+y+\beta)(x+\alpha+\beta)}{(x+y)(x+\alpha)(x+\beta)(x+\gamma+\delta)}(1+(x+\gamma)(x+\delta)\Phi_{\calA,\xi,0}^t(u,v,w|x,y))\\
&\qquad-\frac{y(x+y+v)(2x+y+\alpha+\beta)}{(x+y)(x+\alpha)(x+\beta)}\Phi_{\calA,\xi}^t(u,v,w|x,y)\\
&1+(x+y+v+\gamma)(x+y+v+\delta)\Phi_{\calA,\xi,0}^t(u,v,w|x,y+1)\\
&=\frac{(x+y+v)(x+y+\alpha)(x+y+\beta)(y+v)}{(x+y)y(y+v-\alpha)(y+v-\beta)}(1+(y-\gamma)(y-\delta)\Phi_{\calA,\xi,0}^t(u,v,w|x,y))\\
&\qquad-\frac{(x+y+v)(x+2y+v)(x+\gamma+\delta)}{(x+y)(y+v-\alpha)(y+v-\beta)}\Phi_{\calA,\xi}^t(u,v,w|x,y)\\
&\frac{(x+\alpha)(x+\beta)(x+\gamma+\delta)}{x+\alpha+\beta}\Phi_{\calA,\xi,0}^t(u,v,w|x+1)\\
&=1+(x+\gamma)(x+\delta)\Phi_{\calA,\xi,0}^t(u,v,w|x)-\frac{x+\gamma+\delta}{x+\alpha+\beta}\Phi_{\calA,\xi}^t(u,v,w|x)\\
&\frac{x(x+v-\alpha)(x+v-\beta)}{x+v}\Phi_{\calA,\lambda,0}^t(u,v,w|x+1)\\
&=1+(x-\gamma)(x-\delta)\Phi_{\calA,\lambda,0}^t(u,v,w|x)-\frac{x}{x+v}\Phi_{\calA,\lambda}^t(u,v,w|x)\\
&\frac{(x+v)(x+\alpha)(x+\beta)}{x}\Phi_{\calA,\chi,0}^t(u,v,w|x)\\
&=1+(x+v+\gamma)(x+v+\delta)\Phi_{\calA,\chi,0}^t(u,v,w|x+1)-\frac{x+v}{x}\Phi_{\calA,\chi}^t(u,v,w|x).
\end{align*}
\end{Prop}

The following is a finite analogue of Theorem \ref{thm:hms} (ii).
\begin{Thm}\label{thm:fin_hms}
Let $t,u,v,w$ be indeterminates, and choose $\alpha,\beta,\gamma,\delta$ satisfying
\begin{align*}
&\alpha+\beta=u+tv,\quad \alpha\beta=t(uv-w)\\
&\gamma+\delta=u+(t-1)v,\quad \gamma\delta=(t-1)(uv-w).
\end{align*}
Then, as formal power series in $u,v,w$, we have
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&(y-\gamma)(y-\delta)\Phi^t_{\calA,\xi,0}(u,v,w|x,y)-\frac{y(y+v-\alpha)(y+v-\beta)}{y+v}\Phi_{\calA,\xi}^t(u,v,w|x,y)\Phi_{\calA,\xi,0}^{1-t}(-u,v,-w|1-x,x+y)\\
&=\frac{y}{y+v}\Phi_{\calA,\xi}^t(u,v,w|x,y)-1\\
&\Phi_{\calA,\xi,0}^t(u,v,w|x)=\Phi_{\calA,\xi}^t(u,v,w|x)\Phi_{\calA,\xi,0}^{1-t}(-u,v,-w|1-x)\\
&\Phi_{\calA,\lambda,0}^t(u,v,w|x)=\Phi_{\calA,\lambda}^t(u,v,w|x)\Phi_{\calA,\chi,0}^{1-t}(-u,v,-w|x)\\
&\Phi_{\calA,\chi,0}^t(u,v,w|x)=\Phi_{\calA,\chi}^t(u,v,w|x)\Phi_{\calA,\lambda,0}^{1-t}(-u,v,-w|x).
\end{align*}
\endgroup
\end{Thm}

\begin{proof}
We prove the first identity. Reversing the order by $n\mapsto p-n$ gives
\begin{align*}
&\sum_{n=0}^{p-1}\frac{(2n+x)(x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y)_n}{(1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,1-y,x+y+v)_n}\\
&\equiv x-\frac{(x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y)_p}{(1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,1-y,x+y+v)_p}\\
&\qquad\cdot\left(\sum_{n=0}^{p-1}\frac{(2n-x)(-x-\gamma,-x-\delta,\alpha,\beta,1-x-y-v,y)_n}{(1+\gamma,1+\delta,1-x-\alpha,1-x-\beta,1-x-y,y+v)_n}+x\right)\pmod p\\
&\equiv x-\frac{\gamma\delta(1-\gamma^{p-1})(1-\delta^{p-1})\wp_p(x+\alpha)\wp_p(x+\beta)\wp_p(y+v)\wp_p(x+y)}{\alpha\beta(1-\alpha^{p-1})(1-\beta^{p-1})\wp_p(x+\gamma)\wp_p(x+\delta)\wp_p(y)\wp_p(x+y+v)}\\
&\qquad\cdot\left(\sum_{n=0}^{p-1}\frac{(2n-x)(-x-\gamma,-x-\delta,\alpha,\beta,1-x-y-v,y)_n}{(1+\gamma,1+\delta,1-x-\alpha,1-x-\beta,1-x-y,y+v)_n}+x\right)\pmod p.
\end{align*}
Rewriting this using the first identities in Theorem \ref{thm:fin_t-ohno-zagier} (i) and (ii) gives
\begin{align*}
&\frac{(x+\gamma)(x+\delta)}{x+\gamma+\delta}(1+\gamma\delta\Phi_{\calA,\xi,0}^t(u,v,w|x,y))\\
&=x-\frac{\gamma\delta}{\alpha\beta}\Phi_{\calA,\xi}^t(u,v,w|x,y)\left(-\frac{(x+\alpha)(x+\beta)}{x+\alpha+\beta}(1+\alpha\beta\Phi^{1-t}_{\calA,\xi,0}(-u,v,-w|-x,x+y))+x\right).
\end{align*}
Simplifying, we obtain
\begin{align*}
&(x+\alpha+\beta)(1+(x+\gamma)(x+\delta)\Phi_{\calA,\xi,0}^t(u,v,w|x,y))\\
&=(x+\gamma+\delta)\Phi_{\calA,\xi}^t(u,v,w|x,y)(1+(x+\alpha)(x+\beta)\Phi^{1-t}_{\calA,\xi,0}(-u,v,-w|-x,x+y)).
\end{align*}

The first identity of Proposition \ref{prop:fin_xi_contiguous} gives
\begin{align*}
&1+(y+v-\alpha)(y+v-\beta)\Phi_{\calA,\xi,0}^{1-t}(-u,v,-w|1-x,x+y)\\
&=\frac{(y+v)(y-\gamma)(y-\delta)(x+\gamma+\delta)}{y(x+\gamma)(x+\delta)(x+\alpha+\beta)}(1+(x+\alpha)(x+\beta)\Phi_{\calA,\xi,0}^{1-t}(-u,v,-w|-x,x+y))\\
&\qquad-\frac{(x+y)(y+v)(y-x-\gamma-\delta)}{y(x+\gamma)(x+\delta)}\Phi^{1-t}_{\calA,\xi}(-u,v,-w|-x,x+y),
\end{align*}
and Theorem \ref{thm:fin_t-ohno-zagier} (i) gives
\[
\Phi^{1-t}_{\calA,\xi}(-u,v,-w|-x,x+y)=\frac 1{\Phi^t_{\calA,\xi}(u,v,w|x,y)}.
\]
Using these identities to eliminate $\Phi_{\calA,\xi,0}^{1-t}(-u,v,-w|-x,x+y)$ yields the desired identity. The others follow by specialization under the evaluation maps.
\end{proof}

\subsection{A Li-type theorem}\label{subsec:fin_li}

The following is a two-variable generalization of Sakurada's Li-type theorem \cite{sa}. The proof uses Sakurada's argument based on duality.
\begin{Thm}
Let $u,v,w$ be indeterminates.
\begin{enumerate}[(i)]
\item As formal power series in $u,v,w$, we have
\begin{align*}
\frac{u\Phi_{\calA,\xi,0}(u,v,w|x,y)}{\Phi_{\calA,\xi}(u,v,w|x,y)}-\frac{v\Phi_{\calA,\xi,0}(v,u,w|y,x)}{\Phi_{\calA,\xi}(v,u,w|y,x)}&=-\frac{u}{\wp_\calA(x)\wp_\calA(x+u)}+\frac{v}{\wp_\calA(y)\wp_\calA(y+v)}\\
\frac{u\Phi_{\calA,\xi,0}(u,v,w|x)}{\Phi_{\calA,\xi}(u,v,w|x)}-\frac{v\Phi_{\calA,\lambda,0}(v,u,w|x)}{\Phi_{\calA,\lambda}(v,u,w|x)}&=-\frac{u}{\wp_\calA(x)\wp_\calA(x+u)}\\
\frac{u\Phi_{\calA,\chi,0}(u,v,w|x)}{\Phi_{\calA,\chi}(u,v,w|x)}-\frac{v\Phi_{\calA,\chi,0}(v,u,w|x)}{\Phi_{\calA,\chi}(v,u,w|x)}&=0.
\end{align*}
\item As formal power series in $u,v,w$, we have
\begin{align*}
&u\Phi_{\calA,\xi,0}^{\star}(-u,v,-w|x,y)-v\Phi_{\calA,\xi,0}^{\star}(-v,u,-w|1-x-y,y)\\
&=-\frac{u}{\wp_\calA(x)\wp_\calA(x-u)}+\frac{v}{\wp_\calA(x+y)\wp_\calA(x+y+v)}\\
&u\Phi_{\calA,\xi,0}^{\star}(-u,v,-w|x)-v\Phi_{\calA,\chi,0}^{\star}(-v,u,-w|1-x)=-\frac{u}{\wp_\calA(x)\wp_\calA(x-u)}\\
&u\Phi_{\calA,\lambda,0}^{\star}(-u,v,-w|x)-v\Phi_{\calA,\lambda,0}^{\star}(-v,u,-w|x)=0.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
We prove the first identity in (ii). The identity at the beginning of Lemma \ref{lem:t-derivative} gives
\begin{align*}
\Phi_{\calA,\xi,0}^{\star}(-u,v,-w|x,y)&=\xi_{\calA}^{\star}\left(Y\frac 1{(1+Xu)(1-Yv)+wXY}X\bigg| x,y\right).
\end{align*}
Similarly, we obtain
\begin{align*}
&\sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}YX^{k_1-1}\cdots YX^{k_r-1}\right)u^{k-r-s}v^{r-s}w^s\\
&=\sum_{0\leq s}\left(\frac{Y}{1-Yv}\frac{X}{1-Xu}\right)^s\frac 1{1-Yv}w^s\\
&=1+\sum_{1\leq s}\left(\frac{Y}{1-Yv}\frac{X}{1-Xu}\right)^sw^s+\sum_{0\leq s}\left(\frac{Y}{1-Yv}\frac{X}{1-Xu}\right)^s\frac {Yv}{1-Yv}w^s\\
&=1+wY\frac 1{(1-Xu)(1-Yv)-wXY}X+\frac{Yv}{1-Yv}\frac 1{1-w\frac{X}{1-Xu}\frac{Y}{1-Yv}}\\
&=1+wY\frac 1{(1-Xu)(1-Yv)-wXY}X+Y\frac 1{(1-Xu)(1-Yv)-wXY}(v-Xuv)\\
&=1+Y\frac 1{(1-Xu)(1-Yv)-wXY}(v+X(w-uv)),
\end{align*}
and hence
\begin{align*}
\Phi_{\calA,\xi}^{\star}(-u,v,-w|x,y)-1&=\xi^{\star}_{\calA}\left(Y\frac 1{(1+Xu)(1-Yv)+wXY}(v+X(uv-w))\bigg| x,y\right).
\end{align*}
Together these give
\begin{align*}
&(uv-w)u\Phi_{\calA,\xi,0}^{\star}(-u,v,-w|x,y)-u(\Phi_{\calA,\xi}^{\star}(-u,v,-w|x,y)-1)\\
&=-uv\xi^{\star}_{\calA}\left(Y\frac 1{(1+Xu)(1-Yv)+wXY}\bigg| x,y\right).
\end{align*}
Here Theorem \ref{thm:fin_duality} gives
\[
\xi^{\star}_{\calA}\left(Y\frac 1{(1+Xu)(1-Yv)+wXY}\bigg| x,y\right)=\xi^{\star}_{\calA}\left(Y\frac 1{(1+Xv)(1-Yu)+wXY}\bigg| 1-x-y,y\right),
\]
and hence
\begin{align*}
&(uv-w)u\Phi_{\calA,\xi,0}^{\star}(-u,v,-w|x,y)-u(\Phi_{\calA,\xi}^{\star}(-u,v,-w|x,y)-1)\\
&=(uv-w)v\Phi_{\calA,\xi,0}^{\star}(-v,u,-w|1-x-y,y)-v(\Phi_{\calA,\xi}^{\star}(-v,u,-w|1-x-y,y)-1).
\end{align*}
Equivalently,
\begin{align*}
&(uv-w)(u\Phi_{\calA,\xi,0}^{\star}(-u,v,-w|x,y)-v\Phi_{\calA,\xi,0}^{\star}(-v,u,-w|1-x-y,y))\\
&=u(\Phi_{\calA,\xi}^{\star}(-u,v,-w|x,y)-1)-v(\Phi_{\calA,\xi}^{\star}(-v,u,-w|1-x-y,y)-1).
\end{align*}
By the case $t=1$ of Theorem \ref{thm:fin_t-ohno-zagier} (i) and the formal power series identity $\wp_\calA(x+u)=\wp_{\calA}(x)-u$, we obtain
\begin{align*}
\Phi_{\calA,\xi}^{\star}(-u,v,-w|x,y)&=\frac{\wp_\calA(x)(\wp_\calA(x)+u-v)+w-uv}{\wp_\calA(x)(\wp_\calA(x)+u)}\frac{(\wp_\calA(y)-v)\wp_\calA(x+y)}{\wp_\calA(y)(\wp_\calA(x+y)-v)}\\
\Phi_{\calA,\xi}^{\star}(-v,u,-w|1-x-y,y)&=\frac{\wp_\calA(x+y)(\wp_\calA(x+y)+u-v)+w-uv}{\wp_\calA(x+y)(\wp_\calA(x+y)-v)}\frac{(\wp_\calA(y)-u)\wp_\calA(x)}{\wp_\calA(y)(\wp_\calA(x)+u)}.
\end{align*}
Substitution gives
\begin{align*}
&(uv-w)(u\Phi_{\calA,\xi,0}^{\star}(-u,v,-w|x,y)-v\Phi_{\calA,\xi,0}^{\star}(-v,u,-w|1-x-y,y))\\
&=u\frac{\wp_\calA(x)+u-v}{\wp_\calA(x)+u}\frac{(\wp_\calA(y)-v)\wp_\calA(x+y)}{\wp_\calA(y)(\wp_\calA(x+y)-v)}-v\frac{\wp_\calA(x+y)+u-v}{\wp_\calA(x+y)-v}\frac{(\wp_\calA(y)-u)\wp_\calA(x)}{\wp_\calA(y)(\wp_\calA(x)+u)}-u+v\\
&\qquad+(w-uv)\left(\frac{u}{\wp_\calA(x)(\wp_\calA(x)+u)}\frac{(\wp_\calA(y)-v)\wp_\calA(x+y)}{\wp_\calA(y)(\wp_\calA(x+y)-v)}\right.\\*
&\qquad\qquad\left.-\frac{v}{\wp_\calA(x+y)(\wp_\calA(x+y)-v)}\frac{(\wp_\calA(y)-u)\wp_\calA(x)}{\wp_\calA(y)(\wp_\calA(x)+u)}\right).
\end{align*}
To simplify the first line, use $\wp_\calA(x+y)=\wp_\calA(x)+\wp_\calA(y)$ to obtain
\begin{align*}
&u(\wp_\calA(x)+u-v)(\wp_\calA(y)-v)\wp_\calA(x+y)-v(\wp_\calA(x+y)+u-v)(\wp_\calA(y)-u)\wp_\calA(x)\\
&=(u-v)(\wp_\calA(x+y)-v)\wp_\calA(y)(\wp_\calA(x)+u),
\end{align*}
so the first line equals $0$. The expression in parentheses on the second line is
\begin{align*}
&\frac{u}{\wp_\calA(x)(\wp_\calA(x)+u)}\frac{(\wp_\calA(y)-v)\wp_\calA(x+y)}{\wp_\calA(y)(\wp_\calA(x+y)-v)}-\frac{v}{\wp_\calA(x+y)(\wp_\calA(x+y)-v)}\frac{(\wp_\calA(y)-u)\wp_\calA(x)}{\wp_\calA(y)(\wp_\calA(x)+u)}\\
&=\frac{u\wp_\calA(x+y)^2(\wp_{\calA}(y)-v)-v\wp_\calA(x)^2(\wp_\calA(y)-u)}{\wp_\calA(x)\wp_\calA(y)\wp_{\calA}(x+y)(\wp_\calA(x)+u)(\wp_\calA(x+y)-v)}\\
&=\frac{u\wp_\calA(x+y)^2-v\wp_\calA(x)^2-uv(\wp_\calA(x)+\wp_\calA(x+y))}{\wp_\calA(x)\wp_{\calA}(x+y)(\wp_\calA(x)+u)(\wp_\calA(x+y)-v)}\\
&=\frac{u}{\wp_\calA(x)(\wp_\calA(x)+u)}-\frac{v}{\wp_\calA(x+y)(\wp_\calA(x+y)-v)}.
\end{align*}
Substituting this and dividing both sides by $uv-w$ gives the desired identity. For the first identity in (i), use the case $t=0$ of Theorem \ref{thm:fin_hms}, the first contiguous relation of Proposition \ref{prop:fin_xi_contiguous}, and Theorem \ref{thm:fin_t-ohno-zagier} (i). The result follows by reversing the argument deriving (ii) from (i) in the proof of Theorem \ref{thm:sym_li}. The remaining identities follow by specialization under the evaluation maps.
\end{proof}
\subsection{Sum formula}\label{subsec:fin_sum}

Saito--Wakabayashi \cite[Theorem 1.4]{sw} proved the $i$-admissible sum formula for finite multiple zeta values. As formal power series in $u,v,w$, set
\begin{align*}
\Psi_{\calA,\xi}(u,v|x,y)&\coloneqq \Phi_{\calA,\xi}(u,v,uv|x,y)\\
\Psi_{\calA,f}(u,v|x)&\coloneqq \Phi_{\calA,f}(u,v,uv|x),\qquad f\in\{\xi,\lambda,\chi\}\\
\Psi_{\calA,\xi}(u,v,w|x,y)&\coloneqq \sum_{1\leq i\leq r<k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}\xi_{\calA}(\bk|x,y)\\
\Psi_{\calA,f}(u,v,w|x)&\coloneqq \sum_{1\leq i\leq r<k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}f_{\calA}(\bk|x),\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
We use notation of the form
\[
\sum_{0<n}^{\calA}f(n)\coloneqq \left(\sum_{n=1}^{p-1}f(n)\bmod p\right)_p.
\]
\Needspace{10\baselineskip}
\begin{Thm}\label{thm:fin_i-adm_hyp}
Let $u,v,w$ be indeterminates.
\begin{enumerate}[(i)]
\item As formal power series in $u,v,w$, we have
\begin{align*}
\Psi_{\calA,\xi}(u,v|x,y)&=\frac{\wp_{\calA}(x+u)\wp_{\calA}(y+v)\wp_{\calA}(x+y)}{\wp_{\calA}(x+u-v)\wp_{\calA}(y)\wp_{\calA}(x+y+v)}\\
\Psi_{\calA,\xi}(u,v|x)&=\frac{\wp_{\calA}(x+u)}{\wp_{\calA}(x+u-v)}\\
\Psi_{\calA,\lambda}(u,v|x)&=\frac{\wp_{\calA}(x+v)}{\wp_{\calA}(x)}\\
\Psi_{\calA,\chi}(u,v|x)&=\frac{\wp_{\calA}(x)}{\wp_\calA(x+v)}.
\end{align*}
\item As formal power series in $u,v,w$, we have
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\Psi_{\calA,\xi}(u,v,w|x,y)\\
&=\Psi_{\calA,\xi}(u,w|x,y)\left(-\frac 1{x(x+u-v)}\right.\\*
&\qquad\left.+\frac 1{v-u}\sum_{0<n}^\calA\frac{2n+x}{n(n+x)}\frac{(v-u,1-y-v,x+u-w,x+y+w)_n}{(1+x+u-v,x+y+v,1-u+w,1-y-w)_n}\right)\\
&\Psi_{\calA,\xi}(u,v,w|x)=\Psi_{\calA,\xi}(u,w|x)\left(-\frac 1{x(x+u-v)}+\frac 1{v-u}\sum_{0<n}^\calA\frac{2n+x}{n(n+x)}\frac{(v-u,x+u-w)_n}{(1+x+u-v,1-u+w)_n}\right)\\
&\Psi_{\calA,\lambda}(u,v,w|x)=\frac{\Psi_{\calA,\lambda}(u,w|x)}{v-u}\sum_{0<n}^\calA\frac{(v-u,1-x-v)_n}{n(1-u+w,1-x-w)_n}\\
&\Psi_{\calA,\chi}(u,v,w|x)=\frac{\Psi_{\calA,\chi}(u,w|x)}{v-u}\sum_{0<n}^\calA\frac{(v-u,x+w)_n}{n(1-u+w,x+v)_n}.
\end{align*}
\endgroup
\end{enumerate}
\end{Thm}

\begin{proof}
Part (i) follows by setting $t=0, w=uv$ in Theorem \ref{thm:fin_t-ohno-zagier} (i). For (ii), carry out the calculation in the proof of Theorem \ref{thm:sym_i-adm_hyp} (ii) on the finite interval $0\prec^+n\prec^+p$ and reduce $\mathrm{mod}\,p$.
\end{proof}
Fix a Frobenius lift $\phi_p$, that is, a ring homomorphism $\phi_p:\QQ(x)\to \QQ(x)$ fixing the rational numbers and satisfying
\[
\phi_p(x)\equiv x^p\pmod p.
\]
Let $a\in\QQ(x)$ be a nonconstant rational function.
For every sufficiently large prime $p$ we can choose a fractional representation with $p$-adically integral coefficients in the numerator and denominator, such that the reduction of the denominator $\mathrm{mod}\,p$ is a nonzero polynomial. Then
$\phi_p(a)\not\equiv a\pmod p$.
For such $p$, define analogues of the digamma function by
\begin{align*}
\psi_{p,\phi}(a)&\coloneqq \frac 1p\left(\frac{(a-p)_p}{\phi_p(a)-a}-1\right)\\
\psi_{\calA,\phi}(a)&\coloneqq \left(\psi_{p,\phi}(a)\bmod p\right)_p.
\end{align*}
Also set
\begin{align*}
\wp_{p,\phi}(a)&\coloneqq \phi_p(a)-a\\
\wp_{\calA,\phi}(a)&\coloneqq (\wp_{p,\phi}(a)\bmod p)_p.
\end{align*}
In several variables, make the same definitions for each choice of Frobenius lift $\phi_p$. We then have the following result.
\begin{Prop}
For an indeterminate $x$, we have
\begin{align*}
\psi_{\calA,\phi}(x+1)-\psi_{\calA,\phi}(x)&=\frac 1x\\
\psi_{\calA,\phi}(1-x)-\psi_{\calA,\phi}(x)&=-\frac 1{\wp_\calA(x)}.
\end{align*}
\end{Prop}

\begin{proof}
Let $p$ be an odd prime. By definition,
\[
(x-p)_p=(\phi_p(x)-x)(1+p\psi_{p,\phi}(x))\pmod{p^2}.
\]
The shifted factorial satisfies
\begin{align*}
(x+1-p)_p&=\frac{x}{x-p}(x-p)_p\equiv \left(1+\frac px\right)(x-p)_p\pmod{p^2}.
\end{align*}
Together with $\phi_p(x+1)-(x+1)=\phi_p(x)-x$, this gives
\[
1+p\psi_{p,\phi}(x+1)\equiv \left(1+\frac px\right)(1+p\psi_{p,\phi}(x))\pmod{p^2},
\]
and hence
\[
\psi_{p,\phi}(x+1)-\psi_{p,\phi}(x)\equiv \frac 1x\pmod p.
\]
This proves the first identity. Next, we have
\begin{align*}
\frac{(x)_p}{(x-p)_p}&=\prod_{j=0}^{p-1}\frac 1{1-\frac{p}{x+j}}\equiv 1+p\sum_{j=0}^{p-1}\frac 1{x+j}\equiv 1-\frac{p}{x^p-x}\pmod{p^2},
\end{align*}
which gives
\begin{align*}
1+p\psi_{p,\phi}(1-x)&\equiv-\frac{(1-x-p)_p}{\phi_{p}(x)-x}=\frac{(x)_p}{\phi_p(x)-x}\equiv (1+p\psi_{p,\phi}(x))\left(1-\frac{p}{x^p-x}\right)\pmod{p^2},
\end{align*}
and hence
\[
\psi_{p,\phi}(1-x)-\psi_{p,\phi}(x)\equiv -\frac 1{x^p-x}\pmod p.
\]
The second identity follows.

\end{proof}

The following classical formula is known as Dougall's summation formula. It is the case $b\to -N$ of Corollary \ref{cor:classical_sum} (i).
\begin{Lem}[Dougall's summation formula {\cite[\S4.3, Eq. (5)]{ba}}]\label{lem:dougall}
Let $N$ be a nonnegative integer and assume $1+2a+N=c+d+e+f$. Then
\begin{align*}
&\F76{a,1+\frac a2,c,d,e,f,-N}{\frac a2,1+a-c,1+a-d,1+a-e,1+a-f,1+a+N}1\\
&=\frac{(1+a,1+a-c-d,1+a-c-e,1+a-d-e)_N}{(1+a-c,1+a-d,1+a-e,1+a-c-d-e)_N}.
\end{align*}
\end{Lem}
We use Lemma \ref{lem:dougall} to obtain the following analogue of Lemma \ref{lem:limit_dougall}.
\begin{Lem}\label{lem:fin_limit_dougall}
Let the indeterminates $a,c,d,e,f$ satisfy $1+2a=c+d+e+f$, and choose a Frobenius lift $\phi_p$ on $\QQ(a,c,d,e)$ to define $\psi_{\calA,\phi}$. Then
\begin{align*}
&\sum_{0<n}^{\calA}\frac{2n+a}{n(n+a)}\frac{(c,d,e,f)_n}{(1+a-c,1+a-d,1+a-e,1+a-f)_n}\\
&=\psi_{\calA,\phi}(1+a-c)+\psi_{\calA,\phi}(1+a-d)+\psi_{\calA,\phi}(1+a-e)+\psi_{\calA,\phi}(f-a)\\
&\qquad-\psi_{\calA,\phi}(1+a)-\psi_{\calA,\phi}(1+a-c-d)-\psi_{\calA,\phi}(1+a-c-e)-\psi_{\calA,\phi}(1+a-d-e)\\
&+\frac{\wp_\calA(c)\wp_\calA(d)\wp_\calA(e)\wp_\calA(f)}{\wp_\calA(c-a)\wp_\calA(d-a)\wp_\calA(e-a)\wp_\calA(f-a)}\\
&\qquad\cdot\bigg(\psi_{\calA,\phi}(1-a)-\psi_{\calA,\phi}(1-c)-\psi_{\calA,\phi}(1-d)-\psi_{\calA,\phi}(1-e)-\psi_{\calA,\phi}(f)\\
&\qquad\qquad+\psi_{\calA,\phi}(1+a-c-d)+\psi_{\calA,\phi}(1+a-c-e)+\psi_{\calA,\phi}(1+a-d-e)\bigg).
\end{align*}
\end{Lem}

\begin{proof}
Let $p$ be an odd prime. Set $N=p, a\mapsto a-p, f\mapsto f-p$ in Lemma \ref{lem:dougall} and move the terms with $n=0, p$ from the left-hand side to the right-hand side. This gives
\begin{align*}
&\sum_{n=1}^{p-1}\frac{2n+a-p}{a-p}\frac{(a-p,c,d,e,f-p,-p)_n}{n!(1+a-c-p,1+a-d-p,1+a-e-p,1+a-f,1+a)_n}\\
&=\frac{(1+a-p,1+a-c-d-p,1+a-c-e-p,1+a-d-e-p)_p}{(1+a-c-p,1+a-d-p,1+a-e-p,f-a-p)_p}\\
&\qquad-\frac{a+p}{a-p}\frac{(a-p,c,d,e,f-p,-p)_p}{p!(1+a-c-p,1+a-d-p,1+a-e-p,1+a-f,1+a)_p}-1.
\end{align*}
For the left-hand side, we have
\begin{align*}
&\sum_{n=1}^{p-1}\frac{2n+a-p}{a-p}\frac{(a-p,c,d,e,f-p,-p)_n}{n!(1+a-c-p,1+a-d-p,1+a-e-p,1+a-f,1+a)_n}\\
&\equiv -p\sum_{n=1}^{p-1}\frac{2n+a}{n(n+a)}\frac{(c,d,e,f)_n}{(1+a-c,1+a-d,1+a-e,1+a-f)_n}\pmod{p^2}.
\end{align*}
For the right-hand side, use
\[
(x-p)_p\equiv (\phi_p(x)-x)(1+p\psi_{p,\phi}(x))\pmod{p^2}
\]
to obtain
\begin{align*}
&\frac{(1+a-p,1+a-c-d-p,1+a-c-e-p,1+a-d-e-p)_p}{(1+a-c-p,1+a-d-p,1+a-e-p,f-a-p)_p}\\
&\qquad-\frac{a+p}{a-p}\frac{(a-p,c,d,e,f-p,-p)_p}{p!(1+a-c-p,1+a-d-p,1+a-e-p,1+a-f,1+a)_p}-1\\
&\equiv\frac{\wp_{p,\phi}(a)\wp_{p,\phi}(a-c-d)\wp_{p,\phi}(a-c-e)\wp_{p,\phi}(a-d-e)}{\wp_{p,\phi}(a-c)\wp_{p,\phi}(a-d)\wp_{p,\phi}(a-e)\wp_{p,\phi}(f-a)}\\
&\qquad\cdot\bigg(1+p\bigg(\psi_{p,\phi}(1+a)+\psi_{p,\phi}(1+a-c-d)+\psi_{p,\phi}(1+a-c-e)+\psi_{p,\phi}(1+a-d-e)\\
&\qquad\qquad-\psi_{p,\phi}(1+a-c)-\psi_{p,\phi}(1+a-d)-\psi_{p,\phi}(1+a-e)-\psi_{p,\phi}(f-a)\bigg)\bigg)\\
&\qquad-\frac{\wp_{p,\phi}(a)\wp_{p,\phi}(-c)\wp_{p,\phi}(-d)\wp_{p,\phi}(-e)\wp_{p,\phi}(f)}{\wp_{p,\phi}(a-c)\wp_{p,\phi}(a-d)\wp_{p,\phi}(a-e)\wp_{p,\phi}(f-a)\wp_{p,\phi}(-a)}\\
&\qquad\cdot\bigg(1+p\bigg(\psi_{p,\phi}(1+a)+\psi_{p,\phi}(1-c)+\psi_{p,\phi}(1-d)+\psi_{p,\phi}(1-e)+\psi_{p,\phi}(f)\\
&\qquad\qquad-\psi_{p,\phi}(1+a-c)-\psi_{p,\phi}(1+a-d)-\psi_{p,\phi}(1+a-e)\\
&\qquad\qquad-\psi_{p,\phi}(f-a)-\psi_{p,\phi}(1-a)\bigg)\bigg)-1\pmod{p^2},
\end{align*}
where
\begin{align*}
&\frac{\wp_{p,\phi}(a)\wp_{p,\phi}(a-c-d)\wp_{p,\phi}(a-c-e)\wp_{p,\phi}(a-d-e)}{\wp_{p,\phi}(a-c)\wp_{p,\phi}(a-d)\wp_{p,\phi}(a-e)\wp_{p,\phi}(f-a)}\\
&=-\frac{\wp_{p,\phi}(a)\wp_{p,\phi}(a-c-d)\wp_{p,\phi}(a-c-e)\wp_{p,\phi}(a-d-e)}{\wp_{p,\phi}(c-a)\wp_{p,\phi}(d-a)\wp_{p,\phi}(e-a)\wp_{p,\phi}(f-a)}\\
&=1-\frac{\wp_{p,\phi}(c)\wp_{p,\phi}(d)\wp_{p,\phi}(e)\wp_{p,\phi}(f)}{\wp_{p,\phi}(c-a)\wp_{p,\phi}(d-a)\wp_{p,\phi}(e-a)\wp_{p,\phi}(f-a)}\\
&\frac{\wp_{p,\phi}(a)\wp_{p,\phi}(-c)\wp_{p,\phi}(-d)\wp_{p,\phi}(-e)\wp_{p,\phi}(f)}{\wp_{p,\phi}(a-c)\wp_{p,\phi}(a-d)\wp_{p,\phi}(a-e)\wp_{p,\phi}(f-a)\wp_{p,\phi}(-a)}\\
&=-\frac{\wp_{p,\phi}(c)\wp_{p,\phi}(d)\wp_{p,\phi}(e)\wp_{p,\phi}(f)}{\wp_{p,\phi}(c-a)\wp_{p,\phi}(d-a)\wp_{p,\phi}(e-a)\wp_{p,\phi}(f-a)}.
\end{align*}
The second equality in the first formula follows from the additivity of $\wp_{p,\phi}$ and the algebraic identity valid when $2A=C+D+E+F$,
\[
A(A-C-D)(A-C-E)(A-D-E)=CDEF-(C-A)(D-A)(E-A)(F-A).
\]
The right-hand side above thus becomes
\begin{align*}
&-p\Bigg(\psi_{p,\phi}(1+a-c)+\psi_{p,\phi}(1+a-d)+\psi_{p,\phi}(1+a-e)+\psi_{p,\phi}(f-a)\\
&\qquad-\psi_{p,\phi}(1+a)-\psi_{p,\phi}(1+a-c-d)-\psi_{p,\phi}(1+a-c-e)-\psi_{p,\phi}(1+a-d-e)\\
&+\frac{\wp_{p,\phi}(c)\wp_{p,\phi}(d)\wp_{p,\phi}(e)\wp_{p,\phi}(f)}{\wp_{p,\phi}(c-a)\wp_{p,\phi}(d-a)\wp_{p,\phi}(e-a)\wp_{p,\phi}(f-a)}\\
&\qquad\cdot\bigg(\psi_{p,\phi}(1-a)-\psi_{p,\phi}(1-c)-\psi_{p,\phi}(1-d)-\psi_{p,\phi}(1-e)-\psi_{p,\phi}(f)\\
&\qquad\qquad+\psi_{p,\phi}(1+a-c-d)+\psi_{p,\phi}(1+a-c-e)+\psi_{p,\phi}(1+a-d-e)\bigg)\Bigg)\pmod{p^2}.
\end{align*}
Comparing this with the left-hand side computed earlier and dividing by $-p$ gives an identity $\mathrm{mod}\,p$. Finally, the definition of the Frobenius lift gives
\[
\wp_{p,\phi}(x)\equiv \wp_p(x)\pmod p,
\]
which yields the required identity.
\end{proof}

\Needspace{12\baselineskip}
Saito--Wakabayashi \cite[Theorem 1.4]{sw} proved the $i$-admissible sum formula for finite multiple zeta values. The following generalizes their result.
\begin{Thm}
Define the Frobenius lift $\phi_p$ on $\QQ(u,v,w,x,y)$ by
\[
\phi_p(u)\coloneqq u^p,\quad \phi_p(v)\coloneqq v^p,\quad\phi_p(w)\coloneqq w^p,\quad \phi_p(x)\coloneqq x^p,\quad \phi_p(y)\coloneqq y^p.
\]
As formal power series in $u,v,w$, we have
\begin{align*}
&\Psi_{\calA,\xi}(u,v,w|x,y)\\
&=\frac{\Psi_{\calA,\xi}(u,w|x,y)}{v-u}\bigg(\psi_{\calA,\phi}(u-w)+\psi_{\calA,\phi}(x+u-v)+\psi_{\calA,\phi}(x+y+v)+\psi_{\calA,\phi}(1-y-w)\\
&\qquad\qquad-\psi_{\calA,\phi}(x)-\psi_{\calA,\phi}(x+y+u)-\psi_{\calA,\phi}(1-y+u-v-w)-\psi_{\calA,\phi}(v-w)\bigg)\\
&\qquad+\frac{\Psi_{\calA,\xi}(u,v|x,y)}{w-u}\bigg(\psi_{\calA,\phi}(1-x)-\psi_{\calA,\phi}(1+u-v)-\psi_{\calA,\phi}(y+v)-\psi_{\calA,\phi}(1-x-y-w)\\
&\qquad\qquad-\psi_{\calA,\phi}(x+u-w)+\psi_{\calA,\phi}(x+y+u)+\psi_{\calA,\phi}(1-y+u-v-w)+\psi_{\calA,\phi}(v-w)\bigg)\\
&\Psi_{\calA,\xi}(u,v,w|x)\\
&=\frac{\Psi_{\calA,\xi}(u,w|x)}{v-u}(\psi_{\calA,\phi}(u-w)+\psi_{\calA,\phi}(x+u-v)-\psi_{\calA,\phi}(x)-\psi_{\calA,\phi}(v-w))\\
&\qquad+\frac{\Psi_{\calA,\xi}(u,v|x)}{w-u}(\psi_{\calA,\phi}(1-x)-\psi_{\calA,\phi}(1+u-v)-\psi_{\calA,\phi}(x+u-w)+\psi_{\calA,\phi}(v-w))\\
&\Psi_{\calA,\lambda}(u,v,w|x)\\
&=\frac{\Psi_{\calA,\lambda}(u,w|x)}{v-u}(\psi_{\calA,\phi}(u-w)+\psi_{\calA,\phi}(1-x-w)-\psi_{\calA,\phi}(1-x+u-v-w)-\psi_{\calA,\phi}(v-w))\\
&\qquad+\frac{\Psi_{\calA,\lambda}(u,v|x)}{w-u}(-\psi_{\calA,\phi}(1+u-v)-\psi_{\calA,\phi}(x+v)+\psi_{\calA,\phi}(1-x+u-v-w)+\psi_{\calA,\phi}(v-w))\\
&\Psi_{\calA,\chi}(u,v,w|x)\\
&=\frac{\Psi_{\calA,\chi}(u,w|x)}{v-u}(\psi_{\calA,\phi}(u-w)+\psi_{\calA,\phi}(x+v)-\psi_{\calA,\phi}(x+u)-\psi_{\calA,\phi}(v-w))\\
&\qquad+\frac{\Psi_{\calA,\chi}(u,v|x)}{w-u}(-\psi_{\calA,\phi}(1+u-v)-\psi_{\calA,\phi}(1-x-w)+\psi_{\calA,\phi}(x+u)+\psi_{\calA,\phi}(v-w)).
\end{align*}
\end{Thm}

\begin{proof}
For the first identity, apply Lemma \ref{lem:fin_limit_dougall} to the first identity in Theorem \ref{thm:fin_i-adm_hyp} (ii). The others follow by specialization under the evaluation maps.
\end{proof}

\subsection{Block shuffle identities}\label{subsec:fin_block_shuffle}

We conjecture the following analogues of the conjectures in Section \ref{subsec:sym_block_shuffle}.
\begin{Conj}
Let $\bk$ and $\bl$ be nonempty indices admissible at both ends, with all entries of the latter odd. Then the following statements hold.
\begin{enumerate}[(i)]
\item We have
\begin{align*}
\chi_{\calA}(\block((\bk\bsh \bl)_{\down})|x)=0.
\end{align*}
\item If $\bl$ is of maximal height, then
\begin{align*}
\lambda_{\calA}(\block((\bk\bsh \bl)_{\down})|x)=0.
\end{align*}
\end{enumerate}
\end{Conj}

We conjecture the following star version.
\begin{Conj}
Let $\bk$ and $\bl$ be nonempty indices, with all entries of the latter odd. Then
\begin{align*}
\lambda_{\calA}^\star(\mu((\bk\bsh \bl)_{\up})|x)&=\lambda_{\calA}^\star(\mu(\bk\bsh \bl,1)|x)=0.
\end{align*}
\end{Conj}

We give the block shuffle identity for finite multiple zeta values and its star version in general form in Theorem \ref{thm:fin_block_shuffle} and Corollary \ref{cor:fin_star_block_shuffle} of Section \ref{sec:finite_special}.

\subsection{Algebraic structure}\label{subsec:fin_algebra}
Taking formal direct sums, define
\begin{align*}
\calZ_{\calA}^{x,y}&\coloneqq \bigoplus_{0\leq k}\calZ_{\calA,k}^{x,y},\quad \calZ_{\calA}^{f,x}\coloneqq \bigoplus_{0\leq k}\calZ_{\calA,k}^{f,x},\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
Duality gives $\calZ_{\calA,k}^{\xi,x}=\calZ_{\calA,k}^{\chi,x}$. The harmonic relations for the one-variable function $\xi_{\calA}$ imply the following.
\begin{Prop}
For $f\in\{\xi,\chi\}$, the space $\calZ_{\calA}^{f,x}$ is a graded $\QQ$-algebra. Explicitly, for nonnegative integers $k,l$,
\[
\calZ_{\calA,k}^{f,x}\calZ_{\calA,l}^{f,x}\subset\calZ_{\calA,k+l}^{f,x}.
\]
\end{Prop}
This fails for $\lambda_{\calA}$. Indeed,
\[
\frac 1{\wp_{\calA}(x)^2}=\lambda_{\calA}(1|x)^2\notin \calZ_{\calA,2}^{\lambda,x}=0.
\]
We conjecture the following dimensions.
\begin{align*}
\sum_{0\leq k}(\dim_\QQ\calZ_{\calA,k}^{\xi,x})t^k&\overset{\text{?}}=1+t+t^2+2t^3+3t^4+6t^5+9t^6+15t^7+25t^8+40t^9\\
&\qquad+66t^{10}+107t^{11}+173t^{12}+282t^{13}+458t^{14}+742t^{15}+\cdots\\
\sum_{0\leq k}(\dim_\QQ\calZ_{\calA,k}^{\lambda,x})t^k&\overset{\text{?}}=1+t+t^3+t^4+3t^5+4t^6+6t^7+11t^8+16t^9\\
&\qquad+27t^{10}+43t^{11}+68t^{12}+111t^{13}+180t^{14}+289t^{15}+467t^{16}+\cdots\\
\sum_{0\leq k}(\dim_\QQ\calZ_{\calA,k}^{x,y})t^k&\overset{\text{?}}=1+t+2t^2+4t^3+6t^4+12t^5+20t^6+37t^7+65t^8+115t^9\\
&\qquad+204t^{10}+358t^{11}+630t^{12}+1105t^{13}+1939t^{14}+3397t^{15}+5945t^{16}+\cdots.
\end{align*}

We conjecture the following.
\begin{Conj}
Let $t$ be an indeterminate.
\begin{enumerate}[(i)]
\item As formal power series in $t$, we have
\begin{align*}
\sum_{0\leq k}(\dim_\QQ\calZ_{\calA,k}^{\xi,x})t^k&=\frac{(1-t^2)(1-t^3)}{(1-t-t^2)(1-\OO(t)+\SS(t))}\\
\sum_{0\leq k}(\dim_\QQ\calZ_{\calA,k}^{\lambda,x})t^k&=\frac{(1-2t^2)(1-t^3)}{(1-t-t^2)(1-\OO(t)+\SS(t))}.
\end{align*}
\item As formal power series in $t$, we have
\begin{align*}
\sum_{0\leq k}(\dim_\QQ\calZ_{\calA,k}^{x,y})t^k&=\frac{(1-t^4)(1-t^6)}{1-t^{12}}\sum_{0\leq k}(\dim_\QQ\calZ_{\calRS,k}^{x,y})t^k.
\end{align*}
\end{enumerate}
\end{Conj}

\section{Regularization}\label{sec:regularization}
We extend $\xi(\bk|x,y)$ and $\xi_{\mathcal{RS}}(\bk|x,y)$ to arbitrary words in $\mathfrak{H}$ and study the resulting functions. We first extend duality for $\xi(\bk|x,y)$ and the Kaneko--Xu--Yamamoto-type theorem of Section \ref{sec:relation} to arbitrary words. We then extend duality for $\xi_{\mathcal{RS}}(\bk|x,y)$ and Theorem \ref{thm:vee_duality} in the same way. As an application of regularized duality, we prove Theorem \ref{thm:fin_kawashima}. Finally, we introduce a bilateral analogue of $\xi(\bk|x)$ that generalizes the multitangent function and use it to prove Theorem \ref{thm:sym_kawashima}.

\subsection{Duality}\label{subsec:reg_duality}

For a formal power series $f(s)$, let $[s^n]f(s)$ denote the coefficient of $s^n$ in $f(s)$. For an index $\bk=(k_1,\dots,k_r)$, put
\[
\xi^+(\bk|x,y;s)\coloneqq \zeta^{\prec^+}(S_{x,x+y}(z_{k_1,x,y}^+\cdots z_{k_r,x,y}^+);s).
\]
For an index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $n$, define
\[
\xi^+(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x,y)\coloneqq [s^n]\xi^+(\bk|x,y;s).
\]
For an index $\bk=(k_1,\dots,k_r)$, put
\[
\widetilde{\xi}^-(\bk|x,y;s)\coloneqq \zeta^{\prec^-}(S_{0,y}(z_{k_1,x,y}^-\cdots z_{k_r,x,y}^-);s).
\]
For a nonnegative integer $n$ and an index $\bk=(k_1,\dots,k_r)$ that is empty or satisfies $k_1\geq 2$, define
\[
\xi^-(\{1\}^n,\bk|x,y)\coloneqq [s^n]\sum_{0\leq j}s^j\widetilde{\xi}^-(\{1\}^j,\bk|x,y;-s).
\]
Identifying indices with words defines $\xi^-(\cdot|x,y)$ on $\QQ\oplus Y\mathfrak{H}$. For an index $(k_1,\dots,k_r)$ and a nonnegative integer $n$, define
\begin{align*}
&\widetilde{\xi}(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x,y)\\
&\coloneqq \sum_{i=0}^r(-1)^{r-i}\xi^+(X^nYX^{k_1-1}\cdots YX^{k_i-1}|x,y)\xi^-(YX^{k_r-1}\cdots YX^{k_{i+1}-1}|x,y).
\end{align*}

For $n\in\ZZ_{x,y}^+,m\in\ZZ_{y,x}^+$, define the connector $E^{++}(n,m)=E^{++}_{u,v,x,y}(n,m)$ by the following formulas for $n,m\in\ZZ$:
\begin{align*}
E^{++}(n,m)&=\frac{(1+u)_n(1+v)_m}{(1+u+v)_{n+m}}\frac{(x+u-v)_{n-m}}{(x+u)_n(x-v)_{-m}}\\
&\qquad\cdot\frac{(y+v-u)_{m-n}}{(y+v)_m(y-u)_{-n}}\frac{(x+y+u+v)_{n+m}}{(x+y+u)_n(x+y+v)_m}\\
E^{++}(n+x,m)&=E^{++}(n,m+y)=E^{++}(n+x,m+y)=E^{++}(n,m)\\
E^{++}(n,m+1-x)&=E^{++}(n,m+x+y)=\frac{(m+v+1-x)(m-n+v-u+y)}{(m+v+y)(m-n+v-u+1-x)}E^{++}(n,m)\\
E^{++}(n+x,m+1-x)&=E^{++}(n+x,m+x+y)\\
&=\frac{(m+v+1-x)(n+m+u+v+x+y)}{(m+v+y)(n+m+u+v+1)}E^{++}(n,m)\\
E^{++}(n+1-y,m)&=E^{++}(n+x+y,m)=\frac{(n+u+1-y)(n-m+u-v+x)}{(n+u+x)(n-m+u-v+1-y)}E^{++}(n,m)\\
E^{++}(n+1-y,m+y)&=E^{++}(n+x+y,m+y)\\
&=\frac{(n+u+1-y)(n+m+u+v+x+y)}{(n+u+x)(n+m+u+v+1)}E^{++}(n,m)\\
E^{++}(n+1-y,m+1-x)&=E^{++}(n+1-y,m+x+y)\\
&=E^{++}(n+x+y,m+1-x)=E^{++}(n+x+y,m+x+y)\\
&=\frac{(n+u+1-y)(m+v+1-x)(n+m+u+v+x+y)}{(n+u+x)(m+v+y)(n+m+u+v+1)}E^{++}(n,m).
\end{align*}
Next, put
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\Gamma_{u,v,x,y}&\coloneqq \frac{\Gamma(1+v)\Gamma(1+u+v)\Gamma(x+2y-1+2v)\Gamma(x+u)\Gamma(y+v)\Gamma(1-y+u-v)\Gamma(x+y)\Gamma(x+y+u)}{\Gamma(1+u)\Gamma(x+2y-1+v)\Gamma(x+u-v)\Gamma(y+2v)\Gamma(1-y+u)\Gamma(x+y+v)\Gamma(x+y+u+v)}.
\end{align*}
\endgroup
For $n\in\ZZ_{x,y}^-, m\in\ZZ_{y,x}^+$, define the connector $E^{-+}(n,m)=E^{-+}_{u,v,x,y}(n,m)$ by the following formulas for $n,m\in\ZZ$:
\begin{align*}
E^{-+}(n,m)
&=\Gamma_{u,v,x,y}\frac{(1+v)_n(1+v)_m}{(n-m)!}\frac{(x+2y-1+2v)_{n+m}}{(x+2y-1+v)_n}\\
&\qquad\cdot\frac{(y+v)_n}{(y+2v)_{n+m}}\frac{(x+y)_{n-m}}{(x+y+v)_n}\frac{(1-x+v)_m}{(y+v,x+y+v)_m}\\
E^{-+}(n+x+2y-1,m)&=E^{-+}(n,m)\\
E^{-+}(n,m+y)
&=E^{-+}(n+x+2y-1,m+y)\\
&=\frac{(n+m+2v+x+2y-1)(n-m)}{(n+m+2v+y)(n-m+x+y-1)}E^{-+}(n,m)\\
E^{-+}(n,m+1-x)
&=E^{-+}(n,m+x+y)\\
&=E^{-+}(n+x+2y-1,m+1-x)=E^{-+}(n+x+2y-1,m+x+y)\\
&=\frac{(n+m+2v+x+2y-1)(n-m)(m+v+1-x)}{(n+m+2v+y)(n-m+x+y-1)(m+v+y)}E^{-+}(n,m)\\
E^{-+}(n+y,m)
&=E^{-+}(n+x+y,m)=E^{-+}(n+y,m+y)=E^{-+}(n+x+y,m+y)\\
&=\frac{(n+m+2v+x+2y-1)(n+v+y)}{(n+v+x+2y-1)(n+m+2v+y)}E^{-+}(n,m)\\
E^{-+}(n+y,m+1-x)
&=E^{-+}(n+y,m+x+y)\\
&=\frac{(n+m+2v+x+2y-1)(n-m)}{(n+m+2v+y)(n-m+x+y-1)}\\
&\qquad\cdot \frac{(m+v+1-x)(n+v+y)}{(m+v+y)(n+v+x+2y-1)}E^{-+}(n,m)\\
E^{-+}(n+x+y,m+1-x)
&=E^{-+}(n+x+y,m+x+y)\\
&=\frac{(n+m+2v+x+2y-1)(n+v+y)}{(n+v+x+2y-1)(n+m+2v+y)}\\
&\qquad\cdot\frac{(n+m+2v+x+2y)(m+v+1-x)}{(m+v+y)(n+m+2v+y+1)}E^{-+}(n,m).
\end{align*}
For $n\in\ZZ_{x,y}^+,m\in\ZZ_{y,x}^-$, set $E^{+-}_{u,v,x,y}(n,m)\coloneqq E^{-+}_{v,u,y,x}(m,n)$. If a quotient in these definitions is indeterminate, we interpret the factorials via the gamma function and take the limit. For indices $\bk=(k_1,\dots,k_r),\bl=(l_1,\dots,l_s)$, define the connected sum $Z_{u,v}(\bk;\bl|x,y)$ by
\begin{align*}
&Z_{u,v}(\bk;\bl|x,y)\\
&\coloneqq \sum_{\substack{0=n_0\triangleleft^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\\0=m_0\triangleleft^+m_1\triangleleft^+\cdots\triangleleft^+ m_s\\n_1,\dots,n_r\in\ZZ_{x,y}^+\\m_1,\dots,m_s\in\ZZ_{y,x}^+}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^+(m_i)}{(m_i+v)^{l_i}}\right)E^{++}(n_r,m_s)\\
&\qquad+\sum_{b=0}^{s-1}\sum_{\substack{0=n_0\triangleleft^+n_1\triangleleft^+\cdots\triangleleft^+n_r\\0=m_0\triangleleft^+m_1\triangleleft^+\cdots\triangleleft^+m_b\\0\prec^- m_s\triangleleft^-\cdots\triangleleft^- m_{b+1}\\n_1,\dots,n_r\in\ZZ_{x,y}^+\\m_1,\dots,m_b\in\ZZ_{y,x}^+\\m_{b+1},\dots,m_s\in\ZZ_{y,x}^-}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=1}^b\frac{\epsilon_{l_i}^+(m_i)}{(m_i+v)^{l_i}}\right)\left(\prod_{i=b+1}^s\frac{-\epsilon_{l_i}^-(m_i)}{(m_i+u)^{l_i}}\right)E^{+-}(n_r,m_s)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0=n_0\triangleleft^+n_1\triangleleft^+\cdots \triangleleft^+ n_a\\0\prec^-n_r\triangleleft^-\cdots\triangleleft^- n_{a+1}\\0=m_0\triangleleft^+m_1\triangleleft^+\cdots\triangleleft^+m_s\\n_1,\dots,n_a\in\ZZ_{x,y}^+\\n_{a+1},\dots,n_r\in\ZZ_{x,y}^-\\m_1,\dots,m_s\in\ZZ_{y,x}^+}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=a+1}^r\frac{-\epsilon_{k_i}^-(n_i)}{(n_i+v)^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^+(m_i)}{(m_i+v)^{l_i}}\right)E^{-+}(n_r,m_s).
\end{align*}
The symmetry $E^{++}_{u,v,x,y}(n,m)=E^{++}_{v,u,y,x}(m,n),\quad E^{-+}_{u,v,x,y}(n,m)=E^{+-}_{v,u,y,x}(m,n)$ of the connectors gives the following symmetry of the connected sum for indices $\bk,\bl$:
\[
Z_{u,v}(\bk;\bl|x,y)=Z_{v,u}(\bl;\bk|y,x).
\]

\Needspace{8\baselineskip}
\begin{Lem}\label{lem:duality_transport}
The following assertions hold.
\begin{enumerate}[(i)]
\item For $0\preceq^+m\in\ZZ_{y,x}^+$, we have $E^{++}(\infty,m)=E^{-+}(\infty,m)$. For every $0\preceq^-m\in\ZZ_{y,x}^-$, we have $E^{+-}(\infty,m)=0$.
\item For $0\preceq^+n\in\ZZ_{x,y}^+,0\prec^+ m\in\ZZ_{y,x}^+$, we have
\begin{align*}
\sum_{\substack{n\triangleleft^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}E^{++}(j,m)&=\begin{cases}
\frac 1{m+v}(E^{++}(n,m)-E^{++}(\infty,m)),&m\in\ZZ\\
-\frac 1{m+v}(E^{++}(n,m)-E^{++}(\infty,m)),&m\in\ZZ_y\\
0,&m\in\ZZ_{-x}\sqcup\ZZ_{x+y}
\end{cases}.
\end{align*}
\item For $0\prec^-n\in\ZZ_{x,y}^-,0\prec^+m\in\ZZ_{y,x}^+$, we have
\begin{align*}
-\sum_{\substack{0\prec^- j\triangleleft^- n\\j\in\ZZ_{x,y}^-}}\frac{\epsilon_1^-(j)}{j+v}E^{-+}(j,m)&=\begin{cases}
\frac 1{m+v}E^{-+}(n,m),&m\in\ZZ\\
-\frac 1{m+v}E^{-+}(n,m),&m\in\ZZ_y\\
0,&m\in\ZZ_{-x}\sqcup\ZZ_{x+y}
\end{cases}.
\end{align*}
\item For $0\preceq^+n\in\ZZ_{x,y}^+,0\prec^-m\in\ZZ_{y,x}^-$, we have
\begin{align*}
\sum_{\substack{n\triangleleft^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}E^{+-}(j,m)&=\begin{cases}
\frac 1{m+u}E^{+-}(n,m),&m\in\ZZ_x\\
-\frac 1{m+u}E^{+-}(n,m),&m\in\ZZ_{x+y}\\
0,&m\in\ZZ\sqcup\ZZ_{2x+y}
\end{cases}.
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
The proof follows the argument of Lemma \ref{lem:transport}.
\end{proof}

\begin{Prop}[Transport relations]\label{prop:duality_transport}
For indices $\bk,\bl$, we have
\begin{align*}
Z_{u,v}(\bk_{\to};\bl|x,y)&=Z_{u,v}(\bk;\bl_{\up}|x,y),\qquad \bl\neq\varnothing\\
Z_{u,v}(\bk_{\up};\bl|x,y)&=Z_{u,v}(\bk;\bl_{\to}|x,y),\qquad \bk\neq\varnothing.
\end{align*}
\end{Prop}

\begin{proof}
For $0\preceq^+n\in\ZZ_{x,y}^+, 0\prec^+ m\in\ZZ_{y,x}^+$, we have
\begin{align*}
\sum_{\substack{n\triangleleft^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}E^{++}(j,m)-\sum_{\substack{0\prec^- j\\j\in\ZZ_{x,y}^-}}\frac{\epsilon_1^-(j)}{j+v}E^{-+}(j,m)&=\begin{cases}
\frac 1{m+v}E^{++}(n,m),&m\in\ZZ\\
-\frac 1{m+v}E^{++}(n,m),&m\in\ZZ_y\\
0,&m\in\ZZ_{-x}\sqcup\ZZ_{x+y}
\end{cases}.
\end{align*}
For $0\prec^-n\in\ZZ_{x,y}^-,0\prec^+m\in\ZZ_{y,x}^+$, we have
\begin{align*}
-\sum_{\substack{0\prec^- j\triangleleft^- n\\j\in\ZZ_{x,y}^-}}\frac{\epsilon_1^-(j)}{j+v}E^{-+}(j,m)&=\begin{cases}
\frac 1{m+v}E^{-+}(n,m),&m\in\ZZ\\
-\frac 1{m+v}E^{-+}(n,m),&m\in\ZZ_y\\
0,&m\in\ZZ_{-x}\sqcup\ZZ_{x+y}
\end{cases}.
\end{align*}
For $0\preceq^+n\in\ZZ_{x,y}^+,0\prec^-m\in\ZZ_{y,x}^-$, we have
\begin{align*}
\sum_{\substack{n\triangleleft^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}E^{+-}(j,m)&=\begin{cases}
\frac 1{m+u}E^{+-}(n,m),&m\in\ZZ_x\\
-\frac 1{m+u}E^{+-}(n,m),&m\in\ZZ_{x+y}\\
0,&m\in\ZZ\sqcup\ZZ_{2x+y}
\end{cases}.
\end{align*}
These identities follow from Lemma \ref{lem:duality_transport} and give the assertion.
\end{proof}

\begin{Lem}\label{lem:tilde_sum}
As an identity of formal power series in $u,v$, we have
\begin{align*}
\sum_{0\leq n,m}\widetilde{\xi}(X^nY^m|x,y)u^nv^m&=\Gamma_{u,v,x,y}^{-1}.
\end{align*}
\end{Lem}

\begin{proof}
By definition,
\begin{align*}
\sum_{0\leq n,m}\widetilde{\xi}(X^nY^m|x,y)u^nv^m&=\left(\sum_{0\leq n,m}\xi^+(X^nY^m|x,y)u^nv^m\right)\sum_{0\leq n}\xi^-(Y^n|x,y)(-v)^n\\
&=\sum_{0\leq m}\xi^+(\{1\}^m|x,y;u)v^m\sum_{0\leq n}\widetilde{\xi}^-(Y^n|x,y;v)(-v)^n.
\end{align*}
The argument of Lemma \ref{lem:local_sum} gives
\begin{align*}
\sum_{0\leq m}\xi^+(\{1\}^m|x,y;u)v^m&=\lim_{N\to\infty}\frac{\prod_{\substack{0\prec^+ n\prec^+N\\n\in\ZZ}}\left(1+\frac{v}{n+u}\right)\prod_{\substack{0\prec^+m\prec^+N\\m\in\ZZ_{-y}}}\left(1-\frac{v}{m+u}\right)}{\prod_{\substack{0\prec^+n\prec^+N\\n\in\ZZ_x}}\left(1-\frac{v}{n+u}\right)\prod_{\substack{0\prec^+m\prec^+N\\m\in\ZZ_{x+y}}}\left(1+\frac{v}{m+u}\right)}\\
&=\frac{\Gamma(1+u)\Gamma(x+u-v)\Gamma(1-y+u)\Gamma(x+y+u+v)}{\Gamma(1+u+v)\Gamma(x+u)\Gamma(1-y+u-v)\Gamma(x+y+u)}\\
\sum_{0\leq n}\widetilde{\xi}^-(Y^n|x,y;v)(-v)^n&=\lim_{N\to\infty}\frac{\prod_{\substack{0\prec^- n\prec^- N\\n\in\ZZ_{x+y}}}\left(1-\frac{v}{n+v}\right)\prod_{\substack{0\prec^- m\prec^- N\\m\in\ZZ_{x+2y}}}\left(1+\frac{v}{m+v}\right)}{\prod_{\substack{0\prec^- n\prec^- N\\n\in\ZZ_y}}\left(1+\frac{v}{n+v}\right)\prod_{\substack{0\prec^- m\prec^- N\\m\in\ZZ}}\left(1-\frac{v}{m+v}\right)}\\
&=\frac{\Gamma(x+y+v)\Gamma(y+2v)\Gamma(x+2y-1+v)}{\Gamma(x+y)\Gamma(y+v)\Gamma(x+2y-1+2v)\Gamma(1+v)}.
\end{align*}
Substitution yields the desired identity.
\end{proof}

\begin{Prop}[Boundary conditions]\label{prop:duality_boundary}
\rightskip=0pt plus 1em
Let $\bk=(k_1,\dots,k_r)$ be an admissible index and $w=YX^{k_1-1}\cdots YX^{k_r-1}$ the corresponding word. Then
\begin{align*}
Z_{u,v}(\bk;\varnothing|x,y)&=\Gamma_{u,v,x,y}\sum_{0\leq n,m}\widetilde{\xi}(X^nwY^m|x,y)u^nv^m\\
Z_{u,v}(\varnothing;\bk|x,y)&=\Gamma_{v,u,y,x}\sum_{0\leq n,m}\widetilde{\xi}(X^mwY^n|y,x)u^nv^m.
\end{align*}
\end{Prop}
\begin{proof}
By symmetry of the connected sum, it suffices to prove the first identity. By definition,
\begin{align*}
Z_{u,v}(\bk;\varnothing|x,y)
&=\sum_{\substack{0=n_0\triangleleft^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)E^{++}(n_r,0)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0=n_0\triangleleft^+n_1\triangleleft^+\cdots \triangleleft^+ n_a\\0\prec^-n_r\triangleleft^-\cdots\triangleleft^- n_{a+1}\\n_1,\dots,n_a\in\ZZ_{x,y}^+\\n_{a+1},\dots,n_r\in\ZZ_{x,y}^-}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=a+1}^r\frac{-\epsilon_{k_i}^-(n_i)}{(n_i+v)^{k_i}}\right)E^{-+}(n_r,0).
\end{align*}
For $n\in\ZZ$, we have
\begin{align*}
E^{++}(n,0)&=E^{++}(n+x,0)=\frac{(1+u,x+u-v,1-y+u,x+y+u+v)_n}{(1+u+v,x+u,1-y+u-v,x+y+u)_n}\\
E^{-+}(n+y,0)&=E^{-+}(n+x+y,0)=\Gamma_{u,v,x,y}\frac{(1+v,x+y)_n(x+2y-1+2v,y+v)_{n+1}}{n!(x+y+v)_n(x+2y-1+v,y+2v)_{n+1}}.
\end{align*}
Expanding the rising factorials therefore gives
\begin{align*}
&\sum_{\substack{0=n_0\triangleleft^+n_1\triangleleft^+\cdots\triangleleft^+ n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)E^{++}(n_r,0)\\
&=\frac{\Gamma(1+u+v)\Gamma(x+u)\Gamma(1-y+u-v)\Gamma(x+y+u)}{\Gamma(1+u)\Gamma(x+u-v)\Gamma(1-y+u)\Gamma(x+y+u+v)}\sum_{0\leq n,m}u^nv^m\xi^+(X^nwY^m|x,y)\\
&=\Gamma_{u,v,x,y}\sum_{0\leq n,m}\xi^+(X^nwY^m|x,y)u^nv^m\sum_{0\leq j}(-v)^j\xi^-(Y^j|x,y),
\end{align*}
where the last equality follows from Lemma \ref{lem:tilde_sum}. We also have
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\sum_{a=0}^{r-1}\sum_{\substack{0=n_0\triangleleft^+n_1\triangleleft^+\cdots \triangleleft^+ n_a\\0\prec^-n_r\triangleleft^-\cdots\triangleleft^- n_{a+1}\\n_1,\dots,n_a\in\ZZ_{x,y}^+\\n_{a+1},\dots,n_r\in\ZZ_{x,y}^-}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=a+1}^r\frac{-\epsilon_{k_i}^-(n_i)}{(n_i+v)^{k_i}}\right)E^{-+}(n_r,0)\\
&=\Gamma_{u,v,x,y}\sum_{0\leq n,m}u^nv^m\sum_{a=0}^{r-1}(-1)^{r-a+m}\xi^+(X^nYX^{k_1-1}\cdots YX^{k_a-1}|x,y)\xi^-(Y^{m+1}X^{k_r-1}\cdots YX^{k_{a+1}-1}|x,y).
\end{align*}
\endgroup
It follows that
\begin{align*}
Z_{u,v}(\bk;\varnothing|x,y)&=\Gamma_{u,v,x,y}\sum_{0\leq n,m}\widetilde{\xi}(X^nwY^m|x,y)u^nv^m.
\end{align*}
\end{proof}

Now consider
\begin{align*}
\frac{\Gamma_{u,v,x,y}}{\Gamma_{0,v,x,y}}&=\frac{\Gamma(1+u+v)\Gamma(x+u)\Gamma(x-v)\Gamma(1-y)\Gamma(1-y+u-v)\Gamma(x+y+u)\Gamma(x+y+v)}{\Gamma(1+u)\Gamma(1+v)\Gamma(x)\Gamma(x+u-v)\Gamma(1-y+u)\Gamma(1-y-v)\Gamma(x+y)\Gamma(x+y+u+v)}\\
&=\frac{\Gamma(1+u+v)\Gamma(x+u)\Gamma(x-v)\Gamma(y-u)\Gamma(y+v)\Gamma(x+y+u)\Gamma(x+y+v)}{\Gamma(1+u)\Gamma(1+v)\Gamma(x)\Gamma(x+u-v)\Gamma(y)\Gamma(y-u+v)\Gamma(x+y)\Gamma(x+y+u+v)}\\
&\qquad\cdot \frac{\sin\pi(y-u)\sin\pi(y+v)}{\sin\pi y\sin\pi(y-u+v)}.
\end{align*}
The gamma factor in the last expression is invariant under $(u,v,x,y)\mapsto (v,u,y,x)$. For the word $w=YX^{k_1-1}\cdots YX^{k_r-1}$ corresponding to an admissible index $\bk=(k_1,\dots,k_r)$, we therefore impose
\begin{align*}
&\sum_{0\leq n,m}\xi^{\sh}(X^nwY^m|x,y)u^nv^m\\
&\coloneqq \frac{\sin\pi(y-u)\sin\pi(y+v)}{\sin\pi y\sin\pi(y-u+v)}\Gamma_{0,v,x,y}\sum_{0\leq n,m}\widetilde{\xi}(X^nwY^m|x,y)u^nv^m\\
&=\frac{\sin\pi(y-u)\sin\pi(y+v)}{\sin\pi y\sin\pi(y-u+v)}\left(\sum_{0\leq n,m}\widetilde{\xi}(X^nwY^m|x,y)u^nv^m\right)\left(\sum_{0\leq n}\widetilde{\xi}(Y^n|x,y)v^n\right)^{-1},
\end{align*}
thereby defining $\xi^{\sh}$ on arbitrary words. Let $\tau$ be the anti-automorphism defined in Section \ref{subsec:bailey}. We have the following result.

\begin{Thm}[Duality]\label{thm:reg_duality}
For $w\in \mathfrak{H}$, we have
\[
\xi^{\sh}(w|x,y)=\xi^{\sh}(\tau(w)|y,x).
\]
\end{Thm}

\begin{proof}
For an admissible index $\bk=(k_1,\dots,k_r)$, applying Proposition \ref{prop:duality_transport} a total of $\wt(\bk)$ times gives
\begin{align*}
Z_{u,v}(\bk;\varnothing|x,y)&=Z_{u,v}(\varnothing;\bk^\dagger|x,y).
\end{align*}
Applying Proposition \ref{prop:duality_boundary} with $w=YX^{k_1-1}\cdots YX^{k_r-1}$ gives
\begin{align*}
\sum_{0\leq n,m}\xi^{\sh}(X^nwY^m|x,y)u^nv^m&=\sum_{0\leq n,m}\xi^{\sh}(X^m\tau(w)Y^n|y,x)u^nv^m=\sum_{0\leq n,m}\xi^{\sh}(\tau(X^nwY^m)|y,x)u^nv^m.
\end{align*}
Comparing the coefficients of $u^nv^m$ proves the assertion.
\end{proof}

In the one-variable case, for an index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $n$, put
\begin{align*}
\xi(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x)&\coloneqq [s^n]\xi(\bk|x;s)\\
\lambda^+(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x)&\coloneqq [s^n]\lambda^+(\bk|x;s)\\
\chi^+(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x)&\coloneqq [s^n]\chi^+(\bk|x;s).
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
\widetilde{\lambda}^-(\bk|x;s)&\coloneqq \zeta^{\star}((z_{k_1,x}-\delta_{k_1,1}z_1)\cdots(z_{k_r,x}-\delta_{k_r,1}z_1);s)\\
\widetilde{\chi}^-(\bk|x;s)&\coloneqq \zeta(S_0((z_{k_1,x}-\delta_{k_1,1}z_1)\cdots(z_{k_r,x}-\delta_{k_r,1}z_1));s).
\end{align*}
For a nonnegative integer $n$ and an index $\bk=(k_1,\dots,k_r)$ that is empty or satisfies $k_1\geq 2$, define
\begin{align*}
\lambda^-(\{1\}^n,\bk|x)&\coloneqq [s^n]\sum_{0\leq j}s^j\widetilde{\lambda}^-(\{1\}^j,\bk|x;-s)\\
\chi^-(\{1\}^n,\bk|x)&\coloneqq [s^n]\sum_{0\leq j}s^j\widetilde{\chi}^-(\{1\}^j,\bk|x;-s).
\end{align*}
Identifying indices with words defines these functions on $\QQ\oplus Y\mathfrak{H}$. Using them, set
\begin{align*}
&\widetilde{\lambda}(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x)\coloneqq \sum_{i=0}^r(-1)^{r-i}\lambda^+(X^nYX^{k_1-1}\cdots YX^{k_i-1}|x)\lambda^-(YX^{k_r-1}\cdots YX^{k_{i+1}-1}|x)\\
&\widetilde{\chi}(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x)\\
&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^+(X^nYX^{k_1-1}\cdots YX^{k_i-1}|x)\chi^-(YX^{k_r-1}\cdots YX^{k_{i+1}-1}|x).
\end{align*}
For $w\in \QQ\oplus \mathfrak{H}X$, put
\begin{align*}
\sum_{0\leq n}\xi^{\sh}(wY^n|x)t^n&\coloneqq \left(\sum_{0\leq n}\xi(wY^n|x)t^n\right)\left(\sum_{0\leq n}\xi(Y^n|x)t^n\right)^{-1}\\
\sum_{0\leq n}\chi^{\sh}(wY^n|x)t^n&\coloneqq \left(\sum_{0\leq n}\widetilde{\chi}(wY^n|x)t^n\right)\left(\sum_{0\leq n}\widetilde{\chi}(Y^n|x)t^n\right)^{-1}.
\end{align*}
For $w\in \QQ\oplus Y\mathfrak{H}X$, put
\begin{align*}
&\sum_{0\leq n,m}\lambda^{\sh}(X^nwY^m|x)u^nv^m\\
&\coloneqq \frac{\sin\pi(x-u)\sin\pi(x+v)}{\sin\pi x\sin\pi(x-u+v)}\left(\sum_{0\leq n,m}\widetilde{\lambda}(X^nwY^m|x)u^nv^m\right)\left(\sum_{0\leq n}\widetilde{\lambda}(Y^n|x)v^n\right)^{-1}.
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $n$, put
\[
\zeta(X^nYX^{k_1-1}\cdots YX^{k_r-1})\coloneqq [s^n]\zeta(\bk;s),
\]
and, for $w\in\QQ\oplus\mathfrak{H}X$, set
\[
\sum_{0\leq n}\zeta^{\sh}(wY^n)t^n\coloneqq \left(\sum_{0\leq n}\zeta(wY^n)t^n\right)\left(\sum_{0\leq n}\zeta(Y^n)t^n\right)^{-1}.
\]
This gives the usual shuffle regularization of multiple zeta values \cite{ikz}.

\begin{Prop}\label{prop:sh_limit}
For $w\in\mathfrak{H}$, we have
\begin{align*}
\lim_{y\to i\infty}\xi^{\sh}(w|x,y)&=\xi^{\sh}(w|x)\\
\lim_{y\to i\infty}\xi^{\sh}(w|y,x)&=\lambda^{\sh}(w|x)\\
\lim_{y\to i\infty}\xi^{\sh}(w|x-y,y)&=\chi^{\sh}(w|x)\\
\lim_{x\to i\infty}\xi^{\sh}(w|x)=\lim_{x\to i\infty}\lambda^{\sh}(w|x)&=\lim_{x\to i\infty}\chi^{\sh}(w|x)=\zeta^{\sh}(w).
\end{align*}
\end{Prop}

\begin{proof}
For the second identity, the definitions give the termwise identities
\begin{align*}
\lim_{y\to i\infty}\xi^+(w|y,x)&=\lambda^+(w|x),\qquad w\in\mathfrak{H}\\
\lim_{y\to i\infty}\xi^-(w|y,x)&=\lambda^-(w|x),\qquad w\in \QQ\oplus Y\mathfrak{H}.
\end{align*}
Hence
\[
\lim_{y\to i\infty}\widetilde{\xi}(w|y,x)=\widetilde{\lambda}(w|x),
\]
and
\begin{align*}
&\sum_{0\leq n,m}\xi^{\sh}(X^nwY^m|x,y)u^nv^m\\
&=\frac{\sin\pi(y-u)\sin\pi(y+v)}{\sin\pi y\sin\pi(y-u+v)}\left(\sum_{0\leq n,m}\widetilde{\xi}(X^nwY^m|x,y)u^nv^m\right)\left(\sum_{0\leq n}\widetilde{\xi}(Y^n|x,y)v^n\right)^{-1}.
\end{align*}
Interchanging $x,y$ and taking $y\to i\infty$ gives the second identity. The third follows similarly from
\begin{align*}
\lim_{y\to i\infty}\xi^+(w|x-y,y)&=\chi^+(w|x),\qquad w\in\mathfrak{H}\\
\lim_{y\to i\infty}\xi^-(w|x-y,y)&=(-1)^{\wt(\bk)-\dep(\bk)}\chi^-(w|x),\qquad w=YX^{k_1-1}\cdots YX^{k_r-1}.
\end{align*}
For the first identity, the second identity and the duality of Theorem \ref{thm:reg_duality} imply that the limit exists. The regularized limit therefore agrees with the ordinary limit, and
\begin{align*}
&\lim_{y\to i\infty}\left(\sum_{0\leq n,m}\widetilde{\xi}(X^nwY^m|x,y)u^nv^m\right)\left(\sum_{0\leq n}\widetilde{\xi}(Y^n|x,y)v^n\right)^{-1}\\
&=\left(\sum_{0\leq n,m}\xi(X^nwY^m|x)u^nv^m\right)\left(\sum_{0\leq n}\xi(Y^n|x)v^n\right)^{-1},
\end{align*}
as required. The proof of the last identity is similar.
\end{proof}

Combining this with Theorem \ref{thm:reg_duality} gives the following result.

\begin{Cor}\label{cor:reg_duality}
For $w\in\mathfrak{H}$, we have
\begin{align*}
\xi^{\sh}(w|x)&=\lambda^{\sh}(\tau(w)|x),\quad \chi^{\sh}(w|x)=\chi^{\sh}(\tau(w)|x).
\end{align*}
\end{Cor}

We need the following lemma to prove Theorem \ref{thm:fin_kawashima}.
\begin{Lem}\label{lem:fin_kawashima}
Suppose that $0<x<1$. For every nonempty index $\bk$ admissible at both ends, we have the following asymptotic expansion as $t\to i\infty$:
\[
\xi(\overleftarrow{\bk}|x;t)=\sum_{1\leq n}\frac{\lambda_n^+(({}_{\down}\bk_{\down})^{\vee}|x)}{n^2}\frac{n!(1-x)_n}{(1+t,1-x-t)_n}+O(e^{\frac12\pi it}).
\]
\end{Lem}

\begin{proof}
Let $\bk$ be a nonempty index admissible at both ends and write $(l_1,\dots,l_s)=(({}_{\down}\bk_{\down})^{\vee})$. The first identity in Corollary \ref{cor:reg_duality} gives
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\xi(\overleftarrow{\bk}|x;t)
&=\sum_{0\leq n}\xi^{\sh}(X^n\overleftarrow{\bk}|x)t^n\\
&=\sum_{0\leq n}\lambda^{\sh}(\overleftarrow{\bk}^{\dagger},\{1\}^n|x)t^n\\
&=\sum_{0\leq n}\lambda^{\sh}(({}_{\down}\bk_{\down})^{\vee},2,\{1\}^n|x)t^n\\
&=\frac{\sum_{0\leq n}\widetilde{\lambda}(({}_{\down}\bk_{\down})^{\vee},2,\{1\}^n|x)t^n}{\sum_{0\leq n}\widetilde{\lambda}(\{1\}^n|x)t^n}\\
&=\frac{\sum_{0\leq n}\lambda^+(({}_{\down}\bk_{\down})^{\vee},2,\{1\}^n|x)t^n}{\sum_{0\leq n}\lambda^+(\{1\}^n|x)t^n}\\
&\qquad+\frac{\sum_{i=0}^{s}(-1)^{s-i+1}\lambda^+(l_1,\dots,l_i|x)\sum_{0\leq n}\lambda^-(\{1\}^n,2,l_s,\dots,l_{i+1}|x)(-t)^n}{\sum_{0\leq n}\widetilde{\lambda}(\{1\}^n|x)t^n}.
\end{align*}
\endgroup
By the argument of Lemma \ref{lem:local_sum}, the first term can be written as
\begin{align*}
\frac{\sum_{0\leq n}\lambda^+(({}_{\down}\bk_{\down})^{\vee},2,\{1\}^n|x)t^n}{\sum_{0\leq n}\lambda^+(\{1\}^n|x)t^n}=\sum_{1\leq m}\frac{\lambda_m^+(({}_{\down}\bk_{\down})^{\vee}|x)}{m^2}\frac{m!(1-x)_m}{(1+t,1-x-t)_m}.
\end{align*}
Similarly, for the second term, write $\bh=(h_1,\dots,h_d)$. Then
\begingroup
\thinmuskip=2mu\medmuskip=2.5mu\thickmuskip=3.5mu
\begin{align*}
&\frac{\sum_{0\leq n}\lambda^-(\{1\}^n,2,\bh|x)(-t)^n}{\sum_{0\leq n}\widetilde{\lambda}(\{1\}^n|x)t^n}\\
&=\frac{\Gamma(1+t)\Gamma(1-x-t)\Gamma(x+t)\Gamma(1+t)}{\Gamma(1-x)\Gamma(x+2t)}\sum_{0\leq m}\frac{(1+t)_m(x+t)_{m+1}}{m!(x+2t)_{m+1}}\frac 1{(m+x+t)^2}\sum_{m+x\preceq m_1\trianglelefteq\cdots\trianglelefteq m_d}\prod_{i=1}^d\frac{\epsilon_{h_i}^{\lambda,-}(m_i)}{(m_i+t)^{h_i}}.
\end{align*}
\endgroup
As $t\to i\infty$, we have
\[
\frac{\Gamma(1+t)\Gamma(1-x-t)\Gamma(x+t)\Gamma(1+t)}{\Gamma(1-x)\Gamma(x+2t)}=O(t^{\frac 32-x}e^{\pi it}).
\]
Setting $t=iR$, we have the crude estimate, as $R\to\infty$,
\[
\left|\frac{(1+t)_m(x+t)_{m+1}}{m!(x+2t)_{m+1}}\right|\leq \prod_{j=1}^m\left(1+\frac{R^2}{j^2}\right)^{\frac 12}\leq \left(\frac{\sinh\pi R}{\pi R}\right)^{\frac 12}.
\]
To estimate the remaining factor depending on $m$, observe that as $t\to i\infty$ the quantity
\[
\left|\sum_{m+x\preceq m_1\trianglelefteq\cdots\trianglelefteq m_d}\prod_{i=1}^d\frac{\epsilon_{h_i}^{\lambda,-}(m_i)}{(m_i+t)^{h_i}}\right|
\]
is bounded uniformly in $m$. This gives the estimate
\[
\left|\sum_{0\leq m}\frac 1{(m+x+t)^2}\sum_{m+x\preceq m_1\trianglelefteq\cdots\trianglelefteq m_d}\prod_{i=1}^d\frac{\epsilon_{h_i}^{\lambda,-}(m_i)}{(m_i+t)^{h_i}}\right|=O\left(\frac 1t\right).
\]
Thus
\[
\frac{\sum_{0\leq n}\lambda^-(\{1\}^n,2,\bh|x)(-t)^n}{\sum_{0\leq n}\widetilde{\lambda}(\{1\}^n|x)t^n}=O(e^{\frac 12\pi it}),
\]
as required.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:fin_kawashima}]
Let $p$ be a prime and suppose that $0<x<1$. For nonempty indices $\bk,\bl$ admissible at both ends, the harmonic relation gives
\[
\xi(\overleftarrow{\bk}|x;t)\xi(\overleftarrow{\bl}|x;t)=\xi(\overleftarrow{\bk*\bl}|x;t).
\]
Set $T=t(t+x)$ and use Lemma \ref{lem:fin_kawashima} to compare the asymptotic expansions of the two sides as $t\to i\infty$. Since
\[
\frac{n!(1-x)_n}{(1+t,1-x-t)_n}=\prod_{j=1}^n\frac{j(j-x)}{j(j-x)-T}=O(T^{-n}),
\]
we obtain the following identity of formal power series in $T^{-1}$:
\begin{align*}
&\left(\sum_{1\leq n}\frac{\lambda_n^+(({}_{\down}\bk_{\down})^{\vee}|x)}{n^2}\prod_{j=1}^n\frac{j(j-x)}{j(j-x)-T}\right)\sum_{1\leq n}\frac{\lambda_n^+(({}_{\down}\bl_{\down})^{\vee}|x)}{n^2}\prod_{j=1}^n\frac{j(j-x)}{j(j-x)-T}\\
&=\sum_{1\leq n}\frac{\lambda_n^+(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)}{n^2}\prod_{j=1}^n\frac{j(j-x)}{j(j-x)-T}.
\end{align*}
Equating the coefficients of $T^{-j},j\geq 0$ gives an identity of rational functions in $x$, so from now on we treat $x$ as an indeterminate. For every index $\bk$ and $1\leq n\leq p$, the quantity $\lambda_n^+(\bk|x)$ is $p$-adically integral, and
\[
\prod_{j=1}^n\frac{j(j-x)}{j(j-x)-T}=(-1)^nn!(1-x)_nT^{-n}+O(T^{-n-1}).
\]
Moreover, for $1\leq n<p$, the coefficients of
\[
\frac{\lambda_n^+(({}_{\down}\bk_{\down})^{\vee}|x)}{n^2}\prod_{j=1}^n\frac{j(j-x)}{j(j-x)-T}
\]
are $p$-adically integral. Hence the coefficient of $T^{-p}$ on the left-hand side of the preceding power series identity is $p$-adically integral, while the coefficient of $T^{-p}$ on the right-hand side lies in
\[
(-1)^p\frac{p!(1-x)_p}{p^2}\lambda_p^+(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)+\ZZ_p(x),
\]
where we write
\[
\ZZ_p(x)\coloneqq \left\{\frac fg;f,g\in\ZZ[x],g\not\equiv 0\pmod p\right\}.
\]
Since
\begin{align*}
(p-1)!(1-x)_p\not\equiv 0\pmod p,
\end{align*}
multiplying both sides by $p$ and reducing $\mathrm{mod}\,p$ gives
\[
\lambda_p^+(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)\equiv 0\pmod p,
\]
as required.
\end{proof}

\subsection{A Kaneko--Xu--Yamamoto-type identity}\label{subsec:reg_kxy}

We extend the Kaneko--Xu--Yamamoto-type identity of Theorem \ref{thm:kxy} to arbitrary words. To this end we generalize the connectors and the connected sum of Section \ref{subsec:kxy}. For the connectors below, put
\[
\Lambda_{u,v}\coloneqq \frac{\Gamma(1+v)\Gamma(x+v)\Gamma(y-u+v)\Gamma(x+y+u+v)}{\Gamma(1-u+v)\Gamma(x+u+v)\Gamma(y+v)\Gamma(x+y+v)}.
\]
For $n\in\ZZ_{x,y}^+,m\in\ZZ_{x,y}^{\calK}$, define the connector $C_{u,v}^+(n,m)$ by the following formulas for integers $n,m$:
\begin{align*}
C_{u,v}^+(n,m)&=\Lambda_{u,v}\frac{(x+u,1-y+u)_n}{(1+u)_{n-1}(x+y+u)_n}\frac{(y+v-u)_{m-n}}{(1+v-u)_{m-n}}\\
&\qquad\cdot\frac{(x+y+u+v)_{n+m}}{(x+u+v)_{n+m}}\frac{(1+v,x+v)_m}{(y+v,x+y+v)_m}\\
C_{u,v}^+(n,m+x)&=C_{u,v}^+(n,m+y)=\frac{m+x+v}{n+m+x+u+v}C_{u,v}^+(n,m)\\
C_{u,v}^+(n,m+x+y)&=\frac{(m+x+v)(m-n+y-u+v)}{(m+y+v)(n+m+x+u+v)}C_{u,v}^+(n,m)\\
C_{u,v}^+(n+x,m)&=-\frac{(n+x+u)(m-n-u+v)}{(n+u)(n+m+x+u+v)}C_{u,v}^+(n,m)\\
C_{u,v}^+(n+x,m+x)&=C_{u,v}^+(n+x,m+y)=-\frac{(n+x+u)(m+x+v)}{(n+u)(n+m+x+u+v)}C_{u,v}^+(n,m)\\
C_{u,v}^+(n+x,m+x+y)&=-\frac{(n+x+u)(m+x+v)(n+m+x+y+u+v)}{(n+u)(m+y+v)(n+m+x+u+v)}C_{u,v}^+(n,m)\\
C_{u,v}^+(n+1-y,m)
&=C_{u,v}^+(n+x+y,m)\\
&=\frac{(n+x+u)(n+1-y+u)(m-n-u+v)}{(n+u)(n+m+x+u+v)(m-n+y-u+v-1)}C_{u,v}^+(n,m)\\
C_{u,v}^+(n+1-y,m+x+y)
&=C_{u,v}^+(n+x+y,m+x+y)\\
&=-\frac{(n+x+u)(n+1-y+u)}{(n+u)(m+y+v)}\\
&\qquad\cdot\frac{(m+x+v)(n+m+x+y+u+v)}{(n+m+x+u+v)(n+m+x+u+v+1)}C_{u,v}^+(n,m)\\
C_{u,v}^+(n+1-y,m+x)
&=C_{u,v}^+(n+1-y,m+y)=C_{u,v}^+(n+x+y,m+x)\\
&=C_{u,v}^+(n+x+y,m+y)=0.
\end{align*}
Also, set
\begin{align*}
\Gamma_{u,v}&\coloneqq \frac{\Gamma(1+u)\Gamma(1+v)\Gamma(x+u+v)\Gamma(y)\Gamma(1-y+u-v)\Gamma(x+y+u)\Gamma(x+y+v)\Gamma(x+2y+2v-1)}{\Gamma(u-v)\Gamma(x+u)\Gamma(y+v)\Gamma(1-y+u)\Gamma(x+y+u+v)\Gamma(x+y+2v)\Gamma(x+2y+v-1)}.
\end{align*}
For $n\in\ZZ_{x,y}^-,m\in\ZZ_{x,y}^{\calK}$, define the connector $C_{u,v}^-(n,m)$ by the following formulas for integers $n,m$:

\begin{align*}
&C^-_{u,v}(n,m)=\Lambda_{u,v}\Gamma_{u,v}\frac{(1+v,x+y+v)_n}{(y+v,x+2y+v-1)_n}\frac{(y)_{n-m}}{(n-m)!}\frac{(x+2y+2v-1)_{n+m}}{(x+y+2v)_{n+m}}\frac{(1+v,x+v)_m}{(y+v,x+y+v)_m}\\
&C^-_{u,v}(n,m+x)=C^-_{u,v}(n,m+y)=0\\
&C^-_{u,v}(n,m+x+y)=-\frac{(n-m)(m+x+v)(n+m+x+2y+2v-1)}{(m+y+v)(n-m+y-1)(n+m+x+y+2v)}C^-_{u,v}(n,m)\\
&C^-_{u,v}(n+y,m)=\frac{n+m+x+2y+2v-1}{n+x+2y+v-1}C^-_{u,v}(n,m)\\
&C^-_{u,v}(n+y,m+x)=C^-_{u,v}(n+y,m+y)=\frac{(m+x+v)(n+m+x+2y+2v-1)}{(n+x+2y+v-1)(n+m+x+y+2v)}C^-_{u,v}(n,m)\\
&C^-_{u,v}(n+y,m+x+y)=-\frac{(n-m)(m+x+v)(n+m+x+2y+2v-1)}{(m+y+v)(n+x+2y+v-1)(n+m+x+y+2v)}C^-_{u,v}(n,m)\\
&C^-_{u,v}(n+x+y,m)=\frac{n-m+1}{n+v+1}C^-_{u,v}(n+1,m)\\
&C^-_{u,v}(n+x+y,m+x)=C^-_{u,v}(n+x+y,m+y)=-\frac{(n-m+1)(m+x+v)}{(n+v+1)(n-m+y)}C^-_{u,v}(n+1,m)\\
&C^-_{u,v}(n+x+y,m+x+y)=-\frac{(n-m+1)(m+x+v)(n+m+x+2y+2v)}{(n+v+1)(n-m+y)(m+y+v)}C^-_{u,v}(n+1,m).
\end{align*}
For $m\in\ZZ_{x,y}^\calK$, set $C_{u,v}^-(n+x+2y,m)\coloneqq C_{u,v}^-(n+1,m)$.

For nonempty indices $\bk=(k_1,\dots,k_r),\bl=(l_1,\dots,l_s)$, define the connected sum by
\begingroup
\thinmuskip=2mu\medmuskip=2.5mu\thickmuskip=3.5mu
\begin{align*}
&Z^{\star}_{u,v}(\bk;\bl|x,y)\\
&\coloneqq \sum_{b=0}^s\sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+\\0\prec_{\calK} m_1\trianglelefteq_{\calK}^- \cdots\trianglelefteq_{\calK}^- m_b\\0\prec_{\calK} m_s\trianglelefteq_{\calK}^+\cdots\trianglelefteq_{\calK}^+ m_{b+1}\\m_1,\dots,m_s\in\ZZ_{x,y}^{\calK}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=1}^b\frac{-\epsilon_{l_i}^{\calK}(m_i)}{(m_i+v)^{l_i}}\right)\left(\prod_{i=b+1}^s\frac{\epsilon_{l_i}^{\calK}(m_i)}{(m_i+u)^{l_i}}\right)C^+_{u,u+(v-u)\delta_{b,s}}(n_r,m_s)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_a\\0\prec^- n_r\trianglelefteq^-\cdots\trianglelefteq^- n_{a+1}\\n_1,\dots,n_a\in\ZZ_{x,y}^+, n_{a+1},\dots,n_r\in\ZZ_{x,y}^-\\0\prec_{\calK} m_1\trianglelefteq_{\calK}^- \cdots\trianglelefteq_{\calK}^- m_s\\m_1,\dots,m_s\in\ZZ_{x,y}^{\calK}}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=a+1}^r\frac{-\epsilon_{k_i}^-(n_i)}{(n_i+v)^{k_i}}\right)\left(\prod_{i=1}^s\frac{-\epsilon_{l_i}^{\calK}(m_i)}{(m_i+v)^{l_i}}\right)C^-_{u,v}(n_r,m_s).
\end{align*}
\endgroup
The arguments from the following lemma through the transport relations are the same as in Section \ref{subsec:kxy}, so we omit the proofs.

\begin{Lem}\label{lem:reg_transport}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every $0\preceq_{\calK} m\in\ZZ_{x,y}^{\calK}$, we have $C_{u,v}^+(\infty,m)=C_{u,v}^-(\infty,m)$. For every $n\in\ZZ_{x,y}^-$, we have $C_{u,v}^-(n,\infty)=0$, and for every $n\in\ZZ_{x,y}^+$ the value $C_{u,v}^+(n,\infty)$ is independent of $v$.
\item For $0\preceq^+ n\in\ZZ_{x,y}^+,0\preceq_{\calK} m\in\ZZ_{x,y}^\calK$, we have
\begin{align*}
\sum_{\substack{n\trianglelefteq^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}C_{u,v}^+(j,m)&=\begin{cases}
\frac 1{m+v}(C_{u,v}^+(n,m)-C_{u,v}^+(\infty,m)),&m\in\ZZ\\
-\frac 1{m+v}(C_{u,v}^+(n,m)-C_{u,v}^+(\infty,m)),& m\in\ZZ_{x+y}\\
0,&m\in\ZZ_{x}\sqcup\ZZ_y
\end{cases}.
\end{align*}

\item For $0\prec^- n\in\ZZ_{x,y}^-, 0\prec_{\calK} m\in\ZZ_{x,y}^{\calK}$, we have
\begin{align*}
-\sum_{\substack{0\prec^- j\trianglelefteq^- n\\j\in\ZZ_{x,y}^-}}\frac{\epsilon_1^-(j)}{j+v}C_{u,v}^-(j,m)&=
\begin{cases}
\frac 1{m+v}C_{u,v}^-(n,m)& m\in\ZZ\\
-\frac 1{m+v}C_{u,v}^-(n,m)& m\in\ZZ_{x+y}\\
0&m\in\ZZ_x\sqcup\ZZ_y
\end{cases}.
\end{align*}

\item For $0\prec^+n\in\ZZ_{x,y}^+$ and $0\preceq_{\calK}m\in\ZZ_{x,y}^{\calK}$, we have
\begin{align*}
-\sum_{\substack{m\trianglelefteq_{\calK}^- j\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j+v}C_{u,v}^+(n,j)&=\begin{cases}
\frac 1{n+u}(C_{u,v}^+(n,m)-C_{u,v}^+(n,\infty)),& n\in\ZZ\\
-\frac 1{n+u}(C_{u,v}^+(n,m)-C_{u,v}^+(n,\infty)),& n\in\ZZ_x\\
0,&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\end{align*}
\item For $0\prec^-n\in\ZZ_{x,y}^-$ and $0\preceq_{\calK}m\in\ZZ_{x,y}^{\calK}$, we have
\begin{align*}
-\sum_{\substack{m\trianglelefteq_{\calK}^- j\\j\in\ZZ_{x,y}^{\calK}}}\frac{\epsilon_1^{\calK}(j)}{j+v}C_{u,v}^-(n,j)&=\begin{cases}
\frac 1{n+v}C_{u,v}^-(n,m),& n\in\ZZ_y\\
-\frac 1{n+v}C_{u,v}^-(n,m),& n\in\ZZ_{x+y}\\
0,&n\in\ZZ\sqcup\ZZ_{x+2y}
\end{cases}.
\end{align*}
\end{enumerate}
\end{Lem}

\begin{Prop}[Transport relations]\label{prop:reg_transport}
For nonempty indices $\bk,\bl$, we have
\begin{align*}
Z^{\star}_{u,v}(\bk_{\to};\bl|x,y)&=Z^{\star}_{u,v}(\bk;\bl_{\up}|x,y)\\
Z^{\star}_{u,v}(\bk_{\up};\bl|x,y)&=Z^{\star}_{u,v}(\bk;\bl_{\to}|x,y).
\end{align*}
\end{Prop}

For an index $\bk\coloneqq (k_1,\dots,k_r)$, define
\begin{align*}
\xi_{\calK}^+(\bk|x,y;s)&\coloneqq \zeta^{\prec_{\calK}}(S_{x,x+y}(z_{k_1,x,y}^{\calK}\cdots z_{k_r,x,y}^{\calK});s)\\
\xi_{\calK}(\bk|x,y;u,v)&\coloneqq \sum_{i=0}^r(-1)^{r-i}\xi_{\calK}^+(k_1,\dots,k_i|x,y;u)\xi_{\calK}^-(k_r,\dots,k_{i+1}|x,y;v)\\
\xi_\calK^{\star}(\bk|x,y;u,v)&\coloneqq \sum_{\bl\preceq \bk}\xi_\calK(\bl|x,y;u,v).
\end{align*}

\begin{Prop}[Boundary conditions]\label{prop:reg_boundary}
For a nonempty index $\bk$, we have
\begin{align*}
Z^{\star}_{u,v}(\bk;1|x,y)&=\frac{\Gamma(x-v)\Gamma(x+v)\Gamma(x+2u)\Gamma(y-u)\Gamma(y+u)\Gamma(y+2v)\Gamma(x+y+u)^2\Gamma(x+y+v)^2}{\Gamma(x)\Gamma(x+u)^2\Gamma(y)\Gamma(y+v)^2\Gamma(x+y)^2\Gamma(x+y+2u)\Gamma(x+y+2v)}\\
&\qquad\cdot\frac{\Lambda_{u,u}\sin\pi(u-v)}{\pi}\xi^{\sh}\left(\frac 1{1-Xu}S(\bk)X\frac 1{1-(X+Y)v}\bigg|x,y\right)\\
Z^{\star}_{u,v}(1;\bk|x,y)&=-\Lambda_{u,u}\xi_{\calK}\left(\left(1+Yu\frac 1{1-(X+Y)u}\right)S(\overleftarrow{\bk})\bigg|x,y;u,v\right).
\end{align*}
\end{Prop}

\begin{proof}
We first prove the second identity. Put
\[
\eta_{\calK}(m)\coloneqq \begin{cases}
1,&m\in\ZZ\\
-1,&m\in\ZZ_{x+y}\\
0,&m\in\ZZ_x\sqcup\ZZ_y
\end{cases}.
\]
By Lemma \ref{lem:reg_transport},
\begin{align*}
\sum_{\substack{0\prec^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}C_{u,v}^+(j,m)-\sum_{\substack{0\prec^- j\\j\in\ZZ_{x,y}^-}}\frac{\epsilon_1^-(j)}{j+v}C_{u,v}^-(j,m)&=-\left(\frac 1u-\frac{\eta_\calK(m)}{m+v}\right)C_{u,v}^+(0,m)\\
\sum_{\substack{0\prec^+ j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}C_{u,u}^+(j,m)&=-\left(\frac 1u-\frac{\eta_\calK(m)}{m+u}\right)C_{u,u}^+(0,m).
\end{align*}
The explicit formula for the connector gives, for $m\in\ZZ_{x,y}^{\calK}$,
\begin{align*}
\frac 1uC_{u,v}^+(0,m)&=\Lambda_{u,v}f_{u,v}(m),
\end{align*}
where for integers $n\geq 0$ we set
\begin{align*}
f_{u,v}(n)&=\frac{(1+v,x+v,y+v-u,x+y+u+v)_n}{(1+v-u,x+u+v,y+v,x+y+v)_n}\\
f_{u,v}(n+x)&=f_{u,v}(n+y)=\frac{n+x+v}{n+x+u+v}f_{u,v}(n)\\
f_{u,v}(n+x+y)&=\frac{(n+x+v)(n+y-u+v)}{(n+x+u+v)(n+y+v)}f_{u,v}(n).
\end{align*}
Expanding the rising factorials as in Lemma \ref{lem:local_sum} gives, for $0\prec_{\calK}m\in\ZZ_{x,y}^{\calK}$,
\begin{align*}
f_{u,v}(m)&=\frac{1}{\Lambda_{u,v}}\sum_{0\leq j}u^j\sum_{\substack{m\trianglelefteq_\calK^-n_1\trianglelefteq_\calK^-\cdots\trianglelefteq_\calK^-n_j\\n_1,\dots,n_j\in\ZZ_{x,y}^{\calK}}}\prod_{i=1}^j\frac{-\epsilon_1^{\calK}(n_i)}{n_i+v}\\
&=\frac{\Lambda_{u,u}}{\Lambda_{u,v}}\left(\sum_{0\leq j}u^j\sum_{\substack{m\trianglelefteq_\calK^-n_1\trianglelefteq_\calK^-\cdots\trianglelefteq_\calK^-n_j\\n_1,\dots,n_j\in\ZZ_{x,y}^{\calK}}}\prod_{i=1}^j\frac{-\epsilon_1^{\calK}(n_i)}{n_i+v}\right)\sum_{0\leq j}u^j\sum_{\substack{0\prec_\calK n_1\trianglelefteq_\calK^+\cdots\trianglelefteq_\calK^+n_j\\n_1,\dots,n_j\in\ZZ_{x,y}^{\calK}}}\prod_{i=1}^j\frac{\epsilon_1^{\calK}(n_i)}{n_i+u}\\
f_{u,u}(m)&=\sum_{0\leq j}u^j\sum_{\substack{0\prec_{\calK}n_1\trianglelefteq_\calK^+\cdots\trianglelefteq_\calK^+ n_j\trianglelefteq_\calK^+ m\\n_1,\dots,n_j\in\ZZ_{x,y}^{\calK}}}\prod_{i=1}^j\frac{\epsilon_1^{\calK}(n_i)}{n_i+u}.
\end{align*}
Thus, for an index $\bk=(k_1,\dots,k_r)$, writing ${}_{\up}\bk\coloneqq (k_1+1,k_2,\dots,k_r)$, we obtain
\begin{align*}
&Z^{\star}_{u,v}(1;\bk|x,y)\\
&=-\Lambda_{u,v}\sum_{\substack{0\prec_\calK m_1\trianglelefteq_{\calK}^-\cdots\trianglelefteq_{\calK}^-m_r\\m_1,\dots,m_r\in\ZZ_{x,y}^{\calK}}}\left(\prod_{i=1}^r\frac{-\epsilon_{k_i}^{\calK}(m_i)}{(m_i+v)^{k_i}}\right)\left(1-\frac{u\eta_\calK(m_r)}{m_r+v}\right)f_{u,v}(m_r)\\
&\qquad-\Lambda_{u,u}\sum_{b=0}^{r-1}\sum_{\substack{0\prec_\calK m_1\trianglelefteq_{\calK}^-\cdots\trianglelefteq_{\calK}^-m_b\\0\prec_\calK m_r\trianglelefteq_\calK^+\cdots\trianglelefteq_\calK^+ m_{b+1}\\m_1,\dots,m_r\in\ZZ_{x,y}^{\calK}}}\left(\prod_{i=1}^b\frac{-\epsilon_{k_i}^{\calK}(m_i)}{(m_i+v)^{k_i}}\right)\left(\prod_{i=b+1}^r\frac{\epsilon_{k_i}^{\calK}(m_i)}{(m_i+u)^{k_i}}\right)\left(1-\frac{u\eta_\calK(m_r)}{m_r+u}\right)f_{u,u}(m_r)\\
&=-\Lambda_{u,u}\sum_{0\leq j}u^j\xi_{\calK}\left(S(\{1\}^j,\overleftarrow{\bk})\bigg|x,y;u,v\right)+\Lambda_{u,u}\sum_{0\leq j}u^{j+1}\xi_{\calK}\left(S(\{1\}^j,{}_{\up}(\overleftarrow{\bk}))\bigg|x,y;u,v\right)\\
&=-\Lambda_{u,u}\xi_{\calK}\left(Y\frac 1{1-(X+Y)u}(1-uX)Y^{-1}S(\overleftarrow{\bk})\bigg|x,y;u,v\right)\\
&=-\Lambda_{u,u}\xi_{\calK}\left(\left(1+Yu\frac 1{1-(X+Y)u}\right)S(\overleftarrow{\bk})\bigg|x,y;u,v\right),
\end{align*}
which proves the identity. Here, for $w\in Y\mathfrak{H}$, the notation $Y^{-1}w$ means that the initial $Y$ is removed. We now prove the first identity. By parts (iv), (v) of Lemma \ref{lem:reg_transport},
\begin{align*}
-\sum_{\substack{0\prec_\calK j\\j\in\ZZ_{x,y}^\calK}}\frac{\epsilon_1^\calK(j)}{j+v}C_{u,v}^+(n,j)+\sum_{\substack{0\prec_\calK j\\j\in\ZZ_{x,y}^\calK}}\frac{\epsilon_1^\calK(j)}{j+u}C_{u,u}^+(n,j)&=\begin{cases}
\frac 1{n+u}C_{u,v}^+(n,0),&n\in\ZZ\\
-\frac 1{n+u}C_{u,v}^+(n,0),&n\in\ZZ_x\\
0,&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}\\
-\sum_{\substack{0\prec_\calK j\\j\in\ZZ_{x,y}^\calK}}\frac{\epsilon_1^\calK(j)}{j+v}C_{u,v}^-(n,j)&=\begin{cases}
\frac 1{n+v}C_{u,v}^-(n,0),&n\in\ZZ_y\\
-\frac 1{n+v}C_{u,v}^-(n,0),&n\in\ZZ_{x+y}\\
0,&n\in\ZZ\sqcup\ZZ_{x+2y}
\end{cases}.
\end{align*}
This gives
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
Z_{u,v}^{\star}(\bk;1|x,y)&=\sum_{\substack{0\prec^+n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\left(\prod_{i=1}^{r-1}\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\frac{\epsilon_{k_r+1}^+(n_r)}{(n_r+u)^{k_r+1}}C_{u,v}^+(n_r,0)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0\prec^+n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_a\\0\prec^- n_r\trianglelefteq^-\cdots\trianglelefteq^-n_{a+1}\\n_1,\dots,n_a\in\ZZ_{x,y}^+\\n_{a+1},\dots,n_r\in\ZZ_{x,y}^-}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=a+1}^{r-1}\frac{-\epsilon_{k_i}^-(n_i)}{(n_i+v)^{k_i}}\right)\frac{-\epsilon_{k_r+1}^-(n_r)}{(n_r+v)^{k_r+1}}C_{u,v}^-(n_r,0).
\end{align*}
\endgroup
The explicit formula for the connector and the argument of Lemma \ref{lem:local_sum} give the expansion
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&C_{u,v}^+(n,0)\\
&=\Lambda_{u,v}\frac{\Gamma(1+u)\Gamma(x+y+u)\Gamma(x+u+v)\Gamma(1-y+u-v)}{\Gamma(u-v)\Gamma(x+y+u+v)\Gamma(x+u)\Gamma(1-y+u)}\sum_{0\leq j}v^j\sum_{\substack{n\trianglelefteq^+ m_1\trianglelefteq^+\cdots\trianglelefteq^+ m_j\\m_1,\dots,m_j\in\ZZ_{x,y}^+}}\prod_{i=1}^j\frac{\epsilon_1^+(m_i)}{m_i+u}\\
&=\widetilde{\Lambda}_{u,v}\left(\sum_{0\leq j}v^j\sum_{\substack{n\trianglelefteq^+ m_1\trianglelefteq^+\cdots\trianglelefteq^+ m_j\\m_1,\dots,m_j\in\ZZ_{x,y}^+}}\prod_{i=1}^j\frac{\epsilon_1^+(m_i)}{m_i+u}\right)\sum_{0\leq j}(-v)^j\sum_{\substack{0\prec^-m_1\trianglelefteq^-\cdots\trianglelefteq^- m_j\\m_1,\dots,m_j\in\ZZ_{x,y}^-}}\prod_{i=1}^j\frac{\epsilon_1^-(m_i)}{m_i+v},\qquad 0\prec^+n\in\ZZ\sqcup\ZZ_x\\
&C_{u,v}^-(n,0)=\widetilde{\Lambda}_{u,v}\sum_{0\leq j}(-v)^j\sum_{\substack{0\prec^-m_1\trianglelefteq^-\cdots\trianglelefteq^- m_j\trianglelefteq^- n\\m_1,\dots,m_j\in\ZZ_{x,y}^-}}\prod_{i=1}^j\frac{\epsilon_1^-(m_i)}{m_i+v},\qquad 0\prec^-n\in\ZZ_y\sqcup\ZZ_{x+y},
\end{align*}
\endgroup
where
\begin{align*}
&\widetilde{\Lambda}_{u,v}\\
&\coloneqq \Lambda_{u,v}\frac{\Gamma(1+u)\Gamma(x+y+u)\Gamma(x+u+v)\Gamma(1-y+u-v)\Gamma(x+2y-1+2v)\Gamma(y)\Gamma(x+y+v)\Gamma(1+v)}{\Gamma(u-v)\Gamma(x+y+u+v)\Gamma(x+u)\Gamma(1-y+u)\Gamma(x+2y-1+v)\Gamma(y+v)\Gamma(x+y+2v)}.
\end{align*}
Hence
\begin{align*}
Z^{\star}_{u,v}(\bk;1|x,y)&=\widetilde{\Lambda}_{u,v} \widetilde{\xi}\left(\frac 1{1-Xu}S(\bk)X\frac 1{1-(X+Y)v}\bigg|x,y\right)\\
&=\widetilde{\Lambda}_{u,v}\frac{\sin\pi y\sin\pi(y-u+v)}{\sin\pi(y-u)\sin\pi(y+v)}\Gamma_{0,v,x,y}^{-1}\xi^{\sh}\left(\frac 1{1-Xu}S(\bk)X\frac 1{1-(X+Y)v}\bigg|x,y\right).
\end{align*}
Simplifying the gamma product by the reflection formula gives
\begin{align*}
&\widetilde{\Lambda}_{u,v}\frac{\sin\pi y\sin\pi(y-u+v)}{\sin\pi(y-u)\sin\pi(y+v)}\Gamma_{0,v,x,y}^{-1}\\
&=\frac{\Gamma(x-v)\Gamma(x+v)\Gamma(x+2u)\Gamma(y-u)\Gamma(y+u)\Gamma(y+2v)\Gamma(x+y+u)^2\Gamma(x+y+v)^2}{\Gamma(x)\Gamma(x+u)^2\Gamma(y)\Gamma(y+v)^2\Gamma(x+y)^2\Gamma(x+y+2u)\Gamma(x+y+2v)}\frac{\Lambda_{u,u}\sin\pi(u-v)}{\pi},
\end{align*}
as required.

\end{proof}

\begin{Thm}\label{thm:reg_kxy}
For $w\in Y\mathfrak{H}$, we have the following identity of formal power series in $u,v$:
\begin{align*}
&\xi^{\sh}\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\bigg|x,y\right)\\
&=\frac{\Gamma(x)\Gamma(x+u)^2\Gamma(y)\Gamma(y+v)^2\Gamma(x+y)^2\Gamma(x+y+2u)\Gamma(x+y+2v)}{\Gamma(x-v)\Gamma(x+v)\Gamma(x+2u)\Gamma(y-u)\Gamma(y+u)\Gamma(y+2v)\Gamma(x+y+u)^2\Gamma(x+y+v)^2}\\
&\qquad\cdot \frac{\pi}{\sin\pi(u-v)}\xi_{\calK}(w|x,y;u,v).
\end{align*}
\end{Thm}

\begin{proof}
For a nonempty index $\bk$, Proposition \ref{prop:reg_transport} gives
\[
Z_{u,v}^{\star}(\bk;1|x,y)=Z_{u,v}^{\star}(1;\overleftarrow{\bk}^\vee|x,y).
\]
Applying Proposition \ref{prop:reg_boundary} yields
\[
\xi^{\sh}\left(\frac 1{1-Xu}S(\bk)X\frac 1{1-(X+Y)v}\bigg|x,y\right)=-A \xi_{\calK}\left(\left(1+Yu\frac 1{1-(X+Y)u}\right)S(\bk^{\vee})\bigg|x,y;u,v\right),
\]
where
\[
A\coloneqq \frac{\Gamma(x)\Gamma(x+u)^2\Gamma(y)\Gamma(y+v)^2\Gamma(x+y)^2\Gamma(x+y+2u)\Gamma(x+y+2v)}{\Gamma(x-v)\Gamma(x+v)\Gamma(x+2u)\Gamma(y-u)\Gamma(y+u)\Gamma(y+2v)\Gamma(x+y+u)^2\Gamma(x+y+v)^2}\frac{\pi}{\sin\pi(u-v)}.
\]
Writing $w=S(\bk^{\vee})$, we obtain, for $w\in Y\mathfrak{H}$,
\[
\xi^{\sh}\left(\frac 1{1-Xu}\phi(w)X\frac 1{1-(X+Y)v}\bigg|x,y\right)=A \xi_{\calK}\left(\left(1+Yu\frac 1{1-(X+Y)u}\right)w\bigg|x,y;u,v\right).
\]
Replacing $w$ by $\left(1+Yu\frac 1{1-(X+Y)u}\right)^{-1}w=(1-(X+Y)u)\frac 1{1-Xu}w$ gives
\begin{align*}
A \xi_{\calK}(w|x,y;u,v)&=\xi^{\sh}\left(\frac 1{1-Xu}\phi\left((1-(X+Y)u)\frac 1{1-Xu}w\right)X\frac 1{1-(X+Y)v}\bigg|x,y\right)\\
&=\xi^{\sh}\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\bigg|x,y\right),
\end{align*}
as required.
\end{proof}

For an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\xi_\calK(\bk|x;u,v)&\coloneqq \sum_{i=0}^r(-1)^{r-i}\xi(k_1,\dots,k_i|x;u)\xi^{\star}(k_r,\dots,k_{i+1}|x;v)\\
\lambda_\calK(\bk|x;u,v)&\coloneqq \sum_{i=0}^r(-1)^{r-i}\lambda^{+}(k_1,\dots,k_i|x;u)\chi^{+,\star}(k_r,\dots,k_{i+1}|1-x;v)\\
\chi_\calK(\bk|x;u,v)&\coloneqq \sum_{i=0}^r(-1)^{r-i}\chi^{+}(k_1,\dots,k_i|x;u)\lambda^{+,\star}(k_r,\dots,k_{i+1}|1-x;v).
\end{align*}
Taking limits in Theorem \ref{thm:reg_kxy} gives the following result.
\begin{Cor}\label{cor:reg_kxy}
For $w\in Y\mathfrak{H}$, we have the following identities of formal power series in $u,v$:
\begin{align*}
\xi^{\sh}\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\bigg|x\right)&=\frac{\Gamma(x)\Gamma(x+u)^2}{\Gamma(x-v)\Gamma(x+v)\Gamma(x+2u)}\frac{\pi}{\sin\pi(u-v)}\chi_\calK(w|x;u,v)\\
\lambda^{\sh}\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\bigg|x\right)&=\frac{\Gamma(x)\Gamma(x+v)^2}{\Gamma(x-u)\Gamma(x+u)\Gamma(x+2v)}\frac{\pi}{\sin\pi(u-v)}\lambda_\calK(w|1-x;u,v)\\
\chi^{\sh}\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\bigg|x\right)&=\frac{\Gamma(x)^2\Gamma(x+2u)\Gamma(x+2v)}{\Gamma(x+u)^2\Gamma(x+v)^2}\frac{\pi}{\sin\pi(u-v)}\xi_\calK(w|x;u,v).
\end{align*}
\end{Cor}

\subsection{Duality for the symmetric analogues}\label{subsec:reg_sym_duality}
Define the gamma factors by
\begin{align*}
\Gamma_{u,v,x,y}^{++}&\coloneqq\frac{\Gamma(u+v)\Gamma(x+u)\Gamma(x-v)\Gamma(1-x-y-u)\Gamma(1-x-y+v)\Gamma(1-y+u)\Gamma(1-y+v)}{\Gamma(u)\Gamma(v)\Gamma(x)\Gamma(x+u-v)\Gamma(1-x-y)\Gamma(1-x-y+v-u)\Gamma(1-y)\Gamma(1-y+u+v)}\\
\Gamma_{u,v,x,y}^{-+}&\coloneqq\frac{\sin\pi(x+y+u-v)}{\sin\pi(x+y+u)}\frac{\Gamma(x-v)\Gamma(1-x-y+v)^2\Gamma(y)\Gamma(1-y+v)\Gamma(1-x+2v)}{\Gamma(x)\Gamma(1-x-y)\Gamma(1-x-y+2v)\Gamma(y+v)\Gamma(1-y)\Gamma(1-x+v)}.
\end{align*}
For $n\in\ZZ_{x,y}^+,m\in\ZZ_{1-x-y,y}^+$, define the connector $C^{++}(n,m)=C_{u,v,x,y}^{++}(n,m)$ by the following formulas for integers $n,m$:
\begin{align*}
C^{++}(n,m)
&=\Gamma_{u,v,x,y}^{++}\frac{(u+v)_{n+m}}{(u)_n(v)_m}\frac{(x+u)_n(x-v)_{-m}}{(x+u-v)_{n-m}}\\
&\qquad\cdot\frac{(1-x-y-u)_{-n}(1-x-y+v)_m}{(1-x-y-u+v)_{m-n}}\frac{(1-y+u)_n(1-y+v)_m}{(1-y+u+v)_{n+m}}\\
C^{++}(n,m+1-x-y)&=\frac{(m+1-x-y+v)(n+m+u+v)}{(m+v)(m-n+1-x-y-u+v)}C^{++}(n,m)\\
C^{++}(n,m+1-y)
&=C^{++}(n,m+1-x)\\
&=\frac{(m+1-x-y+v)(m+1-y+v)}{(m+v)(m-n+1-x-y+v-u)}\\
&\qquad\cdot\frac{n+m+u+v}{n+m+1-y+u+v}C^{++}(n,m)\\
C^{++}(n+x,m)&=\frac{(n+x+u)(n+m+u+v)}{(n+u)(n-m+x+u-v)}C^{++}(n,m)\\
C^{++}(n+1-y,m)
&=C^{++}(n+x+y,m)\\
&=\frac{(n+x+u)(n+1-y+u)(n+m+u+v)}{(n+u)(n-m+x+u-v)(n+m+1-y+u+v)}C^{++}(n,m)\\
C^{++}(n+x,m+1-x-y)&=-\frac{(n+x+u)(m+1-x-y+v)(n+m+u+v)}{(n+u)(m+v)(n+m+1-y+u+v)}C^{++}(n,m)\\
C^{++}(n+x,m+1-y)
&=C^{++}(n+x,m+1-x)\\
&=-\frac{(n+x+u)(m+1-x-y+v)}{(n+u)(m+v)}\\
&\qquad\cdot\frac{(m+1-y+v)(n+m+u+v)}{(m-n+1-x-y-u+v)(n+m+1-y+u+v)}C^{++}(n,m)\\
C^{++}(n+1-y,m+1-x-y)
&=C^{++}(n+x+y,m+1-x-y)\\
&=-\frac{(n+x+u)(n+1-y+u)}{(n+u)(m+v)}\\
&\qquad\cdot\frac{(m+1-x-y+v)(n+m+u+v)}{(n-m+x+u-v)(n+m+1-y+u+v)}C^{++}(n,m)\\
C^{++}(n+1-y,m+1-y)
&=C^{++}(n+1-y,m+1-x)=C^{++}(n+x+y,m+1-y)\\
&=C^{++}(n+x+y,m+1-x)=0.
\end{align*}
Next, for $n\in\ZZ_{x,y}^{\calS,-},m\in\ZZ_{1-x-y,y}^+$, define the connector $C^{-+}(n,m)=C_{u,v,x,y}^{-+}(n,m)$ by
\begin{align*}
C^{-+}(n,m)
&=\Gamma_{u,v,x,y}^{-+}\frac{(1+v)_n}{(n-m)!(1+v)_{m-1}}\frac{(1-x-y+v)_n(1-x-y+v)_m}{(1-x-y+2v)_{n+m}}\\
&\qquad\cdot\frac{(y)_{n-m}(1-y+v)_m}{(y+v)_n}\frac{(1-x+2v)_{n+m}}{(1-x+v)_n(1-x+v)_m}\\
C^{-+}(n,m+1-x-y)&=\frac{(m+1-x-y+v)(m-n)}{(m+v)(n+m+1-x-y+2v)}C^{-+}(n,m)\\
C^{-+}(n,m+1-y)&=C^{-+}(n,m+1-x)\\
&=\frac{(m+1-x-y+v)(m+1-y+v)(m-n)}{(m+v)(n+m+1-x-y+2v)(m-n+1-y)}C^{-+}(n,m)\\
C^{-+}(n+1-x-y,m)&=C^{-+}(n+y,m)=\frac{n+1-x-y+v}{n+m+1-x-y+2v}C^{-+}(n,m)\\
C^{-+}(n+1-x-y,m+1-x-y)&=C^{-+}(n+y,m+1-x-y)\\
&=-\frac{(n+1-x-y+v)(m+1-x-y+v)}{(m+v)(n+m+1-x-y+2v)}C^{-+}(n,m)\\
C^{-+}(n+1-x-y,m+1-y)
&=C^{-+}(n+1-x-y,m+1-x)=C^{-+}(n+y,m+1-y)\\
&=C^{-+}(n+y,m+1-x)=0\\
C^{-+}(n+1-x,m)&=\frac{(n+1-x-y+v)(n-m+y)}{(n+y+v)(n+m+1-x-y+2v)}C^{-+}(n,m)\\
C^{-+}(n+1-x,m+1-x-y)
&=-\frac{(n+1-x-y+v)(m+1-x-y+v)}{(m+v)(n+y+v)}\\
&\qquad\cdot\frac{n+m+1-x+2v}{n+m+1-x-y+2v}C^{-+}(n,m)\\
C^{-+}(n+1-x,m+1-y)
&=C^{-+}(n+1-x,m+1-x)\\
&=-\frac{(n+1-x-y+v)(m+1-x-y+v)}{(m+v)(n+y+v)}\\
&\qquad\cdot\frac{(m+1-y+v)(n+m+1-x+2v)}{(n+m+1-x-y+2v)(n+m+2-x-y+2v)}C^{-+}(n,m).
\end{align*}
Using this connector, for $n\in\ZZ_{x,y}^+,m\in\ZZ_{1-x-y,y}^{\calS,-}$ set
\[
C^{+-}(n,m)=C_{u,v,x,y}^{+-}(n,m)=C_{v,u,1-x-y,y}^{-+}(m,n).
\]
For nonempty indices $\bk=(k_1,\dots,k_r),\bl=(l_1,\dots,l_s)$, define the connected sum by
\begin{align*}
&Z^{\star}_{\mathcal{RS},u,v}(\bk;\bl|x,y)\\
&\coloneqq \sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_r\\0\prec^+ m_1\trianglelefteq^+\cdots\trianglelefteq^+ m_s\\n_1,\dots,n_r\in\ZZ^+_{x,y}\\m_1,\dots,m_s\in\ZZ_{1-x-y,y}^+}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^{+}(m_i)}{(m_i+v)^{l_i}}\right)C^{++}(n_r,m_s)\\
&\qquad+\sum_{b=0}^{s-1}\sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_r\\0\prec^+ m_1\trianglelefteq^+\cdots\trianglelefteq^+ m_b\\0\prec_{\calS}^- m_s\trianglelefteq^-_{\calS}\cdots \trianglelefteq^-_{\calS} m_{b+1}\\n_1,\dots,n_r\in\ZZ^+_{x,y}\\m_1,\dots,m_b\in\ZZ_{1-x-y,y}^+\\m_{b+1},\dots,m_s\in\ZZ_{1-x-y,y}^{\calS,-}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=1}^b\frac{\epsilon_{l_i}^+(m_i)}{(m_i+v)^{l_i}}\right)\left(\prod_{i=b+1}^s\frac{(-1)^{l_i}\epsilon_{l_i}^{\calS,-}(m_i)}{(m_i+u)^{l_i}}\right)C^{+-}(n_r,m_s)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0\prec^+ n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_a\\0\prec^-_{\calS} n_r\trianglelefteq^-_{\calS}\cdots\trianglelefteq^-_{\calS} n_{a+1}\\0\prec^+ m_1\trianglelefteq^+ \cdots\trianglelefteq^+ m_s\\n_1,\dots,n_a\in\ZZ^+_{x,y}\\n_{a+1},\dots,n_r\in\ZZ^{\calS,-}_{x,y}\\m_1,\dots,m_s\in\ZZ_{1-x-y,y}^+}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=a+1}^r\frac{(-1)^{k_i}\epsilon_{k_i}^{\calS,-}(n_i)}{(n_i+v)^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^+(m_i)}{(m_i+v)^{l_i}}\right)C^{-+}(n_r,m_s).
\end{align*}
The definition gives the symmetry
\[
Z^{\star}_{\mathcal{RS},u,v}(\bk;\bl|x,y)=Z^{\star}_{\mathcal{RS},v,u}(\bl;\bk|1-x-y,y).
\]

The arguments from the following lemma through the transport relations are the same as in Section \ref{subsec:sym_duality}, so we omit the proofs.

\begin{Lem}\label{lem:uv_sym_transport}
\begin{enumerate}[(i)]
\item For $0\prec^+m\in\ZZ_{1-x-y,y}^+$, we have $C^{++}(\infty,m)=C^{-+}(\infty,m)$, and for $0\prec^-_{\calS} n\in\ZZ_{x,y}^{\calS,-}$, we have $C^{-+}(n,\infty)=0$.
\item For $0\prec^+ n\in\ZZ_{x,y}^+,0\prec^+m\in\ZZ_{1-x-y,y}^+$, we have
\[
\sum_{\substack{n\trianglelefteq^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}C^{++}(j,m)=\begin{cases}
-\frac 1{m+v}(C^{++}(n,m)-C^{++}(\infty,m)),&m\in\ZZ\\
\frac 1{m+v}(C^{++}(n,m)-C^{++}(\infty,m)),&m\in\ZZ_{-x-y}\\
0,&m\in\ZZ_{-x}\sqcup\ZZ_{-y}\\
\end{cases}.
\]
\item For $0\prec_{\calS}^- n\in\ZZ_{x,y}^{\calS,-},0\prec^+m\in\ZZ_{1-x-y,y}^+$, we have
\[
\sum_{\substack{0\prec_{\calS}^- j \trianglelefteq^-_{\calS}n\\j\in\ZZ_{x,y}^{\calS,-}}}\frac{\epsilon_1^{\calS,-}(j)}{j+v}C^{-+}(j,m)=\begin{cases}
\frac 1{m+v}C^{-+}(n,m),&m\in\ZZ\\
-\frac 1{m+v}C^{-+}(n,m),&m\in\ZZ_{-x-y}\\
0,&m\in\ZZ_{-x}\sqcup\ZZ_{-y}\\
\end{cases}.
\]
\item For $0\prec^+ n\in\ZZ_{x,y}^+,0\prec^-_{\calS}m\in\ZZ_{1-x-y,y}^{\calS,-}$, we have
\[
\sum_{\substack{n\trianglelefteq^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}C^{+-}(j,m)=\begin{cases}
\frac 1{m+u}C^{+-}(n,m),&m\in\ZZ\\
-\frac 1{m+u}C^{+-}(n,m),&m\in\ZZ_{x+y}\\
0,&m\in\ZZ_{x}\sqcup\ZZ_{y}\\
\end{cases}.
\]
\end{enumerate}
\end{Lem}

\begin{Prop}[Transport relations]\label{prop:uv_sym_transport}
For nonempty indices $\bk,\bl$, we have
\begin{align*}
Z^{\star}_{\calRS,u,v}(\bk_{\to};\bl|x,y)&=-Z_{\calRS,u,v}^{\star}(\bk;\bl_{\up}|x,y)\\
Z^{\star}_{\calRS,u,v}(\bk_{\up};\bl|x,y)&=-Z_{\calRS,u,v}^{\star}(\bk;\bl_{\to}|x,y).
\end{align*}
\end{Prop}

For an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\xi_{\calRS}^-(\bk|x,y;u)&\coloneqq \zeta^{\prec_{\calS}^-}(S_{-x,-x-y}(z_{k_1,x,y}^{\calS,-}\cdots z_{k_r,x,y}^{\calS,-});u)\\
\xi_{\calRS}(\bk|x,y;u,v)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\xi^+(k_1,\dots,k_i|x,y;u)\xi_{\calRS}^-(k_r,\dots,k_{i+1}|x,y;v)\\
\xi_{\calRS}^{\star}(\bk|x,y;u,v)&\coloneqq \sum_{\bl\preceq\bk}\xi_\calRS(\bl|x,y;u,v).
\end{align*}

\begin{Prop}[Boundary conditions]\label{prop:uv_sym_boundary}
For a nonempty index $\bk$, we have
\begin{align*}
Z^{\star}_{\calRS,u,v}(\bk;1|x,y)&=-\Gamma_{u,v,x,y}^{-+}\xi_{\calRS}\left(S(\bk)(1+Xv)\frac 1{1+(X+Y)v}\bigg|x,y;u,v\right)\\
Z^{\star}_{\calRS,u,v}(1;\bk|x,y)&=-\Gamma_{v,u,1-x-y,y}^{-+}\xi_{\calRS}\left(S(\bk)(1+Xu)\frac 1{1+(X+Y)u}\bigg|1-x-y,y;v,u\right).
\end{align*}
\end{Prop}

\begin{proof}
By symmetry of the connected sum, it suffices to prove the first identity. Define
\begin{align*}
\eta^+(n)&\coloneqq \begin{cases}
1,&n\in\ZZ\\
-1,&n\in\ZZ_x\\
0,&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases},\quad \eta^{\calS,-}(n)\coloneqq \begin{cases}
1,&n\in\ZZ\\
-1,&n\in\ZZ_{-x}\\
0,&n\in\ZZ_{y}\sqcup\ZZ_{-x-y}
\end{cases}.
\end{align*}
By Lemma \ref{lem:uv_sym_transport} and the symmetry of the connected sum, for $0\prec^+ n\in\ZZ_{x,y}^+$ we have
\begin{align*}
\sum_{\substack{0\prec^+j\\j\in\ZZ_{1-x-y,y}^+}}\frac{\epsilon_1^+(j)}{j+v}C^{++}(n,j)-\sum_{\substack{0\prec_{\calS}^- j\\j\in\ZZ_{1-x-y,y}^{\calS,-}}}\frac{\epsilon_1^{\calS,-}(j)}{j+u}C^{+-}(n,j)&=-\left(\frac 1v+\frac{\eta^+(n)}{n+u}\right)C^{++}(n,0).
\end{align*}
For $0\prec_\calS^- n\in\ZZ_{x,y}^{\calS,-}$, we have
\begin{align*}
\sum_{\substack{0\prec^+j\\j\in\ZZ_{1-x-y,y}^+}}\frac{\epsilon_1^+(j)}{j+v}C^{-+}(n,j)&=-\left(\frac 1v-\frac{\eta^{\calS,-}(n)}{n+v}\right)C^{-+}(n,0).
\end{align*}
Consequently, for a nonempty index $\bk=(k_1,\dots,k_r)$,
\begin{align*}
&Z^{\star}_{\calRS,u,v}(\bk;1|x,y)\\
&=-\sum_{\substack{0\prec^+n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\frac 1v+\frac{\eta^+(n_r)}{n_r+u}\right)C^{++}(n_r,0)\\
&\qquad-\sum_{a=0}^{r-1}\sum_{\substack{0\prec^+n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_a\\0\prec_\calS^-n_r\trianglelefteq_\calS^-\cdots\trianglelefteq_\calS^- n_{a+1}\\n_1,\dots,n_a\in\ZZ_{x,y}^+\\n_{a+1},\dots,n_r\in\ZZ_{x,y}^{\calS,-}}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=a+1}^r\frac{(-1)^{k_i}\epsilon_{k_i}^{\calS,-}(n_i)}{(n_i+v)^{k_i}}\right)\left(\frac 1v-\frac{\eta^{\calS,-}(n_r)}{n_r+v}\right)C^{-+}(n_r,0).
\end{align*}
The argument of Lemma \ref{lem:local_sum} gives the expansion
\begin{align*}
\frac 1vC^{++}(n,0)&=\Gamma_{u,v,x,y}^{-+}\left(\sum_{0\leq j}(-v)^j\sum_{\substack{n\trianglelefteq^+n_1\trianglelefteq^+\cdots\trianglelefteq^+ n_j\\n_1,\dots,n_j\in\ZZ_{x,y}^+}}\prod_{i=1}^j\frac{\epsilon_1^+(n_i)}{n_i+u}\right)\sum_{0\leq j}v^j\sum_{\substack{0\prec_\calS^- n_1\trianglelefteq_\calS^-\cdots\trianglelefteq_\calS^- n_j\\n_1,\dots,n_j\in\ZZ_{x,y}^{\calS,-}}}\prod_{i=1}^j\frac{\epsilon_1^{\calS,-}(n_i)}{n_i+v}\\\\
\frac 1vC^{-+}(n,0)&=\Gamma_{u,v,x,y}^{-+}\sum_{0\leq j}v^j\sum_{\substack{0\prec_\calS^- n_1\trianglelefteq_\calS^-\cdots\trianglelefteq_\calS^- n_j\trianglelefteq_\calS^- n\\n_1,\dots,n_j\in\ZZ_{x,y}^{\calS,-}}}\prod_{i=1}^j\frac{\epsilon_1^{\calS,-}(n_i)}{n_i+v}.
\end{align*}
Substitution now gives
\begin{align*}
Z^{\star}_{\calRS,u,v}(\bk;1|x,y)&=-\Gamma_{u,v,x,y}^{-+}\sum_{0\leq j}(-v)^j(\xi_{\calRS}^{\star}(\bk,\{1\}^j|x,y;u,v)+v\xi_{\calRS}^{\star}(\bk_\up,\{1\}^j|x,y;u,v))\\
&=-\Gamma_{u,v,x,y}^{-+}\xi_{\calRS}\left(S(\bk)(1+Xv)\frac 1{1+(X+Y)v}\bigg|x,y;u,v\right),
\end{align*}
as required.
\end{proof}
The following result generalizes the duality of Hirose and Kawamura \cite[Theorem 1.4]{hk} for $(s,t)$-adic symmetric multiple zeta values.
\begin{Thm}\label{thm:uv_sym_duality}
For a nonempty index $\bk$, we have the following identity of formal power series in $u,v$:
\begin{align*}
&\sum_{0\leq n,m}u^n(-v)^m\xi_\calRS^\star(\{1\}^n,\bk,\{1\}^m|x,y;u,v)\\
&=\frac{\sin\pi(x+u-v)}{\sin\pi(x+y+u-v)}\frac{\Gamma(1-x-y+2v)\Gamma(1-x+v)^2\Gamma(x+y+2u)\Gamma(x+u)^2\Gamma(1-y+u)\Gamma(y+v)}{\Gamma(1-x-y+v)^2\Gamma(1-x+2v)\Gamma(x+y+u)^2\Gamma(x+2u)\Gamma(1-y+v)\Gamma(y+u)}\\
&\qquad\cdot(-1)^{\wt(\bk)+1}\sum_{0\leq n,m}v^n(-u)^m\xi_\calRS^\star(\{1\}^n,\overleftarrow{\bk}^{\vee},\{1\}^m|1-x-y,y;v,u).
\end{align*}
\end{Thm}

\begin{proof}
Proposition \ref{prop:uv_sym_transport} gives
\[
Z_{\calRS,u,v}^{\star}(\bk;1|x,y)=(-1)^{\wt(\bk)+1}Z_{\calRS,u,v}^{\star}(1;\overleftarrow{\bk}^{\vee}|x,y).
\]
Applying Proposition \ref{prop:uv_sym_boundary} yields
\begin{align*}
&\xi_{\calRS}\left(S(\bk)(1+Xv)\frac 1{1+(X+Y)v}\bigg|x,y;u,v\right)\\
&=(-1)^{\wt(\bk)+1}A\xi_{\calRS}\left(S(\overleftarrow{\bk}^{\vee})(1+Xu)\frac 1{1+(X+Y)u}\bigg|1-x-y,y;v,u\right),
\end{align*}
where
\begin{align*}
A&\coloneqq \frac{\Gamma_{v,u,1-x-y,y}^{-+}}{\Gamma_{u,v,x,y}^{-+}}\\
&=\frac{\sin\pi(x+u-v)}{\sin\pi(x+y+u-v)}\frac{\Gamma(1-x-y+2v)\Gamma(1-x+v)^2\Gamma(x+y+2u)\Gamma(x+u)^2\Gamma(1-y+u)\Gamma(y+v)}{\Gamma(1-x-y+v)^2\Gamma(1-x+2v)\Gamma(x+y+u)^2\Gamma(x+2u)\Gamma(1-y+v)\Gamma(y+u)}.
\end{align*}
Write $Yw,\quad w\in\mathfrak{H}$ for the word corresponding to $\bk$. Then
\begin{align*}
S(\bk)(1+Xv)\frac 1{1+(X+Y)v}=S\left(Yw(1+Xv)\frac 1{1+Yv}\right).
\end{align*}
Thus, upon replacing $w$ by $\frac 1{1-Yu}w\frac 1{1+Xv}$, the word corresponding to $\overleftarrow{\bk}^{\vee}$, including the sign $(-1)^{\wt(\bk)+1}$, becomes
\[
Y\frac 1{1-Yv}\eta(w)\frac 1{1+Xu},
\]
where $\eta$ denotes the anti-automorphism $\eta:\mathfrak{H}\to\mathfrak{H}$ given by $\eta(X)\coloneqq-Y,\eta(Y)\coloneqq-X$. It follows that
\[
\xi_{\calRS}^{\star}\left(Y\frac 1{1-Yu}w\frac 1{1+Yv}\bigg|x,y;u,v\right)=A\xi_{\calRS}^{\star}\left(Y\frac 1{1-Yv}\eta(w)\frac 1{1+Yu}\bigg|1-x-y,y;v,u\right).
\]
Writing $\bk$ again for $Yw$ and expanding the power series in words gives the desired identity.

\end{proof}

For an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\xi_{\calRS}(\bk|x;u,v)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\xi(k_1,\dots,k_i|x;u)\xi(k_r,\dots,k_{i+1}|1-x;v)\\
\lambda_{\calRS}(\bk|x;u,v)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\lambda^+(k_1,\dots,k_i|x;u)\lambda^+(k_r,\dots,k_{i+1}|1-x;v)\\
\chi_{\calRS}(\bk|x;u,v)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^+(k_1,\dots,k_i|x;u)\chi^+(k_r,\dots,k_{i+1}|1-x;v)\\
f_{\calRS}^{\star}(\bk|x;u,v)&\coloneqq \sum_{\bl\preceq \bk}f_{\calRS}(\bl|x;u,v),\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
Taking limits in Theorem \ref{thm:uv_sym_duality} gives the following result.
\begin{Cor}
For a nonempty index $\bk$, we have the following identities of formal power series in $u,v$:
\begin{align*}
&\sum_{0\leq n,m}u^n(-v)^m\xi_\calRS^\star(\{1\}^n,\bk,\{1\}^m|x;u,v)\\
&=\frac{\sin\pi(x+u-v)\Gamma(1-x+v)^2\Gamma(x+u)^2}{\pi\Gamma(1-x+2v)\Gamma(x+2u)}(-1)^{\wt(\bk)+1}\sum_{0\leq n,m}v^n(-u)^m\chi_\calRS^\star(\{1\}^n,\overleftarrow{\bk}^{\vee},\{1\}^m|1-x;v,u)\\
&\sum_{0\leq n,m}u^n(-v)^m\lambda_\calRS^\star(\{1\}^n,\bk,\{1\}^m|x;u,v)\\
&=\frac{\Gamma(1-x+u)\Gamma(x+v)}{\Gamma(1-x+v)\Gamma(x+u)}(-1)^{\wt(\bk)+1}\sum_{0\leq n,m}v^n(-u)^m\lambda_\calRS^\star(\{1\}^n,\overleftarrow{\bk}^{\vee},\{1\}^m|x;v,u).
\end{align*}
\end{Cor}

\subsection{A Kaneko--Xu--Yamamoto-type identity for the symmetric analogues}\label{subsec:reg_sym_kxy}
Define the gamma factors by
\begin{align*}
\Gamma_{u,v}^{+-}&\coloneqq \frac{\Gamma(1+u)\Gamma(u+v)\Gamma(1-y+u)\Gamma(2x+y-1+u-v)\Gamma(x)\Gamma(x-v)\Gamma(x+y)\Gamma(1-x-y+v)}{\Gamma(v)\Gamma(1-y)\Gamma(2x+y-1-v)\Gamma(x+u)\Gamma(x+u-v)\Gamma(x+y+u)\Gamma(1-x-y+u+v)}\\
\Gamma_{v}^{--}&\coloneqq \frac{\Gamma(x)\Gamma(x-v)\Gamma(1-x+v)\Gamma(1-x+2v)\Gamma(x+y)^2\Gamma(1-x-y+v)^2}{\Gamma(1+v)^2\Gamma(1-y)\Gamma(y+v)\Gamma(2x+y-1-v)\Gamma(2-2x-y+2v)}\\
\Gamma_{u,v}^{++}&\coloneqq \frac{\sin\pi(x+u-v)\sin\pi(2x+y-v)}{\sin\pi(x-v)\sin\pi(2x+y+u-v)}\frac{\Gamma(1+u)^2\Gamma(1-y+u)\Gamma(x)\Gamma(x+y)^2\Gamma(2x+y+2u-1)}{\Gamma(1-y)\Gamma(x+2u)\Gamma(x+y+u)^2\Gamma(2x+y+u-1)}.
\end{align*}
For $n\in\ZZ_{x,y}^+,m\in\ZZ_{x,y}^{\vee,-}$, define the connector $D^{+-}_{u,v}(n,m)$ by the following formulas for integers $n,m\geq 0$:
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
D_{u,v}^{+-}(n,m)&=\Gamma_{u,v}^{+-}\frac{(2-2x-y+v,u+v,1-x+v-u,1-x-y+v)_m}{(2-2x-y+v-u,v,1-x+v,1-x-y+u+v)_m}\\
&\qquad\cdot\frac{(1+u,1-y+u,2x+y-m-1+u-v,m+u+v)_n}{(x+u,x+y+u,x-m+u-v,1-x-y+m+u+v)_n}\\
D_{u,v}^{+-}(n,m+1-2x-y)&=D_{u,v}^{+-}(n,m)\\
D_{u,v}^{+-}(n,m-x-y)&=D_{u,v}^{+-}(n,m-x)=D_{u,v}^{+-}(n+x,m-x-y)=D_{u,v}^{+-}(n+x,m-x)\\
&=\frac{(m+v-x)(m-n+1-2x-y-u+v)}{(m+1-2x-y+v)(m-n-x-u+v)}D_{u,v}^{+-}(n,m)\\
D_{u,v}^{+-}(n+x,m+1-2x-y)&=D_{u,v}^{+-}(n+x,m)\\
&=\frac{(n+m+u+v)(m-n+1-2x-y-u+v)}{(n+m+1-x-y+u+v)(m-n-x-u+v)}D_{u,v}^{+-}(n,m)\\
D_{u,v}^{+-}(n+1-y,m-x-y)&=D_{u,v}^{+-}(n+x+y,m-x-y)\\
&=\frac{(n+1-y+u)(n-m+2x+y+u-v)}{(n+x+u)(n-m+1+x+u-v)}\\
&\qquad\cdot\frac{(m-x+v)(m-n+1-2x-y-u+v)}{(m+1-2x-y+v)(m-n-x-u+v)}D_{u,v}^{+-}(n,m)\\
D_{u,v}^{+-}(n+1-y,m-x)&=D_{u,v}^{+-}(n+x+y,m-x)\\
&=\frac{(n+1-y+u)(n+m+u+v)}{(n+x+u)(n+m+1-x-y+u+v)}\\
&\qquad\cdot \frac{(m-x+v)(m-n+1-2x-y-u+v)}{(m+1-2x-y+v)(m-n-x-u+v)}D_{u,v}^{+-}(n,m)\\
D_{u,v}^{+-}(n+1-y,m+1-2x-y)&=D_{u,v}^{+-}(n+x+y,m+1-2x-y)\\
&=D_{u,v}^{+-}(n+1-y,m)=D_{u,v}^{+-}(n+x+y,m)\\
&=\frac{(n+1-y+u)(n+m+u+v)(m-n+1-2x-y-u+v)}{(n+x+u)(n+m+1-x-y+u+v)(m-n-x-u+v)}D_{u,v}^{+-}(n,m).
\end{align*}
\endgroup
Next, for $n\in\ZZ_{x,y}^{\calS,-},m\in\ZZ_{x,y}^{\vee,-}$, define the connector $D^{--}_{u,v}(n,m)$ by the following formulas for integers $n,m\geq 0$:\begin{align*}
D_{u,v}^{--}(n,m)&=\Gamma_{v}^{--}\frac{(1-x-y+v,2-2x-y+v,1-x+2v,-n)_m}{(1+v)_{m-1}(1-x+v,1-x-y,2-2x-y+2v)_m}\\
&\qquad\cdot\frac{(1-x+v,1-x-y+v,1-x+m+2v,x+y-m)_n}{n!(1+v)_{n-1}(y+v,2-2x-y+m+2v)_n}\\
D_{u,v}^{--}(n,m+1-2x-y)&=D_{u,v}^{--}(n,m)\\
D_{u,v}^{--}(n,m-x-y)&=D_{u,v}^{--}(n,m-x)=D_{u,v}^{--}(n-x,m-x-y)=D_{u,v}^{--}(n-x,m-x)\\
&=\frac{(m-x+v)(n+m+1-2x-y+2v)}{(m+1-2x-y+v)(n+m-x+2v)}D_{u,v}^{--}(n,m)\\
D_{u,v}^{--}(n-x,m+1-2x-y)&=D_{u,v}^{--}(n-x,m)=\frac{(m-n)(n+m+1-2x-y+2v)}{(m-n+1-x-y)(n+m-x+2v)}D_{u,v}^{--}(n,m)\\
D_{u,v}^{--}(n+y,m-x-y)&=D_{u,v}^{--}(n+1-x-y,m-x-y)\\
&=\frac{(n+y+v)(n+m+1-2x-y+2v)}{(n+1-x+v)(n+m-x+2v)}\\
&\qquad\cdot\frac{(m-x+v)(n+m+2-2x-y+2v)}{(m+1-2x-y+v)(n+m+1-x+2v)}D_{u,v}^{--}(n+1,m)\\
D_{u,v}^{--}(n+y,m-x)&=D_{u,v}^{--}(n+1-x-y,m-x)\\
&=\frac{(n+y+v)(m-n-1)}{(n+1-x+v)(m-n-x-y)}\\
&\qquad\cdot\frac{(m-x+v)(n+m+2-2x-y+2v)}{(m+1-2x-y+v)(n+m+1-x+2v)}D_{u,v}^{--}(n+1,m)\\
D_{u,v}^{--}(n+y,m+1-2x-y)&=D_{u,v}^{--}(n+1-x-y,m+1-2x-y)\\
&=D_{u,v}^{--}(n+y,m)=D_{u,v}^{--}(n+1-x-y,m)\\
&=\frac{(n+y+v)(m-n-1)(n+m+2-2x-y+2v)}{(n+1-x+v)(m-n-x-y)(n+m+1-x+2v)}D_{u,v}^{--}(n+1,m).
\end{align*}
Next, for $n\in\ZZ_{x,y}^+,m\in\ZZ_{x,y}^{\vee,+}$, define the connector $D^{++}_{u,v}(n,m)$ by the following formulas for integers $n,m\geq 0$:
\begin{align*}
D^{++}_{u,v}(n,m)&=\Gamma_{u,v}^{++}\frac{(1+u,2x+y+2u-1,x+u,x+y)_m}{m!(2x+y+u-1,x+2u,x+y+u)_m}\\
&\qquad\cdot\frac{(1+u,1-y+u,2x+y+m+2u-1,-m)_n}{(x+u,x+y+u,x+m+2u,1-x-y-m)_n}\\
D_{u,v}^{++}(n,m+2x+y-1)&=D_{u,v}^{++}(n,m)\\
D_{u,v}^{++}(n,m+x+y)&=D_{u,v}^{++}(n,m+x)=D_{u,v}^{++}(n+x,m+x+y)=D_{u,v}^{++}(n+x,m+x)\\
&=\frac{(m+x+u)(n+m+2x+y+2u-1)}{(m+2x+y+u-1)(n+m+x+2u)}D_{u,v}^{++}(n,m)\\
D_{u,v}^{++}(n+x,m+2x+y-1)&=D_{u,v}^{++}(n+x,m)=\frac{(n-m)(n+m+2x+y+2u-1)}{(n-m+1-x-y)(n+m+x+2u)}D_{u,v}^{++}(n,m)\\
D_{u,v}^{++}(n+1-y,m+x+y)&=D_{u,v}^{++}(n+x+y,m+x+y)\\
&=\frac{(n+1-y+u)(n+m+2x+y+2u)}{(n+x+u)(n+m+1+x+2u)}\\
&\qquad\cdot\frac{(m+x+u)(n+m+2x+y+2u-1)}{(m+2x+y+u-1)(n+m+x+2u)}D_{u,v}^{++}(n,m)\\
D_{u,v}^{++}(n+1-y,m+x)&=D_{u,v}^{++}(n+x+y,m+x)\\
&=\frac{(n+1-y+u)(n-m)}{(n+x+u)(n-m+1-x-y)}\\
&\qquad\cdot\frac{(m+x+u)(n+m+2x+y+2u-1)}{(m+2x+y+u-1)(n+m+x+2u)}D_{u,v}^{++}(n,m)\\
D_{u,v}^{++}(n+1-y,m+2x+y-1)&=D_{u,v}^{++}(n+x+y,m+2x+y-1)\\
&=D_{u,v}^{++}(n+1-y,m)=D_{u,v}^{++}(n+x+y,m)\\
&=\frac{(n+1-y+u)(n-m)(n+m+2x+y+2u-1)}{(n+x+u)(n-m+1-x-y)(n+m+x+2u)}D_{u,v}^{++}(n,m).
\end{align*}

For nonempty indices $\bk=(k_1,\dots,k_r),\bl=(l_1,\dots,l_s)$, use these connectors to define the connected sum by
\begingroup
\thinmuskip=2mu\medmuskip=2.5mu\thickmuskip=3.5mu
\begin{align*}
&Z^{\vee}_{u,v}(\bk;\bl|x,y)\\
&\coloneqq\sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots\triangleleft^+ n_r\\0\prec^{\vee,-} m_1\triangleleft^{\vee,-}\cdots\triangleleft^{\vee,-} m_s\\n_1,\cdots,n_r\in\ZZ_{x,y}^+\\m_1,\dots,m_s\in\ZZ_{x,y}^{\vee,-}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^{\vee,-}(m_i)}{(m_i+v)^{l_i}}\right)D^{+-}_{u,v}(n_r,m_s)\\
&\qquad+\sum_{b=0}^{s-1}\sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots\triangleleft^+ n_r\\0\prec^{\vee,-} m_1\triangleleft^{\vee,-}\cdots\triangleleft^{\vee,-} m_b\\0\prec^{\vee,+} m_s\triangleleft^{\vee,+}\cdots\triangleleft^{\vee,+} m_{b+1}\\n_1,\cdots,n_r\in\ZZ_{x,y}^+\\m_1,\dots,m_b\in\ZZ_{x,y}^{\vee,-}\\
	m_{b+1},\dots,m_s\in\ZZ_{x,y}^{\vee,+}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\\
&\qquad\cdot \left(\prod_{i=1}^b\frac{\epsilon_{l_i}^{\vee,-}(m_i)}{(m_i+v)^{l_i}}\right)\left(\prod_{i=b+1}^s\frac{(-1)^{l_i}\epsilon_{l_i}^{\vee,+}(m_i)}{(m_i+u)^{l_i}}\right)D^{++}_{u,v}(n_r,m_s)\\
&\qquad+\sum_{a=0}^{r-1}\sum_{\substack{0\prec^+ n_1\triangleleft^+\cdots\triangleleft^+ n_a\\0\prec_{\calS}^- n_r\triangleleft_{\calS}^-\cdots\triangleleft_{\calS}^- n_{a+1}\\0\prec^{\vee,-} m_1\triangleleft^{\vee,-}\cdots\triangleleft^{\vee,-} m_s\\n_1,\cdots,n_a\in\ZZ_{x,y}^+\\n_{a+1},\dots,n_r\in\ZZ_{x,y}^{\calS,-}\\m_1,\dots,m_s\in\ZZ_{x,y}^{\vee,-}}}\left(\prod_{i=1}^a\frac{\epsilon_{k_i}^+(n_i)}{(n_i+u)^{k_i}}\right)\left(\prod_{i=a+1}^r\frac{(-1)^{k_i}\epsilon_{k_i}^{\calS,-}(n_i)}{(n_i+v)^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^{\vee,-}(m_i)}{(m_i+v)^{l_i}}\right)D^{--}_{u,v}(n_r,m_s).
\end{align*}
\endgroup
The arguments from the following lemma through the transport relations are the same as in Section \ref{subsec:sym_kawashima}, so we omit the proofs.

\begin{Lem}\label{lem:uv_vee_transport}
\begin{enumerate}[(i)]
\item We have
\begin{align*}
D^{+-}_{u,v}(\infty,m)&=D^{--}_{u,v}(\infty,m),\qquad 0\prec^{\vee,-}m\in\ZZ_{x,y}^{\vee,-}\\
D^{+-}_{u,v}(n,\infty)&=D^{++}_{u,v}(n,\infty),\qquad 0\prec^+n\in\ZZ_{x,y}^+\\
D^{--}_{u,v}(n,\infty)&=0,\qquad 0\prec_{\calS}^-n\in\ZZ_{x,y}^{\calS,-}\\
D^{++}_{u,v}(\infty,m)&=0,\qquad 0\prec^{\vee,+}m\in\ZZ_{x,y}^{\vee,+}.
\end{align*}
\item For $0\prec^+n\in\ZZ_{x,y}^+, 0\prec^{\vee,-} m\in\ZZ_{x,y}^{\vee,-}$, we have
\[
\sum_{\substack{n\triangleleft^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}D^{+-}_{u,v}(j,m)=\begin{cases}
\frac 1{m+v}(D^{+-}_{u,v}(n,m)-D^{+-}_{u,v}(\infty,m)),& m\in\ZZ_{-x-y}\\
-\frac 1{m+v}(D^{+-}_{u,v}(n,m)-D^{+-}_{u,v}(\infty,m)),& m\in\ZZ_{-x}\\
0,& m\in\ZZ\sqcup\ZZ_{-2x-y}
\end{cases}.
\]
\item For $0\prec_{\calS}^-n\in\ZZ_{x,y}^{\calS,-}, 0\prec^{\vee,-} m\in\ZZ_{x,y}^{\vee,-}$, we have
\[
-\sum_{\substack{0\prec_{\calS}^-j\triangleleft_{\calS}^-n\\j\in\ZZ_{x,y}^{\calS,-}}}\frac{\epsilon_1^{\calS,-}(j)}{j+v}D^{--}_{u,v}(j,m)=\begin{cases}
\frac 1{m+v}D^{--}_{u,v}(n,m),& m\in\ZZ_{-x-y}\\
-\frac 1{m+v}D^{--}_{u,v}(n,m),& m\in\ZZ_{-x}\\
0,& m\in\ZZ\sqcup\ZZ_{-2x-y}
\end{cases}.
\]
\item For $0\prec^+n\in\ZZ_{x,y}^+, 0\prec^{\vee,+} m\in\ZZ_{x,y}^{\vee,+}$, we have
\[
\sum_{\substack{n\triangleleft^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}D^{++}_{u,v}(j,m)=\begin{cases}
-\frac 1{m+u}D^{++}_{u,v}(n,m),& m\in\ZZ_{x+y}\\
\frac 1{m+u}D^{++}_{u,v}(n,m),& m\in\ZZ_{x}\\
0,& m\in\ZZ\sqcup\ZZ_{2x+y}
\end{cases}.
\]

\item For $0\prec^{\vee,-}m\in\ZZ_{x,y}^{\vee,-}, 0\prec^+n\in\ZZ_{x,y}^+$, we have
\[
\sum_{\substack{m\triangleleft^{\vee,-}j\\j\in\ZZ_{x,y}^{\vee,-}}}\frac{\epsilon_1^{\vee,-}(j)}{j+v}D^{+-}_{u,v}(n,j)=\begin{cases}
\frac 1{n+u}(D^{+-}_{u,v}(n,m)-D^{+-}_{u,v}(n,\infty)),& n\in\ZZ\\
-\frac 1{n+u}(D^{+-}_{u,v}(n,m)-D^{+-}_{u,v}(n,\infty)),& n\in\ZZ_{x}\\
0,& n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\]
\item For $0\prec^{\vee,-}m\in\ZZ_{x,y}^{\vee,-},0\prec_{\calS}^- n\in\ZZ_{x,y}^{\calS,-}$, we have
\[
\sum_{\substack{m\triangleleft^{\vee,-}j\\j\in\ZZ_{x,y}^{\vee,-}}}\frac{\epsilon_1^{\vee,-}(j)}{j+v}D^{--}_{u,v}(n,j)=\begin{cases}
-\frac 1{n+v}D^{--}_{u,v}(n,m),& n\in\ZZ\\
\frac 1{n+v}D^{--}_{u,v}(n,m),& n\in\ZZ_{-x}\\
0,& n\in\ZZ_{y}\sqcup\ZZ_{-x-y}
\end{cases}.
\]
\item For $0\prec^{\vee,+}m\in\ZZ_{x,y}^{\vee,+}, 0\prec^+n\in\ZZ_{x,y}^+$, we have
\[
-\sum_{\substack{0\prec^{\vee,+}j\triangleleft^{\vee,+}m\\j\in\ZZ_{x,y}^{\vee,+}}}\frac{\epsilon_1^{\vee,+}(j)}{j+u}D^{++}_{u,v}(n,j)=\begin{cases}
\frac 1{n+u}D^{++}_{u,v}(n,m),& n\in\ZZ\\
-\frac 1{n+u}D^{++}_{u,v}(n,m),& n\in\ZZ_{x}\\
0,& n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}.
\]
\end{enumerate}
\end{Lem}

\begin{Prop}[Transport relations]\label{prop:uv_vee_transport}
For nonempty indices $\bk,\bl$, we have
\begin{align*}
Z^{\vee}_{u,v}(\bk_{\to};\bl|x,y)&=Z^{\vee}_{u,v}(\bk;\bl_{\up}|x,y)\\
Z^{\vee}_{u,v}(\bk_{\up};\bl|x,y)&=Z^{\vee}_{u,v}(\bk;\bl_{\to}|x,y).
\end{align*}
\end{Prop}

For an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\xi_{\calRS}^{\vee,+}(\bk|x,y;u)&\coloneqq \zeta^{\prec^{\vee,+}}(S_{0,x}(z_{k_1,x,y}^{\vee,+}\cdots z_{k_r,x,y}^{\vee,+});u)\\
\xi_{\calRS}^{\vee,-}(\bk|x,y;v)&\coloneqq \zeta^{\prec^{\vee,-}}(S_{0,-x}(z_{k_1,x,y}^{\vee,-}\cdots z_{k_r,x,y}^{\vee,-});v)\\
\xi_{\calRS}^{\vee}(\bk|x,y;u,v)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\xi_{\calRS}^{\vee,+}(k_1,\dots,k_i|x,y;u)\xi_{\calRS}^{\vee,-}(k_r,\dots,k_{i+1}|x,y;v).
\end{align*}

\begin{Prop}[Boundary conditions]\label{prop:uv_vee_boundary}
For a nonempty index $\bk$, we have
\begin{align*}
Z^{\vee}_{u,v}(1;\bk|x,y)&=(-1)^{\wt(\bk)+1}\Gamma_{u,v}^{++}\xi_{\calRS}^{\vee}\left(\frac 1{1+Yu}\overleftarrow{(\bk_{\up})}\bigg|x,y;u,v\right).
\end{align*}
For an index $\bk$, we also have
\begin{align*}
\sum_{0\leq j}(-v)^jZ_{u,v}^{\vee}(\bk,j+1;1|x,y)&=\Gamma_{v}^{--}\xi_{\calRS}(\bk|x,y;u,v).
\end{align*}
\end{Prop}

\begin{proof}
We prove the first identity. Parts (ii), (iii), and (i) of Lemma \ref{lem:uv_vee_transport} give
\begin{align*}
\sum_{\substack{0\prec^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}D_{u,v}^{+-}(j,m)-\sum_{\substack{0\prec^-_\calS j\\j\in\ZZ_{x,y}^{\calS,-}}}\frac{\epsilon_1^{\calS,-}(j)}{j+v}D_{u,v}^{--}(j,m)&=\begin{cases}
\frac{1}{m+v}D^{+-}_{u,v}(x,m),&m\in\ZZ_{-x-y}\\
-\frac{1}{m+v}D^{+-}_{u,v}(x,m),&m\in\ZZ_{-x}\\
0,&m\in\ZZ\sqcup\ZZ_{-2x-y}
\end{cases}.
\end{align*}
Part (iv) of the same lemma gives
\begin{align*}
\sum_{\substack{0\prec^+j\\j\in\ZZ_{x,y}^+}}\frac{\epsilon_1^+(j)}{j+u}D_{u,v}^{++}(j,m)&=\begin{cases}
-\frac 1{m+u}D_{u,v}^{++}(x,m),&m\in\ZZ_{x+y}\\
\frac 1{m+u}D_{u,v}^{++}(x,m),&m\in\ZZ_{x}\\
0,&m\in\ZZ\sqcup\ZZ_{2x+y}
\end{cases}.
\end{align*}
By the explicit formula for the connector and the argument of Lemma \ref{lem:local_sum}, for $0\prec^{\vee,+}m\in\ZZ_x\sqcup\ZZ_{x+y}$ we have
\begin{align*}
D_{u,v}^{++}(x,m)&=\Gamma_{u,v}^{++}\sum_{0\leq j}(-u)^j\sum_{\substack{0\prec^{\vee,+} n_1\triangleleft^{\vee,+}\cdots\triangleleft^{\vee,+} n_j\triangleleft^{\vee,+} m\\n_1,\dots,n_j\in\ZZ_{x,y}^{\vee,+}}}\prod_{i=1}^j\frac{\epsilon_1^{\vee,+}(n_i)}{n_i+u}.
\end{align*}
Similarly, for $0\prec^{\vee,-} m\in\ZZ_{-x}\sqcup\ZZ_{-x-y}$, we have
\begin{align*}
D_{u,v}^{+-}(x,m)&=\Gamma_{u,v}^{++}\left(\sum_{0\leq j}(-u)^j\sum_{\substack{0\prec^{\vee,+} n_1\triangleleft^{\vee,+}\cdots\triangleleft^{\vee,+} n_j\\n_1,\dots,n_j\in\ZZ_{x,y}^{\vee,+}}}\prod_{i=1}^j\frac{\epsilon_1^{\vee,+}(n_i)}{n_i+u}\right)\\
&\qquad\cdot\sum_{0\leq j}u^j\sum_{\substack{m\triangleleft^{\vee,-} n_1\triangleleft^{\vee,-}\cdots\triangleleft^{\vee,-} n_j\\n_1,\dots,n_j\in\ZZ_{x,y}^{\vee,-}}}\prod_{i=1}^j\frac{\epsilon_1^{\vee,-}(n_i)}{n_i+v}.
\end{align*}
Combining these identities gives
\begin{align*}
Z^{\vee}_{u,v}(1;\bk|x,y)&=(-1)^{\wt(\bk)+1}\Gamma_{u,v}^{++}\sum_{0\leq j}(-u)^j\xi_{\calRS}^{\vee}\left(\{1\}^j, \overleftarrow{(\bk_{\up})}\bigg|x,y;u,v\right)\\
&=(-1)^{\wt(\bk)+1}\Gamma_{u,v}^{++}\xi_{\calRS}^{\vee}\left(\frac 1{1+uY}\overleftarrow{(\bk_{\up})}\bigg|x,y;u,v\right),
\end{align*}
as required. We now prove the second identity. Put
\begin{align*}
B_{u,v}^+(n)&\coloneqq \begin{cases}
\left(\frac 1{n+u}+\frac1{1-x-y+v}\right)D_{u,v}^{+-}(n,1-x-y),&n\in\ZZ\\
\left(-\frac 1{n+u}+\frac1{1-x-y+v}\right)D_{u,v}^{+-}(n,1-x-y),&n\in\ZZ_x\\
\frac1{1-x-y+v}D_{u,v}^{+-}(n,1-x-y),&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}\\
\end{cases}\\
B_{u,v}^-(n)&\coloneqq \begin{cases}
\left(-\frac 1{n+v}+\frac 1{1-x-y+v}\right)D_{u,v}^{--}(n,1-x-y),&n\in\ZZ\\
\left(\frac 1{n+v}+\frac 1{1-x-y+v}\right)D_{u,v}^{--}(n,1-x-y),&n\in\ZZ_{-x}\\
\frac 1{1-x-y+v}D_{u,v}^{--}(n,1-x-y),&n\in\ZZ_y\sqcup\ZZ_{-x-y}\\
\end{cases}.
\end{align*}
Parts (i), (v), (vi), and (vii) of Lemma \ref{lem:uv_vee_transport} give
\begin{align*}
\sum_{\substack{0\prec^{\vee,-}j\\j\in\ZZ_{x,y}^{\vee,-}}}\frac{\epsilon_1^{\vee,-}(j)}{j+v}D_{u,v}^{+-}(n,j)-\sum_{\substack{0\prec^{\vee,+}j\\j\in\ZZ_{x,y}^{\vee,+}}}\frac{\epsilon_1^{\vee,+}(j)}{j+u}D_{u,v}^{++}(n,j)&=B_{u,v}^+(n)\\
\sum_{\substack{0\prec^{\vee,-}j\\j\in\ZZ_{x,y}^{\vee,-}}}\frac{\epsilon_1^{\vee,-}(j)}{j+v}D_{u,v}^{--}(n,j)&=B_{u,v}^-(n).
\end{align*}
Next, put
\begin{align*}
a_{u,v}^+(n)&\coloneqq \sum_{0\leq j}(-v)^j\frac{\epsilon_{j+1}^+(n)}{(n+u)^{j+1}}=\begin{cases}
\frac 1{n+u+v},&n\in\ZZ\\
\frac 1{n+u-v},&n\in\ZZ_x\\
-\frac 1{n+u},&n\in\ZZ_{-y}\sqcup\ZZ_{x+y}
\end{cases}\\
a_{u,v}^-(n)&\coloneqq \sum_{0\leq j}(-v)^j\frac{(-1)^{j+1}\epsilon_{j+1}^{\calS,-}(n)}{(n+v)^{j+1}}=\begin{cases}
-\frac 1{n},&n\in\ZZ\\
-\frac 1{n+2v},&n\in\ZZ_{-x}\\
\frac 1{n+v},&n\in\ZZ_{y}\sqcup\ZZ_{-x-y}
\end{cases}.
\end{align*}
By the argument of Proposition \ref{prop:vee_boundary}, it suffices to prove the following two identities.
\begin{align*}
\sum_{\substack{n\triangleleft^+j\\j\in\ZZ_{x,y}^+}}a_{u,v}^+(j)B_{u,v}^+(j)=0,\qquad 0\preceq^+ n\\
\sum_{\substack{0\prec_\calS^- j\triangleleft_\calS^- n\\j\in\ZZ_{x,y}^{\calS,-}}}a_{u,v}^-(j)B_{u,v}^-(j)=\Gamma_v^{--},\qquad 0\prec_\calS^- n.
\end{align*}
The explicit formulas for the connectors give, for integers $j\geq 0$,
\begin{align*}
a_{u,v}^+(j+x)B_{u,v}^+(j+x)+a_{u,v}^+(j+1-y)B_{u,v}^+(j+1-y)&=0\\
a_{u,v}^+(j+x+y)B_{u,v}^+(j+x+y)+a_{u,v}^+(j+1)B_{u,v}^+(j+1)&=0\\
a_{u,v}^-(j+y)B_{u,v}^-(j+y)+a_{u,v}^-(j+1-x)B_{u,v}^-(j+1-x)&=0\\
a_{u,v}^-(j)B_{u,v}^-(j)+a_{u,v}^-(j+1-x-y)B_{u,v}^-(j+1-x-y)&=0,\qquad j\geq 1.
\end{align*}
Using this and the identity
\begin{align*}
a_{u,v}^-(1-x-y)B_{u,v}^-(1-x-y)&=\Gamma_v^{--},
\end{align*}
we obtain both identities by the argument of Proposition \ref{prop:vee_boundary}.
\end{proof}

\begin{Thm}\label{thm:uv_vee_duality}
For a nonempty index $\bk$ admissible at both ends, we have
\begin{align*}
&\xi_{\calRS}(({}_{\down}\bk_{\down})^{\vee}|x,y;u,v)\\
&=\frac{\Gamma(1+u)^2\Gamma(1+v)^2\Gamma(y+v)\Gamma(1-y+u)\Gamma(2-2x-y+2v)\Gamma(2x+y+2u-1)}{\Gamma(1-x+2v)\Gamma(x+2u)\Gamma(1-x-y+v)^2\Gamma(x+y+u)^2\Gamma(2-2x-y+v)\Gamma(2x+y+u-1)}\\
&\qquad\cdot\frac{\sin\pi(x+u-v)}{\sin\pi(2x+y+u-v)}(-1)^{\wt(\bk)+1}\sum_{0\leq n,m}(-u)^nv^m\xi_{\calRS}^{\vee}\left(\{1\}^n,\bk,\{1\}^m\bigg|x,y;u,v\right).
\end{align*}
\end{Thm}

\begin{proof}
For $j\geq 0$, applying Proposition \ref{prop:uv_vee_transport} a total of $\wt(\bk)-2+j$ times gives
\[
Z^{\vee}_{u,v}(({}_{\down}\bk_{\down})^{\vee},j+1;1|x,y)=Z^{\vee}_{u,v}(1;\{1\}^j,\overleftarrow{({}_{\down}\bk)}|x,y).
\]
Multiplying by $(-v)^j$, summing over $j\geq 0$, and applying Proposition \ref{prop:uv_vee_boundary} gives
\[
\Gamma_v^{--}\xi_{\calRS}(({}_{\down}\bk_{\down})^{\vee}|x,y;u,v)=(-1)^{\wt(\bk)}\Gamma_{u,v}^{++}\xi_{\calRS}^{\vee}\left(\frac 1{1+Yu}\bk\frac 1{1-Yv}\bigg|x,y;u,v\right),
\]
where
\begin{align*}
\frac{\Gamma_{u,v}^{++}}{\Gamma_{v}^{--}}&=-\frac{\sin\pi(x+u-v)}{\sin\pi(2x+y+u-v)}\frac{\Gamma(1+u)^2\Gamma(1+v)^2\Gamma(y+v)\Gamma(1-y+u)}{\Gamma(1-x+2v)\Gamma(x+2u)\Gamma(1-x-y+v)^2\Gamma(x+y+u)^2}\\
&\qquad\cdot\frac{\Gamma(2-2x-y+2v)\Gamma(2x+y+2u-1)}{\Gamma(2-2x-y+v)\Gamma(2x+y+u-1)}.
\end{align*}
The preceding identity gives the required equality.
\end{proof}

For an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\chi_{\calRS}^{\vee,+}(\bk|x;u)&\coloneqq \zeta(S_0((z_{k_1,x}-\delta_{k_1,1}z_1)\cdots (z_{k_r,x}-\delta_{k_r,1}z_1));u)\\
\chi_{\calRS}^{\vee}(\bk|x;u,v)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi_{\calRS}^{\vee,+}(k_1,\dots,k_i|x;u)\chi_{\calRS}^{\vee,+}(k_r,\dots,k_{i+1}|1-x;v)\\
\chi_{\calRS}^{\vee,\star}(\bk|x;u,v)&\coloneqq \sum_{\bl\preceq\bk}\chi_{\calRS}^{\vee}(\bl|x;u,v).
\end{align*}
Taking limits in Theorem \ref{thm:uv_vee_duality} gives the following result.
\begin{Cor}\label{cor:uv_vee_duality}
For a nonempty index $\bk$ admissible at both ends, we have
\begin{align*}
&\xi_{\calRS}(({}_{\down}\bk_{\down})^{\vee}|x;u,v)\\
&=\frac{\sin\pi(x+u-v)\Gamma(1+u)^2\Gamma(1+v)^2}{\pi\Gamma(x+2u)\Gamma(1-x+2v)}(-1)^{\dep(\bk)-1}\sum_{0\leq n,m}(-u)^nv^m\chi_{\calRS}^{\vee,\star}(\{1\}^n,\bk,\{1\}^m|x;u,v)\\
&\chi_{\calRS}(({}_{\down}\bk_{\down})^{\vee}|x;u,v)=\frac{\Gamma(1+u)^2\Gamma(1+v)^2}{\Gamma(x+u)^2\Gamma(1-x+v)^2}(-1)^{\wt(\bk)}\sum_{0\leq n,m}(-u)^nv^m\chi_{\calRS}^{\vee}(\{1\}^n,\bk,\{1\}^m|x;u,v).
\end{align*}
\end{Cor}

\subsection{Bilateral analogues}\label{subsec:bilateral}
For a nonempty index $\bk=(k_1,\dots,k_r)$ admissible at both ends, define
\begin{align*}
\widehat{\zeta}(\bk;t)\coloneqq \sum_{\substack{n_1<\cdots<n_r\\n_1,\dots,n_r\in\ZZ}}\frac 1{(n_1+t)^{k_1}\cdots(n_r+t)^{k_r}},
\end{align*}
with $\widehat{\zeta}(\varnothing;t)\coloneqq 1$ and $\widehat{\zeta}(1;t)\coloneqq \pi\cot\pi t$. In depth one, we also write $\widehat{\zeta}(n|t)\coloneqq\widehat{\zeta}(n;t)$ for positive integers $n$. This is the multitangent function studied by Bouillot \cite{bo}, in different notation. For a nonempty index $\bk=(k_1,\dots,k_r)$ admissible at both ends, define the bilateral analogue of $\xi(\bk|x)$ by
\begin{align*}
\widehat{\xi}(\bk|x;t)&\coloneqq \sum_{\substack{n_1\triangleleft\cdots\triangleleft n_r\\n_1,\dots,n_r\in\ZZ_{0,x}}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\xi}(n_i)}{(n_i+t)^{k_i}}\\
\widehat{\xi}^{\star}(\bk|x;t)&\coloneqq \sum_{\bl\preceq \bk}\widehat{\xi}(\bl|x;t),
\end{align*}
with $\widehat{\xi}(\varnothing|x;t)\coloneqq \widehat{\xi}^{\star}(\varnothing|x;t)\coloneqq 1$. Here $\triangleleft$ is obtained from $\prec$ by allowing equality on $\ZZ_x$. For an index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $n$, we write
\[
\xi_n^{\sh}(\bk|x)\coloneqq\xi^{\sh}(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x).
\]
For a positive integer $n$ and an index $\bk=(k_1,\dots,k_r)$ admissible at both ends, put
\begin{align*}
\widehat{\xi}_{-n}^{\sh}(\bk|x)&\coloneqq \sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}\sum_{\substack{0\leq a,b\\a+b=k_i-n}}(-1)^a\xi^{\sh}_a(k_{i-1},\dots,k_1|1-x)\xi^{\sh}_b(k_{i+1},\dots,k_r|x)\\
\widehat{\xi}_{-n}^{\sh,\star}(\bk|x)&\coloneqq \sum_{\bl\preceq \bk}\widehat{\xi}_{-n}^{\sh}(\bl|x).
\end{align*}
The following result generalizes a theorem of Bouillot \cite[Theorem 3]{bo}.

\begin{Prop}\label{prop:bouillot}
For a nonempty index $\bk$ admissible at both ends, we have
\begin{align*}
\widehat{\xi}(\bk|x;t)&=\sum_{n=1}^{\wt(\bk)}(\widehat{\xi}_{-n}^{\sh}(\bk|x)\widehat{\zeta}(n|t)+(-1)^{\wt(\bk)-\dep(\bk)}\widehat{\xi}_{-n}^{\sh,\star}(\bk|1-x)\widehat{\zeta}(n|x+t)).
\end{align*}
\end{Prop}

\begin{proof}
By definition, $\widehat{\xi}(\bk|x;t)$ is periodic in $t$ and tends to $0$ as $t\to \pm i\infty$. Thus its partial fraction decomposition has the form
\begin{align*}
\widehat{\xi}(\bk|x;t)&=\sum_{n=1}^k(c_n(x)\widehat{\zeta}(n|t)+d_n(x)\widehat{\zeta}(n|x+t)),
\end{align*}
where $k\coloneqq \wt(\bk)$. Writing $\bk=(k_1,\dots,k_r)$ and comparing the principal parts at $t=0$, we obtain
\begin{align*}
c_n(x)&=[t^{-n}]\widehat{\xi}(\bk|x;t)\\
&=\sum_{i=1}^r[t^{-n}](-1)^{k_1+\cdots+k_{i-1}}\xi(k_{i-1},\dots,k_1|1-x;-t)\frac 1{t^{k_i}}\xi(k_{i+1},\dots,k_r|x;t)\\
&=\sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}\sum_{\substack{0\leq a,b\\a+b=k_i-n}}(-1)^a\xi^{\sh}_a(k_{i-1},\dots,k_1|1-x)\xi^{\sh}_b(k_{i+1},\dots,k_r|x)\\
&=\widehat{\xi}^{\sh}_{-n}(\bk|x).
\end{align*}
Comparing the principal parts at $t=-x$ instead gives
\begin{align*}
d_n(x)&=[t^{-n}]\widehat{\xi}(\bk|x;t-x)=(-1)^{\wt(\bk)-\dep(\bk)}[t^{-n}]\widehat{\xi}^{\star}(\bk|1-x;t)=(-1)^{\wt(\bk)-\dep(\bk)}\widehat{\xi}^{\sh,\star}_{-n}(\bk|1-x),
\end{align*}
as required.
\end{proof}

For a positive integer $n$ and an index $\bk=(k_1,\dots,k_r)$, define a generalization of refined symmetric multiple zeta values by
\begin{align*}
\lambda_{\calRS,n}^{\flat}(\bk|x)&\coloneqq\sum_{\substack{0\leq a\leq b\leq r\\k_{a+1}=\cdots=k_b=1}}\frac{(-2\pi in)^{b-a}}{(b-a+1)!}(-1)^{k_{b+1}+\cdots+k_r}\lambda^{\sh}(k_1,\dots,k_a|x)\lambda^{\sh}(k_r,\dots,k_{b+1}|1-x),
\end{align*}
and put $\lambda_{\calRS}^{\flat}\coloneqq \lambda_{\calRS,1}^{\flat}$. This generalizes Hirose's representation \cite[Proposition 4]{hi1} of $\zeta_\calRS$.

\begin{Prop}\label{prop:fourier}
For a nonempty index $\bk$ admissible at both ends and for $\Im(t),\Im(x+t)>0$, we have
\begin{align*}
\widehat{\xi}(\bk|x;t)&=(2\pi i)^2\sum_{0<n}ne^{2\pi int}(\lambda_{\calRS,n}^{\flat}(\overleftarrow{({}_{\down}\bk_{\down})^{\vee}}|x)+(-1)^{\wt(\bk)-\dep(\bk)}e^{2\pi inx}\lambda_{\calRS,n}^{\flat}(\overleftarrow{({}_{\down}(\bk^{\star})_{\down})^{\vee}}|1-x))\\
&\qquad-2\pi i\widehat{\xi}_{-1}^{\sh}(\bk|x)\sum_{0<n}(1-e^{2\pi inx})e^{2\pi int}.
\end{align*}
\end{Prop}

\begin{proof}
We use the following Lipschitz formula in Proposition \ref{prop:bouillot}:
\[
\widehat{\zeta}(n|t)=-\pi i\delta_{n,1}+\frac{(-2\pi i)^n}{(n-1)!}\sum_{0<m}m^{n-1}e^{2\pi imt},\qquad n\geq 1.
\]
Substitution gives

\begin{align*}
\widehat{\xi}(\bk|x;t)&=-\pi i(\widehat{\xi}_{-1}^{\sh}(\bk|x)+(-1)^{\wt(\bk)-\dep(\bk)}\widehat{\xi}_{-1}^{\sh,\star}(\bk|1-x))\\
&\qquad-2\pi i\sum_{0<m}e^{2\pi imt}(\widehat{\xi}_{-1}^{\sh}(\bk|x)+(-1)^{\wt(\bk)-\dep(\bk)}e^{2\pi imx}\widehat{\xi}_{-1}^{\sh,\star}(\bk|1-x))\\
&\qquad+\sum_{0<m}e^{2\pi imt}\sum_{2\leq n}m^{n-1}(\widehat{\xi}_{-n}^{\sh}(\bk|x)+(-1)^{\wt(\bk)-\dep(\bk)}e^{2\pi imx}\widehat{\xi}_{-n}^{\sh,\star}(\bk|1-x))\frac{(-2\pi i)^n}{(n-1)!}.
\end{align*}
Taking $t\to i\infty$ in Proposition \ref{prop:bouillot} gives
\[
\widehat{\xi}_{-1}^{\sh}(\bk|x)+(-1)^{\wt(\bk)-\dep(\bk)}\widehat{\xi}_{-1}^{\sh,\star}(\bk|1-x)=0.
\]
Consequently, the first term is $0$, and the second term reduces to
\[
-2\pi i\widehat{\xi}_{-1}^{\sh}(\bk|x)\sum_{0<m}(1-e^{2\pi imx})e^{2\pi imt}.
\]
The third term can be written as
\begin{align*}
(-2\pi i)^2\sum_{0<m}me^{2\pi imt}\sum_{0\leq n}(\widehat{\xi}_{-n-2}^{\sh}(\bk|x)+(-1)^{\wt(\bk)-\dep(\bk)}e^{2\pi imx}\widehat{\xi}_{-n-2}^{\sh,\star}(\bk|1-x))\frac{(-2\pi im)^{n}}{(n+1)!}.
\end{align*}
Put $\bk=(k_1,\dots,k_r), \bl=(l_1,\dots,l_s)=\overleftarrow{({}_{\down}\bk_{\down})^{\vee}}$. Corollary \ref{cor:reg_duality} gives
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\widehat{\xi}_{-n-2}^{\sh}(\bk|x)\\
&=\sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}\sum_{\substack{0\leq a,b\\a+b=k_i-n-2}}(-1)^a\xi^{\sh}_a(k_{i-1},\dots,k_1|1-x)\xi^{\sh}_b(k_{i+1},\dots,k_r|x)\\
&=\sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}\sum_{\substack{0\leq a,b\\a+b=k_i-n-2}}(-1)^a\lambda^{\sh}(Y^{k_{i-1}-1}X\cdots Y^{k_1-1}XY^a|1-x)\lambda^{\sh}(Y^{k_r-1}X\cdots Y^{k_{i+1}-1}XY^b|x)\\
&=\sum_{\substack{0\leq a\leq b\leq s\\l_{a+1}=\cdots=l_b=1\\ b-a=n}}(-1)^{l_{b+1}+\cdots+l_s}\lambda^{\sh}(l_1,\dots,l_a|x)\lambda^{\sh}(l_s,\dots,l_{b+1}|1-x),
\end{align*}
\endgroup
so
\[
\sum_{0\leq n}\widehat{\xi}_{-n-2}^{\sh}(\bk|x)\frac{(-2\pi im)^{n}}{(n+1)!}=\lambda_{\calRS,m}^{\flat}(\overleftarrow{({}_{\down}\bk_{\down})^{\vee}}|x).
\]
Summing this identity over $\bl\preceq \bk$ and making the substitution $x\mapsto 1-x$ gives
\[
\sum_{0\leq n}\widehat{\xi}_{-n-2}^{\sh,\star}(\bk|1-x)\frac{(-2\pi im)^{n}}{(n+1)!}=\lambda_{\calRS,m}^{\flat}(\overleftarrow{({}_{\down}(\bk^{\star})_{\down})^{\vee}}|1-x).
\]
Together these identities prove the assertion.
\end{proof}

We extend the definition to an arbitrary index $\bk=(k_1,\dots,k_r)$ by setting
\begin{align*}
\widehat{\xi}(\bk|x;t)&\coloneqq\sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}\xi(k_{i-1},\dots,k_1|1-x;-t)\frac 1{t^{k_i}}\xi(k_{i+1},\dots,k_r|x;t)\\
&\qquad+\sum_{i=0}^r(-1)^{k_1+\cdots+k_i}\xi(k_i,\dots,k_1|1-x;-t)\xi(k_{i+1},\dots,k_r|x;t)\\
\widehat{\xi}^\star(\bk|x;t)&\coloneqq\sum_{\bl\preceq \bk}\widehat{\xi}(\bl|x;t).
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\widehat{\lambda}^+(\bk|x;t)&\coloneqq \sum_{\substack{n_1\prec\cdots\prec n_r\\ n_1,\dots,n_r\in\ZZ_{0,1-x}}}\prod_{j=1}^r\frac{\epsilon_{k_j}^{\lambda,+}(n_j)}{(n_j+t)^{k_j}}\\
\widehat{\chi}^+(\bk|x;t)&\coloneqq \sum_{\substack{n_1\triangleleft\cdots\triangleleft n_r\\ n_1,\dots,n_r\in\ZZ_{0,x}}}\prod_{j=1}^r\frac{\epsilon_{k_j}^{\chi,+}(n_j)}{(n_j+t)^{k_j}}\\
\widehat{\lambda}^{+,\star}(\bk|x;t)&\coloneqq \widehat{\lambda}^+(\bk^\star|x;t),\quad \widehat{\chi}^{+,\star}(\bk|x;t)\coloneqq \widehat{\chi}^{+}(\bk^\star|x;t).
\end{align*}
Using these definitions, for an index $\bk=(k_1,\dots,k_r)$ put
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\widehat{\lambda}(\bk|x;t)&\coloneqq\sum_{0\leq i\leq j\leq r}(-1)^{k_1+\cdots+k_i+i+r-j}\lambda^-(k_1,\dots,k_i|x)\widehat{\lambda}^+(k_{i+1},\dots,k_j|1-x;t)\lambda^{-}(k_r,\dots,k_{j+1}|1-x)\\
\widehat{\chi}(\bk|x;t)&\coloneqq\sum_{0\leq i\leq j\leq r}(-1)^{k_{j+1}+\cdots+k_r}\chi^-(k_1,\dots,k_i|x)\widehat{\chi}^+(k_{i+1},\dots,k_j|1-x;t)\chi^{-}(k_r,\dots,k_{j+1}|1-x)\\
\widehat{\xi}_{\calRS}(\bk|x;t)&\coloneqq \sum_{0\leq i\leq j\leq r}(-1)^{k_{i+1}+\cdots+k_r-j+i}\xi(k_1,\dots,k_i|x)\widehat{\xi}^{\star}(k_{i+1},\dots,k_j|1-x;t)\xi(k_r,\dots,k_{j+1}|1-x)\\
\widehat{\lambda}_{\calRS}(\bk|x;t)&\coloneqq \sum_{0\leq i\leq j\leq r}(-1)^{k_{i+1}+\cdots+k_r-j+i}\lambda^+(k_1,\dots,k_i|x)\widehat{\chi}^{+,\star}(k_{i+1},\dots,k_j|x;t)\lambda^+(k_r,\dots,k_{j+1}|1-x)\\
\widehat{\chi}_{\calRS}(\bk|x;t)&\coloneqq \sum_{0\leq i\leq j\leq r}(-1)^{k_{i+1}+\cdots+k_r-j+i}\chi^+(k_1,\dots,k_i|x)\widehat{\lambda}^{+,\star}(k_{i+1},\dots,k_j|x;t)\chi^+(k_r,\dots,k_{j+1}|1-x)\\
\widehat{\lambda}^\star(\bk|x;t)&\coloneqq \widehat{\lambda}(\bk^\star|x;t),\quad \widehat{\chi}^\star(\bk|x;t)\coloneqq \widehat{\chi}(\bk^\star|x;t).
\end{align*}
\endgroup

\begin{Lem}\label{lem:vee_limit}
The following assertions hold.
\begin{enumerate}[(i)]
\item For an index $\bk$ admissible at both ends, we have
\begin{align*}
\lim_{N\to\infty}\xi_{\calRS}^{\vee}(\bk|t+N,x)=(-1)^{\wt(\bk)-\dep(\bk)}\widehat{\xi}^{\star}(\bk|x;t)\\
\lim_{N\to\infty}\xi_{\calRS}^{\vee}(\bk|t-N,x-t+N)=(-1)^{\wt(\bk)-\dep(\bk)}\widehat{\lambda}^{\star}(\bk|x;t),
\end{align*}
where $N$ runs through the positive integers.
\item For an index $\bk$, we have
\begin{align*}
\lim_{N\to\infty}\xi_{\calRS}(\bk|t+N,x)&=\widehat{\lambda}_\calRS(\bk|x;t)\\
\lim_{N\to\infty}\xi_{\calRS}(\bk|t-N,x-t+N)&=\widehat{\chi}_\calRS(\bk|x;t),
\end{align*}
where $N$ runs through the positive integers.
\item For an index $\bk$, we have
\begin{align*}
\lim_{t\to i\infty}\widehat{\lambda}_\calRS(\bk|x;t)&=\lambda_{\calRS}(\bk|x)\\
\lim_{t\to i\infty}\widehat{\chi}_\calRS(\bk|x;t)&=\chi_{\calRS}(\bk|x).
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
First, for a positive integer $k$, we have
\begin{align*}
z_{k,t+N,x}^{\vee,+}&=z_{k,t+x+N}+(-1)^{k-1}z_{k,t+N}-\delta_{k,1}(z_1+z_{1,2t+x+2N})\\
z_{k,t+N,x}^{\vee,-}&=z_{k,-t-x-N}+(-1)^{k-1}z_{k,-t-N}-\delta_{k,1}(z_1+z_{1,-2t-x-2N}).
\end{align*}
Thus, for a nonempty index $\bk=(k_1,\dots,k_r)$ satisfying $k_1\geq 2$, we have
\begin{align*}
\lim_{N\to\infty}\xi_{\calRS}^{\vee,+}(\bk|t+N,x)=0
\end{align*}
and
\begin{align*}
\lim_{N\to\infty}\xi_{\calRS}^{\vee,-}(\bk|t+N,x)&=\lim_{N\to\infty}\sum_{\substack{0\prec^{\vee,-} n_1\triangleleft^{\vee,-}\cdots\triangleleft^{\vee,-} n_r\\n_1,\dots,n_r\in\ZZ_{t+N,x}^{\vee,-}}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\vee,-}(n_i)}{n_i^{k_i}}\\
&=\lim_{N\to\infty}\sum_{\substack{-N\prec^{\vee,-} n_1\triangleleft^{\vee,-}\cdots\triangleleft^{\vee,-} n_r\\n_1,\dots,n_r\in\ZZ_{t,x}^{\vee,-}}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\vee,-}(n_i)}{(n_i+\eta(n_i)N)^{k_i}}\\
&=\sum_{\substack{n_1\triangleleft^{\vee,-}\cdots\triangleleft^{\vee,-} n_r\\n_1,\dots,n_r\in\ZZ_{-t}\sqcup\ZZ_{-t-x}}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\vee,-}(n_i)}{n_i^{k_i}}\\
&=(-1)^{\dep(\bk)}\widehat{\xi}^{\star}(\overleftarrow{\bk}|x;t),
\end{align*}
which give the first identity in (i). Here, for $n\in\ZZ_{t,x}^{\vee,-}$, we set
\[
\eta(n)\coloneqq \begin{cases}
1,& n\in\ZZ\\
-1,& n\in\ZZ_{-2t-x}\\
0,& n\in\ZZ_{-t}\sqcup\ZZ_{-t-x}
\end{cases}.
\]
Next, for a positive integer $k$, we have
\begin{align*}
z_{k,t-N,x-t+N}^{\vee,+}&=z_{k,x}+(-1)^{k-1}z_{k,t-N}-\delta_{k,1}(z_1+z_{1,t+x-N})\\
z_{k,t-N,x-t+N}^{\vee,-}&=z_{k,-x}+(-1)^{k-1}z_{k,-t+N}-\delta_{k,1}(z_1+z_{1,-t-x+N}).
\end{align*}
For a nonempty index $\bk=(k_1,\dots,k_r)$ satisfying $k_1\geq 2$, consider
\begin{align*}
\lim_{N\to\infty}\xi_{\calRS}^{\vee,+}(\bk|t-N,x-t+N)&=\lim_{N\to\infty}\sum_{\substack{0\prec^{\vee,+} n_1\triangleleft^{\vee,+}\cdots\triangleleft^{\vee,+} n_r\\n_1,\dots,n_r\in\ZZ_{t-N,x-t+N}^{\vee,+}}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\vee,+}(n_i)}{n_i^{k_i}}.
\end{align*}
On the right-hand side, take the smallest $n_{j+1}$ belonging to $\ZZ_{t-N}\sqcup\ZZ_{t+x-N}$. Then
\begin{align*}
\lim_{N\to\infty}\xi_{\calRS}^{\vee,+}(\bk|t-N,x-t+N)&=\sum_{j=0}^r\lim_{N\to\infty}\sum_{\substack{0\prec^{\vee,+} n_1\triangleleft^{\vee,+}\cdots\triangleleft^{\vee,+} n_r\\n_1,\dots,n_r\in\ZZ_{t-N,x-t+N}^{\vee,+}\\n_1,\dots,n_j\notin \ZZ_{t-N}\sqcup\ZZ_{t+x-N}, n_{j+1}\in\ZZ_{t-N}\sqcup\ZZ_{t+x-N}}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\vee,+}(n_i)}{n_i^{k_i}},
\end{align*}
with the formal convention $n_{r+1}\coloneqq t-N\in\ZZ_{t-N}\sqcup\ZZ_{t+x-N}$. Set $n_0\coloneqq 0$. For $0\leq j\leq r$ and fixed $n_j$, we obtain
\begin{align*}
\lim_{N\to\infty}\sum_{\substack{n_j\triangleleft^{\vee,+}n_{j+1}\triangleleft^{\vee,+}\cdots\triangleleft^{\vee,+} n_r\\n_{j+1},\dots,n_r\in\ZZ_{t-N,x-t+N}^{\vee,+}\\n_{j+1}\in\ZZ_{t-N}\sqcup\ZZ_{t+x-N}}}\prod_{i=j+1}^r\frac{\epsilon_{k_i}^{\vee,+}(n_i)}{n_i^{k_i}}&=\lim_{N\to\infty}\sum_{\substack{n_j-N\triangleleft^{\vee,+}n_{j+1}\triangleleft^{\vee,+}\cdots\triangleleft^{\vee,+} n_r\\n_{j+1},\dots,n_r\in\ZZ_{t,x-t}^{\vee,+}\\n_{j+1}\in\ZZ_{t}\sqcup\ZZ_{t+x}}}\prod_{i=j+1}^r\frac{\epsilon_{k_i}^{\vee,+}(n_i)}{(n_i+\eta(n_i)N)^{k_i}}\\
&=\sum_{\substack{n_{j+1}\triangleleft^{\vee,+}\cdots\triangleleft^{\vee,+} n_r\\n_{j+1},\dots,n_r\in\ZZ_{t}\sqcup\ZZ_{t+x}}}\prod_{i=j+1}^r\frac{\epsilon_{k_i}^{\vee,+}(n_i)}{n_i^{k_i}}\\
&=(-1)^{k_{j+1}+\cdots+k_r-r+j}\widehat{\lambda}^{+,\star}(k_{j+1},\dots,k_r|1-x;t),
\end{align*}
where, for $n\in\ZZ_{t,x-t}^{\vee,+}$,
\[
\eta(n)\coloneqq \begin{cases}
1,&n\in\ZZ\sqcup\ZZ_x\\
0,&n\in\ZZ_t\sqcup\ZZ_{t+x}
\end{cases}.
\]
Hence
\begin{align*}
&\lim_{N\to\infty}\xi_{\calRS}^{\vee,+}(\bk|t-N,x-t+N)\\
&=\sum_{j=0}^r(-1)^{k_{j+1}+\cdots+k_r-r+j}\widehat{\lambda}^{+,\star}(k_{j+1},\dots,k_r|1-x;t)\lim_{N\to\infty}\sum_{\substack{0\prec^{\vee,+} n_1\triangleleft^{\vee,+}\cdots\triangleleft^{\vee,+} n_j\\n_1,\dots,n_j\in\ZZ_{t-N,x-t+N}^{\vee,+}\\n_1,\dots,n_j\notin \ZZ_{t-N}\sqcup\ZZ_{t+x-N}}}\prod_{i=1}^j\frac{\epsilon_{k_i}^{\vee,+}(n_i)}{n_i^{k_i}}\\
&=\sum_{j=0}^r(-1)^{k_{j+1}+\cdots+k_r-r+j}\widehat{\lambda}^{+,\star}(k_{j+1},\dots,k_r|1-x;t)\chi^-(k_1,\dots,k_j|x).
\end{align*}
We also have
\begin{align*}
\lim_{N\to\infty}\xi_{\calRS}^{\vee,-}(\bk|t-N,x-t+N)&=\chi^-(\bk|1-x).
\end{align*}
Combining these gives the desired identity. For (ii), we have, for every positive integer $k$,
\begin{align*}
z_{k,t+N,x}^+&=z_k+(-1)^{k-1}z_{k,t+N}-\delta_{k,1}(z_{1,1-x}+z_{1,t+x+N})\\
z_{k,t+N,x}^{\calS,-}&=z_k+(-1)^{k-1}z_{k,-t-N}-\delta_{k,1}(z_{k,x}+z_{k,-t-x-N})\\
z_{k,t-N,x-t+N}^+&=z_k+(-1)^{k-1}z_{k,t-N}-\delta_{k,1}(z_{1,1-x+t-N}+z_{1,x})\\
z_{k,t-N,x-t+N}^{\calS,-}&=z_k+(-1)^{k-1}z_{k,-t+N}-\delta_{k,1}(z_{1,x-t+N}+z_{k,-x}).
\end{align*}
Hence, as in (i), for an index $\bk=(k_1,\dots,k_r)$ we obtain
\begin{align*}
\lim_{N\to\infty}\xi^+(\bk|t+N,x)&=\lambda^+(\bk|x)\\
\lim_{N\to\infty}\xi^-_{\calRS}(\bk|t+N,x)&=\sum_{i=0}^r(-1)^{r-i}\lambda^+(k_1,\dots,k_i|1-x)\widehat{\chi}^{+,\star}(k_r,\dots,k_{i+1}|x;t)\\
\lim_{N\to\infty}\xi^+(\bk|t-N,x-t+N)&=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r-r+i}\chi^+(k_1,\dots,k_i|x)\widehat{\lambda}^{+,\star}(k_{i+1},\dots,k_r|x;t)\\
\lim_{N\to\infty}\xi^-_{\calRS}(\bk|t-N,x-t+N)&=\chi^+(\bk|1-x).
\end{align*}
These identities give the assertion. For (iii), first observe that for every nonempty index $\bk$ with at least one entry greater than or equal to $2$, we have
\[
\lim_{t\to i\infty}\widehat{\chi}^+(\bk|x;t)=0.
\]
Now let $n$ be a positive integer. When $\bk=(\{1\}^n)$, the terms without merged entries in the harmonic product give the leading contribution, and as $t\to i\infty$ we have
\[
\widehat{\chi}^+(\{1\}^n|x;t)=\frac 1{n!}\widehat{\chi}^+(1|x;t)^n+o(1)
\]
and
\[
\lim_{t\to i\infty}\widehat{\chi}^+(1|x;t)=0.
\]
Hence
\[
\lim_{t\to i\infty}\widehat{\chi}^+(\{1\}^n|x;t)=0.
\]
Thus $\lim_{t\to i\infty}\widehat{\chi}^+(\bk|x;t)=0$ for every nonempty index $\bk$, giving the first identity. The proof of the second is similar.
\end{proof}

\begin{Thm}\label{thm:bilateral_duality}
For a nonempty index $\bk$ admissible at both ends, we have
\begin{align*}
\left(\frac{\pi^2}{\sin^2\pi(x+t)}-\frac{\pi^2}{\sin^2\pi t}\right)\widehat{\lambda}_{\calRS}(({}_\down\bk_\down)^{\vee}|x;t)&=(-1)^{\dep(\bk)}\widehat{\xi}^{\star}(\bk|x;t)\\
\left(\frac{\pi^2}{\sin^2\pi x}-\frac{\pi^2}{\sin^2\pi t}\right)\widehat{\chi}_{\calRS}(({}_\down\bk_\down)^{\vee}|x;t)&=(-1)^{\dep(\bk)}\widehat{\lambda}^{\star}(\bk|x;t).
\end{align*}
\end{Thm}

\begin{proof}
We prove the first identity. For a nonnegative integer $N$, replace $(x,y)$ by $(t+N,x)$ in the first identity of Theorem \ref{thm:vee_duality} to obtain
\[
\left(\frac{\pi^2}{\sin^2\pi(x+t)}-\frac{\pi^2}{\sin^2\pi t}\right)\xi_{\calRS}(({}_{\down}\bk_{\down})^{\vee}|t+N,x)=(-1)^{\wt(\bk)}\xi_\calRS^{\vee}(\bk|t+N,x).
\]
Taking $N\to\infty$ and using the first identities in parts (i) and (ii) of Lemma \ref{lem:vee_limit} proves the claim. For the second identity, let $N$ be a nonnegative integer and replace $(x,y)$ by $(t-N,x-t+N)$ in the first identity of Theorem \ref{thm:vee_duality}. Then
\[
\left(\frac{\pi^2}{\sin^2\pi x}-\frac{\pi^2}{\sin^2\pi t}\right)\xi_{\calRS}(({}_{\down}\bk_{\down})^{\vee}|t-N,x-t+N)=(-1)^{\wt(\bk)}\xi_\calRS^{\vee}(\bk|t-N,x-t+N).
\]
Taking $N\to\infty$ and using the second identities in parts (i) and (ii) of Lemma \ref{lem:vee_limit} proves the claim.
\end{proof}

\begin{Prop}\label{prop:lamrs_flat}
For a nonempty index $\bk$ admissible at both ends, we have
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\lambda_{\calRS}(({}_\down\bk_\down)^{\vee}|x)&=\frac{\lambda_{\calRS}^{\flat}(({}_{\down}\bk_{\down})^{\vee}|x)+(-1)^{\wt(\bk)-\dep(\bk)}e^{2\pi ix}\lambda_{\calRS}^{\flat}(({}_{\down}(\bk^\star)_{\down})^{\vee}|1-x)}{1-e^{2\pi ix}}+\frac{(-1)^{\wt(\bk)}}{2\pi i}\widehat{\xi}_{-1}^{\sh}(\bk|1-x).
\end{align*}
\endgroup
\end{Prop}

\begin{proof}
By Proposition \ref{prop:fourier} and Theorem \ref{thm:bilateral_duality}, when $\Im(t),\Im(x+t)>0$ we have
\begin{align*}
&\left(\frac{\pi^2}{\sin^2\pi(x+t)}-\frac{\pi^2}{\sin^2\pi t}\right)\widehat{\lambda}_{\calRS}(({}_\down\bk_\down)^{\vee}|x;t)\\
&=(2\pi i)^2\sum_{0<n}ne^{2\pi int}((-1)^{\dep(\bk)}\lambda_{\calRS,n}^{\flat}(\overleftarrow{({}_{\down}(\bk^\star)_{\down})^{\vee}}|x)+(-1)^{\wt(\bk)}e^{2\pi inx}\lambda_{\calRS,n}^{\flat}(\overleftarrow{({}_{\down}\bk_{\down})^{\vee}}|1-x))\\
&\qquad-2\pi i(-1)^{\dep(\bk)}\widehat{\xi}_{-1}^{\sh,\star}(\bk|x)\sum_{0<n}(1-e^{2\pi inx})e^{2\pi int}.
\end{align*}
Multiplying both sides by $e^{-2\pi it}$ and taking $t\to i\infty$ gives
\begin{align*}
&(2\pi i)^2(e^{2\pi ix}-1)\lim_{t\to i\infty}\widehat{\lambda}_{\calRS}(({}_\down\bk_\down)^{\vee}|x;t)\\
&=(2\pi i)^2((-1)^{\dep(\bk)}\lambda_{\calRS}^{\flat}(\overleftarrow{({}_{\down}(\bk^\star)_{\down})^{\vee}}|x)+(-1)^{\wt(\bk)}e^{2\pi ix}\lambda_{\calRS}^{\flat}(\overleftarrow{({}_{\down}\bk_{\down})^{\vee}}|1-x))\\
&\qquad-2\pi i(1-e^{2\pi ix})(-1)^{\dep(\bk)}\widehat{\xi}_{-1}^{\sh,\star}(\bk|x).
\end{align*}
Applying the first identity in Lemma \ref{lem:vee_limit} (iii) to the left-hand side and dividing both sides by $(2\pi i)^2(e^{2\pi ix}-1)$ gives
\begin{align*}
\lambda_{\calRS}(({}_\down\bk_\down)^{\vee}|x)&=\frac{(-1)^{\dep(\bk)}\lambda_{\calRS}^{\flat}(\overleftarrow{({}_{\down}(\bk^\star)_{\down})^{\vee}}|x)+(-1)^{\wt(\bk)}e^{2\pi ix}\lambda_{\calRS}^{\flat}(\overleftarrow{({}_{\down}\bk_{\down})^{\vee}}|1-x)}{e^{2\pi ix}-1}\\
&\qquad+\frac{1}{2\pi i}(-1)^{\dep(\bk)}\widehat{\xi}_{-1}^{\sh,\star}(\bk|x).
\end{align*}
Replace $\bk$ by $\overleftarrow{\bk}$, use the reversal formula for $\lambda_{\calRS}$, and then replace $x$ by $1-x$. This gives
\begin{align*}
&\lambda_{\calRS}(({}_\down\bk_\down)^{\vee}|x)\\
&=\frac{\lambda_{\calRS}^{\flat}(({}_{\down}\bk_{\down})^{\vee}|x)+(-1)^{\wt(\bk)-\dep(\bk)}e^{2\pi ix}\lambda_{\calRS}^{\flat}(({}_{\down}(\bk^\star)_{\down})^{\vee}|1-x)}{1-e^{2\pi ix}}+\frac{1}{2\pi i}(-1)^{\wt(\bk)-\dep(\bk)}\widehat{\xi}_{-1}^{\sh,\star}(\overleftarrow{\bk}|1-x).
\end{align*}
The relation between residues given by Proposition \ref{prop:bouillot} yields
\[
(-1)^{\wt(\bk)-\dep(\bk)}\widehat{\xi}_{-1}^{\sh,\star}(\overleftarrow{\bk}|1-x)=-\widehat{\xi}_{-1}^{\sh}(\overleftarrow{\bk}|x).
\]
Taking residues in the reversal formula
\[
\widehat{\xi}(\overleftarrow{\bk}|x;t)=(-1)^{\wt(\bk)}\widehat{\xi}(\bk|1-x;-t)
\]
gives
\[
\widehat{\xi}_{-1}^{\sh}(\overleftarrow{\bk}|x)=-(-1)^{\wt(\bk)}\widehat{\xi}_{-1}^{\sh}(\bk|1-x),
\]
as required.
\end{proof}

We now prove Theorem \ref{thm:sym_kawashima}.
\begin{proof}[Proof of Theorem \ref{thm:sym_kawashima}]
By definition, $\widehat{\xi}$ satisfies the harmonic relation, and $\bk\mapsto (-1)^{\dep(\bk)}\bk^{\star}$ is a homomorphism for the harmonic product. Thus, for nonempty indices $\bk,\bl$ admissible at both ends, the first identity of Theorem \ref{thm:bilateral_duality} gives
\begin{align*}
\left(\frac{\pi^2}{\sin^2\pi(x+t)}-\frac{\pi^2}{\sin^2\pi t}\right)\widehat{\lambda}_\calRS(({}_\down\bk_\down)^{\vee}|x;t)\widehat{\lambda}_\calRS(({}_\down\bl_\down)^{\vee}|x;t)&=\widehat{\lambda}_\calRS(({}_\down(\bk*\bl)_\down)^{\vee}|x;t).
\end{align*}
Taking $t\to i\infty$ yields
\begin{align*}
\lambda_\calRS(({}_\down(\bk*\bl)_\down)^{\vee}|x)&=\lim_{t\to i\infty}\left(\frac{\pi^2}{\sin^2\pi(x+t)}-\frac{\pi^2}{\sin^2\pi t}\right)\widehat{\lambda}_\calRS(({}_\down\bk_\down)^{\vee}|x;t)\widehat{\lambda}_\calRS(({}_\down\bl_\down)^{\vee}|x;t)=0,
\end{align*}
as required.
\end{proof}

We conjecture the following analogue of Theorem \ref{thm:bilateral_duality}.
\begin{Conj}
For a nonempty index $\bk$ admissible at both ends, we have
\begin{align*}
&-\frac{\pi^2\sin^2\pi(x-t)}{\sin^2\pi t\sin\pi x\sin\pi(x-2t)}\widehat{\xi}_{\calRS}(({}_\down\bk_\down)^{\vee}|x;t)\\
&=(-1)^{\dep(\bk)}\widehat{\chi}^{\star}(\bk|x;t)-\frac{2\pi^2\sin\pi t\cos\pi(x-t)}{\sin^2\pi x\sin\pi(x-2t)}\xi_{\calRS}(({}_{\down}\bk_{\down})^{\vee}|x).
\end{align*}
\end{Conj}

Is there a two-variable extension that unifies this conjecture and Theorem \ref{thm:bilateral_duality}?

We now derive analogues of Bouillot's theorem for $\widehat{\lambda},\widehat{\chi}$. For a nonnegative integer $n$, an index $\bk=(k_1,\dots,k_r)$, and $f\in\{\lambda,\chi\}$, define
\begin{align*}
\lambda_{\alt}^+(\bk|x)&\coloneqq \zeta((z_{k_1,x}-\delta_{k_1,1}z_1)\cdots(z_{k_r,x}-\delta_{k_r,1}z_1))\\
\lambda^{+,*}_n(\bk|x)&\coloneqq[t^n]\lambda^{+}(\bk|x;t),\quad \chi^{+,*}_n(\bk|x)\coloneqq[t^n]\chi^{+}(\bk|x;t)\\
\widehat{f}^{+,*}_{-n}(\bk|x)&\coloneqq\sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}\sum_{\substack{0\leq a,b\\a+b=k_i-n}}(-1)^af_{a}^{+,*}(k_{i-1},\dots,k_1|1-x)f_{b}^{+,*}(k_{i+1},\dots,k_r|x)\\
\widehat{\lambda}^{+}_{\alt,-1}(\bk|x)&\coloneqq\sum_{\substack{1\leq i\leq r\\k_i=1}}(-1)^{k_1+\cdots+k_{i-1}}\lambda_{\alt}^{+}(k_{i-1},\dots,k_1|x)\lambda_{\alt}^{+}(k_{i+1},\dots,k_r|1-x)\\
\widehat{\chi}^{+}_{\alt,-n}(\bk|x)&\coloneqq\sum_{\substack{0\leq i\leq j\leq r\\j-i=n\\k_{i+1}=\cdots=k_j=1}}(-1)^{k_1+\cdots+k_{i}}\chi^{-}(k_i,\dots,k_1|x)\chi^-(k_{j+1},\dots,k_r|1-x).
\end{align*}
We have the following result.
\begin{Prop}\label{prop:plus_bouillot}
For a nonempty index $\bk$, we have
\begin{align*}
\widehat{\lambda}^+(\bk|x;t)&=\sum_{n=1}^{\wt(\bk)}\widehat{\lambda}_{-n}^{+,*}(\bk|x)\widehat{\zeta}(n|t)-\widehat{\lambda}_{\alt,-1}^{+}(\bk|1-x)\widehat{\zeta}(1|1-x+t)\\
\widehat{\chi}^+(\bk|x;t)&=\sum_{n=1}^{\wt(\bk)}\widehat{\chi}_{-n}^{+,*}(\bk|x)\widehat{\zeta}(n|t)+\sum_{n=1}^{\dep(\bk)}(-1)^n\widehat{\chi}_{\alt,-n}^{+}(\bk|x)\widehat{\zeta}(n|x+t).
\end{align*}
\end{Prop}

\begin{proof}
By the argument in the proof of Lemma \ref{lem:vee_limit} (iii), for a nonempty index $\bk$, we have
\[
\lim_{t\to \pm i\infty}\widehat{\lambda}^+(\bk|x;t)=\lim_{t\to \pm i\infty}\widehat{\chi}^+(\bk|x;t)=0.
\]
Setting $k=\wt(\bk)$, we obtain partial fraction decompositions of the form
\begin{align*}
\widehat{\lambda}^+(\bk|x;t)&=\sum_{n=1}^kc_n^\lambda(x)\widehat{\zeta}(n|t)+d_1^\lambda(x)\widehat{\zeta}(1|1-x+t)\\
\widehat{\chi}^+(\bk|x;t)&=\sum_{n=1}^kc_n^\chi(x)\widehat{\zeta}(n|t)+\sum_{n=1}^rd_n^\chi(x)\widehat{\zeta}(n|x+t).
\end{align*}
Comparing the principal parts at $t=0$ gives, for every positive integer $n$,
\begin{align*}
c_n^\lambda(x)&=[t^{-n}]\widehat{\lambda}^+(\bk|x;t)\\
&=\sum_{i=1}^r[t^{-n}](-1)^{k_1+\cdots+k_{i-1}}\lambda^+(k_{i-1},\dots,k_1|1-x;-t)\frac 1{t^{k_i}}\lambda^+(k_{i+1},\dots,k_r|x;t)\\
&=\sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}\sum_{\substack{0\leq a,b\\a+b=k_i-n}}(-1)^a\lambda^{+,*}_a(k_{i-1},\dots,k_1|1-x)\lambda_b^{+,*}(k_{i+1},\dots,k_r|x)\\
&=\widehat{\lambda}_{-n}^{+,*}(\bk|x).
\end{align*}
Similarly,
\[
c_n^\chi(x)=\widehat{\chi}_{-n}^{+,*}(\bk|x).
\]
For $\widehat{\lambda}^+$, comparing the principal parts at $t=x-1$ gives
\begin{align*}
d_1^{\lambda}(x)&=[t^{-1}]\widehat{\lambda}^+(\bk|x;t-1+x)\\
&=-\sum_{\substack{1\leq i\leq r\\k_i=1}}(-1)^{k_1+\cdots+k_{i-1}}\lambda_{\alt}^{+}(k_{i-1},\dots,k_1|1-x)\lambda_{\alt}^{+}(k_{i+1},\dots,k_r|x)\\
&=-\widehat{\lambda}^{+}_{\alt,-1}(\bk|1-x).
\end{align*}
For $\widehat{\chi}^+$, comparing the principal parts at $t=-x$ gives, with the formal convention $k_0,k_{r+1}>1$,
\begin{align*}
&d_n^{\chi}(x)\\
&=[t^{-n}]\widehat{\chi}^+(\bk|x;t-x)\\
&=\sum_{\substack{0\leq a\leq b\leq r\\k_{a+1}=\cdots=k_b=1}}[t^{-n}](-1)^{k_1+\cdots+k_a}\widetilde{\chi}^-(k_a,\dots,k_1|x;-t)\frac{(-1)^{b-a}}{t^{b-a}}\widetilde{\chi}^-(k_{b+1},\dots,k_r|1-x;t)\\
&=\sum_{\substack{0\leq I\leq J\leq r\\k_{I+1}=\cdots=k_J=1\\k_I,k_{J+1}>1}}[t^{J-I-n}](-1)^{k_1+\cdots+k_I+J-I}\\
&\qquad\cdot \sum_{0\leq c,d}t^c\widetilde{\chi}^-(\{1\}^c,k_I,\dots,k_1|x;-t)(-t)^d\widetilde{\chi}^-(\{1\}^d,k_{J+1},\dots,k_r|1-x;t),\qquad a=I+c,b=J-d\\
&=\sum_{\substack{0\leq I\leq J\leq r\\k_{I+1}=\cdots=k_J=1\\k_I,k_{J+1}>1}}(-1)^{k_1+\cdots+k_I+J-I}\sum_{\substack{0\leq c,d\\c+d=J-I-n}}(-1)^d\chi^-(\{1\}^c,k_I,\dots,k_1|x)\chi^-(\{1\}^d,k_{J+1},\dots,k_r|1-x)\\
&=(-1)^n\sum_{\substack{0\leq i\leq j\leq r\\k_{i+1}=\cdots=k_j=1\\j-i=n}}(-1)^{k_1+\cdots+k_i}\chi^-(k_i,\dots,k_1|x)\chi^-(k_{j+1},\dots,k_r|1-x)\\
&=(-1)^n\widehat{\chi}^{+}_{\alt,-n}(\bk|x),
\end{align*}
as required.
\end{proof}

Let $f\in\{\lambda,\chi\}$. For a nonnegative integer $n$ and an index $\bk=(k_1,\dots,k_r)$, put
\begin{align*}
f_n^{\sh}(\bk|x)&\coloneqq f^{\sh}(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x)\\
\widehat{f}^{\sh}_{-n}(\bk|x)&\coloneqq \sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}\sum_{\substack{0\leq a,b\\a+b=k_i-n}}(-1)^af_a^{\sh}(k_{i-1},\dots,k_1|x)f_b^{\sh}(k_{i+1},\dots,k_r|1-x).
\end{align*}
Using the regularized $\chi^-$, we extend the definition of $\chi_{\calRS}^{\vee}$ to arbitrary indices. For an index $\bk=(k_1,\dots,k_r)$, put
\begin{align*}
\chi_{\calRS}^{\vee}(\bk|x)&\coloneqq\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^-(k_1,\dots,k_i|x)\chi^-(k_r,\dots,k_{i+1}|1-x).
\end{align*}
For a nonnegative integer $n$, set
\begin{align*}
\widehat{\chi}_{\calRS,-n}^{\vee}(\bk|x)&\coloneqq\sum_{\substack{0\leq i\leq j\leq r\\j-i=n\\k_{i+1}=\cdots=k_j=1}}\chi_{\calRS}^{\vee}(k_1,\dots,k_i|x)\chi_{\calRS}^{\vee}(k_{j+1},\dots,k_r|x).
\end{align*}

\begin{Prop}\label{prop:lambda_bouillot}
For a nonempty index $\bk$ admissible at both ends, we have
\begin{align*}
\widehat{\lambda}(\bk|x;t)&=(-1)^{\wt(\bk)-\dep(\bk)}\chi^{\vee,\star}_{\calRS}(\bk|x)+\sum_{n=2}^{\wt(\bk)}\widehat{\lambda}^{\sh}_{-n}(\bk|x)\widehat{\zeta}(n|t)\\
\widehat{\chi}(\bk|x;t)&=\chi^{\vee}_{\calRS}(\bk|x)+\sum_{n=1}^{\wt(\bk)}\widehat{\chi}^{\sh}_{-n}(\bk|x)\widehat{\zeta}(n|t)+\sum_{n=1}^{\dep(\bk)}(-1)^n\widehat{\chi}^{\vee}_{\calRS,-n}(\bk|x)\widehat{\zeta}(n|1-x+t).
\end{align*}
\end{Prop}

\begin{proof}
Let $\bk=(k_1,\dots,k_r)$ be a nonempty index admissible at both ends. We prove the first identity. By definition,
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\widehat{\lambda}(\bk|x;t)&=(-1)^r\sum_{i=0}^r(-1)^{k_1+\cdots+k_i}\lambda^-(k_1,\dots,k_i|x)\lambda^-(k_r,\dots,k_{i+1}|1-x)\\
&\qquad+\sum_{0\leq i<j\leq r}(-1)^{k_1+\cdots+k_i+i+r-j}\lambda^-(k_1,\dots,k_i|x)\widehat{\lambda}^+(k_{i+1},\dots,k_j|1-x;t)\lambda^-(k_r,\dots,k_{j+1}|1-x)\\
&=(-1)^{\wt(\bk)-\dep(\bk)}\chi^{\vee,\star}_{\calRS}(\bk|x)\\
&\qquad+\sum_{0\leq i<j\leq r}(-1)^{k_1+\cdots+k_i+i+r-j}\lambda^-(k_1,\dots,k_i|x)\widehat{\lambda}^+(k_{i+1},\dots,k_j|1-x;t)\lambda^-(k_r,\dots,k_{j+1}|1-x).
\end{align*}
\endgroup
By Proposition \ref{prop:plus_bouillot}, the second term can be written as
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\sum_{n=1}^{\wt(\bk)}\widehat{\zeta}(n|t)\sum_{0\leq i<j\leq r}(-1)^{k_1+\cdots+k_i+i+r-j}\lambda^-(k_1,\dots,k_i|x)\widehat{\lambda}_{-n}^{+,*}(k_{i+1},\dots,k_j|1-x)\lambda^-(k_r,\dots,k_{j+1}|1-x)\\
&\qquad-\widehat{\zeta}(1|x+t)\sum_{0\leq i<j\leq r}(-1)^{k_1+\cdots+k_i+i+r-j}\lambda^-(k_1,\dots,k_i|x)\widehat{\lambda}_{\alt,-1}^{+}(k_{i+1},\dots,k_j|x)\lambda^-(k_r,\dots,k_{j+1}|1-x).
\end{align*}
\endgroup
Taking $t\to i\infty$ in Proposition \ref{prop:plus_bouillot} gives
\[
\widehat{\lambda}_{-1}^{+,*}(\bk|1-x)=\widehat{\lambda}_{\alt,-1}^+(\bk|x).
\]
Moreover, for a nonempty index $\bl=(l_1,\dots,l_s)$ satisfying $l_1\geq 2$, the antipode relation gives
\[
\sum_{i=0}^s(-1)^{s-i}\lambda^-(l_1,\dots,l_i|x)\lambda^+_{\alt}(l_s,\dots,l_{i+1}|x)=0,
\]
and hence
\begin{align*}
&\sum_{0\leq i<j\leq r}(-1)^{k_1+\cdots+k_i+i+r-j}\lambda^-(k_1,\dots,k_i|x)\widehat{\lambda}_{\alt,-1}^{+}(k_{i+1},\dots,k_j|x)\lambda^-(k_r,\dots,k_{j+1}|1-x)\\
&=\sum_{(\bk_1,\bk_2,1,\bk_3,\bk_4)=\bk}(-1)^{\wt(\bk_1)-\dep(\bk_1)+\wt(\bk_2)+\dep(\bk_4)}\lambda^-(\bk_1|x)\lambda_{\alt}^+(\overleftarrow{\bk_2}|x) \lambda_{\alt}^+(\bk_3|1-x)\lambda^-(\overleftarrow{\bk_4}|1-x)\\
&=0,
\end{align*}
so
\begin{align*}
\widehat{\lambda}(\bk|x;t)&=(-1)^{\wt(\bk)-\dep(\bk)}\chi^{\vee,\star}_{\calRS}(\bk|x)\\
&\qquad+\sum_{n=2}^{\wt(\bk)}\widehat{\zeta}(n|t)\sum_{0\leq i<j\leq r}(-1)^{k_1+\cdots+k_i+i+r-j}\\
&\qquad\cdot \lambda^-(k_1,\dots,k_i|x)\widehat{\lambda}_{-n}^{+,*}(k_{i+1},\dots,k_j|1-x)\lambda^-(k_r,\dots,k_{j+1}|1-x).
\end{align*}
Thus
\begin{align*}
&\sum_{0\leq i<j\leq r}(-1)^{k_1+\cdots+k_i+i+r-j}\lambda^-(k_1,\dots,k_i|x)\widehat{\lambda}_{-n}^{+,*}(k_{i+1},\dots,k_j|1-x)\lambda^-(k_r,\dots,k_{j+1}|1-x)\\
&=\sum_{(\bk_1,\bk_2,k,\bk_3,\bk_4)=\bk}\sum_{\substack{0\leq a,b\\a+b=k-n}}(-1)^{\wt(\bk_1)-\dep(\bk_1)+\wt(\bk_2)+\dep(\bk_4)}\\
&\qquad\cdot \lambda^-(\bk_1|x)(-1)^a\lambda^{+,*}_a(\overleftarrow{\bk_2}|x)\lambda^{+,*}_b(\bk_3|1-x)\lambda^-(\overleftarrow{\bk_4}|1-x)\\
&=\sum_{(\bl_1,k,\bl_2)=\bk}(-1)^{\wt(\bl_1)}\sum_{\substack{0\leq a,b\\a+b=k-n}}(-1)^a\lambda^{\sh}_a(\overleftarrow{\bl_1}|x)\lambda^{\sh}_b(\bl_2|1-x),\qquad \bl_1=(\bk_1,\bk_2),\bl_2=(\bk_3,\bk_4)\\
&=\widehat{\lambda}^{\sh}_{-n}(\bk|x),
\end{align*}
as required. We now prove the second identity. By definition,
\begin{align*}
&\widehat{\chi}(\bk|x;t)\\
&=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^-(k_1,\dots,k_i|x)\chi^-(k_r,\dots,k_{i+1}|1-x)\\
&\qquad+\sum_{0\leq i<j\leq r}(-1)^{k_{j+1}+\cdots+k_r}\chi^-(k_1,\dots,k_i|x)\widehat{\chi}^+(k_{i+1},\dots,k_j|1-x;t)\chi^-(k_r,\dots,k_{j+1}|1-x)\\
&=\chi^{\vee}_{\calRS}(\bk|x)+\sum_{0\leq i<j\leq r}(-1)^{k_{j+1}+\cdots+k_r}\chi^-(k_1,\dots,k_i|x)\widehat{\chi}^+(k_{i+1},\dots,k_j|1-x;t)\chi^-(k_r,\dots,k_{j+1}|1-x).
\end{align*}
By Proposition \ref{prop:plus_bouillot}, the second term can be written as
\begin{align*}
&\sum_{n=1}^{\wt(\bk)}\widehat{\zeta}(n|t)\sum_{0\leq i<j\leq r}(-1)^{k_{j+1}+\cdots+k_r}\chi^-(k_1,\dots,k_i|x)\widehat{\chi}_{-n}^{+,*}(k_{i+1},\dots,k_j|1-x)\chi^-(k_r,\dots,k_{j+1}|1-x)\\
&\qquad+\sum_{n=1}^r(-1)^n\widehat{\zeta}(n|1-x+t)\sum_{0\leq i<j\leq r}(-1)^{k_{j+1}+\cdots+k_r}\\
&\qquad\cdot \chi^-(k_1,\dots,k_i|x)\widehat{\chi}_{\alt,-n}^{+}(k_{i+1},\dots,k_j|1-x)\chi^-(k_r,\dots,k_{j+1}|1-x).
\end{align*}
The argument above gives the following expression for the coefficient of $\widehat{\zeta}(n|t)$:
\begin{align*}
&\sum_{0\leq i<j\leq r}(-1)^{k_{j+1}+\cdots+k_r}\chi^-(k_1,\dots,k_i|x)\widehat{\chi}_{-n}^{+,*}(k_{i+1},\dots,k_j|1-x)\chi^-(k_r,\dots,k_{j+1}|1-x)=\widehat{\chi}^{\sh}_{-n}(\bk|x).
\end{align*}
A similar calculation gives the coefficient of $(-1)^n\widehat{\zeta}(n|1-x+t)$:
\begin{align*}
&\sum_{0\leq i<j\leq r}(-1)^{k_{j+1}+\cdots+k_r}\chi^-(k_1,\dots,k_i|x)\widehat{\chi}_{\alt,-n}^{+}(k_{i+1},\dots,k_j|1-x)\chi^-(k_r,\dots,k_{j+1}|1-x)=\widehat{\chi}^{\vee}_{\calRS,-n}(\bk|x),
\end{align*}
as required.
\end{proof}

Propositions \ref{prop:bouillot} and \ref{prop:lambda_bouillot} give the following corollary.
\begin{Cor}\label{cor:bouillot}
For an index $\bk$ admissible at both ends, we have
\begin{align*}
\widehat{\xi}_{-1}^{\sh}(\bk|x)&=(-1)^{\wt(\bk)-\dep(\bk)+1}\widehat{\xi}_{-1}^{\sh,\star}(\bk|1-x)\\
\widehat{\lambda}_{-1}^{\sh}(\bk|x)&=0\\
\widehat{\chi}_{-1}^{\sh}(\bk|x)&=\widehat{\chi}_{\calRS,-1}^{\vee}(\bk|x).
\end{align*}
\end{Cor}

\begin{proof}
The first identity follows by taking $t\to i\infty$ in Proposition \ref{prop:bouillot}.
The second follows from the cancellation of the coefficient of $\widehat{\zeta}(1|t)$ in the proof of Proposition \ref{prop:lambda_bouillot}.
The third follows by taking the same limit in the second identity of Proposition \ref{prop:lambda_bouillot}.
\end{proof}

Next, for a nonnegative integer $n$ and an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\xi_{\calRS,n}^{\flat}(\bk|x)&\coloneqq \sum_{\substack{0\leq a\leq b\leq r\\k_{a+1}=\cdots=k_b=1}}\frac{(-2\pi in)^{b-a}}{(b-a+1)!}(-1)^{k_{b+1}+\cdots+k_r}\xi^{\sh}(k_1,\dots,k_a|x)\xi^{\sh}(k_r,\dots,k_{b+1}|1-x).
\end{align*}
We have the following result.
\begin{Prop}\label{prop:lambda_fourier}
For a nonempty index $\bk$ admissible at both ends and for $\Im(t)>0$, we have
\begin{align*}
\widehat{\lambda}(\bk|x;t)=-\frac{\pi^2}{\sin^2\pi x}\xi_{\calRS}(\overleftarrow{({}_{\down}\bk_{\down})^{\vee}}|1-x)+(2\pi i)^2\sum_{0<n}ne^{2\pi int}\xi_{\calRS,n}^{\flat}(\overleftarrow{({}_{\down}\bk_{\down})^{\vee}}|x).
\end{align*}
\end{Prop}

\begin{proof}
In Proposition \ref{prop:lambda_bouillot}, use the Lipschitz formula
\[
\widehat{\zeta}(n|t)=-\pi i\delta_{n,1}+\frac{(-2\pi i)^n}{(n-1)!}\sum_{0<m}m^{n-1}e^{2\pi imt}.
\]
Substitution gives
\begin{align*}
\widehat{\lambda}(\bk|x;t)&=(-1)^{\wt(\bk)-\dep(\bk)}\chi^{\vee,\star}_{\calRS}(\bk|x)+\sum_{0<m}e^{2\pi imt}\sum_{2\leq n}m^{n-1}\widehat{\lambda}_{-n}^{\sh}(\bk|x)\frac{(-2\pi i)^n}{(n-1)!}\\
&=(-1)^{\wt(\bk)-\dep(\bk)}\chi^{\vee,\star}_{\calRS}(\bk|x)+(2\pi i)^2\sum_{0<m}me^{2\pi imt}\sum_{0\leq n}\widehat{\lambda}_{-n-2}^{\sh}(\bk|x)\frac{(-2\pi im)^n}{(n+1)!}.
\end{align*}
As in the proof of Proposition \ref{prop:fourier}, Corollary \ref{cor:reg_duality} gives
\begin{align*}
\sum_{0\leq n}\widehat{\lambda}_{-n-2}^{\sh}(\bk|x)\frac{(-2\pi im)^n}{(n+1)!}=\xi_{\calRS,m}^{\flat}(\overleftarrow{({}_{\down}\bk_{\down})^{\vee}}|x).
\end{align*}
Theorem \ref{thm:vee_duality} and the reversal formula give
\begin{align*}
(-1)^{\wt(\bk)-\dep(\bk)}\chi^{\vee,\star}_{\calRS}(\bk|x)&=-\frac{\pi^2}{\sin^2\pi x}\xi_{\calRS}(\overleftarrow{({}_{\down}\bk_{\down})^{\vee}}|1-x).
\end{align*}
Substituting these expressions gives the desired identity.
\end{proof}

\section{Finite-sum analogues}\label{sec:finite_sum}

We introduce finite-sum analogues generalizing $\zeta^{\diamondsuit}_N$, which was introduced by Hirose, Maesaka, Seki, and Watanabe \cite[Definition 2.3]{hmsw}, and study their properties.

\subsection{Definitions}\label{subsec:dia_definition}
For a positive integer $N$ and an admissible index $\bk$, put
\begin{align*}
\xi^{\diamondsuit}_N(\bk|x)&\coloneqq \xi_N^+(\bk|x,1-x-N)\\
\zeta^{\diamondsuit}_N(\bk)&\coloneqq \chi_N^+(\bk|1-N).
\end{align*}
By definition, $\zeta^{\diamondsuit}_N$ agrees with the quantity introduced by Hirose, Maesaka, Seki, and Watanabe, and we have
\[
\lim_{x\to i\infty}\xi^{\diamondsuit}_N(\bk|x)=\zeta^{\diamondsuit}_N(\bk).
\]
The limits with respect to $N$ are
\begin{align*}
\lim_{N\to\infty}\xi_N^\diamondsuit(\bk|x)&=\xi(\bk|x)\\
\lim_{N\to\infty}\xi_N^\diamondsuit(\bk|1-x-N)&=\lambda(\bk|x).
\end{align*}
The first equality follows from the definition, and the second follows from Theorem \ref{thm:duality} and Theorem \ref{thm:dia_duality} below. For $N=1$, we have
\[
\xi_1^{\diamondsuit}(\bk|x)=\frac{(-1)^{\wt(\bk)-\dep(\bk)}}{x^{\wt(\bk)}}.
\]

As in Proposition \ref{prop:harmonic}, for an admissible index $\bk$ and an index $\bl$ of maximal height, we have the harmonic relation
\[
\xi^{\diamondsuit}_N(\bk|x)\xi^{\diamondsuit}_N(\bl|x)=\xi^{\diamondsuit}_N(\bk*\bl|x).
\]

\subsection{An isomorphism conjecture}\label{subsec:dia_isomorphism}
Let $\NN$ denote the set of positive integers. For an admissible index $\bk$, define
\begin{align*}
\zeta^{\diamondsuit}(\bk)&\coloneqq (\zeta^{\diamondsuit}_N(\bk))_N\in \QQ^{\NN}\\
\xi^{\diamondsuit}(\bk|x)&\coloneqq (\xi^{\diamondsuit}_N(\bk|x))_N\in \QQ(x)^{\NN}.
\end{align*}
Using these families, set
\begin{align*}
\calZ_k^{\diamondsuit,x}&\coloneqq \mathrm{span}_\QQ\{\xi^{\diamondsuit}(\bk|x);\bk\in I_0(k)\}\\
\calZ_k^{\diamondsuit}&\coloneqq \mathrm{span}_\QQ\{\zeta^{\diamondsuit}(\bk);\bk\in I_0(k)\},
\end{align*}
and form the formal direct sums
\[
\calZ^{\diamondsuit,x}\coloneqq \bigoplus_{0\leq k}\calZ_k^{\diamondsuit,x},\quad \calZ^{\diamondsuit}\coloneqq \bigoplus_{0\leq k}\calZ_k^{\diamondsuit}.
\]
We make the following conjecture.
\begin{Conj}\label{conj:isom}
For an admissible index $\bk$, the assignment
\begin{align*}
\xi^{\diamondsuit}(\bk|x)\mapsto \xi(\bk|x,y)
\end{align*}
induces a well-defined isomorphism of graded $\QQ$-algebras
\[
\calZ^{\diamondsuit,x}\simeq \calZ^{x,y}.
\]
The assignment
\[
\zeta^{\diamondsuit}(\bk)\mapsto \chi(\bk|x)
\]
induces a well-defined isomorphism of $\QQ$-algebras
\[
\calZ^{\diamondsuit}\simeq \calZ^{\chi,x}.
\]
\end{Conj}

The conjecture asserts that the two sides satisfy the same algebraic relations. It is unknown whether $\calZ^{\diamondsuit,x},\calZ^{x,y}$ are $\QQ$-algebras, and Conjecture \ref{conj:isom} includes this assertion. We prove analogues of several relations and consider formulas of types that did not appear in the preceding sections.

\subsection{Families of relations}\label{subsec:dia_relations}

We use the notation $\calX=(x_1,\dots,x_R), \ZZ_\calX, \mathfrak{X}$ of Section \ref{subsec:algebraic}. For $z_{k_1,y_1}\cdots z_{k_r,y_r}\in\mathfrak{X}$, put
\[
\zeta_{\preceq N}^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r})\coloneqq \sum_{\substack{0\prec n_1\prec\cdots\prec n_r\preceq N\\n_1\in\ZZ_{y_1},\dots,n_r\in\ZZ_{y_r}}}\frac 1{n_1^{k_1}\cdots n_r^{k_r}}.
\]
\begin{Prop}\label{prop:kawashima_function}
For a nonnegative integer $N$ and $w\in \mathfrak{X}$, we have
\begin{align*}
\zeta^{\prec}_\calK(w;N)=\zeta_{\preceq N}^\prec(w).
\end{align*}
\end{Prop}

\begin{proof}
It suffices to take $w=z_{k_1,y_1}\cdots z_{k_r,y_r}$, where each $y_j$ is an entry of $\calX$. For nonnegative integers $N<M$, the definition gives
\begin{align*}
\zeta_M^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r})&=\sum_{i=0}^r\sum_{\substack{0\prec n_1\prec\dots\prec n_i\preceq N\prec n_{i+1}\prec\cdots\prec n_r\prec M\\n_1\in\ZZ_{y_1},\dots,n_r\in\ZZ_{y_r}}}\frac 1{n_1^{k_1}\cdots n_r^{k_r}}\\
&=\sum_{i=0}^r\zeta^{\prec}_{\preceq N}(z_{k_1,y_1}\cdots z_{k_i,y_i})\zeta^{\prec}_{M-N}(z_{k_{i+1},y_{i+1}}\cdots z_{k_r,y_r};N).
\end{align*}
Regularizing as $M\to\infty$ gives
\begin{align*}
\zeta^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r})&=\sum_{i=0}^r\zeta^{\prec}_{\preceq N}(z_{k_1,y_1}\cdots z_{k_i,y_i})\zeta^{\prec}(z_{k_{i+1},y_{i+1}}\cdots z_{k_r,y_r};N).
\end{align*}
The antipode relation therefore gives
\begin{align*}
\zeta^{\prec}_{\calK}(z_{k_1,y_1}\cdots z_{k_r,y_r};N)&=\sum_{i=0}^r(-1)^{r-i}\zeta^{\prec}(z_{k_1,y_1}\cdots z_{k_i,y_i})\zeta^{\prec,\star}(z_{k_r,y_r}\cdots z_{k_{i+1},y_{i+1}};N)\\
&=\zeta_{\preceq N}^\prec(z_{k_1,y_1}\cdots z_{k_r,y_r}),
\end{align*}
as required.
\end{proof}

Let $\bk$ be an index. Write $\xi^{+}_{\calK,\preceq_{\calK} N}(\bk|x,y)$ for the expression obtained from the definition of $\xi^{+}_\calK(\bk|x,y)$ by replacing $\zeta^{\prec_\calK}$ with $\zeta_{\preceq_{\calK} N}^{\prec_{\calK}}$. Using this, define
\begin{align*}
\xi^{+,\star}_{\calK,\preceq_{\calK} N}(\bk|x,y)\coloneqq \sum_{\bl\preceq \bk}\xi^{+}_{\calK,\preceq_{\calK} N}(\bl|x,y).
\end{align*}
The following result generalizes an identity of Hirose, Maesaka, Seki, and Watanabe \cite[Theorem 5.8]{hmsw}.
\begin{Prop}\label{prop:hoffman_duality}
For a positive integer $N$ and a nonempty index $\bk$, we have
\begin{align*}
\xi_{\calK}^{\star,\vee}(\bk|x,y;N-1)=-\xi_{\calK,\preceq_\calK N-1}^{+,\star}(\bk^{\vee}|x,y).
\end{align*}
\end{Prop}

\begin{proof}
The proof of Theorem \ref{thm:kxy} gives the identity
\[
\xi_{\calK}^{\star,\vee}(\bk|x,y;t)=-\xi_{\calK}^{\star}(\bk^{\vee}|x,y;t).
\]
Setting $t=N-1$ and applying Proposition \ref{prop:kawashima_function} gives the desired identity.
\end{proof}
For a positive integer $N$ and an index $\bk$, define
\begin{align*}
\xi^{\diamondsuit}_{\calK,N}(\bk|x;t)\coloneqq \left.\xi_{\calK,\preceq_{\calK}(N-1+y)}^+(\bk|x,y)\right|_{y=1-x-N-t},
\end{align*}
where we regard $N-1+y$ as an element of $\ZZ_y$. Also, put
\[
\xi^{\diamondsuit,\star}_{\calK,N}(\bk|x;t)\coloneqq \sum_{\bl\preceq \bk}\xi^{\diamondsuit}_{\calK,N}(\bl|x;t).
\]
For a positive integer $N$ and an index $\bk=(k_1,\dots,k_r)$, put
\begin{align*}
\xi_{\calK,N}^{\diamondsuit}(\bk;t)&\coloneqq \zeta_{\preceq N-1}(S_{1-N-t}((z_{k_1}+(-1)^{k_1-1}z_{k_1,1-N-t})\cdots (z_{k_r}+(-1)^{k_r-1}z_{k_r,1-N-t})))\\
\xi_{\calK,N}^{\diamondsuit,\star}(\bk;t)&\coloneqq \sum_{\bl\preceq \bk}\xi_{\calK,N}^{\diamondsuit}(\bl;t).
\end{align*}
By definition,
\[
\lim_{x\to i\infty}\xi^{\diamondsuit}_{\calK,N}(\bk|x;t)=\xi^{\diamondsuit}_{\calK,N}(\bk;t).
\]
The following is an analogue of Theorem \ref{thm:kxy} (ii).

\begin{Thm}[Kaneko--Xu--Yamamoto-type identity]\label{thm:dia_kxy}
For a positive integer $N$ and a nonempty index $\bk$, we have the following identities of formal power series in $t$:
\begin{align*}
\sum_{0\leq n}(-1)^n\xi^{\diamondsuit}_N((\bk^{\vee})^{\star}\circledast (\{1\}^{n+1})|x)t^{n+1}&=\xi^{\diamondsuit,\star}_{\calK,N}(\bk|x;t)\\
\sum_{0\leq n}(-1)^n\zeta^{\diamondsuit}_N((\bk^{\vee})^{\star}\circledast (\{1\}^{n+1}))t^{n+1}&=\xi^{\diamondsuit,\star}_{\calK,N}(\bk;t).
\end{align*}
\end{Thm}

\begin{proof}
By the argument of Lemma \ref{lem:circ_harmonic}, we have
\begin{align*}
\sum_{0\leq n}(-1)^n\xi^{\diamondsuit}_N(\bk^{\star}\circledast (\{1\}^{n+1})|x)t^{n+1}=-\sum_{\substack{0\prec^+n_1\trianglelefteq^+\cdots\trianglelefteq^+n_r\\n_1,\dots,n_r\in\ZZ_{x,y}^+}}\left.\left(\prod_{i=1}^{r-1}\frac{\epsilon_{k_i}^+(n_i)}{n_i^{k_i}}\right)\frac{\epsilon_{k_r+1}^+(n_r)}{n_r^{k_r+1}}C_t^+(n_r,0)\right|_{y=1-x-N-t}.
\end{align*}
Set $y=1-x-N-t$. For an integer $n$, we have
\begin{align*}
C_t^+(n,0)&=\frac tN\frac{n-N}{n-t}C_N^+(n,0),\qquad 1\leq n\leq N\\
C_t^+(n+x,0)&=\frac tN\frac{n+x+N}{n+x+t}C_N^+(n+x,0),\qquad 0\leq n\leq N-1.
\end{align*}
Expanding this ratio as a geometric series gives, for a nonempty index $\bk=(k_1,\dots,k_r)$, with the notation $\bk_{\up^j}\coloneqq (k_1,\dots,k_{r-1},k_r+j)$,
\begin{align*}
\sum_{0\leq n}(-1)^n\xi^{\diamondsuit}_N(\bk^{\star}\circledast (\{1\}^{n+1})|x)t^{n+1}&=-\xi_{\calK}^{\star,\vee}(\bk|x,y;N)+\left(1-\frac tN\right)\sum_{0\leq j}t^{j}\xi_{\calK}^{\star,\vee}(\bk_{\up^j}|x,y;N).
\end{align*}
Replacing $\bk$ by $\bk^{\vee}$ and applying Proposition \ref{prop:hoffman_duality} gives
\begin{align*}
\sum_{0\leq n}(-1)^n\xi^{\diamondsuit}_N((\bk^{\vee})^{\star}\circledast (\{1\}^{n+1})|x)t^{n+1}&=\xi_{\calK,\preceq_{\calK}N}^{+,\star}(\bk|x,y)-\left(1-\frac tN\right)\sum_{0\leq j}t^j\xi_{\calK,\preceq_{\calK}N}^{+,\star}(\bk,\{1\}^j|x,y).
\end{align*}
For $0\prec_\calK n\preceq_\calK N$, the argument of Lemma \ref{lem:local_sum} gives
\begin{align*}
\sum_{0\leq j}t^j\sum_{\substack{n\trianglelefteq^+_\calK n_1\trianglelefteq^+_\calK\cdots\trianglelefteq^+_\calK n_j\preceq N\\n_1,\dots,n_j\in\ZZ_{x,y}^{\calK}}}\prod_{i=1}^j\frac{\epsilon_1^\calK(n_i)}{n_i}&=\frac{\prod_{\substack{n\trianglelefteq^+_\calK j\preceq_\calK N\\j\in\ZZ_{x+y}}}\left(1+\frac tj\right)\prod_{\substack{n\trianglelefteq^+_\calK k\preceq_\calK N\\k\in\ZZ_y}}\left(1-\frac tk\right)}{\prod_{\substack{n\trianglelefteq^+_\calK j\preceq_\calK N\\j\in\ZZ}}\left(1-\frac tj\right)\prod_{\substack{n\trianglelefteq^+_\calK k\preceq_\calK N\\k\in\ZZ_x}}\left(1+\frac tk\right)}.
\end{align*}
Since $1+\frac{t}{N-1+x+y}=0$, we have
\[
\sum_{0\leq j}t^j\sum_{\substack{n\trianglelefteq^+_\calK n_1\trianglelefteq^+_\calK\cdots\trianglelefteq^+_\calK n_j\preceq N\\n_1,\dots,n_j\in\ZZ_{x,y}^{\calK}}}\prod_{i=1}^j\frac{\epsilon^\calK_{1}(n_i)}{n_i}=\begin{cases}\left(1-\frac tN\right)^{-1},&n=N-1+x+y, N\\
0,&\mathrm{otherwise}
\end{cases}.
\]
Hence
\begin{align*}
\left(1-\frac tN\right)\sum_{0\leq j}t^j\xi_{\calK,\preceq_{\calK}N}^{+,\star}(\bk,\{1\}^j|x,y)&=\sum_{\substack{0\prec_{\calK} n_1\trianglelefteq^+_\calK\cdots\trianglelefteq^+_\calK n_r\\n_1,\dots,n_{r-1}\in\ZZ_{x,y}^\calK, n_r\in\{N-1+x+y,N\}}}\prod_{i=1}^r\frac{\epsilon^{\calK}_{k_i}(n_i)}{n_i^{k_i}}\\
&=\xi_{\calK,\preceq_{\calK}N}^{+,\star}(\bk|x,y)-\xi_{\calK,\preceq_{\calK}N-1+y}^{+,\star}(\bk|x,y).
\end{align*}
Substitution gives the first identity. The second follows by taking a limit in the first.
\end{proof}

Hirose, Maesaka, Seki, and Watanabe \cite{hmsw} proved the second identity of this theorem. For a positive integer $N$ and an admissible index $\bk$, define
\[
\xi_N^{\diamondsuit,\star}(\bk|x)\coloneqq \xi_N^{\diamondsuit}(\bk^\star|x),\quad \zeta_N^{\diamondsuit,\star}(\bk)\coloneqq \zeta_N^{\diamondsuit}(\bk^\star).
\]
When $\bk$ has maximal height, $\xi_{\calK,N}^{\diamondsuit}(\bk|x;t)$ is independent of $x$ by definition. This gives the following analogue of Corollary \ref{cor:kxy} (iii).
\begin{Cor}\label{cor:xi_dia_two-one}
Let $\bk=(k_1,\dots,k_r)$ be an admissible index all of whose entries are at most $2$, and suppose that $k_1=1$. Then
\[
\xi^{\diamondsuit,\star}_N(\bk|x)=\zeta^{\diamondsuit,\star}_N(\bk).
\]
\end{Cor}

By definition, $\xi^{\diamondsuit}_{\calK,N}(\bk|x;t)$ satisfies the harmonic relation if one of the two indices has maximal height, and $\xi^{\diamondsuit}_{\calK,N}(\bk;t)$ satisfies it for arbitrary indices. Theorem \ref{thm:dia_kxy} therefore gives the following analogue of Theorem \ref{thm:kawashima}.
\begin{Thm}[Kawashima-type relation]\label{thm:dia_kawashima}
The following assertions hold.
\begin{enumerate}[(i)]
\item For positive integers $N,n$, a nonempty index $\bk$, and a nonempty index $\bl$ of maximal height, we have
\begin{align*}
\sum_{\substack{1\leq i,j\\i+j=n}}\xi_N^{\diamondsuit}((\bk^{\vee})^{\star}\circledast \{1\}^i|x)\xi_N^{\diamondsuit}((\bl^{\vee})^{\star}\circledast \{1\}^j|x)&=-\xi_N^{\diamondsuit}(((\bk\star \bl)^{\vee})^{\star}\circledast \{1\}^n|x).
\end{align*}
\item For positive integers $N,n$ and nonempty indices $\bk,\bl$, we have
\begin{align*}
\sum_{\substack{1\leq i,j\\i+j=n}}\zeta_N^{\diamondsuit}((\bk^{\vee})^{\star}\circledast \{1\}^i)\zeta_N^{\diamondsuit}((\bl^{\vee})^{\star}\circledast \{1\}^j)&=-\zeta_N^{\diamondsuit}(((\bk\star \bl)^{\vee})^{\star}\circledast \{1\}^n).
\end{align*}
\end{enumerate}
\end{Thm}
Hirose, Maesaka, Seki, and Watanabe \cite{hmsw} proved part (ii) of this theorem.
The following is an analogue of Theorem \ref{thm:duality}.
\begin{Thm}[Duality]\label{thm:dia_duality}
For a positive integer $N$ and an admissible index $\bk$, we have
\begin{align*}
\xi_N^{\diamondsuit}(\bk|x)&=\xi_N^{\diamondsuit}(\bk^{\dagger}|1-x-N)\\
\zeta_N^{\diamondsuit}(\bk)&=\zeta_N^{\diamondsuit}(\bk^{\dagger}).
\end{align*}
\end{Thm}
\begin{proof}
For an index $\bk=(k_1,\dots,k_r)$, the antipode relation for mixed multiple harmonic sums gives
\begin{align*}
\sum_{i=0}^r(-1)^i\xi_{\calK,N}^{\diamondsuit}(k_1,\dots,k_i|x;t)\xi_{\calK,N}^{\diamondsuit,\star}(k_r,\dots,k_{i+1}|1-x-N-t;t)=\delta_{r,0}.
\end{align*}
The claim now follows as in the proof of Theorem \ref{thm:duality}.
\end{proof}
Hirose, Maesaka, Seki, and Watanabe \cite[Corollary 3.10]{hmsw} proved the second identity of this theorem.

\begin{Thm}[Derivation relation]\label{thm:dia_derivation}
The following assertions hold.
\begin{enumerate}[(i)]
\item For positive integers $N$ and $n$ and for $w\in Y\mathfrak{H}X$, we have
\begin{align*}
\xi_N^{\diamondsuit}(\partial_n(w)|x)&=-\delta_{n,1}\frac{d}{dx}\xi_N^{\diamondsuit}(w|x)\\
\zeta_N^{\diamondsuit}(\partial_n(w))&=0.
\end{align*}
\item For a positive integer $N$ and for $w\in Y\mathfrak{H}X$, we have the following identities of formal power series in $u$:
\begin{align*}
\xi^{\diamondsuit}_N(\Delta_u(w)|x)&=\xi^{\diamondsuit}_N(w|x+u)\\
\zeta^{\diamondsuit}_N(\Delta_u(w))&=\zeta^{\diamondsuit}_N(w).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
For (i), the argument of Lemma \ref{lem:harmonic_y} gives, for $w\in Y\mathfrak{H}$,
\[
\xi_{\calK,N}^{\diamondsuit}(w*Y|x;t)=\xi_{\calK,N}^{\diamondsuit}(w|x;t)\xi_{\calK,N}^{\diamondsuit}(Y|x;t)+\frac{d}{dx}\xi_{\calK,N}^{\diamondsuit}(w|x;t).
\]
The rest of the proof is the same as for Theorem \ref{thm:derivation}. Part (ii) follows from (i) as in Theorem \ref{thm:delta_derivation}.
\end{proof}

In particular, this theorem gives closure of the span of $\xi_N^\diamondsuit$ under differentiation with respect to $x$. The following is an analogue of Theorem \ref{thm:ohno-zagier}.
\begin{Thm}[Ohno--Zagier-type relation]\label{thm:dia_ohno-zagier}
Let $N$ be a positive integer and suppose that $\alpha+\beta=u+v,\alpha\beta=w$. As formal power series in $u,v,w$, we have
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_N^{\diamondsuit}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}&=\frac 1{uv-w}\left(1-\frac{(1-\alpha,1-\beta)_{N-1}(x,x+u-v)_N}{(1-u,1-v)_{N-1}(x+u-\alpha,x+u-\beta)_N}\right)\\
\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\zeta_N^{\diamondsuit}(\bk)\right)u^{k-r-s}v^{r-s}w^{s-1}&=\frac 1{uv-w}\left(1-\frac{(1-\alpha,1-\beta)_{N-1}}{(1-u,1-v)_{N-1}}\right).
\end{align*}
\endgroup
\end{Thm}

\begin{proof}
To prove the first identity, apply Theorem \ref{thm:dia_derivation} (ii) and argue as in Theorem \ref{thm:ohno-zagier} to obtain
\begin{align*}
&1-(uv-w)\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_N^{\diamondsuit}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\exp\left(\sum_{0<n}\frac{(-1)^{n-1}}{n}(w-uv)^n\xi_N^{\diamondsuit}\left(YX^{2n-1}\frac 1{(1-Xu)^n(1-Xv)^n}\bigg|x-v\right)\right).
\end{align*}
We also have
\begin{align*}
&\xi_N^{\diamondsuit}\left(YX^{2n-1}\frac 1{(1-Xu)^n(1-Xv)^n}\bigg|x-v\right)\\
&=\sum_{0\leq j,k}\binom{n+j-1}ju^j\binom{n+k-1}kv^k\xi_N^{\diamondsuit}(2n+j+k|x-v)\\
&=\sum_{0\leq j,k}\binom{n+j-1}ju^j\binom{n+k-1}kv^k\left(\sum_{l=1}^{N-1}\frac 1{l^{2n+j+k}}+\sum_{l=0}^{N-1}\frac{(-1)^{j+k-1}}{(l+x-v)^{2n+j+k}}\right)\\
&=\sum_{l=1}^{N-1}\frac 1{(l-u)^n(l-v)^n}-\sum_{l=0}^{N-1}\frac 1{(l+x+u-v)^n(l+x)^n}.
\end{align*}
Substituting and simplifying with $\sum_{0<n}\frac{(-1)^{n-1}}nt^n=\ln(1+t)$ gives
\begin{align*}
&1-(uv-w)\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_N^{\diamondsuit}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\frac{\prod_{l=1}^{N-1}\left(1+\frac{w-uv}{(l-u)(l-v)}\right)}{\prod_{l=0}^{N-1}\left(1+\frac{w-uv}{(l+x+u-v)(l+x)}\right)}=\frac{(1-\alpha,1-\beta)_{N-1}(x,x+u-v)_N}{(1-u,1-v)_{N-1}(x+u-\alpha,x+u-\beta)_N},
\end{align*}
as required. Taking a limit in the first identity gives the second.
\end{proof}

The second identity is equivalent to a formula of Yamamoto \cite[Corollary 5.3, (5.5)]{y2}. In the representation used in the proof of Theorem \ref{thm:dia_ohno-zagier}, taking $w\to uv$ gives
\[
\sum_{0<k,r}\left(\sum_{\bk\in I_0(k,r)}\xi_N^{\diamondsuit}(\bk|x)\right)u^{k-r-1}v^{r-1}=\sum_{l=1}^{N-1}\frac 1{(l-u)(l-v)}-\sum_{l=0}^{N-1}\frac 1{(l+x+u-v)(l+x)}.
\]
Comparing the coefficients of $u^{k-r-1}v^{r-1}$ gives the following sum formula.

\begin{Cor}[Sum formula]
For positive integers $N,k,r$ with $k>r$, we have
\begin{align*}
\sum_{\bk\in I_0(k,r)}\xi_N^{\diamondsuit}(\bk|x)=\zeta_N(k)+(-1)^{k-r}\binom{k-2}{r-1}\zeta_N(k|x),
\end{align*}
where $\zeta_N(k|x)\coloneqq \sum_{n=0}^{N-1}\frac 1{(n+x)^k}$.
\end{Cor}

\begin{Thm}[Cyclic sum formula]\label{thm:dia_cyclic}
For a positive integer $N$ and an index $\bk=(k_1,\dots,k_r)$ with at least one entry greater than or equal to $2$, we have
\begin{align*}
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi_N^{\diamondsuit}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x)\\
&=\sum_{i=1}^r\xi^{\diamondsuit}_N(k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i+1|x)+(-1)^rk(\xi^{\diamondsuit}_N(k+1|x)-\zeta_N(k+1))\\
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi^{\diamondsuit,\star}_N(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x)=k\zeta_N(k+1),
\end{align*}
where $k\coloneqq \wt(\bk)$.
\end{Thm}

\begin{proof}
For $k\geq 2$, consider
\[
\xi_{\calK,N}^\diamondsuit(k|x;t)=\sum_{n=1}^{N-1}\frac 1{n^k}+(-1)^{k-1}\sum_{n=1}^{N-1}\frac 1{(n-N-t)^k}=\sum_{n=1}^{N-1}\frac 1{n^k}-\sum_{n=1}^{N-1}\frac 1{(n+t)^k}.
\]
The coefficient of $t$ is $k\zeta_N(k+1)$. Using this and Theorem \ref{thm:dia_kxy}, we obtain the result as in Theorem \ref{thm:cyclic}.
\end{proof}

In the following conjecture, we use the summation convention of Section \ref{subsec:cyclic} for sums with a negative upper limit. We conjecture the following generalization of Theorem \ref{thm:dia_cyclic}, corresponding to Conjecture \ref{conj:general_cyclic}.

\begin{Conj}
Let $N,k,r$ be positive integers, and let $\alpha$ be a cyclic equivalence class of weight $k$ and depth $r$ with $k\neq r$. For an admissible index $\bl=(l_1,\dots,l_s)$, we have
\begin{align*}
&\sum_{\bk\in\alpha}\left(\xi_N^{\diamondsuit}(\bk_{\up},\bl|x)+\sum_{i=0}^{s-1}\sum_{j=0}^{l_{i+1}-2}\xi_N^{\diamondsuit}(l_1,\dots,l_i,j+1,\bk,l_{i+1}-j,l_{i+2},\dots,l_s|x)\right)\\
&=\sum_{\bk=(k_1,\dots,k_r)\in\alpha}\sum_{i=1}^s\sum_{j=0}^{k_r-l_i-1}\xi_N^\diamondsuit(l_1,\dots,l_{i-1},j+l_i+1,k_1,\dots,k_{r-1},k_r-j,l_{i+1},\dots,l_s|x)\\
&\qquad+\sum_{\bk=(k_1,\dots,k_r)\in\alpha}\sum_{i=0}^s\sum_{j=0}^{k_r-2}\xi_N^\diamondsuit(l_1,\dots,l_i,j+1,k_1,\dots,k_{r-1},k_r-j,l_{i+1},\dots,l_s|x)\\
&\qquad+(-1)^{r-1}\frac{k|\alpha|}r\xi_N^\diamondsuit(\bl|x)(\xi_N^{\diamondsuit}(k+1|x)-\zeta_N(k+1)).
\end{align*}
\end{Conj}

\subsection{An interpolated Ohno--Zagier-type relation}\label{subsec:dia_t-ohno-zagier}
Let $t$ be an indeterminate. For a positive integer $N$ and an admissible index $\bk$, define
\begin{align*}
\xi_N^{\diamondsuit,t}(\bk|x)&\coloneqq\sum_{\bl\preceq\bk}t^{\dep(\bk)-\dep(\bl)}\xi_N^{\diamondsuit}(\bl|x)\\
\zeta_N^{\diamondsuit,t}(\bk)&\coloneqq\sum_{\bl\preceq\bk}t^{\dep(\bk)-\dep(\bl)}\zeta_N^{\diamondsuit}(\bl).
\end{align*}
Also, set
\begin{align*}
\Phi^{\diamondsuit,t}_{N}(u,v,w|x)&\coloneqq \sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_N^{\diamondsuit,t}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
\Phi^{\diamondsuit,t}_{N}(u,v,w)&\coloneqq \sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\zeta_N^{\diamondsuit,t}(\bk)\right)u^{k-r-s}v^{r-s}w^{s-1},
\end{align*}
and set
\begin{align*}
\Phi^{\diamondsuit,\star}_{N}(u,v,w|x)&\coloneqq \Phi^{\diamondsuit,1}_{N}(u,v,w|x),\quad \Phi^{\diamondsuit,\star}_{N}(u,v,w)\coloneqq \Phi^{\diamondsuit,1}_{N}(u,v,w).
\end{align*}
The following result is an analogue of Theorem \ref{thm:t-ohno-zagier} and Corollary \ref{cor:t-ohno-zagier}.
\begin{Thm}\label{thm:dia_t-ohno-zagier}
Let $N$ be a positive integer, let $t,u,v,w$ be indeterminates, and choose $\alpha,\beta,\gamma,\delta$ satisfying
\begin{align*}
&\alpha+\beta=u+tv,\quad \alpha\beta=t(uv-w)\\
&\gamma+\delta=u+(t-1)v,\quad \gamma\delta=(t-1)(uv-w).
\end{align*}
Then we have the following identities of formal power series in $u,v,w$:
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\Phi^{\diamondsuit,t}_N(u,v,w|x)&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\Hp7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,x-v+N,1-N}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,1+v-N,x+N}1-1\right)\\
\Phi^{\diamondsuit,t}_N(u,v,w)&=\frac{1-N}{(1-N+v)(1-\alpha)(1-\beta)}\Hp3{1-\gamma,1-\delta,2-N}{2-\alpha,2-\beta,2-N+v}{1}.
\end{align*}
\endgroup
\end{Thm}

\begin{proof}
The first identity follows as in Theorem \ref{thm:t-ohno-zagier} (ii), and the second is a specialization of the first.
\end{proof}

Taking $t=1$ gives the following corollary.
\begin{Cor}
Let $u,v,w$ be indeterminates and choose $\alpha,\beta$ satisfying $\alpha+\beta=u+v,\alpha\beta=uv-w$. Then we have the following identities of formal power series in $u,v,w$:
\begin{align*}
\Phi^{\diamondsuit,\star}_{N}(u,v,w|x)&=-\frac 1{x(x+u)}+\sum_{n=1}^{N-1}\frac{(2n+x)(n-1)!(1-u)_{n-1}(x+\alpha,x+\beta,x-v+N,1-N)_n}{x(1-\alpha,1-\beta,1+x,1+x+u,1+v-N,x+N)_n}\\
\Phi^{\diamondsuit,\star}_{N}(u,v,w)&=\sum_{n=1}^{N-1}\frac{(n-1)!(1-u)_{n-1}(1-N)_n}{(1-\alpha,1-\beta,1-N+v)_n}.
\end{align*}
\end{Cor}

The following transformation of Bailey is the case $h\to -N$ of Theorem \ref{thm:bailey}.
\begin{Lem}[Bailey's transformation {\cite[\S4.3, Eq. (7)]{ba}}]\label{lem:terminating_bailey}
Let $N$ be a nonnegative integer and suppose that
\[
w=1+2a-b-c-d,\quad2+3a=b+c+d+e+f+g-N.
\]
Then
\begin{align*}
&\F98{a,1+\frac a2,b,c,d,e,f,g,-N}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g,1+a+N}1\\
&=\frac{(1+a,1+w-e,1+w-f,1+w-g)_N}{(1+w,1+a-e,1+a-f,1+a-g)_N}\\
&\qquad\cdot \F98{w,1+\frac w2,w+b-a,w+c-a,w+d-a,e,f,g,-N}{\frac w2,1+a-b,1+a-c,1+a-d,1+w-e,1+w-f,1+w-g,1+w+N}1.
\end{align*}
\end{Lem}
The following is an analogue of Theorem \ref{thm:t-aoki-ohno}.
\begin{Thm}
Let $N$ be a positive integer, let $t,u,v,w$ be indeterminates, and choose $\alpha,\beta,\gamma,\delta$ satisfying
\begin{align*}
&\alpha+\beta=u+tv,\quad \alpha\beta=t(uv-w)\\
&\gamma+\delta=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
As formal power series in $u,v,w$, we have
\begin{align*}
&\Phi^{\diamondsuit,t}_N(u,v,w|x)\\
&=-\frac 1{\gamma\delta}+\frac 1{\gamma\delta}\frac{(x,x+\gamma+\delta)_N}{(x+\gamma,x+\delta)_N}\frac{(1-\alpha-\beta+\gamma,1-\alpha-\beta+\delta)_{N-1}}{(1-\alpha-\beta,1-v)_{N-1}}\\
&\qquad\cdot\F98{-\alpha-\beta,1-\frac{\alpha+\beta}2,-\alpha,-\beta,1-x-\alpha-\beta,-\gamma,-\delta,x-v+N,1-N}{-\frac{\alpha+\beta}2,1-\alpha,1-\beta,x,1-\alpha-\beta+\gamma,1-\alpha-\beta+\delta,1-x-\gamma-\delta-N,N-\alpha-\beta}1\\
&\Phi^{\diamondsuit,t}_N(u,v,w)\\
&=-\frac 1{\gamma\delta}+\frac 1{\gamma\delta}\frac{(1-\alpha-\beta+\gamma,1-\alpha-\beta+\delta)_{N-1}}{(1-\alpha-\beta,1-v)_{N-1}}\\
&\qquad\cdot\F76{-\alpha-\beta,1-\frac{\alpha+\beta}2,-\alpha,-\beta,-\gamma,-\delta,1-N}{-\frac{\alpha+\beta}2,1-\alpha,1-\beta,1-\alpha-\beta+\gamma,1-\alpha-\beta+\delta,N-\alpha-\beta}1.
\end{align*}
\end{Thm}

\begin{proof}
To prove the first identity, apply Lemma \ref{lem:terminating_bailey} to Theorem \ref{thm:dia_t-ohno-zagier} with $(a,b,c,d,e,f,g,N)$ given by
\[
(x,x+\alpha,x+\beta,1,-\gamma,-\delta,x-v+N,N-1).
\]
The second identity follows by taking a limit in the first.
\end{proof}

Taking $t\to 1$ gives the following analogue of Corollaries \ref{cor:xi_aoki-ohno} and \ref{cor:aoki-ohno}.
\begin{Cor}
Let $N$ be a positive integer. As formal power series in $u,v,w$, we have
\begin{align*}
&\Phi_N^{\diamondsuit,\star}(u,v,w|x)-\Phi_N^{\diamondsuit,\star}(u,v,uv|x)\\
&=(uv-w)\sum_{n=1}^{N-1}\frac{(1-u)_{n-1}(1-x-u-v,x-v+N,1-N)_n}{(1-v,x,1-x-u-N,N-u-v)_n}\frac{2n-u-v}{n(n-u-v)((n-u)(n-v)-w)}\\
&\Phi_N^{\diamondsuit,\star}(u,v,w)=-\sum_{n=1}^{N-1}\frac{(2n-u-v)(1-u)_{n-1}(1-N)_n}{(1-v,N-u-v)_n((n-u)(n-v)-w)}.
\end{align*}
\end{Cor}
The second identity follows as in Corollary \ref{cor:aoki-ohno}. The following is an analogue of Theorem \ref{thm:9f8} and Corollary \ref{cor:hyp}.
\begin{Thm}
Let $N$ be a positive integer and choose $\alpha,\beta,\gamma,\delta$ satisfying
\[
\alpha+\beta=s,\quad\alpha\beta=u,\quad \gamma+\delta=t,\quad\gamma\delta=v.
\]
As formal power series in $s,t,u,v,w$, we have
\begin{align*}
&\xi^{\diamondsuit}_N(W(s,t,u,v,w)|x)\\
&=\frac{x(x-s)}{(x-\alpha)(x-\beta)}\frac{(1+w-\gamma,1+w-\delta)_{N-1}(x-w,x-w+t)_N}{(1+w,1+w-t)_{N-1}(x-w+\gamma,x-w+\delta)_N}\\
&\qquad\cdot\F98{x,1+\frac x2,\alpha,\beta,x-w+\gamma,x-w+\delta,1+w-t,x+w-s+N,1-N}{\frac x2,1+x-\alpha,1+x-\beta,1+w-\gamma,1+w-\delta,x-w+t,1+s-w-N,x+N}1\\
&\zeta^{\diamondsuit}_N(W(s,t,u,v,w))=\frac{(1+w-\gamma,1+w-\delta)_{N-1}}{(1+w,1+w-t)_{N-1}}\F43{\alpha,\beta,1+w-t,1-N}{1+w-\gamma,1+w-\delta,1+s-w-N}1,
\end{align*}
where $W(s,t,u,v,w)$ is as in Corollary \ref{cor:hyp}.
\end{Thm}

\begin{proof}
The first identity follows as in Theorem \ref{thm:9f8} (i), and the second follows by taking a limit in the first.
\end{proof}

\subsection{Two-one formula}\label{subsec:dia_two-one_formula}

For a positive integer $N$ and an index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
\lambda_N^{\diamondsuit}(\bk)&\coloneqq \zeta_{\preceq N-1}((z_{k_1}-\delta_{k_1,1}z_{1,1-N})\cdots (z_{k_r}-\delta_{k_r,1}z_{1,1-N}))\\
\lambda_N^{\diamondsuit,\star}(\bk)&\coloneqq \sum_{\bl\preceq \bk}\lambda_N^{\diamondsuit}(\bl).
\end{align*}
By definition, for an admissible index $\bk$ with no consecutive entries equal to $1$, we have
\[
\lambda_N^{\diamondsuit}(\bk)=\zeta_N^{\diamondsuit}(\bk).
\]
Moreover, for an admissible index $\bk=(k_1,\dots,k_r)$, one verifies the antipode relation
\[
\sum_{i=0}^r(-1)^i\lambda^{\diamondsuit}_N(k_i,\dots,k_1)\zeta^{\diamondsuit,\star}_N(k_{i+1},\dots,k_r)=\delta_{r,0}.
\]
For $n\in\ZZ, m\in\ZZ\sqcup\ZZ_{1-N}$, define the connector $C_N(n,m)$ by the following formulas for integers $0\leq n\leq m<N$:
\begin{align*}
C_N(n,m)&\coloneqq \frac{\binom mn}{\binom{n+m}n}\frac{\binom{N+n-1}n}{\binom{N-1}n}\\
C_N(n,m-N)&\coloneqq C_N(n,m-1).
\end{align*}
For all other $n,m$, set the connector equal to $0$. For $0\leq n<N$, put
\[
c_N(n)\coloneqq \frac{(-1)^n\binom{N+n-1}{n}}{\binom{N-1}n}.
\]
For a nonempty index $\bk=(k_1,\dots,k_r)$ whose last entry $k_r$ may equal $0$, and an index $\bl=(l_1,\dots,l_s)$, define the connected sum by
\begin{align*}
Z_N(\bk;\bl)&\coloneqq \sum_{\substack{0<n_1\leq\cdots\leq n_r<N\\0\prec m_1\trianglelefteq\cdots\trianglelefteq m_s\trianglelefteq m_{s+1}=N-1\\m_1,\dots,m_s\in\ZZ_{0,1-N}}}\frac{2^{\#\{n_1,\dots,n_r\}}}{n_1^{k_1}\cdots n_r^{k_r}}\left(\prod_{\substack{1\leq i\leq r\\k_i:\mathrm{even}}}c_N(n_i)^{1-2\epsilon_i}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^{\lambda,+}(m_i)}{m_i^{l_i}}\right)C_N(n_r,m_1),
\end{align*}
where $\epsilon_i\in\{0,1\}$ is the number of even entries among $k_i,\dots,k_r$ reduced modulo $2$. We write $\# A$ for the cardinality of $A$. For a nonempty index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\zeta^{\sharp,\diamondsuit}_N(\bk)&\coloneqq \sum_{\substack{0<n_1\leq\cdots\leq n_r<N}}\frac{2^{\#\{n_1,\dots,n_r\}}}{n_1^{k_1}\cdots n_r^{k_r}}\prod_{\substack{1\leq i\leq r\\k_i:\mathrm{even}}}c_N(n_i)^{1-2\epsilon_i},
\end{align*}
and set $\zeta^{\sharp,\diamondsuit}_N(\varnothing)\coloneqq 1$. Next, set $\ZZ_N^{\sharp}\coloneqq \ZZ\sqcup\ZZ_{1-N}\sqcup\ZZ_N$ and define the order $\prec$ on it by
\[
n\prec n+N\prec n+1-N\prec n+1,
\]
with the convention $n+N\in\ZZ_N, n+1-N\in\ZZ_{1-N}$. Let $\trianglelefteq$ be the relation obtained from $\prec$ by allowing equality on $\ZZ,\ZZ_{1-N}$. For integers $0\leq n<m<N$, set
\begin{align*}
C_N(n+N,m-N)&=C_N(n+1-N,m-N)=\frac{(m-n)(N+n)}{m^2}C_N(n,m)\\
C_N(n+N,m)&=C_N(n+1-N,m)=0,
\end{align*}
and set the remaining values equal to $0$. This extends the connector $C_N(n,m)$ to $n\in\ZZ^{\sharp}_N,m\in\ZZ_{0,1-N}$. For a nonnegative integer $k$ and $n\in\ZZ_N^{\sharp}$, put
\[
\epsilon_{k}^{\sharp}(n)\coloneqq \begin{cases}
1,&n\in\ZZ\\
-\delta_{k,1},&n\in\ZZ_{1-N}\sqcup\ZZ_N
\end{cases}.
\]
For a nonempty index $\bk=(k_1,\dots,k_r)$ whose last entry $k_r$ may equal $0$, and an admissible index $\bl=(l_1,\dots,l_s)$, define the connected sum by
\begin{align*}
\widetilde{Z}_N(\bk;\bl)&\coloneqq \sum_{\substack{0\prec n_1\trianglelefteq\cdots\trianglelefteq n_r\preceq N-1\\0\prec m_1\preceq\cdots\preceq m_s\preceq m_{s+1}=N-1\\n_1,\dots,n_r\in\ZZ_N^{\sharp}\\n_i\notin\ZZ\Rightarrow (k_i,\epsilon_i)=(1,0)\\m_1,\dots,m_s\in\ZZ_{0,1-N}}}2^{\#\{n_i\in\ZZ;1\leq i\leq r\}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^{\sharp}(n_i)}{n_i^{k_i}}\right)\\
&\qquad\cdot \left(\prod_{\substack{1\leq i\leq r\\k_i:\mathrm{even}}}c_N(n_i)^{1-2\epsilon_i}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}^{\chi,+}(m_i)}{m_i^{l_i}}\right)C_N(n_r,m_1),
\end{align*}
where $\epsilon_i$ is as above. For an admissible index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\widetilde{\zeta}_N^{\sharp,\diamondsuit}(\bk)&\coloneqq \sum_{\substack{0\prec n_1\trianglelefteq\cdots\trianglelefteq n_r\preceq N-1\\n_1,\dots,n_r\in\ZZ_N^{\sharp}\\n_i\notin\ZZ\Rightarrow (k_i,\epsilon_i)=(1,0)}}2^{\#\{n_i\in\ZZ;1\leq i\leq r\}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^{\sharp}(n_i)}{n_i^{k_i}}\right)\prod_{\substack{1\leq i\leq r\\k_i:\mathrm{even}}}c_N(n_i)^{1-2\epsilon_i}.
\end{align*}
\begin{Prop}[Transport relations]\label{prop:two-one_transport}
For a nonempty index $\bk=(k_1,\dots,k_r)$ whose last entry may equal $0$, and an index $\bl=(l_1,\dots,l_s)$, we have
\begin{align*}
Z_N(\bk;2,\bl)&=Z_N(\bk_{\up\up};\bl)\\
Z_N(\bk;1,\bl)&=Z_N(\bk_{\to};\bl),\qquad  k_r\neq 0\\
Z_N(\bk;{}_{\up}\bl)&=Z_N(\bk_{\up},0;\bl),\qquad\bk, \bl\neq\varnothing, l_1\geq 2.
\end{align*}
For a nonempty index $\bk=(k_1,\dots,k_r)$ whose last entry may equal $0$, and an admissible index $\bl=(l_1,\dots,l_s)$, we have
\begin{align*}
\widetilde{Z}_N(\bk;2,\bl)&=\widetilde{Z}_N(\bk_{\up\up};\bl)\\
\widetilde{Z}_N(\bk;1,\bl)&=\widetilde{Z}_N(\bk_{\to};\bl),\qquad\bl\neq\varnothing, k_r\neq 0\\
\widetilde{Z}_N(\bk;{}_{\up}\bl)&=\widetilde{Z}_N(\bk_{\up},0;\bl),\qquad\bk, \bl\neq\varnothing, l_1\geq 2.
\end{align*}
\end{Prop}

\begin{proof}
For the identities involving $Z_N$, it suffices to show that for integers $1\leq n\leq m<N$ we have
\begin{align*}
\sum_{1\leq j\leq m}\frac 1{j^2}C_N(n,j)&=\frac 1{n^2}C_N(n,m)\\
\sum_{1\leq j\leq m}\left(\frac 1{j}C_N(n,j)-\frac 1{j-N}C_N(n,j-N)\right)&=\frac 1nC_N(n,m)+2\sum_{n<j\leq m}\frac 1jC_N(j,m)\\
\sum_{1\leq j< m}\left(\frac 1{j}C_N(n,j)-\frac 1{j-N}C_N(n,j-N)\right)&=\frac 1nC_N(n,m-N)+2\sum_{n<j<m}\frac 1jC_N(j,m-N)\\
\frac 1mC_N(n,m)&=\frac 1nC_N(n,m)+\frac 2n\sum_{n<j\leq m}\frac{c_N(n)}{c_N(j)}C_N(j,m).
\end{align*}
For the first identity, observe that for $1\leq j\leq m$ we have
\[
\frac 1{j^2}C_N(n,j)=\frac 1{n^2}(C_N(n,j)-C_N(n,j-1)).
\]
Sum over $1\leq j\leq m$ and use $C_N(n,0)=0$. The third identity follows from the second by taking $m\mapsto m-1$. To prove the second, first observe that
\begin{align*}
(m-j+1)(N+j-1)C_N(j-1,m)=(m+j)(N-j)C_N(j,m).
\end{align*}
Subtracting $(m-j)(N+j)C_N(j,m)$ from both sides gives
\[
(m-j+1)(N+j-1)C_N(j-1,m)-(m-j)(N+j)C_N(j,m)=2j(N-m)C_N(j,m).
\]
Summing over $n<j$ and dividing both sides by $N-m$ gives
\[
\frac{(m-n)(N+n)}{N-m}C_N(n,m)=2\sum_{n<j\leq m}jC_N(j,m).
\]
Combining this with the first identity gives
\begin{align*}
2\sum_{n<j\leq m}\frac 1jC_N(j,m)&=2\sum_{\substack{n<j\leq m\\1\leq k\leq m}}\frac j{k^2}C_N(j,k)\\
&=\sum_{\substack{1\leq k\leq m}}\frac 1{k^2}\frac{(k-n)(N+n)}{N-k}C_N(n,k)\\
&=\sum_{\substack{1\leq k\leq m}}\left(\frac{C_N(n,k)}{k}-\frac{C_N(n,k-N)}{k-N}-\frac{n}{k^2}C_N(n,k)\right)\\
&=\sum_{\substack{1\leq k\leq m}}\left(\frac{C_N(n,k)}{k}-\frac{C_N(n,k-N)}{k-N}\right)-\frac 1nC_N(n,m),
\end{align*}
as required. For the fourth identity, the definition gives, for $1\leq j\leq m<N$,
\begin{align*}
(m+j)\frac{C_N(j,m)}{c_N(j)}&=-(m-j+1)\frac{C_N(j-1,m)}{c_N(j-1)}.
\end{align*}
Hence
\[
(m-j)\frac{C_N(j,m)}{c_N(j)}-(m-j+1)\frac{C_N(j-1,m)}{c_N(j-1)}=2m\frac{C_N(j,m)}{c_N(j)}.
\]
Summing over $n<j\leq m$ gives
\[
2m\sum_{n<j\leq m}\frac{C_N(j,m)}{c_N(j)}=-(m-n)\frac{C_N(n,m)}{c_N(n)}.
\]
Hence
\[
\frac 2n\sum_{n<j\leq m}\frac{c_N(n)}{c_N(j)}C_N(j,m)=\left(\frac 1m-\frac 1n\right)C_N(n,m),
\]
as required. For the identities involving $\widetilde{Z}_N$, use $C_N(n+N,m-N)=C_N(n+1-N,m-N)$. In addition to the identities proved above, it suffices to show that for integers $0\leq n<m<N$ we have
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
-\sum_{n<j\leq m}\frac 1{j-N}C_N(n+N,j-N)&=2\sum_{n<j\leq m}\frac 1jC_N(j,m)\\
\sum_{n\leq j<m}\left(\frac 1{j+1-N}+\frac 1{j+N}\right)C_N(j+N,m-N)&=\frac{C_N(n,m-N)}{m-N}\\
\frac 1{n+1-N}C_N(n+N,m-N)+\sum_{n<j<m}\left(\frac 1{j+1-N}+\frac 1{j+N}\right)C_N(j+N,m-N)&=\frac{C_N(n+N,m-N)}{m-N}.
\end{align*}
\endgroup
For the first identity, the difference formula for $C_N(j,k)$ and the evaluation of $\sum_{n<j\leq k}jC_N(j,k)$ give
\begin{align*}
2\sum_{n<j\leq k}\frac 1j(C_N(j,k)-C_N(j,k-1))&=\frac 2{k^2}\sum_{n<j\leq k}jC_N(j,k)=-\frac{C_N(n+N,k-N)}{k-N}.
\end{align*}
Summing over $n<k\leq m$ gives the result. For the second identity, the definition gives
\[
\left(\frac 1{j+1-N}+\frac 1{j+N}\right)C_N(j+N,m-N)=\frac 1{m-N}(C_N(j,m-N)-C_N(j+1,m-N)).
\]
Sum over $n\leq j<m$. Subtracting $\frac{1}{n+N}C_N(n+N,m-N)$ from both sides of the second identity and simplifying gives the third identity.

\end{proof}

\begin{Prop}[Boundary conditions]\label{prop:two-one_boundary}
For an index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
Z_N(0;\bk)&=-\lambda^{\diamondsuit,\star}_N(\bk),\qquad \bk\neq\varnothing, k_1\geq 2\\
Z_N(1;\bk)&=\lambda^{\diamondsuit,\star}_N(1,\bk)\\
Z_N(\bk;\varnothing)&=\zeta_N^{\sharp,\diamondsuit}(\bk),\qquad \bk\neq\varnothing.
\end{align*}
For a nonempty admissible index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
\widetilde{Z}_N(0;\bk)&=-\zeta^{\diamondsuit,\star}_N(\bk),\qquad k_1\geq 2\\
\widetilde{Z}_N(1;\bk)&=\zeta^{\diamondsuit,\star}_N(1,\bk),\quad \widetilde{Z}_N(\bk;\varnothing)=\widetilde{\zeta}_N^{\sharp,\diamondsuit}(\bk).
\end{align*}
\end{Prop}

\begin{proof}
We first prove the identities involving $Z_N$. The third follows directly from the definition and $C_N(n,N-1)=1$. The proof of Proposition \ref{prop:two-one_transport} gives
\[
2m\sum_{n<j\leq m}\frac{C_N(j,m)}{c_N(j)}=-(m-n)\frac{C_N(n,m)}{c_N(n)},
\]
and the same argument applies when $n=0$. Since $C_N(0,m)=c_N(0)=1$, dividing both sides by $m$ gives
\[
2\sum_{0<j\leq m}\frac{C_N(j,m)}{c_N(j)}=-1,\qquad 1\leq m<N.
\]
As $k_1\geq 2$, this proves the first identity. For the second, it suffices to show that for integers $0\leq m< N$ we have
\[
\sum_{1\leq j\leq m}\left(\frac 1j-\frac 1{j-N}\right)=2\sum_{1\leq j\leq m}\frac 1jC_N(j,m).
\]
In the proof of Proposition \ref{prop:two-one_transport}, we obtained
\[
2\sum_{n<j\leq m}\frac 1jC_N(j,m)=\sum_{\substack{1\leq k\leq m}}\frac 1{k^2}\frac{(k-n)(N+n)}{N-k}C_N(n,k).
\]
Substituting $n=0$ gives
\[
2\sum_{0<j\leq m}\frac 1jC_N(j,m)=\sum_{\substack{1\leq k\leq m}}\frac{N}{k(N-k)}=\sum_{1\leq k\leq m}\left(\frac 1k-\frac 1{k-N}\right),
\]
as required. We next prove the identities involving $\widetilde{Z}_N$. The first and third follow as for $Z_N$. Let $1\leq m<N$. For the second identity, it suffices to show, in addition to the identity above, that
\[
2\sum_{1\leq j<m}\frac{C_N(j,m-N)}{j}-\sum_{0\leq j<m}\left(\frac 1{j+1-N}+\frac 1{j+N}\right)C_N(j+N,m-N)=\sum_{1\leq j<m}\frac 1j-\sum_{1\leq j\leq m}\frac 1{j-N}.
\]
Replacing $m$ by $m-1$ in the displayed identity obtained by setting
$n=0$ and using $C_N(j,m-N)=C_N(j,m-1)$, we get
\[
2\sum_{1\leq j<m}\frac{C_N(j,m-N)}{j}=\sum_{1\leq j< m}\left(\frac 1j-\frac 1{j-N}\right).
\]
Combining this with the identity established in the proof of Proposition \ref{prop:two-one_transport} gives
\[
\sum_{0\leq j<m}\left(\frac 1{j+1-N}+\frac 1{j+N}\right)C_N(j+N,m-N)=\frac{C_N(0,m-N)}{m-N}=\frac 1{m-N},
\]
as required.
\end{proof}

\begin{Thm}[Two-one formula]\label{thm:dia_two-one_formula}
For an index $\bk$, we have
\begin{align*}
\lambda_N^{\diamondsuit,\star}(\mu(\bk))&=(-1)^{\wt(\bk)-\dep(\bk)}\zeta^{\sharp,\diamondsuit}_N(\bk).
\end{align*}
For an admissible index $\bk$, we also have
\begin{align*}
\zeta_N^{\diamondsuit,\star}(\mu(\bk))&=(-1)^{\wt(\bk)-\dep(\bk)}\widetilde{\zeta}^{\sharp,\diamondsuit}_N(\bk).
\end{align*}
\end{Thm}

\begin{proof}
For the first identity, repeatedly applying Proposition \ref{prop:two-one_transport} gives, for a nonempty index $\bk=(k_1,\dots,k_r)$,
\begin{align*}
Z_N(\mu^{-1}(\bk);\varnothing)&=Z_N(0;\bk),\qquad k_1\geq 2\\
Z_N(\mu^{-1}(\bk);\varnothing)&=Z_N(1;k_2,\dots,k_r),\qquad k_1=1.
\end{align*}
Proposition \ref{prop:two-one_boundary} now gives the desired identity. The proof of the second is similar.
\end{proof}
In particular, we obtain the following result.
\begin{Cor}\label{cor:two-one}
Let $r$ be a positive integer. If $n_1,\dots,n_{r}$ are nonnegative integers, then
\[
\lambda_N^{\diamondsuit,\star}(1,\{2\}^{n_1},\dots,1,\{2\}^{n_r})=\sum_{\bl\preceq (2n_1+1,\dots,2n_r+1)}2^{\dep(\bl)}\zeta_N(\bl).
\]
In particular, if $n_1,\dots,n_r$ are positive integers, then
\[
\zeta_N^{\diamondsuit,\star}(1,\{2\}^{n_1},\dots,1,\{2\}^{n_r})=\sum_{\bl\preceq (2n_1+1,\dots,2n_r+1)}2^{\dep(\bl)}\zeta_N(\bl).
\]
\end{Cor}

To illustrate Theorem \ref{thm:dia_two-one_formula}, for $\bk=(1,1,2)$ we have
\begin{align*}
\lambda_N^{\diamondsuit,\star}(1,1,2)&=4\sum_{0<n<m<N}\frac 1{nm^3}+2\sum_{0<n<N}\frac 1{n^4}\\
\zeta_N^{\diamondsuit,\star}(1,1,2)&=4\sum_{0<n<m<N}\frac 1{nm^3}-2\sum_{0<n\leq m<N}\frac 1{(n-N)m^3}-2\sum_{0\leq n<m<N}\frac 1{(n+N)m^3}+2\sum_{0<n<N}\frac 1{n^4}.
\end{align*}
For $\bk=(2), (3), (1,4)$, we have
\begin{align*}
\lambda_N^{\diamondsuit,\star}(2)&=\zeta_N^{\diamondsuit,\star}(2)=-2\sum_{0<n<N}\frac 1{n^2c_N(n)}\\
\lambda_N^{\diamondsuit,\star}(3)&=\zeta_N^{\diamondsuit,\star}(3)=-4\sum_{0<n<m<N}\frac 1{nm^2c_N(m)}-2\sum_{0<n<N}\frac 1{n^3c_N(n)}\\
\lambda_N^{\diamondsuit,\star}(1,4)&=\zeta_N^{\diamondsuit,\star}(1,4)=\sum_{0<n\leq m\leq l<N}\frac{2^{\#\{n,m,l\}}c_N(n)}{n^2ml^2c_N(l)}.
\end{align*}

\subsection{The block shuffle identity}\label{subsec:dia_block_shuffle}

Hirose and Sato proved the block shuffle identity for multiple zeta values. It can be stated as follows.

\begin{Thm}[Hirose--Sato {\cite[Theorem 10]{hs1}}]
For nonempty indices $\bk,\bl$ admissible at both ends, we have
\[
\zeta(\block(\bk\bsh \bl))=0.
\]
\end{Thm}

We conjecture the following analogue.

\begin{Conj}
For a positive integer $N$ and nonempty indices $\bk$ and $\bl$ admissible at both ends, with all entries of the latter odd, we have
\[
\zeta^{\diamondsuit}_N(\block(\bk\bsh \bl))=0.
\]
\end{Conj}
Seki \cite[Theorem 1.3]{se3} proved a special case of this conjecture. For multiple zeta-star values, we obtain the following analogue of the block shuffle identity.

\begin{Thm}\label{thm:star_block_shuffle}
For admissible indices $\bk,\bl$, we have
\[
\zeta^{\star}(\mu(\bk\bsh\bl))=\zeta^{\star}(\mu(\bk))\zeta^{\star}(\mu(\bl)).
\]
\end{Thm}
We prove this theorem in Section \ref{subsec:two-one}. Charlton \cite{c3} also considered a special case. We conjecture the following analogue of Theorem \ref{thm:star_block_shuffle}.

\begin{Conj}
Let $N$ be a positive integer.
\begin{enumerate}[(i)]
\item For indices $\bk,\bl$ with all entries of $\bl$ odd, we have
\[
\lambda_N^{\diamondsuit,\star}(\mu(\bk\bsh\bl))=\lambda_N^{\diamondsuit,\star}(\mu(\bk))\lambda_N^{\diamondsuit,\star}(\mu(\bl)).
\]
\item For an admissible index $\bk$ and an index $\bl$ of maximal height with all entries odd, we have
\[
\xi_N^{\diamondsuit,\star}(\mu(\bk\bsh\bl)|x)=\xi_N^{\diamondsuit,\star}(\mu(\bk)|x)\xi_N^{\diamondsuit,\star}(\mu(\bl)|x).
\]
\end{enumerate}
\end{Conj}

\subsection{Drop1 relations}\label{subsec:dia_drop1}
For a positive integer $n$, put
\[[n]\coloneqq \{1,2,\dots,n\},
\]
with $[0]\coloneqq \varnothing$. For an index $\bl=(l_1,\dots,l_{2s})$ of even depth, set
\[
\bl_{=1}\coloneqq \{i\in [2s];l_i=1\},\quad \bl_{>1}\coloneqq \{i\in [2s];l_i>1\}.
\]
For a subset $S$ of $\ZZ$, define
\begin{align*}
\eo(S)&\coloneqq \{A\subset S;i\in A_{\ev}\Longleftrightarrow i+1\in A_{\od}\}\\
\oe(S)&\coloneqq \{A\subset S;i\in A_{\od}\Longleftrightarrow i+1\in A_{\ev}\}\\
\eo_\times(S)&\coloneqq \{A\subset S;i\in A_{\ev}\Longrightarrow i+1\notin A_{\od}\}\\
\oe_\times(S)&\coloneqq \{A\subset S;i\in A_{\od}\Longrightarrow i+1\notin A_{\ev}\},
\end{align*}
where the conditions above are imposed for every $i\in\ZZ$ and $A_{\ev},A_{\od}$ denote the sets of even and odd elements of $A$, respectively. For subsets $A,B$ of $[2s]$, write $[2s]\setminus A=\{i_1,\dots,i_r\}, i_1<\cdots<i_r$ and put
\[
\bl_{A,B}\coloneqq (l_{i_1}',\dots,l_{i_r}'),\quad l_i'\coloneqq \begin{cases}
l_i-1,&i\in B\\
l_i,&i\notin B
\end{cases},\qquad i\in [2s].
\]
Define a map $\mathfrak{D}$ from the set of indices of even depth
to $\mathfrak{H}$ recursively by
$\mathfrak{D}(\varnothing)\coloneqq 1$ and,
for each nonempty index $\bl$ of even depth, by
\begin{align*}
\mathfrak{D}(\bl)&\coloneqq \sum_{\substack{A\in\eo(\bl_{=1})\\B\in\eo_\times(\bl_{>1})\\\#A+\#B\geq 1}}(-1)^{\#B-1}\mathfrak{D}(\bl_{A,B})(X+(1-\delta_{\#A+\#B,1})Y)X^{\#A+\#B-1}\\
&\qquad+\sum_{\substack{A\in\oe(\bl_{=1})\\B\in\oe_\times(\bl_{>1})\\\#A+\#B\geq 2}}(-1)^{\# B}\mathfrak{D}(\bl_{A,B})YX^{\#A+\#B-1}.
\end{align*}
Write an admissible index $\bk$ in terms of positive integers $a_1,\dots,a_s,b_1,\dots,b_s$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1),
\]
and set $\mathcal{D}(\bk)\coloneqq \mathfrak{D}(a_1,b_1,\dots,a_s,b_s)$. This is the Drop1 operator introduced by Hirose, Maesaka, Seki, and Watanabe. By definition, $\mathcal{D}$ takes values in the span of indices of maximal height. Write $I_0$ for the set of admissible indices. The same authors proved the following result.

\begin{Thm}[Hirose--Maesaka--Seki--Watanabe {\cite[Theorems 2.5 and 2.6]{hmsw}}]\label{thm:drop1}
The following assertions hold.
\begin{enumerate}[(i)]
\item For an admissible index $\bk$, we have
\[
\zeta^{\diamondsuit}(\bk)=\zeta^{\diamondsuit}(\mathcal{D}(\bk)).
\]
\item Take the domain of $\zeta^{\diamondsuit}$ to be the $\QQ$-vector space spanned by admissible indices. Then
\[
\ker\zeta^{\diamondsuit}=\mathrm{span}_\QQ\{\bk-\mathcal{D}(\bk);\bk\in I_0\}.
\]
\end{enumerate}
\end{Thm}

By analogy, Conjecture \ref{conj:isom} suggests the following assertion.
\begin{Conj}\label{conj:drop1}
The following assertions hold.
\begin{enumerate}[(i)]
\item For an admissible index $\bk$, we have
\[
\chi(\bk|x)=\chi(\mathcal{D}(\bk)|x).
\]
\item Take the domain of $\chi(\cdot|x)$ to be the $\QQ$-vector space spanned by admissible indices. Then
\[
\ker\chi(\cdot|x)=\mathrm{span}_\QQ\{\bk-\mathcal{D}(\bk);\bk\in I_0\}.
\]
\end{enumerate}
\end{Conj}
This conjecture is equivalent to the second part of Conjecture \ref{conj:isom}. For an admissible index $\bk$, put
\[
\mathcal{D}^\star(\bk)\coloneqq \sum_{\bl\preceq \bk}\mathcal{D}(\bl).
\]
Combining Corollary \ref{cor:two-one} with Theorem \ref{thm:drop1} (ii) gives the following result.
\begin{Prop}
For a nonempty index $\bk=(k_1,\dots,k_r)$, we have
\[
\mathcal{D}^{\star}(1,\{2\}^{k_1},\dots,1,\{2\}^{k_r})=\sum_{\bl\preceq(2k_1+1,\dots,2k_r+1)}2^{\dep(\bl)}\bl.
\]
\end{Prop}
Assuming Conjecture \ref{conj:drop1}, this result and Corollary \ref{cor:kxy} (iii) imply Conjecture \ref{conj:two-one}.

Write $F(k)$ for the set of indices of maximal height and weight $k$. We conjecture the following generalization of Theorem \ref{thm:drop1} to $\xi^\diamondsuit$.
\begin{Conj}\label{conj:xi_drop1}
For an admissible index $\bk$ of weight $k$, there is a unique family of integers $c(\bk;\bl;\boldsymbol{\epsilon})$ independent of $N,x$ such that, for every positive integer $N$,
\begin{align*}
\xi_N^{\diamondsuit}(\bk|x)=\sum_{\substack{0\leq s\\\bl=(l_1,\dots,l_s)\in F(k)\\\boldsymbol{\epsilon}=(\epsilon_1,\dots,\epsilon_s)\in \{0,x\}^s}}c(\bk;\bl;\boldsymbol{\epsilon})\zeta_N(z_{l_1,\epsilon_1}\cdots z_{l_s,\epsilon_s})
\end{align*}
as an identity of rational functions in $x$.
\end{Conj}

Here $\zeta_N$ denotes the mixed multiple harmonic sum introduced in Section \ref{sec:relation}.

\subsection{Algebraic structure}\label{subsec:dia_algebra}
Corresponding to Conjecture \ref{conj:algebra}, we make the following conjecture.
\begin{Conj}
The space $\mathcal{Z}^{\diamondsuit,x}$ is a graded $\QQ$-algebra. More precisely, for nonnegative integers $k,l$,
\[
\mathcal{Z}_k^{\diamondsuit,x}\mathcal{Z}_l^{\diamondsuit,x}\subset \mathcal{Z}_{k+l}^{\diamondsuit,x}.
\]
\end{Conj}

Hirose, Maesaka, Seki, and Watanabe determined the dimensions of $\mathcal{Z}_k^{\diamondsuit}$ and obtained the following result.

\begin{Thm}[Hirose--Maesaka--Seki--Watanabe {\cite[Theorem 2.4]{hmsw}}]
As an identity of formal power series in $t$, we have
\[
\sum_{0\leq k}(\dim_\QQ \mathcal{Z}_k^{\diamondsuit})t^k=\frac{1-t}{1-t-t^2}.
\]
\end{Thm}
This is the counterpart of the identity for $\chi$ in Conjecture~\ref{conj:chi_dim}.
Numerical experiments through weight $21$ suggest the following dimensions for $\mathcal{Z}_k^{\diamondsuit,x}$:
\begin{align*}
\sum_{0\leq k}(\dim_\QQ\mathcal{Z}_k^{\diamondsuit,x})t^k&\overset{\text{?}}=1+t^2+2t^3+3t^4+5t^5+10t^6+16t^7+30t^8+51t^9+90t^{10}+158t^{11}+277t^{12}\\
&\qquad+482t^{13}+847t^{14}+1476t^{15}+2581t^{16}+4507t^{17}+7870t^{18}\\
&\qquad+13733t^{19}+23975t^{20}+41826t^{21}+\cdots.
\end{align*}
Through weight~$15$, these agree with the conjectural dimensions for the two-variable function $\xi$ listed in Section~\ref{subsec:algebra}.
We next consider $\calZ_k^{\diamondsuit,x}\cap\calZ_k^{\diamondsuit}$. Since $\lim_{x\to i\infty}\xi^{\diamondsuit}(\bk|x)=\zeta^{\diamondsuit}(\bk)$, this intersection is spanned by the $\QQ$-linear combinations of $\xi^{\diamondsuit}(\bk|x)$ that are independent of $x$. The case $n=1$ of Theorem \ref{thm:dia_derivation} (i) gives
\[
\frac{d}{dx}\xi^\diamondsuit(\bk|x)=-\xi^\diamondsuit(\partial_1(\bk)|x).
\]
Consequently, the condition
\[
\sum_{\bk\in I_0(k)}c_{\bk}\xi^\diamondsuit(\bk|x)\in \calZ_k^{\diamondsuit,x}\cap\calZ_k^{\diamondsuit},\qquad c_{\bk}\in\QQ
\]
is equivalent to
\[
\sum_{\bk\in I_0(k)}c_{\bk}\xi^\diamondsuit(\partial_1(\bk)|x)=0.
\]
This characterizes the intersection in terms of relations for $\xi^{\diamondsuit}$. We make the following conjecture.
\begin{Conj}
For a positive integer $k$, we have
\[
\calZ_k^{\diamondsuit,x}\cap\calZ_k^{\diamondsuit}=\mathrm{span}_\QQ\{\zeta^{\diamondsuit,\star}(k_1,\dots,k_r);r\geq 2,k_1,\dots,k_r\in\{1,2\},k_1=1,k_r=2,k_1+\cdots+k_r=k\}.
\]
\end{Conj}
The inclusion
\[
\calZ_k^{\diamondsuit,x}\cap\calZ_k^{\diamondsuit}\supset\mathrm{span}_\QQ\{\zeta^{\diamondsuit,\star}(k_1,\dots,k_r);r\geq 2,k_1,\dots,k_r\in\{1,2\},k_1=1,k_r=2,k_1+\cdots+k_r=k\}
\]
follows from Corollary \ref{cor:xi_dia_two-one}, so the conjecture amounts to the reverse inclusion.

Next, for an index $\bk$, put
\[
\lambda^{\diamondsuit}(\bk)\coloneqq (\lambda_N^{\diamondsuit}(\bk))_N\in\QQ^{\NN}.
\]
For a nonnegative integer $k$, define
\begin{align*}
\calZ_{k}^{\lambda,\diamondsuit}&\coloneqq \mathrm{span}_\QQ\{\lambda^{\diamondsuit}(\bk);\bk\in I(k)\},\quad \calZ^{\lambda,\diamondsuit}\coloneqq \bigoplus_{0\leq k}\calZ_{k}^{\lambda,\diamondsuit}\\
\calZ_{\adm,k}^{\lambda,\diamondsuit}&\coloneqq \mathrm{span}_\QQ\{\lambda^{\diamondsuit}(\bk);\bk\in I_0(k)\},\quad \calZ_{\adm}^{\lambda,\diamondsuit}\coloneqq \bigoplus_{0\leq k}\calZ_{\adm,k}^{\lambda,\diamondsuit}.
\end{align*}
Assign degree $k$ to the elements of $\calZ_{k}^{\lambda,\diamondsuit}$. We make the following conjecture.
\begin{Conj}
The following assertions hold.
\begin{enumerate}[(i)]
\item The spaces $\calZ^{\lambda,\diamondsuit}_{\adm},\calZ^{\lambda,\diamondsuit}$ are graded $\QQ$-algebras.
\item Give the polynomial ring $\calZ^{\lambda,\diamondsuit}_{\adm}[X]$ the grading in which $X$ has degree $1$. Then
\[
X\mapsto \lambda^{\diamondsuit}(1)
\]
induces an isomorphism of graded algebras
\[
\calZ^{\lambda,\diamondsuit}_{\adm}[X]\simeq \calZ^{\lambda,\diamondsuit}.
\]
\end{enumerate}
\end{Conj}

This conjecture would give the following identity for the dimension generating functions:
\[
\sum_{0\leq k}(\dim_\QQ \calZ_k^{\lambda,\diamondsuit})t^k\overset{\text{?}}=\frac 1{1-t}\sum_{0\leq k}(\dim_\QQ \calZ_{\adm,k}^{\lambda,\diamondsuit})t^k.
\]
Numerical experiments suggest that the dimensions are given by
\begin{align*}
&\sum_{0\leq k}(\dim_\QQ \calZ_{\adm,k}^{\lambda,\diamondsuit})t^k\\
&\overset{\text{?}}=1+t^2+t^3+3t^4+5t^5+9t^6+17t^7+30t^8+56t^9+101t^{10}+185t^{11}+337t^{12}\\
&\qquad+615t^{13}+1121t^{14}+2044t^{15}+3726t^{16}+6793t^{17}+12384t^{18}+22575t^{19}+41153t^{20}+\cdots.
\end{align*}
For nonnegative integers $0\leq d\leq k$, consider the admissible indices $\bk$ of weight $k$ and depth at most $d$. Denote the $\QQ$-vector spaces spanned by the respective values $\lambda^{\diamondsuit}(\bk), \xi^{\diamondsuit}(\bk|x)$ by $\calF_d\calZ_{\adm,k}^{\lambda,\diamondsuit},\calF_d\calZ_k^{\diamondsuit,x}$, and define
\[
\gr_d\calZ_{\adm,k}^{\lambda,\diamondsuit}\coloneqq\calF_d\calZ_{\adm,k}^{\lambda,\diamondsuit}/\calF_{d-1}\calZ_{\adm,k}^{\lambda,\diamondsuit},\quad\gr_d\calZ_{k}^{\diamondsuit,x}\coloneqq\calF_d\calZ_{k}^{\diamondsuit,x}/\calF_{d-1}\calZ_{k}^{\diamondsuit,x},
\]
with $\calF_{-1}\calZ_{\adm,k}^{\lambda,\diamondsuit}\coloneqq\calF_{-1}\calZ_k^{\diamondsuit,x}\coloneqq 0$. Rank computations over finite fields give estimates for
\[
\dim_\QQ\gr_d\calZ_{\adm,k}^{\lambda,\diamondsuit},\quad\dim_\QQ\gr_d\calZ_k^{\diamondsuit,x}
\]
listed in Tables \ref{tab:lambda-diamond-depth-dimensions} and \ref{tab:xi-diamond-depth-dimensions}.

\section{Iterated beta integrals}\label{sec:iterated_beta}
Hirose and Sato \cite{hs2} give a systematic treatment of iterated beta integrals. In this section we give iterated beta integral representations for several one-variable analogues of multiple zeta values.
\subsection{Definitions}\label{subsec:beta_definition}
A tangential base point $v_p$ consists of a point $p\in\PP^1$ and a tangent vector $v\in T_p\PP^1\setminus\{0\}=\CC^\times$ at that point. For a subset $M$ of $\PP^1$, a path from the tangential base point $v_p$ to the tangential base point $w_q$ is a continuous, piecewise smooth curve $\gamma :[0,1]\to \PP^1, \gamma((0,1))\subset M\subset \PP^1$ satisfying $\gamma(0)=p, \gamma'(0)=v, \gamma(1)=q, \gamma'(1)=-w$. For tangential base points $v_p,w_q$, we denote by $\pi_1(M,v_p,w_q)$ the set of homotopy classes of paths in $M$ from $v_p$ to $w_q$. For tangential base points $x,y,z$, the product
\[
\pi_1(M,x,y)\times\pi_1(M,y,z)\to \pi_1(M,x,z),\qquad (\gamma_1,\gamma_2)\mapsto \gamma_1\gamma_2
\]
and the inversion map
\[
\pi_1(M,x,y)\to \pi_1(M,y,x),\qquad \gamma\mapsto \gamma^{-1}
\]
are defined in the natural way. Given differential forms $\omega_1,\dots,\omega_r$, we define the iterated integral of their formal concatenation by
\[
I_\gamma(\omega_1\cdots\omega_r)\coloneqq \int_{0<t_1<\cdots<t_r<1}\omega_1(\gamma(t_1))\cdots \omega_r(\gamma(t_r)).
\]
Take $M=\PP^1\setminus \{0,1,\infty\}$ with tangential base points $0'\coloneqq 1_0, 1'\coloneqq (-1)_1$. Let $\dch\in\pi_1(M,0',1')$ be the homotopy class of the straight path $t\to t$. Let $\alpha\in \pi_1(M,1',1')$ be the homotopy class of a loop winding once in the positive direction around $1$ in a sufficiently small neighborhood of that point, and set $\beta\coloneqq \dch\,\alpha\,\dch^{-1}\in\pi_1(M,0',0')$. These are the paths of integration defined by Hirose \cite{hi1}. Set
\begin{align*}
&A_x(t)\coloneqq \frac{t^{x-1}}{1-t}\,dt,\quad B_x(t)\coloneqq t^{x-1}(1-t)^{-x}\,dt,\quad C_x(t)\coloneqq \frac{(1-t)^{x-1}}t\,dt\\
&X(t)\coloneqq \frac{dt}{t},\quad Y(t)\coloneqq \frac{dt}{1-t},\quad Z(t)\coloneqq\frac{dt}{t(1-t)},\quad\overline{Y}(t)\coloneqq -\frac{dt}{1+t}.
\end{align*}
We take the branches of $\ln t,\ln(1-t)$ that are real on $0<t<1$, so that, for example,
\[
t^x=\exp(x\ln t),\quad(1-t)^x=\exp(x\ln(1-t)).
\]
More generally, consider the differential forms
\[
\left[\begin{matrix}x,y\\a,b\end{matrix}\right](t)\coloneqq \frac{dt}{(t-x)^a(t-y)^{1-b}}
\]
and the associated iterated integrals
\begin{align*}
\mathrm{B}_\gamma\left({z_0\atop a_0}\bigg|\cdots\bigg|{z_n\atop a_n}\right)\coloneqq I_\gamma\left(\left[\begin{matrix}z_0,z_1\\a_0,a_1\end{matrix}\right]\cdots \left[\begin{matrix}z_{n-1},z_n\\a_{n-1},a_n\end{matrix}\right]\right)
\end{align*}
studied by Hirose and Sato. In particular, when $\gamma(0)$ is $z_0$ or $\infty$ and $\gamma(1)$ is $z_n$ or $\infty$, set
\begin{align*}
\bullet\coloneqq \begin{cases}
\mathrm{f},& \gamma(0)=z_0\\
\infty,&\gamma(0)=\infty
\end{cases},\quad\circ\coloneqq \begin{cases}
\mathrm{f},& \gamma(1)=z_n\\
\infty,&\gamma(1)=\infty
\end{cases}
\end{align*}
and write $\mathrm{B}_\gamma^{\bullet,\circ}$ for $\mathrm{B}_\gamma$. With this notation, define
\[
\widehat{\mathrm{B}}_\gamma^{\bullet,\circ}\left({z_0\atop a_0}\bigg|\cdots\bigg|{z_n\atop a_n}\right)\coloneqq \frac{\mathrm{B}_\gamma^{\bullet,\circ}\left({z_0\atop a_0}\bigg|\cdots\bigg|{z_n\atop a_n}\right)}{\mathrm{B}_\gamma^{\bullet,\circ}\left({z_0\atop a_0}\bigg|{z_n\atop a_n}\right)}.
\]

\subsection{Integral representations}\label{subsec:beta_integrals}

For an admissible index $\bk$, set
\[
\zeta^{\star}(\bk|x)\coloneqq \sum_{\bl\preceq\bk}\zeta(\bl|x).
\]
For an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\lambda_{\alt}(\bk|x)&\coloneqq \sum_{i=0}^r(-1)^{r-i}\chi^+(k_1,\dots,k_i|1-x)\lambda_{\alt}^{+,\star}(k_r,\dots,k_{i+1}|x)\\
\lambda_{\alt,\calRS}(\bk|x)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\lambda_{\alt}^+(k_1,\dots,k_i|x)\lambda_{\alt}^+(k_r,\dots,k_{i+1}|1-x)\\
\chi_{\alt}(\bk|x)&\coloneqq\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\lambda^+(k_1,\dots,k_i|1-x)\lambda_{\alt}^+(k_r,\dots,k_{i+1}|x)\\
\lambda_{\alt}^{+,\star}(\bk|x)&\coloneqq \sum_{\bl\preceq\bk}\lambda_{\alt}^{+}(\bl|x),\quad \lambda_{\alt}^{\star}(\bk|x)\coloneqq \sum_{\bl\preceq\bk}\lambda_{\alt}(\bl|x)\\
\lambda_{\alt,\calRS}^{\star}(\bk|x)&\coloneqq \sum_{\bl\preceq\bk}\lambda_{\alt,\calRS}(\bl|x),\quad \chi_{\alt}^{\star}(\bk|x)\coloneqq \sum_{\bl\preceq\bk}\chi_{\alt}(\bl|x).
\end{align*}
The definitions imply that, for every admissible index $\bk$ with no consecutive entries equal to $1$,
\[
\lambda_{\alt}(\bk|x)=\lambda(\bk|x),\quad \chi_{\alt}(\bk|x)=\chi(\bk|x).
\]

The following two theorems are due to Hirose and Sato.
\begin{Thm}[Hirose--Sato {\cite[Theorem 28 and Corollary 30]{hs2}}]\label{thm:translation}
Let $n\geq 1, z_0,\dots,z_n\in\CC, z_0\neq z_n$. For $\bullet\in\{\mathrm{f},\infty\}$, set
\[
p\coloneqq \begin{cases}
z_0,&\bullet=\mathrm{f}\\
\infty,&\bullet=\infty
\end{cases}.
\]
Let $\gamma$ be a simple path from $p$ to $z_n$ satisfying
\[
\gamma((0,1))\cap \{z_0,\dots,z_n\}=\varnothing.
\]
Then, for any $c\in\CC$,
\[
\widehat{\mathrm{B}}_\gamma^{\bullet,\mathrm{f}}\left({z_0\atop a_0}\bigg|\cdots\bigg|{z_n\atop a_n}\right)=\widehat{\mathrm{B}}_\gamma^{\bullet,\mathrm{f}}\left({z_0\atop a_0+c}\bigg|\cdots\bigg|{z_n\atop a_n+c}\right)
\]
as an identity of meromorphic functions of $a_0,\dots,a_n$.
\end{Thm}

\begin{Thm}[Hirose--Sato {\cite[Theorem 14 (2)]{hs2}}]\label{thm:endpoint}
For $\bullet\in\{\mathrm{f},\infty\}$, we have
\[
\widehat{\mathrm{B}}_\gamma^{\bullet,\mathrm{f}}\left({z_0\atop a_0}\bigg|\cdots\bigg|{z_{n-1}\atop a_{n-1}}\bigg|{z_n\atop 0}\right)=\frac{(z_n-z_0)^{a_0}}{(z_n-z_{n-1})^{a_{n-1}}}\mathrm{B}_\gamma\left({z_0\atop a_0}\bigg|\cdots\bigg|{z_{n-1}\atop a_{n-1}}\right).
\]
Moreover,
\[
\widehat{\mathrm{B}}_\gamma^{\mathrm{f},\mathrm{f}}\left({z_0\atop 1}\bigg|{z_1\atop a_1}\bigg|\cdots\bigg|{z_{n}\atop a_{n}}\right)=\frac{(z_0-z_n)^{1-a_n}}{(z_0-z_1)^{1-a_1}}\mathrm{B}_\gamma\left({z_1\atop a_1}\bigg|\cdots\bigg|{z_{n}\atop a_{n}}\right).
\]
\end{Thm}

The following integral representations are special cases of results of Hirose and Sato \cite[Corollaries 30 and 31]{hs2}. The first two are reformulations of Theorems 49 and 50 of the same paper.
\begin{Prop}\label{prop:zeta_integral}
Write a nonempty admissible index $\bk$ in terms of $a_1,\dots,a_{s},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1).
\]
Then
\begin{align*}
\zeta(\bk)&=\frac{\sin\pi x}{\pi}I_{\dch}(B_{1-x}Y^{a_1-1}B_xX^{b_1-1}\cdots B_{1-x}Y^{a_s-1}B_{x}X^{b_s-1}B_{1-x})\\
\zeta^{\star}(\bk)&=\begin{cases}I_{\dch}((C_x-X)X^{b_1-1}C_{1-x}Z^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}Z^{a_s-1}C_xX^{b_s-1}C_{1-x}),& a_1=1\\
I_{\dch}((Z-C_{1-x})Z^{a_1-2}C_xX^{b_1-1}C_{1-x}Z^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}Z^{a_s-1}C_xX^{b_s-1}C_{1-x}),&a_1\geq 2
\end{cases}\\
\zeta(\bk|x)&=I_{\dch}(Y^{a_1-1}B_xX^{b_1-1}\cdots B_{1-x}Y^{a_s-1}B_{x}X^{b_s-1}B_{1-x})\\
\zeta^{\star}(\bk|x)&=\frac{\sin\pi x}{\pi}I_{\dch}(B_xZ^{a_1-1}C_xX^{b_1-1}C_{1-x}Z^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}Z^{a_s-1}C_xX^{b_s-1}C_{1-x}).
\end{align*}
Here the iterated beta integrals are understood by meromorphic continuation in $x$.
\end{Prop}

\begin{proof}
We assume $0<\Re(x)<1$. The general case follows by meromorphic continuation. Put $k\coloneqq \wt(\bk), r\coloneqq \dep(\bk)$ and set
\begin{align*}
(c_0,\dots,c_{k+1})&\coloneqq (0,\{1\}^{a_1},\{0\}^{b_1},\dots,\{1\}^{a_s},\{0\}^{b_s},1)\\
(d_0,\dots,d_{k+1})&\coloneqq (-1,\{1\}^{a_1},\{-1\}^{b_1},\dots,\{1\}^{a_s},\{-1\}^{b_s},1).
\end{align*}
In what follows, the paths of integration for $\widehat{\mathrm{B}}^{\mathrm{f},\mathrm{f}}, \widehat{\mathrm{B}}^{\infty,\mathrm{f}}$ are the respective paths $0\to 1, \infty\to 1$ along the positive real axis. For the first identity, Theorems \ref{thm:translation} and \ref{thm:endpoint} give
\begin{align*}
\zeta(\bk)&=(-1)^r\widehat{\mathrm{B}}^{\mathrm{f},\mathrm{f}}\left({c_0\atop 0}\bigg|\cdots\bigg|{c_{k+1}\atop 0}\right)\\
&=(-1)^r\widehat{\mathrm{B}}^{\mathrm{f},\mathrm{f}}\left({c_0\atop x}\bigg|\cdots\bigg|{c_{k+1}\atop x}\right)\\
&=\frac{\sin\pi x}{\pi}I_{\dch}(B_{1-x}Y^{a_1-1}B_xX^{b_1-1}\cdots B_{1-x}Y^{a_s-1}B_{x}X^{b_s-1}B_{1-x}).
\end{align*}
For the second identity, Theorems \ref{thm:translation} and \ref{thm:endpoint} give
\begin{align*}
\zeta^{\star}(\bk)&=(-1)^k\widehat{\mathrm{B}}^{\infty,\mathrm{f}}\left({d_0\atop 1}\bigg|{d_1\atop 0}\bigg|\cdots\bigg|{d_{k+1}\atop 0}\right)=(-1)^k\widehat{\mathrm{B}}^{\infty,\mathrm{f}}\left({d_0\atop 2-x}\bigg|{d_1\atop 1-x}\bigg|\cdots\bigg|{d_{k+1}\atop 1-x}\right).
\end{align*}
The substitution $t=\frac{2}{u+1}$ gives
\begin{align*}
&\frac{du}{u+1}=-X(t),\quad \frac{du}{u-1}=-Z(t)\\
&\frac{du}{(u+1)^{1-x}(u-1)^x}=-C_{1-x}(t),\quad \frac{du}{(u-1)^{1-x}(u+1)^x}=-C_x(t)\\
&\frac{du}{(u+1)^{2-x}(u-1)^x}=-\frac 12(1-t)^{-x}\,dt.
\end{align*}
The denominator is
\[
\int_{\infty}^1\frac{du}{(u+1)^{2-x}(u-1)^x}=-\frac 1{2(1-x)}.
\]
Thus, setting
\[
\widetilde{C}_x(t)\coloneqq (1-t)^{x-1}\,dt,
\]
we obtain
\begin{align*}
\zeta^{\star}(\bk)&=(1-x)I_{\dch}(\widetilde{C}_{1-x}Z^{a_1-1}C_xX^{b_1-1}C_{1-x}Z^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}Z^{a_s-1}C_xX^{b_s-1}C_{1-x}).
\end{align*}
Integrating the first differential form gives
\[
(1-x)\int_0^t(1-v)^{-x}\,dv=1-(1-t)^{1-x}
\]
and
\begin{align*}
(1-(1-t)^{1-x})C_x(t)&=C_x(t)-X(t)\\
(1-(1-t)^{1-x})Z(t)&=Z(t)-C_{1-x}(t)
\end{align*}
gives the desired identity. For the third identity, Theorems \ref{thm:translation} and \ref{thm:endpoint} give
\begin{align*}
\zeta(\bk|x)&=(-1)^r\widehat{\mathrm{B}}^{\mathrm{f},\mathrm{f}}\left({c_0\atop 1-x}\bigg|{c_1\atop 0}\bigg|\cdots\bigg|{c_{k+1}\atop 0}\right)\\
&=(-1)^r\widehat{\mathrm{B}}^{\mathrm{f},\mathrm{f}}\left({c_0\atop 1}\bigg|{c_1\atop x}\bigg|\cdots\bigg|{c_{k+1}\atop x}\right)\\
&=I_{\dch}(Y^{a_1-1}B_xX^{b_1-1}\cdots B_{1-x}Y^{a_s-1}B_{x}X^{b_s-1}B_{1-x}).
\end{align*}
For the fourth identity, Theorems \ref{thm:translation} and \ref{thm:endpoint} give
\begin{align*}
\zeta^{\star}(\bk|x)&=(-1)^k\widehat{\mathrm{B}}^{\infty,\mathrm{f}}\left({d_0\atop x}\bigg|{d_1\atop 0}\bigg|\cdots\bigg|{d_{k+1}\atop 0}\right)=(-1)^k\widehat{\mathrm{B}}^{\infty,\mathrm{f}}\left({d_0\atop 1}\bigg|{d_1\atop 1-x}\bigg|\cdots\bigg|{d_{k+1}\atop 1-x}\right).
\end{align*}
The same substitution $t=\frac{2}{u+1}$ gives
\[
\frac{du}{(u+1)(u-1)^x}=-2^{-x}B_x(t)
\]
and the denominator is
\[
\int_{\infty}^1\frac{du}{(u+1)(u-1)^x}=-2^{-x}\frac{\pi}{\sin\pi x}.
\]
It follows that
\[
\zeta^{\star}(\bk|x)=\frac{\sin\pi x}{\pi}I_{\dch}(B_xZ^{a_1-1}C_xX^{b_1-1}C_{1-x}Z^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}Z^{a_s-1}C_xX^{b_s-1}C_{1-x}).
\]
\end{proof}

We use the following lemma to expand the iterated beta integrals.
\begin{Lem}\label{lem:beta_integral}
Suppose that $\Re(a),\Re(b)>0, 0\leq z<1$. For every nonnegative integer $n$,
\[
\int_0^zt^{n+a-1}(1-t)^{b-1}\,dt=(1-z)^b\frac{(a)_n}{(a+b)_n}\sum_{n\leq m}\frac{(a+b)_m}{(a)_{m+1}}z^{m+a}.
\]
\end{Lem}

\begin{proof}
Differentiating the right-hand side with respect to $z$ and summing the resulting telescoping series gives
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\frac{d}{dz}(1-z)^b\frac{(a)_n}{(a+b)_n}\sum_{n\leq m}\frac{(a+b)_m}{(a)_{m+1}}z^{m+a}&=(1-z)^{b-1}\frac{(a)_n}{(a+b)_n}\sum_{n\leq m}\frac{(a+b)_m}{(a)_{m+1}}((m+a)(1-z)-bz)z^{m+a-1}\\
&=z^{a-1}(1-z)^{b-1}\frac{(a)_n}{(a+b)_n}\sum_{n\leq m}\left(\frac{(a+b)_m}{(a)_{m}}z^{m}-\frac{(a+b)_{m+1}}{(a)_{m+1}}z^{m+1}\right)\\
&=z^{n+a-1}(1-z)^{b-1}.
\end{align*}
\endgroup
The claim follows since both sides take the value $0$ at $z=0$.
\end{proof}

\Needspace{10\baselineskip}
\begin{Prop}\label{prop:partial_lambda_integrals}
The following identities hold.
\begin{enumerate}[(i)]
\item
Write an index $\bk$ in terms of $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Then
\begin{align*}
\chi^+(\bk|x)&=\frac{\sin\pi x}{\pi}I_{\dch}(B_x(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_x(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_x(-X)^{a_{s+1}-1})\\
\lambda_{\alt}^{+,\star}(\bk|x)&=\frac{\sin\pi x}{\pi}I_{\dch}(B_xX^{a_1-1}C_xX^{b_1-1}C_{1-x}X^{a_2-1}\cdots C_{x}X^{b_s-1}C_{1-x}X^{a_{s+1}-1})\\
\lambda^{+,\star}(\bk|x)
&=\begin{cases}\begin{aligned}&I_{\dch}((C_x-X)X^{b_1-1}C_{1-x}X^{a_2-1}C_xX^{b_2-1}\\&\qquad{\cdots} C_{1-x}X^{a_s-1}C_xX^{b_s-1}C_{1-x}X^{a_{s+1}-1})\end{aligned},& a_1=1\\
\begin{aligned}&I_{\dch}((X-C_{1-x})X^{a_1-2}C_xX^{b_1-1}C_{1-x}X^{a_2-1}C_xX^{b_2-1}\\&\qquad{\cdots} C_{1-x}X^{a_s-1}C_xX^{b_s-1}C_{1-x}X^{a_{s+1}-1})\end{aligned},&a_1\geq 2
\end{cases}.
\end{align*}
In the last identity, the case $s=0$ is understood as
\begin{align*}
\lambda^{+,\star}(\{1\}^{a_1-1}|x)=\begin{cases}
1,&a_1=1\\
I_{\dch}((X-C_{1-x})X^{a_1-2}),&a_1\geq 2
\end{cases}.
\end{align*}
\item 
Write an index $\bk=(k_1,\dots,k_r)$ satisfying $k_1\geq 2$ in terms of $a_1,\dots,a_{s},b_1,\dots,b_s\geq 1$ as
\[
\bk=(b_1+1,\{1\}^{a_1-1},\dots,b_s+1,\{1\}^{a_s-1}).
\]
Then
\begin{align*}
\chi^-(\bk|x)&=I_{\dch}(B_xX^{b_1-1}B_{1-x}(-X)^{a_1-1}\cdots B_xX^{b_s-1}B_{1-x}(-X)^{a_s-1}).
\end{align*}
\end{enumerate}
\end{Prop}

\begin{proof}
We assume $0<x<1$. The general case follows by meromorphic continuation. We first prove the first identity in (i). For $0\leq z<1$ and a nonnegative integer $n$, set
\begin{align*}
F_n(z|x)&\coloneqq (1-z)^{1-x}\sum_{n\leq m}\frac{m!}{(x)_{m+1}}z^{m+x}.
\end{align*}
Denote the straight path from $0$ to $z$ by $[0,z]$. For a nonnegative integer $n$ and an integer $k\geq 2$, we claim that
\begin{align*}
-\int_0^zF_n(t|x)X(t)&=\sum_{n\leq m}\left(\frac{F_{m+1}(z|x)}{m+1}-\frac{F_m(z|x)}{m+x}\right)\\
I_{[0,z]}(F_n(\cdot)B_{1-x}X^{k-2}B_x)&=\sum_{n<m}\frac{F_m(z|x)}{m^k}.
\end{align*}
Denoting differentiation with respect to $z$ by $'$, we obtain from Lemma \ref{lem:beta_integral}
\[
F_n'(z|x)=\frac{n!}{(x)_n}z^{n+x-1}(1-z)^{-x}.
\]
Thus the derivative of the right-hand side of the first identity with respect to $z$ is
\begin{align*}
\sum_{n\leq m}\left(\frac{F_{m+1}'(z|x)}{m+1}-\frac{F_m'(z|x)}{m+x}\right)
&=z^{x-1}(1-z)^{-x}\sum_{n\leq m}\left(\frac{m!}{(x)_{m+1}}z^{m+1}-\frac{m!}{(x)_{m+1}}z^m\right)=-F_n(z|x)\frac 1z,
\end{align*}
which agrees with the derivative of the left-hand side. This gives the first identity. For the second, successive termwise integration gives
\[
I_{[0,z]}(F_n(\cdot|x)B_{1-x}X^{k-2})=\sum_{n<m}\frac{m!}{(x)_m}\frac{z^m}{m^k}.
\]
Multiplying both sides by $B_x$, integrating, and applying Lemma \ref{lem:beta_integral} gives the desired identity. Now use
\[
I_{[0,z]}(B_x)=F_0(z|x)
\]
and apply these identities repeatedly. For a nonnegative integer $n$, put $F_{n+x}(z|x)\coloneqq F_n(z|x)$. We obtain
\begin{align*}
&\sum_{\substack{0\prec n_1\triangleleft\cdots\triangleleft n_r\\n_1,\dots,n_{r}\in\ZZ_{0,x}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^{\chi,+}(n_i)}{n_i^{k_i}}\right)F_{n_r}(z|x)\\
&=I_{[0,z]}(B_x(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_x(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_x(-X)^{a_{s+1}-1}).
\end{align*}
For every nonnegative integer $n$,
\[
F_n(1|x)=\frac{n!}{(x)_n}\int_0^1t^{n+x-1}(1-t)^{-x}\,dt=\frac{\pi}{\sin\pi x}.
\]
Taking the limit $z\to 1$ gives the desired identity. We next prove the second identity in (i). For each nonnegative integer $n$, reversing the signs in the identity just established gives
\begin{align*}
\int_0^zF_n(t|x)X(t)&=\sum_{n\leq m}\left(\frac{F_m(z|x)}{m+x}-\frac{F_{m+1}(z|x)}{m+1}\right)
\end{align*}
and for an integer $k\geq 2$ we have
\begin{align*}
I_{[0,z]}(F_n(\cdot|x)C_xX^{k-2}C_{1-x})=\sum_{n\leq m}\frac{F_m(z|x)}{(m+x)^k}.
\end{align*}
To prove the latter identity, successively expand to obtain
\[
I_{[0,z]}(F_n(\cdot|x)C_xX^{k-2})=\sum_{n\leq m}\frac{m!}{(x)_m}\frac{z^{m+x}}{(m+x)^k},
\]
multiply both sides by $C_{1-x}$, integrate over $[0,z]$, and apply Lemma \ref{lem:beta_integral} to the right-hand side. Using the formula obtained from Lemma \ref{lem:beta_integral},
\[
I_{[0,z]}(B_x)=F_0(z|x)
\]
together with repeated applications of these identities, gives
\begin{align*}
\sum_{\substack{0\prec n_1\triangleleft\cdots\triangleleft n_r\\n_1,\dots, n_r\in\ZZ_{0,x}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^{\lambda,-}(n_i)}{n_i^{k_i}}\right)F_{n_r}(z|x)&=I_{[0,z]}(B_xX^{a_1-1}C_xX^{b_1-1}C_{1-x}X^{a_2-1}\cdots C_{x}X^{b_s-1}C_{1-x}X^{a_{s+1}-1}).
\end{align*}
Taking the limit $z\to 1$ and using
\[
F_n(1|x)=\frac{\pi}{\sin\pi x}
\]
gives the desired identity. We turn to the third identity in (i). Set
\begin{align*}
G_n(z|x)&\coloneqq (1-z)^x\sum_{n\leq m}\frac{(x)_m}{m!}z^m.
\end{align*}
For a positive integer $n$ and an integer $k\geq 2$, we claim that
\begin{align*}
\int_0^zG_n(t|1-x)X(t)&=\sum_{n\leq m}\left(\frac{G_{m}(z|1-x)}{m}-\frac{G_{m+1}(z|1-x)}{m+1-x}\right)\\
I_{[0,z]}(G_n(\cdot|1-x)C_{x}X^{k-2}C_{1-x})&=\sum_{n\leq m}\frac{G_m(z|1-x)}{m^k}.
\end{align*}
By Lemma \ref{lem:beta_integral}, for a positive integer $n$,
\[
G_n'(z|1-x)=\frac{(1-x)_n}{(n-1)!}z^{n-1}(1-z)^{-x}.
\]
Consequently, the derivative of the right-hand side of the first identity with respect to $z$ is
\begin{align*}
&\sum_{n\leq m}\left(\frac{G_{m}'(z|1-x)}{m}-\frac{G_{m+1}'(z|1-x)}{m+1-x}\right)\\
&=(1-z)^{-x}\sum_{n\leq m}\left(\frac{(1-x)_m}{m!}z^{m-1}-\frac{(1-x)_m}{m!}z^m\right)=G_n(z|1-x)\frac 1z,
\end{align*}
which agrees with the derivative of the left-hand side and proves the identity. For the second identity, successive termwise integration gives
\[
I_{[0,z]}(G_n(\cdot|1-x)C_xX^{k-2})=\sum_{n\leq m}\frac{(1-x)_m}{m!}\frac{z^m}{m^{k-1}}.
\]
Multiplying both sides by $C_{1-x}$, integrating, and applying Lemma \ref{lem:beta_integral} to the right-hand side gives the desired identity. For an integer $k$ at least $2$, successive expansion gives
\begin{align*}
I_{[0,z]}(X-C_{1-x})&=\sum_{0<n}\frac{G_n(z|1-x)}{n}-\sum_{0\leq n}\frac{G_{n+1}(z|1-x)}{n+1-x}\\
I_{[0,z]}((C_x-X)X^{k-2}C_{1-x})&=\sum_{0<n}\frac{G_n(z|1-x)}{n^k}.
\end{align*}
Applying these identities repeatedly, for every nonnegative integer $n$ we obtain, with $G_{n+1-x}(z|1-x)\coloneqq G_{n+1}(z|1-x)$,
\begin{align*}
&\sum_{\substack{0\prec n_1\trianglelefteq\cdots\trianglelefteq n_r\\n_1,\dots,n_{r}\in\ZZ_{0,1-x}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^{\lambda,+}(n_i)}{n_i^{k_i}}\right)G_{n_r}(z|1-x)\\
&=\begin{cases}\begin{aligned}&I_{[0,z]}((C_x-X)X^{b_1-1}C_{1-x}X^{a_2-1}C_xX^{b_2-1}\\&\qquad{\cdots} C_{1-x}X^{a_s-1}C_xX^{b_s-1}C_{1-x}X^{a_{s+1}-1})\end{aligned},& a_1=1\\
\begin{aligned}&I_{[0,z]}((X-C_{1-x})X^{a_1-2}C_xX^{b_1-1}C_{1-x}X^{a_2-1}C_xX^{b_2-1}\\&\qquad{\cdots} C_{1-x}X^{a_s-1}C_xX^{b_s-1}C_{1-x}X^{a_{s+1}-1})\end{aligned},&a_1\geq 2
\end{cases}.
\end{align*}
For each positive integer $n$,
\[
G_n(1|1-x)=\frac{(1-x)_n}{(n-1)!}\int_0^1t^{n-1}(1-t)^{-x}\,dt=1.
\]
Taking the limit $z\to 1$ gives the desired identity. We next prove (ii). For a positive integer $n$ and an integer $k\geq 2$, we claim that
\begin{align*}
-\int_0^zG_n(t|x)X(t)&=\sum_{n\leq m}\left(\frac{G_{m+1}(z|x)}{m+x}-\frac{G_m(z|x)}{m}\right)\\
I_{[0,z]}(G_n(\cdot)B_{x}X^{k-2}B_{1-x})&=\sum_{n\leq m}\frac{G_{m+1}(z|x)}{(m+x)^k}.
\end{align*}
For the first identity the derivative of the right-hand side is
\begin{align*}
\sum_{n\leq m}\left(\frac{G_{m+1}'(z|x)}{m+x}-\frac{G_m'(z|x)}{m}\right)&=(1-z)^{x-1}\sum_{n\leq m}\left(\frac{(x)_m}{m!}z^m-\frac{(x)_m}{m!}z^{m-1}\right)=-G_n(z|x)\frac 1z,
\end{align*}
which agrees with the derivative of the left-hand side. For the second identity, successive integration gives
\begin{align*}
I_{[0,z]}(G_n(\cdot)B_{x}X^{k-2})&=\sum_{n\leq m}\frac{(x)_m}{m!}\frac{z^{m+x}}{(m+x)^{k-1}}.
\end{align*}
Multiplying both sides by $B_{1-x}$, integrating over $[0,z]$, and applying Lemma \ref{lem:beta_integral} to the right-hand side proves the identity. Similarly, we have
\begin{align*}
I_{[0,z]}(B_{x}X^{k-2}B_{1-x})&=\sum_{0\leq m}\frac{G_{m+1}(z|x)}{(m+x)^k}
\end{align*}
and repeated application of these formulas gives
\begin{align*}
\sum_{\substack{0\prec n_1\trianglelefteq\cdots\trianglelefteq n_r\\n_1,\dots,n_r\in\ZZ_{0,x}}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^{\lambda,-}(n_i)}{n_i^{k_i}}\right)G_{n_r}(z|x)&=I_{[0,z]}(B_xX^{b_1-1}B_{1-x}(-X)^{a_1-1}\cdots B_xX^{b_s-1}B_{1-x}(-X)^{a_s-1}).
\end{align*}
For $n+x\in\ZZ_x$ we use the definition $G_{n+x}\coloneqq G_{n+1}$. Taking the limit $z\to 1$ and using $G_n(1|x)=1$ gives the desired identity. In each proof the interchange of the limit $z\to 1$ and the infinite sum is justified as follows. The estimate
\[
0\leq F_n(z|x)\leq \frac{\pi}{\sin\pi x},\quad 0\leq G_n(z|1-x)\leq 1
\]
allows us to apply dominated convergence after combining the contributions of the two lattices for the terminal summation variable $n_r$.
\end{proof}

\begin{Thm}\label{thm:lambda_integral}
The following identities hold.
\begin{enumerate}[(i)]
\item Write an admissible index $\bk$ in terms of $a_1,\dots,a_{s},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1).
\]
Then
\begin{align*}
&\lambda^{\star}(\bk|x)\\
&=\begin{cases}I_{\dch}((C_{1-x}-Z)Z^{b_1-1}C_{x}Z^{a_2-1}C_{1-x}Z^{b_2-1}\cdots C_{x}Z^{a_s-1}C_{1-x}Z^{b_s-1}C_x),& a_1=1\\
I_{\dch}((Z-C_{x})Z^{a_1-2}C_{1-x}Z^{b_1-1}C_{x}Z^{a_2-1}C_{1-x}Z^{b_2-1}\cdots C_{x}Z^{a_s-1}C_{1-x}Z^{b_s-1}C_{x}),&a_1\geq 2
\end{cases}.
\end{align*}
\item Write an index $\bk$ in terms of $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Then
\begin{align*}
\lambda_{\alt}(\bk|x)
&=\frac{(-1)^{\dep(\bk)}\sin^2\pi x}{\pi^2}\\
&\qquad\cdot I_{\dch}(A_xZ^{a_{s+1}-1}C_{1-x}Z^{b_s-1}C_{x}Z^{a_s-1}C_{1-x}\cdots C_{1-x}Z^{b_1-1}C_{x}Z^{a_1-1}C_{1-x}).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
We assume $0<x<1$. The general case follows by meromorphic continuation in $x$. Consider the case $a_1=1$. The substitution $\phi(t)\coloneqq \frac{t}{t-1}$ gives
\begin{align*}
\phi^*X&=Z,\quad \phi^*C_x=C_{1-x},
\end{align*}
so that we may write
\begin{align*}
&I_{\dch}((C_{1-x}-Z)Z^{b_1-1}C_{x}Z^{a_2-1}C_{1-x}Z^{b_2-1}\cdots C_{x}Z^{a_s-1}C_{1-x}Z^{b_s-1}C_x)\\
&=I_{0\to -\infty}((C_x-X)X^{b_1-1}C_{1-x}X^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}X^{a_s-1}C_xX^{b_s-1}C_{1-x}).
\end{align*}
Here $0\to -\infty$ denotes the straight path from $0$ to $-\infty$. Since, as $t\to\infty$,
\[
C_{1-x}(t)=O(|t|^{-1-x})\,dt,
\]
we may deform $0\to-\infty$ into a simple path from $0$ to $\infty$ passing above $1$. Denote it by $0\to \infty$. The path composition formula gives
\begin{align*}
&I_{0\to \infty}((C_x-X)X^{b_1-1}C_{1-x}X^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}X^{a_s-1}C_xX^{b_s-1}C_{1-x})\\
&=I_{\dch}((C_x-X)X^{b_1-1}C_{1-x}X^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}X^{a_s-1}C_xX^{b_s-1}C_{1-x})\\
&\qquad+\sum_{i=2}^s\sum_{j=1}^{a_i}I_{\dch}((C_x-X)X^{b_1-1}C_{1-x}X^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}X^{a_{i-1}-1}C_{x}X^{b_{i-1}-1}C_{1-x}X^{j-1})\\
&\qquad\cdot I_{1\to \infty}(X^{a_i-j}C_xX^{b_i-1}C_{1-x}X^{a_{i+1}-1}C_xX^{b_{i+1}-1}\cdots C_{1-x}X^{a_s-1}C_xX^{b_s-1}C_{1-x})\\
&\qquad+\sum_{i=1}^s\sum_{j=1}^{b_i}I_{\dch}((C_x-X)X^{b_1-1}C_{1-x}X^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}X^{a_i-1}C_xX^{j-1})\\
&\qquad\cdot I_{1\to \infty}(X^{b_i-j}C_{1-x}X^{a_{i+1}-1}C_{x}X^{b_{i+1}-1}\cdots X^{a_s-1}C_xX^{b_s-1}C_{1-x})\\
&\qquad+I_{1\to \infty}((C_x-X)X^{b_1-1}C_{1-x}X^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}X^{a_s-1}C_xX^{b_s-1}C_{1-x}),
\end{align*}
where $1\to \infty$ denotes the straight path from $1$ to $\infty$. In the equality above we used the fact that, as $t\to 1$,
\[
C_x(t)=O((1-t)^{x-1})\,dt,\quad C_{1-x}(t)=O((1-t)^{-x})\,dt,\quad X(t)=O(1)\,dt,
\]
so the integral is independent of the direction of the tangent vector at $1$. On $1<t<\infty$ we choose the branch of $\ln(1-t)$ such that
\[
\ln(1-t)=\ln(t-1)-\pi i.
\]
Setting $\psi(t)=\frac 1t$ and rewriting the integral over $1\to\infty$ as an integral over $\dch$ gives
\[
\psi^*X=-X,\quad \psi^*C_x=e^{-\pi ix}B_{1-x},\quad \psi^*C_{1-x}=-e^{\pi ix}B_x.
\]
Hence the terms in which the argument of $I_{1\to \infty}$ contains equal numbers of $C_x$ and $C_{1-x}$ are real, while those with one extra $C_{1-x}$ are $e^{\pi ix}$ times a real number. Thus there is a real number $c(x)$ such that
\begin{align*}
&I_{\dch}((C_{1-x}-Z)Z^{b_1-1}C_{x}Z^{a_2-1}C_{1-x}Z^{b_2-1}\cdots C_{x}Z^{a_s-1}C_{1-x}Z^{b_s-1}C_x)\\
&=I_{\dch}((C_x-X)X^{b_1-1}C_{1-x}X^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}X^{a_s-1}C_xX^{b_s-1}C_{1-x})\\
&\qquad+\sum_{i=2}^s\sum_{j=1}^{a_i}I_{\dch}((C_x-X)X^{b_1-1}C_{1-x}X^{a_2-1}C_xX^{b_2-1}\cdots C_{1-x}X^{a_{i-1}-1}C_{x}X^{b_{i-1}-1}C_{1-x}X^{j-1})\\
&\qquad\cdot (-1)^{s-i+1}I_{\dch}(B_xX^{b_s-1}B_{1-x}X^{a_s-1}\cdots B_xX^{b_{i+1}-1}B_{1-x}X^{a_{i+1}-1}B_xX^{b_i-1}B_{1-x}X^{a_i-j})\\
&\qquad+(-1)^sI_{\dch}(B_xX^{b_s-1}B_{1-x}X^{a_s-1}\cdots B_xX^{b_2-1}B_{1-x}X^{a_2-1}B_xX^{b_1-1}B_{1-x})+e^{\pi ix}c(x).
\end{align*}
Evaluating the integrals by Proposition \ref{prop:partial_lambda_integrals} gives
\begin{align*}
&I_{\dch}((C_{1-x}-Z)Z^{b_1-1}C_{x}Z^{a_2-1}C_{1-x}Z^{b_2-1}\cdots C_{x}Z^{a_s-1}C_{1-x}Z^{b_s-1}C_x)\\
&=\lambda^{+,\star}(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1|x)\\
&\qquad+\sum_{i=2}^s\sum_{j=1}^{a_i}\lambda^{\star,+}(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_{i-1}-1},b_{i-1}+1,\{1\}^{j-1}|x)\\
&\qquad\cdot (-1)^{a_{i}+\cdots+a_s+1-j}\chi^{-}(b_s+1,\{1\}^{a_s-1},\dots,b_{i+1}+1,\{1\}^{a_{i+1}-1},b_i+1,\{1\}^{a_i-j}|x)\\
&\qquad+(-1)^{a_1+\cdots+a_s}\chi^-(b_s+1,\{1\}^{a_s-1},\dots,b_2+1,\{1\}^{a_2-1},b_1+1|x)+e^{\pi ix}c(x)\\
&=\sum_{i=0}^r(-1)^{r-i}\lambda^{+,\star}(k_1,\dots,k_i|x)\chi^-(k_r,\dots,k_{i+1}|x)+e^{\pi ix}c(x)\\
&=\lambda^{\star}(\bk|x)+e^{\pi ix}c(x).
\end{align*}
Comparing imaginary parts gives
\[
0=c(x)\sin\pi x.
\]
Since $0<x<1$, this implies $c(x)=0$, proving the desired identity. The case $a_1\geq 2$ and part (ii) follow by the same argument.
\end{proof}

Refined symmetric multiple zeta values have the following integral representation, which Hirose takes as their definition.
\begin{Prop}[Hirose {\cite[Definition 2]{hi1}}]
For every index $\bk=(k_1,\dots,k_r)$,
\[
\zeta_{\calRS}(\bk)=-\frac{1}{2\pi i}I_{\beta}(YX^{k_1-1}\cdots YX^{k_r-1}Y).
\]
\end{Prop}

For an index $\bk$, put $\zeta_{\calRS}^\star(\bk)=\zeta_{\calRS}(\bk^\star)$.
\begin{Thm}
Write an index $\bk$ in terms of $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Then
\begin{align*}
\zeta_{\calRS}(\bk)&=\frac{e^{-2\pi ix}-1}{(2\pi i)^2}I_{\beta}(B_{x}Y^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}Y^{a_s-1}B_{1-x}X^{b_s-1}B_{x}Y^{a_{s+1}-1}B_{1-x}).
\end{align*}
Moreover, define $U,V$ in terms of differential forms by
\begin{align*}
U&\coloneqq \begin{cases}
C_x-X,&a_1=1\\
(Z-C_{1-x})Z^{a_1-2}C_x,&a_1\geq 2
\end{cases}\\
V&\coloneqq \begin{cases}
C_{1-x}-e^{-2\pi ix}X,&a_{s+1}=1\\
C_{1-x}Z^{a_{s+1}-2}(Z-e^{-2\pi ix}C_x),&a_{s+1}\geq 2
\end{cases}.
\end{align*}
Then
\begin{align*}
\zeta_{\calRS}^{\star}(\bk)&=\frac 1{1-e^{-2\pi ix}}I_{\beta}(UX^{b_1-1}C_{1-x}Z^{a_2-1}\cdots C_xX^{b_{s-1}-1}C_{1-x}Z^{a_s-1}C_xX^{b_s-1}V).
\end{align*}
In the case $s=0$, this means

\[
\zeta_{\calRS}^{\star}(\{1\}^{a_1-1})=\begin{cases}
\frac 1{1-e^{-2\pi ix}}I_{\beta}((Z-C_{1-x})Z^{a_1-3}(Z-e^{-2\pi ix}C_x)),&a_1\geq 3\\
\frac 1{1-e^{-2\pi ix}}I_{\beta}(Z+e^{-2\pi ix}X-C_{1-x}-e^{-2\pi ix}C_x),&a_1=2\\
1
\end{cases}.
\]
\end{Thm}

\begin{proof}
We assume $0<x<1$. The general case follows by meromorphic continuation in $x$. We begin with the first identity. Put $k\coloneqq \wt(\bk)$ and set
\[
(c_1,\dots,c_{k+1})\coloneqq (\{1\}^{a_1},\{0\}^{b_1},\dots,\{1\}^{a_s},\{0\}^{b_s},\{1\}^{a_{s+1}}).
\]
Choose $0<\varepsilon$ sufficiently small, and let $\beta_{\varepsilon}$ be a simple path starting at $\varepsilon$, winding in the positive direction around $1$ and ending at $0$. By Theorem \ref{thm:translation}, with $0<a<1$, the quantity
\begin{align*}
\widehat{\mathrm{B}}_{\beta_{\varepsilon}}^{\mathrm{f},\mathrm{f}}\left({\varepsilon\atop a}\bigg|{c_1\atop a}\bigg|\cdots \bigg|{c_{k+1}\atop a}\bigg|{0\atop a}\right)
\end{align*}
is independent of $a$. Split $\beta_{\varepsilon}$ into the three intervals $\varepsilon\to 1, 1\to \varepsilon, \varepsilon\to 0$. The contributions from the first two cancel, and the branch on the last interval is $\ln(t-\varepsilon)=\pi i+\ln(\varepsilon-t)$. Hence
\begin{align*}
\mathrm{B}_{\beta_{\varepsilon}}^{\mathrm{f},\mathrm{f}}\left({\varepsilon\atop a}\bigg|{0\atop a}\right)&=\int_{\varepsilon}^0(t-\varepsilon)^{-a}t^{a-1}\,dt=-e^{-\pi ia}\frac{\pi}{\sin\pi a}.
\end{align*}
It follows that
\begin{align*}
\widehat{\mathrm{B}}_{\beta_{\varepsilon}}^{\mathrm{f},\mathrm{f}}\left({\varepsilon\atop a}\bigg|{c_1\atop a}\bigg|\cdots \bigg|{c_{k+1}\atop a}\bigg|{0\atop a}\right)=-\frac{e^{\pi ia}\sin\pi a}{\pi}\mathrm{B}_{\beta_{\varepsilon}}^{\mathrm{f},\mathrm{f}}\left({\varepsilon\atop a}\bigg|{c_1\atop a}\bigg|\cdots \bigg|{c_{k+1}\atop a}\bigg|{0\atop a}\right).
\end{align*}
As $a\to 0$, the integral of the last differential form on the right-hand side can be rewritten, for a point $t$ on $\beta_{\varepsilon}$, as
\begin{align*}
\int_t^0(u-1)^{-a}u^{a-1}\,du&=e^{-\pi ia}\int_t^0u^{a-1}\,du+e^{-\pi ia}\int_t^0u^{a-1}((1-u)^{-a}-1)\,du\\
&=-\frac{e^{-\pi ia}}at^a+e^{-\pi ia}\int_t^0u^{a-1}((1-u)^{-a}-1)\,du.
\end{align*}
Consequently,
\begin{align*}
\mathrm{B}_{\beta_{\varepsilon}}^{\mathrm{f},\mathrm{f}}\left({\varepsilon\atop a}\bigg|{c_1\atop a}\bigg|\cdots \bigg|{c_{k+1}\atop a}\bigg|{0\atop a}\right)=-\frac 1aI_{\beta_{\varepsilon}}((-Y)^{a_1}X^{b_1}\cdots (-Y)^{a_s}X^{b_s}(-Y)^{a_{s+1}})+O(1).
\end{align*}
Thus
\begin{align*}
\widehat{\mathrm{B}}_{\beta_{\varepsilon}}^{\mathrm{f},\mathrm{f}}\left({\varepsilon\atop a}\bigg|{c_1\atop a}\bigg|\cdots \bigg|{c_{k+1}\atop a}\bigg|{0\atop a}\right)&=\lim_{a\to 0}-\frac{e^{\pi ia}\sin\pi a}{\pi}\mathrm{B}_{\beta_{\varepsilon}}^{\mathrm{f},\mathrm{f}}\left({\varepsilon\atop a}\bigg|{c_1\atop a}\bigg|\cdots \bigg|{c_{k+1}\atop a}\bigg|{0\atop a}\right)\\
&=I_{\beta_{\varepsilon}}((-Y)^{a_1}X^{b_1}\cdots (-Y)^{a_s}X^{b_s}(-Y)^{a_{s+1}}).
\end{align*}
In the resulting identity
\begin{align*}
-\frac{e^{\pi ia}\sin\pi a}{\pi}\mathrm{B}_{\beta_{\varepsilon}}^{\mathrm{f},\mathrm{f}}\left({\varepsilon\atop a}\bigg|{c_1\atop a}\bigg|\cdots \bigg|{c_{k+1}\atop a}\bigg|{0\atop a}\right)&=I_{\beta_{\varepsilon}}((-Y)^{a_1}X^{b_1}\cdots (-Y)^{a_s}X^{b_s}(-Y)^{a_{s+1}}),
\end{align*}
letting $\varepsilon\to 0$ gives
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
-\frac{e^{\pi ia}\sin\pi a}{\pi}\mathrm{B}_{\beta}^{\mathrm{f},\mathrm{f}}\left({0\atop a}\bigg|{c_1\atop a}\bigg|\cdots \bigg|{c_{k+1}\atop a}\bigg|{0\atop a}\right)&=I_{\beta}((-Y)^{a_1}X^{b_1}\cdots (-Y)^{a_s}X^{b_s}(-Y)^{a_{s+1}})=2\pi i(-1)^{\dep(\bk)}\zeta_{\calRS}(\bk).
\end{align*}
\endgroup
Hence, setting $a=1-x$ gives
\begin{align*}
\zeta_{\calRS}(\bk)&=\frac{e^{-\pi ix}\sin\pi x}{2\pi^2i}(-1)^{\dep(\bk)}\mathrm{B}_{\beta}^{\mathrm{f},\mathrm{f}}\left({0\atop 1-x}\bigg|{c_1\atop 1-x}\bigg|\cdots \bigg|{c_{k+1}\atop 1-x}\bigg|{0\atop 1-x}\right)\\
&=\frac{e^{-2\pi ix}-1}{(2\pi i)^2}I_{\beta}(B_{x}Y^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}Y^{a_s-1}B_{1-x}X^{b_s-1}B_{x}Y^{a_{s+1}-1}B_{1-x}),
\end{align*}
as required. We next prove the second identity. Let $s\geq 1$. Put $N\coloneqq \wt(\bk)+1$ and set
\begin{align*}
(d_0,\dots,d_{N+1})\coloneqq (-1,\{1\}^{a_1},\{-1\}^{b_1},\dots,\{1\}^{a_s},\{-1\}^{b_s},\{1\}^{a_{s+1}},-1).
\end{align*}
With $1<R$, let $\gamma_R$ be a simple path starting at $\infty$, winding in the positive direction around $1$ and ending at $R$. We use the same notation for $R=\infty$. By Theorem \ref{thm:translation}, the quantity
\begin{align*}
\widehat{\mathrm{B}}_{\gamma_R}^{\infty,\mathrm{f}}\left({d_0\atop 2-x}\bigg|{d_1\atop 1-x}\bigg|\cdots \bigg|{d_{N}\atop 1-x}\bigg|{d_{N+1}\atop -x}\bigg|{R\atop 1-x}\right)
\end{align*}
is independent of $x$. A direct calculation gives
\[
\mathrm{B}_{\gamma_R}^{\infty,\mathrm{f}}\left({-1\atop 2-x}\bigg|{R\atop 1-x}\right)=\int_{\infty}^{R}\frac{du}{(u+1)^{2-x}(u-R)^x}=-\frac 1{(1-x)(R+1)}.
\]
Moreover, in
\[
\mathrm{B}_{\gamma_R}^{\infty,\mathrm{f}}\left({d_0\atop 2-x}\bigg|{d_1\atop 1-x}\bigg|\cdots \bigg|{d_{N}\atop 1-x}\bigg|{d_{N+1}\atop -x}\bigg|{R\atop 1-x}\right)
\]
the integral of the last differential form can be rewritten, for a point $u$ of $\gamma_R$, as
\begin{align*}
\int_u^R(v+1)^x(v-R)^{-x}\,dv&=\int_{-1}^R(v+1)^x(v-R)^{-x}\,dv-\int_{-1}^u(v+1)^x(v-R)^{-x}\,dv\\
&=(R+1)e^{-\pi ix}\frac{\pi x}{\sin\pi x}-\int_{-1}^u(v+1)^x(v-R)^{-x}\,dv.
\end{align*}
Hence, as $R\to\infty$, we have the estimate
\begin{align*}
&\widehat{\mathrm{B}}_{\gamma_R}^{\infty,\mathrm{f}}\left({d_0\atop 2-x}\bigg|{d_1\atop 1-x}\bigg|\cdots \bigg|{d_{N}\atop 1-x}\bigg|{d_{N+1}\atop -x}\bigg|{R\atop 1-x}\right)\\
&=-R^2\frac{\pi e^{-\pi ix}x(1-x)}{\sin\pi x}\mathrm{B}_{\gamma_{\infty}}^{\infty,\infty}\left({d_0\atop 2-x}\bigg|{d_1\atop 1-x}\bigg|\cdots \bigg|{d_{N}\atop 1-x}\bigg|{d_{N+1}\atop -x}\right)+o(R^2).
\end{align*}
It follows that the quantity
\[
\frac{\pi e^{-\pi ix}x(1-x)}{\sin\pi x}\mathrm{B}_{\gamma_{\infty}}^{\infty,\infty}\left({d_0\atop 2-x}\bigg|{d_1\atop 1-x}\bigg|\cdots \bigg|{d_{N}\atop 1-x}\bigg|{d_{N+1}\atop -x}\right)
\]
is independent of $x$. The substitution $t=\frac{2}{1+u}$ used in Proposition \ref{prop:zeta_integral} gives
\begin{align*}
\frac{du}{(u+1)^{2-x}(u-1)^x}&=-\frac 12\widetilde{C}_{1-x}(t)\\
\frac{du}{(u+1)^{1+x}(u-1)^{1-x}}&=-\frac 12\widetilde{C}_{x}(t).
\end{align*}
It follows that
\begin{align*}
&\mathrm{B}_{\gamma_{\infty}}^{\infty,\infty}\left({d_0\atop 2-x}\bigg|{d_1\atop 1-x}\bigg|\cdots \bigg|{d_{N}\atop 1-x}\bigg|{d_{N+1}\atop -x}\right)\\
&=\frac{(-1)^{\wt(\bk)}}{4}I_{\beta}(\widetilde{C}_{1-x}Z^{a_1-1}C_xX^{b_1-1}C_{1-x}\cdots C_{1-x}Z^{a_s-1}C_xX^{b_s-1}C_{1-x}Z^{a_{s+1}-1}\widetilde{C}_x).
\end{align*}
We also have
\[
(1-x)\int_0^t\widetilde{C}_{1-x}(v)=1-(1-t)^{1-x},\quad x\int_t^{\beta(1)}\widetilde{C}_{x}(v)=(1-t)^x-e^{2\pi ix}.
\]
It follows that
\begin{align*}
&\frac{\pi e^{-\pi ix}x(1-x)}{\sin\pi x}\mathrm{B}_{\gamma_{\infty}}^{\infty,\infty}\left({d_0\atop 2-x}\bigg|{d_1\atop 1-x}\bigg|\cdots \bigg|{d_{N}\atop 1-x}\bigg|{d_{N+1}\atop -x}\right)\\
&=\frac{(-1)^{\wt(\bk)+1}\pi e^{\pi ix}}{4\sin\pi x}I_{\beta}(UX^{b_1-1}C_{1-x}Z^{a_2-1}\cdots C_xX^{b_{s-1}-1}C_{1-x}Z^{a_s-1}C_xX^{b_s-1}V).
\end{align*}
This expression is independent of $x$, so
\begin{align*}
&\frac{e^{\pi ix}}{\sin\pi x}I_{\beta}(UX^{b_1-1}C_{1-x}Z^{a_2-1}\cdots C_xX^{b_{s-1}-1}C_{1-x}Z^{a_s-1}C_xX^{b_s-1}V)\\
&=\lim_{x\to 0}-\frac{xe^{-\pi ix}}{\sin\pi x}I_{\beta}(UX^{b_1-1}C_{1-x}Z^{a_2-1}\cdots C_xX^{b_{s-1}-1}C_{1-x}Z^{a_s-1}C_xX^{b_s-1}C_{1-x}Z^{a_{s+1}-1}\widetilde{C}_x)\\
&=-\frac 1{\pi}I_{\beta}(YZ^{a_1-1}X^{b_1}\cdots Z^{a_s}X^{b_s}Z^{a_{s+1}-1}Y)\\
&=2i\zeta_{\calRS}^{\star}(\bk).
\end{align*}
Dividing both sides by $2i$ gives the desired identity. The case $s=0$ follows similarly.
\end{proof}

\Needspace{10\baselineskip}
\begin{Thm}\label{thm:sym_integrals}
Let $s$ be a nonnegative integer. The following identities hold.
\begin{enumerate}[(i)]
\item
Write an admissible index $\bk$ in terms of $a_1,\dots,a_{s},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1).
\]
Then
\begin{align*}
\chi(\bk|x)&=\frac{e^{\pi ix}}{2\pi i}I_{\beta}(B_x(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_x(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_x).
\end{align*}
\item Write an index $\bk$ in terms of $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Then
\begin{align*}
&\chi_{\calRS}(\bk|x)=\frac{e^{-2\pi ix}-1}{(2\pi i)^2}I_{\beta}\left(\left(\prod_{j=1}^sB_{x}(-X)^{a_j-1}B_{1-x}X^{b_j-1}\right)B_{x}(-X)^{a_{s+1}-1}B_{1-x}\right)\\
&\lambda_{\alt,\calRS}^{\star}(\bk|x)=\frac{e^{-2\pi ix}-1}{(2\pi i)^2}I_{\beta}\left(B_x\left(\prod_{j=1}^sX^{a_j-1}C_xX^{b_j-1}C_{1-x}\right)X^{a_{s+1}-1}B_{1-x}\right)\\
&\chi_{\alt}^{\star}(\bk|x)\\
&=\frac{e^{\pi ix}}{2\pi i}\begin{cases}
I_{\beta}\left((C_{1-x}-X)X^{b_1-1}\left(\prod_{j=2}^sC_xX^{a_j-1}C_{1-x}X^{b_j-1}\right)C_xX^{a_{s+1}-1}B_x\right),&a_1=1\\
I_{\beta}\left((X-C_x)X^{a_1-2}C_{1-x}X^{b_1-1}\left(\prod_{j=2}^sC_xX^{a_j-1}C_{1-x}X^{b_j-1}\right)C_xX^{a_{s+1}-1}B_x\right),&a_1\geq 2
\end{cases}.
\end{align*}
In the case $s=0$ the last formula is understood as
\[
\chi_{\alt}^{\star}(\{1\}^{a_1-1}|x)=\begin{cases}
1,& a_1=1\\
\frac{e^{\pi ix}}{2\pi i}I_{\beta}((X-C_x)X^{a_1-2}B_x),& a_1\geq 2
\end{cases}.
\]
Moreover, define the words $U,V$ in differential forms by
\begin{align*}
U&\coloneqq \begin{cases}
C_x-X,&a_1=1\\
(X-C_{1-x})X^{a_1-2}C_x,&a_1\geq 2
\end{cases}\\
V&\coloneqq \begin{cases}
C_{1-x}-e^{-2\pi ix}X,&a_{s+1}=1\\
C_{1-x}X^{a_{s+1}-2}(X-e^{-2\pi ix}C_x),&a_{s+1}\geq 2
\end{cases}.
\end{align*}
Then
\begin{align*}
\lambda_{\calRS}^{\star}(\bk|x)&=\frac 1{1-e^{-2\pi ix}}I_{\beta}(UX^{b_1-1}C_{1-x}X^{a_2-1}\cdots C_xX^{b_{s-1}-1}C_{1-x}X^{a_s-1}C_xX^{b_s-1}V).
\end{align*}
In the case $s=0$, this means
\[
\lambda_{\calRS}^{\star}(\{1\}^{a_1-1}|x)=\begin{cases}
\frac 1{1-e^{-2\pi ix}}I_{\beta}((X-C_{1-x})X^{a_{1}-3}(X-e^{-2\pi ix}C_x)),&a_1\geq 3\\
\frac 1{1-e^{-2\pi ix}}I_{\beta}(X+e^{-2\pi ix}X-C_{1-x}-e^{-2\pi ix}C_{x}),&a_1=2\\
1,&a_1=1
\end{cases}.
\]
\end{enumerate}
\end{Thm}

\begin{proof}
We assume $0<x<1$. The general case follows by meromorphic continuation in $x$. First consider (i). Apply the path composition formula to $\beta=\dch\,\alpha\,\dch^{-1}$. Since, as $t\to 1$,
\[
B_x(t)=O((1-t)^{-x})\,dt,\quad B_{1-x}(t)=O((1-t)^{x-1})\,dt,\quad X(t)=O(1)\,dt,
\]
the contribution of the integral along $\alpha$ vanishes, giving
\begin{align*}
&I_{\beta}(B_x(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_x(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_x)\\
&=I_{\dch}(B_x(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_x(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_x)\\
&\qquad+\sum_{i=1}^s\sum_{j=1}^{a_i}I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_{i-1}-1}B_{1-x}X^{b_{i-1}-1}B_{x}(-X)^{j-1})\\
&\qquad\cdot  I_{\dch^{-1}}((-X)^{a_i-j}B_{1-x}X^{b_i-1}B_{x}(-X)^{a_{i+1}-1}B_{1-x}X^{b_{i+1}-1}\cdots  B_{x}(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_{x})\\
&\qquad+\sum_{i=1}^{s}\sum_{j=1}^{b_i}I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_{i-1}-1}B_{1-x}X^{b_{i-1}-1}B_{x}(-X)^{a_i-1}B_{1-x}X^{j-1})\\
&\qquad\cdot  I_{\dch^{-1}}(X^{b_i-j}B_{x}(-X)^{a_{i+1}-1}B_{1-x}X^{b_{i+1}-1}\cdots  B_{x}(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_{x})\\
&\qquad+I_{\dch^{-1}}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_{x}).
\end{align*}
On $\dch^{-1}$, the forms $B_x,B_{1-x}$ have been analytically continued along $\alpha$, so their branches become
\[
B_x\mapsto e^{-2\pi ix}B_x,\quad B_{1-x}\mapsto  e^{2\pi ix}B_{1-x}.
\]
It follows that
\begin{align*}
&I_{\beta}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_x)\\
&=I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_{x})\\
&\qquad+\sum_{i=1}^{s}\sum_{j=1}^{a_i}(-1)^{a_i+\cdots+a_{s}+b_i+\cdots+b_s-j+1}\\
&\qquad\cdot I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_{i-1}-1}B_{1-x}X^{b_{i-1}-1}B_{x}(-X)^{j-1})\\
&\qquad\cdot  I_{\dch}(B_{x}X^{b_s-1}B_{1-x}(-X)^{a_s-1}B_{x}\cdots X^{b_{i+1}-1}B_{1-x}(-X)^{a_{i+1}-1}B_{x}X^{b_i-1}B_{1-x}(-X)^{a_i-j})\\
&\qquad+e^{-2\pi ix}\sum_{i=1}^{s}\sum_{j=1}^{b_i}(-1)^{a_{i+1}+\cdots+a_{s}+b_i+\cdots+b_s-j+1}\\
&\qquad\cdot I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_{i-1}-1}B_{1-x}X^{b_{i-1}-1}B_{x}(-X)^{a_i-1}B_{1-x}X^{j-1})\\
&\qquad\cdot I_{\dch}(B_xX^{b_s-1}B_{1-x}(-X)^{a_s-1}B_{x}\cdots X^{b_{i+1}-1}B_{1-x}(-X)^{a_{i+1}-1}\cdots B_{x}X^{b_i-j})\\
&\qquad+(-1)^{a_1+\cdots+a_{s}+b_1+\cdots+b_s+1}e^{-2\pi ix}I_{\dch}(B_xX^{b_s-1}B_{1-x}(-X)^{a_s-1}B_x\cdots X^{b_1-1}B_{1-x}(-X)^{a_1-1}B_x).
\end{align*}
From this subtract the following identity obtained from the shuffle antipode relation,
\begin{align*}
&I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_{x})\\
&\qquad+\sum_{i=1}^{s}\sum_{j=1}^{a_i}(-1)^{a_i+\cdots+a_{s}+b_i+\cdots+b_s-j+1}\\
&\qquad\cdot I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_{i-1}-1}B_{1-x}X^{b_{i-1}-1}B_{x}(-X)^{j-1})\\
&\qquad\cdot  I_{\dch}(B_{x}X^{b_s-1}B_{1-x}(-X)^{a_s-1}B_{x}\cdots X^{b_{i+1}-1}B_{1-x}(-X)^{a_{i+1}-1}B_{x}X^{b_i-1}B_{1-x}(-X)^{a_i-j})\\
&\qquad+\sum_{i=1}^{s}\sum_{j=1}^{b_i}(-1)^{a_{i+1}+\cdots+a_{s}+b_i+\cdots+b_s-j+1}\\
&\qquad\cdot I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_{i-1}-1}B_{1-x}X^{b_{i-1}-1}B_{x}(-X)^{a_i-1}B_{1-x}X^{j-1})\\
&\qquad\cdot I_{\dch}(B_xX^{b_s-1}B_{1-x}(-X)^{a_s-1}B_{x}\cdots X^{b_{i+1}-1}B_{1-x}(-X)^{a_{i+1}-1}\cdots B_{x}X^{b_i-j})\\
&\qquad+(-1)^{a_1+\cdots+a_{s}+b_1+\cdots+b_s+1}I_{\dch}(B_xX^{b_s-1}B_{1-x}(-X)^{a_s-1}B_x\cdots X^{b_1-1}B_{1-x}(-X)^{a_1-1}B_x)\\
&=0
\end{align*}
multiplied by $e^{-2\pi ix}$. This gives
\begin{align*}
&I_{\beta}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_x)\\
&=(1-e^{-2\pi ix})I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_{x})\\
&\qquad+(1-e^{-2\pi ix})\sum_{i=1}^{s}\sum_{j=1}^{a_i}(-1)^{a_i+\cdots+a_{s}+b_i+\cdots+b_s-j+1}\\
&\qquad\cdot I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_{i-1}-1}B_{1-x}X^{b_{i-1}-1}B_{x}(-X)^{j-1})\\
&\qquad\cdot  I_{\dch}(B_{x}X^{b_s-1}B_{1-x}(-X)^{a_s-1}B_{x}\cdots X^{b_{i+1}-1}B_{1-x}(-X)^{a_{i+1}-1}B_{x}X^{b_i-1}B_{1-x}(-X)^{a_i-j}).
\end{align*}
By Proposition \ref{prop:partial_lambda_integrals}, this becomes
\begin{align*}
&I_{\beta}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_x)\\
&=(1-e^{-2\pi ix})\frac{\pi}{\sin\pi x}\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^+(k_1,\dots,k_i|x)\chi^-(k_r,\dots,k_{i+1}|x)\\
&=2\pi ie^{-\pi ix}\chi(\bk|x),
\end{align*}
proving (i). We next prove the first identity of (ii). As above, the path composition formula gives
\begin{align*}
&I_{\beta}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_x(-X)^{a_{s+1}-1}B_{1-x})\\
&=I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_{x}(-X)^{a_{s+1}-1}B_{1-x})\\
&\qquad+e^{2\pi ix}\sum_{i=1}^{s+1}\sum_{j=1}^{a_i}(-1)^{a_i+\cdots+a_{s+1}+b_i+\cdots+b_s-j+1}\\
&\qquad\cdot I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_{i-1}-1}B_{1-x}X^{b_{i-1}-1}B_{x}(-X)^{j-1})\\
&\qquad\cdot  I_{\dch}(B_{1-x}(-X)^{a_{s+1}-1}B_{x}X^{b_s-1}B_{1-x}(-X)^{a_s-1}B_{x}\\*
&\qquad\qquad\cdots X^{b_{i+1}-1}B_{1-x}(-X)^{a_{i+1}-1}B_{x}X^{b_i-1}B_{1-x}(-X)^{a_i-j})\\
&\qquad+\sum_{i=1}^{s}\sum_{j=1}^{b_i}(-1)^{a_{i+1}+\cdots+a_{s+1}+b_i+\cdots+b_s-j+1}\\
&\qquad\cdot I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_{i-1}-1}B_{1-x}X^{b_{i-1}-1}B_{x}(-X)^{a_i-1}B_{1-x}X^{j-1})\\
&\qquad\cdot I_{\dch}(B_{1-x}(-X)^{a_{s+1}-1}B_xX^{b_s-1}B_{1-x}(-X)^{a_s-1}B_{x}\cdots X^{b_{i+1}-1}B_{1-x}(-X)^{a_{i+1}-1}\cdots B_{x}X^{b_i-j})\\
&\qquad+(-1)^{a_1+\cdots+a_{s+1}+b_1+\cdots+b_s+1}I_{\dch}(B_{1-x}(-X)^{a_{s+1}-1}B_xX^{b_s-1}B_{1-x}(-X)^{a_s-1}B_x\\*
&\qquad\qquad\cdots X^{b_1-1}B_{1-x}(-X)^{a_1-1}B_x).
\end{align*}
Now subtract the identity obtained from the shuffle antipode relation, namely
\begin{align*}
&I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_{x}(-X)^{a_{s+1}-1}B_{1-x})\\
&\qquad+\sum_{i=1}^{s+1}\sum_{j=1}^{a_i}(-1)^{a_i+\cdots+a_{s+1}+b_i+\cdots+b_s-j+1}\\
&\qquad\cdot I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_{i-1}-1}B_{1-x}X^{b_{i-1}-1}B_{x}(-X)^{j-1})\\
&\qquad\cdot  I_{\dch}(B_{1-x}(-X)^{a_{s+1}-1}B_{x}X^{b_s-1}B_{1-x}(-X)^{a_s-1}B_{x}\\*
&\qquad\qquad\cdots X^{b_{i+1}-1}B_{1-x}(-X)^{a_{i+1}-1}B_{x}X^{b_i-1}B_{1-x}(-X)^{a_i-j})\\
&\qquad+\sum_{i=1}^{s}\sum_{j=1}^{b_i}(-1)^{a_{i+1}+\cdots+a_{s+1}+b_i+\cdots+b_s-j+1}\\
&\qquad\cdot I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_{i-1}-1}B_{1-x}X^{b_{i-1}-1}B_{x}(-X)^{a_i-1}B_{1-x}X^{j-1})\\
&\qquad\cdot I_{\dch}(B_{1-x}(-X)^{a_{s+1}-1}B_xX^{b_s-1}B_{1-x}(-X)^{a_s-1}B_{x}\cdots X^{b_{i+1}-1}B_{1-x}(-X)^{a_{i+1}-1}\cdots B_{x}X^{b_i-j})\\
&\qquad+(-1)^{a_1+\cdots+a_{s+1}+b_1+\cdots+b_s+1}I_{\dch}(B_{1-x}(-X)^{a_{s+1}-1}B_xX^{b_s-1}B_{1-x}(-X)^{a_s-1}B_x\\*
&\qquad\qquad\cdots X^{b_1-1}B_{1-x}(-X)^{a_1-1}B_x)\\
&=0
\end{align*}
to obtain
\begin{align*}
&I_{\beta}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_x(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_x(-X)^{a_{s+1}-1}B_{1-x})\\
&=(e^{2\pi ix}-1)\sum_{i=1}^{s+1}\sum_{j=1}^{a_i}(-1)^{a_i+\cdots+a_{s+1}+b_i+\cdots+b_s-j+1}\\
&\qquad\cdot I_{\dch}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_{x}(-X)^{a_{i-1}-1}B_{1-x}X^{b_{i-1}-1}B_{x}(-X)^{j-1})\\
&\qquad\cdot  I_{\dch}(B_{1-x}(-X)^{a_{s+1}-1}B_{x}X^{b_s-1}B_{1-x}(-X)^{a_s-1}B_{x}\\*
&\qquad\qquad\cdots X^{b_{i+1}-1}B_{1-x}(-X)^{a_{i+1}-1}B_{x}X^{b_i-1}B_{1-x}(-X)^{a_i-j}).
\end{align*}
By Proposition \ref{prop:partial_lambda_integrals}, this becomes
\begin{align*}
&I_{\beta}(B_{x}(-X)^{a_1-1}B_{1-x}X^{b_1-1}\cdots B_x(-X)^{a_s-1}B_{1-x}X^{b_s-1}B_x(-X)^{a_{s+1}-1}B_{1-x})\\
&=(1-e^{2\pi ix})\frac{\pi^2}{\sin^2\pi x}\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^+(k_1,\dots,k_i|x)\chi^+(k_r,\dots,k_{i+1}|1-x)\\
&=\frac{(2\pi i)^2}{e^{-2\pi ix}-1}\chi_{\calRS}(\bk|x),
\end{align*}
which proves the first identity of (ii). The remaining identities in (ii) follow in the same way, since analytic continuation along $\alpha$ gives the substitutions
\[
C_x\mapsto e^{2\pi ix}C_x,\quad C_{1-x}\mapsto e^{-2\pi ix}C_{1-x}.
\]
\end{proof}

Under the change of variables $\phi(t)=\frac{t}{t-1}$, choose the branches so that
\[
\phi^*X=Z,\quad\phi^*C_x=C_{1-x},\quad \phi^*B_x=e^{-\pi ix}A_x.
\]
For convergent iterated integrals this sends $\beta$ to its complex conjugate $\overline{\beta}=\beta^{-1}=\dch\,\alpha^{-1}\,\dch^{-1}$. Writing
\[
\overline{f(t)\,dt}\coloneqq \overline{f(\overline t)}\,dt,
\]
we obtain
\[
I_{\overline{\beta}}(\omega_1\cdots\omega_r)=\overline{I_{\beta}(\overline{\omega_1}\cdots\overline{\omega_r})}.
\]
Hirose \cite[Theorem 10]{hi1} used this change of variables to prove duality for refined symmetric multiple zeta values. Applying it to each integral in Theorem \ref{thm:sym_integrals} gives the following result.

\begin{Cor}\label{cor:sym_integrals}
Let $s$ be a nonnegative integer. The following identities hold.
\begin{enumerate}[(i)]
\item
Write an admissible index $\bk$ in terms of $a_1,\dots,a_{s},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1).
\]
Then
\begin{align*}
\chi(\bk|x)&=\frac{(-1)^{\dep(\bk)+1}}{2\pi i}I_{\beta}\left(\left(\prod_{j=1}^sA_xZ^{a_j-1}A_{1-x}Z^{b_j-1}\right)A_x\right).
\end{align*}
\item Write an index $\bk$ in terms of $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Then
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\chi_{\calRS}(\bk|x)=\frac{(-1)^{\dep(\bk)}(1-e^{2\pi ix})}{(2\pi i)^2}I_{\beta}\left(\left(\prod_{j=1}^sA_{x}Z^{a_j-1}A_{1-x}Z^{b_j-1}\right)A_{x}Z^{a_{s+1}-1}A_{1-x}\right)\\
&\lambda_{\alt,\calRS}^{\star}(\bk|x)=\frac{1-e^{2\pi ix}}{(2\pi i)^2}I_{\beta}\left(A_x\left(\prod_{j=1}^sZ^{a_j-1}C_{1-x}Z^{b_j-1}C_{x}\right)Z^{a_{s+1}-1}A_{1-x}\right)\\
&\chi_{\alt}^{\star}(\bk|x)\\
&=-\frac{1}{2\pi i}\begin{cases}
I_{\beta}\left((C_{x}-Z)Z^{b_1-1}\left(\prod_{j=2}^sC_{1-x}Z^{a_j-1}C_{x}Z^{b_j-1}\right)C_{1-x}Z^{a_{s+1}-1}A_x\right),&a_1=1\\
I_{\beta}\left((Z-C_{1-x})Z^{a_1-2}C_{x}Z^{b_1-1}\left(\prod_{j=2}^sC_{1-x}Z^{a_j-1}C_{x}Z^{b_j-1}\right)C_{1-x}Z^{a_{s+1}-1}A_x\right),&a_1\geq 2
\end{cases}.
\end{align*}
\endgroup
In the case $s=0$ the last formula is understood as
\[
\chi_{\alt}^{\star}(\{1\}^{a_1-1}|x)=\begin{cases}
1,& a_1=1\\
-\frac{1}{2\pi i}I_{\beta}((Z-C_{1-x})Z^{a_1-2}A_x),& a_1\geq 2
\end{cases}.
\]
Moreover, define the words $U,V$ in differential forms by
\begin{align*}
U&\coloneqq \begin{cases}
C_{1-x}-Z,&a_1=1\\
(Z-C_{x})Z^{a_1-2}C_{1-x},&a_1\geq 2
\end{cases}\\
V&\coloneqq \begin{cases}
C_{x}-e^{2\pi ix}Z,&a_{s+1}=1\\
C_{x}Z^{a_{s+1}-2}(Z-e^{2\pi ix}C_{1-x}),&a_{s+1}\geq 2
\end{cases}.
\end{align*}
Then
\begin{align*}
\lambda_{\calRS}^{\star}(\bk|x)&=\frac 1{1-e^{2\pi ix}}I_{\beta}\left(UZ^{b_1-1}\left(\prod_{j=2}^sC_{x}Z^{a_j-1}C_{1-x}Z^{b_j-1}\right)V\right).
\end{align*}
In the case $s=0$, this means
\[
\lambda_{\calRS}^{\star}(\{1\}^{a_1-1}|x)=\begin{cases}
\frac 1{1-e^{2\pi ix}}I_{\beta}((Z-C_{x})Z^{a_{1}-3}(Z-e^{2\pi ix}C_{1-x})),&a_1\geq 3\\
\frac 1{1-e^{2\pi ix}}I_{\beta}(Z+e^{2\pi ix}Z-C_{x}-e^{2\pi ix}C_{1-x}),&a_1=2\\
1,&a_1=1
\end{cases}.
\]
\end{enumerate}
\end{Cor}

\subsection{Regularization}\label{subsec:beta_regularization}
For words $w_1,w_2$ and letters $u_1,u_2$, define the shuffle product recursively by
\begin{align*}
w_1\sh 1&=1\sh w_1=w_1\\
w_1u_1\sh w_2u_2&=(w_1\sh w_2u_2)u_1+(w_1u_1\sh w_2)u_2.
\end{align*}
Regarding sequences of differential forms as words $w,v$, we have the shuffle relation
\[
I_\gamma(w)I_\gamma(v)=I_{\gamma}(w\sh v)
\]
for iterated integrals. For differential forms $\omega_1,\dots,\omega_r\in\{X,Y,\overline{Y}\}$ and a path $\gamma\in\pi_1(\PP^1\setminus\{0,1,-1,\infty\},x,y)$, it is known that, as $t\to 0$,
\begin{align*}
\int_{t<t_1<\cdots<t_r<1-t}\omega_1(\gamma(t_1))\cdots\omega_r(\gamma(t_r))=P(\ln t)+O(t\ln^{r-1}t),
\end{align*}
for some polynomial $P$ with coefficients in $\CC$. The regularized iterated integral is defined as the constant term of this polynomial,
\[
I_\gamma(\omega_1\cdots \omega_r)\coloneqq P(0).
\]
It follows from the definition that these regularized iterated integrals also satisfy the shuffle relation. For the general theory, see Burgos Gil and Fresán \cite[\S 3.8.6]{bf} and Goncharov \cite{go}.

Define the differential form
\[
B_{a,b}(u)\coloneqq u^{a-1}(1-u)^{b-1}\,du.
\]
We shall need the following lemma.
\begin{Lem}\label{lem:converge_limit}
Let $r$ be a positive integer. Suppose that, for $1\leq i\leq r$, the differential form $\omega_i$ has one of the following forms, with $0<a\leq 1,0\leq b\leq 1$
\[
B_{a,b},\quad B_{0,b}-X,\quad X.
\]
Assume also that $\omega_1\neq X$. Given
$x\in\PP^1\setminus\{0,1,\infty\}$, let $\gamma$ be a path from a
tangential base point at $0$ to $x$ in $\PP^1\setminus\{0,1,\infty\}$.
Then there exists $\delta>0$ such that, as $t\to 0$,
\begin{align*}
\int_{t<t_1<\cdots<t_r<1}\omega_1(\gamma(t_1))\cdots\omega_r(\gamma(t_r))=I_{\gamma}(\omega_1\cdots \omega_r)+O(t^\delta).
\end{align*}
\end{Lem}

\begin{proof}
The path composition formula gives
\begin{align*}
I_{\gamma}(\omega_1\cdots \omega_r)
&=\sum_{i=0}^r\int_{0<t_1<\cdots<t_i<t}\omega_1(\gamma(t_1))\cdots\omega_i(\gamma(t_i))\int_{t<t_{i+1}<\cdots<t_r<1}\omega_{i+1}(\gamma(t_{i+1}))\cdots\omega_r(\gamma(t_r)).
\end{align*}
By hypothesis, there exists $a>0$ such that, as $t\to 0$,
\[
\omega_1(t)=O(t^{a-1})\,dt,\quad \omega_j(t)=O(t^{-1})\,dt,\qquad 2\leq j\leq r.
\]
Thus, for $i\geq 1$, taking a positive real number $\epsilon<a$ gives, as $t\to 0$,
\begin{align*}
&\int_{0<t_1<\cdots<t_i<t}\omega_1(\gamma(t_1))\cdots\omega_i(\gamma(t_i))\int_{t<t_{i+1}<\cdots<t_r<1}\omega_{i+1}(\gamma(t_{i+1}))\cdots\omega_r(\gamma(t_r))\\
&=O\left(\int_0^tu^{a-1}\ln^{r-1}u\,du\right)=O(t^{\epsilon}),
\end{align*}
which proves the claim.
\end{proof}
The following proposition gives an analogous regularization of iterated beta integrals.
\begin{Prop}
Let $r$ be a positive integer and, for $1\leq i\leq r$, put
\[
\omega_i=B_{a_i,b_i},\qquad 0\leq a_i,b_i,a_i+b_i\leq 1.
\]
Let $x,y$ be tangential base points on $\PP^1$, and let $\gamma$ represent the element $[\gamma]$ of $\pi_1(\PP^1\setminus \{0,1,\infty\};x,y)$. Then there is a constant $\delta>0$ such that, as $t\to 0^+$,
\begin{align*}
\int_{t<t_1<\cdots<t_r<1-t}\omega_1(\gamma(t_1))\cdots\omega_r(\gamma(t_r))=P_\gamma(\ln t)+O(t^\delta),
\end{align*}
for some polynomial $P_\gamma$ with coefficients in $\CC$. Moreover, $P_\gamma$ depends only on the homotopy class $[\gamma]$.
\end{Prop}

\begin{proof}
We first prove the existence of the polynomial. Splitting the interval $[t,1-t]$ at $\frac 12$ gives
\begin{align*}
&\int_{t<t_1<\cdots<t_r<1-t}\omega_1(\gamma(t_1))\cdots\omega_r(\gamma(t_r))\\
&=\sum_{i=0}^r\int_{t<t_1<\cdots<t_i<\frac 12}\omega_1(\gamma(t_1))\cdots\omega_i(\gamma(t_i))\int_{\frac 12<t_{i+1}<\cdots<t_r<1-t}\omega_{i+1}(\gamma(t_{i+1}))\cdots\omega_r(\gamma(t_r)).
\end{align*}
The substitution $u\mapsto 1-u$ maps the interval $[\frac 12,1-t]$ onto $[t,\frac 12]$. Thus, to prove existence it suffices to show that, as $t\to 0$, there exist a polynomial $Q_\gamma$ with coefficients in $\CC$ and a real number $\delta'>0$ such that
\[
\int_{t<t_1<\cdots<t_r<\frac 12}\omega_1(\gamma(t_1))\cdots\omega_r(\gamma(t_r))=Q_\gamma(\ln t)+O(t^{\delta'}).
\]
If the initial point $\gamma(0)$ is distinct from the three points $0,1,\infty$, all the differential forms are holomorphic near it and the integrals there converge in the usual sense. It therefore suffices to consider the three possible initial points $0,1,\infty$. By a M\"{o}bius transformation permuting $0,1,\infty$, we may assume $\gamma(0)=0$. Multiplying by a constant if necessary, we may choose the branch for which $(1-u)^{b_i-1}\to 1$ as $u\to 0$. Write $\gamma_t$ for the restriction of $\gamma$ to $[t,\frac 12]$. Whenever $a_i=0$, rewrite the corresponding form $\omega_i=B_{0,b_i}$ as
\[
B_{0,b_i}=(B_{0,b_i}-X)+X.
\]
The integral is then a linear combination of the following integrals, where $v_1\cdots v_r$ is a word in the three types of letters $B_{a,b},B_{0,b}-X, X$ for $0<a\leq 1,0\leq b\leq 1$
\[
I_{\gamma_t}(v_1\cdots v_r).
\]
If there is an integer $0\leq j<r$ satisfying $v_{j+1}\neq X$, take the least such $j$. By the shuffle relation, we can write
\begin{align*}
I_{\gamma_t}(v_1\cdots v_r)&=I_{\gamma_t}(X^jv_{j+1}\cdots v_r)\\
&=\sum_{i=0}^j(-1)^{j-i}I_{\gamma_t}(X^i)I_{\gamma_t}(v_{j+1}(X^{j-i}\sh v_{j+2}\cdots v_r))\\
&=\sum_{i=0}^j(-1)^{j-i}\frac{I_{\gamma_t}(X)^i}{i!}I_{\gamma_t}(v_{j+1}(X^{j-i}\sh v_{j+2}\cdots v_r)).
\end{align*}
By Lemma \ref{lem:converge_limit}, there exists $\epsilon>0$ such that, as $t\to 0$,
\begin{align*}
I_{\gamma_t}(v_{j+1}(X^{j-i}\sh v_{j+2}\cdots v_r))=I_{\gamma_0}(v_{j+1}(X^{j-i}\sh v_{j+2}\cdots v_r))+O(t^{\epsilon})
\end{align*}
and the shuffle relation gives
\[
I_{\gamma_t}(X^i)=\frac{1}{i!}I_{\gamma_t}(X)^i.
\]
Combining this with
\[
I_{\gamma_t}(X)=\ln\gamma\left(\frac 12\right)-\ln\gamma(t)=\ln\gamma\left(\frac 12\right)-\ln\gamma'(0)-\ln t+O(t)
\]
proves the assertion. The last equality uses $\gamma(t)=\gamma'(0)t+O(t^2)$ as $t\to0$. If all the letters $v_1,\dots,v_r$ are equal to $X$, the shuffle relation gives
\[
I_{\gamma_t}(X^r)=\frac{1}{r!}I_{\gamma_t}(X)^r
\]
and the claim follows as before. We next prove uniqueness. The argument above shows that $Q_\gamma$ is determined by the values of convergent iterated integrals and $\gamma\left(\frac 12\right),\gamma'(0)$ alone. Thus $P_\gamma$ is determined by those values and $\gamma\left(\frac 12\right),\gamma'(0),\gamma'(1)$. Let $\widetilde{\gamma}$ be another representative of $[\gamma]$. By a continuous deformation near $0,1$ fixing the values at $\frac 12$, we can deform $\gamma$ to agree with $\widetilde{\gamma}$ on a sufficiently small neighborhood while preserving $P_{\gamma}$. If $\gamma,\widetilde{\gamma}$ agree near $0,1$, the integrals on the complementary segment agree by homotopy invariance of ordinary iterated integrals. For $t$ sufficiently small, the path composition formula then gives equality of the integrals on $[t,1-t]$, as required.
\end{proof}

For forms $\omega_1,\dots,\omega_r$ satisfying the hypotheses of the proposition, use its polynomial $P_{\gamma}$ to define the regularized iterated integral by
\[
I_{\gamma}(\omega_1\cdots\omega_r)\coloneqq P_{\gamma}(0).
\]
Comparing asymptotic expansions as in the regularization of ordinary iterated integrals gives the shuffle relation
\[
I_{\gamma}(\omega_1\cdots\omega_r)I_{\gamma}(\omega_1'\cdots\omega_s')=I_{\gamma}(\omega_1\cdots\omega_r\sh\omega_1'\cdots\omega_s').
\]

For every index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\lambda_{\alt}^+(\bk|x;t)&\coloneqq \zeta((z_{k_1,x}-\delta_{k_1,1}z_1)\cdots (z_{k_r,x}-\delta_{k_r,1}z_1);t)\\
\lambda_{\alt}^{+,\star}(\bk|x;t)&\coloneqq \lambda_{\alt}^+(\bk^\star|x;t).
\end{align*}
Set
\begin{align*}
X_t(u)=u^{t-1}\,du,\quad\widetilde{B}_{x,t}(u)\coloneqq u^tB_x(u),\quad \widetilde{C}_{x,t}(u)\coloneqq u^tC_x(u).
\end{align*}
The following result generalizes Proposition \ref{prop:partial_lambda_integrals} by a shift.

\begin{Prop}\label{prop:shifted_partial_integrals}
Write an index $\bk$ in terms of $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Then
\begin{align*}
&\chi^+(\bk|x;t)=\frac{\Gamma(1+t)}{\Gamma(x+t)\Gamma(1-x)}I_{\dch}\left(\widetilde{B}_{x,t}\left(\prod_{j=1}^s(-X)^{a_j-1}B_{1-x}X^{b_j-1}B_x\right)(-X)^{a_{s+1}-1}\right)\\
&\lambda^{+,\star}_{\alt}(\bk|x;t)=\frac{\Gamma(1+t)}{\Gamma(x+t)\Gamma(1-x)}I_{\dch}\left(\widetilde{B}_{x,t}\left(\prod_{j=1}^sX^{a_j-1}C_{x}X^{b_j-1}C_{1-x}\right)X^{a_{s+1}-1}\right)\\
&\lambda^{+,\star}(\bk|x;t)\\
&=\frac{\Gamma(1-x+t)}{\Gamma(t)\Gamma(1-x)}
\begin{cases}
\displaystyle I_{\dch}\left((\widetilde{C}_{1-x,t}C_x-X_tX)X^{b_1-1}C_{1-x}X^{a_2-1}\prod_{j=2}^sC_{x}X^{b_j-1}C_{1-x}X^{a_{j+1}-1}\right),& a_1=1\\
\displaystyle I_{\dch}\left((\widetilde{C}_{1-x,t}X-X_tC_{1-x})X^{a_1-2}\prod_{j=1}^sC_{x}X^{b_j-1}C_{1-x}X^{a_{j+1}-1}\right),&a_1\geq 2
\end{cases}\\
&\widetilde{\chi}^-(\bk|x;t)=\frac{\Gamma(x+t)}{\Gamma(t)\Gamma(x)}\begin{cases}
\displaystyle I_{\dch}\left(\widetilde{C}_{x,t}\prod_{j=1}^sB_xX^{b_j-1}B_{1-x}(-X)^{a_{j+1}-1}\right),&a_1=1\\
\displaystyle I_{\dch}\left((X_tC_x-\widetilde{C}_{x,t}X)(-X)^{a_1-2}\prod_{j=1}^sB_xX^{b_j-1}B_{1-x}(-X)^{a_{j+1}-1}\right),&a_1\geq 2
\end{cases}.
\end{align*}
In the third formula we assume $\bk\neq\varnothing$.
\end{Prop}

\begin{proof}
We assume $0<x<1, t>0$. The general case follows by meromorphic continuation. For each nonnegative integer $n$, set
\begin{align*}
F_{n,t}(z|x)&\coloneqq \frac{\Gamma(n+t+1)}{\Gamma(n+x+t)\Gamma(1-x)}\int_0^zu^{n+x+t-1}(1-u)^{-x}\,du\\
G_{n,t}(z|x)&\coloneqq \frac{\Gamma(n+x+t)}{\Gamma(n+t)\Gamma(x)}\int_0^zu^{n+t-1}(1-u)^{x-1}\,du.
\end{align*}
By definition, $F_{n,t}(1|x)=G_{n,t}(1|x)=1$. Applying Lemma \ref{lem:beta_integral} gives, for an integer $k\geq 2$,
\begin{align*}
\int_0^zF_{n,t}(u|x)X(u)&=\sum_{n\leq m}\left(\frac{F_{m,t}(z|x)}{m+x+t}-\frac{F_{m+1,t}(z|x)}{m+1+t}\right)\\
I_{[0,z]}(F_{n,t}(\cdot|x)B_{1-x}X^{k-2}B_x)&=\sum_{n< m}\frac{F_{m,t}(z|x)}{(m+t)^k}\\
I_{[0,z]}(F_{n,t}(\cdot|x)C_xX^{k-2}C_{1-x})&=\sum_{n\leq m}\frac{F_{m,t}(z|x)}{(m+x+t)^k}\\
\int_0^zG_{n,t}(u|x)X(u)&=\sum_{n\leq m}\left(\frac{G_{m,t}(z|x)}{m+t}-\frac{G_{m+1,t}(z|x)}{m+x+t}\right)\\
I_{[0,z]}(G_{n,t}(\cdot|x)B_xX^{k-2}B_{1-x})&=\sum_{n\leq m}\frac{G_{m+1,t}(z|x)}{(m+x+t)^k}\\
I_{[0,z]}(G_{n,t}(\cdot|x)C_{1-x}X^{k-2}C_{x})&=\sum_{n\leq m}\frac{G_{m,t}(z|x)}{(m+t)^k}
\end{align*}
and
\begin{align*}
I_{[0,z]}(\widetilde{B}_{x,t})&=\frac{\Gamma(x+t)\Gamma(1-x)}{\Gamma(1+t)}F_{0,t}(z|x)\\
I_{[0,z]}(\widetilde{C}_{x,t})&=\frac{\Gamma(t)\Gamma(x)}{\Gamma(x+t)}G_{0,t}(z|x)\\
\frac{\Gamma(1-x+t)}{\Gamma(t)\Gamma(1-x)}I_{[0,z]}(\widetilde{C}_{1-x,t}X-X_tC_{1-x})&=\sum_{1\leq m}\frac{G_{m,t}(z|1-x)}{m+t}-\sum_{0\leq m}\frac{G_{m+1,t}(z|1-x)}{m+1-x+t}\\
\frac{\Gamma(1-x+t)}{\Gamma(t)\Gamma(1-x)}I_{[0,z]}((\widetilde{C}_{1-x,t}C_x-X_tX)X^{k-2}C_{1-x})&=\sum_{1\leq m}\frac{G_{m,t}(z|1-x)}{(m+t)^k}\\
\frac{\Gamma(x+t)}{\Gamma(t)\Gamma(x)}I_{[0,z]}(X_tC_x-\widetilde{C}_{x,t}X)&=\sum_{0\leq m}\frac{G_{m+1,t}(z|x)}{m+x+t}-\sum_{1\leq m}\frac{G_{m,t}(z|x)}{m+t}.
\end{align*}
The result now follows by the same argument as in Proposition \ref{prop:partial_lambda_integrals}.
\end{proof}

For a nonnegative integer $n$ and an index $\bk$, define
\[
\chi^{+,\natural}_n(\bk|x)\coloneqq [t^n]\frac{\Gamma(x+t)}{\Gamma(x)\Gamma(1+t)}\chi^+(\bk|x;t).
\]
For an index $\bk$ that is empty or has first entry at least $2$, define
\[
\chi^{-,\natural}(\{1\}^n,\bk|x)\coloneqq[t^n] \frac{\Gamma(x)\Gamma(1-t)}{\Gamma(x-t)}\sum_{0\leq j}\chi^{-}(\{1\}^j,\bk|x)t^j.
\]
The following result extends Proposition \ref{prop:partial_lambda_integrals} to the regularized case.

\begin{Thm}\label{thm:reg_partial_integrals}
Let $n$ be a nonnegative integer. Write an index $\bk$ in terms of $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Then
\begin{align*}
\chi^{+,\natural}_n(\bk|x)&=\frac{\sin\pi x}{\pi}I_{\dch}\left(X^nB_x\left(\prod_{j=1}^s(-X)^{a_j-1}B_{1-x}X^{b_j-1}B_x\right)(-X)^{a_{s+1}-1}\right)\\
\chi^{-,\natural}(\bk|x)&=I_{\dch}\left(\left(\prod_{j=1}^{s}(-X)^{a_j-1}B_xX^{b_j-1}B_{1-x}\right)(-X)^{a_{s+1}-1}\right).
\end{align*}
\end{Thm}

\begin{proof}
We begin with the first identity. Since
\begin{align*}
u^t&=\sum_{0\leq n}(-t)^n\frac{(-\ln u)^n}{n!}=\sum_{0\leq n}(-t)^n\int_{u<u_1<\cdots<u_n<1}\frac{du_1}{u_1}\cdots\frac{du_n}{u_n},
\end{align*}
we multiply both sides of the first integral representation in Proposition \ref{prop:shifted_partial_integrals} by
\[
\frac{\Gamma(x+t)}{\Gamma(x)\Gamma(1+t)}
\]
and compare coefficients of $t^n$ to obtain
\[
\chi^{+,\natural}_n(\bk|x)=\frac{\sin\pi x}{\pi}I_{\dch}\left(B_x\left((-X)^n\sh\left(\prod_{j=1}^s(-X)^{a_j-1}B_{1-x}X^{b_j-1}B_x\right)(-X)^{a_{s+1}-1}\right)\right).
\]
Here, taking $v_0,\dots,v_m$ to be words of length $1$, we can write
\[
X^nv_0\cdots v_m=\sum_{i=0}^nX^{n-i}\sh v_0((-X)^i\sh v_1\cdots v_m).
\]
Using $I_{\dch}(X)=0$ and the shuffle relation now gives the desired identity. We turn to the second identity.
Put $a_1=n+1$ and write $\bk=(\{1\}^n,\bl)$. When $s=0$,
\[
\sum_{0\leq j}\chi^-(\{1\}^j|x)t^j=\frac{\Gamma(x-t)}{\Gamma(x)\Gamma(1-t)},
\]
so the definition gives
\[
\chi^{-,\natural}(\{1\}^n|x)=\delta_{n,0}=I_{\dch}((-X)^n).
\]
Suppose that $s\geq 1$ and set
\[
w\coloneqq X^{b_1-1}B_{1-x}(-X)^{a_2-1}\prod_{j=2}^{s}B_xX^{b_j-1}B_{1-x}(-X)^{a_{j+1}-1}.
\]
In the last integral representation in Proposition \ref{prop:shifted_partial_integrals}, use
\[
I_{[0,u]}(X_t)=\frac{u^t}t
\]
to obtain
\begin{align*}
&\sum_{0\leq n}s^n\widetilde{\chi}^-(\{1\}^n,\bl|x;t)\\
&=\frac{\Gamma(x+t)}{\Gamma(x)\Gamma(1+t)}(s+t)\sum_{0\leq j}(-s)^jI_{\dch}(\widetilde{C}_{x,t}X^jB_xw)\\
&=\frac{\Gamma(x+t)}{\Gamma(x)\Gamma(1+t)}(s+t)\sum_{0\leq j}(-s)^j\int_{0<v<v_1<\cdots<v_j<u<1}v^{t-1}(1-v)^{x-1}\,dv\frac{dv_1}{v_1}\cdots\frac{dv_j}{v_j}B_x(u)I_{u\to 1}(w)\\
&=\frac{\Gamma(x+t)}{\Gamma(x)\Gamma(1+t)}(s+t)\sum_{0\leq j}(-s)^j\int_{0<v<u<1}v^{t-1}(1-v)^{x-1}\,dv\frac 1{j!}\left(\ln\frac uv\right)^jB_x(u)I_{u\to 1}(w)\\
&=\frac{\Gamma(x+t)}{\Gamma(x)\Gamma(1+t)}\int_0^1\left((s+t)\int_0^uv^{s+t-1}(1-v)^{x-1}\,dv\right)u^{-s}B_x(u)I_{u\to 1}(w).
\end{align*}
Now, taking the limit $t\to -s$ gives
\[
\lim_{t\to -s}(s+t)\int_0^uv^{s+t-1}(1-v)^{x-1}\,dv=\lim_{t\to -s}\left(u^{s+t}+(s+t)\int_0^uv^{s+t-1}((1-v)^{x-1}-1)\,dv\right)=1,
\]
so that
\begin{align*}
&\sum_{0\leq n}s^n\widetilde{\chi}^-(\{1\}^n,\bl|x;-s)=\frac{\Gamma(x-s)}{\Gamma(x)\Gamma(1-s)}I_{\dch}(\widetilde{B}_{x,-s}w).
\end{align*}
As in the proof of the first identity, we have the expansion
\[
I_{\dch}(\widetilde{B}_{x,-s}w)=\sum_{0\leq n}s^nI_{\dch}((-X)^nB_xw).
\]
Dividing both sides by
\[
\frac{\Gamma(x-s)}{\Gamma(x)\Gamma(1-s)}
\]
and comparing coefficients of $s^n$ proves the identity.
\end{proof}

Next, for nonnegative integers $n,m$ and an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\chi^{\natural}_n(\bk|x)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^{+,\natural}_n(k_1,\dots,k_i|x)\chi^{-,\natural}(k_r,\dots,k_{i+1}|x)\\
\chi^{\natural}_{\calRS,n,m}(\bk|x)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r+m}\chi^{+,\natural}_n(k_1,\dots,k_i|x)\chi^{+,\natural}_m(k_r,\dots,k_{i+1}|1-x).
\end{align*}
\begin{Thm}
Let $n,m$ be nonnegative integers. Write an index $\bk$ in terms of $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Then
\begin{align*}
\chi_n^\natural(\bk|x)&=\frac{e^{\pi ix}}{2\pi i}I_{\beta}\left(X^n\left(\prod_{j=1}^sB_x(-X)^{a_j-1}B_{1-x}X^{b_j-1}\right)B_x(-X)^{a_{s+1}-1}\right)\\
\chi_{\calRS,n,m}^\natural(\bk|x)&=\frac{e^{-2\pi ix}-1}{(2\pi i)^2}I_{\beta}\left(X^n\left(\prod_{j=1}^sB_x(-X)^{a_j-1}B_{1-x}X^{b_j-1}\right)B_x(-X)^{a_{s+1}-1}B_{1-x}X^m\right).
\end{align*}
\end{Thm}

\begin{proof}
Using Theorem \ref{thm:reg_partial_integrals}, the proof follows from the path composition formula and the shuffle antipode relation, just as for the representations of $\chi,\chi_{\calRS}$ in Theorem \ref{thm:sym_integrals}. We omit the details.
\end{proof}

\section{Special values}\label{sec:specialization}
In this section we study primarily the values at $x=\frac 12$ of the one-variable analogues of multiple zeta values. For an admissible index $\bk$, set
\begin{align*}
\zeta_{\od}(\bk)&\coloneqq \zeta\left(\bk\bigg|\frac 12\right),\quad \zeta_{\od}^{\star}(\bk)\coloneqq \zeta^{\star}\left(\bk\bigg|\frac 12\right)\\
f(\bk)&\coloneqq f\left(\bk\bigg|\frac 12\right),\quad f^{\star}(\bk)\coloneqq f^{\star}\left(\bk\bigg|\frac 12\right),\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
For an index $\bk$, set
\begin{align*}
\lambda_{\od}^+(\bk)&\coloneqq \lambda_{\alt}^+\left(\bk\bigg|\frac 12\right),\quad \lambda_{\od}^{+,\star}(\bk)\coloneqq \lambda_{\alt}^{+,\star}\left(\bk\bigg|\frac 12\right)\\
\lambda_{\od,\calRS}(\bk)&\coloneqq \lambda_{\alt,\calRS}\left(\bk\bigg|\frac 12\right),\quad \lambda_{\od,\calRS}^{\star}(\bk)\coloneqq \lambda_{\alt,\calRS}^{\star}\left(\bk\bigg|\frac 12\right)\\
f^+(\bk)&\coloneqq f^+\left(\bk\bigg|\frac 12\right),\quad f^{+,\star}(\bk)\coloneqq f^{+,\star}\left(\bk\bigg|\frac 12\right),\qquad f\in\{\lambda,\chi\}\\
f(\bk)&\coloneqq f\left(\bk\bigg|\frac 12\right),\quad f^{\star}(\bk)\coloneqq f^{\star}\left(\bk\bigg|\frac 12\right),\qquad f\in\{\lambda_{\alt}, \chi_{\alt}\}\\
f_{\calRS}(\bk)&\coloneqq f_{\calRS}\left(\bk\bigg|\frac 12\right),\quad f^{\star}_{\calRS}(\bk)\coloneqq f^{\star}_{\calRS}\left(\bk\bigg|\frac 12\right),\qquad f\in\{\xi,\lambda,\chi\}
\end{align*}
and define
\begin{align*}
\zeta_{\calK}(\bk|x)&\coloneqq \zeta_{\calK}(\bk;x-1),\quad \zeta_{\ev,\calK}(\bk)\coloneqq \zeta_{\calK}\left(\bk\bigg|\frac 12\right)\\
\zeta_{\calRS}(\bk|x)&\coloneqq \sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\zeta^*(k_1,\dots,k_i;-\pi i)\zeta(k_r,\dots,k_{i+1}|x)\\
\zeta_{\ev,\calRS}(\bk)&\coloneqq \zeta_{\calRS}\left(\bk\bigg|\frac 12\right).
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$ such that $k_1\geq 2$, set
\begin{align*}
\chi_{\od}^+(\bk)&\coloneqq \chi^-\left(\bk\bigg|\frac 12\right),\quad \chi_{\od}^{+,\star}(\bk)\coloneqq \lambda^-\left(\bk\bigg|\frac 12\right)
\end{align*}
and, for an index $\bk$ admissible at both ends, set
\begin{align*}
\chi_{\od,\calRS}(\bk)&\coloneqq \chi^{\vee}_{\calRS}\left(\bk\bigg|\frac12\right),\quad 
\chi_{\od,\calRS}^{\star}(\bk)\coloneqq \chi^{\vee,\star}_{\calRS}\left(\bk\bigg|\frac12\right).
\end{align*}
For $w\in \mathfrak{H}$, set
\begin{align*}
f^{\sh}(w)&\coloneqq f^{\sh}\left(w\bigg|\frac 12\right),\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
For an admissible index $\bk$, the relation between $\zeta_{\od}$ and the multiple $t$-value introduced by Hoffman \cite{ho4} is
\[
\zeta_{\od}(\bk)=2^{\wt(\bk)}t(\bk).
\]
For a nonnegative integer $k$ and $f\in\{\xi,\lambda,\chi\}$, set
\begin{align*}
\calZ_k^f&\coloneqq \mathrm{span}_\QQ\{f(\bk);\bk\in I_0(k)\}\\
\calZ_{\calRS,k}^f&\coloneqq \mathrm{span}_\QQ\{f_\calRS(\bk);\bk\in I(k)\}.
\end{align*}
Then Theorem \ref{thm:generate} gives
\[
\calZ_k^f=\calZ_{\calRS,k}^f=\calZ_k.
\]
We group the results in this section by topic, so some proofs use results stated later.
In particular, the subsection on regularization uses Theorem \ref{thm:generate} and Theorem \ref{thm:second_sym_block_transform} in advance.
The first identity of Theorem \ref{thm:sym_two-one_formula}, the first identity of Theorem \ref{thm:sym_block_transform},
and Theorem \ref{thm:second_sym_block_transform} each follow from earlier results.
The proofs of the second identities of Theorem \ref{thm:sym_two-one_formula} and Theorem \ref{thm:sym_block_transform} are given in Section \ref{subsec:block_two-one}.
The proof of Theorem \ref{thm:generate} also uses the second identity of Theorem \ref{thm:sym_block_transform}, proved there.
These proofs are independent of the results in the subsection on regularization. In view of the equality of spaces above, for $f\in\{\xi,\lambda,\chi\}$ and an index $\bk$ of weight $k$ we define
\[
f_{\calS}(\bk)\coloneqq (f_{\calRS}(\bk)\bmod \pi^2\calZ_{k-2})\in\mathcal{Z}_\calS.
\]
We abbreviate $\mathrm{mod}\,\pi^2\calZ_{k-2}$ on the right by $\mathrm{mod}\,\pi^2$. In identities involving $f_{\calS}$ we suppress $\mathrm{mod}\,\pi^2$ on the right. For example, we write
\[
\zeta(k)\bmod \pi^2
\]
simply as $\zeta(k)$.

\subsection{Families of relations}\label{subsec:special_relations}
We collect some consequences of our earlier results at $x=\frac 12$. Specializing Theorem \ref{thm:sym_duality}, Corollary \ref{cor:reg_duality}, and the reversal formula gives the following theorem.
\begin{Thm}[Duality and the reversal formula]\label{thm:special_duality}
The following statements hold.
\begin{enumerate}[(i)]
\item For $w\in\mathfrak{H}$,
\begin{align*}
\xi^{\sh}(w)&=\lambda^{\sh}(\tau(w)),\quad \chi^{\sh}(w)=\chi^{\sh}(\tau(w)).
\end{align*}

\item For a nonempty index $\bk$,
\[
\xi_{\calRS}^{\star}(\bk)=-\chi^{\star}_{\calRS}(\bk^{\vee}),\quad \lambda_{\calRS}^{\star}(\bk)=-\lambda_{\calRS}^{\star}(\bk^{\vee}).
\]

\item For an index $\bk$,
\[
f_{\calRS}(\overleftarrow{\bk})=(-1)^{\wt(\bk)}f_{\calRS}(\bk),\qquad f\in\{\xi,\lambda,\chi\}.
\]

\end{enumerate}
\end{Thm}
For $f\in\{\xi,\lambda,\chi\}$ and $w\in Y\mathfrak{H}$, set
\[
f_{\calK}(w;u,v)\coloneqq f_{\calK}\left(w\bigg|\frac 12;u,v\right),\quad f_{\calK}(w;t)\coloneqq f_{\calK}\left(w\bigg|\frac 12;0,t\right),\quad f_{\calK}^{\star}(w;t)\coloneqq f_{\calK}^{\star}\left(w\bigg|\frac 12;0,t\right).
\]
Specializing Corollary \ref{cor:reg_kxy} gives the following theorem.
\begin{Thm}[Kaneko--Xu--Yamamoto-type identity]\label{thm:special_kxy}
For $w\in Y\mathfrak{H}$, we have the following identities of formal power series in $u,v$.
\begin{align*}
\xi^{\sh}\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\right)&=\frac{\Gamma\left(\frac 12\right)\Gamma\left(\frac 12+u\right)^2}{\Gamma\left(\frac 12+2u\right)}\frac{\cos\pi v}{\sin\pi(u-v)}\chi_{\calK}(w;u,v)\\
\lambda^{\sh}\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\right)&=\frac{\Gamma\left(\frac 12\right)\Gamma\left(\frac 12+v\right)^2}{\Gamma\left(\frac 12+2v\right)}\frac{\cos\pi u}{\sin\pi(u-v)}\lambda_{\calK}(w;u,v)\\
\chi^{\sh}\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\right)&=\frac{\pi\Gamma\left(\frac 12+2u\right)\Gamma\left(\frac 12+2v\right)}{\Gamma\left(\frac 12+u\right)^2\Gamma\left(\frac 12+v\right)^2}\frac{\pi}{\sin\pi(u-v)}\xi_{\calK}(w;u,v).
\end{align*}

\end{Thm}	

For $f\in \{\xi,\lambda,\chi\}$, set
\begin{align*}
f^{\star,\sh}(\bk)&\coloneqq f^{\star,\sh}\left(\bk\bigg|\frac 12\right),\quad f^{\sh,\star}(\bk)\coloneqq f^{\sh}(\bk^{\star}).
\end{align*}
The preceding theorem, Corollary \ref{cor:kxy} (i), (iv), and Theorem \ref{thm:derivation} give the following corollary.
\begin{Cor}\label{cor:special_kxy}
The following statements hold.
\begin{enumerate}[(i)]
\item For a nonempty index $\bk$, we have the following identities of formal power series in $t$.
\begin{align*}
\sum_{0\leq n}\xi^{\star,\sh}((\bk^{\vee})_{\up},\{1\}^n)t^{n+1}&=\chi_{\calK}^{\star}(\bk;t)\\
\sum_{0\leq n}\lambda^{\star,\sh}((\bk^{\vee})_{\up},\{1\}^n)t^{n+1}&=\lambda_{\calK}^{\star}(\bk;t)\\
\sum_{0\leq n}\chi^{\star,\sh}((\bk^{\vee})_{\up},\{1\}^n)t^{n+1}&=\xi_{\calK}^{\star}(\bk;t).
\end{align*}

\item For an admissible index $\bk$,
\begin{align*}
\sum_{0\leq n}\xi^{\sh,\star}(\bk,\{1\}^n)t^n&=\pi t\cot\pi t\sum_{0\leq n}\xi^{\star,\sh}(\bk,\{1\}^n)t^n\\
\sum_{0\leq n}\lambda^{\sh,\star}(\bk,\{1\}^n)t^n&=\frac{\Gamma\left(\frac 12+t\right)^2}{\Gamma\left(\frac 12\right)\Gamma\left(\frac 12+2t\right)}\frac{\pi t}{\sin\pi t}\sum_{0\leq n}\lambda^{\star,\sh}(\bk,\{1\}^n)t^n\\
\sum_{0\leq n}\chi^{\sh,\star}(\bk,\{1\}^n)t^n&=\frac{\Gamma\left(\frac 12\right)\Gamma\left(\frac 12+2t\right)}{\Gamma\left(\frac 12+t\right)^2}\frac{\pi t}{\sin\pi t}\sum_{0\leq n}\chi^{\star,\sh}(\bk,\{1\}^n)t^n.
\end{align*}

\item For a nonempty index $\bk$ and a nonnegative integer $n$,
\begin{align*}
\xi^{\star,\sh}(\bk_{\up},\{1\}^{n})&=(-1)^n\xi(\bk^\star\circledast\{1\}^{n+1})\\
\lambda^{\star,\sh}(\bk_{\up},\{1\}^{n})&=\sum_{j=0}^n\frac{(-1)^{n-j}}{j!}\lambda(\partial_1^j(\bk^\star\circledast\{1\}^{n-j+1})).
\end{align*}

\end{enumerate}
\end{Cor}

\begin{proof}
Part (i) is a specialization of Corollary \ref{cor:kxy} (i). For (ii), take $u=0,v=t,w\mapsto \bk^{\star}$ in Theorem \ref{thm:special_kxy} and compare with (i). For (iii), rewrite the derivatives on the right of Corollary \ref{cor:kxy} (iv) using the identity from Theorem \ref{thm:derivation},
\[
\frac{d}{dx}\lambda(\bk|x)=\lambda(\partial_1(\bk)|x)
\]
and then substitute $x=\frac 12$.
\end{proof}

Specializing Corollary \ref{cor:kxy} (ii), (iii), and Corollary \ref{cor:duality} gives the following result.
\begin{Prop}\label{prop:xi_lambda}
The following statements hold.
\begin{enumerate}[(i)]
\item Let $\bk=(k_1,\dots,k_r)$ be a nonempty admissible index with entries at most $3$ and with $k_1\leq 2$. Then
\[
\xi^{\star}(\bk)=\lambda^{\star}(\bk).
\]

\item Let $\bk=(k_1,\dots,k_r)$ be a nonempty admissible index with entries at most $2$ and with $k_1=1$. Then
\[
\xi^{\star}(\bk)=\lambda^{\star}(\bk)=\zeta^{\star}(\bk).
\]

\item Let $r$ be an integer at least $2$. If $\bk=(k_1,\dots,k_r)$ is an admissible index whose entries are all at most $3$ and which satisfies $k_1,k_r\leq 2$, then
\[
\xi^{\star}_{\calRS}(\bk)=\lambda^{\star}_{\calRS}(\bk).
\]

\end{enumerate}
\end{Prop}

By Theorems \ref{thm:derivation} and \ref{thm:sym_derivation}, together with the identity valid by definition for every positive integer $k$,
\[
\xi_{\calS}(k)=\lambda_{\calS}(k)=\chi_{\calS}(k)=0,
\]
we obtain the following theorem.
\begin{Thm}[Derivation relations]
Let $n$ be a positive integer. The following statements hold.
\begin{enumerate}[(i)]
\item For $w\in Y\mathfrak{H}X$,
\begin{align*}
\xi(\partial_n(w))&=\lambda(\partial_n(w))=0,\qquad n\geq 2\\
\chi(\partial_n(w))&=0.
\end{align*}

\item For $w\in \QQ 1_{\mathfrak{H}}\oplus Y\mathfrak{H}$,
\begin{align*}
\xi_{\calS}(\partial_n(wX)X^{-1})&=\lambda_{\calS}(\partial_n(wX)X^{-1})=0,\qquad n\geq 2\\
\chi_{\calS}(\partial_n(wX)X^{-1})&=0.
\end{align*}

\end{enumerate}
\end{Thm}
\Needspace{8\baselineskip}
Specializing Theorems \ref{thm:vee_duality}, \ref{thm:sym_kawashima}, and Corollary \ref{cor:sym_kawashima} gives the following result.
\begin{Thm}\label{thm:special_vee_duality}
The following statements hold.
\begin{enumerate}[(i)]
\item For a nonempty index $\bk$ admissible at both ends,
\begin{align*}
\pi^2\xi_{\calRS}(({}_{\down}\bk_{\down})^{\vee})&=(-1)^{\dep(\bk)-1}\chi_{\od,\calRS}^{\star}(\bk)\\
\pi^2\chi_{\calRS}(({}_{\down}\bk_{\down})^{\vee})&=(-1)^{\wt(\bk)}\chi_{\od,\calRS}(\bk).
\end{align*}

\item For a nonempty index $\bk$ admissible at both ends and a nonempty index $\bl$ of maximal height,
\begin{align*}
\xi_{\calRS}(({}_{\down}(\bk*\bl)_{\down})^{\vee})&=-\pi^2\xi_{\calRS}(({}_{\down}\bk_{\down})^{\vee})\xi_{\calRS}(({}_{\down}\bl_{\down})^{\vee})\\
\chi_{\calRS}(({}_{\down}(\bk*\bl)_{\down})^{\vee})&=\pi^2\chi_{\calRS}(({}_{\down}\bk_{\down})^{\vee})\chi_{\calRS}(({}_{\down}\bl_{\down})^{\vee}).
\end{align*}
In particular, for any such pair of indices,
\begin{align*}
\xi_{\calS}(({}_{\down}(\bk*\bl)_{\down})^{\vee})=\chi_{\calS}(({}_{\down}(\bk*\bl)_{\down})^{\vee})=0.
\end{align*}

\item For nonempty indices $\bk,\bl$ admissible at both ends,
\begin{align*}
\lambda_{\calRS}(({}_{\down}(\bk*\bl)_{\down})^{\vee})=0.
\end{align*}

\end{enumerate}
\end{Thm}

As in Corollary \ref{cor:lamrs_cyclic}, we obtain the following corollary.
\begin{Cor}
For $f\in\{\xi,\lambda,\chi\}$ and a nonempty index $\bk=(k_1,\dots,k_r)\neq (2)$ of maximal height,
\[
\sum_{i=1}^rf_{\calS}(({}_{\down}(k_{i+1},\dots,k_r,k_1,\dots,k_i)_{\down})^{\vee})=0.
\]

\end{Cor}

Another consequence of Theorem \ref{thm:special_vee_duality} is the following.
\begin{Cor}\label{cor:xi_chi_sym}
For an index $\bk$ whose entries are all among $1,2$,
\[
\xi_{\calS}(\bk)=\chi_\calS(\bk).
\]

\end{Cor}

\begin{proof}
For a nonempty index $\bk=(k_1,\dots,k_r)$ of maximal height, the antipode relation reads
\begin{align*}
\sum_{i=0}^r(-1)^{r-i}(k_1,\dots,k_i)*(k_r,\dots,k_{i+1})^{\star}=0.
\end{align*}
Applying $\xi_{\calS}(({}_{\down}\cdot_{\down})^{\vee})$ and using Theorem \ref{thm:special_vee_duality} (ii), we get
\[
\xi_{\calS}(({}_{\down}\bk_{\down})^{\vee})+(-1)^r\xi_{\calS}(({}_{\down}(\overleftarrow{\bk}^{\star})_{\down})^{\vee})=0.
\]
Using the identity
\[
\phi(({}_{\down}(\overleftarrow{\bk}^{\star})_{\down})^{\vee})=(-1)^{r-1}({}_{\down}\bk_{\down})^{\vee}
\]
together with duality, we can rewrite the preceding equality as
\[
\xi_{\calS}(({}_{\down}\bk_{\down})^{\vee})=\chi_{\calS}(({}_{\down}\bk_{\down})^{\vee}).
\]
As $\bk$ ranges over the nonempty indices of maximal height, $({}_{\down}\bk_{\down})^{\vee}$ ranges over all indices with entries in $\{1,2\}$. This proves the claim.
\end{proof}

For $f\in\{\xi,\lambda,\chi\}$,
\begin{align*}
\Phi^t_{f,0}(u,v,w)&\coloneqq \Phi^t_{f,0}\left(u,v,w\bigg|\frac 12\right)\\
\Phi_{f,0}(u,v,w)&\coloneqq \Phi^0_{f,0}(u,v,w),\quad \Phi^{\star}_{f,0}(u,v,w)\coloneqq \Phi^1_{f,0}(u,v,w)\\
\Phi^t_{\calRS,f}(u,v,w)&\coloneqq \Phi^t_{\calRS,f}\left(u,v,w\bigg|\frac 12\right)\\
\Phi_{\calRS,f}(u,v,w)&\coloneqq \Phi^0_{\calRS,f}(u,v,w),\quad \Phi^{\star}_{\calRS,f}(u,v,w)\coloneqq \Phi^1_{\calRS,f}(u,v,w)\\
\Phi^t_{\calRS,f,0}(u,v,w)&\coloneqq \Phi^t_{\calRS,f,0}\left(u,v,w\bigg|\frac 12\right)\\
\Phi_{\calRS,f,0}(u,v,w)&\coloneqq \Phi^0_{\calRS,f,0}(u,v,w),\quad \Phi^{\star}_{\calRS,f,0}(u,v,w)\coloneqq \Phi^1_{\calRS,f,0}(u,v,w).
\end{align*}
Replacing $\calRS$ by $\calS$ in these symbols denotes reduction $\mathrm{mod}\,\pi^2$. For an index $\bk$, set
\[
\bk^\sharp\coloneqq 2^{\dep(\bk)}S^{\frac 12}(\bk)=\sum_{\bl\preceq \bk}2^{\dep(\bl)}\bl.
\]
For an admissible index $\bk$, set
\begin{align*}
f^t(\bk)&\coloneqq f^t\left(\bk\bigg|\frac 12\right),\qquad f\in\{\xi,\lambda,\chi\}\\
\zeta^{\sharp}(\bk)&\coloneqq 2^{\dep(\bk)}\zeta^{\frac 12}(\bk),\quad\xi^{\sharp}(\bk)\coloneqq 2^{\dep(\bk)}\xi^{\frac 12}(\bk)\\
\xi^{\sharp}(\bk;t)&\coloneqq \xi\left(\bk^{\sharp}\bigg|\frac 12;t\right).
\end{align*}

Specializing Theorems \ref{thm:sym_t-ohno-zagier} (i) and \ref{thm:hms} gives the following result.
\begin{Thm}\label{thm:special_sym_t-ohno-zagier}
Let $t,u,v,w$ be indeterminates.
\begin{enumerate}[(i)]
\item We have the following identity of formal power series in $u,v,w$.
\begin{align*}
\Phi_{\calS,\xi}(u,v,w)=\Phi_{\calS,\lambda}(u,v,w)=\Phi_{\calS,\chi}(u,v,w)=1.
\end{align*}

\item We have the following identities of formal power series in $u,v,w$.
\begin{align*}
\Phi^t_{\calS,\xi,0}(u,v,w)&=\Phi^t_{\xi,0}(u,v,w)+\Phi_{\xi,0}^{1-t}(-u,v,-w)\\
\Phi^t_{\calS,\lambda,0}(u,v,w)&=\Phi^t_{\lambda,0}(u,v,w)+\Phi_{\chi,0}^{1-t}(-u,v,-w)\\
\Phi^t_{\calS,\chi,0}(u,v,w)&=\Phi^t_{\chi,0}(u,v,w)+\Phi_{\lambda,0}^{1-t}(-u,v,-w).
\end{align*}

\end{enumerate}
\end{Thm}

Part (ii) is an analogue of the result of Hirose--Murahara--Saito \cite[Corollary 3.1]{hms}. For a nonnegative integer $k$, define the following weight-graded space spanned by products of Riemann zeta values.
\[
\mathcal{R}_k\coloneqq \mathrm{span}_{\QQ}\{\zeta(k_1)\cdots \zeta(k_r);r\geq 0,k_1,\dots,k_r\geq 2, k_1+\cdots+k_r=k\}.
\]
Specializing Theorem \ref{thm:t-li} gives the following result.
\begin{Thm}
Let $t,u,v,w$ be indeterminates and choose $\alpha,\beta,\gamma,\delta$ such that
\begin{align*}
&\alpha+\beta=u+tv,\quad \alpha\beta=t(uv-w)\\
&\gamma+\delta=u+(t-1)v,\quad \gamma\delta=(t-1)(uv-w).
\end{align*}
Then, as formal power series in $u,v,w$,
\begin{align*}
&\gamma\delta\Phi^t_{\xi,0}(u,v,w)+\alpha\beta\Phi_{\xi,0}^{1-t}(-u,v,-w)\\
&=\frac{\Gamma(1-v)\Gamma(1-\alpha)\Gamma\left(\frac 12-\alpha\right)\Gamma(1-\beta)\Gamma\left(\frac 12-\beta\right)\Gamma(1+\gamma)\Gamma\left(\frac 12+\gamma\right)\Gamma(1+\delta)\Gamma\left(\frac 12+\delta\right)}{\pi\Gamma(1+\gamma-\alpha)\Gamma(1+\gamma-\beta)\Gamma(1+\delta-\alpha)\Gamma(1+\delta-\beta)\Gamma\left(\frac 12+\gamma+\delta\right)\Gamma\left(\frac 12-\alpha-\beta\right)}-1\\
&\gamma\delta\Phi^t_{\chi,0}(u,v,w)+\alpha\beta\Phi_{\lambda,0}^{1-t}(-u,v,-w)\\
&=\frac{\Gamma(1-v)\Gamma\left(\frac 12+v\right)\Gamma(1-\alpha)\Gamma\left(\frac 12+\alpha\right)\Gamma(1-\beta)\Gamma\left(\frac 12+\beta\right)\Gamma(1+\gamma)\Gamma(1+\delta)}{\Gamma(1+\gamma-\alpha)\Gamma(1+\gamma-\beta)\Gamma(1+\delta-\alpha)\Gamma(1+\delta-\beta)\Gamma\left(\frac 12\right)\Gamma\left(\frac 12+v+\gamma\right)\Gamma\left(\frac 12+v+\delta\right)}-1\\
&\gamma\delta\Phi^t_{0}(u,v,w)+\alpha\beta\Phi_{0}^{1-t}(-u,v,-w)\\
&=\frac{\Gamma(1-v)\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(1+\gamma)\Gamma(1+\delta)}{\Gamma(1+\gamma-\alpha)\Gamma(1+\gamma-\beta)\Gamma(1+\delta-\alpha)\Gamma(1+\delta-\beta)}-1.
\end{align*}
In particular, comparing coefficients gives, for $k>r\geq s\geq 1$,
\begin{align*}
(1-t)\sum_{\bk\in I_0(k,r,s)}\xi^t(\bk)+(-1)^{k-r}t\sum_{\bk\in I_0(k,r,s)}\xi^{1-t}(\bk)&\in \mathcal{R}_k[t]\\
(1-t)\sum_{\bk\in I_0(k,r,s)}\chi^t(\bk)+(-1)^{k-r}t\sum_{\bk\in I_0(k,r,s)}\lambda^{1-t}(\bk)&\in \mathcal{R}_k[t]\\
(1-t)\sum_{\bk\in I_0(k,r,s)}\zeta^t(\bk)+(-1)^{k-r}t\sum_{\bk\in I_0(k,r,s)}\zeta^{1-t}(\bk)&\in \mathcal{R}_k[t].
\end{align*}
In particular, taking $t=\frac 12$, when $k,r$ have the same parity we obtain
\begin{align*}
\sum_{\bk\in I_0(k,r,s)}\xi^{\sharp}(\bk),\quad\sum_{\bk\in I_0(k,r,s)}\zeta^{\sharp}(\bk)&\in \mathcal{R}_k.
\end{align*}

\end{Thm}

Specializing Theorems \ref{thm:li} and \ref{thm:sym_li} gives the following theorem.
\begin{Thm}[Li-type theorem]
Let $\alpha+\beta=u+v,\alpha\beta=w$.
\begin{enumerate}[(i)]
\item As formal power series in $u,v,w$,
\begin{align*}
&u\Phi_{\xi,0}^{\star}(-u,v,-w)-v\Phi^{\star}_{\chi,0}(-v,u,-w)\\
&=\frac{v-u}{uv-w}-\frac{\pi\Gamma(1-u)\Gamma(1-v)\Gamma(\frac 12+u-\alpha)\Gamma(\frac 12+u-\beta)}{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(\frac 12)\Gamma(\frac 12+u-v)}(\cot\pi(u-\alpha)+\cot\pi(u-\beta)+\tan\pi u)\\
&u\Phi_{\lambda,0}^{\star}(-u,v,-w)-v\Phi^{\star}_{\lambda,0}(-v,u,-w)\\
&=\frac{v-u}{uv-w}-\frac{\pi\Gamma(1-u)\Gamma(1-v)\Gamma(\frac 12+u)\Gamma(\frac 12+v)}{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma\left(\frac 12+\alpha\right)\Gamma\left(\frac 12+\beta\right)}(\cot\pi(u-\alpha)+\cot\pi(u-\beta)).
\end{align*}
In particular, comparing coefficients gives, for positive integers $m,n,s$,
\begin{align*}
(-1)^m\sum_{\bk\in I_0(m+n+1,n+1,s)}\xi^{\star}(\bk)-(-1)^n\sum_{\bk\in I_0(m+n+1,m+1,s)}\chi^{\star}(\bk)&\in\calR_{m+n+1}\\
(-1)^m\sum_{\bk\in I_0(m+n+1,n+1,s)}\lambda^{\star}(\bk)-(-1)^n\sum_{\bk\in I_0(m+n+1,m+1,s)}\lambda^{\star}(\bk)&\in\calR_{m+n+1}.
\end{align*}

\item As formal power series in $u,v,w$,
\begin{align*}
\frac{u\Phi_{\calRS,\xi,0}(u,v,w)}{\Phi_{\calRS,\xi}(u,v,w)}-\frac{v\Phi_{\calRS,\lambda,0}(v,u,w)}{\Phi_{\calRS,\lambda}(v,u,w)}&=u\Phi_{\calRS,\xi,0}^{\star}(-u,v,-w)-v\Phi^{\star}_{\calRS,\chi,0}(-v,u,-w)\\
&=\frac{v-u}{uv-w}-\pi(\cot\pi(u-\alpha)+\cot\pi(u-\beta)+\tan\pi u)\\
\frac{u\Phi_{\calRS,\chi,0}(u,v,w)}{\Phi_{\calRS,\chi}(u,v,w)}-\frac{v\Phi_{\calRS,\chi,0}(v,u,w)}{\Phi_{\calRS,\chi}(v,u,w)}&=u\Phi_{\calRS,\lambda,0}^{\star}(-u,v,-w)-v\Phi^{\star}_{\calRS,\lambda,0}(-v,u,-w)\\
&=\frac{v-u}{uv-w}-\pi(\cot\pi(u-\alpha)+\cot\pi(u-\beta)).
\end{align*}
In particular, comparing coefficients gives, for positive integers $m,n,s$,
\begin{align*}
&(-1)^m\sum_{\bk\in I_0(m+n+1,n+1,s)}\xi^{\star}_\calRS(\bk)-(-1)^n\sum_{\bk\in I_0(m+n+1,m+1,s)}\chi^{\star}_\calRS(\bk)\\
&=(-1)^m\sum_{\bk\in I_0(m+n+1,n+1,s)}\lambda^{\star}_\calRS(\bk)-(-1)^n\sum_{\bk\in I_0(m+n+1,m+1,s)}\lambda^{\star}_\calRS(\bk)\\
&=((-1)^m-(-1)^n)\frac{(m+n)(s-1)}{mn}\binom{m}{s-1}\binom{n}{s-1}\zeta(m+n+1).
\end{align*}

\item For positive integers $m,n,s$,
\begin{align*}
\sum_{\bk\in I_0(m+n+1,n+1,s)}\xi_\calS(\bk)&=\sum_{\bk\in I_0(m+n+1,m+1,s)}\lambda_\calS(\bk)\\
\sum_{\bk\in I_0(m+n+1,n+1,s)}\chi_\calS(\bk)&=\sum_{\bk\in I_0(m+n+1,m+1,s)}\chi_\calS(\bk)\\
(-1)^m\sum_{\bk\in I_0(m+n+1,n+1,s)}\xi^{\star}_\calS(\bk)&=(-1)^n\sum_{\bk\in I_0(m+n+1,m+1,s)}\chi^{\star}_\calS(\bk)\\
(-1)^m\sum_{\bk\in I_0(m+n+1,n+1,s)}\lambda^{\star}_\calS(\bk)&=(-1)^n\sum_{\bk\in I_0(m+n+1,m+1,s)}\lambda^{\star}_\calS(\bk).
\end{align*}

\end{enumerate}
\end{Thm}

\begin{proof}
Parts (i) and (ii) follow by specializing Theorems \ref{thm:li} and \ref{thm:sym_li} at $x=\frac 12$. The last two identities in (iii) follow by reducing the last identity in (ii) $\mathrm{mod}\,\pi^2$. For the first two identities in (iii), apply Theorem \ref{thm:special_sym_t-ohno-zagier} (i) to (ii) to obtain
\begin{align*}
u\Phi_{\calS,\xi,0}(u,v,w)=v\Phi_{\calS,\lambda,0}(v,u,w)\\
u\Phi_{\calS,\chi,0}(u,v,w)=v\Phi_{\calS,\chi,0}(v,u,w)
\end{align*}
and compare coefficients.
\end{proof}

The case $s=1$ of the latter assertion gives the following analogue of a result of Kaneko--Ohno \cite[Theorem 1]{kano}.
\begin{Cor}[Kaneko--Ohno-type theorem]
For positive integers $m,n$,
\begin{align*}
(-1)^m\xi^{\star}(\{1\}^n,m+1)-(-1)^n\chi^{\star}(\{1\}^m,n+1)&\in \calR_{m+n+1}\\
(-1)^m\lambda^{\star}(\{1\}^n,m+1)-(-1)^n\lambda^{\star}(\{1\}^m,n+1)&\in \calR_{m+n+1}\\
(-1)^m\xi^{\star}_\calRS(\{1\}^n,m+1)-(-1)^n\chi^{\star}_\calRS(\{1\}^m,n+1)&=0\\
(-1)^m\lambda^{\star}_\calRS(\{1\}^n,m+1)-(-1)^n\lambda^{\star}_\calRS(\{1\}^m,n+1)&=0.
\end{align*}

\end{Cor}
The last two identities also follow from duality and the reversal formula. Let $I_0(k,*,s)$ denote the set of admissible indices of weight $k$ and height $s$. For an index $\bk$, set $\zeta_{\calA}^\star(\bk)\coloneqq \zeta_{\calA}(\bk^\star)$. For positive integers $k,s$ with $k\geq 2s$, the relation of Le--Murakami \cite{lm} reads
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta(\bk)&=\begin{cases}\displaystyle
2\sum_{j=0}^{\frac k2-s}\frac{(-1)^{\frac k2+j}(1-2^{1-2j})}{(k-2j+1)!}\pi^{k-2j}\zeta(2j),&k:\mathrm{even}\\
0,&k:\mathrm{odd}
\end{cases}.
\end{align*}
We obtain the following analogue.
\begin{Thm}[Le--Murakami-type relation]\label{thm:chi_le-murakami}
For positive integers $k,s$ with $k\geq 2s$,
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\chi(\bk)&=\begin{cases}\displaystyle
2^{k+1}\sum_{j=0}^{\frac k2-s}\frac{(-1)^{\frac k2+j}(1-2^{1-2j})}{(k-2j+1)!}\pi^{k-2j}\zeta(2j),&k:\mathrm{even}\\
0,&k:\mathrm{odd}
\end{cases}.
\end{align*}

\end{Thm}

\begin{proof}
Taking $x=\frac 12, v=-u, w\mapsto -w^2$ in Theorem \ref{thm:ohno-zagier} gives
\begin{align*}
\Phi_{\chi,0}(u,-u,-w^2)&=\frac 1{w^2-u^2}\left(1-\frac{\Gamma(1-u)\Gamma(1+u)\Gamma\left(\frac 12-u\right)\Gamma\left(\frac 12+u\right)}{\Gamma(1-w)\Gamma(1+w)\Gamma\left(\frac 12-w\right)\Gamma\left(\frac 12+w\right)}\right)\\
&=\frac 1{w^2-u^2}\left(1-\frac{\Gamma(1-2u)\Gamma(1+2u)}{\Gamma(1-2w)\Gamma(1+2w)}\right)\\
&=4\Phi_0(2u,-2u,-4w^2),
\end{align*}
where the last equality is the Ohno--Zagier relation for multiple zeta values \cite{oza}. Comparing coefficients gives
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\chi(\bk)&=2^k\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta(\bk)
\end{align*}
and the Le--Murakami relation yields the desired equality.
\end{proof}

Setting $x=\frac 12, v=u$ in Corollary \ref{cor:aoki-ohno} gives the following result.
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\Phi^{\star}_{\xi,0}(u,u,w)&=-2\sum_{0<n}\frac{\left(\frac 12-2u\right)_n}{\left(\frac 12\right)_n}\frac 1{(n-u)^2-w}\\
\Phi^{\star}_{\lambda,0}(u,u,w)&=-2\sum_{0<n}\frac 1{(n-u)^2-w}\\
\Phi^{\star}_{\chi,0}(u,u,w)&=-2\sum_{0<n}\frac{\left(\frac 12\right)_n}{\left(\frac 12-2u\right)_n}\frac 1{(n-u)^2-w}+\frac{2\Gamma\left(\frac 12-2u\right)\Gamma(1+2u)}{\Gamma\left(\frac 12\right)}\sum_{0\leq n}\frac{(1+2u)_n}{n!}\frac 1{\left(n+\frac 12+u\right)^2-w}.
\end{align*}
\endgroup
The identity for $\lambda$ is particularly simple. Comparing coefficients gives the following result.

\begin{Thm}[Aoki--Ohno-type relation]\label{thm:lam_aoki-ohno}
For positive integers $k,s$ with $k\geq 2s$,
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\lambda^{\star}(\bk)&=-2\binom{k-1}{2s-1}\zeta(k).
\end{align*}

\end{Thm}

This is an analogue of the Aoki--Ohno relation \cite{ao},
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\zeta^{\star}(\bk)&=2(1-2^{1-k})\binom{k-1}{2s-1}\zeta(k).
\end{align*}
In connection with this result and Theorem \ref{thm:lam_aoki-ohno}, we make the following conjecture.

\begin{Conj}
For a nonnegative integer $n$ and positive integers $k,s$ with $k\geq 2s$,
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\zeta^\star(\bk,\{2\}^n),\quad \sum_{\bk\in I_0(k,*,s)}\lambda^\star(\bk,\{2\}^n)&\in\calR_{k+2n}\\
\sum_{\bk\in I_0(k,*,s)}\zeta^\star(\bk_{\up},\{2\}^n),\quad \sum_{\bk\in I_0(k,*,s)}\lambda^\star(\bk_{\up},\{2\}^n)&\in\calR_{k+2n+1}.
\end{align*}

\end{Conj}

The following is an analogue of the Le--Murakami-type relation for symmetric multiple zeta values proved by Fujita--Komori \cite{fk}.
\begin{Thm}[Le--Murakami-type relation]
For positive integers $k,s$ with $k\geq 2s$,
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\chi_{\calS}(\bk)&=-2\binom{k-1}{2s-1}\zeta(k).
\end{align*}

\end{Thm}

\begin{proof}
Taking $t=0,v=-u,w\mapsto -w$ in the third identity of Theorem \ref{thm:special_sym_t-ohno-zagier} (ii) gives
\begin{align*}
\Phi_{\calS,\chi,0}(u,-u,-w)&=\Phi_{\chi,0}(u,-u,-w)+\Phi_{\lambda,0}^{\star}(-u,-u,w).
\end{align*}
By Theorem \ref{thm:chi_le-murakami},
\[
\Phi_{\chi,0}(u,-u,-w)\equiv 0\pmod {\pi^2}.
\]
Comparing coefficients and using Theorem \ref{thm:lam_aoki-ohno}, we obtain
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\chi_{\calS}(\bk)&=(-1)^{k-1}\sum_{\bk\in I_0(k,*,s)}\lambda^{\star}(\bk)=(-1)^{k}2\binom{k-1}{2s-1}\zeta(k)=-2\binom{k-1}{2s-1}\zeta(k),
\end{align*}
where the equalities hold $\mathrm{mod}\,\pi^2$. This proves the claim.
\end{proof}

The following is an analogue of the Aoki--Ohno-type relation for symmetric multiple zeta values proved by Fujita--Komori \cite[Corollary 1.1]{fk}.
\begin{Thm}[Aoki--Ohno-type relation]
For positive integers $k,s$ with $k\geq 2s$,
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\lambda^{\star}_{\calRS}(\bk)&=\begin{cases}
\displaystyle 2\binom{k-1}{2s-2}\zeta(k),&k:\mathrm{even}\\
\displaystyle -2\binom{k-1}{2s-1}\zeta(k),&k:\mathrm{odd}
\end{cases}.
\end{align*}

\end{Thm}

\begin{proof}
Taking $t=1, v=u,x=\frac 12,w\mapsto w^2$ in the third identity of Theorem \ref{thm:hms} (i) gives
\begin{align*}
\Phi_{\calRS,\lambda,0}^{\star}(u,u,w^2)&=\Phi_{\lambda,0}^{\star}(u,u,w^2)+\Phi_{\calRS,\lambda}^{\star}(u,u,w^2)\Phi_{\chi,0}(-u,u,-w^2).
\end{align*}
By Theorems \ref{thm:sym_t-ohno-zagier} (i) and \ref{thm:ohno-zagier}, the two factors in the second term on the right are given by
\begin{align*}
\Phi_{\calRS,\lambda}^{\star}(u,u,w^2)&=\frac{\pi(u^2-w^2)\sin 2\pi u}{2u\sin\pi(u-w)\sin\pi(u+w)}\\
\Phi_{\chi,0}(-u,u,-w^2)&=\frac 1{w^2-u^2}\left(1-\frac{u\sin 2\pi w}{w\sin 2\pi u} \right).
\end{align*}
Hence, using
\[
\pi\cot \pi z=\frac 1z-2\sum_{1\leq n}\zeta(2n)z^{2n-1},
\]
we obtain
\begin{align*}
\Phi_{\calRS,\lambda}^{\star}(u,u,w^2)\Phi_{\chi,0}(-u,u,-w^2)
&=\frac{\pi}{2\sin\pi(u-w)\sin\pi(u+w)}\left(\frac{\sin 2\pi w}{w}-\frac{\sin 2\pi u}{u}\right)\\
&=\frac{\pi}{2w}(\cot\pi(u-w)-\cot\pi(u+w))-\frac{\pi}{2u}(\cot\pi(u-w)+\cot\pi(u+w))\\
&=\frac 1{uw}\sum_{1\leq n}\zeta(2n)((u+w)^{2n}-(u-w)^{2n})\\
&=2\sum_{1\leq s\leq n}\binom{2n}{2s-1}\zeta(2n)u^{2n-2s}w^{2s-2}.
\end{align*}
On the other hand, Theorem \ref{thm:lam_aoki-ohno} gives
\begin{align*}
\Phi_{\lambda,0}^{\star}(u,u,w^2)=-2\sum_{0<2s\leq k}\binom{k-1}{2s-1}\zeta(k)u^{k-2s}w^{2s-2}.
\end{align*}
Combining these expressions gives
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\lambda^{\star}_{\calRS}(\bk)&=\begin{cases}
\displaystyle 2\left(\binom{k}{2s-1}-\binom{k-1}{2s-1}\right)\zeta(k),&k:\mathrm{even}\\
\displaystyle -2\binom{k-1}{2s-1}\zeta(k),&k:\mathrm{odd}
\end{cases}\\
&=\begin{cases}
\displaystyle 2\binom{k-1}{2s-2}\zeta(k),&k:\mathrm{even}\\
\displaystyle -2\binom{k-1}{2s-1}\zeta(k),&k:\mathrm{odd}
\end{cases},
\end{align*}
as required.
\end{proof}

For an index $\bk$, put $\zeta_{\calS}^\star(\bk)\coloneqq \zeta_{\calS}(\bk^\star)$. We conjecture the following analogues of the Le--Murakami- and Aoki--Ohno-type relations.
\begin{Conj}\label{conj:le-murakami_analogue}
The following statements hold.
\begin{enumerate}[(i)]
\item As formal power series in $u,v$,
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}(-1)^{a_1+\cdots+a_n}\zeta(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\
&=\prod_{0<k}\left(1+\frac{u}{k^2(4k^2-v^2)}\right)\\
&\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}(-1)^{a_1+\cdots+a_n}\chi(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\
&=\prod_{0<k}\left(1+\frac{4u}{k^2(k^2-v^2)}\right).
\end{align*}

\item As formal power series in $u,v$,
\begin{align*}
\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}\zeta^{\star}(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)&=\prod_{0<k}\frac{1+\frac{u}{k(k-v)(2k-v)^2}}{1-\frac{u}{k^2(k-v)^2}}\\
\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}\lambda^{\star}(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)&=\prod_{0<k}\frac{1+\frac{4u}{k(k-2v)(k-v)^2}}{1-\frac{u}{k^2(k-v)^2}}.
\end{align*}

\item As formal power series in $u,v$,
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}(-1)^{a_1+\cdots+a_n}\zeta_\calS(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\
&=\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}\zeta^{\star}_\calS(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\
&=\prod_{0<k}\frac{1+\frac{u}{k(k-v)(2k-v)^2}}{1-\frac{u}{k^2(k-v)^2}}\\
&\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}(-1)^{a_1+\cdots+a_n}\chi_\calS(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\
&=\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}\lambda^{\star}_\calS(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\
&=\prod_{0<k}\frac{1+\frac{4u}{k(k-2v)(k-v)^2}}{1-\frac{u}{k^2(k-v)^2}}.
\end{align*}

\end{enumerate}
\end{Conj}

The following is an analogue of Murahara's $i$-admissible sum formula for symmetric multiple zeta values \cite[Theorem 1.2]{mu2}.
\begin{Thm}[$i$-admissible sum formula]
For positive integers $1\leq i\leq r<k$,
\begin{align*}
\sum_{\bk\in I_i(k,r)}\xi_{\calS}(\bk)&=\left((-1)^{r-i}\binom{k-1}{r-i}-(-1)^{i-1}\binom{k-1}{i-1}+(-1)^r(2^k-1)\binom{k-2}{r-1}(\delta_{i,1}-\delta_{i,r})\right)\zeta(k)\\
\sum_{\bk\in I_i(k,r)}\lambda_{\calS}(\bk)&=\left((-1)^{r-i}\binom{k-1}{r-i}-(-1)^{i-1}\binom{k-1}{i-1}\right)\zeta(k)\\
&\qquad+(-1)^{r-1}(2^k-1)\left(\binom{k-1}{i-1}\binom{k-i-1}{r-i}-\binom{k-1}{r-i}\binom{k-r+i-2}{i-1}\right)\zeta(k)\\
\sum_{\bk\in I_i(k,r)}\chi_{\calS}(\bk)&=\left((-1)^{r-i}\binom{k-1}{r-i}-(-1)^{i-1}\binom{k-1}{i-1}+(2^k-1)(\delta_{i,1}-\delta_{i,r})\right)\zeta(k).
\end{align*}
\end{Thm}

\begin{proof}
Set $x=\frac 12$ in Theorem \ref{thm:sym_i-admissible} and reduce $\mathrm{mod}\,\pi^2$. By Theorem \ref{thm:sym_i-adm_hyp} (i), for $f\in\{\xi,\lambda,\chi\}$,
\[
\Psi_{\calRS,f}\left(u,v\bigg|\frac 12\right)\equiv 1\pmod{\pi^2}.
\]
Thus, for $f\in\{\xi,\lambda,\chi\}$, putting $\Psi_{\calS,f}(u,v,w)\coloneqq \Psi_{\calRS,f}\left(u,v,w\bigg|\frac 12\right)\bmod{\pi^2}$ gives
\begin{align*}
\Psi_{\calS,\xi}(u,v,w)&=\frac 1{v-u}\left(\psi(u-w)+\psi\left(\frac 12+u-v\right)-\psi\left(\frac 12\right)-\psi(v-w)\right)\\
&\qquad+\frac 1{w-u}\left(\psi\left(\frac 12\right)-\psi(1+u-v)-\psi\left(\frac 12+u-w\right)+\psi(v-w)\right)\\
\Psi_{\calS,\lambda}(u,v,w)&=\frac 1{v-u}\left(\psi(u-w)+\psi\left(\frac 12-w\right)-\psi\left(\frac 12+u-v-w\right)-\psi(v-w)\right)\\
&\qquad+\frac 1{w-u}\left(-\psi(1+u-v)-\psi\left(\frac 12+v\right)+\psi\left(\frac 12+u-v-w\right)+\psi(v-w)\right)\\
\Psi_{\calS,\chi}(u,v,w)&=\frac 1{v-u}\left(\psi(u-w)+\psi\left(\frac 12+v\right)-\psi\left(\frac 12+u\right)-\psi(v-w)\right)\\
&\qquad+\frac 1{w-u}\left(-\psi(1+u-v)-\psi\left(\frac 12-w\right)+\psi\left(\frac 12+u\right)+\psi(v-w)\right).
\end{align*}
Now
\begin{align*}
\psi(1+z)-\psi(1)&\equiv -\sum_{2\leq k}\zeta(k)z^{k-1}\pmod {\pi^2}\\
\psi\left(\frac 12+z\right)-\psi\left(\frac 12\right)&\equiv -\sum_{2\leq k}(2^k-1)\zeta(k)z^{k-1}\pmod {\pi^2}.
\end{align*}
Comparing the coefficients of $u^{k-r-1}v^{i-1}w^{r-i}$ using these expansions proves the identities.
\end{proof}
For an index $\bk$, put $\zeta^t_{\calRS}(\bk)\coloneqq \zeta_{\calRS}(S^t(\bk))$. We conjecture the following restricted sum formula.
\begin{Conj}\label{conj:interpolated_restricted_sum}
Let $f\in\{\zeta,\xi,\lambda,\chi\}$ and let $t$ be an indeterminate. Then, for positive integers $k>r\geq 1$,
\begin{align*}
\sum_{(k_1,\dots,k_r)\in I(k,r)}f^t(2k_1-1,1,\dots,2k_{r-1}-1,1,2k_r)&\in \QQ[t]\pi^{2k}\\
\Re\sum_{(k_1,\dots,k_r)\in I(k,r)}f^t_{\calRS}(2k_1-1,1,\dots,2k_{r-1}-1,1,2k_r)&\in \QQ[t]\pi^{2k}.
\end{align*}

\end{Conj}

\begin{Conj}\label{conj:two-one_evaluation}
Let $f\in\{\zeta^{\sh},\xi^{\sh},\lambda^{\sh},\chi^{\sh},\Re\,\zeta_{\calRS},\xi_{\calRS},\lambda_{\calRS},\chi_{\calRS}\}$.
\begin{enumerate}[(i)]
\item For nonnegative integers $n,m$ and a positive integer $r$,
\begin{align*}
\sum_{\substack{0\leq a_1,\dots,a_r,b_1,\dots,b_r\\a_1+\cdots+a_r=n\\b_1+\cdots+b_r=m}}f(\{2\}^{a_1},1,\{2\}^{b_1},1,\{2\}^{a_2},1,\{2\}^{b_2},\dots,1,\{2\}^{a_r},1,\{2\}^{b_r})&\in\calR_{2n+2m+2r-1}\\
\sum_{\substack{0\leq a_1,\dots,a_{r+1},b_1,\dots,b_r\\a_1+\cdots+a_{r+1}=n\\b_1+\cdots+b_r=m}}f(\{2\}^{a_1},1,\{2\}^{b_1},1,\{2\}^{a_2},\dots,1,\{2\}^{b_r},1,\{2\}^{a_{r+1}})&\in\calR_{2n+2m+2r}.
\end{align*}

\item For nonnegative integers $n,m$ and a positive integer $r$,
\begin{align*}
\sum_{\substack{0\leq a_1,\dots,a_r,b_1,\dots,b_r\\a_1+\cdots+a_r=n\\b_1+\cdots+b_r=m}}\zeta_{\od}(\{2\}^{a_1},3,\{2\}^{b_1},3,\{2\}^{a_2},3,\{2\}^{b_2},\dots,3,\{2\}^{a_r},3,\{2\}^{b_r})&\in\calR_{2n+2m+6r-3}\\
\sum_{\substack{0\leq a_1,\dots,a_{r+1},b_1,\dots,b_r\\a_1+\cdots+a_{r+1}=n\\b_1+\cdots+b_r=m}}\zeta_{\od}(\{2\}^{a_1},3,\{2\}^{b_1},3,\dots,\{2\}^{a_r},3,\{2\}^{b_r},3,\{2\}^{a_{r+1}})&\in\calR_{2n+2m+6r}.
\end{align*}

\item For positive integers $k\geq r$,
\begin{align*}
\sum_{(k_1,\dots,k_r)\in I(k,r)}f(1,2k_1+1,\dots,1,2k_r+1)&\in\calR_{2k+2r}\\
\sum_{(k_1,\dots,k_r)\in I(k,r)}f(2k_1+1,1,2k_2+1,\dots,1,2k_r+1)&\in\calR_{2k+2r-1}.
\end{align*}

\end{enumerate}
\end{Conj}

The case $f=\zeta^{\sh}, r=1$ of the first equality in (i) follows from Zagier's formula \cite{za2}. The case $r=1$ of the first conjectural inclusion in (ii) follows from Murakami's explicit formula \cite[Theorem 3]{murak} for $\zeta_{\od}(\{2\}^n,3,\{2\}^m)$. The case $r=1,n=0$ of the second follows from the explicit formula of Charlton--Hoffman \cite[Theorem 3.1]{ch} for $\zeta_{\od}(3,\{2\}^m,3)$ in terms of Riemann zeta values.

For a nonnegative integer $k$, set
\[
\calR_{\calS,k}\coloneqq \mathrm{span}_\QQ\{\zeta(k_1)\cdots \zeta(k_r)\bmod \pi^2;r\geq 0,k_1,\dots,k_r\geq 2,k_1+\cdots+k_r=k\}.
\]
The following result was established in joint work of the author and Ono.
\begin{Thm}[Maesaka--Ono {\cite[Theorem 1.3, $\mathcal{F}=\calS$]{mao}}]
For positive integers $k,r$ and integers $1\leq i\leq r$,
\[
\sum_{\substack{1\leq k_1,\dots,k_r\\k_1,\dots,k_{i-1},k_{i+1},\dots,k_r:\mathrm{odd}\\k_i:\mathrm{even}\\k_1+\cdots+k_r=k}}\zeta_{\calS}(k_1,\dots,k_r)\in\calR_{\calS,k}.
\]

\end{Thm}
We conjecture the following analogue.
\begin{Conj}
Let $f\in\{\xi,\lambda,\chi\}$. For positive integers $k,r$ and integers $1\leq i\leq r$,
\[
\sum_{\substack{1\leq k_1,\dots,k_r\\k_1,\dots,k_{i-1},k_{i+1},\dots,k_r:\mathrm{odd}\\k_i:\mathrm{even}\\k_1+\cdots+k_r=k}}f_{\calS}(k_1,\dots,k_r)\in\calR_{\calS,k}.
\]

\end{Conj}
\subsection{Iterated beta integral representations}\label{subsec:special_integrals}

We write $A\coloneqq A_{\frac 12},B\coloneqq B_{\frac 12},C\coloneqq C_{\frac 12}$ for the specializations of the differential forms of Section \ref{sec:iterated_beta}. Specializing the iterated beta integral representations in that section gives the following theorem. For noncommuting factors, the product $\prod$ is taken in increasing order of the index. Thus
\[
\prod_{i=1}^rw_i=w_1\cdots w_r.
\]

\begin{Thm}\label{thm:special_integrals}

The following statements hold.
\begin{enumerate}[(i)]
\item Write the index $\bk$, with $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$, as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Then
\begin{align*}
\chi^+(\bk)&=\frac 1{\pi}I_{\dch}\left(B\left(\prod_{j=1}^s(-X)^{a_j-1}BX^{b_j-1}B\right)(-X)^{a_{s+1}-1}\right)\\
\lambda_{\od}^{+,\star}(\bk)&=\frac 1{\pi}I_{\dch}\left(B\left(\prod_{j=1}^sX^{a_j-1}CX^{b_j-1}C\right)X^{a_{s+1}-1}\right)\\
\lambda_{\alt}(\bk)&=\frac{(-1)^{\dep(\bk)}}{\pi^2}I_{\dch}\left(AZ^{a_{s+1}-1}\left(\prod_{j=1}^{s}CZ^{b_{s+1-j}-1}CZ^{a_{s+1-j}-1}\right)C\right)\\
\zeta_{\calRS}(\bk)&=\frac 1{2\pi^2}I_{\beta}\left(B\left(\prod_{j=1}^sY^{a_j-1}BX^{b_j-1}B\right)Y^{a_{s+1}-1}B\right)\\
\chi_{\calRS}(\bk)&=\frac 1{2\pi^2}I_{\beta}\left(B\left(\prod_{j=1}^s(-X)^{a_j-1}BX^{b_j-1}B\right)(-X)^{a_{s+1}-1}B\right)\\
\lambda_{\od,\calRS}^{\star}(\bk)&=\frac 1{2\pi^2}I_{\beta}\left(B\left(\prod_{j=1}^sX^{a_j-1}CX^{b_j-1}C\right)X^{a_{s+1}-1}B\right).
\end{align*}
For $E\in\{X,Z\}$, define
\begin{align*}
U_E&\coloneqq \begin{cases}
C-X,&a_1=1\\
(E-C)E^{a_1-2}C,&a_1\geq 2
\end{cases}\\
V_E&\coloneqq \begin{cases}
C+X,&a_{s+1}=1\\
CE^{a_{s+1}-2}(E+C),&a_{s+1}\geq 2
\end{cases}.
\end{align*}
With this notation, for $s\geq 1$,
\begin{align*}
\lambda^{+,\star}(\bk)&=I_{\dch}\left(U_XX^{b_1-1}\left(\prod_{j=2}^sCX^{a_j-1}CX^{b_j-1}\right)CX^{a_{s+1}-1}\right)\\
\chi_{\alt}^{\star}(\bk)&=\frac 1{2\pi}I_{\beta}\left(U_XX^{b_1-1}\left(\prod_{j=2}^sCX^{a_j-1}CX^{b_j-1}\right)CX^{a_{s+1}-1}B\right)\\
\zeta_{\calRS}^{\star}(\bk)&=\frac 12I_{\beta}\left(U_ZX^{b_1-1}\left(\prod_{j=2}^sCZ^{a_j-1}CX^{b_j-1}\right)V_Z\right)\\
\lambda_{\calRS}^{\star}(\bk)&=\frac 1{2}I_{\beta}\left(U_XX^{b_1-1}\left(\prod_{j=2}^sCX^{a_j-1}CX^{b_j-1}\right)V_X\right).
\end{align*}
For $r\geq 1$, we also have
\begin{align*}
\lambda^{+,\star}(\{1\}^r)&=I_{\dch}\left((X-C)X^{r-1}\right),\qquad r\geq 1\\
\chi_{\alt}^{\star}(\{1\}^r)&=\frac 1{2\pi}I_{\beta}((X-C)X^{r-1}B),\qquad r\geq 1\\
\zeta_{\calRS}^{\star}(\{1\}^r)&=\frac 12I_{\beta}\left((Z-C)Z^{r-2}(Z+C)\right),\qquad r\geq 2\\
\lambda_{\calRS}^{\star}(\{1\}^r)&=\frac 1{2}I_{\beta}\left((X-C)X^{r-2}(X+C)\right),\qquad r\geq 2.
\end{align*}

\item Write the admissible index $\bk$, with $a_1,\dots,a_{s},b_1,\dots,b_s\geq 1$, as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1).
\]
With $U_Z$ as in (i), we have
\begin{align*}
\zeta(\bk)&=\frac 1{\pi}I_{\dch}\left(B\prod_{j=1}^sY^{a_j-1}BX^{b_j-1}B\right)\\
\zeta_{\od}(\bk)&=I_{\dch}\left(\prod_{j=1}^sY^{a_j-1}BX^{b_j-1}B\right)\\
\zeta^{\star}(\bk)&=I_{\dch}\left(U_ZX^{b_1-1}C\prod_{j=2}^sZ^{a_j-1}CX^{b_j-1}C\right)\\
\zeta_{\od}^{\star}(\bk)&=\frac 1{\pi}I_{\dch}\left(BZ^{a_1-1}CX^{b_1-1}\left(\prod_{j=2}^sCZ^{a_j-1}CX^{b_j-1}\right)C\right)\\
\chi(\bk)&=\frac 1{2\pi}I_{\beta}\left(B\prod_{j=1}^s(-X)^{a_j-1}BX^{b_j-1}B\right)\\
\lambda^{\star}(\bk)&=I_{\dch}\left((U_Z-\delta_{a_1,1}Y)Z^{b_1-1}C\prod_{j=2}^sZ^{a_j-1}CZ^{b_j-1}C\right).
\end{align*}

\item For an index $\bk$ whose first entry is at least $2$, write, with $a_1,\dots,a_s,b_1,\dots,b_s\geq 1$,
\[
\bk=(b_1+1,\{1\}^{a_1-1},\dots,b_s+1,\{1\}^{a_s-1}).
\]
Then
\[
\chi_{\od}^+(\bk)=I_{\dch}\left(\prod_{j=1}^sBX^{b_j-1}B(-X)^{a_j-1}\right).
\]

\end{enumerate}
\end{Thm}

The first integral representation in (ii) is essentially due to Akhilesh \cite{a}, who used it to prove Zagier's formula \cite{za2}.

\subsection{Properties of regularization}\label{subsec:special_regularization}

For $f\in\{\xi,\lambda,\chi\}$ and an index $\bk$, set
\begin{align*}
\widehat{f}^{\sh}_{-1}(\bk)&\coloneqq \widehat{f}^{\sh}_{-1}\left(\bk\bigg|\frac 12\right),\quad\lambda^{\flat}_{\calRS}(\bk)\coloneqq \lambda^{\flat}_{\calRS}\left(\bk\bigg|\frac 12\right).
\end{align*}
We have the following shuffle antipode-type relation.

\begin{Prop}\label{prop:sh_antipode}
Let $n\geq 1$. For $u_1,\dots,u_n\in\{X,Y\}, u_1=u_n=X$,
\begin{align*}
\sum_{i=0}^n(-1)^i\xi^{\sh}(u_i\cdots u_1)\xi^{\sh}(u_{i+1}\cdots u_n)&\equiv 0\pmod{\pi^2}\\
\sum_{i=0}^n(-1)^i\lambda^{\sh}(u_i\cdots u_1)\lambda^{\sh}(u_{i+1}\cdots u_n)&=0.
\end{align*}

\end{Prop}

\begin{proof}
First let $\bk=(k_1,\dots,k_r)$ be a nonempty index admissible at both ends, and write
\[
u_1\cdots u_n=X^{k_1-1}YX^{k_2-1}\cdots YX^{k_r-1}.
\]
Then, for $f\in\{\xi,\lambda\}$,
\begin{align*}
\widehat{f}^{\sh}_{-1}(\bk)&=\sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}\sum_{\substack{0\leq a,b\\a+b=k_i-1}}(-1)^af_a^{\sh}(k_{i-1},\dots,k_1)f_b^{\sh}(k_{i+1},\dots,k_r)\\
&=\sum_{i=0}^n(-1)^if^{\sh}(u_i\cdots u_1)f^{\sh}(u_{i+1}\cdots u_n).
\end{align*}
To prove the first formula, substitute $x=\frac 12$ in Proposition \ref{prop:lamrs_flat} and compare imaginary parts. Since $\lambda_{\calRS}$ is real, this gives
\begin{align*}
\widehat{\xi}_{-1}^{\sh}(\bk)&=(-1)^{\wt(\bk)}\pi\Im\left(\lambda_{\calRS}^{\flat}(({}_{\down}\bk_{\down})^{\vee})-(-1)^{\wt(\bk)-\dep(\bk)}\lambda_{\calRS}^{\flat}(({}_{\down}(\bk^\star)_{\down})^{\vee})\right).
\end{align*}
By the definition of $\lambda_{\calRS}^{\flat}$ and Theorem \ref{thm:generate} (ii), for every index $\bl$,
\[
\Im(\lambda_{\calRS}^{\flat}(\bl))\in\pi\calZ_{\wt(\bl)-1}.
\]
This proves the first formula. The second follows by setting $x=\frac 12$ in the second formula of Corollary \ref{cor:bouillot}.
\end{proof}

In the preceding proof, we took imaginary parts after substituting $x=\frac 12$ in Proposition \ref{prop:lamrs_flat}. Taking real parts instead gives, for an index $\bk$ admissible at both ends,
\[
\lambda_{\calRS}(({}_{\down}\bk_{\down})^{\vee})=\frac 12(\Re\,\lambda^{\flat}_{\calRS}(({}_{\down}\bk_{\down})^{\vee})-(-1)^{\wt(\bk)-\dep(\bk)}\Re\,\lambda^{\flat}_{\calRS}(({}_{\down}(\bk^\star)_{\down})^{\vee})).
\]
The identity
\[
\phi(({}_{\down}\bk_{\down})^{\vee})=(-1)^{\wt(\bk)-\dep(\bk)-1}({}_{\down}(\bk^\star)_{\down})^{\vee}
\]
allows us to rewrite this as follows.
\begin{Prop}\label{prop:special_lamrs_flat}
For an index $\bk$,
\[
\lambda_{\calRS}(\bk)=\frac 12\Re\,\lambda_{\calRS}^{\flat}((1+\phi)(\bk)).
\]

\end{Prop}

For Proposition \ref{prop:sh_antipode}, we conjecture the following extension to arbitrary words.
\begin{Conj}
Let $f\in\{\xi,\lambda,\chi\}$. For a positive integer $n$ and $u_1,\dots,u_n\in\{X,Y\}$,
\begin{align*}
\sum_{i=0}^n(-1)^if^{\sh}(u_i\cdots u_1)f^{\sh}(u_{i+1}\cdots u_n)&\equiv 0\pmod{\pi^2}.
\end{align*}
In particular, when $u_1=u_n=X$,
\begin{align*}
\sum_{i=0}^n(-1)^i\chi^{\sh}(u_i\cdots u_1)\chi^{\sh}(u_{i+1}\cdots u_n)&\equiv 0\pmod{\pi^4}.
\end{align*}

\end{Conj}

The following is an analogue of the expression for a symmetric multiple zeta value at an index $\bk=(k_1,\dots,k_r)$ in terms of shuffle-regularized multiple zeta values,
\[
\zeta_{\calS}(\bk)=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\zeta^{\sh}(k_1,\dots,k_i)\zeta^{\sh}(k_r,\dots,k_{i+1}).
\]
For this expression, see Kaneko \cite[\S 9]{kan}.
\begin{Prop}
For an index $\bk=(k_1,\dots,k_r)$,
\begin{align*}
\xi_{\calS}(\bk)&=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\xi^{\sh}(k_1,\dots,k_i)\xi^{\sh}(k_r,\dots,k_{i+1})\\
\lambda_{\calS}(\bk)&=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\lambda^{\sh}(k_1,\dots,k_i)\lambda^{\sh}(k_r,\dots,k_{i+1}).
\end{align*}

\end{Prop}

\begin{proof}
We first prove the first equality. For an arbitrary index $\bk$, write $\xi(\bk)\coloneqq \xi\left(\bk\big|\frac 12\right)$. Then, for an index $\bk=(k_1,\dots,k_r)$, the definition gives
\[
\xi_{\calS}(\bk)=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\xi(k_1,\dots,k_i)\xi(k_r,\dots,k_{i+1}).
\]
For an admissible index $\bl$, we have the formal power series identity in $t$
\[
\sum_{0\leq n}\xi(\bl,\{1\}^n)t^n=\left(\sum_{0\leq n}\xi^{\sh}(\bl,\{1\}^n)t^n\right)\sum_{0\leq n}\xi(\{1\}^n)t^n=\frac{e^{-2\gamma t}\Gamma\left(\frac 12-t\right)}{\sqrt{\pi}\Gamma(1+t)}\sum_{0\leq n}\xi^{\sh}(\bl,\{1\}^n)t^n,
\]
where $\gamma$ is Euler's constant. For a second admissible index $\bh$, make the substitutions $\bl\mapsto \bh, t\mapsto -t$ and multiply the two identities to obtain
\[
\left(\sum_{0\leq n}\xi(\bl,\{1\}^n)t^n\right)\sum_{0\leq n}\xi(\bh,\{1\}^n)(-t)^n=\left(\sum_{0\leq n}\xi^{\sh}(\bl,\{1\}^n)t^n\right)\left(\sum_{0\leq n}\xi^{\sh}(\bh,\{1\}^n)(-t)^n\right)\frac{\tan\pi t}{\pi t}.
\]
Since
\[
\frac{\tan\pi t}{\pi t}\equiv 1\pmod{\pi^2}
\]
and Theorem \ref{thm:generate} below shows that $\xi^{\sh}$ is expressible in terms of multiple zeta values, comparison of the coefficients of $t^n$ gives
\[
\sum_{j=0}^n(-1)^{n-j}\xi(\bl,\{1\}^j)\xi(\bh,\{1\}^{n-j})=\sum_{j=0}^n(-1)^{n-j}\xi^{\sh}(\bl,\{1\}^j)\xi^{\sh}(\bh,\{1\}^{n-j})\pmod{\pi^2}.
\]
Applying this to each run of $1$'s in $\xi_\calS$ gives the desired equality. For the second equality, the definition gives, for an index $\bk=(k_1,\dots,k_r)$,
\[
\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\lambda^{\sh}(k_1,\dots,k_i)\lambda^{\sh}(k_r,\dots,k_{i+1})\equiv \Re\,\lambda_{\calRS}^\flat(\bk)\pmod{\pi^2}.
\]
Denote the right-hand side, regarded as an element of $\calZ_{\calS}$, by $\lambda_{\calS}^{\flat}(\bk)$. By Proposition \ref{prop:special_lamrs_flat}, for an index $\bk$,
\[
\lambda_{\calS}(\bk)=\frac 12\lambda_{\calS}^\flat((1+\phi)(\bk)).
\]
On the other hand, Theorem \ref{thm:second_sym_block_transform} below gives
\[
\lambda_{\calRS,2}^{\flat}(\widehat{\varrho}(\bk))=-2^{\wt(\bk)+1}\pi i\overline{\zeta_{\calRS}(\bk)}.
\]
Taking real parts yields
\[
\Re\,\lambda_{\calRS,2}^{\flat}(\widehat{\varrho}(\bk))=-2^{\wt(\bk)+1}\pi \Im\,\zeta_{\calRS}(\bk)\equiv 0\pmod{\pi^2},
\]
where the last congruence follows from $\Im\,\zeta_{\calRS}(\bk)\in\pi\calZ_{\wt(\bk)-1}$. By definition, for an index $\bl$,
\begin{align*}
\Re\,\lambda_{\calRS,2}^{\flat}(\bl)\equiv \lambda_{\calS}^\flat(\bl)\pmod{\pi^2}.
\end{align*}
Since $\widehat{\varrho}(\QQ\oplus Y\mathfrak{H})=(1-\phi)(Y\mathfrak{H})$, it follows that for every index $\bk$,
\[
\lambda_{\calS}^\flat(\bk)=\lambda_{\calS}^\flat(\phi(\bk)).
\]
Combining this with the preceding equality gives
\[
\lambda_{\calS}(\bk)=\lambda_{\calS}^\flat(\bk),
\]
as required.
\end{proof}

For $\chi$ we conjecture the following.

\begin{Conj}
For an index $\bk=(k_1,\dots,k_r)$,
\begin{align*}
\chi_{\calS}(\bk)&=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\chi^{\sh}(k_1,\dots,k_i)\chi^{\sh}(k_r,\dots,k_{i+1}).
\end{align*}

\end{Conj}

\subsection{Alternating multiple zeta values}\label{subsec:alternating_mzv}
For a nonempty index $\bk=(k_1,\dots,k_r)$ and signs $\boldsymbol{\epsilon}\coloneqq (\epsilon_1,\dots,\epsilon_r)\in\{1,-1\}^r$ satisfying $(k_r,\epsilon_r)\neq (1,1)$, define the alternating multiple zeta value by
\[
\zeta(\bk;\bep)\coloneqq \lim_{N\to\infty}\sum_{0<n_1<\cdots<n_r<N}\prod_{i=1}^r\frac{\epsilon_i^{n_i}}{n_i^{k_i}}.
\]
For the empty index, put $\zeta(\varnothing;\varnothing)\coloneqq1$. Let $\overline{\ZZ}_{\geq 1}\coloneqq \{\overline{k};k\in\ZZ_{\geq 1}\}$ be the set obtained by placing a formal bar over each element of $\ZZ_{\geq 1}$. Set $\DD\coloneqq \ZZ_{\geq 1}\sqcup\overline{\ZZ}_{\geq 1}$. A signed index is a finite sequence of elements of $\DD$. For $k\in\ZZ_{\geq 1}$, put
\[
|k|\coloneqq|\overline{k}|\coloneqq k,\quad \sgn(k)\coloneqq 1,\quad \sgn(\overline{k})\coloneqq -1.
\]
A signed index is admissible if it is empty or its last entry differs from $1$. The weight and depth of a signed index $\bk=(k_1,\dots,k_r)$ are, respectively,
\[
\wt(\bk)\coloneqq |k_1|+\cdots+|k_r|,\quad \dep(\bk)\coloneqq r.
\]
For a nonempty admissible signed index $\bk=(k_1,\dots,k_r)$, define
\[
\zeta(\bk)\coloneqq \zeta(|k_1|,\dots,|k_r|;\sgn(k_1),\dots,\sgn(k_r))
\]
and put $\zeta(\varnothing)\coloneqq1$ for the empty index. For a positive integer $k$, write the set of admissible signed indices of weight $k$ as
\[
I_0^{(2)}(k)\coloneqq \{(k_1,\dots,k_r);k_1,\dots,k_r\in\DD, |k_1|+\cdots+|k_r|=k, (|k_r|,\sgn(k_r))\neq (1,1)\}
\]
and for $k=0$ put $I_0^{(2)}(0)\coloneqq\{\varnothing\}$. Denote the space spanned by all alternating multiple zeta values of weight $k$ by
\begin{align*}
\calZ_k^{(2)}\coloneqq \mathrm{span}_\QQ\{\zeta(\bk);\bk\in I_0^{(2)}(k)\}
\end{align*}
and form the formal direct sum
\begin{align*}
\calZ^{(2)}\coloneqq \bigoplus_{0\leq k}\calZ_k^{(2)}.
\end{align*}
For $\epsilon\in\{1,-1\}$, define the differential form
\[
Y_{\epsilon}\coloneqq \begin{cases}
Y,&\epsilon=1\\
\overline{Y},&\epsilon=-1
\end{cases}.
\]
Alternating multiple zeta values have the following iterated integral representation.
\[
\zeta(k_1,\dots,k_r;\epsilon_1,\dots,\epsilon_r)=I_{\dch}(Y_{\epsilon_1\cdots \epsilon_r}X^{k_1-1}\cdots Y_{\epsilon_{r-1}\epsilon_r}X^{k_{r-1}-1}Y_{\epsilon_r}X^{k_r-1}),\qquad (k_r,\epsilon_r)\neq (1,1).
\]
For a positive integer $k$, identify the symbols $y_{k,1},y_{k,-1}$ with $k,\overline{k}$, respectively, and let
\[
\mathfrak{Y}\coloneqq \QQ\langle y_{k,\epsilon};\epsilon\in\{-1,1\},\quad k\geq 1\rangle
\]
be the free noncommutative $\QQ$-algebra on the generators $y_{k,\epsilon}$. We identify it with the $\QQ$-vector space freely generated by signed indices. Assigning degree $k$ to $y_{k,\epsilon}$ makes $\mathfrak{Y}$ a graded $\QQ$-algebra, with degree-$k$ part denoted by $\mathfrak{Y}_k$. Define the harmonic product $*:\mathfrak{Y}\times\mathfrak{Y}\to \mathfrak{Y}$ recursively by
\begin{align*}
w*1_{\mathfrak{Y}}&=1_{\mathfrak{Y}}*w=w\\
wy_{k,\epsilon}*vy_{l,\eta}&=(wy_{k,\epsilon}*v)y_{l,\eta}+(w*vy_{l,\eta})y_{k,\epsilon}+(w*v)y_{k+l,\epsilon\eta},\qquad w,v\in\mathfrak{Y}.
\end{align*}
This is the quasi-shuffle product defined by $y_{k,\epsilon}\circ y_{l,\eta}\coloneqq y_{k+l,\epsilon\eta}$. For the general theory, see Hoffman \cite{ho2} and Hoffman--Ihara \cite{hi}. For a positive integer $N$ and $y_{k_1,\epsilon_1}\cdots y_{k_r,\epsilon_r}\in \mathfrak{Y}$, define the alternating multiple harmonic sum by
\[
\zeta_N(y_{k_1,\epsilon_1}\cdots y_{k_r,\epsilon_r};t)\coloneqq \sum_{0<n_1<\cdots<n_r<N}\prod_{i=1}^r\frac{\epsilon_i^{n_i}}{(n_i+t)^{k_i}}
\]
and set $\zeta_N(1_{\mathfrak{Y}};t)\coloneqq 1$. The identity
\[
\frac{\epsilon^n}{(n+t)^k}\cdot \frac{\eta^n}{(n+t)^l}=\frac{(\epsilon\eta)^n}{(n+t)^{k+l}}
\]
corresponds to $y_{k,\epsilon}\circ y_{l,\eta}\coloneqq y_{k+l,\epsilon\eta}$ on words. Thus the theory of quasi-shuffle products gives the harmonic relation, for $w,v\in\mathfrak{Y}$,
\[
\zeta_N(w;t)\zeta_N(v;t)=\zeta_N(w*v;t).
\]
There is a unique polynomial $P(T)$ over $\CC$ giving the following asymptotic expansion as $N\to\infty$.
\[
\zeta_N(y_{k_1,\epsilon_1}\cdots y_{k_r,\epsilon_r};t)=P(\ln N+\gamma)+O\left(\frac{\ln^rN}{N}\right).
\]
Define the harmonically regularized value by
\[
\zeta^*(y_{k_1,\epsilon_1}\cdots y_{k_r,\epsilon_r};t;T)\coloneqq P(T).
\]
In particular, for $w\in\mathfrak{Y}$, set
\[
\zeta(w;t)\coloneqq \zeta^*(w;t;0),\quad \zeta^*(w;T)\coloneqq \zeta^*(w;0;T),\quad \zeta(w)\coloneqq \zeta(w;0).
\]
Next define the linear map $S^t:\mathfrak{Y}\to \mathfrak{Y}[t]$ recursively by
\begin{align*}
S^t(1_{\mathfrak{Y}})&\coloneqq 1_{\mathfrak{Y}}\\
S^t(wy_{k,\epsilon})&\coloneqq S^t(w)y_{k,\epsilon}+tS^t(w)\circ y_{k,\epsilon},\qquad w\in\mathfrak{Y},
\end{align*}
where
\[
y_{k_1,\epsilon_1}\cdots y_{k_r,\epsilon_r}\circ y_{k,\epsilon}\coloneqq \begin{cases}y_{k_1,\epsilon_1}\cdots y_{k_{r-1},\epsilon_{r-1}}(y_{k_r,\epsilon_r}\circ y_{k,\epsilon}),& r\geq 1\\
0,&r=0
\end{cases}.
\]
For $w\in\mathfrak{Y}$, define the interpolated alternating multiple zeta value by
\[
\zeta^t(w;u)\coloneqq \zeta(S^t(w);u),\quad \zeta^t(w)\coloneqq \zeta^t(w;0).
\]
Identifying words with signed indices also defines these values for signed indices. For $y_{k_1,\epsilon_1}\cdots y_{k_r,\epsilon_r}\in\mathfrak{Y}$, we use the notation
\[
\zeta(k_1,\dots,k_r;\epsilon_1,\dots,\epsilon_r)=\zeta(y_{k_1,\epsilon_1}\cdots y_{k_r,\epsilon_r}).
\]
Hoffman \cite{ho5} studied interpolated alternating multiple zeta values at admissible signed indices. In particular, for $t=\frac 12$ and a signed index $\bk$, set
\begin{align*}
\zeta^{\sharp}(\bk;u)&\coloneqq 2^{\dep(\bk)}\zeta^{\frac 12}(\bk;u),\quad \zeta^{\sharp}(\bk)\coloneqq \zeta^{\sharp}(\bk;0).
\end{align*}
Zhao \cite{z} studied these alternating multiple zeta values at the interpolation parameter $t=\frac 12$. The notation $\zeta^{\sharp}$ is due to Glanois \cite{gl}. Next define the $t$-harmonic product for $w,v\in\mathfrak{Y}$ by
\[
w*_t v\coloneqq S^{-t}(S^{t}(w)*S^{t}(v)).
\]
For $w,v\in\mathfrak{Y}$, this agrees with the recursion
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
w*_t 1&=1*_t w=w\\
wy_{k,\epsilon}*_tv y_{l,\eta}&=(w*_tv y_{l,\eta})y_{k,\epsilon}+(wy_{k,\epsilon}*_tv)y_{l,\eta}+(1-2t)(w*_tv)(y_{k,\epsilon}\circ y_{l,\eta})-t(1-t)(w*_tv)\circ y_{k,\epsilon}\circ y_{l,\eta},
\end{align*}
\endgroup
as shown by Hoffman \cite[Theorem 3]{ho5}. For words $w\in\mathfrak{Y}$, define the linear maps $2^{\dep},2^{-\dep}$, respectively, by
\[
2^{\dep}(w)\coloneqq 2^{\dep(w)}w,\quad 2^{-\dep}(w)\coloneqq 2^{-\dep(w)}w
\]
and define the block shuffle product by
\[
w\bsh v\coloneqq 2^{-\dep}(2^{\dep}w*_{\frac 12} 2^{\dep}v).
\]
This agrees with the block shuffle product defined on indices. In particular, for signed indices $\bk,\bl$,
\[
\zeta^{\sharp}(\bk\bsh \bl)=\zeta^{\sharp}(\bk)\zeta^{\sharp}(\bl).
\]
The following restates the result of Xu--Yan--Zhao relating mixed multiple zeta values to alternating multiple zeta values.
\begin{Thm}[Xu--Yan--Zhao {\cite[\S 3, (3.3)--(3.4)]{xyz}}]\label{thm:xyz}
For an index $\bk=(k_1,\dots,k_r)$ and $\eta_1,\dots,\eta_r\in\{0,\frac 12\}$,
\begin{align*}
\zeta(z_{k_1,\eta_1}\cdots z_{k_r,\eta_r})=2^{\wt(\bk)-r}\sum_{\epsilon_1,\dots,\epsilon_r\in\{-1,1\}}\epsilon_1^{2\eta_1}\cdots \epsilon_r^{2\eta_r}\zeta^*(y_{k_1,\epsilon_1}\cdots y_{k_r,\epsilon_r};\ln 2).
\end{align*}

\end{Thm}

Consequently all the specializations at $x=\frac 12$ defined at the start of this section belong to $\calZ^{(2)}[\pi i]$. For such $\eta_1,\dots,\eta_r\in\{0,\frac 12\}$, the values
\[
\zeta(z_{k_1,\eta_1}\cdots z_{k_r,\eta_r})
\]
were introduced by Xu--Zhao \cite{xz1} and are called normalized multiple mixed values. In the notation of Section \ref{subsec:algebraic}, take $\ZZ_{\mathcal{X}}$ to be $\ZZ_{0,\frac 12}$ and define $S^t_{\eta}:\mathfrak{X}\to \mathfrak{X}[t],\quad \eta\in\{0,\frac 12\}$ recursively by
\begin{align*}
S^t_{\eta}(1_{\mathfrak{X}})&\coloneqq 1_{\mathfrak{X}}\\
S^t_{\eta}(wz_{k,x})&\coloneqq S_{\eta}^t(w)z_{k,x}+\delta_{\eta,x}tS_\eta^t(w)\circ z_{k,x},\qquad w\in\mathfrak{X}
\end{align*}
and put $S^t\coloneqq S^t_0\circ S^t_\frac 12$. For $w=z_{k_1,\eta_1}\cdots z_{k_r,\eta_r}\in\mathfrak{X}$, we also use the notation
\[
\zeta^t(w)\coloneqq \zeta(S^t(w)),\quad \zeta^{\sharp}(w)\coloneqq 2^r\zeta^{\frac 12}(w).
\]
The argument of Yamamoto \cite{y} likewise gives $S^a_{\eta}\circ S^b_{\eta}=S^{a+b}_{\eta}$.

\subsection{Two-one formula}\label{subsec:two-one}

Let $(-1)^{\wt-\dep}_{\frac 12}:\mathfrak{X}\to \mathfrak{X}$ be the homomorphism determined by
\[
(-1)^{\wt-\dep}_{\frac 12}(z_{k,\eta})\coloneqq \begin{cases}
z_{k,\eta},&\eta=0\\
(-1)^{k-1}z_{k,\eta},&\eta=\frac 12
\end{cases}.
\]
Then $(-1)_{\frac 12}^{\wt-\dep}$ commutes with $S_0^t$, and
\[
(-1)_{\frac 12}^{\wt-\dep}\circ S^t_{\frac 12}=S^{-t}_{\frac 12}\circ (-1)^{\wt-\dep}_{\frac 12}.
\]
Hence, for an admissible index $\bk$,
\begin{align*}
\xi^t(\bk)&=\sum_{(l_1,\dots,l_s)\preceq \bk}t^{\dep(\bk)-s}\zeta((S_{\frac 12}\circ (-1)^{\wt-\dep}_{\frac 12})((z_{l_1}+z_{l_1,\frac 12})\cdots (z_{l_s}+z_{l_s,\frac 12})))\\
&=\zeta((S_{\frac 12}\circ (-1)^{\wt-\dep}_{\frac 12}\circ S^t)((z_{k_1}+z_{k_1,\frac 12})\cdots (z_{k_r}+z_{k_r,\frac 12})))\\
&=\zeta((S^t_0\circ S_{\frac 12}^{1-t}\circ(-1)^{\wt-\dep}_{\frac 12})((z_{k_1}+z_{k_1,\frac 12})\cdots (z_{k_r}+z_{k_r,\frac 12})))\\
&=\zeta((S^t_0\circ S_{\frac 12}^{1-t})((z_{k_1}+(-1)^{k_1-1}z_{k_1,\frac 12})\cdots (z_{k_r}+(-1)^{k_r-1}z_{k_r,\frac 12}))).
\end{align*}
In particular, taking $t=\frac 12$ and multiplying by $2^{\dep(\bk)}$ gives
\[
\xi^{\sharp}(\bk)=\zeta^{\sharp}((z_{k_1}+(-1)^{k_1-1}z_{k_1,\frac 12})\cdots (z_{k_r}+(-1)^{k_r-1}z_{k_r,\frac 12})).
\]
Applying Theorem \ref{thm:xyz} to the right-hand side gives
\[
\xi^{\sharp}(\bk)=2^{\wt(\bk)}\zeta^{\sharp}(k_1,\dots,k_r;(-1)^{k_1-1},\dots,(-1)^{k_r-1}).
\]
For an admissible index $\bk=(k_1,\dots,k_r)$, Zhao's two-one formula states that
\[
(-1)^{\wt(\bk)-\dep(\bk)}\zeta^{\sharp}(k_1,\dots,k_r;(-1)^{k_1-1},\dots,(-1)^{k_r-1})=\zeta^{\star}(\mu(\bk)).
\]
We may rewrite it as follows.
\begin{Thm}[Zhao \cite{z}]\label{thm:two-one_formula}
For an admissible index $\bk$,
\begin{align*}
(-1)^{\wt(\bk)-\dep(\bk)}2^{-\wt(\bk)}\xi^{\sharp}(\bk)=\zeta^{\star}(\mu(\bk)).
\end{align*}

\end{Thm}

Zhao's proof \cite{z} uses series transformations. Hirose--Sato \cite{hs2} gave a proof essentially using the third representation in Theorem \ref{thm:special_integrals} (ii). It yields the following proof of Theorem \ref{thm:star_block_shuffle}.
\begin{proof}[Proof of Theorem \ref{thm:star_block_shuffle}]
Since $\xi$ satisfies the harmonic relation, for admissible indices $\bk,\bl$ we have
\begin{align*}
\xi^{\sharp}(\bk\bsh \bl)=\xi^{\sharp}(\bk)\xi^{\sharp}(\bl).
\end{align*}
Applying Theorem \ref{thm:two-one_formula} to both sides proves the equality.
\end{proof}

We have the following analogue.

\begin{Thm}\label{thm:lam_two-one_formula}
For an admissible index $\bk$,
\begin{align*}
(-1)^{\wt(\bk)-\dep(\bk)}\zeta^{\sharp}(\bk)=\lambda^{\star}(\mu(\bk)).
\end{align*}

\end{Thm}

\begin{proof}
In the last representation in Theorem \ref{thm:special_integrals} (ii), the substitution $u=\frac{4t}{(1+t)^2}$ maps the interval $(0,1)$ onto itself. We have
\begin{align*}
C(u)&=X(t),\quad Z(u)=(2Y+X)(t).
\end{align*}
Write, with $a_1,\dots,a_s,b_1,\dots,b_s\geq 1$,
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1).
\]
Then these substitutions and the definition of $\mu^{-1}$ give
\begin{align*}
\lambda^{\star}(\bk)&=\begin{cases}
-I_{\dch}(2Y(2Y+X)^{b_1-1}X\prod_{j=2}^s(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}X),&a_1=1\\
I_{\dch}(2Y(2Y+X)^{a_1-2}X(2Y+X)^{b_1-1}X\prod_{j=2}^s(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}X),&a_1\geq 2
\end{cases}\\
&=(-1)^{\delta_{a_1,1}}\zeta^{\sharp}(\mu^{-1}(\bk)).
\end{align*}
Here
\[
(-1)^{\delta_{a_1,1}}=(-1)^{\wt(\mu^{-1}(\bk))-\dep(\mu^{-1}(\bk))}
\]
is verified directly, proving the equality.
\end{proof}
As in Theorem \ref{thm:star_block_shuffle} above, we obtain the following result.
\begin{Cor}
For admissible indices $\bk,\bl$,
\begin{align*}
\lambda^{\star}(\mu(\bk\bsh \bl))=\lambda^{\star}(\mu(\bk))\lambda^{\star}(\mu(\bl)).
\end{align*}

\end{Cor}

For an index $\bk$, use the following notation for the maps $2^{\dep},(-1)^{\wt-\dep}$.
\[
2^{\dep}(\bk)\coloneqq 2^{\dep(\bk)}\bk,\quad (-1)^{\wt-\dep}(\bk)\coloneqq (-1)^{\wt(\bk)-\dep(\bk)}\bk.
\]
Then, for an admissible index $\bk$, Theorem \ref{thm:two-one_formula} gives
\begin{align*}
\zeta(\bk)&=\zeta^{\star}(S^{-1}(\bk))\\
&=2^{-\wt(\bk)}\xi^{\sharp}(((-1)^{\wt-\dep}\circ \mu^{-1}\circ S^{-1})(\bk))\\
&=2^{-\wt(\bk)}\xi((2^{\dep}\circ S\circ (-1)^{\wt-\dep}\circ \mu^{-1}\circ S^{-1})(\bk))\\
&=2^{-\wt(\bk)}\xi(\rho(\bk)),
\end{align*}
where $\rho$ is defined on admissible indices by
\[
\rho\coloneqq 2^{\dep}\circ S\circ (-1)^{\wt-\dep}\circ \mu^{-1}\circ S^{-1}.
\]
We call $\rho$ the block transform. It is invertible by definition. We study its properties in detail in a later section. Combining this argument with its counterpart for Theorem \ref{thm:lam_two-one_formula} gives the following result.
\begin{Cor}\label{cor:block_transform}
For an admissible index $\bk$,
\begin{align*}
\zeta(\bk)&=2^{-\wt(\bk)}\xi(\rho(\bk)),\quad \lambda(\bk)=\zeta(\rho(\bk)).
\end{align*}

\end{Cor}
In particular, for every nonnegative integer $k$, we have $\calZ_k^{\xi}=\calZ_k^{\lambda}=\calZ_k$. For a nonempty index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\overline{\zeta}(\bk)&\coloneqq \zeta(k_1,\dots,k_{r-1},\overline{k_r})\\
\overline{\zeta}_{\od}(\bk)&\coloneqq \sum_{0\leq n_1<\cdots<n_r}\frac{(-1)^{n_r}}{\left(n_1+\frac 12\right)^{k_1}\cdots \left(n_r+\frac 12\right)^{k_r}}\\
\overline{\zeta}^{\sharp}(\bk)&\coloneqq 2^{\dep(\bk)}\overline{\zeta}(S^{\frac 12}(\bk)),\quad \overline{\zeta}^{\sharp}_{\od}(\bk)\coloneqq 2^{\dep(\bk)}\overline{\zeta}_{\od}(S^{\frac 12}(\bk))
\end{align*}
and set $\overline{\zeta}(\varnothing)\coloneqq\overline{\zeta}_{\od}(\varnothing)\coloneqq1$. The value $\overline{\zeta}_{\od}$ is essentially a special case of an alternating multiple $t$-value. Define the differential form $\overline{A}$ by
\[
\overline{A}(t)\coloneqq \frac{dt}{\sqrt{t}(1+t)}.
\]

Hereafter $\block^{-1}$ denotes the inverse of the restriction of $\block$ to the span of the indices $\bk=(k_1,\dots,k_r)$ for which $k_1\geq 2$ and $\wt(\bk)-\dep(\bk)$ is odd.
\begin{Thm}\label{thm:plus_two-one_formula}
For an index $\bk$,
\begin{align*}
\lambda^{+,\star}(\mu(\bk))&=(-1)^{\wt(\bk)-\dep(\bk)}\overline{\zeta}^{\sharp}(\bk)\\
\lambda^{+,\star}_{\od}(\bk)&=\frac{(-1)^{\dep(\bk)}}{\pi}\overline{\zeta}_{\od}^{\sharp}({}_{\down}\block^{-1}(\bk)).
\end{align*}

\end{Thm}

\begin{proof}
Write the index $\bk$, with $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$, as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Applying the substitution used in Theorem \ref{thm:lam_two-one_formula} to the representation of $\lambda^{+,\star}$ in Theorem \ref{thm:special_integrals} (i) gives
\begin{align*}
\lambda^{+,\star}(\bk)&=\begin{cases}
\begin{aligned}&-I_{\dch}\left(2\overline{Y}(2\overline{Y}+X)^{b_1-1}\right.\\&\qquad\left.\cdot\left(\prod_{j=2}^sX(2\overline{Y}+X)^{a_j-1}X(2\overline{Y}+X)^{b_j-1}\right)X(2\overline{Y}+X)^{a_{s+1}-1}\right)\end{aligned},&a_1=1\\
\begin{aligned}&I_{\dch}\left(2\overline{Y}(2\overline{Y}+X)^{a_1-2}X(2\overline{Y}+X)^{b_1-1}\right.\\&\qquad\left.\cdot\left(\prod_{j=2}^sX(2\overline{Y}+X)^{a_j-1}X(2\overline{Y}+X)^{b_j-1}\right)X(2\overline{Y}+X)^{a_{s+1}-1}\right)\end{aligned},&a_1\geq 2
\end{cases}\\
&=(-1)^{\delta_{a_1,1}}\overline{\zeta}^{\sharp}(\mu^{-1}(\bk)).
\end{align*}
This proves the first formula. For the second, let $\bk$ be a nonempty index. In the representation of $\lambda^{+,\star}_{\od}$ in Theorem \ref{thm:special_integrals} (i), the analogous substitution $u=\frac{4t}{(1+t)^2}$ gives
\[
B(u)=2\overline{A}(t).
\]
Hence
\begin{align*}
&\lambda^{+,\star}_{\od}(\bk)\\
&=\frac 1{\pi}I_{\dch}\left(2\overline{A}\left(\prod_{j=1}^s(2\overline{Y}+X)^{a_j-1}X(2\overline{Y}+X)^{b_j-1}X\right)(2\overline{Y}+X)^{a_{s+1}-1}\right)=\frac{(-1)^{\dep(\bk)}}{\pi}\overline{\zeta}^{\sharp}_{\od}({}_{\down}\block^{-1}(\bk)),
\end{align*}
as required.
\end{proof}

Taking $\bk=(2,\{1\}^n,2)$ in the first equality of Theorem \ref{thm:plus_two-one_formula} and using $\mu(2,\{1\}^n,2)=(1,n+3)$ gives
\[
\lambda^{+,\star}(1,n+3)=\zeta^{\sharp}(2,\{1\}^n,\overline{2}).
\]
The right-hand side can be written as
\[
\lambda^{+,\star}(1,n+3)=\sum_{0<j\leq k}\left(\frac 1j-\frac 1{j-\frac 12}\right)\frac 1{k^{n+3}}=-2\sum_{0<k}\frac 1{k^{n+3}}\left(\sum_{j=1}^{2k}\frac 1j-\sum_{j=1}^k\frac 1j\right).
\]
Hence
\[
\zeta^{\sharp}(2,\{1\}^n,\overline{2})=-2\sum_{0<k}\frac 1{k^{n+3}}\left(\sum_{j=1}^{2k}\frac 1j-\sum_{j=1}^k\frac 1j\right).
\]
This is an identity of Wang--Xu--Zhao \cite[Proposition 2.2]{wxz}.

For an index $\bk=(k_1,\dots,k_r)$, put
\begin{align*}
\zeta_{\od}^{\sharp}(\bk)&\coloneqq 2^r\zeta_{\od}(S^{\frac 12}(\bk)),\qquad k_r\geq 2\\
\zeta_{\ev,\calK}^{\sharp}(\bk)&\coloneqq 2^r\zeta_{\ev,\calK}(S^{\frac 12}(\bk)).
\end{align*}

We need a lemma for the next theorem.
\begin{Lem}\label{lem:mellin_kawashima}
For an index $\bk=(k_1,\dots,k_r)$ and $0<x<1$,
\[
\int_0^{\infty}\frac{t^{x-1}}{1+t}I_{0\to -t}(YX^{k_1-1}\cdots YX^{k_r-1})\,dt=\frac{\pi}{\sin\pi x}\zeta_{\calK}(\bk|1-x).
\]
Here $0\to -t$ denotes the straight path from $0$ to $-t$.
\end{Lem}

\begin{proof}
For the empty index, the identity is Euler's beta integral. For a nonempty index $\bk=(k_1,\dots,k_r)$, the Kaneko--Xu--Yamamoto identity gives
\begin{align*}
\int_0^1u^{x-1}(1-u)^{-x}I_{0\to u}(YX^{k_1-1}\cdots YX^{k_r-1})\,du
&=\int_0^1\sum_{0<n_1<\cdots<n_r}\frac 1{n_1^{k_1}\cdots n_r^{k_r}}u^{n_r+x-1}(1-u)^{-x}\,du\\
&=\frac{\pi}{\sin\pi x}\sum_{0<n_1<\cdots<n_r}\frac 1{n_1^{k_1}\cdots n_r^{k_r}}\frac{(x)_{n_r}}{n_r!}\\
&=\frac{\pi}{\sin\pi x}\zeta_{\calK}(\phi(\bk)|1-x).
\end{align*}
Each term is positive, so Tonelli's theorem justifies the exchange of summation and integration. The substitution $t=\frac{u}{1-u}=-\phi(u)$ now gives
\begin{align*}
\int_0^{\infty}\frac{t^{x-1}}{1+t}I_{0\to -t}(YX^{k_1-1}\cdots YX^{k_r-1})\,dt
&=\int_0^1u^{x-1}(1-u)^{-x}I_{0\to \frac{u}{u-1}}(YX^{k_1-1}\cdots YX^{k_r-1})\,du\\
&=\int_0^1u^{x-1}(1-u)^{-x}I_{0\to u}(\phi(YX^{k_1-1}\cdots YX^{k_r-1}))\,du\\
&=\frac{\pi}{\sin\pi x}\zeta_{\calK}(\bk|1-x),
\end{align*}
as claimed.
\end{proof}

\begin{Thm}\label{thm:alt_two-one_formula}
The following statements hold.
\begin{enumerate}[(i)]
\item For an admissible index $\bk$ such that $\wt(\bk)$ and $\dep(\bk)$ have opposite parity,
\begin{align*}
\frac{1}{\pi^2}\zeta_{\od}^{\sharp}(\bk)=\lambda_{\alt}(\block(\overleftarrow{\bk})).
\end{align*}

\item For an index $\bk$,
\begin{align*}
(-1)^{\wt(\bk)-\dep(\bk)}\zeta_{\ev,\calK}^{\sharp}(\bk)=\chi_{\alt}^{\star}(\mu(\bk)).
\end{align*}

\end{enumerate}
\end{Thm}

\begin{proof}
Write the index $\bk$, with $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$, as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Suppose $s\geq 1$. To prove (i), apply the substitution used in Theorem \ref{thm:lam_two-one_formula} to the representation of $\lambda_{\alt}$ in Theorem \ref{thm:special_integrals} (i). This gives
\begin{align*}
\lambda_{\alt}(\bk)&=\frac{(-1)^{\dep(\bk)}}{\pi^2}I_{\dch}\left(2A(2Y+X)^{a_{s+1}-1}\left(\prod_{j=1}^sX(2Y+X)^{b_{s+1-j}-1}X(2Y+X)^{a_{s+1-j}-1}\right)X\right)
\\
&=\frac{1}{\pi^2}\zeta_{\od}^{\sharp}(\overleftarrow{\block^{-1}(\bk)}),
\end{align*}
proving (i). For (ii), apply the analogous substitution to the representation of $\chi_{\alt}^{\star}$ in Theorem \ref{thm:special_integrals} (i). With $0\to\infty$ denoting the straight path from $0$ to $\infty$, we obtain
\begin{align*}
\chi_{\alt}^{\star}(\bk)
&=\frac 1{\pi}\begin{cases}
\begin{aligned}&-I_{0\to \infty}\left(2\overline{Y}(2\overline{Y}+X)^{b_1-1}\right.\\&\qquad\left.\cdot\left(\prod_{j=2}^sX(2\overline{Y}+X)^{a_j-1}X(2\overline{Y}+X)^{b_j-1}\right)X(2\overline{Y}+X)^{a_{s+1}-1}\overline{A}\right)\end{aligned},&a_1=1\\
\begin{aligned}&I_{0\to \infty}\left(2\overline{Y}(2\overline{Y}+X)^{a_1-2}X(2\overline{Y}+X)^{b_1-1}\right.\\&\qquad\left.\cdot\left(\prod_{j=2}^sX(2\overline{Y}+X)^{a_j-1}X(2\overline{Y}+X)^{b_j-1}\right)X(2\overline{Y}+X)^{a_{s+1}-1}\overline{A}\right)\end{aligned},&a_1\geq2
\end{cases}\\
&=\frac 1{\pi}\int_0^{\infty}\frac{dt}{\sqrt{t}(1+t)}\\
&\qquad\cdot\begin{cases}
\begin{aligned}&-I_{0\to -t}\left(2Y(2Y+X)^{b_1-1}\right.\\&\qquad\left.\cdot\left(\prod_{j=2}^sX(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}\right)X(2Y+X)^{a_{s+1}-1}\right)\end{aligned},&a_1=1\\
\begin{aligned}&I_{0\to -t}\left(2Y(2Y+X)^{a_1-2}X(2Y+X)^{b_1-1}\right.\\&\qquad\left.\cdot\left(\prod_{j=2}^sX(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}\right)X(2Y+X)^{a_{s+1}-1}\right)\end{aligned},&a_1\geq2
\end{cases}\\
&=(-1)^{\delta_{a_1,1}}\zeta_{\ev,\calK}^{\sharp}(\mu^{-1}(\bk)),
\end{align*}
as required. The last equality follows from Lemma \ref{lem:mellin_kawashima}. The case $s=0$ is verified similarly.
\end{proof}

Since $\zeta_{\ev,\calK}$ satisfies the harmonic relation, we obtain the following corollary.
\begin{Cor}
For indices $\bk,\bl$,
\begin{align*}
\chi_{\alt}^{\star}(\mu(\bk\bsh \bl))&=\chi_{\alt}^{\star}(\mu(\bk))\chi_{\alt}^{\star}(\mu(\bl)).
\end{align*}
\end{Cor}

In particular, for an admissible index $\bk$ without consecutive $1$'s,
\[
\lambda_{\alt}(\bk)=\lambda(\bk),\quad \chi_{\alt}(\bk)=\chi(\bk).
\]

\Needspace{8\baselineskip}
Together with Theorem \ref{thm:alt_two-one_formula}, this gives the following corollary.

\begin{Cor}\label{cor:alt_two-one_formula}
The following statements hold.
\begin{enumerate}[(i)]
\item Let $\bk$ be an index admissible at both ends such that $\wt(\bk)$ and $\dep(\bk)$ have opposite parity. If every entry of every index occurring in $\block(\bk)$ is at most $3$, then
\begin{align*}
\frac{(-1)^{\wt(\bk)}}{\pi^2}\zeta_{\od}^{\sharp}(\bk)=\xi(\block(\bk)).
\end{align*}
In particular, for any such index $\bk$,
\begin{align*}
\zeta_{\od}^{\sharp}(\bk)\in \pi^2\mathcal{Z}_{\wt(\bk)-2}.
\end{align*}

\item For an admissible index $\bk$ such that $\mu(\bk)$ has no consecutive $1$'s,
\begin{align*}
(-1)^{\wt(\bk)-\dep(\bk)}\zeta_{\ev,\calK}^{\sharp}(\bk)=\chi^{\star}(\mu(\bk)).
\end{align*}
In particular, for any such index $\bk$,
\begin{align*}
\zeta_{\ev,\calK}^{\sharp}(\bk)\in \mathcal{Z}_{\wt(\bk)}.
\end{align*}

\end{enumerate}
\end{Cor}

For an admissible index $\bk$, set
$\lambda^\sharp(\bk)\coloneqq \lambda(\bk^\sharp)$ and
$\chi^\sharp(\bk)\coloneqq \chi(\bk^\sharp)$.
Part (i) of the following conjecture corresponds to
Corollary \ref{cor:fin_dia_two-one_formula} below.

\begin{Conj}
Let $\bk=(k_1,\dots,k_r)$ be an admissible index without consecutive $1$'s.
Suppose that for each $1\leq i\leq r$ satisfying $k_i=1$,
the number of even entries among $k_{i+1},\dots,k_r$ is even.
Then the following statements hold.
\begin{enumerate}[(i)]
\item The following analogue of the two-one formula holds for $\chi$:
\[
\chi^\star(\mu(\bk))\equiv
(-1)^{\wt(\bk)-\dep(\bk)}\chi^\sharp(\bk)\pmod{\pi^2}.
\]
\item The sharp values for $\lambda$ and $\chi$ satisfy
\[
\lambda^\sharp(\bk)\equiv\chi^\sharp(\bk)\pmod{\pi^2}.
\]
\end{enumerate}
\end{Conj}

For an index $\bk$,
\begin{align*}
&\zeta_{\calK,1}^{\sharp}(\bk)\coloneqq 2^{\dep(\bk)}\zeta_{\calK,1}(S^{\frac 12}(\bk)),\quad \xi_{\calK,1}(\bk)\coloneqq \xi_{\calK,1}\left(\bk\bigg|\frac 12\right)\\
&\xi_{\calK,1}^{\sharp}(\bk)\coloneqq 2^{\dep(\bk)}\xi_{\calK,1}(S^{\frac 12}(\bk)),\quad \xi^{\sharp}_\calRS(\bk)\coloneqq 2^{\dep(\bk)}\xi_\calRS(S^{\frac 12}(\bk)).
\end{align*}

\begin{Thm}\label{thm:sym_two-one_formula}
For a nonempty index $\bk$,
\begin{align*}
\lambda_{\calRS}^{\star}(\mu(\bk_{\up}))&=-\lambda_{\calRS}^{\star}(\mu(\bk,1))=(-1)^{\wt(\bk)-\dep(\bk)}\zeta_{\calK,1}^{\sharp}(\bk)\\
\zeta_{\calRS}^{\star}(\mu(\bk_{\up}))&=-\overline{\zeta_{\calRS}^{\star}(\mu(\bk,1))}=(-1)^{\wt(\bk)-\dep(\bk)}2^{-\wt(\bk)-1}(\xi_{\calK,1}^{\sharp}(\bk)-\pi i\xi_{\calRS}^{\sharp}(\bk)).
\end{align*}

\end{Thm}

\begin{proof}
We prove the first formula. Write a nonempty admissible index $\bk$, with $a_1,\dots,a_{s},b_1,\dots,b_s\geq 1$, as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1).
\]
In the representation of $\lambda^{\star}_\calRS$ in Theorem \ref{thm:special_integrals} (i), substitute $u=-\frac{4t}{(1-t)^2}$ to obtain
\begin{align*}
&\lambda_{\calRS}^{\star}(\bk)\\
&=\begin{cases}
\begin{aligned}&-I_{0\to-\infty}\left(2Y(2Y+X)^{b_1-1}\right.\\&\qquad\left.\cdot\left(\prod_{j=2}^sX(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}\right)(Y+X)\right)\end{aligned},&a_1=1\\
\begin{aligned}&I_{0\to-\infty}\left(2Y(2Y+X)^{a_1-2}X(2Y+X)^{b_1-1}\right.\\&\qquad\left.\cdot\left(\prod_{j=2}^sX(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}\right)(Y+X)\right)\end{aligned},&a_1\geq 2
\end{cases}\\
&=\int_0^{\infty}\frac{dt}{t(1+t)}\\
&\qquad\cdot \begin{cases}
\begin{aligned}&-I_{0\to-t}\left(2Y(2Y+X)^{b_1-1}\right.\\&\qquad\left.\cdot\prod_{j=2}^sX(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}\right)\end{aligned},&a_1=1\\
\begin{aligned}&I_{0\to-t}\left(2Y(2Y+X)^{a_1-2}X(2Y+X)^{b_1-1}\right.\\&\qquad\left.\cdot\prod_{j=2}^sX(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}\right)\end{aligned},&a_1\geq 2
\end{cases}\\
&=-(-1)^{\delta_{a_1,1}}\zeta_{\calK,1}^{\sharp}(\mu^{-1}(\bk)_{\down}).
\end{align*}
The last equality follows by letting $x\to 0^+$ in
Lemma \ref{lem:mellin_kawashima}.
For a nonempty index $\bl=(l_1,\dots,l_s)$, this gives
\[
\int_0^{\infty}\frac 1{t(1+t)}I_{0\to -t}(YX^{l_1-1}\cdots YX^{l_s-1})\,dt=-\zeta_{\calK,1}(\bl).
\]
Thus, for a nonempty index $\bk$,
\[
\lambda_{\calRS}^{\star}(\mu(\bk_{\up}))=(-1)^{\wt(\bk)-\dep(\bk)}\zeta_{\calK,1}^{\sharp}(\bk).
\]
On the other hand, the definition of $\mu$ gives, for a nonempty index $\bk$,
\[
\mu(\bk_{\up})^{\vee}=\mu(\bk,1).
\]
Combining this with duality gives the equality between the two $\lambda_{\calRS}^{\star}$ expressions. We prove the second formula in Section \ref{subsec:block_two-one}.
\end{proof}

Both $\zeta_{\calK}(\bk;t)$ and $\xi_{\calK}(\bk;t)$
satisfy the harmonic relation and have zero constant term in $t$
for every nonempty index $\bk$.
Hence, for nonempty indices $\bk,\bl$, we have
\[
\zeta_{\calK,1}(\bk*\bl)=\xi_{\calK,1}(\bk*\bl)=0.
\]
Thus Theorem \ref{thm:sym_two-one_formula} gives the following corollary.
\begin{Cor}\label{cor:sym_star_block_shuffle}
For nonempty indices $\bk,\bl$,
\begin{align*}
\lambda^{\star}_{\calRS}(\mu((\bk\bsh\bl)_{\up}))&=\lambda^{\star}_{\calRS}(\mu(\bk\bsh\bl),1)=0\\
\zeta^{\star}_{\calRS}(\mu((\bk\bsh\bl)_{\up}))&=\zeta^{\star}_{\calRS}(\mu(\bk\bsh\bl),1)=(-1)^{\wt(\bk)+\wt(\bl)-\dep(\bk)-\dep(\bl)+1}2^{-\wt(\bk)-\wt(\bl)-1}\pi i\xi_{\calRS}^{\sharp}(\bk)\xi_{\calRS}^{\sharp}(\bl).
\end{align*}

\end{Cor}

For a nonempty admissible index $\bk=(k_1,\dots,k_r)$, the parametrized multiple zeta values introduced by Igarashi \cite{i} are given by
\begin{align*}
\zeta_{\calI}(\bk|x)&\coloneqq \sum_{0\leq n_1<\cdots<n_r}\frac{(x)_{n_1}}{n_1!}\frac 1{(n_1+x)^{k_1}\cdots (n_r+x)^{k_r}}\frac{n_r!}{(x)_{n_r}}\\
\zeta_{\calI}^\star(\bk|x)&\coloneqq \zeta_{\calI}(\bk^\star|x),\quad \zeta_{\calI}(\varnothing|x)\coloneqq\zeta_{\calI}^\star(\varnothing|x)\coloneqq 1.
\end{align*}
For an admissible index $\bk$, put
\[
\zeta_{\calI}(\bk)\coloneqq \zeta_{\calI}\left(\bk\bigg|\frac 12\right),\quad \zeta_{\calI}^\star(\bk)\coloneqq \zeta_{\calI}^\star\left(\bk\bigg|\frac 12\right).
\]
The author also studied $\zeta_{\calI}(\bk)$ in \cite{mae3}. For an index $\bk$, take the harmonic regularization of $\zeta(\bk|x)$ determined by
\begin{align*}
\zeta(1|x)=\sum_{0\leq n}\left(\frac 1{n+x}-\frac 1{n+1}\right)
\end{align*}
and set
\[
\zeta^{\star}(\bk|x)=\sum_{\bl\preceq \bk}\zeta(\bl|x).
\]
Using this, define
\begin{align*}
\zeta_{\alt, \calK}(\bk|x;t)&\coloneqq\sum_{i=0}^r(-1)^{r-i}\zeta(k_1,\dots,k_i|x)\zeta^{\star}(k_r,\dots,k_{i+1}|x+t)
\end{align*}
and denote the coefficient of $t$ in $\zeta_{\alt, \calK}(\bk|x;t)$ by $\zeta_{\alt,\calK,1}(\bk|x)$. The following theorem is due to Hirose--Murahara--Onozuka.

\begin{Thm}[Hirose--Murahara--Onozuka {\cite[Lemmas 4 and 5 and Theorems 1 and 2]{himonoz}}]\label{thm:hmo}
The following statements hold.
\begin{enumerate}[(i)]
\item For a nonempty index $\bk$,
\begin{align*}
\zeta_{\calI}(\phi(\bk)X|x)=-\zeta_{\alt,\calK,1}(\bk|x).
\end{align*}

\item For a nonempty index $\bk=(k_1,\dots,k_r)$,
\[
\zeta_{\calI}(\bk_{\up}|x)=I_{\dch}(B_xX^{k_1-1}YX^{k_2-1}\cdots YX^{k_r-1}B_{1-x}).
\]

\item For nonempty indices $\bk,\bl$,
\[
\zeta_{\calI}(\phi(\bk*\bl)X|x)=0.
\]

\item All $\CC$-linear relations among the $\zeta_{\calI}(\cdot|x)$ as functions of $x$ are consequences of (iii).
\end{enumerate}
\end{Thm}

For an index $\bk$, set
\[
\zeta_{\od, \calK}(\bk;t)\coloneqq \zeta_{\alt,\calK}\left(\bk\bigg|\frac 12;t\right),\quad \zeta_{\od, \calK,1}(\bk)\coloneqq \zeta_{\alt,\calK,1}\left(\bk\bigg|\frac 12\right)
\]
and define
\begin{align*}
\zeta_{\od, \calK,1}^{\sharp}(\bk)\coloneqq \zeta_{\od, \calK,1}(\bk^\sharp).
\end{align*}
Hereafter, put $S^{\sharp}\coloneqq S^{\frac 12}\circ 2^{\dep}$.
\begin{Thm}
For an index $\bk$,
\begin{align*}
\lambda_{\od,\calRS}^{\star}(\bk)&=\frac{(-1)^{\dep(\bk)}}{\pi^2}\zeta_{\od,\calK,1}^{\sharp}({}_{\down}\block^{-1}(\bk))=\frac{(-1)^{\dep(\bk)-1}}{\pi^2}\zeta_{\calI}(\phi(({}_{\down}\block^{-1}(\bk))^{\sharp})X).
\end{align*}

\end{Thm}

\begin{proof}
Write the index $\bk$, with $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$, as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
In the representation of $\lambda_{\od,\calRS}^\star$ in Theorem \ref{thm:special_integrals} (i), the substitution $u=-\frac{4t}{(1-t)^2}$ gives
\[
B(u)=2iA(t),\quad C(u)=X(t),\quad X(u)=(2Y+X)(t),
\]
so that
\begin{align*}
\lambda_{\od,\calRS}^{\star}(\bk)&=-\frac{2}{\pi^2}I_{0\to -\infty}\left(A\left(\prod_{j=1}^s(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}X\right)(2Y+X)^{a_{s+1}-1}A\right).
\end{align*}
The substitution $t\mapsto\frac{t}{t-1}$ and Theorem \ref{thm:hmo} then give
\begin{align*}
\lambda_{\od,\calRS}^{\star}(\bk)&=\frac{1}{\pi^2}I_{\dch}\left(2B\phi\left(\left(\prod_{j=1}^s(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}X\right)(2Y+X)^{a_{s+1}-1}\right)B\right)\\
&=\frac{1}{\pi^2}\zeta_{\calI}\left(2Y\phi\left(\left(\prod_{j=1}^s(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}X\right)(2Y+X)^{a_{s+1}-1}\right)X\right)\\
&=\frac{1}{\pi^2}\zeta_{\od,\calK,1}\left(2Y\left(\prod_{j=1}^s(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}X\right)(2Y+X)^{a_{s+1}-1}\right)\\
&=\frac{(-1)^{\dep(\bk)}}{\pi^2}\zeta_{\od,\calK,1}^{\sharp}({}_{\down}\block^{-1}(\bk)),
\end{align*}
as required.
\end{proof}

For a nonempty index $\bk$ admissible at both ends and without consecutive $1$'s, Theorem \ref{thm:special_vee_duality} (i) gives
\[
\lambda_{\od,\calRS}(\bk)=\chi_{\od,\calRS}(\bk)\in\pi^2\calZ_{\wt(\bk)-2}.
\]
This yields the following corollary.

\begin{Cor}
For a nonempty index $\bk$ admissible at both ends and without consecutive $1$'s,
\begin{align*}
\chi_{\od,\calRS}^{\star}(\bk)&=\frac{(-1)^{\dep(\bk)}}{\pi^2}\zeta_{\od,\calK,1}^{\sharp}({}_{\down}\block^{-1}(\bk))=\frac{(-1)^{\dep(\bk)-1}}{\pi^2}\zeta_{\calI}(\phi(({}_{\down}\block^{-1}(\bk))^{\sharp})X).
\end{align*}

\end{Cor}

Write $\sblock$ for the map obtained by dropping the sign in the definition of $\block$. By Theorem \ref{thm:special_vee_duality}, for an index $\bk$ admissible at both ends, $\chi_{\od,\calRS}(\bk)$ is expressible in terms of multiple zeta values. In particular, we obtain the following corollary.
\begin{Cor}
The following statements hold.
\begin{enumerate}[(i)]
\item For indices $\bk,\bl$ whose first entries are at least $2$,
\begin{align*}
\lambda_{\od,\calRS}^\star(\overline{\block}({}_{\up}(\bk\bsh\bl)))=0.
\end{align*}

\item For a nonempty index $\bk$ such that $\wt(\bk)$ and $\dep(\bk)$ have the same parity,
\begin{align*}
\zeta_{\calI}(\phi(\bk^{\sharp})X)\in\pi^2\calZ_{\wt(\bk)-1}^{(2)}.
\end{align*}
In particular, if $\sblock({}_{\up}\bk)$ is a nonempty index admissible at both ends and contains no consecutive $1$'s,
\begin{align*}
\zeta_{\calI}(\phi(\bk^{\sharp})X)\in\pi^4\calZ_{\wt(\bk)-3}.
\end{align*}

\end{enumerate}
\end{Cor}

For an index $\bk=(k_1,\dots,k_r)$ satisfying $k_1\geq 2$, set
\begin{align*}
\chi_{\od}^+(\bk;t)&\coloneqq \zeta(S_0((z_{k_1,\frac 12}-\delta_{k_1,1}z_1)\cdots (z_{k_r,\frac 12}-\delta_{k_r,1}z_1));t)\\
\chi_{\od}^{+,\star}(\bk;t)&\coloneqq \chi_{\od}^+(\bk^\star;t).
\end{align*}
For an admissible index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\lambda_{\od,\calK}(\bk;t)&\coloneqq \sum_{i=0}^r(-1)^{r-i}\lambda_{\od}^+(k_1,\dots,k_i)\chi_{\od}^{+,\star}(k_r,\dots,k_{i+1};t)\\
\lambda_{\od,\calK}^{\star}(\bk;t)&\coloneqq \lambda_{\od,\calK}(\bk^\star;t)
\end{align*}
and denote the coefficients of $t$ in $\lambda_{\od,\calK}(\bk;t),\lambda_{\od,\calK}^{\star}(\bk;t)$, respectively, by
\[
\lambda_{\od,\calK,1}(\bk),\quad\lambda_{\od,\calK,1}^{\star}(\bk).
\]
Hereafter $\sblock^{-1}$ denotes the inverse of the restriction of $\sblock$ to the span of the indices $\bk=(k_1,\dots,k_r)$ for which $k_1\geq 2$ and $\wt(\bk)-\dep(\bk)$ is odd.
\begin{Thm}\label{thm:od_two_one_formula}
For a nonempty admissible index $\bk$,
\begin{align*}
\zeta^{\sharp}_{\od}({}_{\down}\overline{\block}^{-1}(\bk))=\lambda_{\od,\calK,1}^\star(\bk).
\end{align*}

\end{Thm}

\begin{proof}
For an admissible index $\bl=(l_1,\dots,l_d)$, we first have the iterated integral representation
\[
\zeta^{\sharp}_{\od}(\bl)=2I_{\dch}(AX^{l_1-1}(2Y+X)X^{l_2-1}\cdots (2Y+X)X^{l_d-1}).
\]
Take $\bl={}_{\down}\overline{\block}^{-1}(\bk)$ and write
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1),\qquad a_1,\dots,a_s,b_1,\dots,b_s\geq 1.
\]
Then
\[
\zeta^{\sharp}_{\od}({}_{\down}\overline{\block}^{-1}(\bk))=2I_{\dch}\left(A(2Y+X)^{a_1-1}X(2Y+X)^{b_1-1}X\prod_{j=2}^s(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}X\right).
\]
Under the change of variables $u=\frac{4v}{(1+v)^2}$ in Theorem \ref{thm:lam_two-one_formula}, we have
\[
A(u)=2A(v).
\]
Hence the preceding iterated integral representation becomes
\[
\zeta^{\sharp}_{\od}({}_{\down}\overline{\block}^{-1}(\bk))=I_{\dch}\left(A\prod_{j=1}^sZ^{a_j-1}CZ^{b_j-1}C\right).
\]
For $0<t<\frac 12$, set
\[
\widetilde{A}_t(u)\coloneqq u^{-\frac 12-t}(1-u)^{t-1}\,du,\quad\widetilde{B}_t(u)\coloneqq \frac{u^{-\frac 12-t}}{\sqrt{1-u}},\,du\quad\widetilde{C}_t(u)\coloneqq \frac{u^{t-1}}{\sqrt{1-u}}\,du.
\]
Since
\[
\lim_{t\to 0} t\int_v^1\widetilde{A}_t(u)=\lim_{t\to 0} t\int_0^1u^{-\frac 12-t}(1-u)^{t-1}\,du=\lim_{t\to 0}\frac{\Gamma\left(\frac 12-t\right)\Gamma(1+t)}{\Gamma\left(\frac 12\right)}=1
\]
the function defined by
\[
J(t)\coloneqq I_{\dch}\left(A\left(\prod_{j=1}^sZ^{a_j-1}CZ^{b_j-1}C\right)\widetilde{A}_t\right)
\]
satisfies
\begin{align*}
\lim_{t\to 0}tJ(t)&=I_{\dch}\left(A\prod_{j=1}^sZ^{a_j-1}CZ^{b_j-1}C\right)=\zeta^{\sharp}_{\od}({}_{\down}\overline{\block}^{-1}(\bk)).
\end{align*}
As in Theorem \ref{thm:lambda_integral}, under the substitution $\phi(u)=\frac{u}{u-1}$ we have, along the path $0\to \infty$ passing above $1$,
\[
\phi^*A=-iB,\quad \phi^*\widetilde{A}_t=-ie^{i\pi t}\widetilde{B}_t.
\]
The path composition formula now gives
\begin{align*}
-e^{-i\pi t}J(t)&=I_{0\to\infty}\left(B\left(\prod_{l=1}^sX^{a_l-1}CX^{b_l-1}C\right)\widetilde{B}_t\right)\\
&=I_{\dch}\left(B\left(\prod_{l=1}^sX^{a_l-1}CX^{b_l-1}C\right)\widetilde{B}_t\right)+I_{\dch}\left(B\prod_{l=1}^sX^{a_l-1}CX^{b_l-1}C\right)I_{1\to \infty}(\widetilde{B}_t)\\
&\qquad+\sum_{i=1}^s\sum_{j=1}^{a_i}I_{\dch}\left(B\left(\prod_{l=1}^{i-1}X^{a_l-1}CX^{b_l-1}C\right)X^{j-1}\right)\\
&\qquad\cdot I_{1\to\infty}\left(X^{a_i-j}CX^{b_i-1}C\left(\prod_{l=i+1}^sX^{a_l-1}CX^{b_l-1}C\right)\widetilde{B}_t\right)\\
&\qquad+\sum_{i=1}^s\sum_{j=1}^{b_i}I_{\dch}\left(B\left(\prod_{l=1}^{i-1}X^{a_l-1}CX^{b_l-1}C\right)X^{a_i-1}CX^{j-1}\right)\\
&\qquad\cdot I_{1\to\infty}\left(X^{b_i-j}C\left(\prod_{l=i+1}^sX^{a_l-1}CX^{b_l-1}C\right)\widetilde{B}_t\right)\\
&\qquad+I_{1\to\infty}\left(B\left(\prod_{l=1}^sX^{a_l-1}CX^{b_l-1}C\right)\widetilde{B}_t\right).
\end{align*}
Using $\psi(t)=\frac 1t$ to rewrite the integral along $1\to \infty$ as an integral along $\dch$ gives
\[
\psi^*X=-X,\quad \psi^*C=-iB,\quad \psi^*B=-iC,\quad \psi^*\widetilde{B}_t=-i\widetilde{C}_t,
\]
so that
\begin{align*}
-e^{-i\pi t}J(t)&=I_{\dch}\left(B\left(\prod_{l=1}^sX^{a_l-1}CX^{b_l-1}C\right)\widetilde{B}_t\right)+iI_{\dch}\left(B\prod_{l=1}^sX^{a_l-1}CX^{b_l-1}C\right)I_{\dch}(\widetilde{C}_t)\\
&\qquad-i\sum_{i=1}^s(-1)^{s-i}\sum_{j=1}^{a_i}I_{\dch}\left(B\left(\prod_{l=1}^{i-1}X^{a_l-1}CX^{b_l-1}C\right)X^{j-1}\right)\\
&\qquad\qquad\cdot I_{\dch}\left(\widetilde{C}_t\left(\prod_{l=1}^{s-i}BX^{b_{s+1-l}-1}BX^{a_{s+1-l}-1}\right)BX^{b_i-1}BX^{a_i-j}\right)\\
&\qquad-\sum_{i=1}^s(-1)^{s-i}\sum_{j=1}^{b_i}I_{\dch}\left(B\left(\prod_{l=1}^{i-1}X^{a_l-1}CX^{b_l-1}C\right)X^{a_i-1}CX^{j-1}\right)\\
&\qquad\qquad\cdot I_{\dch}\left(\widetilde{C}_t\left(\prod_{l=1}^{s-i}BX^{b_{s+1-l}-1}BX^{a_{s+1-l}-1}\right)BX^{b_i-j}\right)\\
&\qquad-(-1)^sI_{\dch}\left(\widetilde{C}_t\left(\prod_{l=1}^{s}BX^{b_{s+1-l}-1}BX^{a_{s+1-l}-1}\right)C\right).
\end{align*}
Comparing imaginary parts and using the integral representation of $\lambda_{\od}^{+,\star}$ in Theorem \ref{thm:special_integrals} (i) and the representation of $\widetilde{\chi}^-$ in Proposition \ref{prop:shifted_partial_integrals} specialized at $x=\frac 12$, we obtain
\begin{align*}
&J(t)\sin\pi t\\
&=I_{\dch}\left(B\prod_{l=1}^sX^{a_l-1}CX^{b_l-1}C\right)I_{\dch}(\widetilde{C}_t)\\
&\qquad-\sum_{i=1}^s(-1)^{s-i}\sum_{j=1}^{a_i}I_{\dch}\left(B\left(\prod_{l=1}^{i-1}X^{a_l-1}CX^{b_l-1}C\right)X^{j-1}\right)\\
&\qquad\qquad\cdot I_{\dch}\left(\widetilde{C}_t\left(\prod_{l=1}^{s-i}BX^{b_{s+1-l}-1}BX^{a_{s+1-l}-1}\right)BX^{b_i-1}BX^{a_i-j}\right)\\
&=\frac{\pi\Gamma(t)\Gamma\left(\frac 12\right)}{\Gamma\left(t+\frac 12\right)}\bigg(\lambda_{\od}^{+,\star}(\bk)-\sum_{i=1}^s\sum_{j=1}^{a_i}(-1)^{a_i+\cdots+a_s-j}\lambda_{\od}^{+,\star}(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_{i-1}-1},b_{i-1}+1,\{1\}^{j-1})\\
&\qquad\qquad\cdot\chi_{\od}^+(b_s+1,\{1\}^{a_s-1},\dots,b_{i+1}+1,\{1\}^{a_{i+1}-1},b_i+1,\{1\}^{a_i-j};t)\bigg)\\
&=\frac{\pi\Gamma(t)\Gamma\left(\frac 12\right)}{\Gamma\left(t+\frac 12\right)}\sum_{i=0}^r(-1)^{r-i}\lambda_{\od}^{+,\star}(k_1,\dots,k_i)\chi_{\od}^+(k_r,\dots,k_{i+1};t)\\
&=\pi\frac{\Gamma(t)\Gamma\left(\frac 12\right)}{\Gamma\left(t+\frac 12\right)}\lambda_{\od,\calK}^{\star}(\bk;t).
\end{align*}
Taking $t\to 0$ and dividing both sides by $\pi$ gives
\begin{align*}
\zeta^{\sharp}_{\od}({}_{\down}\overline{\block}^{-1}(\bk))=\lambda_{\od,\calK,1}^{\star}(\bk),
\end{align*}
as required.
\end{proof}

By the antipode relation, $\lambda_{\od,\calK}(\bk;0)=0$ for every nonempty admissible index $\bk$. For an admissible index $\bk$ and an index $\bl$ of maximal height, we have the harmonic relation
\[
\lambda_{\od,\calK}(\bk;t)\lambda_{\od,\calK}(\bl;t)=\lambda_{\od,\calK}(\bk*\bl;t).
\]
Thus the preceding theorem gives the following result.
\begin{Cor}
For a nonempty admissible index $\bk$ and a nonempty index $\bl$ of maximal height,
\begin{align*}
\zeta^{\sharp}_{\od}({}_{\down}\overline{\block}^{-1}(\bk\star \bl))=0.
\end{align*}

\end{Cor}
This gives a family of linear relations among multiple $t$-values. For an index $\bk$ of maximal height, the definition gives $\lambda_{\od,\calK}(\bk;t)=\zeta_{\od,\calK}(\bk;t)$. Combining this with Theorem \ref{thm:hmo} (i) at $x=\frac 12$ gives the following corollary.
\begin{Cor}\label{cor:od_two-one_formula}
For a nonempty index $\bk$ of maximal height,
\begin{align*}
\zeta^{\sharp}_{\od}({}_{\down}\overline{\block}^{-1}(\bk))=\zeta_{\calI}^\star((\bk^{\vee})_{\up}).
\end{align*}

\end{Cor}

The following cyclic sum formula is due to Igarashi.
\begin{Thm}[Igarashi {\cite[Theorem 1.1 (i)]{i2}}]\label{thm:igarashi_cyclic}
For an index $(k_1,\dots,k_r)$ with at least one entry greater than $1$,
\[
\sum_{i=1}^r\sum_{j=0}^{k_i-2}\zeta_{\calI}^{\star}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x)=(k_1+\cdots+k_r)\zeta_{\calI}(k_1+\cdots+k_r+1|x).
\]

\end{Thm}
Igarashi \cite[Theorem 1 (i), (3)]{i3} also gave a two-variable generalization of this cyclic sum formula. An algebraic manipulation rewrites Theorem \ref{thm:igarashi_cyclic}, for an index $\bk=(k_1,\dots,k_r)$, as
\begin{align*}
\sum_{i=1}^r\zeta_{\calI}^{\star}(((k_{i+1},\dots,k_r,k_1,\dots,k_i)^{\vee})_{\up}|x)=(k_1+\cdots+k_r)\zeta_{\calI}(k_1+\cdots+k_r+1|x).
\end{align*}
Let $\bk$ be an index of maximal height. Take $x=\frac 12$ and rewrite the result using Corollary \ref{cor:od_two-one_formula}. By definition,
\[
\zeta_{\calI}(k)=\zeta_{\od}(k),\qquad k\geq 2,
\]
which gives the following result.
\begin{Cor}\label{cor:od_cyclic}
For a nonempty index $(k_1,\dots,k_r)$ of maximal height,
\begin{align*}
\sum_{i=1}^r\zeta^{\sharp}_{\od}({}_{\down}\overline{\block}^{-1}(k_{i+1},\dots,k_r,k_1,\dots,k_i))=(k_1+\cdots+k_r)\zeta_{\od}(k_1+\cdots+k_r+1).
\end{align*}

\end{Cor}

In particular, for integers $n\geq 2$ and $m\geq 0$, taking $(k_1,\dots,k_r)=(\{2\}^{n-2},m+3)$ gives the following corollary.
\begin{Cor}\label{cor:od_restricted_sum}
For integers $n\geq 2$ and $m\geq 0$,
\begin{align*}
\sum_{j=1}^{n-1}\zeta_{\od}^{\sharp}(2j,\{1\}^m,2n-2j)=(2n+m-1)\zeta_{\od}(2n+m).
\end{align*}

\end{Cor}

The case $n=2$ gives
\[
\zeta_{\od}^{\sharp}(2,\{1\}^m,2)=(m+3)\zeta_{\od}(m+4).
\]
This was proved for even $m$ by Charlton--Hoffman \cite[Corollary 3.9]{ch} and for arbitrary $m$ by Au--Charlton \cite[Theorem 5.1]{ac}. Taking $m=0$ in Corollary \ref{cor:od_restricted_sum} also gives
\[
\sum_{j=1}^{n-1}\zeta_{\od}(2j,2n-2j)=\frac 14\zeta_{\od}(2n).
\]
This classical formula was extended to arbitrary depth by Zhao \cite{zh3}.

\subsection{Symmetric block transforms}\label{subsec:sym_block_transform}

\begingroup
For an admissible index $\bk$, define the symmetric block transform by
\[
\widehat{\rho}(\bk)\coloneqq \frac 12({}_{\down}(\block^{-1}(\bk)^{\sharp})_{\down})^{\vee}.
\]
\rightskip=0pt plus 1em
By our formal convention $(0)^{\vee}=\varnothing$, its value on the empty index is $\widehat{\rho}(\varnothing)=\varnothing$. With $a_1,\dots,a_s,b_1,\dots,b_s\geq 1$, its action on words is given explicitly by
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\widehat{\rho}(Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s})&=(-1)^{a_1+\cdots+a_s}Y(2X+Y)^{a_1-1}Y(2X+Y)^{b_1-1}\cdots Y(2X+Y)^{a_s-1}Y(2X+Y)^{b_s-1}.
\end{align*}
\endgroup
\endgroup

\begin{Thm}\label{thm:sym_block_transform}
For an admissible index $\bk$,
\begin{align*}
\chi(\bk)&=\zeta_{\calRS}(\widehat{\rho}(\bk))\\
\zeta(\bk)&=2^{-\wt(\bk)}\lambda_{\calRS}(\widehat{\rho}(\bk)).
\end{align*}

\end{Thm}

\begin{proof}
Write the admissible index $\bk$, with $a_1,\dots,a_s,b_1,\dots,b_s\geq 1$, as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1).
\]
For the first formula, make the substitution $u=-\frac{t^2}{4(1-t)}$ in the integral representation of $\chi$ in Theorem \ref{thm:special_integrals} (ii), choosing the branch so that
\[
B(u)=iY(t),\quad X(u)=(2X+Y)(t).
\]
The substitution preserves $\beta$ up to the directions of the tangential base points. We therefore obtain
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\chi(\bk)
&=-\frac{(-1)^{a_1+\cdots+a_s}}{2\pi i}I_{\beta}(Y(2X+Y)^{a_1-1}Y(2X+Y)^{b_1-1}\cdots Y(2X+Y)^{a_s-1}Y(2X+Y)^{b_s-1}Y)\\
&=\zeta_{\calRS}(\widehat{\rho}(\bk)),
\end{align*}
\endgroup
as required. We prove the second equality in Section \ref{subsec:block_two-one}.
\end{proof}

The following is an analogue of the block shuffle identity for multiple zeta values proved by Hirose--Sato \cite[Theorem 10]{hs1}.
\begin{Thm}[Block shuffle identity]\label{thm:chi_block_shuffle}
For nonempty indices $\bk,\bl$ admissible at both ends,
\begin{align*}
\chi(\block(\bk\bsh \bl))&=0.
\end{align*}

\end{Thm}

\begin{proof}
By Theorem \ref{thm:sym_block_transform}, for a nonempty index $\bk$ admissible at both ends such that $\wt(\bk)$ and $\dep(\bk)$ have opposite parity,
\begin{align*}
\chi(\block(\bk))&=\frac 12\zeta_{\calRS}(({}_{\down}(\bk^{\sharp})_{\down})^{\vee}).
\end{align*}
Thus, for nonempty indices $\bk,\bl$ admissible at both ends such that $\wt(\bk)+\wt(\bl)$ and $\dep(\bk)+\dep(\bl)$ have opposite parity,
\begin{align*}
\chi(\block(\bk\bsh \bl))&=\frac 12\zeta_{\calRS}(({}_{\down}((\bk\bsh\bl)^{\sharp})_{\down})^{\vee})=\frac 12\zeta_{\calRS}(({}_{\down}(\bk^{\sharp}*\bl^{\sharp})_{\down})^{\vee})=0,
\end{align*}
as required. The last equality follows from a result of Hirose \cite{hi2}. When $\wt(\bk)+\wt(\bl)$ and $\dep(\bk)+\dep(\bl)$ have the same parity, $\block(\bk\bsh \bl)$ equals $0$, giving the desired equality.
\end{proof}

Applying the same argument to the second equality of Theorem \ref{thm:sym_block_transform} and to Theorem \ref{thm:sym_kawashima} gives another proof of the block shuffle identity for multiple zeta values. Hirose--Sato used that identity to prove the following formula, conjectured by Charlton \cite[Conjectures 6.1 and 6.3]{c} under the name of the generalized cyclic insertion conjecture.
\begin{Thm}[Hirose--Sato {\cite[Proposition 53]{hs1}}]
For a nonempty index $\bk=(k_1,\dots,k_r)$ of maximal height,
\[
\sum_{i=1}^r\zeta(\block(k_{i+1},\dots,k_r,k_1,\dots,k_i))=\begin{cases}
\zeta(\block(k_1+\cdots+k_r)),&r:\mathrm{odd}\\
0,&r:\mathrm{even}
\end{cases}.
\]

\end{Thm}

Let $F_+$ denote the set of nonempty indices of maximal height. The following lemma occurs in their proof of this theorem.
\begin{Lem}[Hirose--Sato {\cite[Proposition 16]{hs1}}]\label{lem:cyclic_insertion}
For a nonempty index $\bk=(k_1,\dots,k_r)$ of maximal height,
\[
\sum_{i=1}^r(k_{i+1},\dots,k_r,k_1,\dots,k_i)\equiv \begin{cases}
(k_1+\cdots+k_r),&r:\mathrm{odd}\\
0,&r:\mathrm{even}
\end{cases}\pmod {F_+\bsh F_+}.
\]

\end{Lem}

This lemma and Theorem \ref{thm:chi_block_shuffle} give the following result.
\begin{Cor}\label{thm:chi_cyclic_insertion}
For a nonempty index $\bk=(k_1,\dots,k_r)$ of maximal height,
\[
\sum_{i=1}^r\chi(\block(k_{i+1},\dots,k_r,k_1,\dots,k_i))=\begin{cases}
\chi(\block(k_1+\cdots+k_r)),&r:\mathrm{odd}\\
0,&r:\mathrm{even}
\end{cases}.
\]

\end{Cor}

For an index $\bk$, define a second symmetric block transform by
\[
\widehat{\varrho}(\bk)\coloneqq \frac 12({}_{\down}((\block^{-1}(\bk)_{\up})^{\sharp})_{\down})^{\vee}.
\]
With $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$, its action on words is
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&\widehat{\varrho}(Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s}Y^{a_{s+1}-1})\\
&=(-1)^{a_1+\cdots+a_{s+1}-1}Y(2X+Y)^{a_1-1}Y(2X+Y)^{b_1-1}\cdots Y(2X+Y)^{a_s-1}Y(2X+Y)^{b_s-1}Y(2X+Y)^{a_{s+1}-1}.
\end{align*}
\endgroup
For an index $\bk$ admissible at both ends, set
\begin{align*}
\widehat{\xi}(\bk;t)&\coloneqq \widehat{\xi}\left(\bk\bigg|\frac 12;t\right).
\end{align*}
For a positive integer $n$, define
\begin{align*}
\lambda^{\flat}_{\calRS,n}(\bk)&\coloneqq \lambda^{\flat}_{\calRS,n}\left(\bk\bigg|\frac 12\right),\quad \widehat{\xi}_{-n}^{\sh}(\bk)\coloneqq \widehat{\xi}_{-n}^{\sh}\left(\bk\bigg|\frac 12\right).
\end{align*}
By definition, $\lambda_{\calRS}^{\flat}(\bk)=\lambda_{\calRS,1}^{\flat}(\bk)$. We need a lemma for the next theorem.

\begin{Lem}\label{lem:xi_reg_integral}
Let $n$ be a nonnegative integer and $\bk=(k_1,\dots,k_r)$ a nonempty admissible index. For $1\leq i\leq r$, put $\epsilon_i=(-1)^{\sum_{j=i}^r(k_j-1)}$. Then
\begin{align*}
&2^{1-\wt(\bk)-n}\xi^{\sh}(X^nYX^{k_1-1}(2Y+X)X^{k_2-1}\cdots (2Y+X)X^{k_r-1})\\
&=2I_{\dch}(X^nY_{\epsilon_1}X^{k_1-1}(2Y_{\epsilon_2}+X)X^{k_2-1}\cdots (2Y_{\epsilon_r}+X)X^{k_r-1}).
\end{align*}

\end{Lem}

\begin{proof}
The right-hand side is
\begin{align*}
&2I_{\dch}(X^nY_{\epsilon_1}X^{k_1-1}(2Y_{\epsilon_2}+X)X^{k_2-1}\cdots (2Y_{\epsilon_r}+X)X^{k_r-1})\\
&=2(-1)^nI_{\dch}(Y_{\epsilon_1}(X^n\sh X^{k_1-1}(2Y_{\epsilon_2}+X)X^{k_2-1}\cdots (2Y_{\epsilon_r}+X)X^{k_r-1}))\\
&=2(-1)^n\sum_{\substack{0\leq e_1,\dots,e_r\\e_1+\cdots+e_r=n}}\left(\prod_{j=1}^r\binom{k_j+e_j-1}{e_j}\right)\\
&\qquad\cdot I_{\dch}(Y_{\epsilon_1}X^{k_1+e_1-1}(2Y_{\epsilon_2}+X)X^{k_2+e_2-1}\cdots (2Y_{\epsilon_r}+X)X^{k_r+e_r-1})\\
&=(-1)^n\sum_{\substack{0\leq e_1,\dots,e_r\\e_1+\cdots+e_r=n}}\left(\prod_{j=1}^r\binom{k_j+e_j-1}{e_j}\right)\zeta^{\sharp}(k_1+e_1,\dots,k_r+e_r;(-1)^{k_1-1},\dots,(-1)^{k_r-1}).
\end{align*}
Here
\begin{align*}
&\sum_{0\leq n}(-t)^n\sum_{\substack{0\leq e_1,\dots,e_r\\e_1+\cdots+e_r=n}}\left(\prod_{j=1}^r\binom{k_j+e_j-1}{e_j}\right)\zeta^{\sharp}(k_1+e_1,\dots,k_r+e_r;(-1)^{k_1-1},\dots,(-1)^{k_r-1})\\
&=\sum_{0<n_1\leq\cdots\leq n_r}2^{\#\{n_1,\dots,n_r\}}\prod_{j=1}^r\frac{(-1)^{(k_j-1)n_j}}{(n_j+t)^{k_j}}\\
&=2^{-\wt(\bk)}\xi^{\sharp}\left(\bk;\frac t2\right),
\end{align*}
so comparison of the coefficients of $t^n$ proves the claim.
\end{proof}

\begin{Thm}\label{thm:second_sym_block_transform}
For an index $\bk$,
\begin{align*}
\chi_{\calRS}(\bk)&=-\frac 1{\pi i}\zeta_{\calRS}(\widehat{\varrho}(\bk))\\
\overline{\zeta_{\calRS}(\bk)}&=-\frac{2^{-\wt(\bk)-1}}{\pi i}\lambda_{\calRS,2}^{\flat}(\widehat{\varrho}(\bk)).
\end{align*}

\end{Thm}

\begin{proof}
Write the index $\bk$, with $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$, as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
For the first formula, make the substitution $u=-\frac{t^2}{4(1-t)}$ in the integral representation of $\chi_{\calRS}$ in Theorem \ref{thm:special_integrals} (i), choosing the branch so that
\[
B(u)=iY(t),\quad X(u)=(2X+Y)(t).
\]
The substitution preserves $\beta$ up to the directions of the tangential base points. We therefore obtain
\begin{align*}
&\chi_{\calRS}(\bk)\\
&=\frac{(-1)^{a_1+\cdots+a_{s+1}}}{2\pi^2}I_{\beta}\left(\left(\prod_{j=1}^sY(2X+Y)^{a_j-1}Y(2X+Y)^{b_j-1}\right)Y(2X+Y)^{a_{s+1}-1}Y\right)=-\frac 1{\pi i}\zeta_{\calRS}(\widehat{\varrho}(\bk)),
\end{align*}
as required.
For the second equality, make the substitution $u=-\frac{(1-t)^2}{4t}$ in the integral representation of $\zeta_{\calRS}$ in Theorem \ref{thm:special_integrals} (i), choosing the branch so that
\[
B(u)=iX(t),\quad X(u)=-(2Y+X)(t),\quad Y(u)=(2\overline{Y}+X)(t).
\]
The path $\beta$ becomes a simple closed curve starting at $1$, winding clockwise around $0$ and returning to $1$, with $-1$ outside the curve. More precisely, put $M=\PP^1\setminus\{0,1,-1\}$, let $\widetilde{\alpha}\in\pi_1(M,0',0')$ be the homotopy class of a path winding once clockwise in a sufficiently small neighborhood of $0$, and put $\widetilde{\beta}\coloneqq \dch^{-1}\,\widetilde{\alpha}\,\dch$. The substitution gives
\begin{align*}
\zeta_{\calRS}(\bk)&=\frac{(-1)^{b_1+\cdots+b_s+1}}{2\pi^2}I_{\widetilde{\beta}}\left(\left(\prod_{j=1}^sX(2\overline{Y}+X)^{a_j-1}X(2Y+X)^{b_j-1}\right)X(2\overline{Y}+X)^{a_{s+1}-1}X\right).
\end{align*}
For $u_1,\dots,u_n\in \{X,Y,\overline{Y}\}$ we have
\[
I_{\widetilde{\alpha}}(u_1\cdots u_n)=\begin{cases}
\displaystyle\frac{(-2\pi i)^n}{n!},& u_1=\cdots=u_n=X\\
0,&\mathrm{otherwise}
\end{cases}.
\]
For $1\leq i\leq \wt(\bk)+2$, let $w_i$ and $v_i$ denote the $i$th factors in the following two products, respectively
\begin{align*}
&\left(\prod_{j=1}^sX(2\overline{Y}+X)^{a_j-1}X(2Y+X)^{b_j-1}\right)X(2\overline{Y}+X)^{a_{s+1}-1}X\\
&\left(\prod_{j=1}^sX(2Y+X)^{a_j-1}X(2Y+X)^{b_j-1}\right)X(2Y+X)^{a_{s+1}-1}X.
\end{align*}
The path composition formula and Lemma \ref{lem:xi_reg_integral} give
\begin{align*}
\zeta_{\calRS}(\bk)&=\frac{(-1)^{b_1+\cdots+b_s+1}}{2\pi^2}\sum_{0\leq a\leq b\leq \wt(\bk)+2}I_{\dch^{-1}}(w_1\cdots w_a)\frac{(-2\pi i)^{b-a}}{(b-a)!}I_{\dch}(w_{b+1}\cdots w_{\wt(\bk)+2})\\
&=\frac{(-1)^{b_1+\cdots+b_s+1}}{2\pi^2}\sum_{0\leq a< b\leq \wt(\bk)+2}(-1)^aI_{\dch}(w_a\cdots w_1)\frac{(-2\pi i)^{b-a}}{(b-a)!}I_{\dch}(w_{b+1}\cdots w_{\wt(\bk)+2})\\
&=\frac{(-1)^{b_1+\cdots+b_s+1}}{2^{\wt(\bk)+3}\pi^2}\sum_{0\leq a< b\leq \wt(\bk)+2}(-1)^a\xi^{\sh}(v_a\cdots v_1)\frac{(-4\pi i)^{b-a}}{(b-a)!}\xi^{\sh}(v_{b+1}\cdots v_{\wt(\bk)+2})\\
&=\frac{(-1)^{b_1+\cdots+b_s+1}}{2^{\wt(\bk)+1}\pi i}\sum_{0\leq a\leq b\leq \wt(\bk)+1}(-1)^a\xi^{\sh}(v_a\cdots v_1)\frac{(-4\pi i)^{b-a}}{(b-a+1)!}\xi^{\sh}(v_{b+2}\cdots v_{\wt(\bk)+2})\\
&=\frac{(-1)^{a_1+\cdots+a_{s+1}-1}}{2^{\wt(\bk)+1}\pi i}\sum_{0\leq a\leq b\leq \wt(\bk)+1}(-1)^{\wt(\bk)+1-b}\\
&\qquad\cdot \lambda^{\sh}(\tau(v_1)\cdots \tau(v_a))\frac{(4\pi i)^{b-a}}{(b-a+1)!}\lambda^{\sh}(\tau(v_{\wt(\bk)+2})\cdots \tau(v_{b+2})).
\end{align*}
In the second equality the terms with $a=b$ sum to zero by the antipode relation. The last equality uses Theorem \ref{thm:special_duality} (i). Since
\begin{align*}
&\tau(v_1)\cdots \tau(v_{\wt(\bk)+2})\\
&=\left(\prod_{j=1}^sY(2X+Y)^{a_j-1}Y(2X+Y)^{b_j-1}\right)Y(2X+Y)^{a_{s+1}-1}Y=(-1)^{a_1+\cdots+a_{s+1}-1}\widehat{\varrho}(\bk)Y,
\end{align*}
we can rewrite this expression as
\[
\zeta_{\calRS}(\bk)=\frac{2^{-\wt(\bk)-1}}{\pi i}\overline{\lambda^{\flat}_{\calRS,2}(\widehat{\varrho}(\bk))}.
\]
Taking complex conjugates gives the desired equality.
\end{proof}

The first equalities of Theorems \ref{thm:sym_block_transform} and \ref{thm:second_sym_block_transform} may also be combined as follows.
\begin{Cor}
For a nonempty index $\bk$ admissible at both ends,
\[
\frac 12\zeta_{\calRS}(({}_{\down}(\bk^{\sharp})_{\down})^{\vee})=\chi(\block(\bk))-\pi i\chi_{\calRS}(\block(\bk_{\down})).
\]

\end{Cor}

For a nonempty index $\bk$ admissible at both ends,
\[
\widehat{\xi}^{\sharp}(\bk;t)\coloneqq \widehat{\xi}(\bk^{\sharp};t).
\]
For an index $\bk$, set
\begin{align*}
\widehat{\xi}^{\sh,\star}_{-1}(\bk)\coloneqq \widehat{\xi}^{\sh}_{-1}(\bk^\star), \quad \widehat{\xi}^{\sh,\sharp}_{-1}(\bk)\coloneqq \widehat{\xi}^{\sh}_{-1}(\bk^\sharp).
\end{align*}
We need a lemma for the next theorem.
\begin{Lem}\label{lem:lambda2_kawashima}
For nonempty indices $\bk,\bl$ admissible at both ends such that $\wt(\bk)+\wt(\bl)$ and $\dep(\bk)+\dep(\bl)$ have the same parity,
\begin{align*}
\lambda_{\calRS,2}^{\flat}(({}_{\down}((\bk\bsh \bl)^{\sharp})_{\down})^{\vee})&=(2\pi i)^2\lambda_{\calRS}(({}_{\down}(\bk^{\sharp})_{\down})^{\vee})\lambda_{\calRS}(({}_{\down}(\bl^{\sharp})_{\down})^{\vee}).
\end{align*}

\end{Lem}

\begin{proof}
In Proposition \ref{prop:fourier} take $x=\frac 12$ and make the replacement $\bk\mapsto \bk^{\sharp}$. For $\Im(t)>0$ this gives
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\widehat{\xi}^{\sharp}(\bk;t)&=(2\pi i)^2\sum_{0<n}ne^{2\pi int}(1+(-1)^{\wt(\bk)-\dep(\bk)+n})\lambda_{\calRS,n}^{\flat}(\overleftarrow{({}_{\down}(\bk^{\sharp})_{\down})^{\vee}})-2\pi i\widehat{\xi}_{-1}^{\sh,\sharp}(\bk)\sum_{0<n}(1-(-1)^n)e^{2\pi int}.
\end{align*}
\endgroup
Rewriting this using Proposition \ref{prop:lamrs_flat} at $x=\frac 12$ gives, as $t\to i\infty$,
\begin{align*}
\widehat{\xi}^{\sharp}(\bk;t)&=2(2\pi i)^2\lambda_{\calRS}(\overleftarrow{({}_{\down}(\bk^{\sharp})_{\down})^{\vee}})e^{2\pi it}+2(2\pi i)^2(1+(-1)^{\wt(\bk)-\dep(\bk)})\lambda_{\calRS,2}^{\flat}(\overleftarrow{({}_{\down}(\bk^{\sharp})_{\down})^{\vee}})e^{4\pi it}+O(e^{6\pi it}).
\end{align*}
Thus, for nonempty indices $\bk,\bl$ admissible at both ends such that $\wt(\bk)+\wt(\bl)$ and $\dep(\bk)+\dep(\bl)$ have the same parity, consider
\[
\widehat{\xi}^{\sharp}(\bk\bsh \bl;t)=\widehat{\xi}^{\sharp}(\bk;t)\widehat{\xi}^{\sharp}(\bl;t).
\]
Compare the coefficients of $e^{4\pi it}$ on both sides, divide by $4(2\pi i)^2$, and replace $\bk,\bl$ by $\overleftarrow{\bk},\overleftarrow{\bl}$ to obtain the desired equality.
\end{proof}

The second formula below is the period version of Hirose--Sato \cite[Conjecture 54]{hs1} restricted to indices admissible at both ends. Theorem 55 of their paper already proves the formula for the imaginary part in our normalization.
\begin{Thm}\label{thm:sym_block_shuffle}
For nonempty indices $\bk,\bl$ admissible at both ends,
\begin{align*}
\chi_{\calRS}(\block((\bk\bsh\bl)_{\down}))&=0\\
\zeta_{\calRS}(\block((\bk\bsh\bl)_{\down}))&=2\pi i\zeta(\block(\bk))\zeta(\block(\bl)).
\end{align*}

\end{Thm}

\begin{proof}
For the first equality, Theorem \ref{thm:second_sym_block_transform} gives, for a nonempty index $\bk$ admissible at both ends such that $\wt(\bk)$ and $\dep(\bk)$ have the same parity,
\begin{align*}
\chi_{\calRS}(\block(\bk_{\down}))&=-\frac 1{2\pi i}\zeta_{\calRS}(({}_{\down}(\bk^{\sharp})_{\down})^{\vee}).
\end{align*}
Hence, for a pair $\bk,\bl$ of nonempty indices admissible at both ends such that $\wt(\bk)+\wt(\bl)$ and $\dep(\bk)+\dep(\bl)$ have the same parity,
\begin{align*}
\chi_{\calRS}(\block((\bk\bsh\bl)_{\down}))&=-\frac 1{2\pi i}\zeta_{\calRS}(({}_{\down}((\bk\bsh \bl)^{\sharp})_{\down})^{\vee})=0.
\end{align*}
When $\wt(\bk)+\wt(\bl)$ and $\dep(\bk)+\dep(\bl)$ have opposite parity, $\block((\bk\bsh\bl)_{\down})=0$, giving the desired equality. For the second equality, let $\bk,\bl$ be a pair of nonempty indices admissible at both ends for which $\wt(\bk)+\wt(\bl)$ and $\dep(\bk)+\dep(\bl)$ have the same parity. By Lemma \ref{lem:lambda2_kawashima},
\begin{align*}
&\overline{\zeta_{\calRS}(\block((\bk\bsh\bl)_{\down}))}\\
&=-\frac{2^{1-\wt(\bk)-\wt(\bl)}}{\pi i}\lambda_{\calRS,2}^{\flat}(({}_{\down}((\bk\bsh \bl)^{\sharp})_{\down})^{\vee})=-2\pi i\cdot 2^{2-\wt(\bk)-\wt(\bl)}\lambda_{\calRS}(({}_{\down}(\bk^{\sharp})_{\down})^{\vee})\lambda_{\calRS}(({}_{\down}(\bl^{\sharp})_{\down})^{\vee}).
\end{align*}
For odd $\wt(\bk)-\dep(\bk)$, Theorem \ref{thm:sym_block_transform} allows us to rewrite this as
\begin{align*}
\overline{\zeta_{\calRS}(\block((\bk\bsh\bl)_{\down}))}&=-2\pi i\zeta(\block(\bk))\zeta(\block(\bl)).
\end{align*}
Taking complex conjugates proves the equality. For even $\wt(\bk)-\dep(\bk)$, we have
\[
\phi(({}_{\down}(\bk^{\sharp})_{\down})^{\vee})=-({}_{\down}(\bk^{\sharp})_{\down})^{\vee},
\]
so duality gives
\[
\lambda_{\calRS}(({}_{\down}(\bk^{\sharp})_{\down})^{\vee})=0,
\]
as required. When $\wt(\bk)+\wt(\bl)$ and $\dep(\bk)+\dep(\bl)$ have opposite parity, $\block((\bk\bsh\bl)_{\down})=0$ and one of $\block(\bk),\block(\bl)$ equals $0$, so both sides equal $0$.
\end{proof}
Combining this with Lemma \ref{lem:cyclic_insertion} gives the following result.
\begin{Cor}
For a nonempty index $\bk=(k_1,\dots,k_r)$ of maximal height,
\begin{align*}
\sum_{i=1}^r\chi_{\calRS}(\block(k_{i+1},\dots,k_r,k_1,\dots,k_i)_{\down})&=\begin{cases}
\chi_\calRS(\block(k_1+\cdots+k_r)_{\down}),&r:\mathrm{odd}\\
0,&r:\mathrm{even}
\end{cases}\\
\sum_{i=1}^r\Re\,\zeta_{\calRS}(\block(k_{i+1},\dots,k_r,k_1,\dots,k_i)_{\down})&=\begin{cases}
\Re\,\zeta_\calRS(\block(k_1+\cdots+k_r)_{\down}),&r:\mathrm{odd}\\
0,&r:\mathrm{even}
\end{cases}.
\end{align*}

\end{Cor}

In particular, using
\[
\bk=(2a_1+3,\dots,2a_{2r+1}+3),\qquad a_1,\dots,a_{2r+1}\geq 0
\]
and
\[
\chi_{\calRS}(\{2\}^n)=\zeta_{\calRS}(\{2\}^n)=\frac{2^{2n+1}\pi^{2n}}{(2n+2)!},
\]
we obtain the following corollary.
\begin{Cor}\label{cor:sym_cyclic_insertion}
Let $r,a_1,\dots,a_{2r+1}$ be nonnegative integers and put $k\coloneqq 6r+2a_1+\cdots+2a_{2r+1}$. Then
\begin{align*}
\sum_{i=1}^{2r+1}\chi_{\calRS}(\{2\}^{a_{i+1}},3,\dots,\{2\}^{a_{2r+1}},3,\{2\}^{a_1},3,\dots,\{2\}^{a_{i-1}},3,\{2\}^{a_i})=\frac{2(-1)^r(2\pi)^k}{(k+2)!}\\
\sum_{i=1}^{2r+1}\zeta_{\calRS}(\{2\}^{a_{i+1}},3,\dots,\{2\}^{a_{2r+1}},3,\{2\}^{a_1},3,\dots,\{2\}^{a_{i-1}},3,\{2\}^{a_i})=\frac{2(-1)^r(2\pi)^k}{(k+2)!}.
\end{align*}

\end{Cor}
The second equality was conjectured by Charlton \cite[Observation 3.7]{c4}. For $\xi_\calRS,\lambda_\calRS$, we conjecture the following analogue of the block shuffle identity.

\begin{Conj}
Let $\bk,\bl$ be nonempty indices admissible at both ends.
\begin{enumerate}[(i)]
\item If both $\bk$ and $\bl$ are of maximal height, then
\[
\xi_{\calRS}(\block((\bk\bsh\bl)_{\down}))=\lambda_{\calRS}(\block((\bk\bsh\bl)_{\down}))=0.
\]

\item If all entries of $\bk$ are odd and at least $3$, then
\[
\xi_{\calRS}(\block((\bk\bsh\bl)_{\down}))=\lambda_{\calRS}(\block((\bk\bsh\bl)_{\down}))=0.
\]

\item If all entries of $\bk,\bl$ are odd, then
\[
\lambda_{\calRS}(\block((\bk\bsh\bl)_{\down}))=0.
\]
Furthermore, if each of $\bk,\bl$ contains at most one occurrence of $1$, then
\[
\xi_{\calRS}(\block((\bk\bsh\bl)_{\down}))=0.
\]

\end{enumerate}
\end{Conj}

\subsection{Special value formulas}\label{subsec:special_values}
We collect evaluations at explicit indices in terms of powers of $\pi$ and Riemann zeta values.
\begin{Prop}\label{prop:2k_fold}
For a nonnegative integer $n$ and a positive integer $k$,
\begin{align*}
\xi(\{2k\}^n)&=\lambda(\{2k\}^n),\quad \chi(\{2k\}^n)=2^{2nk}\zeta(\{2k\}^n)\\
\xi^{\star}(\{2k\}^n)&=\lambda^{\star}(\{2k\}^n),\quad \chi^{\star}(\{2k\}^n)=2^{2nk}\zeta^{\star}(\{2k\}^n).
\end{align*}

\end{Prop}

\begin{proof}
For a positive integer $k$,
\[
\xi(2k)=\lambda(2k),\quad \chi(2k)=2^{2k}\zeta(2k).
\]
Together with the harmonic relation, this proves the claim.
\end{proof}

Part (i) below is an analogue of results of Charlton \cite[Corollary 3.19]{c5} and Hirose--Sato \cite[Theorem 11 and Remark 13]{hs1}.
\begin{Thm}
The following statements hold.
\begin{enumerate}[(i)]
\item For nonnegative integers $n,m$,
\begin{align*}
&\xi(\{\{2\}^m,1,\{2\}^m,3\}^n,\{2\}^m)\\
&=\lambda(\{\{2\}^m,1,\{2\}^m,3\}^n,\{2\}^m)=\frac{(-1)^m}{\pi^2}\zeta^{\sharp}_{\od}(\{2m+2\}^{2n+1})\in\QQ\pi^{4mn+4n+2m}\\
&\chi(\{\{2\}^m,1,\{2\}^m,3\}^n,\{2\}^m)=\frac{(2\pi)^{4mn+4n+2m}}{(4mn+4n+2m+1)!(2n+1)}.
\end{align*}

\item For nonnegative integers $n,m$,
\begin{align*}
\zeta_{\calRS}(\{\{2\}^m,3\}^{2n},\{2\}^m)&=\chi_{\calRS}(\{\{2\}^m,3\}^{2n},\{2\}^m)=\frac{2(-1)^n(2\pi)^{4mn+6n+2m}}{(4mn+6n+2m+2)!(2n+1)}.
\end{align*}

\end{enumerate}
\end{Thm}

\begin{proof}
The first equality follows from duality and Theorem \ref{thm:alt_two-one_formula} at $\bk=(\{2m+2\}^{2n+1})$. For the second equality, take $\bk=(\{2m+2\}^{2n+1})$ in Corollary \ref{thm:chi_cyclic_insertion}. For the third, take $r=n, a_1=\cdots=a_{2n+1}=m$ in Corollary \ref{cor:sym_cyclic_insertion}.
\end{proof}

The following formula is due to Zagier.
\begin{Thm}[Zagier {\cite[Theorems 1 and 4]{za2}}]
For nonnegative integers $n,m$,
\begin{align*}
\zeta(\{2\}^n,3,\{2\}^m)&=2\sum_{j=1}^{n+m+1}(-1)^j\left(\binom{2j}{2n+2}-(1-2^{-2j})\binom{2j}{2m+1}\right)\zeta(\{2\}^{n+m+1-j})\zeta(2j+1)\\
\zeta^{\star}(\{2\}^n,3,\{2\}^m)&=-2\sum_{j=1}^{n+m+1}\left(\binom{2j}{2n}-\delta_{j,n}-(1-2^{-2j})\binom{2j}{2m+1}\right)\zeta^{\star}(\{2\}^{n+m+1-j})\zeta(2j+1).
\end{align*}

\end{Thm}

We restate Murakami's analogue of Zagier's formula for multiple $t$-values.
\begin{Thm}[Murakami {\cite[Theorem 3]{murak}}]
For nonnegative integers $n,m$,
\begin{align*}
\zeta_{\od}(\{2\}^n,3,\{2\}^m)&=2\sum_{j=1}^{n+m+1}(-1)^{j-1}\left(\binom{2j}{2n+1}+(1-2^{-2j})\binom{2j}{2m+1}\right)\zeta_{\od}(\{2\}^{n+m+1-j})\zeta(2j+1).
\end{align*}

\end{Thm}

Let $\bk$ be an index. The $s$- and $\overline{s}$-values introduced by Machida \cite{mac} are related to $\lambda^+,\lambda_{\od}^+$ by
\[
\lambda^+(\bk)=2^{\wt(\bk)-\#\{j;k_j>1\}}s(\bk),\quad \lambda^+_{\od}(\bk)=2^{\wt(\bk)-\#\{j;k_j>1\}}\overline{s}(\bk).
\]
This follows from Theorem \ref{thm:xyz}. Thus Machida's analogue of Zagier's formula takes the following form.
\begin{Thm}[Machida {\cite[Theorems 3.1 and 3.2]{mac}}]\label{thm:lambda_plus}
For nonnegative integers $n,m$,
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\lambda^+(\{2\}^n,1,\{2\}^m)&=-2\delta_{m,0}\frac{\pi^{2n+2m}}{(2n+2m+1)!}\ln 2\\
&\qquad+2\sum_{j=1}^{n+m}(-1)^j\left(\binom{2j}{2n+1}-(1-2^{-2j})\binom{2j}{2m}\right)\frac{\pi^{2n+2m-2j}}{(2n+2m-2j+1)!}\zeta(2j+1)\\
\lambda_{\od}^+(\{2\}^n,1,\{2\}^m)&=-2\delta_{m,0}\frac{\pi^{2n+2m}}{(2n+2m)!}\ln 2\\
&\qquad-2\sum_{j=1}^{n+m}(-1)^j\left(\binom{2j}{2n}+(1-2^{-2j})\binom{2j}{2m}\right)\frac{\pi^{2n+2m-2j}}{(2n+2m-2j)!}\zeta(2j+1),\qquad n\geq 1.
\end{align*}
\endgroup
For $m\geq 1$, we also have
\[
\lambda_{\od}^+(1,\{2\}^m)=\frac{4\pi^{2m}}{(2m)!}\ln 2+4\sum_{j=1}^m(-1)^j(2^{2j}-1)\frac{\pi^{2m-2j}}{(2m-2j)!}\zeta(2j+1)-2(-1)^m(1-2^{-2m})\zeta(2m+1).
\]

\end{Thm}

\begin{Thm}\label{thm:1-2-1}
For nonnegative integers $n,m$, put $k=n+m+2$. Then
\begin{align*}
&\zeta_{\calRS}(\{1\}^n,2,\{1\}^m)\\
&=\sum_{j=0}^m\frac{(-1)^j(-2\pi i)^{m-j}}{(m+1-j)!}\binom{n+j+1}j\zeta(n+j+2)+(-1)^m\sum_{j=0}^n\frac{(-2\pi i)^{n-j}}{(n+1-j)!}\binom{m+j+1}j\zeta(m+j+2)\\
&\xi_{\calRS}(\{1\}^n,2,\{1\}^m)\\
&=\frac{(-1)^n-(-1)^m}{\pi^2}\zeta_{\od}(n+2)\zeta_{\od}(m+2)-\frac{1+(-1)^k}{\pi^2}\zeta_{\od}(k+2)\\
&\qquad-\frac{2(-1)^n}{\pi^2}\sum_{j=1}^{\lfloor\frac k2\rfloor}\left(\binom{k+1-2j}{n+1}+\binom{k+1-2j}{m+1}\right)\zeta_{\od}(2j)\zeta(k+2-2j)\\
&\lambda_{\calRS}(\{1\}^n,2,\{1\}^m)\\
&=\sum_{j=0}^{\lfloor\frac k2\rfloor-1}\frac{(-1)^j(2\pi)^{2j}}{(2j+1)!}\left(\binom{k-2j-1}{n+1}-\binom{k-2j-1}{m+1}\right)\zeta_{\od}(k-2j)\\
&\qquad-(-1)^n\sum_{j=0}^{\lfloor\frac k2\rfloor-1}\frac{(-1)^j(2\pi)^{2j}}{(2j+1)!}\left(\binom{k-2j-1}{n+1}+\binom{k-2j-1}{m+1}\right)\zeta(k-2j)\\
&\qquad-\begin{cases}
\displaystyle\frac{(-1)^{\frac k2}(2\pi)^k}{(k+1)!},&k:\mathrm{even}\\
0,&k:\mathrm{odd}
\end{cases}\\
&\chi_{\calRS}(\{1\}^n,2,\{1\}^m)=\xi_{\calRS}(\{1\}^n,2,\{1\}^m)+\frac{(1+(-1)^n)(1+(-1)^m)}{\pi^2}\zeta_{\od}(n+2)\zeta_{\od}(m+2).
\end{align*}
In particular,
\begin{align*}
\zeta_{\calS}(\{1\}^n,2,\{1\}^m)&=(-1)^m\binom{k}{n+1}\zeta(k)\\
\xi_{\calS}(\{1\}^n,2,\{1\}^m)&=\chi_{\calS}(\{1\}^n,2,\{1\}^m)=\left((-1)^m\binom{k}{n+1}+(2^k-1)(\delta_{n,0}-\delta_{m,0})\right)\zeta(k)\\
\lambda_{\calS}(\{1\}^n,2,\{1\}^m)&=\left((-1)^m\binom{k}{n+1}+(2^{k}-1)\left(\binom{k-1}{n+1}-\binom{k-1}n\right)\right)\zeta(k).
\end{align*}

\end{Thm}

\begin{proof}
For the first equality, consider Hirose's expression \cite[Proposition 4]{hi1} for $\zeta_{\calRS}$,
\begin{align*}
\zeta_{\calRS}(k_1,\dots,k_r)=\sum_{\substack{0\leq a\leq b\leq r\\k_{a+1}=\cdots=k_b=1}}\frac{(-2\pi i)^{b-a}}{(b-a+1)!}(-1)^{k_{b+1}+\cdots+k_r}\zeta^{\sh}(k_1,\dots,k_a)\zeta^{\sh}(k_r,\dots,k_{b+1}),
\end{align*}
substitute $(k_1,\dots,k_r)=(\{1\}^n,2,\{1\}^m)$, and use
\[
\zeta^{\sh}(\{1\}^a,2,\{1\}^b)=(-1)^b\binom{a+b+1}{a+1}\zeta(a+b+2),\qquad a,b\geq 0.
\]
Next, taking $x=\frac 12, u=0$ in Theorem \ref{thm:sym_i-admissible} and using Theorem \ref{thm:sym_i-adm_hyp} (i) gives
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\sum_{0\leq n,m}\xi_{\calRS}(\{1\}^n,2,\{1\}^m)v^nw^m&=\frac{\tan\pi w}{\pi vw}\left(\psi(-w)+\psi\left(\frac 12-v\right)-\psi\left(\frac 12\right)-\psi(v-w)\right)\\
&\qquad+\frac{\tan\pi v}{\pi vw}\left(\psi\left(\frac 12\right)-\psi(1-v)-\psi\left(\frac 12-w\right)+\psi(v-w)\right)\\
\sum_{0\leq n,m}\lambda_{\calRS}(\{1\}^n,2,\{1\}^m)v^nw^m&=\frac{\sin 2\pi w}{2\pi vw}\left(\psi(-w)+\psi\left(\frac 12-w\right)-\psi\left(\frac 12-v-w\right)-\psi(v-w)\right)\\
&\qquad+\frac{\sin 2\pi v}{2\pi vw}\left(-\psi(1-v)-\psi\left(\frac 12+v\right)+\psi\left(\frac 12-v-w\right)+\psi(v-w)\right)\\
\sum_{0\leq n,m}\chi_{\calRS}(\{1\}^n,2,\{1\}^m)v^nw^m&=\sum_{0\leq n,m}\xi_{\calRS}(\{1\}^n,2,\{1\}^m)v^nw^m+\frac{\tan\pi v\tan\pi w}{vw}.
\end{align*}
\endgroup
Comparing the coefficients of $v^nw^m$ proves the desired equalities.
\end{proof}
For odd weights, the evaluation of $\zeta_{\calS}(\{1\}^n,2,\{1\}^m)$ in this theorem appears explicitly in Murahara--Saito \cite[Lemma 2.8]{ms}, and for general weights it appears explicitly in Ono--Sakurada--Seki \cite{oss}.

The parity result for multiple zeta values of depth $2$ was given by Euler and proved by Borwein--Borwein--Girgensohn.
\begin{Thm}[Borwein--Borwein--Girgensohn \cite{bbg}]\label{thm:dep2_parity_result}
Let $n,m\geq 2$ be integers and put $k=n+m$. If $k$ is odd, then
\begin{align*}
\zeta(n,m)&=\frac{1-(-1)^n}{2}\zeta(n)\zeta(m)-\frac{1+(-1)^n\binom kn}{2}\zeta(k)\\
&\qquad+(-1)^n\sum_{j=1}^{\frac{k-3}2}\left(\binom{k-2j-1}{n-1}+\binom{k-2j-1}{m-1}\right)\zeta(2j)\zeta(k-2j).
\end{align*}
Also, for positive integers $n\geq 2$,
\begin{align*}
\zeta(1,n)=\frac 12n\zeta(n+1)-\frac 12\sum_{j=2}^{n-1}\zeta(j)\zeta(n+1-j).
\end{align*}

\end{Thm}

Nakamura--Tasaka proved the parity result for multiple $t$-values of depth $2$. It can be written as follows.

\begin{Thm}[Nakamura--Tasaka {\cite[Proposition 5]{nt}}]\label{thm:od_parity_result}
Let $n,m\geq 2$ be integers and put $k=n+m$. If $k$ is odd, then
\begin{align*}
\zeta_{\od}(n,m)&=-\frac 12\zeta_{\od}(k)+\frac{1-(-1)^n}2\zeta_\od(n)\zeta_\od(m)\\
&\qquad+(-1)^n\sum_{j=1}^{\frac{k-3}2}\left(\binom{k-2j-1}{n-1}+\binom{k-2j-1}{m-1}\right)\zeta_{\od}(2j)\zeta(k-2j).
\end{align*}
Also, for a positive integer $n$,
\[
\zeta_{\od}(1,2n)=2\zeta_{\od}(2n)\ln 2-\frac 12\zeta_{\od}(2n+1)-\sum_{j=1}^{n-1}\zeta_{\od}(2j)\zeta(2n+1-2j).
\]

\end{Thm}

\Needspace{10\baselineskip}
We have the following analogue.
\begin{Thm}\label{thm:var_parity_result}
The following statements hold.
\begin{enumerate}[(i)]
\item Let $n,m\geq 2$ be integers and put $k=n+m$. If $k$ is odd, then
\begin{align*}
\xi(n,m)&=\frac{1-(-1)^n}2\xi(n)\xi(m)-\frac{1+(-1)^n\binom kn}2\zeta(k)-\frac{1+\binom{k-1}n-\binom{k-1}{m}}{2}\zeta_{\od}(k)\\
&\qquad+(-1)^n\sum_{j=1}^{\frac{k-3}2}\left(\binom{k-2j-1}{m-1}+\binom{k-2j-1}{n-1}\right)\xi(2j)\zeta(k-2j)\\
&\qquad+\sum_{j=1}^{\frac{k-3}2}\left(\binom{k-2j-1}{m-1}-\binom{k-2j-1}{n-1}\right)\xi(2j)\zeta_{\od}(k-2j)\\
\lambda(n,m)&=-\frac 12\left(\lambda(k)+(-1)^n\binom kn\zeta(k)\right)+\begin{cases}
-\lambda(n)\zeta_{\od}(m),&n:\mathrm{even}\\
\zeta(n)\lambda(m),&n:\mathrm{odd}
\end{cases}\\
&\qquad+(-1)^n\sum_{j=1}^{\frac{k-3}2}\left(\binom{k-2j-1}{n-1}+\binom{k-2j-1}{m-1}\right)\lambda(2j)\zeta(k-2j)\\
\chi(n,m)&=-\frac 12\left(\lambda(k)+(-1)^n\binom kn\zeta(k)\right)+\begin{cases}
-\chi(n)\zeta_{\od}(m),&n:\mathrm{even}\\
\zeta(n)\chi(m),&n:\mathrm{odd}
\end{cases}\\
&\qquad+(-1)^n\sum_{j=1}^{\frac{k-3}2}\left(\binom{k-2j-1}{n-1}+\binom{k-2j-1}{m-1}\right)\chi(2j)\zeta(k-2j).
\end{align*}
\item For positive integers $n\geq 2$,
\begin{align*}
\xi(1,n)&=\frac 12n\chi(n+1)-\frac 12\sum_{j=2}^{n-1}\xi(j)\xi(n+1-j)\\
\lambda(1,n)&=2^nn\zeta(n+1)-\frac 12\sum_{j=2}^{n-1}\lambda(j)\lambda(n+1-j)\\
\chi(1,n)&=\frac 12n\chi(n+1)-\frac 12\sum_{j=2}^{n-1}\chi(j)\chi(n+1-j).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
We prove (i). For $\xi$, taking $\bk=(n,m), x=\frac 12$ in Proposition \ref{prop:bouillot} gives
\begin{align*}
\widehat{\xi}(n,m;t)=\sum_{j=1}^k\left(\widehat{\xi}_{-j}^{\sh}(n,m)\widehat{\zeta}(j|t)-\widehat{\xi}_{-j}^{\sh,\star}(n,m)\widehat{\zeta}\left(j\bigg|\frac 12+t\right)\right).
\end{align*}
Comparing the constant terms of the Laurent expansions at $t=0$ yields
\begin{align*}
&\xi(n,m)+(-1)^n\xi(n)\xi(m)-\xi(m,n)+(-1)^n\binom kn\zeta(k)+\left(\binom{k-1}{n}-\binom{k-1}{m}\right)\zeta_{\od}(k)\\
&=2\sum_{j=1}^{\frac{k-1}2}\left(\widehat{\xi}_{-2j}^{\sh}(n,m)\zeta(2j)-\widehat{\xi}_{-2j}^{\sh,\star}(n,m)\zeta_{\od}(2j)\right).
\end{align*}
The harmonic relation gives
\[
\xi(m,n)=\xi(n)\xi(m)-\xi(n,m)-\xi(k).
\]
By definition,
\[
\widehat{\xi}_{1-k}^{\sh}(n,m)=\widehat{\xi}_{1-k}^{\sh,\star}(n,m)=0,
\]
and for $1\leq j\leq \frac{k-3}2$,
\begin{align*}
\widehat{\xi}_{-2j}^{\sh}(n,m)=\widehat{\xi}_{-2j}^{\sh,\star}(n,m)&=(-1)^n\left(\binom{k-2j-1}{m-1}+\binom{k-2j-1}{n-1}\right)\zeta(k-2j)\\
&\qquad+\left(\binom{k-2j-1}{m-1}-\binom{k-2j-1}{n-1}\right)\zeta_{\od}(k-2j).
\end{align*}
Solving for $\xi(n,m)$ gives the desired identity. For $\lambda,\chi$, we have, for $n,m\geq 2$,
\begin{align*}
\lambda(n,m)&=\zeta(n,m)-\zeta(n)\zeta_{\od}(m)+\zeta_{\od}^{\star}(m,n)\\
\chi(n,m)&=\zeta(n,m)+(-1)^m\zeta(n)\zeta_{\od}(m)+(-1)^{n+m}\zeta_{\od}(m,n).
\end{align*}
Substituting Theorems \ref{thm:dep2_parity_result} and \ref{thm:od_parity_result} gives the desired equalities. For (ii), the harmonic relation gives, for $f\in\{\xi,\lambda,\chi\}$,
\[
f(1,n)=\sum_{j=1}^{n-1}f(j,n+1-j)-\frac 12\sum_{j=2}^{n-1}f(j)f(n+1-j)+\frac{n-2}2f(n+1),
\]
so the result follows from Corollary \ref{cor:sum_formula} at $x=\frac 12,r=2$.
\end{proof}

Hirose \cite[Theorem 2]{hi3} gave an explicit parity result for multiple zeta values of arbitrary depth. Our argument for the $\xi$ case of Theorem \ref{thm:var_parity_result} is analogous.

Hereafter, $\zeta_{\od}$ is defined for arbitrary indices by harmonic regularization with $\zeta_{\od}(1)=2\ln 2$. We also adopt the convention $\zeta(0)\coloneqq\lambda(0)\coloneqq-\frac 12$.

The following is an analogue of Zagier's formula \cite{za2}.
\begin{Thm}[Zagier-type formulas]
The following statements hold.
\begin{enumerate}[(i)]
\item For nonnegative integers $n,m$,
\begin{align*}
\xi(\{2\}^n,3,\{2\}^m)
&=\frac{4(-1)^{n+m+1}}{\pi^2}\sum_{j=1}^{m+n+1}\left(\binom{2j}{2n+2}+\binom{2j}{2m+1}\right)\zeta_{\od}(2n+2m+4-2j)\zeta(2j+1)\\
&\qquad+\frac{4(-1)^{n+m}}{\pi^2}\zeta_{\od}(2n+3)\zeta_{\od}(2m+2)\\
\lambda(\{2\}^n,3,\{2\}^m)&=\frac{4(-1)^{n+m+1}}{\pi^2}\sum_{j=1}^{m+n+1}\left(\binom{2j}{2n+2}+\binom{2j}{2m+1}\right)\zeta_{\od}(2n+2m+4-2j)\zeta(2j+1)\\
\chi(\{2\}^n,3,\{2\}^m)&=2\sum_{j=1}^{n+m+1}(-1)^j\left(\binom{2j}{2n+2}+\binom{2j}{2m+1}\right)\frac{(2\pi)^{2n+2m+2-2j}}{(2n+2m+3-2j)!}\zeta(2j+1).
\end{align*}

\item For nonnegative integers $n,m$,
\begin{align*}
\xi^{\star}(\{2\}^n,3,\{2\}^m)&=\lambda^{\star}(\{2\}^n,3,\{2\}^m),\qquad n\geq 1\\
\lambda^{\star}(\{2\}^n,3,\{2\}^m)&=4\sum_{j=1}^{n+m+1}\left(\binom{2j}{2n}-\delta_{j,n}+\binom{2j}{2m+1}\right)\zeta(2n+2m+2-2j)\zeta(2j+1)\\
\chi^{\star}(\{2\}^n,3,\{2\}^m)&=4\sum_{j=1}^{n+m+1}\left(\binom{2j}{2n}-\delta_{j,n}+\binom{2j}{2m+1}\right)\lambda(2n+2m+2-2j)\zeta(2j+1).
\end{align*}
Moreover, when $k=2m+3$,
\begin{align*}
\xi^{\star}(3,\{2\}^m)&=2\zeta_{\od}(k)-2k\zeta(k)+4\sum_{j=1}^m\zeta(2j)\lambda(k-2j).
\end{align*}

\item For positive integers $n,m$,
\begin{align*}
\xi^{\star}(\{2\}^n,1,\{2\}^{m})&=\lambda^{\star}(\{2\}^n,1,\{2\}^{m})\\
\lambda^{\star}(\{2\}^n,1,\{2\}^{m})&=-4\sum_{j=1}^{n+m}\left(\binom{2j}{2n-1}+\binom{2j}{2m}\right)\zeta(2n+2m-2j)\zeta(2j+1)\\
\chi^{\star}(\{2\}^n,1,\{2\}^{m})&=4\lambda(2n)\zeta_{\od}(2m+1)-4\sum_{j=1}^{n+m}\left(\binom{2j}{2n-1}+\binom{2j}{2m}\right)\lambda(2n+2m-2j)\zeta(2j+1).
\end{align*}

Moreover, for every positive integer $m$, we have, with $k=2m+1$,
\begin{align*}
\xi^{\star}(1,\{2\}^{m})&=\lambda^{\star}(1,\{2\}^{m})=2\zeta(k),\quad\chi^{\star}(1,\{2\}^m)=2\lambda(k).
\end{align*}

\item For nonnegative integers $n,m$, put $k=n+m+1$. Then
\begin{align*}
\xi_{\calS}(\{2\}^n,3,\{2\}^m)&=2(-1)^{k}\left(\binom{2k}{2n+2}-\binom{2k}{2m+2}+(\delta_{n,0}-\delta_{m,0})(2^{2k+1}-1)\right)\zeta(2k+1)\\
\lambda_{\calS}(\{2\}^n,3,\{2\}^m)&=\chi_{\calS}(\{2\}^n,3,\{2\}^m)\\
&=\zeta_{\calS}(\{2\}^n,3,\{2\}^m)=2(-1)^{k}\left(\binom{2k}{2n+2}-\binom{2k}{2m+2}\right)\zeta(2k+1).
\end{align*}

\item For nonnegative integers $n,m$ with $n+m\geq 1$, put $k=n+m$. Then
\begin{align*}
\xi_{\calS}(\{2\}^n,1,\{2\}^m)
&=\lambda_{\calS}(\{2\}^n,1,\{2\}^m)\\
&=\chi_{\calS}(\{2\}^n,1,\{2\}^m)=2(-1)^{k}\left(\binom{2k}{2n+1}-\binom{2k}{2m+1}\right)\zeta(2k+1)\\
\zeta_{\calS}(\{2\}^n,1,\{2\}^m)&=2(-1)^{k+1}(1-2^{-2k})\left(\binom{2k}{2n+1}-\binom{2k}{2m+1}\right)\zeta(2k+1).
\end{align*}

\end{enumerate}
\end{Thm}

\begin{proof}
For the first two equalities in (i), Corollary \ref{cor:alt_two-one_formula} (i) and duality give
\[
\xi(\{2\}^n,3,\{2\}^m)=\frac{(-1)^{n+m}}{\pi^2}\zeta_{\od}^{\sharp}(2n+3,2m+2),\quad \lambda(\{2\}^n,3,\{2\}^m)=\frac{(-1)^{n+m+1}}{\pi^2}\zeta_{\od}^{\sharp}(2n+2,2m+3)
\]
and Theorem \ref{thm:od_parity_result} now proves the equalities. For the third, Theorem \ref{thm:sym_block_transform} gives
\begin{align*}
\chi(\{2\}^n,3,\{2\}^m)&=(-1)^{n+m+1}(2\zeta_{\calRS}(\{1\}^{2n+1},2,\{1\}^{2m})+\zeta_{\calRS}(\{1\}^{2n+2m+3}))\\
&=(-1)^{n+m+1}2\Re\,\zeta_{\calRS}(\{1\}^{2n+1},2,\{1\}^{2m}).
\end{align*}
The second step uses the fact that the left-hand side is real and the following consequence of duality,
\[
\Re\,\zeta_{\calRS}(\{1\}^{2n+2m+3})=0.
\]
Substitution of the first identity in Theorem \ref{thm:1-2-1} proves the claim. For the formulas for $\lambda^\star,\chi^\star$ in (ii) and (iii), write $\lambda^{\sharp}(\bk)\coloneqq \lambda(\bk^{\sharp})$. By Theorem \ref{thm:lam_two-one_formula} and Corollary \ref{cor:alt_two-one_formula} (ii), for nonnegative integers $n,m$,
\begin{align*}
\lambda^{\star}(\{2\}^n,3,\{2\}^m)&=-\zeta^{\sharp}(2n+1,2m+2)\\
\lambda^{\star}(\{2\}^n,1,\{2\}^m)&=-\zeta^{\sharp}(2n,2m+1),\qquad n,m\geq 1\\
\lambda^{\star}(1,\{2\}^m)&=2\zeta(2m+1),\qquad m\geq 1\\
\chi^{\star}(\{2\}^n,3,\{2\}^m)&=-\zeta_{\ev,\calK}^{\sharp}(2n+1,2m+2)=-\lambda^{\sharp}(2n+1,2m+2),\qquad n\geq 1\\
\chi^{\star}(3,\{2\}^m)&=-\zeta_{\ev,\calK}^{\sharp}(1,2m+2)\\
\chi^{\star}(\{2\}^n,1,\{2\}^m)&=-\zeta_{\ev,\calK}^{\sharp}(2n,2m+1)=-\lambda^{\sharp}(2n,2m+1),\qquad n,m\geq 1\\
\chi^{\star}(1,\{2\}^m)&=2\lambda(2m+1),\qquad m\geq 1.
\end{align*}
We also have
\begin{align*}
\zeta_{\ev,\calK}(1,2m+2)&=\zeta(1,2m+2)+\zeta_{\od}(1)\zeta_{\od}(2m+2)-\zeta_{\od}(1,2m+2).
\end{align*}
Applying Theorems \ref{thm:dep2_parity_result}, \ref{thm:od_parity_result}, and \ref{thm:var_parity_result} (i) proves the stated formulas. For $\xi^{\star}$, Proposition \ref{prop:xi_lambda} (i) gives
\begin{align*}
\xi^{\star}(\{2\}^n,3,\{2\}^m)&=\lambda^{\star}(\{2\}^n,3,\{2\}^m),\qquad n\geq 1\\
\xi^{\star}(\{2\}^n,1,\{2\}^m)&=\lambda^{\star}(\{2\}^n,1,\{2\}^m),\qquad m\geq 1
\end{align*}
and the antipode relation, together with
Proposition \ref{prop:2k_fold} and (i), gives
\begin{align*}
\xi^{\star}(3,\{2\}^m)-\lambda^{\star}(3,\{2\}^m)
&=\sum_{j=0}^m(-1)^{m-j}\xi^{\star}(\{2\}^j)\xi(\{2\}^{m-j},3)-\sum_{j=0}^m(-1)^{m-j}\lambda^{\star}(\{2\}^j)\lambda(\{2\}^{m-j},3)\\
&=\sum_{j=0}^m(-1)^{m-j}\lambda^{\star}(\{2\}^j)(\xi(\{2\}^{m-j},3)-\lambda(\{2\}^{m-j},3))\\
&=2\zeta_{\od}(2m+3)-4\sum_{j=1}^m\zeta(2j)\zeta_{\od}(2m-2j+3).
\end{align*}
These equalities give the desired formulas. The last two equalities use the fact that Proposition \ref{prop:2k_fold} and Theorem \ref{thm:lam_two-one_formula} give, for a positive integer $j$,
\[
\xi^{\star}(\{2\}^j)=\lambda^{\star}(\{2\}^j)=-2\zeta(2j)
\]
and that (i) gives, for a nonnegative integer $j$,
\[
(-1)^j(\xi(\{2\}^j,3)-\lambda(\{2\}^j,3))=2\zeta_{\od}(2j+3).
\]
For $\xi_{\calS}$ in (iv), the definition and the congruence
\[
\xi(\{2\}^j)\equiv \delta_{j,0}\pmod{\pi^2}
\]
give
\begin{align*}
\xi_{\calS}(\{2\}^n,3,\{2\}^m)&=\sum_{j=0}^m\xi(\{2\}^n,3,\{2\}^j)\xi(\{2\}^{m-j})-\sum_{j=0}^n\xi(\{2\}^{n-j})\xi(\{2\}^m,3,\{2\}^j)\\
&\equiv \xi(\{2\}^n,3,\{2\}^m)-\xi(\{2\}^m,3,\{2\}^n)\pmod{\pi^2},
\end{align*}
so the result follows from (i). The remaining cases follow because $\lambda_{\calS}=\chi_{\calS}=\zeta_{\calS}$ for indices of maximal height and by the evaluation of Ono--Sakurada--Seki \cite[Theorem 3.10, (3.17)]{oss},
\begin{align*}
\zeta_{\calS}(\{2\}^n,3,\{2\}^m)=2(-1)^k\left(\binom{2k}{2n+2}-\binom{2k}{2m+2}\right)\zeta(2k+1),\qquad k=n+m+1.
\end{align*}
We now prove (v). The case of $\zeta_{\calS}$ is due to Ono--Sakurada--Seki \cite[Theorem 3.11, (3.19)]{oss}. For the remaining cases, $\lambda_{\calS}=\chi_{\calS}$ on indices without consecutive $1$'s, so Corollary \ref{cor:xi_chi_sym} gives
\[
\xi_{\calS}(\{2\}^n,1,\{2\}^m)=\lambda_{\calS}(\{2\}^n,1,\{2\}^m)=\chi_{\calS}(\{2\}^n,1,\{2\}^m).
\]
By definition,
\begin{align*}
\lambda_{\calS}(\{2\}^n,1,\{2\}^m)&=\sum_{j=0}^m\lambda^+(\{2\}^n,1,\{2\}^j)\lambda^+(\{2\}^{m-j})-\sum_{j=0}^n\lambda^+(\{2\}^{n-j})\lambda^+(\{2\}^m,1,\{2\}^j).
\end{align*}
Evaluating this expression by Theorem \ref{thm:lambda_plus}, we see that the coefficients of $\ln 2$ cancel. For a nonnegative integer $j$, we have
\[
\lambda^+(\{2\}^j)=\zeta(\{2\}^j)=\delta_{j,0}\pmod{\pi^2},
\]
which gives the desired equality.
\end{proof}

The following is a specialization of a result of Li--Wang.
\begin{Lem}[Li--Wang {\cite[Propositions 2.6 and 2.7]{lw}}]\label{lem:li-wang}
Let $t,u$ be indeterminates and $k,l$ positive integers. As formal power series in $u$,
\begin{align*}
S^t\left(\frac 1{1-z_k u}z_l\right)&=\frac 1{1-(1-t)z_ku}z_l\frac 1{1+tz_ku}*S\left(\frac 1{1-tz_ku}\right)\\
S^t\left(z_l\frac 1{1-z_k u}\right)&=\frac 1{1+tz_ku}z_l\frac 1{1-(1-t)z_ku}*S\left(\frac 1{1-tz_ku}\right).
\end{align*}

\end{Lem}

The following result is due to Muneta.
\begin{Lem}[Muneta {\cite[Theorem 6]{mun}}]\label{lem:muneta}
For a nonnegative integer $n$ and positive integers $a,b$,
\begin{align*}
(\{a,b\}^n)^{\star}&=\sum_{j=0}^n(\{a,b\}^j)*(\{a+b\}^{n-j})^{\star}\\
(\{a,b\}^n,a)^{\star}&=\sum_{j=0}^n(\{a,b\}^j,a)*(\{a+b\}^{n-j})^{\star}.
\end{align*}

\end{Lem}

The following is a restatement of a formula of Charlton.
\begin{Thm}[Charlton {\cite[Corollary 3.1, $m=0$]{c4}}]
For a positive integer $n$ and positive odd integers $a,b$ with $\max\{a,b\}\geq 3$,
\begin{align*}
\Re\,\zeta_{\calRS}(\{a,b\}^n)&=(-1)^n\zeta(\{a+b\}^n).
\end{align*}

\end{Thm}

We have the following analogue.
\begin{Thm}
For a positive integer $n$ and positive odd integers $a,b$ with $\max\{a,b\}\geq 3$,
\begin{align*}
\xi_{\calRS}(\{a,b\}^n)&=(-1)^n\xi(\{a+b\}^n)\\
\lambda_{\calRS}(\{a,b\}^n)=\chi_{\calRS}(\{a,b\}^n)&=(-1)^n\zeta(\{a+b\}^n).
\end{align*}

\end{Thm}

\begin{proof}
Put $f\in\{\xi,\lambda,\chi\}$. Since $f_{\calRS}$ satisfies the harmonic relation when one index has maximal height, Lemma \ref{lem:muneta} gives
\begin{align*}
f_{\calRS}^{\star}(\{a,b\}^n)&=\sum_{j=0}^nf_{\calRS}(\{a,b\}^j)f_{\calRS}^{\star}(\{a+b\}^{n-j}).
\end{align*}
On indices without consecutive $1$'s, we have $\lambda_{\calRS}=\chi_{\calRS}$. Hence the antipode relation gives
\[
\sum_{i=0}^nf_{\calRS}(\{a,b\}^i)f^{\star}_{\calRS}(\{b,a\}^{n-i})-\sum_{i=0}^{n-1}f_{\calRS}(\{a,b\}^i,a)f^{\star}_{\calRS}(\{b,a\}^{n-1-i},b)=\delta_{n,0},
\]
and the reversal formula gives $f_{\calRS}(\{a,b\}^i,a)=0,\quad f^{\star}_{\calRS}(\{b,a\}^{n-i})=f^{\star}_{\calRS}(\{a,b\}^{n-i})$, so that
\[
\sum_{i=0}^nf_{\calRS}(\{a,b\}^i)f^{\star}_{\calRS}(\{a,b\}^{n-i})=\delta_{n,0}.
\]
Substituting the first formula of this proof gives
\begin{align*}
\sum_{\substack{0\leq i,j,k\\i+j+k=n}}f_{\calRS}(\{a,b\}^i)f_{\calRS}(\{a,b\}^j)f_{\calRS}^\star(\{a+b\}^k)=\delta_{n,0}.
\end{align*}
Passing to generating functions, we obtain
\begin{align*}
\left(\sum_{0\leq n}f_{\calRS}(\{a,b\}^n)t^n\right)^2\left(\sum_{0\leq n}f_{\calRS}^\star(\{a+b\}^n)t^n\right)=1.
\end{align*}
Since $(\{a+b\}^n)$ is an index of maximal height, the antipode relation gives
\begin{align*}
\left(\sum_{0\leq n}f_{\calRS}(\{a,b\}^n)t^n\right)^2&=\sum_{0\leq n}f_{\calRS}(\{a+b\}^n)(-t)^n=\begin{cases}
\left(\sum_{0\leq n}\xi(\{a+b\}^n)(-t)^n\right)^2,&f=\xi\\
\left(\sum_{0\leq n}\zeta(\{a+b\}^n)(-t)^n\right)^2,&f\in\{\lambda,\chi\}
\end{cases}.
\end{align*}
The constant term on both sides is $1$, which determines the square root uniquely and proves the equality.
\end{proof}

\begin{Thm}
Let $a,b,n$ be nonnegative integers. Suppose that $n$ is odd or that $a,b$ have the same parity. Put
\[
k\coloneqq (a+b+4)n+a+b+2.
\]
Then
\begin{align*}
\Re\,\zeta_{\calRS}(\{\{1\}^a,2,\{1\}^b,2\}^n,\{1\}^a,2,\{1\}^b)=\lambda_{\calRS}(\{\{1\}^a,2,\{1\}^b,2\}^n,\{1\}^a,2,\{1\}^b)&=\frac{(-1)^{\frac k2+1}(2\pi)^k}{2(k+1)!(n+1)}\\
\xi_{\calS}(\{\{1\}^a,2,\{1\}^b,2\}^n,\{1\}^a,2,\{1\}^b)=\chi_{\calS}(\{\{1\}^a,2,\{1\}^b,2\}^n,\{1\}^a,2,\{1\}^b)&=0.
\end{align*}

\end{Thm}

\begin{proof}
We first prove the following equality for $\Re\,\zeta_{\calRS}$.
\[
\Re\,\zeta_{\calRS}(\{\{1\}^a,2,\{1\}^b,2\}^n,\{1\}^a,2,\{1\}^b)=\frac{(-1)^{\frac k2+1}(2\pi)^k}{2(k+1)!(n+1)}.
\]
Taking $\bk=(\{a+2,b+2\}^{n+1})$ in the second equality of Corollary \ref{cor:lamrs_cyclic} and taking real parts gives
\begin{align*}
&(n+1)\Re\,\zeta_{\calRS}(({}_{\down}(\{a+2,b+2\}^{n+1})_{\down})^{\vee})+(n+1)\Re\,\zeta_{\calRS}(({}_{\down}(\{b+2,a+2\}^{n+1})_{\down})^{\vee})\\
&=-\Re\zeta_{\calRS}(\{1\}^k)=\frac{(-1)^{\frac k2+1}(2\pi)^k}{(k+1)!}.
\end{align*}
The hypothesis implies that $k$ is even, so the reversal formula gives
\[
\Re\,\zeta_{\calRS}(({}_{\down}(\{b+2,a+2\}^{n+1})_{\down})^{\vee})=\Re\,\zeta_{\calRS}(({}_{\down}(\{a+2,b+2\}^{n+1})_{\down})^{\vee}).
\]
Substitution and division by $2(n+1)$ yield
\begin{align*}
\Re\,\zeta_{\calRS}(({}_{\down}(\{a+2,b+2\}^{n+1})_{\down})^{\vee})&=\frac{(-1)^{\frac k2+1}(2\pi)^k}{2(k+1)!(n+1)}.
\end{align*}
Since $({}_{\down}(\{a+2,b+2\}^{n+1})_{\down})^{\vee}=(\{\{1\}^a,2,\{1\}^b,2\}^n,\{1\}^a,2,\{1\}^b)$, this is the desired equality. The formula for $\lambda_{\calRS}$ follows similarly from the first equality of Corollary \ref{cor:lamrs_cyclic}, and that for $\xi_\calS,\chi_\calS$ from the latter formula of Theorem \ref{thm:special_vee_duality} (ii).
\end{proof}

For indices $\bk,\bl$ and positive integers $k,l$, let $\ish$ be defined recursively by
\begin{align*}
\varnothing\ish \bk&=\bk\ish \varnothing=\bk\\
(\bk,k)\ish(\bl,l)&=(\bk\ish(\bl,l),k)+((\bk,k)\ish \bl,l).
\end{align*}
Charlton proved the following Bowman--Bradley-type theorem. We state a special case in our notation.

\begin{Thm}[Charlton {\cite[Corollary 3.1]{c4}}]
For nonnegative integers $n,m$, positive odd integers $a,b$ with $\max\{a,b\}\geq 3$, and a positive even integer $c$,
\begin{align*}
\Re\,\zeta_{\calRS}(\{a,b\}^n\ish \{c\}^m)=(-1)^n\sum_{i=0}^{\lfloor\frac m2\rfloor}2^{m-2i}\zeta(\{a+b\}^n\ish \{c\}^{m-2i}\ish \{2c\}^i).
\end{align*}

\end{Thm}

In particular, for nonnegative integers $n,m$, at least one of which is positive,
\begin{align*}
\zeta_{\calS}(\{1,3\}^n\ish \{2\}^m)=0.
\end{align*}
Ono--Sakurada--Seki \cite{oss} gave a refinement of this equality. We conjecture a different refinement.

\begin{Conj}
Let $f\in\{\zeta,\xi,\lambda,\chi\}$. For nonnegative integers $n,m,r$,
\begin{align*}
\Re\,f_{\calRS}(\{1,3\}^n\ish\{2\}^m,\{2\}^r)&\in\mathcal{R}_{4n+2m+2r}\\
\Re\,f_{\calRS}((\{1,3\}^n,1)\ish \{2\}^m,\{2\}^r)&\in\calR_{4n+2m+2r+1}.
\end{align*}

\end{Conj}

We conjecture the following analogue of the Bowman--Bradley-type theorem.
\begin{Conj}\label{conj:112111212}
Let $f\in\{\zeta,\xi,\lambda,\chi\}$. For nonnegative integers $n,a,b$,
\begin{align*}
f^{\star}((((\{3,5\}^n,3)\ish \{2\}^a\ish\{4\}^b)^{\vee})_{\up})&\in \QQ\pi^{8n+2a+4b+4}\\
f^{\star}(((\{3,5\}^n\ish \{2\}^a\ish\{4\}^b)^{\vee})_{\up})&\in \calR_{8n+2a+4b+1},\qquad n+a+b>0.
\end{align*}
In particular, when $a=b=0$,
\begin{align*}
f^{\star}(1,1,2,\{1,1,1,2,1,2\}^n)&\in\QQ\pi^{8n+4}\\
f^{\star}(1,\{1,2,1,1,1,2\}^n)&\in\calR_{8n+1},\qquad n>0.
\end{align*}

\end{Conj}
In particular, the assertion
\[
\zeta^{\star}(1,1,2,\{1,1,1,2,1,2\}^n)\in\pi^{8n+4}\QQ
\]
was proved by Charlton--Radchenko, as reported in Charlton's lecture notes \cite{c6}, which also give a conjectural explicit formula for its generating function. For
\[
\zeta^{\star}(1,\{1,2,1,1,1,2\}^n)
\]
the author's slides \cite{mae4} give a more precise conjecture. The following result, related to Conjecture \ref{conj:112111212}, was presented in \cite{mae4}.
\begin{Thm}\label{thm:vee_bowman-bradley}
For a nonnegative integer $n$,
\begin{align*}
\sum_{k=0}^{\lfloor\frac n2\rfloor}\zeta^{\star}((((\{3,5\}^k,3)\ish\{4\}^{n-2k})^{\vee})_{\up})&=2^{n+1}\sum_{k=0}^{n+1}\zeta(\{1,3\}^k)\zeta^{\star}(\{1,3\}^{n+1-k})\in\QQ\pi^{4n+4}\\
\sum_{k=0}^{\lfloor\frac n2\rfloor}\zeta^{\star}(((2,(\{3,5\}^k,3)\ish\{4\}^{n-2k})^{\vee})_{\up})&=2^{n+1}\sum_{k=0}^{n}\zeta(3,\{1,3\}^k)\zeta^{\star}(3,\{1,3\}^{n-k})\in\calR_{4n+6}.
\end{align*}

\end{Thm}

The proof is given in Section \ref{subsec:alt_descent}. Charlton--Hoffman--Sato \cite[Proposition 2.1]{chs} proved that for nonnegative integers $n,m$,
\[
\zeta^{\sharp}(1,\{\{1\}^n,3\}^m,\{1\}^n,2)\in\calR_{(n+3)(m+1)}
\]
and that, in particular, this value belongs to $\QQ\pi^{(n+3)(m+1)}$ when $n$ is odd. We give an analogue.
\begin{Prop}\label{prop:sharp_values}
For nonnegative integers $n,m$,
\begin{align*}
\zeta^{\sharp}(1,\{\{1\}^n,3\}^m)&=(n+3)\zeta((n+3)m+1)\\
\zeta_{\od}^{\sharp}(2,\{\{1\}^n,3\}^m,\{1\}^n,2)&=(n+3)\zeta_{\od}((n+3)(m+1)+1).
\end{align*}

\end{Prop}

\begin{proof}
The first equality is immediate when $m=0$. When $m\geq 1$, Zhao's two-one formula \cite{z} gives
\[
\zeta^{\sharp}(1,\{\{1\}^n,3\}^m)=\zeta^\star(1,\{\{1\}^{n+1},2\}^m)
\]
and the evaluation of Ohno--Wakabayashi \cite[Example (b)]{ow} gives
\[
\zeta^\star(1,\{\{1\}^{n+1},2\}^m)=(n+3)\zeta((n+3)m+1).
\]
This proves the first equality. The second follows by taking $(k_1,\dots,k_r)=(\{n+3\}^{m+1})$ in Corollary \ref{cor:od_cyclic} and dividing both sides by $m+1$.
\end{proof}

In particular, taking $n=0$ gives $\zeta^{\sharp}_{\od}(2,\{3\}^m,2)=3\zeta_{\od}(3m+4)$.

\subsection{Algebraic structure}\label{subsec:special_algebra}

For nonnegative integers $k,d$, denote by $\calF_d\calZ_k^{(2)}$ the space spanned by alternating multiple zeta values at admissible signed indices of weight $k$ and depth at most $d$. Set $\calF_{-1}\calZ_k^{(2)}\coloneqq 0$.

We restate a result of Machida.
\begin{Thm}[Machida {\cite[Theorem 1.1]{mac}}]
For a nonnegative integer $k$,
\begin{align*}
\mathcal{Z}_k^{(2)}=\mathrm{span}_\QQ\{\lambda^+(k_1,\dots,k_r);r\geq 0, k_1,\dots,k_r\in\{1,2\}, k_1+\cdots+k_r=k\}.
\end{align*}

\end{Thm}

We conjecture the following analogue.

\begin{Conj}
Let $f\in\{\lambda_{\od}^+,\chi^+\}$. For a nonnegative integer $k$,
\begin{align*}
\mathcal{Z}_k^{(2)}&=\mathrm{span}_\QQ\{f(k_1,\dots,k_r);r\geq 0, k_1,\dots,k_r\in\{1,2\}, k_1+\cdots+k_r=k\}.
\end{align*}

\end{Conj}

This conjecture is based on rank computations through weight $12$ using the Data Mine \cite{bbv}. Hirose--Sato proved the following result on generators of $\calZ_k^{(2)}$.
\begin{Thm}[Hirose--Sato {\cite[Theorem 3.2]{hs3}}]\label{thm:hirose-sato}
For nonnegative integers $k,d$,
\begin{align*}
\calF_d\mathcal{Z}_k^{(2)}=\mathrm{span}_\QQ\{\overline{\zeta}(k_1,\dots,k_r);k_1\geq 1, k_2,\dots,k_r\geq 1:\mathrm{odd},  k_1+\cdots+k_r=k, 0\leq r\leq  d\}.
\end{align*}

\end{Thm}

We may rewrite this as follows.
\begin{Thm}
For nonnegative integers $k,d$,
\[
\calF_d\mathcal{Z}_k^{(2)}
=\mathrm{span}_\QQ
\left\{
\lambda^{+,\star}(k_1,\dots,k_r)\,;\;
\begin{aligned}
&r\geq 0,\quad k_1,\dots,k_r\in\{1,2\},\quad k_1+\cdots+k_r=k,\\
&\#\{1\leq i\leq r;k_i=1\}+\delta_{k_1,2}\leq d
\end{aligned}
\right\}.
\]
For the empty index we use the convention $\delta_{k_1,2}\coloneqq 0$.
\end{Thm}

\begin{proof}
By the definition of $\mu^{-1}$, for an index $\bk=(k_1,\dots,k_r)$ with entries in $\{1,2\}$,
\[
\dep(\mu^{-1}(\bk))=\#\{i;k_i=1\}+\delta_{k_1,2}.
\]
Moreover, $\mu^{-1}$ gives a bijection from these indices to those whose entries other than the first are all odd. By Theorem \ref{thm:plus_two-one_formula},
\[
\lambda^{+,\star}(\mu(\bk))=(-1)^{\wt(\bk)-\dep(\bk)}\overline{\zeta}^{\sharp}(\bk)
\]
and
\[
\overline{\zeta}^{\sharp}(\bk)-2^{\dep(\bk)}\overline{\zeta}(\bk)\in\mathcal{F}_{\dep(\bk)-1}\mathcal{Z}_{\wt(\bk)}^{(2)}.
\]
Hence Theorem \ref{thm:hirose-sato} and induction on the depth give the equality.
\end{proof}

We conjecture the following analogue.
\begin{Conj}
Let $f\in\{\lambda_{\od}^+,\chi^+\}$. For a nonnegative integer $k$,
\begin{align*}
\mathcal{Z}_k^{(2)}&=\mathrm{span}_\QQ\{f^\star(k_1,\dots,k_r);r\geq 0, k_1,\dots,k_r\in\{1,2\}, k_1+\cdots+k_r=k\}.
\end{align*}

\end{Conj}
This conjecture is based on rank computations through weight $12$ using the Data Mine \cite{bbv}. For an index $\bk$, denote by $\xi^*(\bk)$ the harmonic regularization of $\xi(\bk)$ satisfying $\xi^*(1)=0$. For an admissible index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $n$, we extend the definition by the following identity of formal power series in $t$.
\begin{align*}
\sum_{0\leq m}\xi^*(X^nYX^{k_1-1}\cdots YX^{k_r-1}Y^m)t^m
&\coloneqq \left(\sum_{0\leq m}\xi^{\sh}(X^nYX^{k_1-1}\cdots YX^{k_r-1}Y^m)t^m\right)\sum_{0\leq m}\xi^*(\{1\}^m)t^m.
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$, write
\[
\xi_n^*(\bk)\coloneqq\xi^*(X^nYX^{k_1-1}\cdots YX^{k_r-1})
\]
and set
\[
\xi^*(\bk;t)\coloneqq \sum_{0\leq n}t^n\xi^*_n(\bk).
\]
This satisfies the harmonic relation and the identity
\[
\xi^*(1;t)=\sum_{0\leq n}\left(\frac 1{n+1+t}+\frac 1{n+\frac 12+t}-\frac 1{n+1}-\frac 1{n+\frac 12}\right)
\]
and hence gives the harmonic regularization of $\xi(\bk;t)$ with that choice of value at depth one.

\begin{Thm}\label{thm:generate}
The following statements hold.
\begin{enumerate}[(i)]
\item For a nonnegative integer $k$ and $f\in\{\xi,\lambda,\chi\}$,
\begin{align*}
\calZ_k^f=\calZ_{\calRS,k}^f=\calZ_k.
\end{align*}

\item Let $k$ be a nonnegative integer. For a word $w\in\mathfrak{H}$ of degree $k$,
\[
\xi^{\sh}(w),\xi^*(w),\lambda^{\sh}(w),\chi^{\sh}(w)\in \mathcal{Z}_k.
\]

\end{enumerate}
\end{Thm}

\begin{proof}
We have $\calZ_k^\xi=\calZ_k^\lambda=\calZ_k$ by Corollary \ref{cor:block_transform}. The second equality of Theorem \ref{thm:sym_block_transform} gives $\mathcal{Z}_k\subset \calZ_{\calRS,k}^\lambda$. For an index $(k_1,\dots,k_r)$ of weight $k$, put $w=Y(2X+Y)^{k_1-1}\cdots Y(2X+Y)^{k_r-1}$. If $r$ is even, then
\[
\lambda_{\calRS}(w)\in\calZ_k.
\]
If $r$ is odd, then $\phi(w)=-w$, so duality gives $\lambda_{\calRS}(w)=0$. Hence $\mathcal{Z}_k=\calZ_{\calRS,k}^\lambda$. Hirose \cite[Proposition 16]{hi1} showed that
\[
\calZ_{\calRS,k}=\calZ_k\oplus \pi i\calZ_{k-1}.
\]
Thus in weight $k$ the values $\Re\,\zeta_{\calRS}, \Im\,\zeta_{\calRS}$ span $\calZ_k, \pi\calZ_{k-1}$, respectively. As above, Theorems \ref{thm:sym_block_transform} and \ref{thm:second_sym_block_transform} now give
\[
\calZ_k^{\chi}=\calZ_{\calRS,k}^{\chi}=\calZ_k.
\]
Finally, duality gives $\calZ_{\calRS,k}^{\xi}=\calZ_{\calRS,k}^{\chi}$, proving (i). For (ii), we first show that $\xi^{\sh}(w)\in\calZ_k$. By the harmonic relation and (i), $\xi^*(\{1\}^n)\in\calZ_n$ for every nonnegative integer $n$. It therefore suffices to show that for every nonnegative integer $n$ and every index $\bk$ of weight $k$,
\[
\xi^*_n(\bk)\in\calZ_{n+k}.
\]
By the harmonic relation, $\xi^*(\bk;t)$ is a polynomial in $\xi^*(-;t)$ at admissible indices of weight at most $k$ and in $\xi^*(1;t)$. Since
\[
\xi^*(1;t)=\sum_{1\leq n}2^{n+1}\zeta(n+1)(-t)^n
\]
it suffices to show, for an admissible index $\bk=(k_1,\dots,k_r)$ of weight $k$, that
\begin{align*}
\xi_n^*(\bk)\in\calZ_{n+k}.
\end{align*}
By duality in Theorem \ref{thm:special_duality},
\[
\xi_n^*(\bk)=\xi^{\sh}(X^nYX^{k_1-1}\cdots YX^{k_r-1})=\lambda^{\sh}(\bk^{\dagger},\{1\}^n).
\]
By Corollary \ref{cor:special_kxy} (ii), for a nonempty admissible index $\bl$,
\[
\sum_{0\leq n}\lambda^{\sh,\star}(\bl,\{1\}^n)t^n=\frac{\Gamma\left(\frac 12+t\right)^2}{\Gamma\left(\frac 12\right)\Gamma\left(\frac 12+2t\right)}\frac{\pi t}{\sin\pi t}\sum_{0\leq n}\lambda^{\star,\sh}(\bl,\{1\}^n)t^n.
\]
The common value of the two ratios
\[
\frac{\Gamma\left(\frac 12+t\right)^2}{\Gamma\left(\frac 12\right)\Gamma\left(\frac 12+2t\right)}=\frac{\Gamma\left(1+2t\right)^3}{\Gamma(1+t)^2\Gamma\left(1+4t\right)}
\]
has coefficients expressible in terms of Riemann zeta values. Moreover, Corollary \ref{cor:special_kxy} (iii) gives, for every nonnegative integer $n$,
\[
\lambda^{\star,\sh}(\bl,\{1\}^n)\in \calZ_{\wt(\bl)+n}.
\]
Comparing the coefficients of $t^n$ therefore gives, for every nonnegative integer $n$,
\[
\lambda^{\sh,\star}(\bl,\{1\}^n)\in\calZ_{\wt(\bl)+n}.
\]
Hence $\lambda^{\sh}(\bl)\in\calZ_{\wt(\bl)}$ for every index $\bl$, giving $\xi^{\sh}(w)\in\calZ_k$. By duality we also obtain $\lambda^{\sh}(w)\in \calZ_k$. We next show that $\chi^{\sh}(w)\in\calZ_k$. By the third formula of Theorem \ref{thm:special_kxy}, for an index $\bk=(k_1,\dots,k_r)$ it suffices to consider
\begin{align*}
\xi_{\calK}(\bk;u,v)=\sum_{i=0}^r(-1)^{r-i}\xi(k_1,\dots,k_i;u)\xi^{\star}(k_r,\dots,k_{i+1};v)
\end{align*}
and show that its coefficient of $u^nv^m$ belongs to $\calZ_{\wt(\bk)+n+m}$. For an index $\bk$, put
\[
\xi^{*,\star}(\bk;t)\coloneqq\xi^*(\bk^\star;t),
\qquad
\xi^{*,\star}(\bk)\coloneqq\xi^{*,\star}(\bk;0).
\]
At the index $(1)$, the two regularizations differ by a constant.
\[
\xi(1;t)=\xi^*(1;t)+2\ln 2.
\]
Consequently, for every admissible index $\bk$,
\begin{align*}
\sum_{0\leq n}\xi^{*}(\bk,\{1\}^n;u)t^n&=4^{-t}\sum_{0\leq n}\xi(\bk,\{1\}^n;u)t^n\\
\sum_{0\leq n}\xi^{*,\star}(\bk,\{1\}^n;v)t^n&=4^{-t}\sum_{0\leq n}\xi^{\star}(\bk,\{1\}^n;v)t^n.
\end{align*}
For admissible indices $\bk,\bl$, multiply the first identity by the second with $\bk$ replaced by $\bl$ and $t$ by $-t$. Comparing coefficients of $t^n$ gives, for every nonnegative integer $n$,
\[
\sum_{i=0}^n(-1)^{n-i}\xi^{*}(\bk,\{1\}^i;u)\xi^{*,\star}(\bl,\{1\}^{n-i};v)=\sum_{i=0}^n(-1)^{n-i}\xi(\bk,\{1\}^i;u)\xi^{\star}(\bl,\{1\}^{n-i};v).
\]
Hence, for a nonempty index $\bk=(k_1,\dots,k_r)$, we can write $\xi_{\calK}$ as
\begin{align*}
\xi_{\calK}(\bk;u,v)=\sum_{i=0}^r(-1)^{r-i}\xi^*(k_1,\dots,k_i;u)\xi^{*,\star}(k_r,\dots,k_{i+1};v).
\end{align*}
By what we have proved, its coefficient of $u^nv^m$ belongs to $\calZ_{\wt(\bk)+n+m}$, as claimed.
\end{proof}

The following result is due to Brown.

\begin{Thm}[Brown {\cite[Theorem 1.1]{br}}]\label{thm:brown}
For a nonnegative integer $k$,
\begin{align*}
\mathcal{Z}_k=\mathrm{span}_\QQ\{\zeta(k_1,\dots,k_r);r\geq 0, k_1,\dots,k_r\in\{2,3\}, k_1+\cdots+k_r=k\}.
\end{align*}

\end{Thm}

We conjecture the following analogue.

\begin{Conj}
For a nonnegative integer $k$,
\begin{align*}
\mathcal{Z}_k=\mathrm{span}_\QQ\{\xi(k_1,\dots,k_r);r\geq 0, k_1,\dots,k_r\in\{2,3\}, k_1+\cdots+k_r=k\}.
\end{align*}

\end{Conj}
For $\lambda, \chi$ we have the following linear relation.
\begin{align*}
&5\lambda(2,2,3,3)+2\lambda(2,3,2,3)+8\lambda(2,3,3,2)\\
&\qquad -10\lambda(3,2,2,3)-4\lambda(3,2,3,2)+20\lambda(3,3,2,2)+\frac{60323}{4\cdot 691}\lambda(2,2,2,2,2)=0\\
&5\chi(2,2,3,3)+2\chi(2,3,2,3)+8\chi(2,3,3,2)\\
&\qquad -10\chi(3,2,2,3)-4\chi(3,2,3,2)+20\chi(3,3,2,2)-\frac{247}{4}\chi(2,2,2,2,2)=0.
\end{align*}
For $f\in\{\xi,\lambda,\chi\}$ and $0\leq d\leq k$, let $\calF_d\calZ_k^f$ denote the $\QQ$-vector space spanned by $f$ at admissible indices of weight $k$ and depth at most $d$. We make the following conjecture.
\begin{Conj}
Let $f\in\{\lambda,\chi\}$. For integers $k,d$ with $0\leq d\leq k$,
\begin{align*}
\calF_d\mathcal{Z}_k^f=\mathrm{span}_\QQ\{\pi^{2n} f(k_1,\dots,k_r);n,r\geq 0, k_1,\dots,k_r\geq 3:\mathrm{odd}, k_1+\cdots+k_r+2n=k,\,r+1-\delta_{n,0}\leq d\}.
\end{align*}

\end{Conj}

Using a result of Glanois, Kh. Hessami Pilehrood--T. Hessami Pilehrood--Zhao obtained an analogue of Theorem \ref{thm:brown} for multiple zeta-star values.

\begin{Thm}[Glanois \cite{gl}, {Kh. Hessami Pilehrood--T. Hessami Pilehrood--Zhao \cite[Corollary 1.6]{hphpz}}]\label{thm:glanois}
For a nonnegative integer $k$,
\begin{align*}
\mathcal{Z}_k=\mathrm{span}_\QQ\{\zeta^{\star}(k_1,\dots,k_r);r\geq 0, k_1,\dots,k_r\in\{2,3\}, k_1+\cdots+k_r=k\}.
\end{align*}

\end{Thm}
The analogous assertion for $\xi^{\star},\lambda^{\star},\chi^{\star}$ appears to fail. Indeed, we have the relations
\begin{align*}
21\xi^{\star}(2,2,2,3,2)-10\xi^{\star}(2,2,3,2,2)-14\xi^{\star}(2,3,2,2,2)&=0\\
\lambda^{\star}(2,3)-2\lambda^{\star}(3,2)=\chi^{\star}(2,3)-2\chi^{\star}(3,2)&=0.
\end{align*}

For all depth filtrations below, we use the convention $\calF_d=\calF_k$ in weight $k$ for $d>k$. For $0\leq d\leq k$, let $\calF_d\calZ_k$ be the $\QQ$-vector space spanned by $\zeta$ at admissible indices of weight $k$ and depth at most $d$, and put
\[
\gr_d\calZ_k\coloneqq \calF_d\calZ_k/\calF_{d-1}\calZ_k,
\]
with $\calF_{-1}\calZ_k\coloneqq 0$. Likewise, let $\calF_d\Re\,\calZ_{\calRS,k}$ be the $\QQ$-vector space spanned by $\Re\,\zeta_\calRS$ at indices of weight $k$ and depth at most $d$, and put
\[
\gr_d\Re\,\calZ_{\calRS,k}\coloneqq \calF_d\Re\,\calZ_{\calRS,k}/\calF_{d-1}\Re\,\calZ_{\calRS,k},
\]
with $\calF_{-1}\Re\,\calZ_{\calRS,k}\coloneqq 0$.

For $f\in\{\xi,\lambda,\chi\}$, likewise let $\calF_d\calZ_{\calRS,k}^f$ denote the $\QQ$-vector space spanned by $f_\calRS$ at indices of weight $k$ and depth at most $d$, and define
\begin{align*}
\gr_d\calZ_k^f&\coloneqq \calF_d\calZ_k^f/\calF_{d-1}\calZ_k^f\\
\gr_d\calZ_{\calRS,k}^f&\coloneqq \calF_d\calZ_{\calRS,k}^f/\calF_{d-1}\calZ_{\calRS,k}^f,
\end{align*}
with $\calF_{-1}\calZ_k^f\coloneqq \calF_{-1}\calZ_{\calRS,k}^f\coloneqq 0$. Put
\[
\EE(u)\coloneqq \frac{u^2}{1-u^2}.
\]
With $\OO(u)$ and $\SS(u)$ as in Section~\ref{subsec:algebra}, the Broadhurst--Kreimer conjecture takes the following form.

\begin{Conj}[Broadhurst--Kreimer \cite{bk}, Brown \cite{br2}]
As formal power series in $u,v$,
\[
\sum_{0\leq k,d}(\dim_{\QQ} \gr_d\calZ_k)u^kv^d=\frac{1+\EE(u)v}{1-\OO(u)v+\SS(u)v^2(1-v^2)}.
\]

\end{Conj}

The upper bound on the dimension predicted by the Broadhurst--Kreimer conjecture was obtained in depth $2$ by Zagier \cite{za3} and in depth $3$ by Goncharov \cite{go2}. Ihara--Ochiai \cite{io} gave another proof in the latter case.

For $\Re\,\zeta_{\calRS}$ and for $f,f_{\calRS}$ with $f\in\{\xi,\lambda,\chi\}$, we conjecture the following analogue of the Broadhurst--Kreimer conjecture.

\begin{Conj}
The following statements hold.
\begin{enumerate}[(i)]
\item As formal power series in $u,v$,
\[
\sum_{0\leq k,d}(\dim_{\QQ} \gr_d\calZ_k^\xi)u^kv^d=\frac{1+\EE(u)v-\SS(u)v^2(1-v)}{1-\OO(u)v}.
\]

\item For $f\in\{\lambda,\chi\}$, as formal power series in $u,v$,
\[
\sum_{0\leq k,d}(\dim_{\QQ} \gr_d\calZ_k^f)u^kv^d=\frac{1+\EE(u)v}{1-\OO(u)v}.
\]

\item As formal power series in $u,v$,
\[
\sum_{0\leq k,d}(\dim_{\QQ} \gr_d\Re\,\calZ_{\calRS,k})u^kv^d=1-v+\frac{(1+\EE(u))v-u^{-6}(u+u^{-1})\SS(u)v^2(1-v)}{1-\OO(u)v+\SS(u)v^2(1-v^2)}.
\]

\item As formal power series in $u,v$,
\[
\sum_{0\leq k,d}(\dim_{\QQ} \gr_d\calZ_{\calRS,k}^\xi)u^kv^d=\frac{1+\EE(u)v-\OO(u)v(1-v)}{1-\OO(u)v}.
\]

\item For $f\in\{\lambda,\chi\}$, as formal power series in $u,v$,
\begin{align*}
&\sum_{0\leq k,d}(\dim_{\QQ} \gr_d\calZ_{\calRS,k}^f)u^kv^d\\
&=\frac{1+\EE(u)v-\OO(u)v(1-v)-(u+u^{-1})\SS(u)v^2(1-v)-\EE(u)\SS(u)u^{10}(2-u^4)v^3(1-v)}{1-\OO(u)v}.
\end{align*}

\end{enumerate}
\end{Conj}
These conjectures are based on rank computations through weight $22$ using the reductions to a conjectural basis of multiple zeta values published in the Multiple Zeta Value Data Mine of Blümlein--Broadhurst--Vermaseren \cite{bbv}. For weights $23,24$ we used conjectural reduction tables reconstructed from the public computational data of Schnetz \cite{sch} and the coaction. In higher weights we used rank computations based on the coaction. We estimated the dimensions by computing ranks over finite fields. Expanding the Broadhurst--Kreimer conjecture for multiple zeta values through depth four gives
\begin{align*}
\sum_{0\leq k}(\dim_{\QQ} \gr_2\calZ_k)u^k&\overset{\text{?}}=(\EE(u)+\OO(u))\OO(u)-\SS(u)\\
\sum_{0\leq k}(\dim_{\QQ} \gr_3\calZ_k)u^k&\overset{\text{?}}=(\EE(u)+\OO(u))\OO(u)^2-(\EE(u)+2\OO(u))\SS(u)\\
\sum_{0\leq k}(\dim_{\QQ} \gr_4\calZ_k)u^k&\overset{\text{?}}=(\EE(u)+\OO(u))\OO(u)^3+(1-(2\EE(u)+3\OO(u))\OO(u))\SS(u)+\SS(u)^2.
\end{align*}
For $\xi$, the corresponding expansion of the Broadhurst--Kreimer-type conjecture through depth four gives
\begin{align*}
\sum_{0\leq k}(\dim_{\QQ} \gr_2\calZ_k^\xi)u^k&\overset{\text{?}}=(\EE(u)+\OO(u))\OO(u)-\SS(u)\\
\sum_{0\leq k}(\dim_{\QQ} \gr_3\calZ_k^\xi)u^k&\overset{\text{?}}=(\EE(u)+\OO(u))\OO(u)^2+(1-\OO(u))\SS(u)\\
\sum_{0\leq k}(\dim_{\QQ} \gr_4\calZ_k^\xi)u^k&\overset{\text{?}}=(\EE(u)+\OO(u))\OO(u)^3+\OO(u)(1-\OO(u))\SS(u).
\end{align*}
In particular, the conjecture for $\xi_{\calRS}$ suggests the following.
\begin{Conj}
For positive integers $d\leq k$, if $k\equiv d\pmod 2$, then $\gr_d\calZ_{\calRS,k}^{\xi}=0$.
\end{Conj}
Tables \ref{tab:zeta-bk-depth-dimensions}--\ref{tab:lambda-rs-depth-dimensions} show the classical Broadhurst--Kreimer predictions through weight $30$ and the rank-based estimates for $\dim_{\QQ}\operatorname{gr}_d\Re\,\calZ_{\calRS,k}$ and for $\dim_{\QQ}\operatorname{gr}_d\calZ_k^f,\dim_{\QQ}\operatorname{gr}_d\calZ_{\calRS,k}^f$ with $f\in\{\xi,\lambda,\chi\}$.

For a positive integer $k$, let $I_1(k)$ be the set of indices of weight $k$ whose first entry is at least $2$, and put $I_1(0)\coloneqq \{\varnothing\}$. Set
\begin{align*}
\calZ_k^{\lambda,+}&\coloneqq \mathrm{span}_\QQ\{\lambda^+(\bk);\bk\in I(k)\},\quad\calZ_k^{\chi,+}\coloneqq \mathrm{span}_\QQ\{\chi^+(\bk);\bk\in I(k)\}\\
\calZ_{\od,k}^{\lambda,+}&\coloneqq \mathrm{span}_\QQ\{\lambda^+_{\od}(\bk);\bk\in I(k)\},\quad\calZ_{\od,k}^{\chi,+}\coloneqq \mathrm{span}_\QQ\{\chi^+_{\od}(\bk);\bk\in I_1(k)\}\\
\calZ_{\alt,k}^{\lambda}&\coloneqq \mathrm{span}_\QQ\{\lambda_{\alt}(\bk);\bk\in I(k)\},\quad\calZ_{\alt,k}^{\chi}\coloneqq \mathrm{span}_\QQ\{\chi_{\alt}(\bk);\bk\in I(k)\}\\
\calZ_{\od,\calRS,k}^{\lambda}&\coloneqq \mathrm{span}_\QQ\{\lambda_{\od,\calRS}(\bk);\bk\in I(k)\},\quad\calZ_{\od,\calRS,k}^{\chi}\coloneqq \mathrm{span}_\QQ\{\chi_{\od,\calRS}(\bk);\bk\in I_0(k)\cap I_1(k)\}\\
\calZ_{\od,k}&\coloneqq \mathrm{span}_\QQ\{\zeta_{\od}(\bk);\bk\in I(k)\},\quad\calZ_{\od,\adm,k}\coloneqq \mathrm{span}_\QQ\{\zeta_{\od}(\bk);\bk\in I_0(k)\}\\
\overline{\calZ}_{\od,k}&\coloneqq \mathrm{span}_\QQ\{\overline{\zeta}_{\od}(\bk);\bk\in I(k)\}\\
\calZ_{\ev,\calK,k}&\coloneqq \mathrm{span}_\QQ\{\zeta_{\ev,\calK}(\bk);\bk\in I(k)\}.
\end{align*}
Here $\zeta_{\od}$ is harmonically regularized with $\zeta_{\od}(1)=2\ln 2$. For a nonnegative integer $d$, prefixing the symbol for a space by $\calF_d$ means restricting the indices in $I(k),I_0(k),I_1(k)$ in its definition to depth at most $d$. Set $\gr_d(\cdot)\coloneqq\calF_d(\cdot)/\calF_{d-1}(\cdot)$ with $\calF_{-1}(\cdot)\coloneqq 0$.

Saha made the following conjecture on generators of multiple $t$-values.
\begin{Conj}[Saha {\cite[Conjecture]{sah}}]
For a positive integer $k$,
\begin{align*}
\calZ_{\od,\adm,k}&=\mathrm{span}_{\QQ}\{\zeta_{\od}(k_1,\dots,k_{r-1},k_r+1);r\geq 1,k_1,\dots,k_r\in\{1,2\},k_1+\cdots+k_r=k-1\}.
\end{align*}

\end{Conj}

Charlton \cite[Theorem 1.2 and Corollary 7.15]{c2} proved linear independence of the corresponding motivic multiple $t$-values. Whether they span is left open in that paper \cite[Remark 7.17]{c2}. The same paper gives the following result on generators for regularized multiple $t$-values.
\begin{Thm}[Charlton {\cite[Theorem 1.3]{c2}}]
For a positive integer $k$,
\begin{align*}
\calZ_{\od,k}&=\mathrm{span}_{\QQ}\{\zeta_{\od}(k_1,\dots,k_r);r\geq 1,k_1,\dots,k_r\in\{1,2\},k_1+\cdots+k_r=k\}.
\end{align*}

\end{Thm}

As formal power series in $u$,
\[
\OO_1(u)\coloneqq \frac{u}{1-u^2}.
\]
We make the following conjecture.

\begin{Conj}
The following statements hold.
\begin{enumerate}[(i)]
\item As formal power series in $u,v$,
\begin{align*}
\sum_{0\leq k,d}(\dim_{\QQ}\gr_d\calZ_{\od,k})u^kv^d&=\sum_{0\leq k,d}(\dim_{\QQ}\gr_d\calZ_{\ev,\calK,k})u^kv^d\\
&=\sum_{0\leq k,d}(\dim_{\QQ}\gr_d\calZ_{\od,k}^{\lambda,+})u^kv^d\\
&=\sum_{0\leq k,d}(\dim_{\QQ}\gr_d\overline{\calZ}_{\od,k})u^kv^d\\
&=1+\frac{(\OO_1(u)+\EE(u))v}{1-\OO_1(u)v}.
\end{align*}

\item As formal power series in $u,v$,
\begin{align*}
\sum_{0\leq k,d}(\dim_{\QQ}\gr_d\calZ_{\od,\adm,k})u^kv^d=\sum_{0\leq k,d}(\dim_{\QQ}\gr_d\calZ_{\od,k}^{\chi,+})u^kv^d&=1+\frac{(\EE(u)+\OO(u))v}{1-\OO_1(u)v}.
\end{align*}

\item As formal power series in $u,v$,
\begin{align*}
\sum_{0\leq k,d}(\dim_{\QQ}\gr_d\calZ_{\od,\calRS,k}^{\chi})u^kv^d&=1+\frac{\EE(u)v}{1-\OO(u)v}.
\end{align*}

\item As formal power series in $u,v$,
\begin{align*}
\sum_{0\leq k,d}(\dim_{\QQ}\gr_d\calZ_{\alt,k}^{\lambda})u^kv^d&=\sum_{0\leq k,d}(\dim_{\QQ}\gr_d\calZ_{\alt,k}^{\chi})u^kv^d=\frac{1+\EE(u)v}{1-\OO_1(u)v+\EE(u)u^2v^2(1-v)}.
\end{align*}

\item As formal power series in $u,v$,
\begin{align*}
&\sum_{0\leq k,d}(\dim_\QQ\gr_d\calZ_k^{\lambda,+})u^kv^d\\
&=\sum_{0\leq k,d}(\dim_\QQ\gr_d\calZ_k^{\chi,+})u^kv^d
=\frac{1+\EE(u)v-\SS(u)v^2(1-v)-\EE(u)\SS(u)u^7(1+u^3)v^3(1-v)}{1-\OO_1(u)v}.
\end{align*}

\end{enumerate}
\end{Conj}

We conjecture the following generators in each depth for $\zeta_{\od},\overline{\zeta}_{\od}$.
\begin{Conj}
For positive integers $1\leq d\leq k$,
\begin{align*}
\gr_d\calZ_{\od,k}&=\mathrm{span}_\QQ\{\zeta_{\od}(k_1,\dots,k_d);k_1,\dots,k_{d-1}\geq 1:\mathrm{odd}, k_d\geq 1, k_1+\cdots+k_d=k\}\\
\gr_d\calZ_{\od,\adm,k}&=\mathrm{span}_\QQ\{\zeta_{\od}(k_1,\dots,k_d);k_1,\dots,k_{d-1}\geq 1:\mathrm{odd}, k_d\geq 2, k_1+\cdots+k_d=k\}\\
\gr_d\overline{\calZ}_{\od,k}&=\mathrm{span}_\QQ\{\overline{\zeta}_{\od}(k_1,\dots,k_d);k_1,\dots,k_{d-1}\geq 1:\mathrm{odd}, k_d\geq 1, k_1+\cdots+k_d=k\}.
\end{align*}
Here $\zeta_{\od}(k_1,\dots,k_d)$ and $\overline{\zeta}_{\od}(k_1,\dots,k_d)$ denote the corresponding residue classes.
\end{Conj}

In particular, the conjecture for $\chi_{\od,\calRS}$ suggests the following.
\begin{Conj}
For positive integers $d\leq k$, if $k\equiv d\pmod 2$, then $\gr_d\calZ_{\od,\calRS,k}^{\chi}=0$.
\end{Conj}

For a nonempty admissible index $\bk=(k_1,\dots,k_r)$, define an analogue of $\zeta_{\calI}$ by
\[
\zeta_{\calJ}(\bk)\coloneqq\sum_{0\leq n_1<\cdots<n_r}\frac 1{\left(n_1+\frac 12\right)^{k_1}\cdots \left(n_r+\frac 12\right)^{k_r}}\frac{n_r!}{\left(\frac 12\right)_{n_r}}
\]
and set $\zeta_{\calJ}(\varnothing)\coloneqq 1$. For a nonnegative integer $k$, put
\begin{align*}
\calZ_{\calI,k}&\coloneqq \mathrm{span}_\QQ\{\zeta_{\calI}(\bk);\bk\in I_0(k)\}\\
\calZ_{\calJ,k}&\coloneqq \mathrm{span}_\QQ\{\zeta_{\calJ}(\bk);\bk\in I_0(k)\}.
\end{align*}
For $0\leq d\leq k$, let $\calF_d\calZ_{\calI,k}, \calF_d\calZ_{\calJ,k}$ respectively denote the $\QQ$-vector spaces spanned by $\zeta_{\calI},\zeta_{\calJ}$ at admissible indices of weight $k$ and depth at most $d$. Set
\[
\gr_d\calZ_{\calI,k}\coloneqq \calF_d\calZ_{\calI,k}/\calF_{d-1}\calZ_{\calI,k},\quad \gr_d\calZ_{\calJ,k}\coloneqq \calF_d\calZ_{\calJ,k}/\calF_{d-1}\calZ_{\calJ,k},
\]
with $\calF_{-1}\calZ_{\calI,k}\coloneqq\calF_{-1}\calZ_{\calJ,k}\coloneqq0$. We make the following conjecture.
\begin{Conj}
We have the following identity of formal power series in $t$.
\[
\sum_{0\leq k}(\dim_\QQ\calZ_{\calJ,k})t^k=1-t+\frac{t}{1-t-t^2}.
\]

\end{Conj}
We have no conjecture for an explicit generating function for the dimensions of $\calZ_{\calI,k}$. Tables \ref{tab:lambda-chi-plus-depth-dimensions}--\ref{tab:zeta-J-graded-to18} give estimates for the depth-graded dimensions of the spaces defined above. We obtained these estimates by computing ranks using reduction tables for each family. We constructed the tables using the coproduct and the reductions of multiple zeta values and alternating multiple zeta values to conjectural bases in the Data Mine \cite{bbv}. A dash denotes an uncomputed entry. For nonnegative integers $0\leq d\leq k$ and each $f\in\{\xi,\lambda,\chi\}$, let $\calF_d\widetilde{\calZ}_k^f$ be the $\QQ$-vector space spanned by $f(\bk)\bmod \pi^2$ at admissible indices $\bk$ of weight $k$ and depth at most $d$. Set
\[
\gr_d\widetilde{\calZ}_k^f\coloneqq \calF_d\widetilde{\calZ}_k^f/\calF_{d-1}\widetilde{\calZ}_k^f,
\]
with $\calF_{-1}\widetilde{\calZ}_k^f\coloneqq 0$. Also let $\calF_d\calZ_{\calS,k}^f$ be the $\QQ$-vector space spanned by $f_{\calS}(\bk)$ at indices $\bk$ of weight $k$ and depth at most $d$, and set
\[
\gr_d\calZ_{\calS,k}^f\coloneqq \calF_d\calZ_{\calS,k}^f/\calF_{d-1}\calZ_{\calS,k}^f,
\]
with $\calF_{-1}\calZ_{\calS,k}^f\coloneqq 0$. Replacing $f$ by $\zeta$ in this definition, we write simply $\gr_d\calZ_{\calS,k}$. For $f\in\{\lambda,\chi\}$, set $\calZ_{\alt,j}^f\coloneqq 0$ for $j<0$ and let $\calF_d\widetilde{\calZ}_{\alt,k}^f$ be the $\QQ$-vector space spanned by $f_{\alt}(\bk)\bmod{\pi^2\calZ_{\alt,k-2}^f}$ at indices $\bk$ of weight $k$ and depth at most $d$, and set
\[
\gr_d\widetilde{\calZ}_{\alt,k}^f\coloneqq \calF_d\widetilde{\calZ}_{\alt,k}^f/\calF_{d-1}\widetilde{\calZ}_{\alt,k}^f.
\]
We make the following conjecture.
\begin{Conj}\label{conj:sym_bk}
The following statements hold.
\begin{enumerate}[(i)]
\item As formal power series in $u,v$,
\[
\sum_{0\leq k,d}(\dim_\QQ\gr_d\widetilde{\calZ}_k^{\xi})u^kv^d=\frac{1-\SS(u)v^2(1-v)}{1-\OO(u)v}.
\]

\item For $f\in\{\lambda,\chi\}$, as formal power series in $u,v$,
\[
\sum_{0\leq k,d}(\dim_\QQ\gr_d\widetilde{\calZ}_k^f)u^kv^d=\frac{1}{1-\OO(u)v}.
\]

\item For $f\in\{\xi,\lambda,\chi\}$, as formal power series in $u,v$,
\[
\sum_{0\leq k,d}(\dim_\QQ\gr_d{\calZ}_{\calS,k}^f)u^kv^d=1+\frac{\OO(u)v^2}{1-\OO(u)v}.
\]

\item For $f\in\{\lambda,\chi\}$, as formal power series in $u,v$,
\begin{align*}
\sum_{0\leq k,d}(\dim_{\QQ}\gr_d\widetilde{\calZ}_{\alt,k}^{f})u^kv^d&=\frac{1}{1-\OO_1(u)v+\EE(u)u^2v^2(1-v)}.
\end{align*}

\end{enumerate}
\end{Conj}

We conjecture the following relation between the space spanned by the values of $\zeta_{\calI}$ and the space spanned by the values of $\zeta_{\od}$ at admissible indices.
\begin{Conj}
For a nonnegative integer $k$,
\[
\calZ_{\calI,k}/(\calZ_{\calI,k}\cap\pi^2\calZ^{(2)}_{k-2})=\calZ_{\od,\adm,k}/(\calZ_{\od,\adm,k}\cap\pi^2\calZ^{(2)}_{k-2}).
\]

\end{Conj}
\section{Finite analogues of special values}\label{sec:finite_special}

In this section we introduce finite analogues of several objects studied in the preceding section and investigate their properties.

\subsection{Definitions}\label{subsec:fin_special_definition}

For an index $\bk$, define the following elements of $\calA$:
\begin{align*}
\zeta_{\ev,\calA}(\bk)&\coloneqq (\zeta_{\frac{p+1}2}(\bk)\bmod p)_p,\quad \lambda_{\calA}^{\diamondsuit}(\bk)\coloneqq (\lambda_{\frac{p+1}2}^{\diamondsuit}(\bk)\bmod p)_p\\
\zeta_{\ev,\calA}^{\star}(\bk)&\coloneqq \zeta_{\ev,\calA}(\bk^{\star}),\quad \lambda_{\calA}^{\diamondsuit,\star}(\bk)\coloneqq \lambda_{\calA}^{\diamondsuit}(\bk^{\star}).
\end{align*}
Here $\zeta_{\ev,\calA}$ is the level $2$ finite multiple zeta value studied by Kaneko--Murakami--Yoshihara \cite{kmy}, who denote it by $\zeta_\calA^{(2)}$. For an admissible index $\bk$, set
\begin{align*}
\zeta_{\calA}^{\diamondsuit}(\bk)&\coloneqq (\zeta_{\frac{p+1}2}^{\diamondsuit}(\bk)\bmod p)_p,\quad \zeta_{\calA}^{\diamondsuit,\star}(\bk)\coloneqq \zeta_{\calA}^{\diamondsuit}(\bk^{\star}).
\end{align*}
For a signed index $\bk$, define the alternating finite multiple zeta value by
\begin{align*}
\zeta_{\calA}(\bk)&\coloneqq \left(\sum_{0<n_1<\cdots<n_r<p}\prod_{i=1}^r\frac{\sgn(k_i)^{n_i}}{n_i^{|k_i|}}\bmod p\right)_p.
\end{align*}

For a nonnegative integer $k$, let $I^{(2)}(k)$ denote the set of all signed indices of weight $k$, and set
\begin{align*}
\calZ_{\ev,\calA,k}&\coloneqq \mathrm{span}_\QQ\{\zeta_{\ev,\calA}(\bk);\bk\in I(k)\}\\
\calZ_{\calA,k}^{\diamondsuit}&\coloneqq \mathrm{span}_\QQ\{\zeta_{\calA}^{\diamondsuit}(\bk);\bk\in I_0(k)\}\\
\calZ_{\calA,k}^{\lambda,\diamondsuit}&\coloneqq \mathrm{span}_\QQ\{\lambda_{\calA}^{\diamondsuit}(\bk);\bk\in I(k)\}\\
\calZ_{\calA,k}^{(2)}&\coloneqq \mathrm{span}_\QQ\{\zeta_{\calA}(\bk);\bk\in I^{(2)}(k)\}.
\end{align*}
We also form the formal direct sum
\[
\calZ^\diamondsuit_\calA\coloneqq \bigoplus_{0\leq k}\calZ_{\calA,k}^{\diamondsuit}.
\]

\subsection{Kaneko--Zagier-type conjectures}\label{subsec:fin_special_kz}

For an index $\bk$ of weight $k$, define
\begin{align*}
\zeta_{\ev,\calS}(\bk)\coloneqq \Re\,\zeta_{\ev,\calRS}(\bk)\bmod \pi^2\calZ_{k-2}^{(2)}
\end{align*}
and let $\calZ_{\ev,\calS,k}$ be the $\QQ$-vector space spanned by the values of $\zeta_{\ev,\calS}$ on indices of weight $k$. Set
\begin{align*}
\calZ_{\calS,k}&\coloneqq\calZ_k/\pi^2\calZ_{k-2}\\
\calZ_{\calS,k}^{(2)}&\coloneqq\calZ_k^{(2)}/\pi^2\calZ_{k-2}^{(2)},
\end{align*}
with the convention that $\calZ_{k}^{(2)}\coloneqq 0$ for negative integers $k$.
\begin{Conj}
Let $k$ be a nonnegative integer.
\begin{enumerate}[(i)]
\item The assignment on indices $\bk$ of weight $k$ given by
\begin{align*}
\zeta_{\ev,\calA}(\bk)\mapsto \zeta_{\ev,\calS}(\bk)
\end{align*}
induces a well-defined $\QQ$-linear isomorphism
\[
\calZ_{\ev,\calA,k}\simeq \calZ_{\ev,\calS,k}.
\]

\item The assignment on admissible indices $\bk$ of weight $k$ given by
\begin{align*}
\zeta_{\calA}^{\diamondsuit}(\bk)\mapsto \chi(\bk)\bmod \pi^2
\end{align*}
induces a well-defined $\QQ$-linear isomorphism
\[
\calZ_{\calA,k}^{\diamondsuit}\simeq \calZ_{\calS,k}.
\]

\item The assignment on indices $\bk$ of weight $k$ given by
\begin{align*}
\lambda_{\calA}^{\diamondsuit}(\bk)\mapsto \chi_{\alt}(\bk)\bmod \pi^2
\end{align*}
induces a well-defined $\QQ$-linear isomorphism
\[
\calZ_{\calA,k}^{\lambda,\diamondsuit}\simeq \calZ_{\alt,k}^{\chi}/\pi^2\calZ_{\alt,k-2}^{\chi}.
\]

\end{enumerate}
\end{Conj}

The quotient $\calZ_{\alt,k}^{\chi}/\pi^2\calZ_{\alt,k-2}^{\chi}$ in part (iii) of this conjecture is well defined. Indeed, the inclusion
\[
\pi^2\calZ_{\alt,k-2}^{\chi}\subset \calZ_{\alt,k}^{\chi}
\]
follows from the identity
\[
\chi_{\alt}(2)=\frac{2\pi^2}{3}
\]
and the harmonic relation for $\chi_{\alt}$ when one of the indices has maximal height: for every index $\bk$,
\[
\pi^2\chi_{\alt}(\bk)=\frac{3}{2}\chi_{\alt}(\bk*(2)).
\]
In the preceding section we defined $\xi_{\calRS},\lambda_{\calRS},\chi_{\calRS}$ by substituting $x=\frac 12$. The one-variable functions $\xi_{\calA},\lambda_{\calA},\chi_{\calA}$ generally have poles at $x=\frac 12$, so direct substitution is impossible.

\subsection{Families of relations}\label{subsec:fin_special_relations}
We collect several consequences of specializing the results of Section \ref{sec:finite_sum}. The following is a specialization of Theorem \ref{thm:dia_duality}.
\begin{Thm}[Duality]\label{thm:fin_dia_duality}
For every admissible index $\bk$, we have
\[
\zeta_{\calA}^{\diamondsuit}(\bk)=\zeta_{\calA}^{\diamondsuit}(\bk^{\dagger}).
\]

\end{Thm}

The following is a specialization of Theorem \ref{thm:drop1}.

\begin{Thm}[Drop1 relation]\label{thm:fin_dia_drop1}
For every admissible index $\bk$, we have
\begin{align*}
\zeta_{\calA}^{\diamondsuit}(\bk)=\zeta^{\diamondsuit}_{\calA}(\mathcal{D}(\bk)).
\end{align*}

\end{Thm}

In particular, the values of $\zeta_{\calA}^{\diamondsuit}$ are spanned by its values on indices of maximal height. For an index $\bk$, define
\begin{align*}
\xi_{\calKA}(\bk;t)\coloneqq (\xi_{\calK,\frac{p+1}2}^{\diamondsuit}(\bk;t)\bmod p)_p\in\calA[[t]],\quad \xi_{\calKA}^{\star}(\bk;t)\coloneqq \xi_{\calKA}(\bk^\star;t).
\end{align*}
The following is a specialization of Theorem \ref{thm:dia_kxy}.
\begin{Thm}[Kaneko--Xu--Yamamoto-type identity]
For every nonempty index $\bk$, the following identity holds between formal power series in $t$:
\begin{align*}
\sum_{0\leq n}(-1)^n\zeta_{\calA}^{\diamondsuit}((\bk^{\vee})^{\star}\circledast (\{1\}^{n+1}))t^{n+1}=\xi_{\calKA}^\star(\bk;t).
\end{align*}

\end{Thm}

Specializing Theorem \ref{thm:dia_ohno-zagier} gives the following result.
\begin{Thm}[Ohno--Zagier-type relation]\label{thm:fin_dia_ohno-zagier}
Suppose that $\alpha+\beta=u+v, \alpha\beta=w$. As formal power series in $u,v,w$, we have
\begin{align*}
\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\zeta_{\calA}^{\diamondsuit}(\bk)\right)u^{k-r-s}v^{r-s}w^{s-1}=\left(\frac 1{uv-w}\left(1-\frac{(1-\alpha,1-\beta)_{\frac{p-1}2}}{(1-u,1-v)_{\frac{p-1}2}}\right)\bmod p\right)_p.
\end{align*}

\end{Thm}

A further specialization yields the following corollary.

\begin{Cor}[Le--Murakami-type relation]
For positive integers $k,s$ with $k\geq 2s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta_{\calA}^{\diamondsuit}(\bk)=0.
\end{align*}

\end{Cor}

\begin{proof}
Making the substitutions $v=-u,w\mapsto -w^2$ in Theorem \ref{thm:fin_dia_ohno-zagier} gives
\[
-\sum_{0<k,s}\left(\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta_{\calA}^{\diamondsuit}(\bk)\right)u^{k-2s}w^{2s-2}=\left(\frac 1{w^2-u^2}\left(1-\frac{(1-w,1+w)_{\frac{p-1}2}}{(1-u,1+u)_{\frac{p-1}2}}\right)\bmod p\right)_p.
\]
We also have the formal power series expansion in $t$
\begin{align*}
\left(\frac{(1-t,1+t)_{\frac{p-1}2}}{\left(\frac{p-1}2\right)!^2}\bmod p\right)_p&=\left(\prod_{j=1}^{\frac{p-1}2}\left(1-\frac{t^2}{j^2}\right)\bmod p\right)_p=\sum_{0\leq n}\zeta_{\ev,\calA}(\{2\}^n)(-t^2)^n.
\end{align*}
By \cite[Theorem 5.1]{hphpt},
\[
\zeta_{\ev,\calA}(\{2\}^n)=\delta_{n,0}
\]
and hence
\[
\left(\frac{(1-t,1+t)_{\frac{p-1}2}}{\left(\frac{p-1}2\right)!^2}\bmod p\right)_p=1.
\]
Substitution now gives
\[
\sum_{0<k,s}\left(\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta_{\calA}^{\diamondsuit}(\bk)\right)u^{k-2s}w^{2s-2}=0.
\]
Comparing the coefficients of $u^{k-2s}w^{2s-2}$ proves the assertion.
\end{proof}

Define the Bernoulli numbers $B_n$ for nonnegative integers $n$ by
\[
\sum_{0\leq n}\frac{B_n}{n!}t^n\coloneqq \frac{t}{e^t-1}
\]
and, for integers $k\geq 2$, set
\[
Z_{\calA}(k)\coloneqq \left(\frac{B_{p-k}}{k}\bmod p\right)_p.
\]
Kaneko--Oyama--Saito proved the following Le--Murakami- and Aoki--Ohno-type relations for finite multiple zeta values.
\begin{Thm}[Kaneko--Oyama--Saito {\cite[Theorem 1.1]{kos}}]
For positive integers $k,s$ with $k\geq 2s$, we have
\[
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta_{\calA}(\bk)=\sum_{\bk\in I_0(k,*,s)}\zeta_{\calA}^{\star}(\bk)=2(1-2^{1-k})\binom{k-1}{2s-1}Z_{\calA}(k).
\]

\end{Thm}
We conjecture the following analogue of Conjecture \ref{conj:le-murakami_analogue}.
\begin{Conj}
The following assertions hold.
\begin{enumerate}[(i)]
\item For nonnegative integers $n,m$, at least one of which is positive, we have
\begin{align*}
\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}(-1)^{a_1+\cdots+a_n}\zeta_\calA^{\diamondsuit}(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)=0.
\end{align*}

\item As formal power series in $u,v$, we have
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}(-1)^{a_1+\cdots+a_n}\zeta_{\calA}(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\
&=\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}\zeta_{\calA}^\star(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\
&=\exp\left(\sum_{0<n,m}\frac{Z_{\calA}(4n+m)}n\left(\binom{2n+m-1}m\right.\right.\\*
&\qquad\qquad\left.\left.+\frac{(-1)^{n-1}}{4^n}\sum_{j=0}^m\frac 1{2^j}\binom{2n+j-1}j\binom{n+m-j-1}{n-1}\right)u^nv^m\right).
\end{align*}

\end{enumerate}
\end{Conj}
For an index $\bk$, set
\[
\zeta_{\calA}^t(\bk)\coloneqq \zeta_{\calA}(S^t(\bk))
\]
and, for an admissible index $\bk$, set
\[
\zeta_{\calA}^{\diamondsuit,t}(\bk)\coloneqq \zeta_{\calA}^{\diamondsuit}(S^t(\bk)).
\]
We conjecture the following analogue of Conjecture \ref{conj:interpolated_restricted_sum}.
\begin{Conj}
Let $t$ be an indeterminate. For positive integers $k,r$ satisfying $k>r\geq 1$, we have
\begin{align*}
\sum_{(k_1,\dots,k_r)\in I(k,r)}\zeta_{\calA}^t(2k_1-1,1,\dots,2k_{r-1}-1,1,2k_r)&=0\\
\sum_{(k_1,\dots,k_r)\in I(k,r)}\zeta_{\calA}^{\diamondsuit,t}(2k_1-1,1,\dots,2k_{r-1}-1,1,2k_r)&=0.
\end{align*}

\end{Conj}
For every nonnegative integer $k$, set
\[
\calR_{\calA,k}\coloneqq \mathrm{span}_\QQ\{Z_{\calA}(k_1)\cdots Z_{\calA}(k_r);r\geq 0,k_1,\dots,k_r\geq 2,k_1+\cdots+k_r=k\}.
\]
We conjecture the following analogue of Conjecture \ref{conj:two-one_evaluation}.
\begin{Conj}\label{conj:fin_two-one_evaluation}
The following assertions hold.
\begin{enumerate}[(i)]
\item For nonnegative integers $n,m$ and a positive integer $r$, we have
\begin{align*}
\sum_{\substack{0\leq a_1,\dots,a_r,b_1,\dots,b_r\\a_1+\cdots+a_r=n\\b_1+\cdots+b_r=m}}\zeta_{\calA}(\{2\}^{a_1},1,\{2\}^{b_1},1,\{2\}^{a_2},1,\{2\}^{b_2},\dots,1,\{2\}^{a_r},1,\{2\}^{b_r})&\in\calR_{\calA,2n+2m+2r-1}\\
\sum_{\substack{0\leq a_1,\dots,a_{r+1},b_1,\dots,b_r\\a_1+\cdots+a_{r+1}=n\\b_1+\cdots+b_r=m}}\zeta_{\calA}(\{2\}^{a_1},1,\{2\}^{b_1},1,\{2\}^{a_2},\dots,1,\{2\}^{b_r},1,\{2\}^{a_{r+1}})&\in\calR_{\calA,2n+2m+2r}.
\end{align*}

\item For positive integers $k,r$ satisfying $k\geq r$, we have
\begin{align*}
\sum_{(k_1,\dots,k_r)\in I(k,r)}\zeta_{\calA}^{\diamondsuit}(1,2k_1+1,\dots,1,2k_r+1)&\in\calR_{\calA,2k+2r}\\
\sum_{(k_1,\dots,k_r)\in I(k,r)}\zeta_{\calA}^{\diamondsuit}(2k_1+1,1,2k_2+1,\dots,1,2k_r+1)&\in\calR_{\calA,2k+2r-1}.
\end{align*}

\end{enumerate}
\end{Conj}

\subsection{Two-one formula}\label{subsec:fin_two-one_formula}

For an index $\bk$, set
\[
\zeta^{\sharp}_{\ev,\calA}(\bk)\coloneqq \zeta_{\ev,\calA}(\bk^{\sharp}).
\]
For an odd prime $p$ and $0\leq n<\frac{p+1}2$, the quantity $c_N(n)$ introduced in Section~\ref{subsec:dia_two-one_formula} satisfies
\[
c_{\frac{p+1}2}(n)=\frac{\left(\frac{1+p}2\right)_n}{\left(\frac{1-p}2\right)_n}\equiv 1\pmod p.
\]
Hence, for every index $\bk$,
\[
\left(\zeta_{\frac{p+1}2}^{\sharp,\diamondsuit}(\bk)\bmod p\right)_p=\zeta^{\sharp}_{\ev,\calA}(\bk).
\]
For an admissible index $\bk$, set
\begin{align*}
\widetilde{\zeta}_{\ev,\calA}^{\sharp}(\bk)&\coloneqq \left(\widetilde{\zeta}_{\frac{p+1}2}^{\sharp,\diamondsuit}(\bk)\bmod p\right)_p.
\end{align*}
Then the following holds.
\begin{Prop}\label{prop:tilde_sharp_ev}
For every admissible index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
\widetilde{\zeta}_{\ev,\calA}^{\sharp}(\bk)&=\left(\sum_{\substack{0\prec n_1\preceq\cdots \preceq n_r\preceq \frac{p-1}2\\n_1,\dots,n_r\in\ZZ_{0,\frac 12}\\n_i\notin\ZZ\Rightarrow (k_i,\epsilon_i)=(1,0)}}2^{\#\{n_1,\dots,n_r\}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\lambda,+}(n_i)}{n_i^{k_i}}\bmod p\right)_p.
\end{align*}
Here $\epsilon_i$ is either $0$ or $1$ and is congruent ($\mathrm{mod}\,2$) to the number of even entries among $k_i,\dots,k_r$.
\end{Prop}

\begin{proof}
For an odd prime $p$ and $0\leq n<\frac{p+1}2$, we have
\[
c_{\frac{p+1}2}(n)=\frac{\left(\frac{1+p}2\right)_n}{\left(\frac{1-p}2\right)_n}\equiv 1\pmod p.
\]
It therefore suffices to consider a run of entries $1$ in which all three lattices $\ZZ,\ZZ_{1-N},\ZZ_N$ occur and to prove, for positive integers $n\leq m$, that
\begin{align*}
\left.\sum_{\substack{n\trianglelefteq j_1\trianglelefteq\cdots\trianglelefteq j_r\trianglelefteq m\\j_1,\dots,j_r\in\ZZ_N^{\sharp}}}2^{\#\{j_i\in\ZZ;1\leq i\leq r\}}\prod_{i=1}^r\frac{\epsilon_1^{\sharp}(j_i)}{j_i}\right|_{N=\frac{p+1}2}&\equiv\sum_{\substack{n\preceq j_1\preceq\cdots\preceq j_r\preceq m\\j_1,\dots,j_r\in\ZZ_{0,\frac 12}}}2^{\#\{j_1,\dots,j_r\}}\prod_{i=1}^r\frac{\epsilon_1^{\lambda,+}(j_i)}{j_i}\pmod p.
\end{align*}
The argument of Lemma \ref{lem:local_sum} gives the following generating function for the left-hand side:
\begin{align*}
&\sum_{0\leq r}t^r\sum_{\substack{n\trianglelefteq j_1\trianglelefteq\cdots\trianglelefteq j_r\trianglelefteq m\\j_1,\dots,j_r\in\ZZ_N^{\sharp}}}2^{\#\{j_i\in\ZZ;1\leq i\leq r\}}\prod_{i=1}^r\frac{\epsilon_1^{\sharp}(j_i)}{j_i}\\
&=\sum_{0\leq r}t^r\sum_{n\leq j_1\leq\cdots\leq j_r\leq m}\frac{2^{\#\{j_1,\dots,j_r\}}}{j_1\cdots j_r}\\
&\qquad\cdot\left(\sum_{0\leq r}(-t)^r\sum_{\substack{n\prec j_1\preceq\cdots\preceq j_r\prec m\\j_1,\dots,j_r\in\ZZ_{1-N}}}\frac 1{j_1\cdots j_r}\right)\left(\sum_{0\leq r}(-t)^r\sum_{\substack{n\prec j_1\prec\cdots\prec j_r\prec m\\j_1,\dots,j_r\in\ZZ_N}}\frac 1{j_1\cdots j_r}\right)\\
&=\sum_{0\leq r}t^r\sum_{n\leq j_1\leq\cdots\leq j_r\leq m}\frac{2^{\#\{j_1,\dots,j_r\}}}{j_1\cdots j_r}\frac{\prod_{\substack{n\prec j\prec m\\j\in\ZZ_N}}\left(1-\frac tj\right)}{\prod_{\substack{n\prec j\prec m\\j\in\ZZ_{1-N}}}\left(1+\frac{t}{j}\right)}.
\end{align*}
It follows that
\begin{align*}
&\left.\sum_{0\leq r}t^r\sum_{\substack{n\trianglelefteq j_1\trianglelefteq\cdots\trianglelefteq j_r\trianglelefteq m\\j_1,\dots,j_r\in\ZZ_N^{\sharp}}}2^{\#\{j_i\in\ZZ;1\leq i\leq r\}}\prod_{i=1}^r\frac{\epsilon_{1}^{\sharp}(j_i)}{j_i}\right|_{N=\frac{p+1}2}\\
&\equiv \sum_{0\leq r}t^r\sum_{n\leq j_1\leq\cdots\leq j_r\leq m}\frac{2^{\#\{j_1,\dots,j_r\}}}{j_1\cdots j_r}\frac{\prod_{\substack{n\prec j\prec m\\j\in\ZZ_{\frac 12}}}\left(1-\frac tj\right)}{\prod_{\substack{n\prec j\prec m\\j\in\ZZ_{\frac 12}}}\left(1+\frac{t}{j}\right)}\pmod p.
\end{align*}
Now
\[
\frac{1-\frac tj}{1+\frac tj}=1+2\sum_{0<a}\left(-\frac tj\right)^a
\]
gives, on taking the product over $n\prec j\prec m,\quad j\in\ZZ_{\frac 12}$,
\begin{align*}
\frac{\prod_{\substack{n\prec j\prec m\\j\in\ZZ_{\frac 12}}}\left(1-\frac tj\right)}{\prod_{\substack{n\prec j\prec m\\j\in\ZZ_{\frac 12}}}\left(1+\frac{t}{j}\right)}=\sum_{0\leq r}(-t)^r\sum_{\substack{n\prec j_1\preceq\cdots\preceq j_r\prec m\\j_1,\dots,j_r\in\ZZ_{\frac 12}}}\frac{2^{\#\{j_1,\dots,j_r\}}}{j_1\cdots j_r}.
\end{align*}
Substituting this expansion yields
\begin{align*}
&\left.\sum_{0\leq r}t^r\sum_{\substack{n\trianglelefteq j_1\trianglelefteq\cdots\trianglelefteq j_r\trianglelefteq m\\j_1,\dots,j_r\in\ZZ_N^{\sharp}}}2^{\#\{j_i\in\ZZ;1\leq i\leq r\}}\prod_{i=1}^r\frac{\epsilon_1^{\sharp}(j_i)}{j_i}\right|_{N=\frac{p+1}2}\\
&\equiv\left(\sum_{0\leq r}t^r\sum_{n\leq j_1\leq\cdots\leq j_r\leq m}\frac{2^{\#\{j_1,\dots,j_r\}}}{j_1\cdots j_r}\right)\left(\sum_{0\leq r}(-t)^r\sum_{\substack{n\prec j_1\preceq\cdots\preceq j_r\prec m\\j_1,\dots,j_r\in\ZZ_{\frac 12}}}\frac{2^{\#\{j_1,\dots,j_r\}}}{j_1\cdots j_r}\right)\pmod p.
\end{align*}
Comparing coefficients of $t^r$ proves the identity.
\end{proof}

The following specialization of Theorem \ref{thm:dia_two-one_formula} is the finite analogue of Theorem \ref{thm:alt_two-one_formula}.
\begin{Thm}[Two-one formula]\label{thm:fin_dia_two-one_formula}
For every index $\bk$, we have
\begin{align*}
\lambda_{\calA}^{\diamondsuit,\star}(\mu(\bk))=(-1)^{\wt(\bk)-\dep(\bk)}\zeta_{\ev,\calA}^{\sharp}(\bk).
\end{align*}
Moreover, for every admissible index $\bk$, we have
\begin{align*}
\zeta_{\calA}^{\diamondsuit,\star}(\mu(\bk))=(-1)^{\wt(\bk)-\dep(\bk)}\widetilde{\zeta}_{\ev,\calA}^{\sharp}(\bk).
\end{align*}

\end{Thm}

Since $\zeta_{\ev,\calA}$ satisfies the harmonic relation, we obtain the following corollary.
\begin{Cor}
For all indices $\bk,\bl$, we have
\begin{align*}
\lambda_{\calA}^{\diamondsuit,\star}(\mu(\bk\bsh\bl))=\lambda_{\calA}^{\diamondsuit,\star}(\mu(\bk))\lambda_{\calA}^{\diamondsuit,\star}(\mu(\bl)).
\end{align*}

\end{Cor}

In particular, for an admissible index $\bk$ with no consecutive entries equal to $1$, we have
\[
\lambda_{\calA}^{\diamondsuit}(\bk)=\zeta_{\calA}^{\diamondsuit}(\bk).
\]
This gives the following corollary.
\begin{Cor}\label{cor:fin_dia_ev_two-one_formula}
Let $\bk$ be an admissible index such that $\mu(\bk)$ has no consecutive entries equal to $1$. Then
\begin{align*}
\zeta_{\calA}^{\diamondsuit,\star}(\mu(\bk))=(-1)^{\wt(\bk)-\dep(\bk)}\zeta_{\ev,\calA}^{\sharp}(\bk).
\end{align*}
In particular, for every such index $\bk$,
\[
\zeta_{\ev,\calA}^{\sharp}(\bk)\in\calZ_{\calA,\wt(\bk)}.
\]

\end{Cor}

Kaneko--Murakami--Yoshihara conjectured the following result.

\begin{Cor}[Kaneko--Murakami--Yoshihara {\cite[Conjecture 1.9 (i)]{kmy}}]\label{cor:full_height_ev}
For every index $\bk$ of maximal height, we have
\[
\zeta_{\ev,\calA}(\bk)\in\calZ_{\calA,\wt(\bk)}.
\]

\end{Cor}

Let $\bk=(k_1,\dots,k_r)$ be an admissible index such that $\bk$ has no consecutive entries equal to $1$. If the number of even entries among $k_{i+1},\dots,k_r$ is even for every $i$ satisfying $k_i=1$, then Proposition \ref{prop:tilde_sharp_ev} gives
\[
\widetilde{\zeta}^{\sharp}_{\ev,\calA}(\bk)=\zeta_{\calA}^{\diamondsuit,\sharp}(\bk)\coloneqq \zeta_{\calA}^{\diamondsuit}(\bk^\sharp).
\]
Thus Theorem \ref{thm:fin_dia_two-one_formula} yields the following corollary.
\begin{Cor}\label{cor:fin_dia_two-one_formula}
Let $\bk=(k_1,\dots,k_r)$ be an admissible index with no consecutive entries equal to $1$. If the number of even entries among $k_{i+1},\dots,k_r$ is even for every $1\leq i\leq r$ satisfying $k_i=1$, then
\[
\zeta_{\calA}^{\diamondsuit,\star}(\mu(\bk))=(-1)^{\wt(\bk)-\dep(\bk)}\zeta_\calA^{\diamondsuit,\sharp}(\bk).
\]

\end{Cor}

For a nonnegative integer $N$ and an index $\bk$, put $\zeta_N^\star(\bk)\coloneqq \zeta_N(\bk^\star)$. Zhao proved the following finite-sum version of the two-one formula.

\begin{Thm}[Zhao {\cite[Theorem 1.4]{z}}]\label{thm:truncated_two-one_formula}
For every positive integer $N$ and every nonempty index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
\zeta^{\star}_N(\mu(\bk))&=(-1)^{\wt(\bk)-\dep(\bk)}\sum_{0<n_1\leq\cdots\leq n_r<N}2^{\#\{n_1,\dots,n_r\}}\left(\prod_{i=1}^r\frac{(-1)^{n_i(k_i-1)}}{n_i^{k_i}}\right)\frac{\binom{N-1}{n_r}}{\binom{N+n_r-1}{n_r}}.
\end{align*}

\end{Thm}

For an index $\bk$, denote the coefficient of $t$ in $\xi_{\calKA}(\bk;t)$ by $\xi_{\calKA,1}(\bk)$ and set
\[
\xi_{\calKA,1}^{\sharp}(\bk)\coloneqq \xi_{\calKA,1}(\bk^{\sharp}).
\]
For $N\in\ZZ_{0,\frac 12}$, also set
\[
\xi_N(\bk)\coloneqq \xi_N\left(\bk\bigg|\frac 12\right).
\]
We need a lemma for the next theorem.

\begin{Lem}\label{lem:fin_xi}
For every nonempty index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
\xi_{\calKA,1}(\bk)&=\left(-\frac 2p\xi_{\frac p2}(\bk)\bmod p\right)_p.
\end{align*}

\end{Lem}

\begin{proof}
Let $p$ be an odd prime. By definition, for every index $\bk$,
\begin{align*}
\xi_{\frac p2}(\bk)=\xi_{\calK,\frac{p+1}2}^{\diamondsuit}\left(\bk;-\frac p2\right).
\end{align*}
Hence, for a nonempty index $\bk$, the identity $\xi_{\calK,\frac{p+1}2}^{\diamondsuit}(\bk;0)=0$ gives
\begin{align*}
-\frac 2p\xi_{\frac p2}(\bk)&=-\frac 2p\xi_{\calK,\frac{p+1}2}^{\diamondsuit}\left(\bk;-\frac p2\right)\equiv [t]\xi_{\calK,\frac{p+1}2}^{\diamondsuit}\left(\bk;t\right)\pmod p,
\end{align*}
as required.
\end{proof}

For an index $\bk$, set
\begin{align*}
\xi_N^\sharp(\bk)&\coloneqq \xi_N(\bk^\sharp),\qquad N\in\tfrac12+\ZZ_{\geq 0}\\
\xi_{\calK,N}^{\diamondsuit,\sharp}(\bk;t)&\coloneqq \xi_{\calK,N}^\diamondsuit(\bk^\sharp;t),\qquad N\in\ZZ_{\geq 1}.
\end{align*}
The following is the finite analogue of the second identity in Theorem \ref{thm:sym_two-one_formula}.
\begin{Thm}[Two-one formula]\label{thm:fin_two-one_formula}
For every nonempty index $\bk$, we have
\begin{align*}
\zeta_{\calA}^{\star}(\mu(\bk_{\up}))&=-\zeta^{\star}_{\calA}(\mu(\bk,1))=2^{-\wt(\bk)-1}(-1)^{\wt(\bk)-\dep(\bk)}\xi_{\calKA,1}^{\sharp}(\bk).
\end{align*}

\end{Thm}

\begin{proof}
Let $p$ be an odd prime. Taking $N=p$ in Theorem \ref{thm:truncated_two-one_formula} gives, for a nonempty index $\bk$,
\begin{align*}
\zeta_p^{\star}(\mu(\bk_{\up}))=(-1)^{\wt(\bk)-\dep(\bk)+1}\sum_{0<n_1\leq\cdots\leq n_r<p}2^{\#\{n_1,\dots,n_r\}}\left(\prod_{i=1}^r\frac{(-1)^{n_i(k_i-1)}}{n_i^{k_i}}\right)\frac{(-1)^{n_r}\binom{p-1}{n_r}}{n_r\binom{p+n_r-1}{n_r}}.
\end{align*}
For $0<n<p$, we may rewrite the relevant expression as
\begin{align*}
p\frac{(-1)^{n}\binom{p-1}{n}}{n\binom{p+n-1}{n}}&=\frac{(1-p)_n}{n(1+p)_{n-1}}\equiv 1-p\left(\sum_{j=1}^n\frac 1j+\sum_{j=1}^{n-1}\frac 1j\right)\equiv 1+p\left(\frac 1n+2\sum_{n<j<p}\frac 1j\right)\pmod{p^2}.
\end{align*}
Here we have used the well-known congruence $\sum_{j=1}^{p-1}\frac 1j\equiv 0\pmod p$. Hence
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
&p\zeta_p^{\star}(\mu(\bk_{\up}))\\
&\equiv (-1)^{\wt(\bk)-\dep(\bk)+1}\sum_{0<n_1\leq\cdots\leq n_r<p}2^{\#\{n_1,\dots,n_r\}}\left(\prod_{i=1}^r\frac{(-1)^{n_i(k_i-1)}}{n_i^{k_i}}\right)\left(1+p\sum_{n_r\leq j<p}\frac{2^{1-\delta_{n_r,j}}}j\right)\pmod{p^2}.
\end{align*}
\endgroup
Separating the cases in which each $n_j$ is even or odd gives, for an index $\bl=(l_1,\dots,l_s)$,
\begin{align*}
&\sum_{0<n_1\leq\cdots\leq n_s<p}2^{\#\{n_1,\dots,n_s\}}\left(\prod_{i=1}^s\frac{(-1)^{n_i(l_i-1)}}{n_i^{l_i}}\right)\\
&=2^{-\wt(\bl)}\zeta_{\frac p2}\left(S^{\sharp}((z_{l_1}+(-1)^{l_1-1}z_{l_1,\frac 12})\cdots(z_{l_s}+(-1)^{l_s-1}z_{l_s,\frac 12}))\right)\\
&=2^{-\wt(\bl)}\xi_{\frac p2}^{\sharp}(\bl)
\end{align*}
and hence
\begin{align*}
p\zeta_p^{\star}(\mu(\bk_{\up}))&\equiv (-1)^{\wt(\bk)-\dep(\bk)+1}\left(2^{-\wt(\bk)}\xi^{\sharp}_{\frac p2}(\bk)+2^{-\wt(\bk)-1}p\xi_{\frac p2}^{\sharp}(\bk,1)\right)\pmod{p^2}.
\end{align*}
Dividing both sides by $p$ and using Lemma \ref{lem:fin_xi}, we obtain
\begin{align*}
\zeta_p^{\star}(\mu(\bk_{\up}))&\equiv (-1)^{\wt(\bk)-\dep(\bk)+1}\left(2^{-\wt(\bk)}\frac 1p\xi^{\sharp}_{\frac p2}(\bk)+2^{-\wt(\bk)-1}\xi_{\frac p2}^{\sharp}(\bk,1)\right)\pmod{p}\\
&\equiv (-1)^{\wt(\bk)-\dep(\bk)}2^{-\wt(\bk)-1}[t]\xi^{\diamondsuit,\sharp}_{\calK,\frac{p+1}2}(\bk;t)\pmod p.
\end{align*}
The last congruence also uses $\xi_{\frac p2}^{\sharp}(\bk,1)\equiv 0\pmod p$, which follows from Lemma \ref{lem:fin_xi}. The first equality follows from $\mu(\bk_{\up})^{\vee}=(\mu(\bk),1)$ and duality.
\end{proof}

Kh. Hessami Pilehrood, T. Hessami Pilehrood and Tauraso \cite{hphpt} studied special cases of Theorem \ref{thm:fin_two-one_formula}. As a consequence of Theorem \ref{thm:fin_two-one_formula}, we obtain the following analogue of Corollary \ref{cor:sym_star_block_shuffle}.

\begin{Cor}\label{cor:fin_star_block_shuffle}
For all nonempty indices $\bk,\bl$, we have
\begin{align*}
\zeta_{\calA}^{\star}(\mu((\bk\bsh\bl)_{\up}))=\zeta_{\calA}^{\star}(\mu(\bk\bsh\bl),1)=0.
\end{align*}

\end{Cor}
\subsection{Symmetric block transform}\label{subsec:fin_sym_block_transform}

The following is the finite analogue of the first identity in Theorem \ref{thm:sym_block_transform}.
\begin{Thm}\label{thm:fin_block_transform}
For every admissible index $\bk$, we have
\begin{align*}
\zeta_\calA^{\diamondsuit}(\bk)=\zeta_{\calA}(\widehat{\rho}(\bk)).
\end{align*}

\end{Thm}

\begin{proof}
Write the index $\bk=(k_1,\dots,k_r)$ in terms of $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Substituting $x=\frac 12$ into the identity obtained in the proof of the first identity in Proposition \ref{prop:partial_lambda_integrals} gives, for $0<z<1$,
\begin{align*}
I_{0\to z}\left(\prod_{i=1}^sB(-X)^{a_i-1}BX^{b_i-1}\right)=\sum_{\substack{0\prec n_1\triangleleft\dots\triangleleft n_r\\n_1,\dots,n_{r-1}\in\ZZ_{0,\frac 12},n_r\in\ZZ}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^{\chi,+}(n_i)}{n_i^{k_i}}\right)\frac{n_r!}{\left(\frac 12\right)_{n_r}}z^{n_r}.
\end{align*}
Taking $z$ sufficiently small and setting $z\mapsto -\frac{z^2}{4(1-z)}$, we obtain, by the substitution used in the proof of Theorem \ref{thm:sym_block_transform},
\begin{align*}
I_{0\to -\frac{z^2}{4(1-z)}}\left(\prod_{i=1}^sB(-X)^{a_i-1}BX^{b_i-1}\right)=(-1)^{a_1+\cdots+a_s}I_{0\to z}\left(\prod_{i=1}^sY(2X+Y)^{a_i-1}Y(2X+Y)^{b_i-1}\right).
\end{align*}
Let $p$ be an odd prime. Expand the left-hand side using the preceding formula and the right-hand side using
\[
I_{0\to z}(YX^{l_1-1}\cdots YX^{l_d-1})=\sum_{0<m_1<\cdots<m_d}\left(\prod_{i=1}^d\frac 1{m_i^{l_i}}\right)z^{m_d}.
\]
Multiplying the resulting identity by $\frac 1{1-z}$ and comparing coefficients of $z^{p-1}$ gives
\begin{align*}
\zeta_p(\widehat{\rho}(\bk))=[z^{p-1}]\sum_{\substack{0\prec n_1\triangleleft\dots\triangleleft n_r\\n_1,\dots,n_{r-1}\in\ZZ_{0,\frac 12},n_r\in\ZZ}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^{\chi,+}(n_i)}{n_i^{k_i}}\right)\frac{n_r!}{\left(\frac 12\right)_{n_r}}\frac 1{1-z}\left(-\frac{z^2}{4(1-z)}\right)^{n_r}.
\end{align*}
The generalized binomial theorem gives,
for every nonnegative integer $n$,
\begin{align*}
\frac 1{1-z}\left(-\frac{z^2}{4(1-z)}\right)^n&=\frac{(-1)^n}{4^n}\sum_{0\leq k}\binom{n+k}nz^{2n+k}=\frac{(-1)^n}{4^n}\sum_{2n\leq k}\binom{k-n}nz^k
\end{align*}
and therefore, for $0<n\leq \frac{p-1}2$,
\begin{align*}
[z^{p-1}] \frac 1{1-z}\left(-\frac{z^2}{4(1-z)}\right)^n&=\frac{(-1)^n}{4^n}\binom{p-1-n}{n}=\frac 1{4^n}\frac{(1+n-p)_n}{n!}\equiv \frac{\left(\frac 12\right)_n}{n!}\pmod p.
\end{align*}
In other words,
\begin{align*}
\zeta_p(\widehat{\rho}(\bk))&\equiv\sum_{\substack{0\prec n_1\triangleleft\dots\triangleleft n_r\prec \frac{p+1}2\\n_1,\dots,n_{r-1}\in\ZZ_{0,\frac 12},n_r\in\ZZ}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}^{\chi,+}(n_i)}{n_i^{k_i}}\right)\equiv \zeta_{\frac{p+1}2}^{\diamondsuit}(\bk)\pmod p,
\end{align*}
which gives the desired identity.
\end{proof}

The next corollary follows from Theorem \ref{thm:fin_block_transform}.
\begin{Cor}\label{cor:fin_dia_generate}
For every nonnegative integer $k$, we have $\calZ_{\calA,k}^{\diamondsuit}=\calZ_{\calA,k}$.
\end{Cor}
In particular, for every index $\bk$ of maximal height,
\[
\zeta_{\calA}^{\diamondsuit}(\bk)=\zeta_{\ev,\calA}(\bk),
\]
so this includes Corollary \ref{cor:full_height_ev}.

The next corollary follows from Theorem \ref{thm:fin_block_transform} as in Theorem \ref{thm:chi_block_shuffle}.
\begin{Cor}
For all nonempty indices $\bk,\bl$ admissible at both ends, we have
\begin{align*}
\zeta_{\calA}^{\diamondsuit}(\block(\bk\bsh\bl))=0.
\end{align*}

\end{Cor}

Combining this with Lemma \ref{lem:cyclic_insertion} and the identity valid for $n\geq 1$,
\[
\zeta_{\calA}^{\diamondsuit}(\{2\}^n)=0
\]
gives the following result.
\begin{Cor}\label{cor:fin_dia_cyclic_insertion}
For every nonempty index $\bk=(k_1,\dots,k_r)\neq (2)$ of maximal height, we have
\[
\sum_{i=1}^r\zeta_{\calA}^{\diamondsuit}(\block(k_{i+1},\dots,k_r,k_1,\dots,k_i))=0.
\]

\end{Cor}

The next lemma follows by repeated application of Lemma \ref{lem:beta_integral}.
\begin{Lem}
Write the index $\bk=(k_1,\dots,k_r)$ in terms of $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
Then, for $0<z<1$, we have
\begin{align*}
I_{0\to z}\left(\left(\prod_{i=1}^sBY^{a_i-1}BX^{b_i-1}\right)BY^{a_{s+1}-1}B\right)=\sum_{0<n_1<\cdots<n_r<m}\left(\prod_{i=1}^r\frac 1{n_i^{k_i}}\right)\frac{m!}{m^2\left(\frac 12\right)_{m}}z^{m}.
\end{align*}

\end{Lem}

Define the differential forms $E_z$ by
\[
E_z(t)\coloneqq \frac{z}{1-zt}\,dt.
\]
For a positive integer $N$ and an indeterminate $z_1,\dots,z_r$, write
\begin{align*}
\zeta_N(E_{z_1}X^{k_1-1}\cdots E_{z_r}X^{k_r-1})\coloneqq \sum_{0=n_0<n_1<\cdots<n_r<N}\prod_{i=1}^r\frac{z_i^{n_i-n_{i-1}}}{n_i^{k_i}}.
\end{align*}

\begin{Thm}\label{thm:second_fin_block_transform}
Write the index $\bk$ in terms of $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1})
\]
and set
\[
w\coloneqq \left(\prod_{i=1}^sY(Y-2E_{\frac 12})^{a_i-1}Y(2X+Y)^{b_i-1}\right)Y(Y-2E_{\frac 12})^{a_{s+1}-1}.
\]
Then
\begin{align*}
\zeta_{\calA}(\bk)&=\left((-1)^{\dep(\bk)}p\zeta_{2p}\left(w\right)\bmod p\right)_p\\
\zeta_{\ev,\calA}(\bk,2)&=\left(\frac{2(-1)^{\dep(\bk)}}p\zeta_{p}\left(w\right)\bmod p\right)_p.
\end{align*}

\end{Thm}

\begin{proof}
To prove the first identity, take $0<z$ sufficiently small. Making the substitution $u=-\frac{t^2}{4(1-t)}$ as in Theorem \ref{thm:sym_block_transform} gives
\[
Y(u)=-(Y-2E_{\frac 12})(t)
\]
and hence
\begin{align*}
I_{0\to z}\left(\left(\prod_{i=1}^sBY^{a_i-1}BX^{b_i-1}\right)BY^{a_{s+1}-1}B\right)&=(-1)^{\dep(\bk)+1}I_{0\to 2\left(z+i\sqrt{z(1-z)}\right)}\left(wY\right)\\
&=(-1)^{\dep(\bk)+1}\sum_{0<n}\zeta_n\left(w\right)\frac 1n\left(2\left(z+i\sqrt{z(1-z)}\right)\right)^n.
\end{align*}
Adding the complex conjugate and dividing by $2$ gives, for every positive integer $N$,
\begin{align*}
[z^N]2^n\left(\left(z+i\sqrt{z(1-z)}\right)^n+\left(z-i\sqrt{z(1-z)}\right)^n\right)
&=\begin{cases}
\displaystyle (-1)^{N+n}2^{2N}\frac{n}{N}\binom{N}{n-N},&N\leq n\leq 2N\\
0,&\mathrm{otherwise}
\end{cases}.
\end{align*}
Comparing coefficients of $z^N$ on both sides yields
\begin{align*}
\frac{N!}{N^2\left(\frac 12\right)_N}\zeta_N(\bk)&=\frac 12(-1)^{\dep(\bk)+1}\sum_{0<n}\zeta_n\left(w\right)\frac 1n[z^N]2^n\left(\left(z+i\sqrt{z(1-z)}\right)^n+\left(z-i\sqrt{z(1-z)}\right)^n\right)\\
&=(-1)^{\dep(\bk)+1}\frac{2^{2N-1}}N\sum_{n=N}^{2N}\zeta_n\left(w\right)(-1)^{N+n}\binom{N}{n-N}\\
&=(-1)^{\dep(\bk)+1}\frac{2^{2N-1}}N\sum_{n=0}^{N}(-1)^n\binom{N}n\zeta_{N+n}\left(w\right).
\end{align*}
Thus, for every positive integer $N$,
\begin{align*}
\zeta_N(\bk)=(-1)^{\dep(\bk)+1}\frac{N\binom{2N}{N}}{2}\sum_{n=0}^{N}(-1)^n\binom{N}n\zeta_{N+n}\left(w\right).
\end{align*}
Now let $p$ be an odd prime, set $N=p$, and work modulo $p$. Once we know that $p\zeta_n(w)$ is $p$-integral for $p\leq n\leq 2p$, we may use the congruence
\[
\frac 12\binom{2p}p\equiv 1,\quad \binom pn\equiv \begin{cases}
1,&n=0,p\\
0,&\mathrm{otherwise}
\end{cases}
\]
to obtain
\begin{align*}
\zeta_p(\bk)\equiv (-1)^{\dep(\bk)+1}\sum_{n=0, p}(-1)^np\zeta_{p+n}\left(w\right)
&\equiv(-1)^{\dep(\bk)}p\zeta_{2p}(w)\pmod p,
\end{align*}
which proves the desired identity. The last congruence uses the $p$-integrality of $\zeta_p(w)$. It remains to prove that $p\zeta_n(w)$ is $p$-integral for $p\leq n\leq 2p$. Setting $z\mapsto -\frac{z^2}{4(1-z)}$ in the identity above gives
\begin{align*}
\sum_{0<n}\zeta_n(w)\frac{z^n}n&=(-1)^{\dep(\bk)+1}\sum_{0<m}\zeta_m(\bk)\frac{m!}{m^2\left(\frac 12\right)_m}\left(-\frac{z^2}{4(1-z)}\right)^m.
\end{align*}
For $p\leq n\leq 2p$, the terms indexed by $p< m$ on the right do not contribute to the coefficient of $z^n$, so we may write
\begin{align*}
p\zeta_n(w)&=(-1)^{\dep(\bk)+1}pn[z^n]\sum_{0<m\leq p}\zeta_m(\bk)\frac{m!}{m^2\left(\frac 12\right)_m}\left(-\frac{z^2}{4(1-z)}\right)^m.
\end{align*}
For $0<m<p$, the coefficients of both
\[
p\frac{m!}{m^2\left(\frac 12\right)_m},\quad \zeta_m(\bk)
\]
and $\left(-\frac{z^2}{4(1-z)}\right)^m$ are $p$-integral. The case $m=p$ contributes only when $n=2p$, in which case
\begin{align*}
np\frac{m!}{m^2\left(\frac 12\right)_m},\quad \zeta_m(\bk)
\end{align*}
is $p$-integral, as required. For the second identity, substitute $n=p$ in the coefficient identity above and divide both sides by $p^2$ to obtain
\begin{align*}
\frac 1p\zeta_p(w)&=(-1)^{\dep(\bk)+1}[z^p]\sum_{0<m\leq p}\zeta_m(\bk)\frac{m!}{m^2\left(\frac 12\right)_m}\left(-\frac{z^2}{4(1-z)}\right)^m\\
&=(-1)^{\dep(\bk)+1}\sum_{m=1}^{\frac{p-1}2}\zeta_m(\bk)\frac{m!}{m^2\left(\frac 12\right)_m}\frac{(-1)^m}{4^m}\binom{p-m-1}{m-1}\\
&\equiv \frac{(-1)^{\dep(\bk)}}2\sum_{m=1}^{\frac{p-1}2}\frac{\zeta_m(\bk)}{m^2}\\
&=\frac{(-1)^{\dep(\bk)}}2\zeta_{\frac{p+1}2}(\bk,2)\pmod p,
\end{align*}
as claimed.
\end{proof}

For every admissible index $\bk$, we have
\[
\widetilde{\xi}^{\sharp}(\bk;t)\coloneqq 2^{-\wt(\bk)}\xi^{\sharp}\left(\bk;\frac t2\right).
\]
For a nonempty index $\bk=(k_1,\dots,k_r)$ and $\bep=(\epsilon_1,\dots,\epsilon_r)\in \{1,-1\}^r$, also set
\[
\zeta(\bk;\bep;t)\coloneqq \sum_{0<n_1<\cdots<n_r}\prod_{i=1}^r\frac{\epsilon_i^{n_i}}{(n_i+t)^{k_i}},\qquad (k_r,\epsilon_r)\neq (1,1)
\]
and put $\zeta(\varnothing;\varnothing;t)\coloneqq 1$. We prepare two lemmas for the next theorem.

\begin{Lem}\label{lem:xi_tilde_expansion}
Write the index $\bk$ in terms of $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$ as
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1})
\]
and set
\[
w\coloneqq \left(\prod_{i=1}^sY(Y-2E_{\frac 12})^{a_i-1}Y(2X+Y)^{b_i-1}\right)Y(Y-2E_{\frac 12})^{a_{s+1}-1}.
\]
Then
\begin{align*}
\widetilde{\xi}^{\sharp}(\overleftarrow{\block^{-1}(\bk)_{\up}};t)&=2(-1)^{\dep(\bk)}\sum_{0<n}\zeta_n\left(w\right)\frac{n!}{n^2(1+t)_n}.
\end{align*}

\end{Lem}

\begin{proof}
For an index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
\widetilde{\xi}^{\sharp}(\bk;t)=\zeta^{\sharp}(\bk;(-1)^{k_1-1},\cdots,(-1)^{k_r-1};t).
\end{align*}
Hence
\[
\overleftarrow{\block^{-1}(\bk)_{\up}}=(-1)^{\dep(\bk)}YXY^{a_{s+1}-1}X\prod_{i=1}^sY^{b_{s+1-i}-1}XY^{a_{s+1-i}-1}X.
\]
Using this expression and the iterated integral representation gives
\begin{align*}
&\widetilde{\xi}^{\sharp}(\overleftarrow{\block^{-1}(\bk)_{\up}};t)\\
&=2(-1)^{\dep(\bk)}I_{\dch}\left(A_{1+t}X(2\overline{Y}+X)^{a_{s+1}-1}X\prod_{i=1}^s(2Y+X)^{b_{s+1-i}-1}X(2\overline{Y}+X)^{a_{s+1-i}-1}X\right).
\end{align*}
Under the substitution $u=1-v$, we have
\begin{align*}
X(u)=-Y(v),\quad Y(u)=-X(v),\quad \overline{Y}(u)=E_{\frac 12}(v)
\end{align*}
and $\dch$ maps to $\dch^{-1}$. Thus
\begin{align*}
\widetilde{\xi}^{\sharp}(\overleftarrow{\block^{-1}(\bk)_{\up}};t)&=2(-1)^{\dep(\bk)}I_{\dch}\left(wYC_{1+t}\right)\\
&=2(-1)^{\dep(\bk)}\sum_{0<n}\zeta_n\left(w\right)\frac 1n\int_0^1z^{n-1}(1-z)^t\,dz\\
&=2(-1)^{\dep(\bk)}\sum_{0<n}\zeta_n\left(w\right)\frac{n!}{n^2(1+t)_n},
\end{align*}
as required.
\end{proof}

\begin{Lem}\label{lem:integrality}
Let $p$ be an odd prime. For a nonempty index $\bk$ admissible at both ends, there is an expansion
\begin{align*}
\widetilde{\xi}^{\sharp}(\bk;t)=\sum_{0<n}c_n(\bk)\frac{n!}{n(1+t)_n}
\end{align*}
in which $c_n(\bk)$ is $p$-integral for $1\leq n\leq p$ and $pc_n(\bk)$ is $p$-integral for $p< n<2p$.
\end{Lem}

\begin{proof}
First suppose that $\wt(\bk),\dep(\bk)$ have the same parity. Then there is an index $\bl$ such that $\bk=\overleftarrow{\overline{\block}^{-1}(\bl)_{\up}}$. Using $a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1$, write
\[
\bl=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1})
\]
and set
\[
w\coloneqq \left(\prod_{i=1}^sY(Y-2E_{\frac 12})^{a_i-1}Y(2X+Y)^{b_i-1}\right)Y(Y-2E_{\frac 12})^{a_{s+1}-1}.
\]
Then Lemma \ref{lem:xi_tilde_expansion} gives
\[
\widetilde{\xi}^{\sharp}(\bk;t)=2\sum_{0<n}\zeta_n(w)\frac{n!}{n^2(1+t)_n}.
\]
Hence
\[
c_n(\bk)=\frac 2n\zeta_n(w).
\]
For $1\leq n< p$, $\zeta_n(w)$ is $p$-integral. The argument in the proof of Theorem \ref{thm:second_fin_block_transform} shows that $p\zeta_{n}(w)$ is $p$-integral for $p<n<2p$. The second identity in Theorem \ref{thm:second_fin_block_transform} also shows that $\frac{\zeta_p(w)}{p}$ is $p$-integral, proving the assertion in this case. Next suppose that $\wt(\bk),\dep(\bk)$ have opposite parity. We may write $\bk=\overleftarrow{\overline{\block}^{-1}(\bl)}$ for some index $\bl$. With $a_1,\dots,a_{s+1},b_1,\dots,b_s, w$ as above, set
\[
\overline{A}_x(u)\coloneqq \frac{u^{x-1}}{1+u}\,du,\quad \overline{C}_x(u)\coloneqq \frac{(1-u)^{x-1}}{2-u}\,du.
\]
Then, as in the proof of Lemma \ref{lem:xi_tilde_expansion},
\begin{align*}
\widetilde{\xi}^{\sharp}(\bk;t)&=-2I_{\dch}\left(\overline{A}_{1+t}(2\overline{Y}+X)^{a_{s+1}-1}X\prod_{i=1}^s(2Y+X)^{b_{s+1-i}-1}X(2\overline{Y}+X)^{a_{s+1-i}-1}X\right)\\
&=-2I_{\dch}\left(w\overline{C}_{1+t}\right)\\
&=-2\sum_{0<k}(\zeta_{k+1}(w)-\zeta_k(w))\int_0^1\frac{z^{k}(1-z)^t}{2-z}\,dz\\
&=-2\sum_{0<k<n}(\zeta_{k+1}(w)-\zeta_k(w))\frac{n!}{2^{n-k}n(1+t)_n}
\end{align*}
and hence
\[
c_n(\bk)=-2^{1-n}\sum_{k=1}^{n-1}2^k(\zeta_{k+1}(w)-\zeta_k(w)).
\]
The same argument as above proves the assertion in this case as well.
\end{proof}

An expansion of the form given in Lemma \ref{lem:integrality} is unique. Indeed, if
\[
\sum_{0<n}a_n\frac{n!}{n(1+t)_n}=0
\]
holds for all sufficiently large $t$, then comparing the asymptotic behavior of the two sides as $t\to\infty$ yields $0=a_1=a_2=\cdots$ successively.

The following is the finite analogue of Theorem \ref{thm:sym_block_shuffle}.
\begin{Thm}\label{thm:fin_block_shuffle}
For all nonempty indices $\bk,\bl$ admissible at both ends, we have
\begin{align*}
\zeta_{\calA}(\block((\bk\bsh\bl)_{\down}))=0.
\end{align*}

\end{Thm}

\begin{proof}
If $\wt(\bk)-\dep(\bk),\wt(\bl)-\dep(\bl)$ have opposite parity, then $\block((\bk\bsh\bl)_{\down})=0$, giving the assertion. We may thus assume that they have the same parity. Consider the identity following from the harmonic relation,
\begin{align*}
\widetilde{\xi}^{\sharp}(\bk\bsh\bl;t)=\widetilde{\xi}^{\sharp}(\bk;t)\widetilde{\xi}^{\sharp}(\bl;t)
\end{align*}
in which we may use Lemma \ref{lem:integrality} to expand as follows:
\begin{align*}
\sum_{0<n}c_n(\bk\bsh \bl)\frac{n!}{n(1+t)_n}=\sum_{0<k}c_k(\bk)\frac{k!}{k(1+t)_k}\sum_{0<l}c_l(\bl)\frac{l!}{l(1+t)_l}.
\end{align*}
By Gauss's hypergeometric theorem,
\[
\F21{k,l}{1+k+l+t}1=\frac{(1+t)_{k+l}}{(1+t)_k(1+t)_l},
\]
which can be rewritten as
\[
\frac{k!}{k(1+t)_k}\frac{l!}{l(1+t)_l}=\sum_{k+l\leq n}\frac{(n-k-1)!(n-l-1)!}{(n-1)!(n-k-l)!}\frac{n!}{n(1+t)_n}.
\]
With this expression, the above identity becomes
\begin{align*}
\sum_{0<n}c_n(\bk\bsh \bl)\frac{n!}{n(1+t)_n}&=\sum_{0<n}\frac{n!}{n(1+t)_n}\sum_{0<k,l,k+l\leq n}\frac{(n-k-1)!(n-l-1)!}{(n-1)!(n-k-l)!}c_k(\bk)c_l(\bl).
\end{align*}
Comparing the coefficients of $\frac{(2p)!}{2p(1+t)_{2p}}$ and multiplying both sides by $p^2$ gives
\begin{align*}
p^2c_{2p}(\bk\bsh \bl)=p^2\sum_{0<k,l,k+l\leq 2p}\frac{(2p-k-1)!(2p-l-1)!}{(2p-1)!(2p-k-l)!}c_k(\bk)c_l(\bl).
\end{align*}
Let $v_p$ denote the $p$-adic valuation. When $0<k,l, k+l\leq 2p$, we have
\begin{align*}
&v_p\left(\frac{(2p-k-1)!(2p-l-1)!}{(2p-1)!(2p-k-l)!}\right)\begin{cases}
=-1,&(k,l)=(p,p)\\
\geq 0,& \mathrm{otherwise}
\end{cases}.
\end{align*}
Combining this with Lemma \ref{lem:integrality} gives, in both cases,
\[
v_p\left(\frac{(2p-k-1)!(2p-l-1)!}{(2p-1)!(2p-k-l)!}c_k(\bk)c_l(\bl)\right)\geq -1.
\]
Hence
\begin{align*}
p^2c_{2p}(\bk\bsh \bl)\equiv 0\pmod p.
\end{align*}
Combining Lemma \ref{lem:xi_tilde_expansion} and Theorem \ref{thm:second_fin_block_transform}, we obtain
\begin{align*}
p^2c_{2p}(\bk\bsh \bl)&\equiv \zeta_{p}(\block((\overleftarrow{\bk}\bsh \overleftarrow{\bl})_{\down}))\pmod p.
\end{align*}
Replacing $\bk,\bl$ by $\overleftarrow{\bk},\overleftarrow{\bl}$ now gives the desired identity.
\end{proof}

\subsection{Special value formulas}\label{subsec:fin_special_values}

The following formula is due to Zhao.
\begin{Thm}[Zhao {\cite[Theorem 3.18 (ii)]{zh2}}]
For every positive integer $n$ and positive odd integers $a,b$, we have
\[
\zeta_{\calA}(\{a,b\}^n)=\zeta_{\calA}^\star(\{a,b\}^n)=0.
\]

\end{Thm}

Taking $\bk=(\{m+2\}^{n+1})$ in the second identity in Corollary \ref{cor:fin_vee_cyclic} gives the following result.
\begin{Prop}
Let $m,n$ be nonnegative integers, at least one of which is different from $0$. Then
\begin{align*}
\zeta_{\calA}(\{\{1\}^m,2\}^n,\{1\}^m)&=0.
\end{align*}

\end{Prop}

\begin{Thm}
Let $a,b,n$ be nonnegative integers. If $n$ is odd or $a,b$ have the same parity, then
\begin{align*}
\zeta_{\calA}(\{\{1\}^a,2,\{1\}^b,2\}^n,\{1\}^a,2,\{1\}^b)&=0.
\end{align*}

\end{Thm}

\begin{proof}
Taking $\bk=(\{a+2,b+2\}^{n+1})$ in the second identity in Corollary \ref{cor:fin_vee_cyclic} gives
\begin{align*}
\zeta_{\calA}(({}_{\down}(\{a+2,b+2\}^{n+1})_{\down})^{\vee})+\zeta_{\calA}(({}_{\down}(\{b+2,a+2\}^{n+1})_{\down})^{\vee})=0.
\end{align*}
By the reversal formula,
\[
\zeta_{\calA}(({}_{\down}(\{b+2,a+2\}^{n+1})_{\down})^{\vee})=\zeta_{\calA}(({}_{\down}(\{a+2,b+2\}^{n+1})_{\down})^{\vee}),
\]
so
\[
\zeta_{\calA}(({}_{\down}(\{a+2,b+2\}^{n+1})_{\down})^{\vee})=0.
\]
Rearranging gives the desired identity.

\end{proof}

Taking $\bk=(\{2m+2\}^{2n+1})$ in Corollary \ref{cor:fin_dia_cyclic_insertion} gives the following result.
\begin{Prop}\label{prop:fin_dia_21232}
For nonnegative integers $n,m$, at least one of which is positive, we have
\begin{align*}
\zeta_{\calA}^{\diamondsuit}(\{\{2\}^m,1,\{2\}^m,3\}^n,\{2\}^m)=0.
\end{align*}

\end{Prop}
The following is a reformulation of a result of Kh. Hessami Pilehrood, T. Hessami Pilehrood and R. Tauraso.
\begin{Thm}[Kh. Hessami Pilehrood--T. Hessami Pilehrood--R. Tauraso {\cite[Theorems 5.2 and 5.3]{hphpt}}]\label{thm:fin_ev_hphpt}
For nonnegative integers $n,m$, we have
\begin{align*}
\zeta_{\ev,\calA}(\{2\}^n,3,\{2\}^m)&=(-1)^{n+m+1}2\binom{2n+2m+3}{2m+1}Z_{\calA}(2n+2m+3)\\
\zeta_{\ev,\calA}(\{2\}^n,1,\{2\}^m)&=(-1)^{n+m}2^{-2n-2m}\binom{2n+2m+1}{2m}\zeta_{\ev,\calA}(2n+2m+1).
\end{align*}

\end{Thm}
Part (i) below is analogous to the evaluations of multiple zeta-star values by Kh. Hessami Pilehrood and T. Hessami Pilehrood \cite[Theorems 1.3 and 1.4]{hphp}. The first identity in (ii) is analogous to the evaluation of $\zeta^{\star}(3,\{1,3\}^n)$ obtained by combining Bowman and Bradley's evaluation of $\zeta(3,\{1,3\}^n)$ \cite[Theorem 1]{bb} with the identity of Muneta in Lemma \ref{lem:muneta}. Bachmann and Yamasaki \cite[Corollary 3.6]{by} gave this multiple zeta-star evaluation explicitly. The remaining evaluations in (ii) and those in (iii) are analogues of the multiple zeta-star evaluations of Au and Charlton \cite[Corollaries 4.3 and 4.7]{ac}.
\begin{Thm}\label{thm:fin_dia_star_special_values}
The following assertions hold.
\begin{enumerate}[(i)]
\item For nonnegative integers $n,m$, we have
\begin{align*}
\zeta_{\calA}^{\diamondsuit,\star}(\{2\}^{m+1},\{1,\{2\}^m,3,\{2\}^m\}^n)&=0\\
\zeta_{\calA}^{\diamondsuit,\star}(\{1,\{2\}^m,3,\{2\}^m\}^n)&=\delta_{n,0}.
\end{align*}
\item For every nonnegative integer $n$, we have
\begin{align*}
\zeta_{\calA}^{\diamondsuit,\star}(3,\{1,3\}^n)&=\frac{(-1)^n}{4^n}\zeta_{\calA}^{\diamondsuit}(4n+3)\\
\zeta_{\calA}^{\diamondsuit,\star}(1,2,\{1,3\}^n)=\zeta_{\calA}^{\diamondsuit,\star}(\{1,3\}^n,1,2)&=-4(1+2(-4)^n)Z_{\calA}(4n+3)\\
\zeta_{\calA}^{\diamondsuit,\star}(2,3,\{1,3\}^n)=-\zeta_{\calA}^{\diamondsuit,\star}(2,\{1,3\}^n,1,2)&=-4(1+4(-4)^n)Z_{\calA}(4n+5).
\end{align*}

\item For every nonnegative integer $n$, we have
\begin{align*}
\zeta_{\calA}^{\diamondsuit,\star}(1,2,\{1,3\}^n,1,2)&=8\sum_{j=0}^n(1+2(-4)^j)(1+2(-4)^{n-j})Z_{\calA}(4j+3)Z_{\calA}(4n-4j+3)\\
&\qquad-8\sum_{j=0}^{n-1}(1+4(-4)^j)(1+4(-4)^{n-1-j})Z_{\calA}(4j+5)Z_{\calA}(4n-4j+1).
\end{align*}

\end{enumerate}
\end{Thm}

\begin{proof}
By Corollary \ref{cor:fin_dia_ev_two-one_formula},
\begin{align*}
\zeta_{\calA}^{\diamondsuit,\star}(\{2\}^{m+1},\{1,\{2\}^m,3,\{2\}^m\}^n)&=-\zeta_{\ev,\calA}^{\sharp}(\{2m+2\}^{2n+1})\\
\zeta_{\calA}^{\diamondsuit,\star}(\{1,\{2\}^m,3,\{2\}^m\}^n)&=\zeta_{\ev,\calA}^{\sharp}(\{2m+2\}^{2n})\\
\zeta_{\calA}^{\diamondsuit,\star}(3,\{1,3\}^n)&=-\zeta_{\ev,\calA}^{\sharp}(1,\{2\}^{2n+1})\\
\zeta_{\calA}^{\diamondsuit,\star}(1,2,\{1,3\}^n)&=\zeta_{\ev,\calA}^{\sharp}(3,\{2\}^{2n})\\
\zeta_{\calA}^{\diamondsuit,\star}(\{1,3\}^n,1,2)&=\zeta_{\ev,\calA}^{\sharp}(\{2\}^{2n},3)\\
\zeta_{\calA}^{\diamondsuit,\star}(2,3,\{1,3\}^n)&=-\zeta_{\ev,\calA}^{\sharp}(3,\{2\}^{2n+1})\\
\zeta_{\calA}^{\diamondsuit,\star}(2,\{1,3\}^n,1,2)&=-\zeta_{\ev,\calA}^{\sharp}(\{2\}^{2n+1},3)\\
\zeta_{\calA}^{\diamondsuit,\star}(1,2,\{1,3\}^n,1,2)&=\zeta^{\sharp}_{\ev,\calA}(3,\{2\}^{2n},3).
\end{align*}
The right-hand sides of the first two identities are polynomials in even-weight values of depth $1$. These values vanish since $\zeta_{\ev,\calA}(2k)=0,\quad k\geq 1$, proving (i). For (ii), take $t=\frac 12, u\mapsto 2u, k=2$ in Lemma \ref{lem:li-wang} and use the identity $\zeta_{\ev,\calA}(\{2\}^j)=\delta_{j,0}$ from \cite[Theorem 5.1]{hphpt}. Then, for $l=1,3$, we obtain
\begin{align*}
\zeta^{\sharp}_{\ev,\calA}(l,\{2\}^r)=(-1)^r\zeta^{\sharp}_{\ev,\calA}(\{2\}^r,l)=2\sum_{0\leq a,b,a+b=r}(-1)^a\zeta_{\ev,\calA}(\{2\}^a,l,\{2\}^b).
\end{align*}
Evaluating the right-hand side by Theorem \ref{thm:fin_ev_hphpt} and simplifying the sums of binomial coefficients gives
\begin{align*}
\zeta^{\sharp}_{\ev,\calA}(3,\{2\}^{2n})&=-4(1+2(-4)^n)Z_{\calA}(4n+3)\\
\zeta^{\sharp}_{\ev,\calA}(3,\{2\}^{2n+1})&=4(1+4(-4)^n)Z_{\calA}(4n+5)\\
\zeta^{\sharp}_{\ev,\calA}(1,\{2\}^{2n+1})&=2(-1)^n(4^{n+1}-4^{-n})Z_{\calA}(4n+3)=-\frac{(-1)^n}{4^n}\zeta_{\calA}^{\diamondsuit}(4n+3).
\end{align*}
Substitution yields the desired identities. For (iii), the antipode relation gives
\begin{align*}
2\zeta^{\sharp}_{\ev,\calA}(3,\{2\}^{2n},3)-\sum_{j=0}^{2n}(-1)^j\zeta_{\ev,\calA}^{\sharp}(3,\{2\}^j)\zeta_{\ev,\calA}^{\sharp}(3,\{2\}^{2n-j})=0
\end{align*}
and hence
\begin{align*}
\zeta^{\sharp}_{\ev,\calA}(3,\{2\}^{2n},3)=\frac 12\sum_{j=0}^{2n}(-1)^j\zeta_{\ev,\calA}^{\sharp}(3,\{2\}^j)\zeta_{\ev,\calA}^{\sharp}(3,\{2\}^{2n-j}).
\end{align*}
The result follows from the formulas used to prove (ii).
\end{proof}

The following two identities are analogues of Bowman and Bradley's evaluations of multiple zeta values \cite[Theorems 1 and 2]{bb}.
\begin{Thm}\label{thm:fin_dia_special_values}
For every nonnegative integer $n$, we have
\begin{align*}
\zeta_{\calA}^{\diamondsuit}(\{3,1\}^n,3)&=\frac{(-1)^n}{4^n}\zeta_{\calA}^{\diamondsuit}(4n+3)\\
\zeta_{\calA}^{\diamondsuit}(\{3,1\}^n,2)&=\frac{(-1)^{n-1}}{4^{n-1}}\sum_{j=0}^{n-1}\zeta_{\calA}^{\diamondsuit}(4j+3)\zeta_{\calA}^{\diamondsuit}(4n-4j-1).
\end{align*}

\end{Thm}

\begin{proof}
By Lemma \ref{lem:muneta} and $\zeta_{\calA}^{\diamondsuit,\star}(\{4\}^j)=\delta_{j,0}$, the first identity follows from the first identity of Theorem \ref{thm:fin_dia_star_special_values} (ii):
\[
\zeta_{\calA}^{\diamondsuit}(\{3,1\}^n,3)=\zeta_{\calA}^{\diamondsuit,\star}(\{3,1\}^n,3)=\frac{(-1)^n}{4^n}\zeta_{\calA}^{\diamondsuit}(4n+3).
\]
We prove the second identity. By the antipode relation in $\zeta^{\diamondsuit},\lambda^{\diamondsuit}$, we have, for every admissible index $\bk=(k_1,\dots,k_r)$,
\[
\sum_{i=0}^r(-1)^i\lambda^{\diamondsuit}_\calA(k_i,\dots,k_1)\zeta_\calA^{\diamondsuit,\star}(k_{i+1},\dots,k_r)=\delta_{r,0}.
\]
In particular, take $\bk=(2,\{1,3\}^n)$. Since $\bk$ has no consecutive entries equal to $1$, we may replace $\lambda_{\calA}^{\diamondsuit}$ by $\zeta_{\calA}^{\diamondsuit}$. By Theorem \ref{thm:fin_dia_star_special_values} (i),
\[
\zeta_{\calA}^{\diamondsuit,\star}(2,\{1,3\}^n)=0,\quad \zeta_{\calA}^{\diamondsuit,\star}(\{1,3\}^j)=\delta_{j,0},
\]
which gives
\[
\zeta_{\calA}^{\diamondsuit}(\{3,1\}^n,2)=\sum_{j=0}^{n-1}\zeta_{\calA}^{\diamondsuit}(\{1,3\}^j,1,2)\zeta_{\calA}^{\diamondsuit,\star}(3,\{1,3\}^{n-1-j}).
\]
Now Theorem \ref{thm:fin_dia_duality} and the first identity give
\[
\zeta_{\calA}^{\diamondsuit}(\{1,3\}^j,1,2)=\zeta_{\calA}^{\diamondsuit}(3,\{1,3\}^j)=\frac{(-1)^j}{4^j}\zeta_{\calA}^\diamondsuit(4j+3)
\]
and the first identity of Theorem \ref{thm:fin_dia_star_special_values} (ii) gives
\[
\zeta_{\calA}^{\diamondsuit,\star}(3,\{1,3\}^{n-1-j})=\frac{(-1)^{n-1-j}}{4^{n-1-j}}\zeta_{\calA}^\diamondsuit(4n-4j-1).
\]
Together these imply the desired identity.
\end{proof}

The following are analogues of Au and Charlton's evaluations \cite[Remarks 4.4 and 4.9]{ac} for multiple zeta-star values and their regularizations.
\begin{Thm}\label{thm:fin_lambda_star_special_values}
For every nonnegative integer $n$, we have
\begin{align*}
\lambda^{\diamondsuit,\star}_{\calA}(1,\{1,3\}^n)=\lambda^{\diamondsuit,\star}_{\calA}(\{1,3\}^n,1)&=\frac{2(-1)^n}{4^n}\zeta_{\ev,\calA}(4n+1)\\
\lambda^{\diamondsuit,\star}_{\calA}(2,\{1,3\}^n,1)&=-\frac{(-1)^n}{4^n}\zeta_{\ev,\calA}(4n+3)\\
\lambda^{\diamondsuit,\star}_{\calA}(1,\{1,3\}^n,1)&=\frac{2(-1)^n}{4^n}\sum_{j=0}^{2n}\zeta_{\ev,\calA}(2j+1)\zeta_{\ev,\calA}(4n+1-2j)\\
\lambda^{\diamondsuit,\star}_{\calA}(3,\{1,3\}^n,1)&=\frac{2(-1)^n}{4^n}\sum_{j=0}^n\zeta_{\ev,\calA}(4j+1)\zeta_{\ev,\calA}(4n+3-4j).
\end{align*}

\end{Thm}

\begin{proof}
By Theorem \ref{thm:fin_dia_two-one_formula},
\begin{align*}
\lambda_{\calA}^{\diamondsuit,\star}(1,\{1,3\}^n)&=\zeta^{\sharp}_{\ev,\calA}(1,\{2\}^{2n})\\
\lambda_{\calA}^{\diamondsuit,\star}(\{1,3\}^n,1)&=\zeta^{\sharp}_{\ev,\calA}(\{2\}^{2n},1)\\
\lambda_{\calA}^{\diamondsuit,\star}(2,\{1,3\}^n,1)&=-\zeta^{\sharp}_{\ev,\calA}(\{2\}^{2n+1},1)\\
\lambda^{\diamondsuit,\star}_{\calA}(1,\{1,3\}^n,1)&=\zeta^{\sharp}_{\ev,\calA}(1,\{2\}^{2n},1).
\end{align*}
The first three equalities now follow, as in the proof of Theorem \ref{thm:fin_dia_star_special_values} (ii), from
\begin{align*}
\zeta_{\ev,\calA}^{\sharp}(1,\{2\}^{2n})=\zeta_{\ev,\calA}^{\sharp}(\{2\}^{2n},1)&=\frac{2(-1)^n}{4^n}\zeta_{\ev,\calA}(4n+1)\\
\zeta_{\ev,\calA}^{\sharp}(\{2\}^{2n+1},1)&=\frac{(-1)^n}{4^n}\zeta_{\ev,\calA}(4n+3).
\end{align*}
Moreover, as in the proof of Theorem \ref{thm:fin_dia_star_special_values} (iii),
\begin{align*}
\zeta^{\sharp}_{\ev,\calA}(1,\{2\}^{2n},1)=\frac 12\sum_{j=0}^{2n}(-1)^j\zeta_{\ev,\calA}^{\sharp}(1,\{2\}^j)\zeta_{\ev,\calA}^{\sharp}(1,\{2\}^{2n-j}),
\end{align*}
so the fourth equality follows from the evaluations already obtained. For the last identity, use $\zeta_{\calA}^{\diamondsuit}(\{1,3\}^j)=\delta_{j,0}$, which follows from Proposition \ref{prop:fin_dia_21232}, together with the antipode relation to obtain
\[
\lambda_{\calA}^{\diamondsuit,\star}(3,\{1,3\}^n,1)=\sum_{j=0}^n\lambda_{\calA}^{\diamondsuit,\star}(\{1,3\}^j,1)\zeta_{\calA}^{\diamondsuit}(3,\{1,3\}^{n-j}).
\]
Substituting the first formulas of Theorem \ref{thm:fin_dia_special_values} and Theorem~\ref{thm:fin_lambda_star_special_values} yields the desired identity.
\end{proof}

We first prove a lemma for the next theorem.
\begin{Lem}\label{lem:fin_dia_212}
For nonnegative integers $n,m$, we have
\[
\lambda_{\calA}^{\diamondsuit}(\{2\}^n,1,\{2\}^m)=\begin{cases}\displaystyle(-1)^{n+m}2\binom{2n+2m+1}{2m}Z_{\calA}(2n+2m+1),&m\geq 1\\
(-1)^n2\zeta_{\ev,\calA}(2n+1),&m=0
\end{cases}.
\]

\end{Lem}

\begin{proof}
First, when $m\geq 1$, Theorem \ref{thm:fin_dia_duality} gives
\begin{align*}
\lambda_{\calA}^{\diamondsuit}(\{2\}^n,1,\{2\}^m)&=\zeta_{\calA}^{\diamondsuit}(\{2\}^n,1,\{2\}^m)=\zeta_{\calA}^{\diamondsuit}(\{2\}^{m-1},3,\{2\}^n)=\zeta_{\ev,\calA}(\{2\}^{m-1},3,\{2\}^n)
\end{align*}
and the result follows from Theorem \ref{thm:fin_ev_hphpt}. When $m=0$, the antipode relation and $\zeta_{\ev,\calA}(\{2\}^j)=\zeta_{\ev,\calA}^\star(\{2\}^j)=\delta_{j,0}$ give
\[
\lambda_{\calA}^{\diamondsuit}(\{2\}^n,1)=(-1)^n\lambda_{\calA}^{\diamondsuit,\star}(1,\{2\}^n).
\]
By Theorem \ref{thm:fin_dia_two-one_formula},
\[
\lambda_{\calA}^{\diamondsuit,\star}(1,\{2\}^n)=2\zeta_{\ev,\calA}(2n+1),
\]
which proves the identity.
\end{proof}

\begin{Thm}
For every positive integer $n$, we have
\[
\zeta_{\calA}^{\diamondsuit,\star}(1,\{1,3\}^n)=4(1-(-4)^n)(1+2(-4)^n)Z_{\calA}(4n+1).
\]

\end{Thm}

\begin{proof}

By Theorem \ref{thm:fin_dia_two-one_formula},
\[
\zeta_{\calA}^{\diamondsuit,\star}(1,\{1,3\}^n)=\widetilde{\zeta}_{\ev,\calA}^{\sharp}(1,\{2\}^{2n})
\]
and the definition gives
\[
\widetilde{\zeta}_{\ev,\calA}^{\sharp}(1,\{2\}^{2n})=\lambda_{\calA}^{\diamondsuit}((1,\{2\}^{2n})^{\sharp}).
\]
Since $\lambda_{\calA}^{\diamondsuit}$ satisfies the harmonic relation when one index has maximal height, Lemma \ref{lem:li-wang} shows that this equals
\begin{align*}
\zeta_{\calA}^{\diamondsuit,\star}(1,\{1,3\}^n)&=2\sum_{\substack{0\leq i,j,k\\i+j+k=2n}}(-1)^i\lambda_{\calA}^{\diamondsuit}(\{2\}^i,1,\{2\}^j)\lambda_{\calA}^{\diamondsuit,\star}(\{2\}^k)=2\sum_{\substack{0\leq i,j\\i+j=2n}}(-1)^i\lambda_{\calA}^{\diamondsuit}(\{2\}^i,1,\{2\}^j).
\end{align*}
Here we have used $\lambda^{\diamondsuit,\star}_{\calA}(\{2\}^k)=\zeta^{\star}_{\ev,\calA}(\{2\}^k)=\delta_{k,0}$. Applying Lemma \ref{lem:fin_dia_212} gives
\begin{align*}
\zeta_{\calA}^{\diamondsuit,\star}(1,\{1,3\}^n)&=4\sum_{i=0}^{2n-1}(-1)^i\binom{4n+1}{2i+1}Z_{\calA}(4n+1)+4\zeta_{\ev,\calA}(4n+1)\\
&=4((-4)^n-1-(2^{4n+1}-2))Z_{\calA}(4n+1)\\
&=4(1-(-4)^n)(1+2(-4)^n)Z_{\calA}(4n+1),
\end{align*}
as required.
\end{proof}

The following are analogues of Au and Charlton's evaluations \cite[Remark 4.9]{ac} for regularized multiple zeta values.
\begin{Thm}
For every nonnegative integer $n$, we have
\begin{align*}
\lambda_{\calA}^{\diamondsuit}(3,\{1,3\}^n,1)&=\frac{(-1)^n}{4^n}\sum_{j=0}^{2n+1}\zeta_{\ev,\calA}(2j+1)\zeta_{\ev,\calA}(4n+3-2j)\\
\lambda_{\calA}^{\diamondsuit}(\{1,3\}^n,1)&=\frac{2(-1)^n}{4^n}\zeta_{\ev,\calA}(4n+1).
\end{align*}

\end{Thm}

\begin{proof}
Since $\lambda_{\calA}^{\diamondsuit}$ satisfies the harmonic relation when one index has maximal height, we may use $\lambda_{\calA}^{\diamondsuit,\star}(\{4\}^j)=\delta_{j,0}$ and Lemma \ref{lem:muneta} to obtain
\begin{align*}
\lambda_{\calA}^{\diamondsuit}(3,\{1,3\}^n,1)&=\lambda_{\calA}^{\diamondsuit,\star}(3,\{1,3\}^n,1)\\
\lambda_{\calA}^{\diamondsuit}(\{1,3\}^n,1)&=\lambda_{\calA}^{\diamondsuit,\star}(\{1,3\}^n,1).
\end{align*}
The identity now follows from Theorem \ref{thm:fin_lambda_star_special_values}.
\end{proof}

Saito and Wakabayashi proved the following Bowman--Bradley-type theorem for finite multiple zeta values.

\begin{Thm}[Saito--Wakabayashi {\cite[Theorem 1.4]{sw2}}]
Let $n,m$ be nonnegative integers, at least one of which is positive. For positive odd integers $a,b$ and a positive even integer $c$, we have
\[
\zeta_{\calA}(\{a,b\}^n\ish \{c\}^m)=0.
\]

\end{Thm}

In particular, taking $(a,b,c)=(1,3,2)$, we obtain
\[
\zeta_{\calA}(\{1,3\}^n\ish \{2\}^m)=0,\qquad n+m\geq 1.
\]
Murahara, Onozuka and Seki \cite[Theorem 1.3]{mos} gave one refinement of this identity. We conjecture another refinement.
\begin{Conj}
For nonnegative integers $n,m,r$, we have
\begin{align*}
\zeta_{\calA}(\{1,3\}^n\ish \{2\}^m,\{2\}^r)&\in\calR_{\calA,4n+2m+2r}\\
\zeta_{\calA}((\{1,3\}^n,1)\ish \{2\}^m,\{2\}^r)&\in\calR_{\calA,4n+2m+2r+1}.
\end{align*}

\end{Conj}

We also conjecture the following analogue of Conjecture \ref{conj:112111212}.
\begin{Conj}
For nonnegative integers $n,a,b$, we have
\begin{align*}
\zeta_{\calA}^{\diamondsuit,\star}((((\{3,5\}^n,3)\ish \{2\}^a\ish\{4\}^b)^{\vee})_{\up})&=0\\
\zeta_{\calA}^{\diamondsuit,\star}(((\{3,5\}^n\ish \{2\}^a\ish\{4\}^b)^{\vee})_{\up})&\in\ZZ Z_{\calA}(8n+2a+4b+1),\qquad n+a+b>0.
\end{align*}
In particular, when $a=b=0$,
\begin{align*}
\zeta_{\calA}^{\diamondsuit,\star}(1,1,2,\{1,1,1,2,1,2\}^n)&=0\\
\zeta_{\calA}^{\diamondsuit,\star}(1,\{1,2,1,1,1,2\}^n)&=4(2-(-64)^n((1+\sqrt 2)^{4n}+(1-\sqrt 2)^{4n}))Z_{\calA}(8n+1),\qquad n>0.
\end{align*}

\end{Conj}

\subsection{Algebraic structure}\label{subsec:fin_special_algebra}
Kaneko, Murakami and Yoshihara proposed the following conjecture.
\begin{Conj}[Kaneko--Murakami--Yoshihara {\cite[Conjecture 1.9 (ii)]{kmy}}]
A $\QQ$-basis of $\calZ_\calA$ is given by
\[
\{\zeta_{\ev,\calA}(k_1,\dots,k_r);r\geq 0,k_1,\dots,k_r\geq 3:\mathrm{odd}\}.
\]
\end{Conj}
We can prove the following partial result.
\begin{Thm}
We have $\calZ_{\calA}=\mathrm{span}_\QQ\{\zeta_{\ev,\calA}(k_1,\dots,k_r);r\geq 0,k_1,\dots,k_r\geq 2\}$.
\end{Thm}

\begin{proof}
By Corollary \ref{cor:fin_dia_generate},
\begin{align*}
\calZ_{\calA}=\calZ_{\calA}^{\diamondsuit}.
\end{align*}
Since $\zeta^{\diamondsuit}_\calA=\zeta_{\ev,\calA}$ on indices of maximal height, Theorem \ref{thm:fin_dia_drop1} gives
\begin{align*}
\calZ_{\calA}^{\diamondsuit}=\mathrm{span}_\QQ\{\zeta_{\ev,\calA}(k_1,\dots,k_r);r\geq 0,k_1,\dots,k_r\geq 2\},
\end{align*}
which proves the assertion.
\end{proof}

For integers $d,k$ satisfying $0\leq d\leq k$, let $\calF_d\calZ_{\calA,k}^\diamondsuit$ be the $\QQ$-vector space spanned by the values of $\zeta_{\calA}^{\diamondsuit}$ on admissible indices of weight $k$ and depth at most $d$, and set
\[
\gr_d\calZ_{\calA,k}^{\diamondsuit}\coloneqq \calF_d\calZ_{\calA,k}^{\diamondsuit}/\calF_{d-1}\calZ_{\calA,k}^{\diamondsuit},
\]
with $\calF_{-1}\calZ_{\calA,k}^\diamondsuit\coloneqq0$. Similarly, let $\calF_d\calZ_{\calA,k}^{\lambda,\diamondsuit}$ be the $\QQ$-vector space spanned by the values of $\lambda_{\calA}^{\diamondsuit}$ on indices of weight $k$ and depth at most $d$, and set
\[
\gr_d\calZ_{\calA,k}^{\lambda,\diamondsuit}\coloneqq \calF_d\calZ_{\calA,k}^{\lambda,\diamondsuit}/\calF_{d-1}\calZ_{\calA,k}^{\lambda,\diamondsuit},
\]
with $\calF_{-1}\calZ_{\calA,k}^{\lambda,\diamondsuit}\coloneqq0$. The following conjecture corresponds to the case $f=\chi$ of Conjecture \ref{conj:sym_bk} (ii) and (iv).
\begin{Conj}\label{conj:fin_bk}
The following assertions hold.
\begin{enumerate}[(i)]
\item As formal power series in $u,v$, we have
\[
\sum_{0\leq k,d}(\dim_\QQ\gr_d\calZ_{\calA,k}^{\diamondsuit})u^kv^d=\frac{1}{1-\OO(u)v}.
\]

\item As formal power series in $u,v$, we have
\begin{align*}
\sum_{0\leq k,d}(\dim_{\QQ}\gr_d\calZ_{\calA,k}^{\lambda,\diamondsuit})u^kv^d&=\frac{1}{1-\OO_1(u)v+\EE(u)u^2v^2(1-v)}.
\end{align*}

\end{enumerate}
\end{Conj}

\section{Block transforms}\label{sec:block_transform}

We study the block transform $\rho$ and the symmetric block transforms $\widehat{\rho},\widehat{\varrho}$ introduced in Section \ref{sec:specialization}.

\subsection{Duality}\label{subsec:rho_duality}
The block transform satisfies the following duality.
\begin{Thm}[Duality]\label{thm:rho_duality}
For every admissible index $\bk$, we have
\[
\rho(\rho(\bk)^{\dagger})=2^{\wt(\bk)}\bk^{\dagger}.
\]

\end{Thm}

\begin{proof}
The assertion is immediate when $\bk$ is empty. For a nonempty admissible index $\bk$, we must show that the following identity holds on $Y\mathfrak{H}X$:
\begin{align*}
\rho\circ\tau\circ\rho\circ\tau=2^{\wt}.
\end{align*}
Here the linear map $2^{\wt}$ is defined on words $w$ by
\[
2^{\wt}(w)\coloneqq 2^{\wt(w)}w.
\]
Composing on the right with $\tau\circ S$ and on the left with $(\tau\circ S)^{-1}=S^{-1}\circ\tau$ and using the definition of $\rho$, we obtain an equivalent identity. Set
\[
f\coloneqq S^{-1}\circ\tau\circ2^{\dep}\circ S\circ (-1)^{\wt-\dep}.
\]
It remains to show that
\[
f\circ \mu^{-1}\circ f\circ \mu^{-1}=2^{\wt}.
\]
We prove this last identity. By the definition of $f$, for an admissible index $\bk=(k_1,\dots,k_r)$ with $k\coloneqq \wt(\bk)$, we have
\begin{align*}
&f(YX^{k_1-1}\cdots YX^{k_r-1})\\
&=(S^{-1}\circ\tau\circ2^{\dep}\circ S)(Y(-X)^{k_1-1}\cdots Y(-X)^{k_r-1})\\
&=(S^{-1}\circ\tau)(2Y(-X)^{k_1-1}(2Y+X)(-X)^{k_2-1}\cdots (2Y+X)(-X)^{k_r-1})\\
&=2S^{-1}((-Y)^{k_r-1}(2X+Y)\cdots (-Y)^{k_2-1}(2X+Y)(-Y)^{k_1-1}X)\\
&=-2Y(X-Y)^{k_r-2}(X+Y)(X-Y)^{k_{r-1}-1}(X+Y)\cdots (X-Y)^{k_2-1}(X+Y)(X-Y)^{k_1-1}X.
\end{align*}
Define a commutative binary operation $\diamond$ on $\{X,Y\}$ by
\[
X\diamond X\coloneqq Y\diamond Y\coloneqq Y,\quad X\diamond Y\coloneqq Y\diamond X\coloneqq X.
\]
Then $G=(\{X,Y\},\diamond)$ is an abelian group. By the definition of $\mu^{-1}$, for $Yu_1\cdots u_rX\in Y\mathfrak{H}X$ we have
\[
\mu^{-1}(Yu_1\cdots u_rX)=Y(u_1\diamond u_2)\cdots (u_{r-1}\diamond u_r)(u_r\diamond X)X.
\]
Define characters $\chi_X,\chi_Y$ of $G$ by
\begin{align*}
\chi_Y(Y)\coloneqq\chi_Y(X)\coloneqq1,\quad \chi_X(Y)\coloneqq1,\quad \chi_X(X)\coloneqq-1.
\end{align*}
Their products satisfy $\chi_u\chi_v=\chi_{u\diamond v}$ for $u,v\in G$. In this notation, for $w_1,\dots,w_r\in\{X,Y\}$ the formula above reads
\begin{align*}
&f(Yw_1\cdots w_rX)=-2(-1)^{\#\{i\in [r];w_i=X\}}\sum_{u_1,\dots,u_r\in G}\chi_{w_r}(u_1)\cdots \chi_{w_1}(u_r)Yu_1\cdots u_rX.
\end{align*}
Substituting $u_i=v_i\diamond v_{i+1}, \quad v_{r+1}\coloneqq X$ gives
\begin{align*}
&f(Yw_1\cdots w_rX)\\
&=-2(-1)^{\#\{i\in [r];w_i=X\}}\sum_{v_1,\dots,v_r\in G}\chi_{w_r}(v_1\diamond v_2)\cdots \chi_{w_1}(v_{r}\diamond v_{r+1})Y(v_1\diamond v_2)\cdots (v_{r}\diamond v_{r+1})X\\
&=-2(-1)^{\#\{i\in [r];w_i=X\}}\\
&\qquad\cdot\sum_{v_1,\dots,v_r\in G}\chi_{w_r}(v_1)(\chi_{w_r}\chi_{w_{r-1}})(v_2)\cdots (\chi_{w_2}\chi_{w_1})(v_r)\chi_{w_1}(v_{r+1})Y(v_1\diamond v_2)\cdots (v_r\diamond v_{r+1})X\\
&=-2(-1)^{\#\{i\in [r];w_i=X\}}\chi_{w_1}(X)\mu^{-1}\left(\sum_{v_1,\dots,v_r\in G}\chi_{w_r}(v_1)\chi_{w_r\diamond w_{r-1}}(v_2)\cdots \chi_{w_2\diamond w_1}(v_r)Yv_1\cdots v_rX\right)\\
&=(-1)^{\#\{i\in [r];w_i=X\}}\mu^{-1}\left(f(Y(w_1\diamond w_2)\cdots (w_{r-1}\diamond w_r)w_r X)\right).
\end{align*}
The last equality uses the identity obtained on setting $w_{r+1}\coloneqq Y$,
\[
(-1)^{\#\{i\in [r];w_i\diamond w_{i+1}=X\}}=(-1)^{\#\{i\in [r];w_i=X\}}\cdot (-1)^{\#\{i\in [r];w_{i+1}=X\}}=\chi_{w_1}(X).
\]
Setting $\eta(X)\coloneqq Y, \eta(Y)\coloneqq-X$, we may rewrite the result as
\begin{align*}
f(Y\eta(w_1)\cdots \eta(w_r)X)&=\mu^{-1}\left(f(Y(w_1\diamond w_2)\cdots (w_{r-1}\diamond w_r)(w_r\diamond X) X)\right)\\
&=\mu^{-1}\left(f(\mu^{-1}(Yw_1\cdots w_rX))\right).
\end{align*}
Applying $X\mapsto X-Y, Y\mapsto X+Y$ twice gives $X\mapsto -2Y,Y\mapsto 2X$. Thus the explicit formula above yields
\begin{align*}
&f(f(Y\eta(w_1)\cdots \eta(w_r)X))=2^{r+2}Yw_1\cdots w_rX,
\end{align*}
as required.
\end{proof}

For any admissible index $\bk$, the theorem shows that, among the four identities
\begin{align*}
\zeta(\bk)&=\zeta(\bk^\dagger),\quad \xi(\bk)=\lambda(\bk^\dagger)\\
\zeta(\bk)&=2^{-\wt(\bk)}\xi(\rho(\bk)),\quad \lambda(\bk)=\zeta(\rho(\bk))
\end{align*}
any three imply the fourth. For an admissible index $\bk=(k_1,\dots,k_r)$, define
\[
\rot(\bk)\coloneqq Y(X-Y)^{k_r-2}(X+Y)(X-Y)^{k_{r-1}-1}(X+Y)\cdots (X-Y)^{k_2-1}(X+Y)(X-Y)^{k_1-1}X.
\]
Its relation to $f$ in Theorem \ref{thm:rho_duality} is given by
\[
f(\bk)=-2\rot(\bk).
\]
We record the identities obtained in the proof as a lemma.

\begin{Lem}\label{lem:rotation}
Let $\alpha$ be the automorphism of $\mathfrak{H}$ determined by $\alpha(X)\coloneqq -Y, \alpha(Y)\coloneqq X$. For $w\in \mathfrak{H}$, we have
\begin{align*}
\mu(\rot(YwX))&=\rot(\mu^{-1}(Y\alpha(w)X))\\
\rot(\rot(YwX))&=Y\alpha(2^{\wt}(w))X.
\end{align*}

\end{Lem}

\subsection{Two-one formula}\label{subsec:block_two-one}
In this subsection we complete the proofs of the second identities in
Theorem \ref{thm:sym_block_transform} and
Theorem \ref{thm:sym_two-one_formula}.
First we use the previously established results, namely
the first identity in Theorem \ref{thm:sym_two-one_formula} and
Theorem \ref{thm:star_sym_block},
to prove the second identity in Theorem \ref{thm:sym_block_transform}.
Next we use the previously established results, namely the first identities in
Theorem \ref{thm:sym_block_transform} and
Theorem \ref{thm:second_sym_block_transform}, together with
Theorem \ref{thm:star_sym_block},
Theorem \ref{thm:second_star_sym_block},
to prove the second identity in Theorem \ref{thm:sym_two-one_formula}.

The first identity in Theorem \ref{thm:sym_two-one_formula} gives, for a nonempty index $\bk$,
\[
\lambda_{\calRS}^{\star}(\mu(\bk_{\up}))=-\lambda_{\calRS}^{\star}(\mu(\bk),1)=(-1)^{\wt(\bk)-\dep(\bk)}\zeta_{\calK,1}^{\sharp}(\bk).
\]
Averaging the two expressions and using $\mu(\bk_{\up})^{\vee}=(\mu(\bk),1)$, we obtain, with $\overline{\tau}(\bk)\coloneqq \bk^{\vee}$,
\[
\frac 12\lambda_{\calRS}^{\star}((1-\overline{\tau})\mu(\bk_{\up}))=(-1)^{\wt(\bk)-\dep(\bk)}\zeta_{\calK,1}^{\sharp}(\bk).
\]
The Kaneko--Xu--Yamamoto identity rewrites $\zeta^{\sharp}_{\calK,1}(\bk)$ on the right as
\begin{align*}
\zeta_{\calK,1}^{\sharp}(\bk)=2^{\dep(\bk)}\zeta^{\star}(((S^{-\frac 12}(\bk))^{\vee})_{\up}).
\end{align*}
Thus, for a nonempty admissible index $\bk$, set
\begin{align*}
\widehat{\rho}^\star(\bk)\coloneqq \frac 12((1-\overline{\tau})\circ \mu)((((-1)^{\wt-\dep}\circ S\circ 2^{-\dep}\circ\overline{\tau})(\bk_{\down}))_{\up})
\end{align*}
and put $\widehat{\rho}^{\star}(\varnothing)\coloneqq \varnothing$. Then the preceding identity takes the following form for every admissible index $\bk$:
\begin{align*}
\zeta^{\star}(\bk)=\lambda_{\calRS}^{\star}(\widehat{\rho}^{\star}(\bk)).
\end{align*}
We have the following result.

\begin{Thm}\label{thm:star_sym_block}
For every admissible index $\bk$, we have
\[
2^{-\wt(\bk)}\widehat{\rho}(\bk^\star)={\widehat{\rho}^{\star}(\bk)}^\star.
\]

\end{Thm}

\begin{proof}
If $\bk$ is empty, the result follows from the definition. Assume that $\bk$ is nonempty. Replacing $\bk$ by $S^{-1}(\bk)$, we shall prove the equivalent identity
\[
2^{-\wt(\bk)}\widehat{\rho}(\bk)={\widehat{\rho}^{\star}(S^{-1}(\bk))}^\star.
\]
Identifying indices with words and writing $\bk=(k_1,\dots,k_r)$, we obtain by direct calculation
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
{\widehat{\rho}^{\star}(S^{-1}(\bk))}&=\widehat{\rho}^{\star}(YX^{k_1-1}(Y-X)X^{k_2-1}\cdots (Y-X)X^{k_r-1})\\
&=\frac 12((1-\overline{\tau})\circ \mu)(((-1)^{\wt-\dep}\circ S\circ 2^{-\dep}\circ\overline{\tau})(YX^{k_1-1}(Y-X)X^{k_2-1}\cdots (Y-X)X^{k_r-2})X)\\
&=\frac 12((1-\overline{\tau})\circ \mu)(((-1)^{\wt-\dep}\circ S\circ 2^{-\dep})(Y^{k_1}(X-Y)Y^{k_2-1}\cdots (X-Y)Y^{k_r-2})X)\\
&=\frac 1{2^{\wt(\bk)}}((1-\overline{\tau})\circ \mu)(((-1)^{\wt-\dep}\circ S)(Y^{k_1}(2X-Y)Y^{k_2-1}\cdots (2X-Y)Y^{k_r-2})X)\\
&=\frac{(-1)^{r-1}}{2^{\wt(\bk)}}((1-\overline{\tau})\circ \mu)(Y(Y-X)^{k_1-1}(Y+X)(Y-X)^{k_2-1}\cdots (Y+X)(Y-X)^{k_r-2}X).
\end{align*}
\endgroup
Write the word corresponding to $\bk$ in the form
\[
YX^{k_1-1}\cdots YX^{k_r-1}=Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s},\qquad a_1,\dots,a_s,b_1,\dots,b_s\geq 1.
\]
Then Lemma \ref{lem:rotation} gives
\begin{align*}
&\mu(Y(Y-X)^{k_1-1}(Y+X)(Y-X)^{k_2-1}\cdots (Y+X)(Y-X)^{k_r-2}X)\\
&=(-1)^{b_1+\cdots+b_s-1}\mu(\rot(YX^{b_s-1}Y^{a_s}X^{b_{s-1}}Y^{a_{s-1}}\cdots X^{b_2}Y^{a_2}X^{b_1}Y^{a_1-1}X))\\
&=\rot(\mu^{-1}(Y^{b_s}X^{a_s}\cdots Y^{b_1}X^{a_1}))\\
&=\begin{cases}
\rot(Y^{b_s-1}XY^{a_s-1}X\cdots Y^{b_1-1}XY^{a_1-1}X),&b_s\geq 2\\
\rot(Y^{a_s}X\cdots Y^{b_1-1}XY^{a_1-1}X),&b_s=1
\end{cases}\\
&=\begin{cases}
Y(X+Y)^{a_1-1}(X-Y)(X+Y)^{b_1-1}(X-Y)\cdots (X+Y)^{a_s-1}(X-Y)(X+Y)^{b_s-2}X,&b_s\geq 2\\
Y(X+Y)^{a_1-1}(X-Y)(X+Y)^{b_1-1}(X-Y)\cdots (X+Y)^{a_s-1}X,&b_s=1
\end{cases}.
\end{align*}
Thus, in either case,
\begin{align*}
&((1-\overline{\tau})\circ \mu)(Y(Y-X)^{k_1-1}(Y+X)(Y-X)^{k_2-1}\cdots (Y+X)(Y-X)^{k_r-2}X)\\
&=Y(X+Y)^{a_1-1}(X-Y)(X+Y)^{b_1-1}(X-Y)\cdots (X+Y)^{a_s-1}(X-Y)(X+Y)^{b_s-1}
\end{align*}
and hence
\begin{align*}
&\widehat{\rho}^{\star}(S^{-1}(\bk))^{\star}\\
&=\frac{(-1)^{a_1+\cdots+a_s-1}}{2^{\wt(\bk)}}Y(2X+Y)^{a_1-1}(-Y)(2X+Y)^{b_1-1}(-Y)\cdots (2X+Y)^{a_s-1}(-Y)(2X+Y)^{b_s-1}\\
&=\frac 1{2^{\wt(\bk)}}\widehat{\rho}(\bk),
\end{align*}
as required.
\end{proof}

We can now prove the second identity in Theorem \ref{thm:sym_block_transform}.
\begin{proof}[Proof of the second identity in Theorem \ref{thm:sym_block_transform}]
By Theorem \ref{thm:star_sym_block} and the first identity in Theorem \ref{thm:sym_two-one_formula}, for any admissible index $\bk$ we have
\begin{align*}
\zeta(\bk)&=\lambda^{\star}_{\calRS}(\widehat{\rho}^{\star}(S^{-1}(\bk)))=2^{-\wt(\bk)}\lambda_{\calRS}(\widehat{\rho}(\bk)),
\end{align*}
as claimed.
\end{proof}

Next, for a nonempty index $\bk$, set
\begin{align*}
\widehat{\varrho}^{\star}(\bk)\coloneqq \frac 12((1+\overline{\tau})\circ\mu)(((-1)^{\wt-\dep}\circ S\circ 2^{-\dep}\circ\overline{\tau})(\bk)_{\up})
\end{align*}
and put $\widehat{\varrho}^\star(\varnothing)\coloneqq-\frac 12(1)$. We obtain the following result.
\begin{Thm}\label{thm:second_star_sym_block}
For every index $\bk$, we have
\begin{align*}
2^{-\wt(\bk)-1}\widehat{\varrho}(\bk^\star)=-\widehat{\varrho}^{\star}(\bk)^{\star}.
\end{align*}

\end{Thm}

\begin{proof}
The case of the empty index follows by direct verification. Suppose that $\bk$ is nonempty. We shall prove the equivalent identity obtained by the substitution $\bk\mapsto S^{-1}(\bk)$,
\begin{align*}
2^{-\wt(\bk)-1}\widehat{\varrho}(\bk)=-\widehat{\varrho}^{\star}(S^{-1}(\bk))^{\star}.
\end{align*}
A calculation as in Theorem \ref{thm:star_sym_block} gives, for an index $\bk=(k_1,\dots,k_r)$,
\begin{align*}
\widehat{\varrho}^{\star}(S^{-1}(\bk))
&=\frac{(-1)^{r-1}}{2^{\wt(\bk)+1}}((1+\overline{\tau})\circ\mu)(Y(Y-X)^{k_1-1}(Y+X)(Y-X)^{k_2-1}\cdots (Y+X)(Y-X)^{k_r-1}X).
\end{align*}
Write the word corresponding to $\bk$ in the form
\[
YX^{k_1-1}\cdots YX^{k_r-1}=Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s}Y^{a_{s+1}-1},\qquad a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1.
\]
Then Lemma \ref{lem:rotation} gives
\begin{align*}
&\mu(Y(Y-X)^{k_1-1}(Y+X)(Y-X)^{k_2-1}\cdots (Y+X)(Y-X)^{k_r-1}X)\\
&=(-1)^{b_1+\cdots+b_s}\mu(\rot(Y^{a_{s+1}}X^{b_s}\cdots Y^{a_2}X^{b_1}Y^{a_1-1}X))\\
&=\rot(\mu^{-1}(YX^{a_{s+1}-1}Y^{b_s}X^{a_s}\cdots Y^{b_1}X^{a_1}))\\
&=\begin{cases}
\rot(Y^{a_{s+1}-1}XY^{b_s-1}XY^{a_s-1}X\cdots Y^{b_1-1}XY^{a_1-1}X),&a_{s+1}\geq 2\\
\rot(Y^{b_s}XY^{a_s-1}X\cdots Y^{b_1-1}XY^{a_1-1}X),&a_{s+1}=1
\end{cases}\\
&=\begin{cases}
Y\left(\prod_{j=1}^s(X+Y)^{a_j-1}(X-Y)(X+Y)^{b_j-1}(X-Y)\right)(X+Y)^{a_{s+1}-2}X,&a_{s+1}\geq 2\\
Y(X+Y)^{a_1-1}(X-Y)(X+Y)^{b_1-1}\cdots (X-Y)(X+Y)^{a_s-1}(X-Y)(X+Y)^{b_s-1}X,&a_{s+1}=1
\end{cases}.
\end{align*}
Hence in either case
\begin{align*}
&((1+\overline{\tau})\circ \mu)(Y(Y-X)^{k_1-1}(Y+X)(Y-X)^{k_2-1}\cdots (Y+X)(Y-X)^{k_r-1}X)\\
&=Y\left(\prod_{j=1}^s(X+Y)^{a_j-1}(X-Y)(X+Y)^{b_j-1}(X-Y)\right)(X+Y)^{a_{s+1}-1}
\end{align*}
and hence
\begin{align*}
&\widehat{\varrho}^{\star}(S^{-1}(\bk))^\star\\
&=\frac{(-1)^{a_1+\cdots+a_{s+1}}}{2^{\wt(\bk)+1}}Y\left(\prod_{j=1}^s(2X+Y)^{a_j-1}(-Y)(2X+Y)^{b_j-1}(-Y)\right)(2X+Y)^{a_{s+1}-1}=-\frac 1{2^{\wt(\bk)+1}}\widehat{\varrho}(\bk),
\end{align*}
as required.
\end{proof}

We can now prove the second identity in Theorem \ref{thm:sym_two-one_formula}.

\begin{proof}[Proof of the second identity in Theorem \ref{thm:sym_two-one_formula}]
By duality, for every index $\bk$, we have
\[
\zeta_{\calRS}^{\star}(\mu(\bk_{\up}))=-\overline{\zeta^{\star}_{\calRS}(\mu(\bk,1))}.
\]
It is therefore enough to prove the averaged identity
\[
\frac 12(\zeta_{\calRS}^\star(\mu(\bk_{\up}))-\overline{\zeta^{\star}_{\calRS}(\mu(\bk,1))})=(-1)^{\wt(\bk)-\dep(\bk)}2^{-\wt(\bk)-1}(\xi_{\calK,1}^{\sharp}(\bk)-\pi i\xi_{\calRS}^{\sharp}(\bk)).
\]
On the right, comparing the coefficients of $t$ in the third identity in Corollary \ref{cor:special_kxy} (i) and using Theorem \ref{thm:special_duality} (ii) gives
\begin{align*}
\xi_{\calK,1}^{\sharp}(\bk)&=2^{\dep(\bk)}\chi^{\star}(((S^{-\frac 12}(\bk))^{\vee})_{\up})\\
\xi_{\calRS}^{\sharp}(\bk)&=-2^{\dep(\bk)}\chi^{\star}_{\calRS}((S^{-\frac 12}(\bk))^{\vee}).
\end{align*}
Thus the real part of the desired identity is equivalent to the following identity for admissible indices $\bk$:
\begin{align*}
\chi^{\star}(\bk)&=2^{\wt(\bk)}\Re\,\zeta_{\calRS}^{\star}(\widehat{\rho}^{\star}(\bk)).
\end{align*}
Its imaginary part is equivalent to the following identity for indices $\bk$:
\begin{align*}
\chi^{\star}_{\calRS}(\bk)&=\frac{2^{\wt(\bk)+1}}{\pi}\Im\,\zeta_{\calRS}^{\star}(\widehat{\varrho}^{\star}(\bk)).
\end{align*}
To obtain the first of these identities, use the first identity in Theorem \ref{thm:sym_block_transform} and Theorem \ref{thm:star_sym_block} to write
\[
\chi^{\star}(\bk)=\zeta_{\calRS}(\widehat{\rho}(\bk^\star))=2^{\wt(\bk)}\zeta_{\calRS}^{\star}(\widehat{\rho}^{\star}(\bk))
\]
and take real parts. For the second, the first identity in Theorem \ref{thm:second_sym_block_transform} and Theorem \ref{thm:second_star_sym_block} give
\begin{align*}
\chi_{\calRS}^{\star}(\bk)&=-\frac 1{\pi i}\zeta_{\calRS}(\widehat{\varrho}(\bk^{\star}))=\frac{2^{\wt(\bk)+1}}{\pi i}\zeta_{\calRS}^\star(\widehat{\varrho}^\star(\bk))
\end{align*}
and taking real parts proves the assertion.
\end{proof}

\subsection{Block transform of the cyclic sum formula}\label{subsec:block_cyclic}

For $W,u_1,\dots,u_r\in \{X,Y\}$, define the linear map $\cyc:\mathfrak{H}\to \mathfrak{H}$ by
\[
\cyc(u_1\cdots u_r)\coloneqq \sum_{\substack{1\leq i\leq r}}u_{i+1}\cdots u_ru_1\cdots u_i.
\]
For $w\in\mathfrak{H}, u\in\{X,Y\}$, define the linear map $\alpha_W$ on $\mathfrak{H}$ by setting, on nonconstant words,
\[
\alpha_W(wu)\coloneqq \delta_{W,u} wX,
\]
and on the constant word, $\alpha_W(1_{\mathfrak{H}})\coloneqq 0$. With these maps, set
\[
\cyc_W\coloneqq \alpha_W\circ\cyc.
\]
This is related to $C_W$ in the proof of Theorem \ref{thm:cyclic} by
\[
C_W(w)=Y\cyc_W(w),\qquad w\in\mathfrak{H}.
\]
The argument in that proof shows that the first identity in Theorem \ref{thm:cyclic} is equivalent to the following identity for an index $(k_1,\dots,k_r)$ with at least one entry greater than or equal to $2$:
\[
\xi((C_X-C_Y)(YX^{k_1-1}\cdots YX^{k_r-1})|x,y)=(-1)^rk((-1)^k\zeta(k+1|x)-\zeta(k+1|y)).
\]
If $k\geq 1$, the definition and duality give
\begin{align*}
\xi((C_X-C_Y)(X^k)|x,y)&=k\xi(k+1|x,y)\\
&=k(\zeta(k+1)+(-1)^{k}\zeta(k+1|x)-\zeta(k+1|y)-(-1)^{k}\zeta(k+1|x+y))\\
\xi((C_X-C_Y)(Y^k)|x,y)&=-k\xi(\{1\}^{k-1},2|x,y)\\
&=-k(\zeta(k+1)+(-1)^{k}\zeta(k+1|y)-\zeta(k+1|x)-(-1)^{k}\zeta(k+1|x+y)).
\end{align*}
Hence, for every word $w$ of weight $k$, we have the general identity
\begin{align*}
&\xi((C_X-C_Y)(w)|x,y)\\
&=k((\delta_{\dep(w),0}-\delta_{\dep(w),k})(\zeta(k+1)-(-1)^k\zeta(k+1|x+y))\\
&\qquad+(-1)^{k-\dep(w)}\zeta(k+1|x)-(-1)^{\dep(w)}\zeta(k+1|y)).
\end{align*}
Here $\dep(w)$ extends the depth of an index to words and denotes the degree of $w$ in $Y$. Similarly, the star version in Theorem \ref{thm:cyclic} becomes
\begin{align*}
&\xi^\star(C_X(w)|x,y)\\
&=k((1-\delta_{\dep(w),k})(\zeta(k+1)-(-1)^k\zeta(k+1|x+y))+\delta_{\dep(w),0}((-1)^k\zeta(k+1|x)-\zeta(k+1|y))).
\end{align*}
Specialization gives the following result.
\begin{Prop}\label{prop:special_cyclic}
Let $f\in\{\zeta,\xi,\lambda,\chi\}$ and let $k$ be a positive integer. Then the following assertions hold.
\begin{enumerate}[(i)]
\item For a word $w$ of weight $k$, we have
\begin{align*}
&f((C_X-C_Y)(w))\\
&=(\delta_{\dep(w),0}-\delta_{\dep(w),k})k\zeta(k+1)+k\zeta_{\od}(k+1)\begin{cases}
0,&f=\zeta\\
(-1)^{k-\dep(w)},&f=\xi\\
(-1)^{\dep(w)+1},&f=\lambda\\
(\delta_{\dep(w),0}-\delta_{\dep(w),k})(-1)^{k+1},&f=\chi
\end{cases}.
\end{align*}

\item For a word $w$ of weight $k$, we have
\begin{align*}
f^\star(C_X(w))&=k(1-\delta_{\dep(w),k})\zeta(k+1)-k\zeta_{\od}(k+1)\begin{cases}
0,&f=\zeta\\
(-1)^{k+1}\delta_{\dep(w),0},&f=\xi\\
\delta_{\dep(w),0},&f=\lambda\\
(-1)^{k}(1-\delta_{\dep(w),k}),&f=\chi
\end{cases}.
\end{align*}

\end{enumerate}
\end{Prop}

Next define the linear maps on $\mathfrak{H}$ by setting, for $w\in\mathfrak{H}$,
\begin{align*}
\widetilde{c}(wX)&\coloneqq-Xw,\quad \widetilde{c}(wY)\coloneqq (X+Y)w\\
\overline{c}(wX)&\coloneqq-Xw,\quad \overline{c}(wY)\coloneqq Yw\\
c^\dagger(wX)&\coloneqq Yw,\quad c^\dagger(wY)\coloneqq Xw
\end{align*}
and taking $\widetilde{c}(1_{\mathfrak{H}})=\overline{c}(1_{\mathfrak{H}})=c^\dagger(1_{\mathfrak{H}})=1_{\mathfrak{H}}$. For a word $w\in\mathfrak{H}$ and $W\in\{X,Y\}$, set
\begin{align*}
\widetilde{\cyc}(w)&\coloneqq \sum_{j=0}^{2\wt(w)-1}\widetilde{c}^j(w),\quad \overline{\cyc}(w)\coloneqq \sum_{j=0}^{2\wt(w)-1}\overline{c}^j(w)\\
\cyc^\dagger(w)&\coloneqq \sum_{j=0}^{2\wt(w)-1}(c^\dagger)^j(w)\\
\widetilde{\cyc}_W&\coloneqq \alpha_W\circ\widetilde{\cyc},\quad \widetilde{C}_W(w)\coloneqq Y\widetilde{\cyc}_W(w)\\
\overline{\cyc}_W&\coloneqq \alpha_W\circ\overline{\cyc},\quad \overline{C}_W(w)\coloneqq Y\overline{\cyc}_W(w)\\
\cyc_W^\dagger&\coloneqq \alpha_W\circ \cyc^\dagger,\quad C_W^\dagger(w)\coloneqq Y\cyc_W^\dagger(w).
\end{align*}
Define the homomorphism $\sigma^t:\mathfrak{H}\to \mathfrak{H}[t]$ by
\[
\sigma^t(X)\coloneqq X,\quad \sigma^t(Y)\coloneqq Y+tX
\]
and set
\[
\sigma^{\sharp}\coloneqq \sigma^{\frac 12}\circ 2^{\dep}.
\]
Let $\iota$ be the automorphism of $\mathfrak{H}$ that interchanges $X,Y$. Identifying $X,Y$ with the labels $0,1$, respectively,
we see that $\cyc^\dagger$ sums the twisted rotations of Hirose and Sato \cite[Definition 1.5]{hs4} for $g(z)=1-z$.
Our map $c^\dagger$ rotates in the opposite direction, which gives the same sum over all $2\wt(w)$ rotations.
See also \cite[Theorems 1.8 and 1.9]{hs4} for their twisted sandwiched cyclic sum formula.

\begin{Prop}\label{prop:mu_cyclic}
The following assertions hold.
\begin{enumerate}[(i)]
\item If a word $w\in\mathfrak{H}$ satisfies $\wt(w)\equiv\dep(w)\pmod 2$, then
\begin{align*}
\mu((C_X+C_Y)(w))&=C_X((1+\iota)(Y^{-1}\mu(Yw)))\\
\mu((\overline{C}_X-\overline{C}_Y)(w))&=2C_X((1-\iota)(Y^{-1}\mu(Yw))).
\end{align*}

\item If a word $w\in\mathfrak{H}$ satisfies $\wt(w)\not\equiv\dep(w)\pmod 2$, then
\begin{align*}
\mu((C_X+C_Y)(w))&=C_X^\dagger(Y^{-1}\mu(Yw)).
\end{align*}

\end{enumerate}
\end{Prop}

\begin{proof}
We first prove (i). Write $w=vY^n$ with $v\in \QQ\oplus \mathfrak{H}X$ and a nonnegative integer $n$. By definition, the left-hand side becomes
\begin{align*}
(C_X+C_Y)(w)&=(C_X+C_Y)(Y^nv)\\
(\overline{C}_X-\overline{C}_Y)(w)&=(\overline{C}_X-\overline{C}_Y)(Y^nv).
\end{align*}
By the definition of $\mu$, the right-hand side becomes
\begin{align*}
&C_X((1\pm\iota)(Y^{-1}\mu(Yw)))\\
&=C_X((1\pm\iota)(Y^{-1}\mu(Yv)Y^n))=C_X((1\pm\iota)(Y^{n-1}\mu(Yv)))=C_X((1\pm\iota)(Y^{-1}\mu(Y^{n+1}v))).
\end{align*}
The last equality uses $\wt(v)\equiv \dep(v)\pmod 2$, which follows from $\wt(w)\equiv \dep(w)\pmod 2$. Thus it suffices to treat words $w\in \QQ\oplus\mathfrak{H}X$. If $w=Y^k,k\geq 0$, direct computation shows that the two sides of the first and second identities agree, with common values $kYX^k, -2kYX^k$, respectively. Otherwise, since $\wt(w)\equiv \dep(w)\pmod 2$, we may write
\begin{align*}
w=Y^{a_1-1}XY^{b_1-1}X\cdots Y^{a_s-1}XY^{b_s-1}X,\qquad a_1,\dots,a_s,b_1,\dots,b_s\geq 1.
\end{align*}
Then
\[
Y^{-1}\mu(Yw)=Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s}
\]
and hence
\begin{align*}
C_X(Y^{-1}\mu(Yw))&=\sum_{i=1}^s\sum_{j=0}^{b_i-1}YX^jY^{a_{i+1}}X^{b_{i+1}}\cdots Y^{a_s}X^{b_s}Y^{a_1}X^{b_1}\cdots Y^{a_i}X^{b_i-j}\\
C_X(\iota(Y^{-1}\mu(Yw)))&=\sum_{i=1}^s\sum_{j=0}^{a_i-1}YX^jY^{b_i}X^{a_{i+1}}\cdots Y^{b_s}X^{a_1}Y^{b_1}X^{a_2}\cdots Y^{b_{i-1}}X^{a_i-j}.
\end{align*}
It follows that
\begin{align*}
&\mu^{-1}(C_X(Y^{-1}\mu(Yw)))\\
&=\sum_{i=1}^s\sum_{j=1}^{b_i-1}YY^{j-1}XY^{a_{i+1}-1}XY^{b_{i+1}-1}X\cdots Y^{a_s-1}XY^{b_s-1}XY^{a_1-1}XY^{b_1-1}X\cdots Y^{a_i-1}XY^{b_i-j-1}X\\
&\qquad+\sum_{i=1}^sYY^{a_{i+1}-1}XY^{b_{i+1}-1}X\cdots Y^{a_s-1}XY^{b_s-1}XY^{a_1-1}XY^{b_1-1}X\cdots Y^{a_i-1}XY^{b_i-1}X\\
&\mu^{-1}(C_X(\iota(Y^{-1}\mu(Yw))))\\
&=\sum_{i=1}^s\sum_{j=1}^{a_i-1}YY^{j-1}XY^{b_i-1}XY^{a_{i+1}-1}X\cdots Y^{b_s-1}XY^{a_1-1}XY^{b_1-1}XY^{a_2-1}X\cdots Y^{b_{i-1}-1}XY^{a_i-j-1}X\\
&\qquad+\sum_{i=1}^sYY^{b_i-1}XY^{a_{i+1}-1}X\cdots Y^{b_s-1}XY^{a_1-1}XY^{b_1-1}XY^{a_2-1}X\cdots Y^{b_{i-1}-1}XY^{a_i-1}X.
\end{align*}
Taking the sum and difference gives
\begin{align*}
\mu^{-1}(C_X((1+\iota)(Y^{-1}\mu(Yw))))&=(C_X+C_Y)(w)\\
\mu^{-1}(C_X((1-\iota)(Y^{-1}\mu(Yw))))&=\frac 12(\overline{C}_X-\overline{C}_Y)(w),
\end{align*}
which proves the identities. Here the last equality uses $\wt(w)\equiv \dep(w)\pmod 2$, which gives
\[
\overline{\cyc}(w)=2\sum_{j=0}^{\wt(w)-1}\overline{c}^j(w).
\]

We next prove (ii). Write $w=vY^n$ with $v\in \mathfrak{H}X$ and a nonnegative integer $n$. By definition, the left-hand side becomes
\[
(C_X+C_Y)(w)=(C_X+C_Y)(Y^nv).
\]
By the definition of $\mu$, the right-hand side becomes
\begin{align*}
C_X^\dagger(Y^{-1}\mu(Yw))&=C_X^\dagger(Y^{-1}\mu(Yv)Y^n)=C_X^\dagger(X^nY^{-1}\mu(Yv))=C_X^\dagger(Y^{-1}\mu(Y^{n+1}v)).
\end{align*}
The last equality uses $\wt(v)\not\equiv\dep(v)\pmod 2$, which follows from $\wt(w)\not\equiv\dep(w)\pmod 2$. Thus, for some positive odd integer $r$ we may write
\[
w=\prod_{i=1}^rY^{a_i-1}X,\qquad a_1,\dots,a_r\geq 1.
\]
Then
\[
Y^{-1}\mu(Yw)=X^{a_1}Y^{a_2}X^{a_3}\cdots Y^{a_{r-1}}X^{a_r}.
\]
Adopting the convention $a_{r+i}\coloneqq a_i$ for $1\leq i\leq r$, we obtain
\[
C_X^\dagger(Y^{-1}\mu(Yw))=\sum_{i=1}^r\sum_{j=0}^{a_i-1}YY^j\left(\prod_{l=1}^{\frac{r-1}2}X^{a_{i+2l-1}}Y^{a_{i+2l}}\right)X^{a_i-j}.
\]
It follows that
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
\mu^{-1}(C_X^\dagger(Y^{-1}\mu(Yw)))&=\sum_{i=1}^r\sum_{j=1}^{a_i-1}YY^{j-1}X\left(\prod_{l=1}^{r-1}Y^{a_{i+l}-1}X\right)Y^{a_i-j-1}X+\sum_{i=1}^rY\left(\prod_{l=1}^{r-1}Y^{a_{i+l}-1}X\right)Y^{a_i-1}X\\
&=(C_X+C_Y)(w),
\end{align*}
\endgroup
as required.
\end{proof}

We now obtain the following result.

\begin{Thm}[Alternating cyclic sum formula]\label{thm:alt_cyclic}
For every word $w\in\mathfrak{H}$ of weight $k\geq 1$, we have
\begin{align*}
\zeta(\widetilde{C}_X(w))&=2k(1-2^{-k})\delta_{\dep(w),k}\zeta(k+1)\\
\xi(\widetilde{C}_X(w))&=-2k\delta_{\dep(w),k}\zeta(k+1)\\
\zeta^\sharp((\overline{C}_X+\overline{C}_Y)(w))&=4k(2^k-1)\delta_{\dep(w),k}\zeta(k+1)\\
\xi^\sharp((\overline{C}_X+\overline{C}_Y)(w))&=-2^{k+2}k\delta_{\dep(w),k}\zeta(k+1).
\end{align*}

\end{Thm}

\begin{proof}
We first prove the last two identities. When $\wt(w)\equiv \dep(w)\pmod 2$, part (i) of Proposition \ref{prop:mu_cyclic} gives
\begin{align*}
\zeta^\star(\mu((\overline{C}_X-\overline{C}_Y)(w)))&=2\zeta^\star(C_X((1-\iota)(Y^{-1}\mu(Yw))))\\
\lambda^\star(\mu((\overline{C}_X-\overline{C}_Y)(w)))&=2\lambda^\star(C_X((1-\iota)(Y^{-1}\mu(Yw)))).
\end{align*}
Applying Proposition \ref{prop:special_cyclic} (ii) to $\zeta^\star$ and $\lambda^\star$ and treating $w=Y^k$ separately, we obtain the following evaluations of the two right-hand sides.
\begin{align*}
2\zeta^\star(C_X((1-\iota)(Y^{-1}\mu(Yw))))&=-2k\delta_{\dep(w),k}\zeta(k+1)\\
2\lambda^\star(C_X((1-\iota)(Y^{-1}\mu(Yw))))&=2k\delta_{\dep(w),k}(\zeta_{\od}(k+1)-\zeta(k+1))\\
&=4k(2^k-1)\delta_{\dep(w),k}\zeta(k+1).
\end{align*}
On the other hand, Theorems \ref{thm:two-one_formula} and \ref{thm:lam_two-one_formula} give the following expression for the left-hand side:
\begin{align*}
\zeta^\star(\mu((\overline{C}_X-\overline{C}_Y)(w)))&=2^{-k-1}\xi^{\sharp}((\overline{C}_X+\overline{C}_Y)(w))\\
\lambda^\star(\mu((\overline{C}_X-\overline{C}_Y)(w)))&=\zeta^{\sharp}((\overline{C}_X+\overline{C}_Y)(w)).
\end{align*}
This proves the desired identities. When $\wt(w)\not\equiv \dep(w)\pmod 2$, the definition gives
\[
\overline{c}^{\wt(w)}(w)=-w
\]
and hence
\[
\overline{\cyc}(w)=0,
\]
so both sides are $0$, as required. For the first two identities, the definition of $\widetilde{c}$ gives
\[
\widetilde{c}(wX)=-Xw,\quad \widetilde{c}(w(2Y+X))=(2Y+X)w.
\]
This gives $\widetilde{\cyc}(\sigma^{\sharp}(w))=\sigma^{\sharp}(\overline{\cyc}(w))$. Applying $\alpha_X$ and multiplying on the left by $Y$, we find
\[
\alpha_X\circ \sigma^{\sharp}=\sigma^{\sharp}\circ(\alpha_X+\alpha_Y),\quad S^{\sharp}(Yv)=2Y\sigma^{\sharp}(v),\qquad v\in\mathfrak{H}
\]
and hence
\[
\widetilde{C}_X\circ \sigma^\sharp=\frac 12S^\sharp\circ(\overline{C}_X+\overline{C}_Y).
\]
It follows that
\begin{align*}
\zeta(\widetilde{C}_X(w))&=\frac 12\zeta^{\sharp}((\overline{C}_X+\overline{C}_Y)((\sigma^{\sharp})^{-1}(w)))\\
\xi(\widetilde{C}_X(w))&=\frac 12\xi^{\sharp}((\overline{C}_X+\overline{C}_Y)((\sigma^{\sharp})^{-1}(w))).
\end{align*}
By the last two identities, this can differ from $0$ only when $w=Y^k$, in which case
\begin{align*}
\zeta(\widetilde{C}_X(Y^k))&=2^{-k-1}\zeta^{\sharp}((\overline{C}_X+\overline{C}_Y)(Y^k))=2k(1-2^{-k})\zeta(k+1)\\
\xi(\widetilde{C}_X(Y^k))&=2^{-k-1}\xi^{\sharp}((\overline{C}_X+\overline{C}_Y)(Y^k))=-2k\zeta(k+1),
\end{align*}
as required.
\end{proof}

The first identity of Theorem \ref{thm:alt_cyclic} can also be deduced from the twisted sandwiched cyclic sum formula of Hirose and Sato \cite[Theorem 1.8]{hs4}. Put $z=(1-t)/(1+t)$ and $e_a=dz/(z-a)$. Then $X=e_1-e_{-1}$ and $Y=e_{-1}-e_0$, so the pullback by $g(z)=-z$ sends $X$ to $-X$ and $Y$ to $X+Y$, as in the definition of $\widetilde c$.
Apply their formula with $A=e_1e_{-\varepsilon}$ and $B=w$ on the segment from $1$ to $\varepsilon$, where $0<\varepsilon<1$.
As $\varepsilon\to0^+$, only the coefficient of $e_0^k$ in $\widetilde{\cyc}(w)$ contributes to the endpoint term, giving the stated right-hand side.

\begin{Prop}\label{prop:dual_cyclic}
For $w\in\mathfrak{H}$, we have the following identity.
\[
S(C^\dagger_X(w))=(\tau\circ\widetilde{C}_X\circ\tau\circ\sigma)(w).
\]

\end{Prop}

\begin{proof}
For each word $w$, distinguishing the first and last letters of $w$ gives, directly from the definitions,
\begin{align*}
c^{\dagger}&=\sigma^{-1}\circ\tau\circ\widetilde{c}^{-1}\circ\tau\circ\sigma\\
S(Y\alpha_X(c^\dagger(w)))&=\tau(Y(\alpha_X\circ\tau\circ\sigma)(w)).
\end{align*}
Iterating the first identity $j$ times, applying it to the word $w$ and substituting the result in the second identity gives
\[
S(Y\alpha_X((c^\dagger)^{j+1}(w)))=\tau(Y(\alpha_X\circ\widetilde{c}^{-j}\circ\tau\circ\sigma)(w)).
\]
Summing from $j=0$ to $j=2\wt(w)-1$ and using $(c^\dagger)^{2\wt(w)}(w)=\widetilde{c}^{2\wt(w)}(w)=w$ proves the assertion.
\end{proof}

We can now prove the following theorem.

\begin{Thm}[Dual cyclic sum formula]\label{thm:dual_cyclic}
For every word $w\in\mathfrak{H}$ of weight $k\geq 1$, we have
\begin{align*}
\zeta^\star(C^\dagger_X(w))&=2k(1-2^{-k})\zeta(k+1)\\
\lambda^\star(C^\dagger_X(w))&=-2k\zeta(k+1).
\end{align*}

\end{Thm}

\begin{proof}
We begin with the first identity. By Proposition \ref{prop:dual_cyclic} and duality,
\begin{align*}
\zeta^\star(C_X^\dagger(w))&=\zeta((\tau\circ\widetilde{C}_X\circ\tau\circ\sigma)(w))=\zeta((\widetilde{C}_X\circ\tau\circ\sigma)(w)).
\end{align*}
For every word $w$, the coefficient of $Y^k$ in $(\tau\circ\sigma)(w)$ is $1$. Thus Theorem \ref{thm:alt_cyclic} gives
\begin{align*}
\zeta^\star(C_X^\dagger(w))&=\zeta(\widetilde{C}_X(Y^k))=2k(1-2^{-k})\zeta(k+1).
\end{align*}
The second identity follows similarly from Proposition \ref{prop:dual_cyclic}, duality and Theorem \ref{thm:alt_cyclic}.
\end{proof}

On words $w\in\mathfrak{H}$, consider the equivalence relation generated by $Yw\sim Yc^\dagger(w)$. On indices this induces the equivalence relation generated by
\[
\bk_{\up}\sim (1,\bk),\quad (\bk,1)\sim {}_{\up}\bk.
\]
We call its equivalence classes dual cyclic equivalence classes. All indices in a dual cyclic equivalence class $\alpha$ have the same weight, called the weight of $\alpha$. In this notation, Theorem \ref{thm:dual_cyclic} can be restated as follows.
\begin{Cor}\label{cor:dual_cyclic}
For every dual cyclic equivalence class $\alpha$ of weight $k\geq 2$, we have
\begin{align*}
\sum_{\bk\in \alpha\cap I_0(k)}\zeta^\star(\bk)&=|\alpha|(1-2^{1-k})\zeta(k)\\
\sum_{\bk\in \alpha\cap I_0(k)}\lambda^\star(\bk)&=-|\alpha|\zeta(k).
\end{align*}

\end{Cor}

For example, the dual cyclic equivalence class containing $\bk=(3,\{1,3\}^n)$ is
\[
|\alpha|=4,\quad \alpha\cap I_0(4n+3)=\{(3,\{1,3\}^n),(\{1,3\}^n,1,2)\}
\]
and hence
\begin{align*}
\zeta^{\star}(3,\{1,3\}^n)+\zeta^\star(\{1,3\}^n,1,2)&=4(1-2^{-4n-2})\zeta(4n+3)\\
\lambda^{\star}(3,\{1,3\}^n)+\lambda^\star(\{1,3\}^n,1,2)&=-4\zeta(4n+3).
\end{align*}
Au and Charlton \cite[Remark 4.5]{ac} stated the first identity explicitly and suggested a generalization in the form of a cyclic sum formula. The first identity in Corollary \ref{cor:dual_cyclic} refines the Aoki--Ohno relation \cite[Theorem 1]{ao}. Indeed, for a dual cyclic equivalence class $\alpha$ of weight $k$, all indices in $\alpha\cap I_0(k)$ have the same height, which we call the height of $\alpha$. Sum the first identity in Corollary \ref{cor:dual_cyclic} over all dual cyclic equivalence classes of weight $k$ and height $s$. The sum of the cardinalities $|\alpha|$ then counts words of the following forms:
\begin{align*}
&Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s},\quad Y^{a_1+1}X^{b_1}Y^{a_2}\cdots X^{b_{s-1}}Y^{a_s}\\
&YX^{a_1}Y^{b_1}X^{a_2}\cdots X^{a_s}Y^{b_s},\qquad a_1,\dots,a_s,b_1,\dots,b_s\geq 1.
\end{align*}
Here the words have weight $k$. For $k\geq 2$, their number is
\[
\binom{k-1}{2s-1}+\binom{k-2}{2s-2}+\binom{k-2}{2s-1}=2\binom{k-1}{2s-1},
\]
which recovers the Aoki--Ohno relation. For $\lambda^\star$, the same argument gives the analogue of the Aoki--Ohno relation stated in Theorem \ref{thm:lam_aoki-ohno}.

\subsection{Symmetric block transform of the cyclic sum formula}\label{subsec:sym_block_cyclic}

For a word $w$ of positive weight, define
\[
D_X(w)\coloneqq \cyc_X(w)X^{-1},\quad D_Y(w)\coloneqq \cyc_Y(w)X^{-1}.
\]
Let $\overline{\iota}$ be the automorphism of $\mathfrak{H}$ determined by $\overline{\iota}(X)\coloneqq-Y,\overline{\iota}(Y)\coloneqq-X$. For a word $w$, define the linear maps $\beta_X,\beta_Y:\mathfrak{H}\to\mathfrak{H}$ by
\begin{align*}
\beta_X(Xw)&\coloneqq Xw,\quad \beta_X(Yw)\coloneqq \beta_X(1_{\mathfrak{H}})\coloneqq 0\\
\beta_Y(Yw)&\coloneqq Xw,\quad \beta_Y(Xw)\coloneqq \beta_Y(1_{\mathfrak{H}})\coloneqq 0
\end{align*}
and, for $w\in\mathfrak{H}$, set
\[
D_X^\dagger(w)\coloneqq Y\beta_X(\cyc^\dagger(w)).
\]

\begin{Prop}\label{prop:sym_block_cyclic}
The following assertions hold.
\begin{enumerate}[(i)]
\item For $w\in Y\mathfrak{H}X$, we have
\[
\widehat{\rho}((C_X-C_Y)((1+\overline{\iota})(w)))=(1+\phi)((C_X-C_Y)(\widehat{\rho}(w))-Y(X+Y)D_Y(\widehat{\rho}(w))).
\]

\item For $w\in Y\mathfrak{H}X$, we have
\[
\widehat{\rho}((C_X-C_Y)((1-\overline{\iota})(w)))=S((D_X^\dagger-C_X^\dagger)(\sigma^{-1}(\widehat{\rho}(w)))).
\]

\end{enumerate}
\end{Prop}

\begin{proof}
Take $s\geq 1$. It suffices to consider
\[
w=Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s},\qquad a_1,\dots,a_s,b_1,\dots,b_s\geq 1.
\]
Indeed, the definitions give
\begin{align*}
(C_X-C_Y)(w)&=\sum_{i=1}^s\sum_{j=0}^{b_i-1}YX^jY^{a_{i+1}}X^{b_{i+1}}\cdots Y^{a_s}X^{b_s}Y^{a_1}X^{b_1}\cdots Y^{a_i}X^{b_i-j}\\
&\qquad-\sum_{i=1}^s\sum_{j=0}^{a_{i+1}-1}Y^{j+1}X^{b_{i+1}}Y^{a_{i+2}}X^{b_{i+2}}\cdots Y^{a_s}X^{b_s}Y^{a_1}X^{b_1}\cdots Y^{a_i}X^{b_i}Y^{a_{i+1}-1-j}X.
\end{align*}
Write $\widehat{X}\coloneqq 2X+Y$ and set $a_{i+s}=a_i,b_{i+s}=b_i$ for $1\leq i\leq s$. We obtain
\begin{align*}
(-1)^{\dep(w)+1}\widehat{\rho}((C_X-C_Y)(w))
&=\sum_{i=1}^s\sum_{j=1}^{b_i-1}Y^2\widehat{X}^{j-1}\left(\prod_{l=i+1}^{s+i-1}Y\widehat{X}^{a_l-1}Y\widehat{X}^{b_l-1}\right)Y\widehat{X}^{a_i-1}Y\widehat{X}^{b_i-1-j}\\
&\qquad+\sum_{i=1}^sY\widehat{X}^{a_{i+1}}\left(\prod_{l=i+1}^{s+i-1}Y\widehat{X}^{b_l-1}Y\widehat{X}^{a_{l+1}-1}\right)Y\widehat{X}^{b_i-1}\\
&\qquad+\sum_{i=1}^s\sum_{j=0}^{a_{i+1}-2}Y\widehat{X}^j \left(\prod_{l=i+1}^{s+i-1}Y\widehat{X}^{b_l-1}Y\widehat{X}^{a_{l+1}-1}\right)Y\widehat{X}^{b_i-1}Y\widehat{X}^{a_{i+1}-2-j}Y\\
&\qquad+\sum_{i=1}^sY\widehat{X}^{a_{i+1}-1}\left(\prod_{l=i+1}^{s+i-1}Y\widehat{X}^{b_l-1}Y\widehat{X}^{a_{l+1}-1}\right)Y\widehat{X}^{b_i}.
\end{align*}
By the definition of $\overline{\iota}$, we have
\[
\overline{\iota}(w)=(-1)^{\wt(w)}X^{a_1}Y^{b_1}\cdots X^{a_s}Y^{b_s}.
\]
For this word it suffices to rotate the final block $Y^{b_s}$ to the front, giving
\[
(-1)^{\wt(w)}Y^{b_s}X^{a_1}Y^{b_1}\cdots X^{a_{s-1}}Y^{b_{s-1}}X^{a_s},
\]
to which we can apply the preceding formula. Thus, with $k=\wt(w)$, write
\[
v=(-1)^{\dep(w)}\widehat{\rho}(w)=v_1\cdots v_k=\prod_{i=1}^sY\widehat{X}^{a_i-1}Y\widehat{X}^{b_i-1},\qquad v_1,\dots,v_k\in\{\widehat{X},Y\}.
\]
Then
\begin{align*}
\sum_{\substack{1\leq i\leq k\\v_i=\widehat{X}}}v_{i+1}\cdots v_kv_1\cdots v_{i-1}&=\frac 12D_X(v)\\
\sum_{\substack{1\leq i\leq k\\v_i=Y}}v_{i+1}\cdots v_kv_1\cdots v_{i-1}&=D_Y(v)-\frac 12D_X(v),
\end{align*}
so
\begin{align*}
&(-1)^{\dep(w)+1}\widehat{\rho}((C_X-C_Y)((1+\overline{\iota})(w)))\\
&=\sum_{\substack{1\leq i\leq k\\v_i=\widehat{X}}}Y^2v_{i+1}\cdots v_kv_1\cdots v_{i-1}+\sum_{\substack{1\leq i\leq k\\v_i=\widehat{X}}}Yv_{i+1}\cdots v_kv_1\cdots v_{i-1}Y\\
&\qquad+\sum_{\substack{1\leq i\leq k\\v_i=Y}}Yv_{i+1}\cdots v_kv_1\cdots v_{i-1}\widehat{X}+\sum_{\substack{1\leq i\leq k\\v_i=Y}}Y\widehat{X}v_{i+1}\cdots v_kv_1\cdots v_{i-1}\\
&=\frac 12Y^2D_X(v)+\frac 12YD_X(v)Y+Y\left(D_Y(v)-\frac 12D_X(v)\right)\widehat{X}+Y\widehat{X}\left(D_Y(v)-\frac 12D_X(v)\right)\\
&=-YXD_X(v)-YD_X(v)X+YD_Y(v)\widehat{X}+Y\widehat{X}D_Y(v).
\end{align*}
On the other hand, the right-hand side of (i) multiplied by $(-1)^{\dep(w)}$ is obtained from
\begin{align*}
(C_X-C_Y)(v)-Y(X+Y)D_Y(v)&=Y(D_X-D_Y)(v)X-Y(X+Y)D_Y(v)
\end{align*}
by applying $1+\phi$. The expression for $v$ shows that
\[
\phi(D_X(v))=D_X(v),\quad \phi\left(D_Y(v)\right)=(D_X-D_Y)(v)
\]
and hence
\begin{align*}
&(1+\phi)((C_X-C_Y)(v)-Y(X+Y)D_Y(v))\\
&=Y(D_X-D_Y)(v)X-Y(X+Y)D_Y(v)-YD_Y(v)(X+Y)+YX(D_X-D_Y)(v)\\
&=YXD_X(v)+YD_X(v)X-YD_Y(v)\widehat{X}-Y\widehat{X}D_Y(v).
\end{align*}
Together with the earlier calculation, this proves (i). To prove (ii), define the linear map $\widetilde{c}^\dagger:\mathfrak{H}\to \mathfrak{H}$ on words $w$ by
\[
\widetilde{c}^\dagger(w\widehat{X})\coloneqq\widehat{X}w,\quad \widetilde{c}^\dagger(wY)\coloneqq-Yw,\quad\widetilde{c}^\dagger(1_\mathfrak{H})\coloneqq1_{\mathfrak{H}}
\]
and use it to define the linear map $\widetilde{\cyc}^\dagger:\mathfrak{H}\to\mathfrak{H}$ on words $w$ by
\begin{align*}
\widetilde{\cyc}^\dagger(w)&\coloneqq\sum_{i=0}^{2\wt(w)-1}(\widetilde{c}^\dagger)^i(w).
\end{align*}
For $W\in\{X,Y\}$, also set
\begin{align*}
\widetilde{C}_W^\dagger(w)&\coloneqq Y\alpha_W(\widetilde{\cyc}^\dagger(w)),\quad \widetilde{D}_W^\dagger(w)\coloneqq Y\beta_W(\widetilde{\cyc}^\dagger(w)).
\end{align*}
Using $v=(-1)^{\dep(w)}\widehat{\rho}(w)$ as in (i), the explicit formula above gives
\begin{align*}
&(-1)^{\dep(w)}\widehat{\rho}((C_X-C_Y)((1-\overline{\iota})(w)))\\
&=-\frac 14Y^2\alpha_X(\widetilde{\cyc}^\dagger(v))X^{-1}+\frac 14Y\alpha_X(\widetilde{\cyc}^\dagger(v))X^{-1}Y+\frac 12Y\left(\alpha_Y(\widetilde{\cyc}^\dagger(v))X^{-1}-\frac 12\alpha_X(\widetilde{\cyc}^\dagger(v))X^{-1}\right)\widehat{X}\\
&\qquad+\frac 12Y\widehat{X}\left(\alpha_Y(\widetilde{\cyc}^\dagger(v))X^{-1}-\frac 12\alpha_X(\widetilde{\cyc}^\dagger(v))X^{-1}\right)\\
&=-\frac 12Y(X+Y)\alpha_X(\widetilde{\cyc}^\dagger(v))X^{-1}-\frac 12Y\alpha_X(\widetilde{\cyc}^\dagger(v))+\frac 12Y\alpha_Y(\widetilde{\cyc}^\dagger(v))X^{-1}\widehat{X}+\frac 12Y\widehat{X}\alpha_Y(\widetilde{\cyc}^\dagger(v))X^{-1}.
\end{align*}
Now consider the identity
\begin{align*}
\widetilde{\cyc}^\dagger(v)&=\alpha_X(\widetilde{\cyc}^\dagger(v))+\alpha_Y(\widetilde{\cyc}^\dagger(v))X^{-1}Y.
\end{align*}
Applying $\widetilde{c}^\dagger$ to both sides and using the invariance of $\widetilde{\cyc}^\dagger$ under $\widetilde{c}^\dagger$, we obtain
\begin{align*}
\widetilde{\cyc}^\dagger(v)&=(X+Y)\alpha_X(\widetilde{\cyc}^\dagger(v))X^{-1}-Y\alpha_Y(\widetilde{\cyc}^\dagger(v))X^{-1}.
\end{align*}
Comparison with the preceding formula gives
\[
(X+Y)\alpha_X(\widetilde{\cyc}^\dagger(v))X^{-1}=\alpha_X(\widetilde{\cyc}^\dagger(v))+\alpha_Y(\widetilde{\cyc}^\dagger(v))X^{-1}Y+Y\alpha_Y(\widetilde{\cyc}^\dagger(v))X^{-1}.
\]
Consequently,
\begin{align*}
&(-1)^{\dep(w)}\widehat{\rho}((C_X-C_Y)((1-\overline{\iota})(w)))\\
&=YX\alpha_Y(\widetilde{\cyc}^\dagger(v))X^{-1}-Y(\alpha_X-\alpha_Y)(\widetilde{\cyc}^\dagger(v))=(\widetilde{D}_X^\dagger-\widetilde{D}_Y^\dagger-\widetilde{C}_X^\dagger+\widetilde{C}_Y^\dagger)(v).
\end{align*}
Here the last equality uses the following consequence of an identity valid for $w\in\mathfrak{H}$. Namely,
\[
\alpha_Y(w)X^{-1}=X^{-1}(\beta_X-\beta_Y)(\widetilde{c}^\dagger(w))
\]
implies
\begin{align*}
\alpha_Y(\widetilde{\cyc}^\dagger(w))X^{-1}&=X^{-1}(\beta_X-\beta_Y)(\widetilde{\cyc}^\dagger(w)).
\end{align*}
Conjugation by $\sigma$ gives
\begin{align*}
\sigma\circ \cyc^\dagger\circ\sigma^{-1}&=\widetilde{\cyc}^\dagger,\quad \sigma\circ\alpha_X\circ\sigma^{-1}=\alpha_X-\alpha_Y,\quad \sigma\circ\beta_X\circ\sigma^{-1}=\beta_X-\beta_Y.
\end{align*}
It follows that
\begin{align*}
S\circ C_X^\dagger\circ \sigma^{-1}&=\widetilde{C}_X^\dagger-\widetilde{C}_Y^\dagger,\quad S\circ D_X^\dagger\circ \sigma^{-1}=\widetilde{D}_X^\dagger-\widetilde{D}_Y^\dagger,
\end{align*}
which proves the desired identity.
\end{proof}

\begin{Thm}[Cyclic sum formula]\label{thm:lamrs_cyclic}
Let $k$ be a positive integer. For every word $w$ of weight $k$, we have
\begin{align*}
\lambda_{\calRS}((C_X-C_Y)(w)-Y(X+Y)D_Y(w))&=\delta_{\dep(w),0}k(1-(-1)^k)\zeta(k+1)\\
\lambda_{\calRS}^\star(C_X(w)-Y^2D_Y(w))&=k(1-(-1)^k)\zeta(k+1).
\end{align*}

\end{Thm}

\begin{proof}
We begin with the first identity. For a word $w\in Y\mathfrak{H}X$, Proposition \ref{prop:sym_block_cyclic} (i), the second identity in Theorem \ref{thm:sym_block_transform} and Proposition \ref{prop:special_cyclic} (i) give
\begin{align*}
\lambda_{\calRS}((1+\phi)((C_X-C_Y)(\widehat{\rho}(w))-Y(X+Y)D_Y(\widehat{\rho}(w))))
&=\lambda_{\calRS}(\widehat{\rho}((C_X-C_Y)((1+\overline{\iota})(w))))\\
&=2^{\wt(w)+1}\zeta((C_X-C_Y)((1+\overline{\iota})(w)))\\
&=0.
\end{align*}
By Theorem \ref{thm:special_duality} (ii), $\lambda_{\calRS}=\lambda_{\calRS}\circ \phi$. Moreover, $\widehat{\rho}(Y\mathfrak{H}X)$ coincides with $(1+\phi)(Y\mathfrak{H})$ by definition. Thus, for every $w\in Y\mathfrak{H}$,
\[
\lambda_{\calRS}((C_X-C_Y)((1+\phi)(w))-Y(X+Y)D_Y((1+\phi)(w)))=0.
\]
Since $\phi$ commutes with $\cyc$ and
\begin{align*}
D_X\circ\phi&=\phi\circ D_X,\quad D_Y\circ\phi=\phi\circ(D_X-D_Y),
\end{align*}
we obtain
\[
(C_X-C_Y)(\phi(w))-Y(X+Y)D_Y(\phi(w))=\phi((C_X-C_Y)(w)-Y(X+Y)D_Y(w)).
\]
Hence for every word $w\in Y\mathfrak{H}$,
\[
\lambda_{\calRS}((C_X-C_Y)(w)-Y(X+Y)D_Y(w))=0.
\]
The left-hand side is invariant under cyclic permutations of the word. This proves the assertion when $w$ contains at least one $Y$. For $w=X^k$, direct calculation gives
\begin{align*}
\lambda_{\calRS}((C_X-C_Y)(X^k)-Y(X+Y)D_Y(X^k))&=k\lambda_{\calRS}(k+1)=k(1-(-1)^k)\zeta(k+1),
\end{align*}
as required. For the second identity, observe that, for every word $w$ of positive weight, the definition gives
\[
\sigma(D_Y(w))=D_Y(\sigma(w)).
\]
Combining this with the identity used in the proof of Theorem \ref{thm:cyclic},
\[
S(C_X(w))=(C_X-C_Y)(\sigma(w)),
\]
we obtain
\begin{align*}
S(C_X(w)-Y^2D_Y(w))=(C_X-C_Y)(\sigma(w))-Y(X+Y)D_Y(\sigma(w)).
\end{align*}
For a word $w$ of weight $k$, the coefficient of $X^k$ in $\sigma(w)$ is $1$. Thus the second identity follows from the first.
\end{proof}

\begin{Thm}[Dual cyclic sum formula]\label{thm:lamrs_dual_cyclic}
Let $k$ be a positive integer. For every word $w$ of weight $k$, we have
\begin{align*}
\lambda^\star_{\calRS}((D^\dagger_X-C^\dagger_X)(w))&=2k(1+(-1)^k)\zeta(k+1)\\
\Re\,\zeta^\star_{\calRS}((D^\dagger_X-C^\dagger_X)(w))&=2^{-k}k(1+(-1)^k)\chi(k+1)\\
\zeta^\star_{\calA}((D^\dagger_X-C^\dagger_X)(w))&=2^{-k}k(1+(-1)^k)\zeta^{\diamondsuit}_\calA(k+1).
\end{align*}

\end{Thm}

\begin{proof}
We prove the first identity. For a word $w\in Y\mathfrak{H}X$, Proposition \ref{prop:sym_block_cyclic} (ii), the second identity in Theorem \ref{thm:sym_block_transform} and Proposition \ref{prop:special_cyclic} (i) give
\begin{align*}
\lambda_{\calRS}^\star((D_X^\dagger-C_X^\dagger)(\sigma^{-1}(\widehat{\rho}(w))))&=\lambda_{\calRS}(\widehat{\rho}((C_X-C_Y)(1-\overline{\iota})(w)))=2^{\wt(w)+1}\zeta((C_X-C_Y)(1-\overline{\iota})(w))=0.
\end{align*}
Since $\widehat{\rho}(Y\mathfrak{H}X)$ coincides with $(1+\phi)(Y\mathfrak{H})$ by definition, for every $w\in Y\mathfrak{H}$ we have
\begin{align*}
&\lambda_{\calRS}^\star((D_X^\dagger-C_X^\dagger)(\sigma^{-1}((1+\phi)(w))))=0.
\end{align*}
In the notation of the proof of Proposition \ref{prop:sym_block_cyclic} (ii),
\begin{align*}
S\circ (D_X^\dagger-C_X^\dagger)\circ \sigma^{-1}=\widetilde{D}_X^\dagger-\widetilde{D}_Y^\dagger-\widetilde{C}_X^\dagger+\widetilde{C}_Y^\dagger.
\end{align*}
Denote the operator on the right by $T$. For a word $w$, we obtain
\[
(\widetilde{c}^{\dagger})^{\wt(w)}(w)=\phi(w)
\]
and hence
\[
T(\phi(w))=T(w).
\]
Hence, for every word $w\in Y\mathfrak{H}$,
\begin{align*}
&\lambda_{\calRS}(T(w))=0.
\end{align*}
Put $\widehat{X}\coloneqq 2X+Y$ and suppose that $w$ is a word in $\widehat{X},Y$. Since $T(w)$ is invariant under $w\mapsto \widetilde{c}^\dagger(w)$, whenever $w$ contains at least one $Y$ we have
\begin{align*}
&\lambda_{\calRS}(T(w))=0.
\end{align*}
When $w=\widehat{X}^k$, Theorem \ref{thm:special_duality} (ii) and the second identity of Theorem \ref{thm:sym_block_transform} give
\begin{align*}
\lambda_{\calRS}(T(\widehat{X}^k))
&=k\lambda_{\calRS}(Y\widehat{X}^{k-1}Y-Y^2\widehat{X}^{k-1})\\
&=k\lambda_{\calRS}((-1)^k\widehat{\rho}(\{1\}^{k-1},2)+\widehat{\rho}(k+1))\\
&=2^{k+1}k((-1)^k\zeta(\{1\}^{k-1},2)+\zeta(k+1))\\
&=2^{k+1}k(1+(-1)^k)\zeta(k+1).
\end{align*}
The last equality follows from duality, $\zeta(\{1\}^{k-1},2)=\zeta(k+1)$. For every word $w$ of weight $k$, the coefficient of $\widehat{X}^k$ when $w$ is expressed in words in $\widehat{X},Y$ is $\delta_{\dep(w),0}2^{-k}$. Thus
\[
\lambda_{\calRS}(T(w))=\delta_{\dep(w),0}2k(1+(-1)^k)\zeta(k+1).
\]
For every word $w$ of weight $k$, the coefficient of $X^k$ in $\sigma(w)$ is $1$. Hence
\[
\lambda_{\calRS}^\star((D_X^\dagger-C_X^\dagger)(w))=\lambda_{\calRS}(T(\sigma(w)))=2k(1+(-1)^k)\zeta(k+1),
\]
which proves the desired identity. For the second and third identities, replace the second identity of Theorem \ref{thm:sym_block_transform} in the preceding argument by the first identity of Theorem \ref{thm:sym_block_transform} and by Theorem \ref{thm:fin_block_transform}, respectively. The cyclic sum formula needed for the third identity follows from Theorem \ref{thm:dia_cyclic} by taking $x\to i\infty, N=\frac{p+1}2$ and reducing the resulting identity $\mathrm{mod}\,p$. For a word $w$ containing both $X,Y$, it reads
\[
\zeta_{\calA}^{\diamondsuit}((C_X-C_Y)(w))=0.
\]
\end{proof}

The second identity of Theorem \ref{thm:lamrs_dual_cyclic} can also be deduced from Hirose--Sato \cite[Theorem 1.8]{hs4}.
This time put $z=t/(2-t)$ and $e_a=dz/(z-a)$.
Then $g(z)=-z$ interchanges $X=e_0-e_{-1}$ and $X+Y=e_0-e_1$ under pullback, so the sum of the twisted rotations of $\sigma(w)$ is $\sigma(\cyc^\dagger(w))$.
Apply their formula with $A=e_\varepsilon Y e_{-\varepsilon}$ and $B=\sigma(w)$ on a positively oriented simple loop in the right half-plane based at $\varepsilon$ and enclosing $1$, where $0<\varepsilon<1$.
Letting $\varepsilon\to0^+$ and using Hirose's integral representation \cite[Definition 2]{hi1} gives the desired identity, with the factor $1+(-1)^k$ arising from the two endpoints.

Let $I_1(k)$ be the set of indices of weight $k$ whose first entry is at least $2$. In terms of the dual cyclic equivalence classes introduced in the preceding subsection, the theorem reads as follows.
\begin{Cor}
Let $k\geq 2$ be an integer and let $\alpha$ be a dual cyclic equivalence class of weight $k$. Then
\begin{align*}
\sum_{\bk\in\alpha\cap I_1(k)}\lambda_{\calRS}^\star(\bk)-\sum_{\bk\in\alpha\cap I_0(k)}\lambda^\star_{\calRS}(\bk)&=(1-(-1)^k)|\alpha|\zeta(k)\\
\sum_{\bk\in\alpha\cap I_1(k)}\Re\,\zeta_{\calRS}^\star(\bk)-\sum_{\bk\in\alpha\cap I_0(k)}\Re\,\zeta^\star_{\calRS}(\bk)&=(1-(-1)^k)|\alpha|2^{-k}\chi(k)\\
\sum_{\bk\in\alpha\cap I_1(k)}\zeta_{\calA}^\star(\bk)-\sum_{\bk\in\alpha\cap I_0(k)}\zeta^\star_{\calA}(\bk)&=(1-(-1)^k)|\alpha|2^{-k}\zeta_{\calA}^\diamondsuit(k).
\end{align*}

\end{Cor}
In particular, taking $\alpha$ to be the dual cyclic equivalence class containing $\bk=(3,\{1,3\}^n)$ and simplifying by the reversal formula gives the following corollary.
\begin{Cor}
For every nonnegative integer $n$, we have
\begin{align*}
\lambda_{\calRS}^\star(\{1,3\}^n,1,2)&=-4\zeta(4n+3)\\
\Re\,\zeta_{\calRS}^\star(\{1,3\}^n,1,2)&=4(1-2^{-4n-2})\zeta(4n+3)\\
\zeta_{\calA}^\star(\{1,3\}^n,1,2)&=4(1-2^{-4n-2})Z_{\calA}(4n+3).
\end{align*}

\end{Cor}

\subsection{Symmetric block transform of a mould}\label{subsec:sym_block_mould}

Following Écalle \cite{e}, we call a map from the set of all indices to $\CC$ a mould. Here we also allow moulds with values in $\calA$. A map defined on the set of admissible indices taking values in either of the rings $\CC,\calA$ is called an admissible mould. Extend a mould $f$ linearly to formal $\QQ$-linear combinations of indices. Its star version $f^\star$ is defined, for an index $\bk$, by $f^\star(\bk)\coloneqq f(\bk^{\star})$. We use the same definition for admissible moulds. Given an admissible mould $f$, define the mould $\sym(f)$ on arbitrary indices $\bk$ by
\[
\sym(f)(\bk)\coloneqq \frac 12f\left(\widehat{\rho}^{-1}\left((1+\phi)(\bk)\right)\right).
\]
This is well defined because $\widehat{\rho}$ is a linear isomorphism from $\QQ\oplus Y\mathfrak{H}X$ to $(1+\phi)(\QQ+Y\mathfrak{H})$. By definition, for every index $\bk$ we have the duality
\[
\sym(f)(\bk)=\sym(f)(\phi(\bk)).
\]
By Theorem \ref{thm:sym_block_transform} and Theorem \ref{thm:fin_block_transform},
\begin{align*}
\sym(\zeta)(\bk)&=2^{-\wt(\bk)}\lambda_{\calRS}(\bk)\\
\sym(\chi)(\bk)&=\Re\,\zeta_{\calRS}(\bk)\\
\sym(\zeta_{\calA}^\diamondsuit)(\bk)&=\zeta_{\calA}(\bk).
\end{align*}
We investigate the correspondence between families of linear relations for $f$ and for $\sym(f)$.

The next proposition relates duality for $f$ to the reversal formula for $\sym(f)$.
\begin{Prop}
Let $f$ be an admissible mould. The following assertions are equivalent.
\begin{enumerate}[(i)]
\item For every admissible index $\bk$, we have $f(\bk)=f(\bk^\dagger)$.
\item For every index $\bk$, we have $\sym(f)(\bk)=(-1)^{\wt(\bk)}\sym(f)(\overleftarrow{\bk})$.
\end{enumerate}
\end{Prop}

\begin{proof}
By definition, for an admissible index $\bk$, we have
\[
\widehat{\rho}(\bk^\dagger)=(-1)^{\wt(\bk)}\overleftarrow{\widehat{\rho}(\bk)}.
\]
The assertion follows since reversal of indices commutes with $\phi$.
\end{proof}

The next proposition relates the block shuffle identity for $f$ to a Hirose-type relation for $\sym(f)$.
\begin{Prop}
Let $f$ be an admissible mould. The following assertions are equivalent.
\begin{enumerate}[(i)]
\item For all nonempty indices $\bk,\bl$ admissible at both ends, we have
\[
f(\block(\bk\bsh \bl))=0.
\]

\item For all nonempty indices $\bk,\bl$ admissible at both ends, we have
\[
\sym(f)(({}_{\down}(\bk*\bl)_{\down})^\vee)=0.
\]

\end{enumerate}
\end{Prop}

\begin{proof}
By definition, for a nonempty index $\bh$ admissible at both ends, we have
\[
\frac 12\sym(f)(({}_{\down}(\bh^\sharp)_{\down})^{\vee})=f(\block(\bh)).
\]
Taking $\bh=\bk\bsh\bl$ gives the assertion, since $(\bk\bsh \bl)^{\sharp}=\bk^\sharp*\bl^{\sharp}$ and both $S^{\sharp}$ and its inverse preserve admissibility at both ends.
\end{proof}

The next proposition relates the linear part of Kawashima's relation for $f$ to the star analogue of the block shuffle identity for $\sym(f)$.
\begin{Prop}\label{prop:kawashima_sym_block}
Let $f$ be an admissible mould. The following assertions are equivalent.
\begin{enumerate}[(i)]
\item For all nonempty indices $\bk,\bl$, we have
\[
f^\star(((\bk\star\bl)^{\vee})_{\up})=0.
\]

\item For all nonempty indices $\bk,\bl$, we have
\[
\sym(f)^\star(\mu((\bk\bsh \bl)_{\up}))=0.
\]

\end{enumerate}
\end{Prop}

\begin{proof}
By the definition of $\sym(f)$, for every admissible index $\bk$ we have
\[
\sym(f)(\widehat{\rho}(\bk))=f(\bk).
\]
Replacing $\bk$ by $\bk^\star$ and applying Theorem \ref{thm:star_sym_block} gives
\[
2^{\wt(\bk)}\sym(f)^\star(\widehat{\rho}^\star(\bk))=f^\star(\bk).
\]
By the definition of $\widehat{\rho}^\star$, for every nonempty index $\bk$ this becomes
\[
2^{\wt(\bk)}\sym(f)^\star((1-\overline{\tau})(\mu(\bk_{\up})))=(-1)^{\wt(\bk)-\dep(\bk)}2^{\dep(\bk)}f^\star(((S^{-\frac 12}(\bk))^{\vee})_{\up}).
\]
By duality for $\sym(f)^\star$, the left-hand side is simply
\[
2^{\wt(\bk)+1}\sym(f)^\star(\mu(\bk_{\up})).
\]
Replacing $\bk$ by $\bk\bsh \bl$ for nonempty indices $\bk,\bl$, we obtain
\begin{align*}
(S^{-\frac 12}\circ 2^{\dep})(\bk\bsh\bl)&=2^{\dep(\bk)+\dep(\bl)}S^{-\frac 12}(\bk*_{\frac 12}\bl)\\
&=2^{\dep(\bk)+\dep(\bl)}S^{-\frac 12}(\bk)\star S^{-\frac 12}(\bl).
\end{align*}
Every term of $\bk\bsh \bl$ has depth of the same parity as $\dep(\bk)+\dep(\bl)$, proving the assertion.
\end{proof}

For the derivation relation we obtain the following result.
\begin{Prop}
Let $n$ be a positive integer and $f$ an admissible mould. The following assertions are equivalent.
\begin{enumerate}[(i)]
\item For every admissible index $\bk$, we have
\[
f(\partial_n(\bk))=0.
\]

\item For every nonempty index $\bk$, we have
\[
\sym(f)^\star(\mu((\bk\bsh (n))_{\up}))=0.
\]

\end{enumerate}
\end{Prop}

\begin{proof}
The proof of Proposition \ref{prop:kawashima_sym_block} shows that (ii) is equivalent to the following identity for every nonempty index $\bk$:
\[
f^\star(((\bk\star(n))^{\vee})_{\up})=0.
\]
By Lemma \ref{lem:phi}, its left-hand side can be written as
\[
f^\star(((\bk\star(n))^{\vee})_{\up})=-f(\phi(\bk^\star*(n))_{\up})=f(\partial_n(\phi(\bk^\star)_{\up})),
\]
which proves the assertion.
\end{proof}

We need a lemma for the next proposition.
\begin{Lem}\label{lem:partial_1}
Define the derivation $\eta$ on $\mathfrak{H}$ by
\[
\eta(X)\coloneqq-YX,\quad\eta(Y)\coloneqq Y(2X+Y).
\]
Then for $w\in\QQ\oplus Y\mathfrak{H}X$ we have
\[
\eta(\widehat{\rho}(w))=-\widehat{\rho}(\partial_1(w)).
\]

\end{Lem}

\begin{proof}
Put $\widehat{X}=2X+Y$. For $s\geq 1$, it suffices to consider words of the form
\[
w=Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s}.
\]
In this case,
\begin{align*}
\partial_1(w)&=-\sum_{i=1}^s\sum_{j=1}^{a_i}Y^{a_1}X^{b_1}\cdots Y^jXY^{a_i-j}X^{b_i}\cdots Y^{a_s}X^{b_s}+\sum_{i=1}^s\sum_{j=0}^{b_i-1}Y^{a_1}X^{b_1}\cdots Y^{a_i}X^jYX^{b_i-j}\cdots Y^{a_s}X^{b_s}\\
&=-\sum_{i=1}^s\sum_{j=1}^{a_i-1}Y^{a_1}X^{b_1}\cdots Y^jXY^{a_i-j}X^{b_i}\cdots Y^{a_s}X^{b_s}+\sum_{i=1}^s\sum_{j=1}^{b_i-1}Y^{a_1}X^{b_1}\cdots Y^{a_i}X^jYX^{b_i-j}\cdots Y^{a_s}X^{b_s}\\
&\qquad+\sum_{i=1}^sY^{a_1}X^{b_1}\cdots Y^{a_i}(Y-X)X^{b_i}\cdots Y^{a_s}X^{b_s}
\end{align*}
and hence
\begin{align*}
&-(-1)^{a_1+\cdots+a_s}\widehat{\rho}(\partial_1(w))\\
&=\sum_{i=1}^s\sum_{j=1}^{a_i-1}Y\widehat{X}^{a_1-1}Y\widehat{X}^{b_1-1}\cdots Y\widehat{X}^{j-1}Y^2\widehat{X}^{a_i-j-1}Y\widehat{X}^{b_i-1}\cdots Y\widehat{X}^{a_s-1}Y\widehat{X}^{b_s-1}\\
&\qquad+\sum_{i=1}^s\sum_{j=1}^{b_i-1}Y\widehat{X}^{a_1-1}Y\widehat{X}^{b_1-1}\cdots Y\widehat{X}^{a_i-1}Y\widehat{X}^{j-1}Y^2\widehat{X}^{b_i-j-1}\cdots Y\widehat{X}^{a_s-1}Y\widehat{X}^{b_s-1}\\
&\qquad+\sum_{i=1}^sY\widehat{X}^{a_1-1}Y\widehat{X}^{b_1-1}\cdots (Y\widehat{X}^{a_i}Y\widehat{X}^{b_i-1}+Y\widehat{X}^{a_i-1}Y\widehat{X}^{b_i})\cdots Y\widehat{X}^{a_s-1}Y\widehat{X}^{b_s-1}.
\end{align*}
To simplify this expression, observe that
\[
\eta(Y)=Y\widehat{X},\quad \eta(\widehat{X})=Y^2.
\]
Using this identity, we obtain
\begin{align*}
-(-1)^{a_1+\cdots+a_s}\widehat{\rho}(\partial_1(w))&=\eta(Y\widehat{X}^{a_1-1}Y\widehat{X}^{b_1-1}\cdots Y\widehat{X}^{a_s-1}Y\widehat{X}^{b_s-1})=(-1)^{a_1+\cdots+a_s}\eta(\widehat{\rho}(w)),
\end{align*}
which proves the assertion.
\end{proof}

The case $n=1$ of the derivation relation,
\[
\zeta(\partial_1(\bk))=0,\qquad \bk\in I_0
\]
was proved by Hoffman \cite[Theorem 5.1]{ho6} and is known as Hoffman's relation. The following proposition concerns this relation.
\begin{Prop}
Let $f$ be an admissible mould. The following assertions are equivalent.
\begin{enumerate}[(i)]
\item For every admissible index $\bk$, we have
\[
f(\partial_1(\bk))=0.
\]

\item For every nonempty index $\bk$, we have
\[
\sym(f)^\star(\bk\star (1))=\sym(f)^\star(\bk^\vee\star (1)).
\]

\end{enumerate}
\end{Prop}

\begin{proof}
The difference between the two sides of (ii) can be written as
\[
\sym(f)^\star(\bk\star (1))-\sym(f)^\star(\bk^\vee\star (1))=\sym(f)((1+\phi)(S(\bk))*(1)).
\]
Thus (ii) is equivalent to the following identity for every index $\bk$:
\[
\sym(f)((1+\phi)(\bk)*(1))=0.
\]
It therefore suffices to prove, for every admissible index $\bk$,
\[
\widehat{\rho}(\partial_1(\bk))=-(1+\phi)(\widehat{\rho}(\bk)*(1)).
\]
Let $w$ be the word corresponding to $\bk$. Define a derivation $\delta$ on $\mathfrak{H}$ by
\[
\delta(X)\coloneqq 0,\quad \delta(Y)\coloneqq Y(X+Y)
\]
and let $\eta$ be the derivation in Lemma \ref{lem:partial_1}. Then
\[
\eta=\delta+\phi\circ\delta\circ\phi.
\]
Indeed, the two sides are derivations and agree on $X,Y$. For $v\in Y\mathfrak{H}$, we have
\[
v*Y=\delta(v)+vY,
\]
so when $v=\widehat{\rho}(w)$, the identity $v=\phi(v)$ gives
\[
(1+\phi)(v*(1))=\delta(v)+(\phi\circ\delta\circ\phi)(v)=\eta(v).
\]
By Lemma \ref{lem:partial_1}, its right-hand side satisfies
\[
\eta(v)=-\widehat{\rho}(\partial_1(w)),
\]
which proves the identity.
\end{proof}

For the cyclic sum formula we obtain the following result.
\begin{Thm}
Let $f$ be an admissible mould. The following assertions are equivalent.
\begin{enumerate}[(i)]
\item For every positive integer $k$ and every word $w$ of weight $k$, we have
\[
f((C_X-C_Y)(w))=k(\delta_{\dep(w),0}-\delta_{\dep(w),k})f(k+1).
\]

\item For every positive integer $k$ and every word $w$ of weight $k$, we have
\begin{align*}
\sym(f)((C_X-C_Y)(w)-Y(X+Y)D_Y(w))&=\delta_{\dep(w),0}k\sym(f)(k+1)\\
\sym(f)^\star((D_X^\dagger-C_X^\dagger)(w))&=2^{-k}k(1+(-1)^k)f(k+1).
\end{align*}

\end{enumerate}
\end{Thm}

\begin{proof}
Taking $w=Y^k$ in (i) gives
\[
f(\{1\}^{k-1},2)=f(k+1).
\]
Thus the arguments of Theorem \ref{thm:lamrs_cyclic} and Theorem~\ref{thm:lamrs_dual_cyclic} show that (i) implies (ii). They also show that the first and second identities in (ii) are equivalent to (i) with $w$ replaced by the respective expressions $(1+\overline{\iota})(w), (1-\overline{\iota})(w)$. Hence the converse holds as well.
\end{proof}

\section{Galois descent}\label{sec:galois_descent}
Following Glanois \cite{gl}, we use the term \emph{Galois descent} for the phenomenon that certain alternating multiple zeta values, or linear combinations of them, can be expressed in terms of multiple zeta values. In this section we collect the main instances of Galois descent that follow from the preceding results.
\subsection{Multiple \texorpdfstring{$t$}{t}-values}\label{subsec:t_descent}
Murakami proved the following Galois descent result for multiple $t$-values.
\begin{Thm}[Murakami {\cite[Theorem 1]{murak}}]\label{thm:murakami}
For an index $\bk$ of maximal height,
\[
\zeta_{\od}(\bk)\in \calZ_{\wt(\bk)}.
\]
\end{Thm}
Murakami proved this result using motivic methods. Charlton, Hoffman and Sato subsequently gave an explicit formula for multiple $t$-values of maximal height. In our notation it reads as follows.
\begin{Thm}[Charlton--Hoffman--Sato {\cite[Theorem 1.4]{chs}}]
For a nonempty index $\bk=(k_1,\dots,k_r)$ of maximal height,
\begin{align*}
\zeta_{\od}(\bk)&=\zeta(\bk)+\sum_{i=1}^r(-1)^{i-1}\zeta(k_{i+1},\dots,k_r)\zeta^{\sharp}(\mu^{-1}(k_i,\dots,k_1)).
\end{align*}
\end{Thm}
They deduce this result from the following formula.
\begin{Thm}[Charlton--Hoffman--Sato {\cite[Theorem 1.2]{chs}}]\label{thm:convolution}
For a nonempty index $\bk=(k_1,\dots,k_r)$ of maximal height,
\begin{align*}
-\zeta^{\sharp}(\mu^{-1}(\bk))=\sum_{i=0}^r(-1)^{r-i}\zeta^{\star}(k_1,\dots,k_i)\zeta_{\od}(k_r,\dots,k_{i+1}).
\end{align*}
\end{Thm}

The right-hand side can be written as
\[
\sum_{i=0}^r(-1)^{r-i}\zeta^{\star}(k_1,\dots,k_i)\zeta_{\od}(k_r,\dots,k_{i+1})=\lambda^\star(\bk).
\]
Thus Theorem \ref{thm:convolution} is the restriction of Theorem \ref{thm:lam_two-one_formula} to indices of maximal height. The next result gives another explicit formula for the Galois descent of $\zeta_{\od}$, different from that of Charlton, Hoffman and Sato.
\begin{Thm}
For an index $\bk=(k_1,\dots,k_r)$ of maximal height,
\begin{align*}
\zeta_{\od}(\bk)=(-1)^{\wt(\bk)}\sum_{i=0}^r(-1)^{r-i}\zeta_{\calRS}(\widehat{\rho}(k_i,\dots,k_1))\zeta^\star(k_{i+1},\dots,k_r).
\end{align*}
\end{Thm}

\begin{proof}
For an index $\bk=(k_1,\dots,k_r)$ of maximal height, $\chi$ is given by
\[
\chi(\bk)=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\zeta(k_1,\dots,k_i)\zeta_{\od}(k_r,\dots,k_{i+1}).
\]
Substituting $\bk\mapsto \overleftarrow{\bk}$ gives
\begin{align*}
(-1)^{k_1+\cdots+k_r}\chi(k_r,\dots,k_1)=\sum_{i=0}^r\zeta_{\od}(k_1,\dots,k_i)(-1)^{k_{i+1}+\cdots+k_r}\zeta(k_r,\dots,k_{i+1}).
\end{align*}
By the antipode relation this becomes
\[
\zeta_{\od}(\bk)=(-1)^{k_1+\cdots+k_r}\sum_{i=0}^r(-1)^{r-i}\chi(k_i,\dots,k_1)\zeta^\star(k_{i+1},\dots,k_r).
\]
The first formula of Theorem \ref{thm:sym_block_transform} now gives the claim.
\end{proof}

Corollary \ref{cor:alt_two-one_formula} (i) gives a Galois descent result for $\zeta_{\od}^{\sharp}$. In particular, when $\bk$ is of maximal height, all entries of $\block(\bk)$ are at most $3$. Hence we obtain the following result.

\begin{Cor}
For an index $\bk$ of maximal height such that $\wt(\bk)$ and $\dep(\bk)$ have opposite parity,
\[
\zeta_{\od}^{\sharp}(\bk)\in\pi^2\calZ_{\wt(\bk)-2}.
\]
\end{Cor}

\Needspace{8\baselineskip}
For indices that do not have maximal height, Xu and Zhao proved the following Galois descent results for multiple $t$-values.
\begin{Thm}[Xu--Zhao {\cite[Theorem 1.6]{xz2}}]\label{thm:xu-zhao}
Let $\bk$ be a nonempty index of maximal height. The following assertions hold.
\begin{enumerate}[(i)]
\item For positive integers $n,m$,
\begin{align*}
\zeta_{\od}(\{2n\}^m,1,\bk)\in \calZ_{\wt(\bk)+2nm+1}.
\end{align*}
\item For positive integers $n,m$,
\begin{align*}
\zeta_{\od}(2n,2m,2n,1,\bk)\in \calZ_{\wt(\bk)+4n+2m+1}.
\end{align*}
\item We have
\begin{align*}
\zeta_{\od}(2,1,3,2,1,\bk)\in \calZ_{\wt(\bk)+9}.
\end{align*}
\end{enumerate}
\end{Thm}

Henceforth we use the harmonic regularization of $\zeta_{\od}$ for which $\zeta_{\od}(1)=2\ln 2$, and set $\zeta_{\od}^\sharp(\bk)=\zeta_{\od}(\bk^\sharp)$. From Corollary \ref{cor:alt_two-one_formula} (ii) we obtain the following result on Galois descent for $\zeta_{\od}^\sharp$.

\begin{Thm}\label{thm:od_sharp_descent}
Suppose that a nonempty index $\bk=(k_1,\dots,k_r)$ satisfies $k_1\geq 2$ and that, for every $1\leq i\leq r$ with $k_i=1$, the integer
\[
\sum_{j=1}^{i-1}(k_j-1)
\]
is odd. Then $\zeta_{\od}^{\sharp}(\bk)\in \calZ_{\wt(\bk)}$.
\end{Thm}

\begin{proof}
For an index $\bk=(k_1,\dots,k_r)$,
\begin{align*}
\zeta_{\ev,\calK}^\sharp(\bk)=\sum_{i=0}^r(-1)^{r-i}\zeta^{\sharp}(k_1,\dots,k_i)\zeta^{\sharp}_{\od}(k_r,\dots,k_{i+1}).
\end{align*}
Thus the antipode relation for the $\frac 12$-interpolated harmonic product \cite{y} gives
\[
\zeta_{\od}^{\sharp}(k_1,\dots,k_r)=\sum_{i=0}^r(-1)^i\zeta_{\ev,\calK}^{\sharp}(k_i,\dots,k_1)\zeta^{\sharp}(k_{i+1},\dots,k_r).
\]
By Corollary \ref{cor:alt_two-one_formula} (ii),
whenever $k_1\geq 2$ and, for every $1\leq i\leq r$,
the index $\mu(k_i,\dots,k_1)$ has no consecutive entries
equal to $1$,
\[
\zeta_{\od}^{\sharp}(k_1,\dots,k_r)=\sum_{i=0}^r(-1)^{k_1+\cdots+k_i}\chi^{\star}(\mu(k_i,\dots,k_1))\zeta^{\sharp}(k_{i+1},\dots,k_r)\in\calZ_{\wt(\bk)}.
\]
By the definition of $\mu$, for an admissible index $\bl=(l_1,\dots,l_s)$, the index $\mu(\bl)$ has no consecutive entries equal to $1$ if and only if, for every $1\leq i\leq s$ such that $l_i=1$,
\[
\sum_{j=i+1}^s(l_j-1)
\]
is odd. This proves the claim.
\end{proof}

We deduce the following result.
\begin{Thm}\label{thm:od_descent}
Let $\bk,\bl,\bh$ be indices of maximal height. If $\wt(\bl)-\dep(\bl)$ is odd, then
\[
\zeta_{\od}(\bk*\bl^\sharp,1,\bh)\in\calZ_{\wt(\bk)+\wt(\bl)+\wt(\bh)+1}.
\]
\end{Thm}

\begin{proof}
Let $\bl,\bh$ be indices of maximal height. When $\wt(\bl)-\dep(\bl)$ is odd, Theorem \ref{thm:od_sharp_descent} gives
\[
\zeta_{\od}^{\sharp}(\bl,1,\bh)\in\calZ_{\wt(\bl)+\wt(\bh)+1}.
\]
By Theorem \ref{thm:murakami},
\[
\zeta_{\od}^{\sharp}(\bl,1,\bh)-2\zeta_\od(\bl^\sharp,1,\bh^\sharp)\in\calZ_{\wt(\bl)+\wt(\bh)+1}
\]
and hence, for every such $\bl$ and every index $\bh$ of maximal height,
\[
\zeta_\od(\bl^\sharp,1,S^{\frac 12}(\bh))\in\calZ_{\wt(\bl)+\wt(\bh)+1}.
\]
Since, for $\bh$ of maximal height, $S^{-\frac 12}(\bh)$ is a linear combination of indices of maximal height, substituting $\bh\mapsto S^{-\frac 12}(\bh)$ gives, for every index $\bh$ of maximal height,
\[
\zeta_\od(\bl^\sharp,1,\bh)\in\calZ_{\wt(\bl)+\wt(\bh)+1}.
\]
By Theorem \ref{thm:murakami}, if $\bk=(k_1,\dots,k_r)$ has maximal height, then $\zeta_{\od}(\bk)\in\calZ_{\wt(\bk)}$. Multiplying by this value and expanding the harmonic product gives
\[
\zeta_\od(\bk*(\bl^\sharp,1,\bh))\in\calZ_{\wt(\bk)+\wt(\bl)+\wt(\bh)+1}.
\]
By the definition of the harmonic product, modulo the span of indices of maximal height,
\[
\bk*(\bl^\sharp,1,\bh)\equiv\sum_{i=0}^r((k_1,\dots,k_i)*\bl^\sharp,1,(k_{i+1},\dots,k_r)*\bh).
\]
Hence Theorem \ref{thm:murakami} gives
\[
\zeta_{\od}(\bk*\bl^\sharp,1,\bh)\equiv -\sum_{i=0}^{r-1}\zeta_{\od}((k_1,\dots,k_i)*\bl^{\sharp},1,(k_{i+1},\dots,k_r)*\bh)\pmod{\calZ_{\wt(\bk)+\wt(\bl)+\wt(\bh)+1}}.
\]
We have already established the case $\bk=\varnothing$. Induction on the depth of $\bk$ now proves the assertion.
\end{proof}

In particular, taking $\bl=(2n)$ and then substituting $\bh\mapsto \bl$ gives the following corollary.

\begin{Cor}\label{cor:od_descent}
For a positive integer $n$ and indices $\bk,\bl$ of maximal height,
\[
\zeta_{\od}(\bk*(2n),1,\bl)\in\calZ_{\wt(\bk)+\wt(\bl)+2n+1}.
\]
\end{Cor}
Since the indices $(\{2n\}^m),\quad n,m\geq 1$ are generated under the harmonic product by the indices $(2k),\quad k\geq 1$, this generalizes Theorem \ref{thm:xu-zhao} (i). It also gives the following result.
\begin{Thm}\label{thm:xu-zhao_conj_od}
Let $n,m$ be positive integers, $a,b$ nonnegative integers, and $l$ an integer at least $2$. For an index $\bk$ of maximal height,
\[
\zeta_{\od}(\{2n\}^a,l,\{2m\}^b,1,\bk)+(-1)^l\zeta_{\od}(\{2m\}^b,l,\{2n\}^a,1,\bk)\in\calZ_{\wt(\bk)+2na+2mb+l+1}.
\]
\end{Thm}

\begin{proof}
The antipode relation gives
\begin{align*}
\sum_{i=0}^a(-1)^i(\{2n\}^i)^\star*(\{2n\}^{a-i},l,\{2m\}^b)-\sum_{j=0}^b(-1)^{a+b-j}(\{2m\}^{b-j},l,\{2n\}^a)^\star*(\{2m\}^j)=0.
\end{align*}
For $i,j>0$, the indices $(\{2n\}^i)^\star, (\{2m\}^j)$ are generated under the harmonic product by indices of the form $(2k),\quad k\geq 1$. Thus, by Corollary \ref{cor:od_descent}, if $\bk$ has maximal height, then substituting the sum above into $\zeta_{\od}(\cdot,1,\bk)$ gives terms in $\calZ_{\wt(\bk)+2na+2mb+l+1}$ except possibly those with $i=0$ or $j=0$. Hence
\[
\zeta_{\od}(\{2n\}^{a},l,\{2m\}^b,1,\bk)-(-1)^{a+b}\zeta_\od((\{2m\}^b,l,\{2n\}^a)^\star,1,\bk)\in\calZ_{\wt(\bk)+2na+2mb+l+1}.
\]
Now
\begin{align*}
&(\{2m\}^b,l,\{2n\}^a)^\star+(-1)^{a+b+l}(\{2m\}^b,l,\{2n\}^a)\\
&=2^{-a-b-1}S^{\sharp}(S(\{2m\}^b,l,\{2n\}^a)+(-1)^{a+b+l}S^{-1}(\{2m\}^b,l,\{2n\}^a))
\end{align*}
and
\begin{align*}
S(\{2m\}^b,l,\{2n\}^a)+(-1)^{a+b+l}S^{-1}(\{2m\}^b,l,\{2n\}^a)&=2\sum_{\substack{\bl\preceq (\{2m\}^b,l,\{2n\}^a)\\\wt(\bl)\neq \dep(\bl)\pmod 2}}\bl.
\end{align*}
Thus Theorem \ref{thm:od_descent} gives
\begin{align*}
\zeta_\od((\{2m\}^b,l,\{2n\}^a)^\star,1,\bk)+(-1)^{a+b+l}\zeta_\od(\{2m\}^b,l,\{2n\}^a,1,\bk)\in\calZ_{\wt(\bk)+2na+2mb+l+1}.
\end{align*}
Combining this with the preceding formula gives the desired identity.
\end{proof}

Taking $m=n, b=a$ and then substituting $l\mapsto 2m$ gives the following corollary. For $a=1$, it includes Theorem \ref{thm:xu-zhao} (ii). Xu and Zhao \cite[Conjecture 10.1]{xz2} conjectured it for $a\geq 1$ and nonempty $\bk$.
\begin{Cor}
Let $n,m$ be positive integers and $a$ a nonnegative integer. For an index $\bk$ of maximal height,
\[
\zeta_{\od}(\{2n\}^a,2m,\{2n\}^a,1,\bk)\in\calZ_{\wt(\bk)+4na+2m+1}.
\]
\end{Cor}

We have seen that several results and conjectures of Xu and Zhao \cite{xz2} on Galois descent for multiple $t$-values with a single entry $1$ follow from Theorem \ref{thm:od_descent}. It remains open whether Theorem \ref{thm:od_sharp_descent} can likewise yield results such as Theorem \ref{thm:xu-zhao} (iii) for multiple $t$-values with two or more entries equal to $1$.

\subsection{Alternating multiple zeta values}\label{subsec:alt_descent}

We prove a Galois descent result for $\zeta^{*,\sharp}_n$ at signed indices of a particular form. We apply this result to two conjectures of Xu and Zhao \cite{xz3}. We prove the period version of their Conjecture 1.4, and we also prove their Conjecture 1.5.

For a nonnegative integer $n$ and a signed index $\bk$, put
\[
\zeta^*_n(\bk)\coloneqq [t^n]\zeta(\bk;t),\quad \zeta^{*,\sharp}_n(\bk)\coloneqq \zeta^*_n(S^{\sharp}(\bk)).
\]
For a signed index $\bk=(k_1,\dots,k_r)$, write
\[
\zeta_n^*(|k_1|,\dots,|k_r|;\sgn(k_1),\dots,\sgn(k_r))\coloneqq \zeta^*_n(\bk)
\]
and use the analogous notation for $\zeta_n^{*,\sharp}$. For an index $\bk=(k_1,\dots,k_r)$ and signs $\bep$, the explicit formula is
\[
\zeta_n^*(\bk;\bep)=(-1)^n\sum_{\substack{0\leq e_1,\dots,e_r\\e_1+\cdots+e_r=n}}\left(\prod_{i=1}^r\binom{k_i+e_i-1}{e_i}\right)\zeta(k_1+e_1,\dots,k_r+e_r;\bep).
\]
The next theorem follows from Theorem \ref{thm:generate}.
\begin{Thm}\label{thm:alt_descent}
For a nonnegative integer $n$ and an index $\bk=(k_1,\dots,k_r)$,
\[
\zeta_n^{*,\sharp}(\bk;(-1)^{k_1-1},\dots,(-1)^{k_r-1})\in\calZ_{\wt(\bk)+n}.
\]
\end{Thm}

\begin{proof}
For an index $\bk=(k_1,\dots,k_r)$, put $\xi^{*,\sharp}(\bk;t)\coloneqq \xi^*(S^\sharp(\bk);t), \xi^{*,\sharp}_n(\bk)\coloneqq \xi_n^*(S^{\sharp}(\bk))$. Then
\[
\xi^{*,\sharp}\left(\bk;\frac t2\right)=2^{\wt(\bk)}\zeta^{\sharp}(\bk;(-1)^{k_1-1},\dots,(-1)^{k_r-1};t).
\]
For admissible indices this follows from the proof of Lemma \ref{lem:xi_reg_integral}, and equality at $(1)$ can be verified directly. The coefficient of $t^n$ on the left is $2^{-n}\xi^{*,\sharp}_n(\bk)$, which lies in $\calZ_{\wt(\bk)+n}$ by Theorem \ref{thm:generate}. This proves the assertion.
\end{proof}

In this theorem, let $a,b$ be positive integers and put $\bk=(2a,2b)$. Since the depth-$1$ part is a constant multiple of a Riemann zeta value, we obtain
\[
\zeta_n^*(\overline{2a},\overline{2b})\in\calZ_{2a+2b+n}.
\]
The case $n=0$ gives
\[
\zeta(\overline{2a},\overline{2b})\in\calZ_{2a+2b},
\]
which follows from Zhao's two-one formula \cite{z}. Charlton and Keilthy \cite[Proposition A.3]{ck} give an explicit expression in terms of multiple zeta values of depth $2$.
For $n=2$ the formula above reads
\[
\zeta_2^*(\overline{2a},\overline{2b})=\binom{2a+1}2\zeta(\overline{2a+2},\overline{2b})+\binom{2b+1}2\zeta(\overline{2a},\overline{2b+2})+4ab\zeta(\overline{2a+1},\overline{2b+1}).
\]
By the preceding discussion, the first two terms on the right can be expressed in terms of multiple zeta values. We obtain the following corollary.
\begin{Cor}[Glanois \cite{gl2}]
For positive integers $a,b$,
\[
\zeta(\overline{2a+1},\overline{2b+1})\in\calZ_{2a+2b+2}.
\]
\end{Cor}

Glanois \cite{gl2} proved this result using motivic methods.

The next result is the analogue for $\zeta^*$ of a conjecture of Xu and Zhao \cite[Conjecture 1.4]{xz3} for motivic alternating multiple zeta values.
\begin{Thm}\label{thm:alt_sym_descent}
Let $r$ be a positive integer and $n$ a nonnegative integer. If $k_1,\dots,k_r,l_1,\dots,l_r\in\{1,\overline{2},3,\overline{4},\dots\}$, then
\begin{align*}
\sum_{\sigma,\tau\in\mathfrak{S}_r}\zeta_n^*(k_{\sigma(1)},l_{\tau(1)},\dots,k_{\sigma(r)},l_{\tau(r)})&\in\calZ_{|k_1|+\cdots+|k_r|+|l_1|+\cdots+|l_r|+n}\\
\sum_{\sigma\in\mathfrak{S}_r,\tau\in\mathfrak{S}_{r-1}}\zeta_n^*(k_{\sigma(1)},l_{\tau(1)},\dots,k_{\sigma(r-1)},l_{\tau(r-1)},k_{\sigma(r)})&\in \calZ_{|k_1|+\cdots+|k_r|+|l_1|+\cdots+|l_{r-1}|+n}.
\end{align*}
\end{Thm}

To prove this theorem we establish identities in the quasi-shuffle algebra. Let $L$ be a set of letters, $\QQ L$ the vector space over $\QQ$ with basis $L$, and $\QQ\langle L\rangle$ the free noncommutative algebra on $L$. Given a commutative, associative bilinear product $\circ$ on $\QQ L$, define the quasi-shuffle product $*$ on $\QQ\langle L\rangle$ recursively by
\begin{align*}
w*1&=1*w=w\\
wa*vb&=(w*vb)a+(wa*v)b+(w*v)(a\circ b),
\end{align*}
where $1$ is the unit of $\QQ\langle L\rangle$. Hoffman \cite{ho2} introduced quasi-shuffle algebras. The formulation above using $\QQ L$ is due, in essence, to Ihara, Kajikawa, Ohno and Okuda \cite{ikoo}. For a word $w$ and $a,b\in \QQ L$, put
\[
1\circ a\coloneqq0,\quad wb\circ a\coloneqq w(b\circ a)
\]
and define $w\circ a$ for $w\in\QQ\langle L\rangle$ by linearity. For a word $w$ and $a\in L$, define the $\QQ[t]$-linear map $S^t:\QQ\langle L\rangle[t]\to \QQ\langle L\rangle[t]$ recursively by
\[
S^t(1)\coloneqq 1,\quad S^t(wa)\coloneqq S^t(w)a+tS^t(w)\circ a
\]
following Yamamoto \cite[Definition 3.1]{y}. In particular, set $S\coloneqq S^1$. The next lemma follows from a lemma of Ihara, Kajikawa, Ohno and Okuda \cite{ikoo}.
\begin{Lem}\label{lem:ikoo}
For $w,v\in\QQ\langle L\rangle$ and $a,b\in\QQ L$,
\[
wa*S(vb)=(w*S(vb))a+(wa*S(v))b+(wa*S(v))\circ b.
\]
\end{Lem}

\begin{proof}
By Ihara, Kajikawa, Ohno and Okuda \cite[Lemma 1]{ikoo},
\[
wa*(v\circ b)=(w*(v\circ b))a+(wa*v)\circ b-(w*v)(a\circ b).
\]
Applying this identity and the recursion defining the quasi-shuffle product to $S(vb)=S(v)b+S(v)\circ b$ gives the desired identity.
\end{proof}

\begin{Prop}\label{prop:quasi_shuffle}
For a nonnegative integer $n$ and $a,b\in\QQ L$,
\begin{align*}
\sum_{k=0}^n(ab)^k*S((ab)^{n-k})&=2^nS^{\frac 12}(a(ab+ba)^{n-1}b),\qquad n\geq 1\\
\sum_{k=0}^n(ab)^ka*S((ab)^{n-k})&=\sum_{k=0}^n(ab)^k*S((ab)^{n-k}a)=2^nS^{\frac 12}(a(ab+ba)^{n})\\
\sum_{k=0}^n(ab)^ka*S((ab)^{n-k}a)&=2^{n+1}S^{\frac 12}(a(ab+ba)^{n}a).
\end{align*}
\end{Prop}

\begin{proof}
The cases $n=1$ of the first identity and $n=0$ of the second and third follow directly from the definitions. Suppose $n\geq 1$, and assume the first identity at $n$ and the second and third at $n-1$. By Lemma \ref{lem:ikoo} and the induction hypotheses,
\begin{align*}
\sum_{k=0}^n(ab)^ka*S((ab)^{n-k})
&=\left(\sum_{k=0}^n(ab)^k*S((ab)^{n-k})\right)a+\left(\sum_{k=0}^{n-1}(ab)^ka*S((ab)^{n-k-1}a)\right)b\\
&\qquad+\left(\sum_{k=0}^{n-1}(ab)^ka*S((ab)^{n-k-1}a)\right)\circ b\\
&=2^nS^{\frac 12}(a(ab+ba)^{n-1}b)a+2^nS^{\frac 12}(a(ab+ba)^{n-1}a)b+2^nS^{\frac 12}(a(ab+ba)^{n-1}a)\circ b.
\end{align*}
The definition of $S^{\frac 12}$ gives, for $w\in\QQ\langle L\rangle$,
\[
S^{\frac 12}(wb)\circ a=S^{\frac 12}(w)(b\circ a)+\frac 12S^{\frac 12}(w)\circ b\circ a=S^{\frac 12}(wa)\circ b.
\]
Taking $w=2^na(ab+ba)^{n-1}$ gives
\begin{align*}
S^{\frac 12}(wb)a+S^{\frac 12}(wa)b+S^{\frac 12}(wa)\circ b&=S^{\frac 12}(wb)a+S^{\frac 12}(wa)b+\frac 12S^{\frac 12}(wa)\circ b+\frac 12S^{\frac 12}(wb)\circ a\\
&=S^{\frac 12}(w(ab+ba))=2^nS^{\frac 12}(a(ab+ba)^n).
\end{align*}
Similarly, Lemma \ref{lem:ikoo} and the induction hypotheses give
\begin{align*}
&\sum_{k=0}^n(ab)^k*S((ab)^{n-k}a)\\
&=\left(\sum_{k=0}^n(ab)^k*S((ab)^{n-k})\right)a+\left(\sum_{k=0}^n(ab)^k*S((ab)^{n-k})\right)\circ a+\left(\sum_{k=0}^{n-1}(ab)^ka*S((ab)^{n-1-k}a)\right)b\\
&=2^nS^{\frac 12}(a(ab+ba)^{n-1}b)a+2^nS^{\frac 12}(a(ab+ba)^{n-1}b)\circ a+2^nS^{\frac 12}(a(ab+ba)^{n-1}a)b\\
&=2^nS^{\frac 12}(a(ab+ba)^{n}).
\end{align*}
In other words,
\[
\sum_{k=0}^n(ab)^ka*S((ab)^{n-k})=\sum_{k=0}^n(ab)^k*S((ab)^{n-k}a)=2^nS^{\frac 12}(a(ab+ba)^{n}),
\]
proving the second identity at $n$. This identity and Lemma \ref{lem:ikoo} similarly give
\begin{align*}
&\sum_{k=0}^{n+1}(ab)^k*S((ab)^{n+1-k})\\
&=\left(\sum_{k=0}^n(ab)^ka*S((ab)^{n-k})\right)b+\left(\sum_{k=0}^n(ab)^k*S((ab)^{n-k}a)\right)b+\left(\sum_{k=0}^n(ab)^k*S((ab)^{n-k}a)\right)\circ b\\
&=2^n(2S^{\frac 12}(a(ab+ba)^n)b+S^{\frac 12}(a(ab+ba)^n)\circ b)=2^{n+1}S^{\frac 12}(a(ab+ba)^nb)\\
&\sum_{k=0}^{n}(ab)^ka*S((ab)^{n-k}a)\\
&=\left(\sum_{k=0}^n(ab)^k*S((ab)^{n-k}a)\right)a+\left(\sum_{k=0}^n(ab)^ka*S((ab)^{n-k})\right)a+\left(\sum_{k=0}^n(ab)^ka*S((ab)^{n-k})\right)\circ a\\
&=2^n(2S^{\frac 12}(a(ab+ba)^n)a+S^{\frac 12}(a(ab+ba)^n)\circ a)=2^{n+1}S^{\frac 12}(a(ab+ba)^na),
\end{align*}
proving the first identity at $n+1$ and the third at $n$. The result follows by induction on $n$.
\end{proof}

When $a\circ b=0$ for every $a,b\in\QQ L$, the quasi-shuffle product is the shuffle product $\sh$. In this case the preceding proposition reads
\begin{align*}
\sum_{k=0}^n(ab)^k\sh(ab)^{n-k}&=2^na(ab+ba)^{n-1}b,\qquad n\geq 1\\
\sum_{k=0}^n(ab)^ka\sh(ab)^{n-k}a&=2^{n+1}a(ab+ba)^{n}a.
\end{align*}
These identities are the case $x=y=1$ of a result of Bowman and Bradley \cite[Theorem 4.1]{bb2}. We next generalize Lemma \ref{lem:muneta} to the quasi-shuffle algebra.
\begin{Lem}\label{lem:quasi_shuffle_muneta}
For a nonnegative integer $n$ and $a,b\in\QQ L$,
\begin{align*}
S((ab)^n)&=\sum_{k=0}^n(ab)^k*S((a\circ b)^{n-k})\\
S((ab)^na)&=\sum_{k=0}^n(ab)^ka*S((a\circ b)^{n-k}).
\end{align*}
\end{Lem}

\begin{proof}
The first identity appears in Ihara, Kajikawa, Ohno and Okuda \cite[Proposition 4]{ikoo}. For the second, the case $n=0$ is immediate. Suppose $n\geq 1$ and assume the identity at $n-1$. Using the first identity and the induction hypothesis, we obtain
\begin{align*}
S((ab)^na)&=S((ab)^n)a+S((ab)^n)\circ a\\
&=S((ab)^n)a+S((ab)^{n-1}a)(a\circ b)+S((ab)^{n-1}a)\circ a\circ b\\
&=\left(\sum_{k=0}^n(ab)^k*S((a\circ b)^{n-k})\right)a+\left(\sum_{k=0}^{n-1}(ab)^ka*S((a\circ b)^{n-k-1})\right)(a\circ b)\\
&\qquad+\left(\sum_{k=0}^{n-1}(ab)^ka*S((a\circ b)^{n-k-1})\right)\circ a\circ b\\
&=\sum_{k=0}^n(ab)^ka*S((a\circ b)^{n-k}).
\end{align*}
The last equality follows from Lemma \ref{lem:ikoo}. This proves the identity by induction on $n$.
\end{proof}

For a nonnegative integer $r$ and $a_1,\dots,a_r,b_1,\dots,b_r\in \QQ L$, define
\begingroup
\thinmuskip=2.4mu\medmuskip=3mu\thickmuskip=4mu
\begin{align*}
f(a_1,\dots,a_r;b_1,\dots,b_r)&\coloneqq\sum_{\sigma,\tau\in\mathfrak{S}_r}a_{\sigma(1)}b_{\tau(1)}\cdots a_{\sigma(r)}b_{\tau(r)}\\
g(a_1,\dots,a_r;b_1,\dots,b_r)&\coloneqq2^r\sum_{\sigma,\tau\in\mathfrak{S}_r}S^{\frac 12}(a_{\sigma(1)}(a_{\sigma(2)}b_{\tau(1)}+b_{\tau(1)}a_{\sigma(2)})\cdots(a_{\sigma(r)}b_{\tau(r-1)}+b_{\tau(r-1)}a_{\sigma(r)})b_{\tau(r)})\\
h(a_1,\dots,a_r;b_1,\dots,b_r)&\coloneqq(-1)^r\sum_{\sigma,\tau\in\mathfrak{S}_r}(a_{\sigma(1)}\circ b_{\tau(1)})\cdots(a_{\sigma(r)}\circ b_{\tau(r)}).
\end{align*}
\endgroup
In these definitions the case $r=0$ is understood as
\[
f(\varnothing;\varnothing)\coloneqq g(\varnothing;\varnothing)\coloneqq h(\varnothing;\varnothing)\coloneqq 1.
\]
For a positive integer $r$, also set
\begin{align*}
&f(a_1,\dots,a_r;b_1,\dots,b_{r-1})\coloneqq\sum_{\sigma\in\mathfrak{S}_r,\tau\in \mathfrak{S}_{r-1}}a_{\sigma(1)}b_{\tau(1)}\cdots a_{\sigma(r-1)}b_{\tau(r-1)}a_{\sigma(r)}\\
&g(a_1,\dots,a_r;b_1,\dots,b_{r-1})\\
&\coloneqq2^{r-1}\sum_{\sigma\in\mathfrak{S}_{r},\tau\in\mathfrak{S}_{r-1}}S^{\frac 12}(a_{\sigma(1)}(a_{\sigma(2)}b_{\tau(1)}+b_{\tau(1)}a_{\sigma(2)})\cdots(a_{\sigma(r)}b_{\tau(r-1)}+b_{\tau(r-1)}a_{\sigma(r)})).
\end{align*}

In this subsection the symbols $A,B$ and the like denote sets. In Section \ref{sec:specialization} the same letters denoted differential forms. For $A\subset [r]$, write $i_1,\dots,i_l$ for the elements of $A$ in increasing order and put
\[
a_A\coloneqq(a_{i_1},\dots,a_{i_l}).
\]

We deduce the next lemma from Proposition \ref{prop:quasi_shuffle} and Lemma \ref{lem:quasi_shuffle_muneta}.

\begin{Lem}\label{lem:quasi_shuffle}
Let $r$ be a nonnegative integer.
\begin{enumerate}[(i)]
\item For $a_1,\dots,a_r,b_1,\dots,b_r\in \QQ L$,
\begin{align*}
\sum_{\substack{A,B\subset [r]\\|A|=|B|}}f(a_A;b_B)*f(a_{A^c};b_{B^c})&=\sum_{\substack{A,B\subset [r]\\|A|=|B|}}g(a_A;b_B)*h(a_{A^c};b_{B^c}),
\end{align*}
where $A^c\coloneqq [r]\setminus A,B^c\coloneqq [r]\setminus B$.
\item For $a_1,\dots,a_{r+1},b_1,\dots,b_r\in \QQ L$,
\begin{align*}
\sum_{\substack{A\subset [r+1],B\subset [r]\\|A|=|B|+1}}f(a_A;b_B)*f(a_{A^c};b_{B^c})&=\sum_{\substack{A\subset [r+1],B\subset [r]\\|A|=|B|+1}}g(a_A;b_B)*h(a_{A^c};b_{B^c}),
\end{align*}
where $A^c\coloneqq [r+1]\setminus A,B^c\coloneqq [r]\setminus B$.
\end{enumerate}
\end{Lem}

\begin{proof}
Using Lemma \ref{lem:quasi_shuffle_muneta}, we may rewrite the first identity in Proposition \ref{prop:quasi_shuffle} as
\[
\sum_{\substack{0\leq i,j,k\\i+j+k=n}}(ab)^i*(ab)^j*S((a\circ b)^k)=\begin{cases}2^nS^{\frac 12}(a(ab+ba)^{n-1}b),& n\geq 1\\
1,& n=0
\end{cases}.
\]
By the antipode relation \cite[(27), $s=1$]{hi} this becomes
\begin{align*}
&\sum_{\substack{0\leq i,j\\i+j=n}}(ab)^i*(ab)^j=\sum_{i=1}^n2^iS^{\frac 12}(a(ab+ba)^{i-1}b)*(-1)^{n-i}(a\circ b)^{n-i}+(-1)^n(a\circ b)^n.
\end{align*}
Adjoin indeterminates $s_1,\dots,s_r,t_1,\dots,t_r$ to extend the coefficients of $\QQ\langle L\rangle$ to $\QQ[s_1,\dots,s_r,t_1,\dots,t_r]$, and consider the resulting quasi-shuffle algebra. Take $a_1,\dots,a_r,b_1,\dots,b_r\in \QQ L$ and in the identity above set $n=r$ and substitute
\[
a=a_1s_1+\cdots+a_rs_r,\quad b=b_1t_1+\cdots+b_rt_r.
\]
Comparing coefficients of $s_1\cdots s_rt_1\cdots t_r$ gives
\begin{align*}
&\sum_{\sigma,\tau\in\mathfrak{S}_r}\sum_{i=0}^ra_{\sigma(1)}b_{\tau(1)}\cdots a_{\sigma(i)}b_{\tau(i)}*a_{\sigma(i+1)}b_{\tau(i+1)}\cdots a_{\sigma(r)}b_{\tau(r)}\\
&=\sum_{\sigma,\tau\in\mathfrak{S}_r}\sum_{i=1}^r2^iS^{\frac 12}(a_{\sigma(1)}(a_{\sigma(2)}b_{\tau(1)}+b_{\tau(1)}a_{\sigma(2)})\cdots(a_{\sigma(i)}b_{\tau(i-1)}+b_{\tau(i-1)}a_{\sigma(i)})b_{\tau(i)})\\
&\qquad*(-1)^{r-i}(a_{\sigma(i+1)}\circ b_{\tau(i+1)})\cdots (a_{\sigma(r)}\circ b_{\tau(r)})\\
&\qquad+(-1)^r\sum_{\sigma,\tau\in\mathfrak{S}_r}(a_{\sigma(1)}\circ b_{\tau(1)})\cdots(a_{\sigma(r)}\circ b_{\tau(r)}).
\end{align*}
Making the substitutions $A=\{\sigma(1),\dots,\sigma(i)\},B=\{\tau(1),\dots,\tau(i)\}$ on the left-hand side gives
\begin{align*}
\sum_{\sigma,\tau\in\mathfrak{S}_r}\sum_{i=0}^ra_{\sigma(1)}b_{\tau(1)}\cdots a_{\sigma(i)}b_{\tau(i)}*a_{\sigma(i+1)}b_{\tau(i+1)}\cdots a_{\sigma(r)}b_{\tau(r)}&=\sum_{\substack{A,B\subset [r]\\|A|=|B|}}f(a_A;b_B)*f(a_{A^c};b_{B^c}).
\end{align*}
Rewriting the other terms in the same way gives the desired identity. The same argument proves the second identity, starting from the second identity of Proposition \ref{prop:quasi_shuffle} rewritten using the second identity of Lemma \ref{lem:quasi_shuffle_muneta}.
\end{proof}

For $k\in\DD$, write $z_k\coloneqq y_{|k|,\sgn(k)}$. For a nonnegative integer $r$ and $a_1,\dots,a_r,b_1,\dots,b_r\in \DD$, set
\begin{align*}
&F(a_1,\dots,a_r;b_1,\dots,b_r;t)\coloneqq\sum_{\sigma,\tau\in\mathfrak{S}_r}\zeta(a_{\sigma(1)},b_{\tau(1)},\cdots,a_{\sigma(r)},b_{\tau(r)};t)\\
&G(a_1,\dots,a_r;b_1,\dots,b_r;t)\\
&\coloneqq2^{-r}\sum_{\sigma,\tau\in\mathfrak{S}_r}\zeta^{\sharp}(z_{a_{\sigma(1)}}(z_{a_{\sigma(2)}}z_{b_{\tau(1)}}+z_{b_{\tau(1)}}z_{a_{\sigma(2)}})\cdots(z_{a_{\sigma(r)}}z_{b_{\tau(r-1)}}+z_{b_{\tau(r-1)}}z_{a_{\sigma(r)}})z_{b_{\tau(r)}};t)\\
&H(a_1,\dots,a_r;b_1,\dots,b_r;t)\coloneqq(-1)^r\sum_{\sigma,\tau\in\mathfrak{S}_r}\zeta(a_{\sigma(1)}\circ b_{\tau(1)},\cdots,a_{\sigma(r)}\circ b_{\tau(r)};t).
\end{align*}
In these definitions the case $r=0$ is understood as
\[
F(\varnothing;\varnothing;t)\coloneqq G(\varnothing;\varnothing;t)\coloneqq H(\varnothing;\varnothing;t)\coloneqq 1.
\]
For a positive integer $r$, also put
\begin{align*}
&F(a_1,\dots,a_r;b_1,\dots,b_{r-1};t)\coloneqq\sum_{\sigma\in\mathfrak{S}_r,\tau\in\mathfrak{S}_{r-1}}\zeta(a_{\sigma(1)},b_{\tau(1)},\cdots,a_{\sigma(r)};t)\\
&G(a_1,\dots,a_r;b_1,\dots,b_{r-1};t)\\
&\coloneqq2^{-r}\sum_{\sigma\in\mathfrak{S}_r,\tau\in\mathfrak{S}_{r-1}}\zeta^{\sharp}(z_{a_{\sigma(1)}}(z_{a_{\sigma(2)}}z_{b_{\tau(1)}}+z_{b_{\tau(1)}}z_{a_{\sigma(2)}})\cdots(z_{a_{\sigma(r)}}z_{b_{\tau(r-1)}}+z_{b_{\tau(r-1)}}z_{a_{\sigma(r)}});t).
\end{align*}
\begin{proof}[Proof of Theorem \ref{thm:alt_sym_descent}]
We prove the first assertion by induction on $r$. In Lemma \ref{lem:quasi_shuffle} (i), take $L\coloneqq \{z_k;k\in\DD\}$ and, for $1\leq i\leq r$, set
\[
a_i\mapsto z_{k_i}, b_i\mapsto z_{l_i}, \quad (-1)^{|k_i|-1}=\sgn(k_i),(-1)^{|l_i|-1}=\sgn(l_i),\qquad k_i,l_i\in\DD.
\]
Applying $\zeta(\cdot;t)$ and using the harmonic relation gives
\begin{align*}
\sum_{\substack{A,B\subset [r]\\|A|=|B|}}F(k_A;l_B;t)F(k_{A^c};l_{B^c};t)=\sum_{\substack{A,B\subset [r]\\|A|=|B|}}G(k_A;l_B;t)H(k_{A^c};l_{B^c};t).
\end{align*}
For a nonnegative integer $n$, Theorem \ref{thm:alt_descent} gives $[t^n]G(k_A;l_B;t)\in\calZ_{\wt(k_A)+\wt(l_B)+n}$. By the symmetric sum formula \cite[Proposition 5]{ikoo}, $H(k_{A^c};l_{B^c};t)$ is a polynomial in depth-one values. Combining the letters $k_i\circ l_j$ under $\circ$ produces only elements of $\{2,\overline{3},4,\overline{5},\dots\}$. Thus the polynomial involves only values from the list
\[
\zeta(2;t),\zeta(\overline{3};t),\zeta(4;t),\zeta(\overline{5};t),\dots.
\]
All their coefficients are expressible in terms of Riemann zeta values. Therefore
\[
[t^n]H(k_{A^c};l_{B^c};t)\in \calZ_{\wt(k_{A^c})+\wt(l_{B^c})+n}.
\]
\begingroup
Furthermore, when $0<|A|=|B|<r$, the induction hypothesis gives
\[
[t^n]F(k_A;l_B;t)F(k_{A^c};l_{B^c};t)\in\calZ_{|k_1|+\cdots+|k_r|+|l_1|+\cdots+|l_r|+n}.
\]
\rightskip=0pt plus 1em
Thus the coefficient of $t^n$ in every term except the two extreme terms on the left lies in $\calZ_{|k_1|+\cdots+|k_r|+|l_1|+\cdots+|l_r|+n}$. The terms with $A=B=\varnothing$ and $A=B=[r]$ on the left both equal $F(k_1,\dots,k_r;l_1,\dots,l_r;t)$, so
\[
[t^n]F(k_1,\dots,k_r;l_1,\dots,l_r;t)\in\calZ_{|k_1|+\cdots+|k_r|+|l_1|+\cdots+|l_r|+n},
\]
\endgroup
proving the first assertion. For the second assertion, replace $r$ in the statement by $r+1$ with $r\geq 0$. Take $L\coloneqq \{z_k;k\in\DD\}$ in Lemma \ref{lem:quasi_shuffle} (ii) and, for $1\leq i\leq r+1,1\leq j\leq r$, set
\[
a_i\mapsto z_{k_i}, b_j\mapsto z_{l_j}, \quad (-1)^{|k_i|-1}=\sgn(k_i),\quad(-1)^{|l_j|-1}=\sgn(l_j),\qquad k_i,l_j\in\DD.
\]
Applying $\zeta(\cdot;t)$ and using the harmonic relation gives
\begin{align*}
\sum_{\substack{A\subset [r+1],B\subset [r]\\|A|=|B|+1}}F(k_A;l_B;t)F(k_{A^c};l_{B^c};t)&=\sum_{\substack{A\subset [r+1],B\subset [r]\\|A|=|B|+1}}G(k_A;l_B;t)H(k_{A^c};l_{B^c};t).
\end{align*}
The result now follows in the same way from the first assertion, induction on $r$, and Theorem \ref{thm:alt_descent}.
\end{proof}

Next, for a nonnegative integer $n$ and an admissible signed index $\bk$, consider the formal power series identity in $t$
\[
\sum_{0\leq j}\zeta^{\sh}_n(\bk,\{1\}^j)t^j\coloneqq \left(\sum_{0\leq j}\zeta^{*}_n(\bk,\{1\}^j)t^j\right)\left(\sum_{0\leq j}\zeta(\{1\}^j)t^j\right)^{-1}
\]
and use it to define $\zeta^{\sh}_n$ on signed indices. Then Theorem \ref{thm:alt_sym_descent} may be reformulated as follows.
\begin{Cor}\label{cor:xu-zhao_conj_alt}
Let $r$ be a positive integer and $n$ a nonnegative integer. If $k_1,\dots,k_r,l_1,\dots,l_r\in\{1,\overline{2},3,\overline{4},\dots\}$, then
\begin{align*}
\sum_{\sigma,\tau\in\mathfrak{S}_r}\zeta_n^{\sh}(k_{\sigma(1)},l_{\tau(1)},\dots,k_{\sigma(r)},l_{\tau(r)})&\in\calZ_{|k_1|+\cdots+|k_r|+|l_1|+\cdots+|l_r|+n}\\
\sum_{\sigma\in\mathfrak{S}_r,\tau\in\mathfrak{S}_{r-1}}\zeta_n^{\sh}(k_{\sigma(1)},l_{\tau(1)},\dots,k_{\sigma(r-1)},l_{\tau(r-1)},k_{\sigma(r)})&\in \calZ_{|k_1|+\cdots+|k_r|+|l_1|+\cdots+|l_{r-1}|+n}.
\end{align*}
\end{Cor}

\begin{proof}
The antipode relation for the harmonic product gives
\[
\left(\sum_{0\leq j}\zeta(\{1\}^j)t^j\right)^{-1}=\sum_{0\leq j}\zeta^\star(\{1\}^j)(-t)^j.
\]
Hence, for an admissible signed index $\bk$ and a nonnegative integer $m$,
\[
\zeta^{\sh}_n(\bk,\{1\}^m)=\sum_{j=0}^m\zeta^{*}_n(\bk,\{1\}^{m-j})(-1)^j\zeta^{\star}(\{1\}^j).
\]
Here $\zeta^\star(\{1\}^j)$ denotes the harmonically regularized value. The coefficient of $(-1)^j\zeta^{\star}(\{1\}^j)$ is obtained by deleting $j$ trailing ones from the signed index. Hence
\begin{align*}
&\sum_{\sigma,\tau\in\mathfrak{S}_r}\zeta_n^{\sh}(k_{\sigma(1)},l_{\tau(1)},\dots,k_{\sigma(r)},l_{\tau(r)})\\
&=\sum_{\substack{A,B\subset [r]\\|A|=|B|\,\mathrm{or}\,|A|=|B|+1\\A^c\subset\{i\in [r];k_i=1\},B^c\subset \{i\in [r];l_i=1\}\\j=|A^c|+|B^c|}}[t^n]F(k_A;l_B;t)|A^c|!|B^c|!(-1)^j\zeta^{\star}(\{1\}^j).
\end{align*}
The first assertion now follows from Theorem \ref{thm:alt_sym_descent}. The second follows similarly.
\end{proof}

\begin{Thm}\label{thm:alt_iteration}
Let $n$ be a nonnegative integer. If $a,b\in\{1,\overline{2},3,\overline{4},\dots\}$, then
\begin{align*}
\zeta(\{a,b\}^n;t)&=2^{-(|a|+|b|)n}\sum_{j=0}^n(-1)^{(|a|+|b|+1)(n-j)}\xi^*\left(\{|a|,|b|\}^j;\frac t2\right)\zeta\left(\{|a|+|b|\}^{n-j}\bigg|\frac{1+t}2\right)\\
\zeta(\{a,b\}^n,a;t)&=2^{-(|a|+|b|)n-|a|}\sum_{j=0}^n(-1)^{(|a|+|b|+1)(n-j)}\xi^*\left(\{|a|,|b|\}^j,|a|;\frac t2\right)\zeta\left(\{|a|+|b|\}^{n-j}\bigg|\frac{1+t}2\right).
\end{align*}
\end{Thm}

\begin{proof}
We prove the first identity. Let $n$ be a positive integer. Applying Lemma \ref{lem:quasi_shuffle_muneta} to the first identity in Proposition \ref{prop:quasi_shuffle} gives
\[
\sum_{\substack{0\leq i,j,k\\i+j+k=n}}(ab)^i*(ab)^j*S((a\circ b)^k)=2^nS^{\frac 12}(a(ab+ba)^{n-1}b).
\]
In this identity take $L=\{y_{k,\epsilon};k\geq 1,\epsilon\in\{1,-1\}\}$ and apply $\zeta(\cdot;t)$. With $z_k\coloneqq y_{|k|,\sgn(k)}$, we obtain
\[
\sum_{\substack{0\leq i,j,k\\i+j+k=n}}\zeta(\{a,b\}^i;t)\zeta(\{a,b\}^j;t)\zeta^\star(\{a\circ b\}^k;t)=2^{-n}\zeta^{\sharp}(z_a(z_az_b+z_bz_a)^{n-1}z_b;t).
\]
Now
\[
2^{-n}\zeta^{\sharp}(z_a(z_az_b+z_bz_a)^{n-1}z_b;t)=2^{-(|a|+|b|+1)n}\xi^{*,\sharp}\left(z_{|a|}(z_{|a|}z_{|b|}+z_{|b|}z_{|a|})^{n-1}z_{|b|};\frac t2\right).
\]
By the preceding identity the right-hand side can be rewritten further as
\begin{align*}
2^{-(|a|+|b|)n}\sum_{\substack{0\leq i,j,k\\i+j+k=n}}\xi^*\left(\{|a|,|b|\}^i;\frac t2\right)\xi^*\left(\{|a|,|b|\}^j;\frac t2\right)\xi^{*,\star}\left(\{|a|+|b|\}^k;\frac t2\right).
\end{align*}
Hence
\begin{align*}
&\sum_{\substack{0\leq i,j,k\\i+j+k=n}}\zeta(\{a,b\}^i;t)\zeta(\{a,b\}^j;t)\zeta^\star(\{a\circ b\}^k;t)\\
&=2^{-(|a|+|b|)n}\sum_{\substack{0\leq i,j,k\\i+j+k=n}}\xi^*\left(\{|a|,|b|\}^i;\frac t2\right)\xi^*\left(\{|a|,|b|\}^j;\frac t2\right)\xi^{*,\star}\left(\{|a|+|b|\}^k;\frac t2\right).
\end{align*}
This also holds for $n=0$. Taking generating functions in $n$ on both sides, with $v=2^{-|a|-|b|}u$, gives
\begin{align*}
&\left(\sum_{0\leq n}\zeta(\{a,b\}^n;t)u^n\right)^2\sum_{0\leq n}\zeta^\star(\{a\circ b\}^n;t)u^n\\
&=\left(\sum_{0\leq n}\xi^*\left(\{|a|,|b|\}^n;\frac t2\right)v^n\right)^2\sum_{0\leq n}\xi^{*,\star}\left(\{|a|+|b|\}^n;\frac t2\right)v^n.
\end{align*}
Divide both sides by
\[
\sum_{0\leq n}\zeta^\star(\{a\circ b\}^n;t)u^n
\]
and take the square root to obtain
\[
\sum_{0\leq n}\zeta(\{a,b\}^n;t)u^n=\left(\sum_{0\leq n}\xi^*\left(\{|a|,|b|\}^n;\frac t2\right)v^n\right)\sqrt{\frac{\sum_{0\leq n}\xi^{*,\star}\left(\{|a|+|b|\}^n;\frac t2\right)v^n}{\sum_{0\leq n}\zeta^\star(\{a\circ b\}^n;t)u^n}}.
\]
On the right we take the square root whose constant term in $u$ is $1$. The following two identities
\begin{align*}
&\sum_{0\leq n}\zeta^\star(\{a\circ b\}^n;t)u^n\\
&=\prod_{0<j}\left(1-\frac{(-1)^{(|a|+|b|)j}u}{(j+t)^{|a|+|b|}}\right)^{-1}=\frac 1{\left(\prod_{0<j}\left(1-\frac{v}{\left(j+\frac t2\right)^{|a|+|b|}}\right)\right)\prod_{0\leq j}\left(1-\frac{(-1)^{|a|+|b|}v}{\left(j+\frac 12+\frac t2\right)^{|a|+|b|}}\right)}\\
&\sum_{0\leq n}\xi^{*,\star}\left(\{|a|+|b|\}^n;\frac t2\right)v^n=\frac{\prod_{0\leq j}\left(1+\frac{(-1)^{|a|+|b|-1}v}{\left(j+\frac 12+\frac{t}2\right)^{|a|+|b|}}\right)}{\prod_{0<j}\left(1-\frac{v}{\left(j+\frac t2\right)^{|a|+|b|}}\right)}
\end{align*}
imply that
\begin{align*}
\sqrt{\frac{\sum_{0\leq n}\xi^{*,\star}\left(\{|a|+|b|\}^n;\frac t2\right)v^n}{\sum_{0\leq n}\zeta^\star(\{a\circ b\}^n;t)u^n}}&=\prod_{0\leq j}\left(1-\frac{(-1)^{|a|+|b|}v}{\left(j+\frac 12+\frac t2\right)^{|a|+|b|}}\right).
\end{align*}
Substitution and comparison of coefficients give the desired identity. The second identity follows in the same way by applying Lemma \ref{lem:quasi_shuffle_muneta} to the third identity in Proposition \ref{prop:quasi_shuffle}.
\end{proof}

For nonnegative integers $m,n$, extracting the coefficient of $t^m$ from the left-hand sides of the two identities in Theorem \ref{thm:alt_iteration} gives, in particular,
\begin{align*}
\zeta_m^*(\{\overline 2,1\}^n),\quad \zeta_m^*(\{\overline 2,1\}^n,\overline 2),\quad \zeta_m^*(\{1,\overline 2\}^n),\quad \zeta_m^*(\{1,\overline 2\}^n,1),\\
\zeta_m^*(\{\overline 2,3\}^n),\quad \zeta_m^*(\{\overline 2,3\}^n,\overline 2),\quad \zeta_m^*(\{3,\overline 2\}^n),\quad \zeta_m^*(\{3,\overline 2\}^n,3).
\end{align*}
Xu and Zhao \cite[Theorems 1.1 and 1.2]{xz3} proved using motivic methods that these values can be expressed in terms of multiple zeta values.
Setting $t=0$ in Theorem \ref{thm:alt_iteration} gives the following corollary.
\begin{Cor}\label{cor:alt_iteration}
Let $n$ be a nonnegative integer. If $a,b\in\{1,\overline{2},3,\overline{4},\dots\}$, then
\begin{align*}
\zeta(\{a,b\}^n)&=2^{-(|a|+|b|)n}\sum_{j=0}^n(-1)^{(|a|+|b|+1)(n-j)}\xi^*\left(\{|a|,|b|\}^j\right)\zeta_{\od}(\{|a|+|b|\}^{n-j})\\
\zeta(\{a,b\}^n,a)&=2^{-(|a|+|b|)n-|a|}\sum_{j=0}^n(-1)^{(|a|+|b|+1)(n-j)}\xi^*\left(\{|a|,|b|\}^j,|a|\right)\zeta_{\od}(\{|a|+|b|\}^{n-j}).
\end{align*}
\end{Cor}

We shall need the following lemmas for the next theorem. The first is Dougall's ${}_5H_5$ summation formula.
\begin{Lem}[Dougall's ${}_5H_5$ summation formula {\cite[Eq. (6.1.2.5)]{sl}}]\label{lem:dougall5h5}
If $\Re(1+2a-b-c-d-e)>0$, then
\begin{align*}
&\sum_{n\in\ZZ}\frac{(2n+a)(b,c,d,e)_n}{(1+a-b,1+a-c,1+a-d,1+a-e)_n}\\
&=\frac{\Gamma(1-b)\Gamma(1-c)\Gamma(1-d)\Gamma(1-e)}{\Gamma(a)\Gamma(1-a)\Gamma(1+a-b-c)\Gamma(1+a-b-d)}\\
&\qquad\cdot \frac{\Gamma(1+a-b)\Gamma(1+a-c)\Gamma(1+a-d)\Gamma(1+a-e)\Gamma(1+2a-b-c-d-e)}{\Gamma(1+a-b-e)\Gamma(1+a-c-d)\Gamma(1+a-c-e)\Gamma(1+a-d-e)}.
\end{align*}
\end{Lem}
Part (i) of the next lemma is a reformulation of an identity of Charlton, Hoffman and Sato \cite[\S 2.4]{chs}.
\begin{Lem}\label{lem:chs}
The following identities hold.
\begin{enumerate}[(i)]
\item For every nonnegative integer $n$,
\begin{align*}
\sum_{j=0}^n\zeta(\{3\}^j,2)\zeta_{\od}(\{3\}^{n-j})-\sum_{j=0}^n\zeta(\{3\}^j)\zeta_{\od}(\{3\}^{n-j},2)&=-2\sum_{k=0}^n(-1)^k\zeta(\{3\}^k,2,\{3\}^{n-k}).
\end{align*}
\item For every nonnegative integer $n$,
\[
\zeta_1^{\sh}(\{3\}^n)=3\sum_{j=0}^n(-1)^j\zeta(\{3\}^{n-j})\zeta(3j+1)=-12\sum_{k=0}^{\lfloor\frac{n-1}2\rfloor}\zeta(\{3\}^{n-2k-1},1,\{3\}^{2k+1}).
\]
\item For every nonnegative integer $n$,
\begin{align*}
&(-1)^n\sum_{k=0}^n2^{3k}\zeta(\{\overline{3}\}^k)\zeta^\star(\{3\}^{n-k})-6\sum_{\substack{0\leq i,j,k\\i+j+k=n-1}}(-1)^{i+k}\zeta(\{3\}^i,2,\{3\}^j)\zeta(3k+1)\\
&=\zeta(\{3\}^n)-2\sum_{k=0}^{n-1}(-1)^k\zeta_1^{\sh}(\{3\}^k,2,\{3\}^{n-1-k}).
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
We first prove (i). The opening identity in Charlton, Hoffman and Sato \cite[\S 2.4]{chs} can be written as
\[
-2^{n+1}\zeta^{\frac 12}(\{3\}^n,2)=\sum_{i=0}^n(-1)^i\zeta_{\od}(\{3\}^i)\zeta^\star(2,\{3\}^{n-i})-(-1)^n\zeta_{\od}(\{3\}^n,2).
\]
The original paper contains a sign error in the second term on the right. In the first identity of Lemma \ref{lem:li-wang} take $t=\frac 12,k=3,l=2,u\mapsto 2u$, compare coefficients of $u^n$, multiply both sides by $-2$ and apply $\zeta$. This rewrites the left-hand side as
\[
-2^{n+1}\zeta^{\frac 12}(\{3\}^n,2)=-2\sum_{\substack{0\leq i,j,k\\i+j+k=n}}(-1)^j\zeta(\{3\}^i,2,\{3\}^j)\zeta^\star(\{3\}^k).
\]
The harmonic antipode relation for $\zeta$ and the opening identity therefore give
\begin{align*}
-2\sum_{i=0}^n(-1)^i\zeta(\{3\}^i,2,\{3\}^{n-i})&=-\sum_{i=0}^n(-1)^i2^{i+1}\zeta^{\frac 12}(\{3\}^i,2)\zeta(\{3\}^{n-i})\\
&=\sum_{\substack{0\leq i,j,k\\i+j+k=n}}(-1)^j\zeta_{\od}(\{3\}^i)\zeta^\star(2,\{3\}^j)\zeta(\{3\}^k)-\sum_{i=0}^n\zeta_{\od}(\{3\}^i,2)\zeta(\{3\}^{n-i}).
\end{align*}
The harmonic antipode relation for $\zeta$ gives
\[
\sum_{\substack{0\leq j,k\\j+k=n-i}}(-1)^j\zeta^\star(2,\{3\}^j)\zeta(\{3\}^k)=\zeta(\{3\}^{n-i},2).
\]
Substitution proves (i). For (ii), the case $n=0$ is immediate. Suppose $n\geq 1$. The harmonic relation gives the following expression for the left-hand side
\begin{align*}
&\zeta_1^{\sh}(\{3\}^n)\\
&=-3\sum_{i=0}^{n-1}\zeta(\{3\}^i,4,\{3\}^{n-1-i})
=-3\sum_{j=0}^{n-1}(-1)^j\zeta(\{3\}^{n-1-j})\zeta(3j+4)
=3\sum_{j=0}^{n}(-1)^j\zeta(\{3\}^{n-j})\zeta(3j+1).
\end{align*}
This proves the first equality. The right-hand side is
\begin{align*}
-12\sum_{k=0}^{\lfloor\frac{n-1}2\rfloor}\zeta(\{3\}^{n-2k-1},1,\{3\}^{2k+1})&=-6\sum_{k=0}^{n}(1-(-1)^k)\zeta(\{3\}^{n-k},1,\{3\}^k)
\end{align*}
and the harmonic relation gives
\[
\sum_{k=0}^{n}\zeta(\{3\}^{n-k},1,\{3\}^k)=\sum_{j=0}^n(-1)^j\zeta(\{3\}^{n-j})\zeta(3j+1).
\]
Consequently the second equality reduces to
\[
3\sum_{j=0}^n(-1)^j\zeta(\{3\}^{n-j})\zeta(3j+1)=2\sum_{k=0}^n(-1)^k\zeta(\{3\}^{n-k},1,\{3\}^k).
\]
In the first identity of Proposition \ref{prop:sharp_values} take $n=0$ to obtain
\[
\zeta^{\sharp}(1,\{3\}^m)=3\zeta(3m+1).
\]
Combining this with the identity obtained by taking $t=\frac 12, k=3,l=1,u\mapsto 2u$ in the second identity of Lemma \ref{lem:li-wang} and comparing coefficients of $u^m$ gives
\[
3\zeta(3m+1)=2\sum_{\substack{0\leq i,j,k\\i+j+k=m}}(-1)^i\zeta(\{3\}^i,1,\{3\}^j)\zeta^\star(\{3\}^k).
\]
Applying the harmonic antipode relation proves the claim. We turn to (iii). The case $n=0$ is immediate. For $n\geq 0$ we prove the identity with $n\mapsto n+1$. Let $\omega=e^{\frac{2\pi i}3}$ and let $u$ be a complex number with $|u|<1$. Then
\begin{align*}
&\sum_{0\leq n}u^{3n}\sum_{k=0}^n(-1)^k\zeta(\{3\}^k,2,\{3\}^{n-k};t)\\
&=\sum_{0<m}\left(\sum_{0\leq n}(-u^3)^{n}\sum_{0<j_1<\cdots<j_n<m}\frac 1{(j_1+t)^3\cdots (j_n+t)^3}\right)\frac{1}{(m+t)^2}\\
&\qquad\cdot\sum_{0\leq n}u^{3n}\sum_{m<j_1<\cdots<j_n}\frac 1{(j_1+t)^3\cdots (j_n+t)^3}\\
&=\sum_{0<m}\left(\prod_{0<j<m}\left(1-\frac{u^3}{(j+t)^3}\right)\right)\frac{1}{(m+t)^2}\prod_{m<j}\left(1+\frac{u^3}{(j+t)^3}\right)\\
&=\left(\prod_{0<j}\left(1+\frac{u^3}{(j+t)^3}\right)\right)\sum_{0<m}\frac{(m+t)\prod_{j=1}^{m-1}((j+t)^3-u^3)}{\prod_{j=1}^m((j+t)^3+u^3)}\\
&=\left(\prod_{0<j}\left(1+\frac{u^3}{(j+t)^3}\right)\right)\frac 1{t^3-u^3}\sum_{0<m}\frac{(m+t)(t-u,t-\omega u,t-\omega^2 u)_m}{(1+t+u,1+t+\omega u,1+t+\omega^2 u)_m}.
\end{align*}
Set
\[
f(t,u)\coloneqq \frac 1{t^3-u^3}\sum_{0<m}\frac{(m+t)(t-u,t-\omega u,t-\omega^2 u)_m}{(1+t+u,1+t+\omega u,1+t+\omega^2 u)_m}.
\]
We then have
\begin{align*}
&t+(t^3-u^3)f(t,u)+(t^3+u^3)f(-t,u)\\
&=t+\sum_{0<m}\frac{(m+t)(t-u,t-\omega u,t-\omega^2 u)_m}{(1+t+u,1+t+\omega u,1+t+\omega^2 u)_m}+\sum_{m<0}\frac{(m+t)(t-u,t-\omega u,t-\omega^2 u)_m}{(1+t+u,1+t+\omega u,1+t+\omega^2 u)_m}\\
&=\sum_{m\in\ZZ}\frac{(m+t)(t-u,t-\omega u,t-\omega^2 u)_m}{(1+t+u,1+t+\omega u,1+t+\omega^2 u)_m}\\
&=\frac 12\frac{\Gamma(1-t+u)\Gamma(1-t+\omega u)\Gamma(1-t+\omega^2u)\Gamma\left(\frac 12-t\right)\Gamma\left(\frac 12\right)}{\Gamma(2t)\Gamma(1-2t)\Gamma(1-u)\Gamma(1-\omega u)\Gamma(1-\omega^2 u)}\\
&\qquad\cdot \frac{\Gamma(1+t+u)\Gamma(1+t+\omega u)\Gamma(1+t+\omega^2 u)\Gamma\left(\frac 12+t\right)}{\Gamma\left(\frac 12+u\right)\Gamma\left(\frac 12+\omega u\right)\Gamma\left(\frac 12+\omega^2 u\right)},
\end{align*}
where the last equality follows from Lemma \ref{lem:dougall5h5} with the substitutions
\[
a=2t,\quad b=t-u,\quad c=t-\omega u,\quad d=t-\omega^2u,\quad e=t+\frac 12.
\]
Divide both sides by $t$ and let $t\to 0$. Writing $f'(t,u)\coloneqq \frac{\partial}{\partial t}f(t,u)$ gives
\begin{align*}
1-2u^3f'(0,u)&=\frac{\Gamma\left(\frac 12\right)^3\Gamma(1+u)^2\Gamma(1+\omega u)^2\Gamma(1+\omega^2u)^2}{\Gamma(1-u)\Gamma(1-\omega u)\Gamma(1-\omega^2 u)\Gamma\left(\frac 12+u\right)\Gamma\left(\frac 12+\omega u\right)\Gamma\left(\frac 12+\omega^2 u\right)}\\
&=\frac{\left(\prod_{0<j}\left(1-\frac{u^3}{j^3}\right)\right)\prod_{0\leq j}\left(1+\frac{u^3}{\left(j+\frac 12\right)^3}\right)}{\prod_{0<j}\left(1+\frac{u^3}{j^3}\right)^2}\\
&=\frac{\prod_{0<j}\left(1-\frac{(-1)^j(2u)^3}{j^3}\right)}{\prod_{0<j}\left(1+\frac{u^3}{j^3}\right)^2}.
\end{align*}
It follows that
\[
f'(0,u)=\frac 1{2u^3}\left(1-\frac{\prod_{0<j}\left(1-\frac{(-1)^j(2u)^3}{j^3}\right)}{\prod_{0<j}\left(1+\frac{u^3}{j^3}\right)^2}\right).
\]
Thus, differentiating
\begin{align*}
\sum_{0\leq n}u^{3n}\sum_{k=0}^n(-1)^k\zeta(\{3\}^k,2,\{3\}^{n-k};t)&=\left(\prod_{0<j}\left(1+\frac{u^3}{(j+t)^3}\right)\right)f(t,u)
\end{align*}
at $t=0$ and multiplying both sides by $2$ gives
\begin{align*}
&2\sum_{0\leq n}u^{3n}\sum_{k=0}^n(-1)^k\zeta_1^{\sh}(\{3\}^k,2,\{3\}^{n-k})\\
&=2\left(\prod_{0<j}\left(1+\frac{u^3}{j^3}\right)\right)f'(0,u)+2\left.\frac{d}{dt}\ln\left(\prod_{0<j}\left(1+\frac{u^3}{(j+t)^3}\right)\right)\right|_{t=0}\sum_{0\leq n}u^{3n}\sum_{k=0}^n(-1)^k\zeta(\{3\}^k,2,\{3\}^{n-k})\\
&=\frac 1{u^3}\left(\prod_{0<j}\left(1+\frac{u^3}{j^3}\right)-\frac{\prod_{0<j}\left(1-\frac{(-1)^j(2u)^3}{j^3}\right)}{\prod_{0<j}\left(1+\frac{u^3}{j^3}\right)}\right)\\
&\qquad-6u^3\left(\sum_{0<j}\frac 1{j(j^3+u^3)}\right)\sum_{0\leq n}u^{3n}\sum_{k=0}^n(-1)^k\zeta(\{3\}^k,2,\{3\}^{n-k})\\
&=\sum_{0\leq n}u^{3n}\left(\zeta(\{3\}^{n+1})+(-1)^n\sum_{j=0}^{n+1}2^{3j}\zeta(\{\overline 3\}^j)\zeta^\star(\{3\}^{n+1-j})\right.\\*
&\qquad\qquad\qquad\qquad\left.+6\sum_{\substack{0\leq i,j,k\\i+j+k=n}}(-1)^{i+k}\zeta(\{3\}^i,2,\{3\}^j)\zeta(3k+1)\right).
\end{align*}
Comparing coefficients of $u^{3n}$ proves the desired identity.
\end{proof}

Zhao \cite[Theorem 1.1]{zh4} proved the first identity below. Xu and Zhao \cite[Conjecture 1.5]{xz3} conjectured the remaining three. According to their account, Hirose and Sato appear to have discovered the first two of the three conjectured identities.

\begin{Thm}\label{thm:xu-zhao_conj_one_two}
For every nonnegative integer $n$,
\begin{align*}
2^{3n}\zeta(\{1,\overline 2\}^n)&=\zeta(\{3\}^n)\\
2^{3n+1}\zeta(\{\overline 2,1\}^n,\overline{2})&=-\sum_{k=0}^n(-1)^k\zeta(\{3\}^k,2,\{3\}^{n-k})\\
2^{3n-1}\zeta^{\sh}(\{1,\overline 2\}^n,1)&=-3\sum_{k=0}^{\lfloor\frac{n-1}2\rfloor}\zeta(\{3\}^{n-2k-1},1,\{3\}^{2k+1})\\
2^{3n}\zeta^{\sh}(\{\overline 2,1\}^n)&=\zeta(\{3\}^n)-2\sum_{k=0}^{n-1}(-1)^k\zeta_1^{\sh}(\{3\}^k,2,\{3\}^{n-1-k}).
\end{align*}
\end{Thm}

\begin{proof}
For the first identity, take $a=1,b=\overline 2$ in the first identity of Corollary \ref{cor:alt_iteration} to obtain
\begin{align*}
2^{3n}\zeta(\{1,\overline 2\}^n)&=\sum_{j=0}^n\xi(\{1,2\}^j)\zeta_{\od}(\{3\}^{n-j})\\
&=\sum_{j=0}^n\lambda(\{3\}^j)\zeta_{\od}(\{3\}^{n-j})\\
&=\sum_{\substack{0\leq i,j,k\\i+j+k=n}}\zeta(\{3\}^i)(-1)^j\zeta_{\od}^\star(\{3\}^j)\zeta_{\od}(\{3\}^k)=\zeta(\{3\}^n).
\end{align*}
Here the second equality follows from Theorem \ref{thm:special_duality} (i) and the last from the harmonic antipode relation for $\zeta_{\od}$. For the second identity, taking $a=\overline 2,b=1$ in the second identity of Corollary \ref{cor:alt_iteration} gives
\begin{align*}
2^{3n+2}\zeta(\{\overline 2,1\}^n,\overline 2)&=\sum_{j=0}^n\xi(\{2,1\}^j,2)\zeta_{\od}(\{3\}^{n-j})\\
&=\sum_{j=0}^n\lambda(\{3\}^j,2)\zeta_{\od}(\{3\}^{n-j})\\
&=\sum_{j=0}^n\zeta(\{3\}^j,2)\zeta_{\od}(\{3\}^{n-j})-\sum_{\substack{0\leq i,j,k\\i+j+k=n}}\zeta(\{3\}^i)(-1)^j\zeta_{\od}^\star(2,\{3\}^j)\zeta_{\od}(\{3\}^k)\\
&=\sum_{j=0}^n\zeta(\{3\}^j,2)\zeta_{\od}(\{3\}^{n-j})-\sum_{j=0}^n\zeta(\{3\}^j)\zeta_{\od}(\{3\}^{n-j},2).
\end{align*}
Again, the second equality follows from Theorem \ref{thm:special_duality} (i) and the last from the harmonic antipode relation for $\zeta_{\od}$. Applying Lemma \ref{lem:chs} to the last expression proves the claim. For the third identity we have $\zeta^{\sh}(\{1,\overline 2\}^n,1)=\zeta(\{1,\overline 2\}^n,1)$ by definition. Taking $a=1,b=\overline 2$ in the second identity of Corollary \ref{cor:alt_iteration} gives
\begin{align*}
2^{3n+1}\zeta(\{1,\overline 2\}^n,1)&=\sum_{j=0}^n\xi^*(\{1,2\}^j,1)\zeta_{\od}(\{3\}^{n-j})\\
&=\sum_{j=0}^n\lambda_1^{\sh}(\{3\}^j)\zeta_{\od}(\{3\}^{n-j})\\
&=\sum_{\substack{0\leq i,j,k\\i+j+k=n}}\zeta_1^{\sh}(\{3\}^i)(-1)^j\zeta_{\od}^\star(\{3\}^j)\zeta_{\od}(\{3\}^k)\\
&=\zeta_1^{\sh}(\{3\}^n).
\end{align*}
The second equality uses $\xi^*(\{1,2\}^j,1)=\xi^{\sh}(\{1,2\}^j,1)$ and Theorem \ref{thm:special_duality} (i), and the last equality follows from the harmonic antipode relation for $\zeta_{\od}$. Applying Lemma \ref{lem:chs} (ii) to the last expression proves the claim. For the fourth identity, we have $\zeta^{\sh}(\{\overline 2,1\}^n)=\zeta(\{\overline 2,1\}^n)$ by definition. By the harmonic antipode relation,
\begin{align*}
\sum_{i=0}^n\zeta(\{\overline{2},1\}^i)\zeta^\star(\{1,\overline{2}\}^{n-i})-\sum_{i=0}^{n-1}\zeta(\{\overline{2},1\}^i,\overline{2})\zeta^\star(\{1,\overline{2}\}^{n-1-i},1)=\delta_{n,0}.
\end{align*}
Applying Lemma \ref{lem:quasi_shuffle_muneta} to $\zeta^\star(\{1,\overline{2}\}^{n-i}), \zeta^\star(\{1,\overline{2}\}^{n-i-1},1)$ gives
\begin{align*}
\sum_{\substack{0\leq i,j,k\\i+j+k=n}}\zeta(\{\overline{2},1\}^i)\zeta(\{1,\overline{2}\}^j)\zeta^\star(\{\overline{3}\}^k)-\sum_{\substack{0\leq i,j,k\\i+j+k=n-1}}\zeta(\{\overline{2},1\}^i,\overline{2})\zeta(\{1,\overline{2}\}^j,1)\zeta^\star(\{\overline{3}\}^k)=\delta_{n,0}.
\end{align*}
The harmonic antipode relation rewrites this as
\begin{align*}
\sum_{i=0}^n\zeta(\{\overline{2},1\}^i)\zeta(\{1,\overline{2}\}^{n-i})-\sum_{i=0}^{n-1}\zeta(\{\overline{2},1\}^i,\overline{2})\zeta(\{1,\overline{2}\}^{n-1-i},1)=(-1)^n\zeta(\{\overline{3}\}^n).
\end{align*}
Substitute the first two identities already proved and the identity
\begin{align*}
2^{3n+1}\zeta(\{1,\overline{2}\}^n,1)&=\zeta_1^{\sh}(\{3\}^n)
\end{align*}
and multiply both sides by $2^{3n}$. This gives
\begin{align*}
\sum_{i=0}^n2^{3i}\zeta(\{\overline{2},1\}^i)\zeta(\{3\}^{n-i})+2\sum_{\substack{0\leq i,j,k\\i+j+k=n-1}}(-1)^i\zeta(\{3\}^i,2,\{3\}^j)\zeta_1^{\sh}(\{3\}^k)=(-1)^n2^{3n}\zeta(\{\overline{3}\}^n).
\end{align*}
The harmonic antipode relation and the first equality of Lemma \ref{lem:chs} (ii) give
\[
\sum_{k=0}^n(-1)^{n-k}\zeta_1^{\sh}(\{3\}^k)\zeta^\star(\{3\}^{n-k})=3(-1)^n\zeta(3n+1).
\]
Using this identity, we can rewrite the preceding expression as
\begin{align*}
2^{3n}\zeta(\{\overline{2},1\}^n)=(-1)^n\sum_{k=0}^n2^{3k}\zeta(\{\overline{3}\}^k)\zeta^\star(\{3\}^{n-k})-6\sum_{\substack{0\leq i,j,k\\i+j+k=n-1}}(-1)^{i+k}\zeta(\{3\}^i,2,\{3\}^j)\zeta(3k+1).
\end{align*}
Applying Lemma \ref{lem:chs} (iii) to the last expression proves the claim.
\end{proof}

We now prove Theorem \ref{thm:vee_bowman-bradley}.
\begin{proof}[Proof of Theorem \ref{thm:vee_bowman-bradley}]
In the first identity of Proposition \ref{prop:quasi_shuffle}, take $L=\{z_k;k\geq 1\}$, replace $n$ by $n+1$, set $a=z_1$ and $b=z_3$, and apply $\zeta$. This gives
\[
\sum_{k=0}^{n+1}\zeta(\{1,3\}^k)\zeta^\star(\{1,3\}^{n+1-k})=2^{-n-1}\zeta^{\sharp}(z_1(z_1z_3+z_3z_1)^{n}z_3).
\]
By Theorem \ref{thm:two-one_formula},
\begin{align*}
\zeta^{\sharp}(z_1(z_1z_3+z_3z_1)^{n}z_3)&=\zeta^\star(z_1(z_1^2z_2+z_1z_2z_1)^{n}z_1z_2).
\end{align*}
Now the set of indices appearing in
\begin{align*}
z_1(z_1^2z_2+z_1z_2z_1)^{n}z_1z_2
\end{align*}
coincides with the set of indices appearing in
\[
(((3,\{5,3\}^j)\ish \{4\}^{n-2j})^{\vee})_{\up},\qquad 0\leq j\leq \left\lfloor\frac n2\right\rfloor.
\]
Indeed, for $0\leq j, i_1,\dots,i_{j+1},i_1+\cdots+i_{j+1}=n-j$, the indices in
\[
z_1(z_1^2z_2)^{i_1}(z_1z_2z_1)(z_1^2z_2)^{i_2}\cdots (z_1z_2z_1)(z_1^2z_2)^{i_{j+1}}z_1z_2,
\]
with the formal convention $(5,\{4\}^{-1},3)\coloneqq(4)$, may be written as
\[
((\{4\}^{i_1},3,5,\{4\}^{i_2-1},\dots,3,5,\{4\}^{i_j-1},3,5,\{4\}^{i_{j+1}-1},3)^{\vee})_{\up}
\]
and this representation shows that there are no repetitions. This proves the desired identity. The second identity follows in the same way from the third identity of Proposition \ref{prop:quasi_shuffle}. The respective inclusions in $\QQ\pi^{4n+4}, \calR_{4n+6}$ follow from \cite[Theorem 1]{bb}, \cite[Theorem B]{mun} and \cite[Corollary 3.6]{by}.
\end{proof}

\subsection{Alternating multiple \texorpdfstring{$t$}{t}-values}\label{subsec:alt_t_descent}
For a nonempty index $\bk=(k_1,\dots,k_r)$ and signs $\bep=(\epsilon_1,\dots,\epsilon_r)\in\{1,-1\}^r$ satisfying $(k_r,\epsilon_r)\neq (1,1)$, define
\[
\zeta_{\od}(\bk;\bep)\coloneqq \lim_{N\to\infty}\sum_{0\leq n_1<\cdots<n_r<N}\prod_{i=1}^r\frac{\epsilon_i^{n_i}}{\left(n_i+\frac 12\right)^{k_i}}.
\]
For an admissible signed index $\bk=(k_1,\dots,k_r)$, set
\[
\zeta_{\od}(\bk)\coloneqq \zeta_{\od}(|k_1|,\dots,|k_r|;\sgn(k_1),\dots,\sgn(k_r)).
\]
Up to normalization, these are the alternating multiple $t$-values introduced by Hoffman \cite{ho4}. For an admissible signed index $\bk=(k_1,\dots,k_r)$, they are related to the notation for alternating multiple $t$-values used by Xu and Zhao \cite{xz4} by
\[
\zeta_{\od}(\bk)=(-1)^{\sum_{i=1}^r\frac{1-\sgn(k_i)}2}2^{\wt(\bk)}t(\bk).
\]
For an admissible signed index $\bk=(k_1,\dots,k_r)$, we shall also write
\[
\zeta^{\sharp}_{\od}(\bk)=\zeta_{\od}(S^{\sharp}(\bk)),\quad \zeta_{\od}^\sharp(|k_1|,\dots,|k_r|;\sgn(k_1),\dots,\sgn(k_r))\coloneqq \zeta_{\od}^\sharp(\bk).
\]
We use the differential forms $X,Y,\overline{Y},Z,A,B,C$ introduced in Section \ref{sec:specialization}. The following lemma will be used in the proof of the next theorem.

\begin{Lem}\label{lem:igarashi_integral}
Write a nonempty admissible index $\bk$ as
\[
\bk=(k_1,\{1\}^{a_2-1},b_2+1,\dots,\{1\}^{a_s-1},b_s+1),\qquad k_1,a_2,\dots,a_s,b_2,\dots,b_s\geq 1.
\]
Then
\[
\zeta_{\calI}^{\star}(\bk)=I_{\dch}\left(AX^{k_1-1}\prod_{i=2}^sCZ^{a_i-1}CX^{b_i-1}\right).
\]
\end{Lem}

\begin{proof}
We have
\[
I_{[0,z]}(AX^{k_1-1})=\sum_{0\leq n}\frac{z^{n+\frac 12}}{\left(n+\frac 12\right)^{k_1}}.
\]
Repeated application of Lemma \ref{lem:beta_integral} gives, with $f_n(t)\coloneqq t^{n+\frac 12}$ and for positive integers $a,b$,
\[
I_{[0,z]}(f_n(\cdot)CZ^{a-1}CX^{b-1})=\frac{\left(\frac 12\right)_n}{n!}\sum_{n\leq n_1\leq\dots\leq n_a}\frac{1}{\left(n_1+\frac 12\right)\cdots \left(n_{a-1}+\frac 12\right)\left(n_a+\frac 12\right)^{b+1}}\frac{n_a!}{\left(\frac 12\right)_{n_a}}z^{n_a+\frac 12}.
\]
Applying this identity repeatedly and then taking $z\to 1$ gives the desired identity.
\end{proof}

\begin{Thm}\label{thm:igarashi_two-one_formula}
For an index $\bk=(k_1,\dots,k_r)$ of weight at least $2$ such that $\wt(\bk)-\dep(\bk)$ is even,
\[
\zeta_{\calI}^\star({}_{\down}\mu(\bk_{\up}))=\zeta^{\sharp}_{\od}(\bk;(-1)^{k_1},(-1)^{k_2-1},\dots,(-1)^{k_{r-1}-1},(-1)^{k_r}).
\]
In the case $r=1$ we use the convention
\[
\zeta_{\calI}^\star({}_{\down}\mu((k_1)_{\up}))=\zeta^{\sharp}_{\od}(k_1;(-1)^{k_1-1}).
\]
\end{Thm}

\begin{proof}
In Lemma \ref{lem:igarashi_integral}, the substitution $u=\frac{4t}{(1+t)^2}$ gives
\[
A(u)=2A(t),\quad C(u)=X(t),\quad X(u)=(2\overline{Y}+X)(t),\quad Z(u)=(2Y+X)(t).
\]
Thus, writing an admissible index $\bk$ as
\[
\bk=(k_1,\{1\}^{a_2-1},b_2+1,\dots,\{1\}^{a_s-1},b_s+1),\qquad k_1,a_2,\dots,a_s,b_2,\dots,b_s\geq 1,
\]
and putting $\bl=(l_1,\dots,l_d)=\mu^{-1}({}_{\up}\bk)_{\down}$, we have
\begin{align*}
\zeta_{\calI}^{\star}(\bk)&=I_{\dch}\left(2A(2\overline{Y}+X)^{k_1-1}\prod_{i=2}^sX(2Y+X)^{a_i-1}X(2\overline{Y}+X)^{b_i-1}\right)\\
&=\zeta^{\sharp}_{\od}(\bl;(-1)^{l_1},(-1)^{l_2-1},\dots,(-1)^{l_{d-1}-1},(-1)^{l_d}).
\end{align*}
For this $\bl$, the difference $\wt(\bl)-\dep(\bl)=2s-2$ is even. Substituting $\bk\mapsto {}_{\down}\mu(\bk_{\up})$ gives the desired identity.
\end{proof}

This generalizes Corollary \ref{cor:od_two-one_formula}. Indeed, for a nonempty index $\bk$, set $\bl=(l_1,\dots,l_s)={}_{\down}\sblock^{-1}(\bk)$. Then $\wt(\bl)=\wt(\bk)+1\geq 2$ and $\wt(\bl)-\dep(\bl)$ is even. The definitions of $\sblock$ and $\mu^{-1}$ give ${}_{\down}\mu(\bl_{\up})=(\bk^{\vee})_{\up}$. Thus, with the same convention as above when $s=1$, we obtain
\[
\zeta^{\sharp}_{\od}(\bl;(-1)^{l_1},(-1)^{l_2-1},\dots,(-1)^{l_{s-1}-1},(-1)^{l_s})=\zeta^\star_{\calI}((\bk^{\vee})_{\up}).
\]
We obtain the following Galois descent result for $\zeta_{\calI}$.
\begin{Thm}\label{thm:igarashi_descent}
The following statements hold.
\begin{enumerate}[(i)]
\item For an admissible index $\bk=(k_1,\dots,k_r)$ with entries in $\{1,2\}$ and with $k_1=1$,
\[
\zeta_{\calI}^{\star}(\bk)\in \calZ_{\wt(\bk)}.
\]
\item For all nonnegative integers $a,b$,
\[
\zeta_{\calI}^{\star}(1,\{2\}^a,3,\{2\}^{b+1})\in\calZ_{2a+2b+6}.
\]
\end{enumerate}
\end{Thm}

\begin{proof}
For (i), take $x=\frac 12$ in Theorem \ref{thm:hmo} (i) and substitute $\bk\mapsto \bk^\star$. Then, for $\bk$ of maximal height,
\[
\zeta_{\calI}^\star((\bk^{\vee})_{\up})=\zeta^{\star}_{\od,\calK,1}(\bk)\in\calZ_{\wt(\bk)+1},
\]
where the last inclusion follows from Theorem \ref{thm:murakami}. Now $\bk$ is of maximal height if and only if $\bl=(l_1,\dots,l_s)=(\bk^{\vee})_{\up}$ is an admissible index with entries in $\{1,2\}$ and with $l_1=1$. This proves (i). Next take $\bk=(\{2\}^{a+1},1,\{2\}^{b+1})$ in the identity above to obtain
\[
\zeta_{\calI}^\star(1,\{2\}^a,3,\{2\}^{b+1})=\zeta^{\star}_{\od,\calK,1}(\{2\}^{a+1},1,\{2\}^{b+1}).
\]
To rewrite the right-hand side, for an index $\bk=(k_1,\dots,k_r)$ define
\begin{align*}
\zeta_{\od,1}(\bk)\coloneqq -\sum_{j=1}^rk_j\zeta_{\od}(k_1,\dots,k_j+1,\dots,k_r).
\end{align*}
Then the right-hand side is
\begin{align*}
&\zeta^{\star}_{\od,\calK,1}(\{2\}^{a+1},1,\{2\}^{b+1})\\
&=\sum_{i=0}^{b+1}(-1)^i\zeta^{\star}_{\od}(\{2\}^{a+1},1,\{2\}^{b+1-i})\zeta_{\od,1}(\{2\}^i)+\sum_{i=0}^{a+1}(-1)^i\zeta_{\od}^\star(\{2\}^{a+1-i})\zeta_{\od,1}(\{2\}^{b+1},1,\{2\}^i).
\end{align*}
By Theorem \ref{thm:murakami},
\[
\zeta_{\od,1}(\{2\}^i)\in\calZ_{2i+1},\quad \zeta_{\od}^{\star}(\{2\}^{a+1},1,\{2\}^{b+1-i})\equiv \zeta_{\od}((\{2\}^{a+1})^\star,1,(\{2\}^{b+1-i})^\star) \pmod{\calZ_{2a+2b-2i+5}}
\]
and by Corollary \ref{cor:od_descent},
\[
\zeta_{\od}((\{2\}^{a+1})^\star,1,(\{2\}^{b+1-i})^\star)\in\calZ_{2a+2b-2i+5}.
\]
Hence the first sum belongs to $\calZ_{2a+2b+6}$. We also have $\zeta_{\od}^\star(\{2\}^{a+1-i})\in\calZ_{2a+2-2i}$ and
\begin{align*}
&\zeta_{\od,1}(\{2\}^{b+1},1,\{2\}^i)\\
&\equiv -2\sum_{j=0}^{b}\zeta_{\od}(\{2\}^j,3,\{2\}^{b-j},1,\{2\}^i)-2\sum_{j=0}^{i-1}\zeta_{\od}(\{2\}^{b+1},1,\{2\}^j,3,\{2\}^{i-1-j})\pmod{\calZ_{2b+2i+4}}.
\end{align*}
The second term here lies in $\calZ_{2b+2i+4}$ by Theorem \ref{thm:xu-zhao} (i). For the first term we have
\[
\sum_{j=0}^b(\{2\}^j,3,\{2\}^{b-j})=\sum_{k=0}^b(-1)^k(\{2\}^{b-k})*(2k+3),
\]
so Corollary \ref{cor:od_descent} gives
\[
\sum_{j=0}^{b}\zeta_{\od}(\{2\}^j,3,\{2\}^{b-j},1,\{2\}^i)\equiv (-1)^b\zeta_{\od}(2b+3,1,\{2\}^i)\pmod{\calZ_{2b+2i+4}}.
\]
Together these facts give
\[
\zeta^{\star}_{\od,\calK,1}(\{2\}^{a+1},1,\{2\}^{b+1})\equiv -2(-1)^b\sum_{i=0}^{a+1}(-1)^i\zeta_{\od}^{\star}(\{2\}^{a+1-i})\zeta_{\od}(2b+3,1,\{2\}^i)\pmod{\calZ_{2a+2b+6}}.
\]
The antipode relation gives
\[
\sum_{i=0}^{a+1}(-1)^i(\{2\}^{a+1-i})^\star*(2b+3,1,\{2\}^i)=\sum_{j=0}^{a+1}((\{2\}^{a+1-j})^{\star}*(2b+3),2j+1).
\]
Hence, by Theorem \ref{thm:murakami} and Corollary \ref{cor:od_descent},
\[
\zeta^{\star}_{\od,\calK,1}(\{2\}^{a+1},1,\{2\}^{b+1})\in\calZ_{2a+2b+6},
\]
as required.
\end{proof}

By Theorem \ref{thm:igarashi_two-one_formula},
\[
\zeta_{\calI}^{\star}(1,\{2\}^a,3,\{2\}^{b+1})=\zeta^{\sharp}_{\od}(\overline{2a+3},\overline{2b+3}),
\]
so Theorem \ref{thm:igarashi_descent} (ii) gives the following corollary.

\begin{Cor}
For positive integers $a,b$,
\[
\zeta_{\od}(\overline{2a+1},\overline{2b+1})\in\calZ_{2a+2b+2}.
\]
\end{Cor}
This is the ordinary alternating multiple $t$-value version of a result that Xu and Zhao \cite[Theorem 4.1]{xz4} proved for motivic alternating multiple $t$-values. Xu and Zhao \cite[Theorem 5.1]{xz4} also showed that, for odd integers $a$ at least $3$ and positive even integers $b$,
\[
\zeta_{\od}(\overline{a},\overline{b},3)\in\calZ_{a+b+3}.
\]
More generally, we propose the following conjecture.

\begin{Conj}
Let $a$ be an odd integer at least $3$, and let $b,c\geq 2$ be integers such that $b+c$~is~odd.~Then
\[
\zeta_{\od}(\overline{a},\overline{b},c)\in\calZ_{a+b+c}.
\]
\end{Conj}

\Needspace{13\baselineskip}
\section*{Acknowledgements}

The author is grateful to his advisor, Professor Hiroyuki Ochiai,
for his guidance and encouragement.

\section*{AI disclosure}

The author used ChatGPT to assist with mathematical discussions,
computational checks, and English editing. The author takes full responsibility for the content of this paper.

\clearpage
\appendix
\numberwithin{table}{section}
\renewcommand{\thetable}{\Alph{section}.\arabic{table}}

\section{Tables of dimension estimates}
\label{app:dimension-tables}

The following tables give dimension estimates for the spaces studied in the text.
For the methods used to compute the estimates and their relation to the conjectures,
see the corresponding sections.

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\xi(\bk|x)$}
\label{tab:xi-x-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 9 & 11 & 12 & 13 & 13 & 15 & 15 & 17 & 17 & 19 & 19 & 21 & 20\\
3 & 0 & 0 & 0 & 1 & 4 & 7 & 12 & 16 & 24 & 30 & 40 & 47 & 59 & 68 & 83 & 93 & 110 & 122 & 141 & 154 & 176 & 191 & 215\\
4 & 0 & 0 & 0 & 0 & 0 & 1 & 5 & 14 & 25 & 44 & 66 & 102 & 138 & 191 & 245 & 324 & 399 & 504 & 604 & 742 & 870 & 1043 & 1203\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 6 & 20 & 47 & 90 & 161 & 260 & 409 & 593 & 854 & 1166 & 1592 & 2077 & 2718 & 3431 & 4354\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 7 & 27 & 74 & 166 & 326 & 593 & 998 & 1609 & 2452 & 3650 & 5220 & 7355 & 10033\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 8 & 35 & 109 & 275 & 603 & 1195 & 2202 & 3806 & 6285 & 9919 & 15196\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 9 & 44 & 153 & 428 & 1031 & 2228 & 4429 & 8246 & 14525\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 10 & 54 & 207 & 635 & 1666 & 3894 & 8325\\
10 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 11 & 65 & 272 & 907 & 2573\\
11 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 12 & 77 & 349\\
12 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 13\\
\hline
Total & 1 & 2 & 3 & 5 & 9 & 14 & 24 & 39 & 64 & 105 & 170 & 279 & 453 & 735 & 1195 & 1939 & 3143 & 5097 & 8258 & 13378 & 21668 & 35086 & 56807\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda(\bk|x)$}
\label{tab:lambda-x-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22\\
3 & 0 & 0 & 0 & 1 & 4 & 7 & 12 & 17 & 24 & 31 & 39 & 49 & 59 & 71 & 83 & 97 & 110 & 127 & 142 & 161 & 178 & 199 & 217\\
4 & 0 & 0 & 0 & 0 & 0 & 1 & 5 & 13 & 25 & 44 & 68 & 101 & 142 & 192 & 252 & 325 & 412 & 509 & 624 & 750 & 899 & 1058 & 1245\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 6 & 19 & 45 & 90 & 160 & 261 & 408 & 603 & 859 & 1188 & 1606 & 2123 & 2752 & 3515 & 4418\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 7 & 26 & 71 & 162 & 323 & 587 & 996 & 1607 & 2470 & 3669 & 5283 & 7422 & 10190\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 8 & 34 & 105 & 267 & 591 & 1179 & 2179 & 3788 & 6270 & 9945 & 15250\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 9 & 43 & 148 & 415 & 1006 & 2186 & 4366 & 8159 & 14432\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 10 & 53 & 201 & 616 & 1622 & 3808 & 8175\\
10 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 11 & 64 & 265 & 881 & 2503\\
11 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 12 & 76 & 341\\
12 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 13\\
\hline
Total & 1 & 2 & 3 & 5 & 9 & 14 & 24 & 39 & 64 & 105 & 170 & 279 & 453 & 735 & 1195 & 1939 & 3143 & 5097 & 8258 & 13378 & 21668 & 35086 & 56807\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\xi_{\calRS}(\bk|x)$}
\label{tab:xi-rs-x-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 2 & 3 & 3 & 5 & 5 & 7 & 7 & 9 & 8 & 11 & 10 & 13 & 12 & 15 & 13 & 17 & 15 & 19 & 17\\
3 & 0 & 0 & 0 & 1 & 4 & 6 & 10 & 13 & 19 & 23 & 33 & 36 & 49 & 52 & 68 & 71 & 92 & 93 & 118 & 118 & 147\\
4 & 0 & 0 & 0 & 0 & 1 & 2 & 7 & 14 & 25 & 39 & 57 & 82 & 108 & 149 & 186 & 244 & 294 & 377 & 438 & 550 & 626\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 4 & 11 & 28 & 54 & 97 & 157 & 242 & 354 & 500 & 687 & 915 & 1212 & 1549 & 1991\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 5 & 17 & 45 & 104 & 203 & 370 & 618 & 989 & 1499 & 2203 & 3130 & 4340\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 6 & 23 & 69 & 173 & 383 & 756 & 1393 & 2393 & 3933 & 6164\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 7 & 30 & 99 & 273 & 656 & 1421 & 2818 & 5243\\
9 & 0 &0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 8 & 38 & 137 & 410 & 1067 & 2488\\
10 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 9 & 47 & 184 & 594\\
11 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 10 & 57\\
12 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1\\
\hline
Total & 1 & 2 & 3 & 5 & 9 & 14 & 24 & 39 & 64 & 105 & 171 & 278 & 453 & 736 & 1195 & 1939 & 3144 & 5097 & 8259 & 13379 & 21669\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda_{\calRS}(\bk|x)$}
\label{tab:lambda-rs-x-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24\\
\hline
1 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1\\
2 & 0 & 0 & 2 & 1 & 3 & 1 & 4 & 1 & 5 & 1 & 5 & 1 & 6 & 1 & 7 & 1 & 7 & 1 & 8 & 1 & 9 & 1 & 9 & 1\\
3 & 0 & 0 & 0 & 0 & 2 & 4 & 5 & 9 & 8 & 15 & 12 & 20 & 15 & 27 & 18 & 34 & 22 & 41 & 25 & 49 & 28 & 58 & 32 & 66\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 6 & 12 & 19 & 31 & 40 & 59 & 67 & 96 & 101 & 142 & 143 & 199 & 191 & 265 & 246 & 343 & 309\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 8 & 20 & 40 & 69 & 114 & 165 & 244 & 320 & 446 & 548 & 737 & 866 & 1133 & 1284 & 1651\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 10 & 30 & 70 & 140 & 252 & 423 & 657 & 995 & 1411 & 2001 & 2670 & 3621 & 4620\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 12 & 42 & 112 & 252 & 505 & 926 & 1590 & 2573 & 4009 & 5968 & 8704\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 14 & 56 & 168 & 420 & 925 & 1852 & 3440 & 6021 & 10016\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 16 & 72 & 240 & 660 & 1585 & 3437 & 6878\\
10 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 18 & 90 & 330 & 990 & 2575\\
11 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 20 & 110 & 440\\
12 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 22\\
\hline
Total & 1 & 1 & 2 & 2 & 5 & 6 & 11 & 17 & 27 & 44 & 70 & 112 & 181 & 292 & 470 & 759 & 1224 & 1978 & 3195 & 5163 & 8346 & 13493 & 21817 & 35283\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\chi_{\calRS}(\bk|x)$}
\label{tab:chi-rs-x-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21\\
\hline
1 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0\\
2 & 0 & 1 & 2 & 1 & 3 & 1 & 4 & 1 & 5 & 1 & 5 & 1 & 6 & 1 & 7 & 1 & 7 & 1 & 8 & 1 & 9\\
3 & 0 & 0 & 1 & 2 & 3 & 6 & 6 & 11 & 9 & 17 & 13 & 22 & 16 & 29 & 19 & 36 & 23 & 43 & 26 & 51 & 29\\
4 & 0 & 0 & 0 & 1 & 2 & 3 & 8 & 12 & 22 & 28 & 45 & 52 & 76 & 82 & 117 & 119 & 167 & 164 & 227 & 215 & 297\\
5 & 0 & 0 & 0 & 0 & 1 & 2 & 3 & 8 & 14 & 30 & 48 & 84 & 121 & 186 & 246 & 352 & 437 & 597 & 709 & 938 & 1076\\
6 & 0 & 0 & 0 & 0 & 0 & 1 & 2 & 3 & 8 & 14 & 32 & 58 & 114 & 191 & 325 & 498 & 770 & 1093 & 1578 & 2117 & 2910\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 2 & 3 & 8 & 14 & 32 & 60 & 126 & 233 & 437 & 750 & 1274 & 2019 & 3162 & 4689\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda^\diamondsuit$ on admissible indices}
\label{tab:lambda-diamond-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17\\
3 & 0 & 0 & 1 & 1 & 2 & 4 & 7 & 11 & 16 & 22 & 29 & 37 & 46 & 56 & 67 & 79 & 92 & 106 & 121\\
4 & 0 & 0 & 0 & 1 & 2 & 4 & 6 & 11 & 18 & 30 & 46 & 69 & 98 & 136 & 182 & 239 & 306 & 386 & 478\\
5 & 0 & 0 & 0 & 0 & 1 & 3 & 6 & 12 & 20 & 33 & 54 & 87 & 136 & 209 & 311 & 451 & 638 & 882 & 1193\\
6 & 0 & 0 & 0 & 0 & 0 & 1 & 4 & 9 & 19 & 36 & 63 & 105 & 170 & 271 & 423 & 652 & 985 & 1463 & 2130\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 5 & 13 & 29 & 59 & 110 & 196 & 330 & 542 & 865 & 1358 & 2094 & 3187\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\xi^\diamondsuit$}
\label{tab:xi-diamond-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19\\
3 & 0 & 0 & 0 & 1 & 4 & 7 & 12 & 17 & 24 & 31 & 40 & 49 & 60 & 71 & 84 & 97 & 112 & 127 & 144 & 161\\
4 & 0 & 0 & 0 & 0 & 1 & 3 & 9 & 18 & 32 & 52 & 79 & 113 & 157 & 210 & 274 & 350 & 439 & 541 & 659 & 792\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 7 & 20 & 44 & 84 & 146 & 239 & 367 & 544 & 776 & 1077 & 1456 & 1931 & 2509\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 5 & 18 & 49 & 110 & 220 & 403 & 691 & 1124 & 1752 & 2633 & 3840 & 5454\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 3 & 13 & 44 & 120 & 277 & 573 & 1093 & 1954 & 3315 & 5393 & 8455\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 8 & 34 & 111 & 300 & 706 & 1499 & 2948 & 5449 & 9576\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & 22 & 88 & 280 & 756 & 1805 & 3924 & 7920\\
10 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 12 & 60 & 228 & 711 & 1921 & 4639\\
11 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 5 & 35 & 162 & 589 & 1812\\
12 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 17 & 100 & 434\\
13 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 6 & 53\\
14 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1\\
\hline
Total & 1 & 2 & 3 & 5 & 10 & 16 & 30 & 51 & 90 & 158 & 277 & 482 & 847 & 1476 & 2581 & 4507 & 7870 & 13733 & 23975 & 41826\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Depth-graded dimensions for $\zeta$ predicted by the Broadhurst--Kreimer conjecture}
\label{tab:zeta-bk-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 0 & 0 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 3 & 5 & 5 & 6 & 5 & 7 & 6 & 8 & 7 & 9 & 8 & 10 & 8 & 11 & 10 & 12 & 10 & 13 & 11\\
3 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 3 & 3 & 6 & 6 & 9 & 8 & 14 & 13 & 19 & 17 & 25 & 22 & 32 & 28 & 40 & 35 & 48 & 41 & 58 & 50 & 68\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 2 & 4 & 4 & 10 & 11 & 18 & 18 & 31 & 30 & 48 & 45 & 70 & 66 & 98 & 88 & 133 & 121 & 174 & 155\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 3 & 6 & 7 & 17 & 19 & 35 & 37 & 65 & 66 & 110 & 108 & 176 & 171 & 264 & 249 & 385\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 3 & 4 & 10 & 12 & 29 & 33 & 66 & 70 & 132 & 139 & 240 & 241 & 411 & 408\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & 5 & 16 & 19 & 49 & 56 & 119 & 128 & 258 & 274 & 499\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 5 & 7 & 24 & 28 & 80 & 93 & 208 & 228\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 7 & 10 & 35 & 42 & 128\\
10 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 10 & 14\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\xi$}
\label{tab:xi-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 0 & 0 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 3 & 5 & 5 & 6 & 5 & 7 & 6 & 8 & 7 & 9 & 8 & 10 & 8 & 11 & 10 & 12 & 10 & 13 & 11\\
3 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 3 & 3 & 7 & 6 & 10 & 9 & 16 & 14 & 22 & 19 & 29 & 25 & 37 & 32 & 47 & 40 & 56 & 48 & 68 & 58 & 80\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 4 & 4 & 11 & 10 & 21 & 19 & 37 & 33 & 59 & 52 & 88 & 77 & --- & --- & --- & --- & --- & ---\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 5 & 5 & 16 & 15 & 37 & 34 & 74 & 67 & 133 & --- & --- & --- & --- & --- & ---\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 6 & 6 & 22 & 21 & 59 & 55 & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 7 & 7 & 29 & --- & --- & --- & --- & --- & ---\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & --- & --- & --- & --- & --- & ---\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda,\chi$}
\label{tab:lambda-chi-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 0 & 0 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 4 & 5 & 5 & 6 & 6 & 7 & 7 & 8 & 8 & 9 & 9 & 10 & 10 & 11 & 11 & 12 & 12 & 13 & 13\\
3 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 3 & 3 & 6 & 6 & 10 & 10 & 15 & 15 & 21 & 21 & 28 & 28 & 36 & 36 & 45 & 45 & 55 & 55 & 66 & 66 & 78\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 4 & 4 & 10 & 10 & 20 & 20 & 35 & 35 & 56 & 56 & 84 & 84 & --- & --- & --- & --- & --- & ---\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 5 & 5 & 15 & 15 & 35 & 35 & 70 & 70 & 126 & --- & --- & --- & --- & --- & ---\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 6 & 6 & 21 & 21 & 56 & 56 & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 7 & 7 & 28 & --- & --- & --- & --- & --- & ---\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & --- & --- & --- & --- & --- & ---\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\Re\,\zeta_{\calRS}$}
\label{tab:re-zeta-rs-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30\\
\hline
1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1\\
2 & 0 & 1 & 0 & 1 & 0 & 2 & 0 & 3 & 0 & 3 & 0 & 4 & 0 & 5 & 0 & 5 & 0 & 6 & 0 & 7 & 0 & 7 & 0 & 8 & 0 & 9 & 0 & 9 & 0\\
3 & 0 & 0 & 0 & 1 & 1 & 1 & 2 & 1 & 4 & 2 & 6 & 2 & 9 & 2 & 12 & 3 & 16 & 3 & 20 & 3 & 25 & 4 & 30 & 4 & 36 & 4 & 42 & 5 & 49\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 2 & 3 & 3 & 7 & 5 & 12 & 7 & 21 & 9 & 31 & 12 & 45 & 15 & 63 & 18 & --- & --- & --- & --- & --- & ---\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 2 & 3 & 5 & 6 & 13 & 10 & 25 & 17 & 46 & 25 & 75 & 35 & 118 & --- & --- & --- & --- & --- & ---\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 3 & 4 & 8 & 10 & 23 & 19 & 49 & 35 & 95 & 58 & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 4 & 6 & 13 & 17 & 39 & 37 & 90 & --- & --- & --- & --- & --- & ---\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 3 & 5 & 10 & 20 & 29 & --- & --- & --- & --- & --- & ---\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & 7 & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\xi_{\calRS}$}
\label{tab:xi-rs-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30\\
\hline
1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1\\
2 & 0 & 1 & 0 & 2 & 0 & 3 & 0 & 4 & 0 & 5 & 0 & 6 & 0 & 7 & 0 & 8 & 0 & 9 & 0 & 10 & 0 & 11 & 0 & 12 & 0 & 13 & 0 & 14 & 0\\
3 & 0 & 0 & 0 & 0 & 1 & 0 & 3 & 0 & 6 & 0 & 10 & 0 & 15 & 0 & 21 & 0 & 28 & 0 & 36 & 0 & 45 & 0 & 55 & 0 & 66 & 0 & 78 & 0 & 91\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 4 & 0 & 10 & 0 & 20 & 0 & 35 & 0 & 56 & 0 & 84 & 0 & 120 & 0 & --- & --- & --- & --- & --- & ---\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 5 & 0 & 15 & 0 & 35 & 0 & 70 & 0 & 126 & 0 & 210 & --- & --- & --- & --- & --- & ---\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 6 & 0 & 21 & 0 & 56 & 0 & 126 & 0 & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 7 & 0 & 28 & 0 & 84 & --- & --- & --- & --- & --- & ---\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 8 & 0 & --- & --- & --- & --- & --- & ---\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda_{\calRS},\chi_{\calRS}$}
\label{tab:lambda-rs-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30\\
\hline
1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1\\
2 & 0 & 1 & 0 & 2 & 0 & 3 & 0 & 4 & 0 & 4 & 0 & 5 & 0 & 6 & 0 & 6 & 0 & 7 & 0 & 8 & 0 & 8 & 0 & 9 & 0 & 10 & 0 & 10 & 0\\
3 & 0 & 0 & 0 & 0 & 1 & 0 & 3 & 0 & 6 & 1 & 10 & 1 & 14 & 1 & 19 & 2 & 25 & 2 & 31 & 2 & 38 & 3 & 44 & 3 & 52 & 3 & 60 & 4 & 68\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 4 & 0 & 10 & 1 & 20 & 2 & 34 & 3 & 53 & 5 & 78 & 7 & 109 & 11 & 147 & 14 & 191 & 18 & 243 & 23\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 5 & 0 & 15 & 1 & 35 & 3 & 69 & 6 & 122 & 11 & 200 & 18 & 309 & --- & --- & --- & ---\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 6 & 0 & 21 & 1 & 56 & 4 & 125 & 10 & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 7 & 0 & 28 & 1 & 84 & --- & --- & --- & --- & --- & ---\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 8 & 0 & --- & --- & --- & --- & --- & ---\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda^+$}
\label{tab:lambda-chi-plus-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 \\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\
2 & 0 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 4 & 5 & 5 & 5 & 6 & 7 & 7 & 7 & 8 & 8 & 9 & 9 & 10 & 10 & 11 & 10 & 12 & 12 & 13 & 12 & 14\\
3 & 0 & 0 & 1 & 1 & 3 & 3 & 6 & 6 & 10 & 10 & 15 & 16 & 20 & 21 & 27 & 29 & 34 & 37 & 42 & 46 & 50 & 56 & 60 & 67 & 69 & 78 & 80 & 91 & 91\\
4 & 0 & 0 & 0 & 1 & 1 & 4 & 4 & 10 & 10 & 20 & 20 & 35 & 36 & 55 & 57 & 82 & 86 & 116 & 123 & 158 & 170 & 208 & 226 & 269 & 294 & 338 & --- & --- & --- \\
5 & 0 & 0 & 0 & 0 & 1 & 1 & 5 & 5 & 15 & 15 & 35 & 35 & 70 & 71 & 125 & 128 & 207 & 214 & 323 & 337 & 481 & 507 & 689 & 733 & 958 & 1027 & --- & --- & --- \\
6 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 6 & 6 & 21 & 21 & 56 & 56 & 126 & 127 & 251 & 255 & 458 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- \\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 7 & 7 & 28 & 28 & 84 & 84 & 210 & 211 & 461 & 466 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- \\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\chi^+$}
\label{tab:lambda-chi-plus-depth-dimensions-chi}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 4 & 5 & 5 & 5 & 6 & 7 & 7 & 7 & 8 & 8 & 9 & 9 & 10 & 10 & 11 & 10 & 12 & 12 & 13 & 12 & 14\\
3 & 0 & 0 & 1 & 1 & 3 & 3 & 6 & 6 & 10 & 10 & 15 & 16 & 20 & 21 & 27 & 29 & 34 & 37 & 42 & 46 & 50 & 56 & 60 & 67 & 69 & 78 & 80 & 91 & 91\\
4 & 0 & 0 & 0 & 1 & 1 & 4 & 4 & 10 & 10 & 20 & 20 & 35 & 36 & 55 & 57 & 82 & 86 & 116 & 123 & 158 & 170 & 208 & --- & --- & --- & --- & --- & --- & ---\\
5 & 0 & 0 & 0 & 0 & 1 & 1 & 5 & 5 & 15 & 15 & 35 & 35 & 70 & 71 & 125 & 128 & 207 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
6 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 6 & 6 & 21 & 21 & 56 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 7 & 7 & 28 & 28 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda_{\alt}$}
\label{tab:lambda-alt-general-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 4 & 5 & 5 & 6 & 6 & 7 & 7 & 8 & 8 & 9 & 9 & 10 & 10 & 11 & 11 & 12 & 12 & 13 & 13 & 14\\
3 & 0 & 0 & 1 & 2 & 1 & 3 & 2 & 5 & 4 & 8 & 7 & 12 & 11 & 17 & 16 & 23 & 22 & 30 & 29 & 38 & 37 & 47 & 46 & 57 & 56 & 68 & 67 & 80 & 79 \\
4 & 0 & 0 & 0 & 1 & 3 & 2 & 6 & 4 & 10 & 7 & 16 & 12 & 25 & 20 & 38 & 32 & 56 & 49 & 80 & 72 & 111 & 102 & --- & --- & --- & --- & --- & --- & ---\\
5 & 0 & 0 & 0 & 0 & 1 & 4 & 3 & 9 & 8 & 18 & 16 & 32 & 28 & 53 & 46 & 84 & 73 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
6 & 0 & 0 & 0 & 0 & 0 & 1 & 5 & 5 & 12 & 14 & 26 & 31 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 6 & 8 & 16 & 25 & 37 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\chi_{\alt}$}
\label{tab:chi-alt-general-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\
2 & 0 & 1 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 4 & 5 & 5 & 6 & 6 & 7 & 7 & 8 & 8 & 9 & 9 & 10 & 10 & 11 & 11 & 12 & 12 & 13 & 13 & 14\\
3 & 0 & 0 & 1 & 2 & 1 & 3 & 2 & 5 & 4 & 8 & 7 & 12 & 11 & 17 & 16 & 23 & 22 & 30 & 29 & 38 & 37 & 47 & 46 & 57 & 56 & 68 & 67 & 80 & 79 \\
4 & 0 & 0 & 0 & 1 & 3 & 2 & 6 & 4 & 10 & 7 & 16 & 12 & 25 & 20 & 38 & 32 & 56 & 49 & 80 & 72 & 111 & 102 & --- & --- & --- & --- & --- & --- & ---\\
5 & 0 & 0 & 0 & 0 & 1 & 4 & 3 & 9 & 8 & 18 & 16 & 32 & 28 & 53 & 46 & 84 & 73 & 129 & 113 & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
6 & 0 & 0 & 0 & 0 & 0 & 1 & 5 & 5 & 12 & 14 & 26 & 31 & 52 & 60 & 96 & 106 & 166 & 176 & 273 & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 6 & 8 & 16 & 25 & 37 & 58 & 78 & 118 & 154 & 221 & 287 & 389 & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda_{\od,\calRS}$}
\label{tab:lambda-od-rs-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29\\
\hline
1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0\\
2 & 0 & 1 & 0 & 2 & 0 & 3 & 0 & 4 & 0 & 5 & 0 & 6 & 0 & 7 & 0 & 8 & 0 & 9 & 0 & 10 & 0 & 11 & 0 & 12 & 0 & 13 & 0 & 14\\
3 & 0 & 0 & 1 & 1 & 2 & 1 & 4 & 1 & 7 & 1 & 11 & 1 & 16 & 1 & 22 & 1 & 29 & 1 & 37 & 1 & 46 & 1 & 56 & 1 & 67 & 1 & 79 & 1\\
4 & 0 & 0 & 0 & 1 & 2 & 2 & 4 & 4 & 6 & 8 & 8 & 15 & 10 & 26 & 12 & 42 & 14 & 64 & 16 & 93 & 18 & --- & --- & --- & --- & --- & --- & ---\\
5 & 0 & 0 & 0 & 0 & 1 & 2 & 2 & 7 & 4 & 14 & 8 & 25 & 16 & 38 & 31 & 55 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
6 & 0 & 0 & 0 & 0 & 0 & 1 & 3 & 3 & 9 & 6 & 22 & 11 & 46 & 20 & 85 & 37 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 3 & 5 & 11 & 13 & 27 & 26 & 64 & 46 & 132 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\chi_{\od,\calRS}$}
\label{tab:chi-od-rs-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29\\
\hline
1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0\\
2 & 0 & 0 & 0 & 1 & 0 & 2 & 0 & 3 & 0 & 4 & 0 & 5 & 0 & 6 & 0 & 7 & 0 & 8 & 0 & 9 & 0 & 10 & 0 & 11 & 0 & 12 & 0 & 13\\
3 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 3 & 0 & 6 & 0 & 10 & 0 & 15 & 0 & 21 & 0 & 28 & 0 & 36 & 0 & 45 & 0 & 55 & 0 & 66 & 0\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 4 & 0 & 10 & 0 & 20 & 0 & 35 & 0 & 56 & 0 & --- & --- & --- & --- & --- & --- & ---\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 5 & 0 & 15 & 0 & 35 & 0 & 70 & --- & --- & --- & --- & --- & --- & --- \\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 6 & 0 & 21 & 0 & --- & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 7 & --- & --- & --- & --- & --- & --- & ---\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & --- & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\zeta_{\od},\zeta_{\ev,\calK}$}
\label{tab:zeta-od-regularized-graded}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 4 & 5 & 5 & 6 & 6 & 7 & 7 & 8 & 8 & 9 & 9 & 10 & 10 & 11 & 11 & 12 & 12 & 13 & 13 & 14 & 14\\
3 & 0 & 0 & 1 & 1 & 3 & 3 & 6 & 6 & 10 & 10 & 15 & 15 & 21 & 21 & 28 & 28 & 36 & 36 & 45 & 45 & 55 & 55 & 66 & 66 & 78 & 78 & 91 & 91 & 105\\
4 & 0 & 0 & 0 & 1 & 1 & 4 & 4 & 10 & 10 & 20 & 20 & 35 & 35 & 56 & 56 & 84 & 84 & 120 & 120 & 165 & 165 & 220 & --- & --- & --- & --- & --- & --- & ---\\
5 & 0 & 0 & 0 & 0 & 1 & 1 & 5 & 5 & 15 & 15 & 35 & 35 & 70 & 70 & 126 & 126 & 210 & 210 & 330 & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
6 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 6 & 6 & 21 & 21 & 56 & 56 & 126 & 126 & 252 & 252 & 462 & 462 & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 7 & 7 & 28 & 28 & 84 & 84 & 210 & 210 & 462 & 462 & 924 & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda_{\od}^{+}$}
\label{tab:zeta-od-regularized-graded-lambda-od}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 4 & 5 & 5 & 6 & 6 & 7 & 7 & 8 & 8 & 9 & 9 & 10 & 10 & 11 & 11 & 12 & 12 & 13 & 13 & 14 & 14\\
3 & 0 & 0 & 1 & 1 & 3 & 3 & 6 & 6 & 10 & 10 & 15 & 15 & 21 & 21 & 28 & 28 & 36 & 36 & 45 & 45 & 55 & 55 & 66 & 66 & 78 & 78 & 91 & 91 & 105\\
4 & 0 & 0 & 0 & 1 & 1 & 4 & 4 & 10 & 10 & 20 & 20 & 35 & 35 & 56 & 56 & 84 & 84 & 120 & 120 & 165 & 165 & 220 & --- & --- & --- & --- & --- & --- & ---\\
5 & 0 & 0 & 0 & 0 & 1 & 1 & 5 & 5 & 15 & 15 & 35 & 35 & 70 & 70 & 126 & 126 & 210 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
6 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 6 & 6 & 21 & 21 & 56 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 7 & 7 & 28 & 28 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\chi_{\od}^{+}$ and for $\zeta_{\od}$ restricted to admissible indices}
\label{tab:multiple-t-depth-dimensions}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 4 & 5 & 5 & 6 & 6 & 7 & 7 & 8 & 8 & 9 & 9 & 10 & 10 & 11 & 11 & 12 & 12 & 13 & 13 & 14\\
3 & 0 & 0 & 1 & 1 & 3 & 3 & 6 & 6 & 10 & 10 & 15 & 15 & 21 & 21 & 28 & 28 & 36 & 36 & 45 & 45 & 55 & 55 & 66 & 66 & 78 & 78 & 91 & 91\\
4 & 0 & 0 & 0 & 1 & 1 & 4 & 4 & 10 & 10 & 20 & 20 & 35 & 35 & 56 & 56 & 84 & 84 & 120 & 120 & 165 & 165 & --- & --- & --- & --- & --- & --- & ---\\
5 & 0 & 0 & 0 & 0 & 1 & 1 & 5 & 5 & 15 & 15 & 35 & 35 & 70 & 70 & 126 & 126 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
6 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 6 & 6 & 21 & 21 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 7 & 7 & 28 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 8 & 8 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 9 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
10 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
11 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & --- & ---\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\zeta_{\mathcal I}$}
\label{tab:zeta-I-graded-to12}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16\\
3 & 0 & 0 & 0 & 0 & 1 & 4 & 7 & 12 & 17 & 24 & 31 & 40 & 49 & 60 & 71 & 84 & 97 & 112\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 3 & 11 & 24 & 49 & 81 & 125 & 181 & 243 & 316 & 401 & 500\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 14 & 50 & 122 & 272 & 520 & 860 & 1280\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 7 & 38 & 193 & 602\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4\\
\hline
Total & 1 & 1 & 2 & 3 & 5 & 9 & 14 & 22 & 36 & 57 & 92 & 146 & 236 & 377 & 607 & 973 & 1567 & 2515\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\zeta_{\calJ}$}
\label{tab:zeta-J-graded-to18}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16\\
3 & 0 & 0 & 0 & 1 & 3 & 7 & 13 & 19 & 26 & 34 & 43 & 53 & 64 & 76 & 89 & 103 & 118\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 7 & 20 & 43 & 78 & 127 & 189 & 267 & 351 & 442 & 547\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 12 & 41 & 108 & 231 & 444 & 769 & 1224\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 3 & 22 & 88 & 262 & 639\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0& 0 & 5 & 39\\
\hline
Total & 1 & 2 & 3 & 5 & 8 & 13 & 21 & 34 & 55 & 89 & 144 & 233 & 377 & 610 & 987 & 1597 & 2584\\
\hline
\end{tabular}%
}
\end{table}

\section*{Index of notation}
\addcontentsline{toc}{section}{Index of notation}

The rightmost column links to the section where each symbol is defined or explained.
Related symbols are grouped by family.
Throughout this index, $f\in\{\xi,\lambda,\chi\}$ unless otherwise specified.
Each map is considered on the domain specified in the text.

\begingroup
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}

\newcommand{\NotationRef}[1]{\hyperref[#1]{\ref*{#1}}}

\newcommand{\NotationEntry}[3]{%
  $#1$ & #2 & #3\\
}
\newcommand{\NotationGroup}[1]{%
  \multicolumn{3}{@{}l}{\textbf{#1}}\\*[3pt]
}

\begin{longtable}{
  @{}
  p{0.40\textwidth}
  >{\raggedright\arraybackslash}p{0.43\textwidth}
  >{\raggedright\arraybackslash}p{0.11\textwidth}
  @{}
}

\hline
\textbf{Symbol} & \textbf{Description} & \textbf{Section}\\
\hline
\endfirsthead

\multicolumn{3}{r}{Index of notation (continued)}\\
\hline
\textbf{Symbol} & \textbf{Description} & \textbf{Section}\\
\hline
\endhead

\hline
\multicolumn{3}{r}{Continued on the next page}\\
\endfoot

\hline
\endlastfoot

\NotationGroup{Indices and operations on indices}

\NotationEntry{\bk,\ \varnothing}
  {An index and the empty index}
  {\NotationRef{sec:introduction}}

\NotationEntry{\wt(\bk),\ \dep(\bk)}
  {Weight and depth of an index}
  {\NotationRef{subsec:kxy}, \NotationRef{subsec:t-ohno-zagier}}

\NotationEntry{\{\bk\}^{n}}
  {The concatenation of $n$ copies of $\bk$}
  {\NotationRef{subsec:xi_one_variable}}

\NotationEntry{\overleftarrow{\bk}}
  {Index with the entries in reverse order}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\bl\preceq\bk}
  {$\bl$ is a coarsening of $\bk$}
  {\NotationRef{subsec:xi_one_variable}}

\NotationEntry{\bk^\star,\ \bk^{-\star}}
  {$S(\bk)$ and $S^{-1}(\bk)$}
  {\NotationRef{subsec:kxy}--\NotationRef{subsec:duality}}

\NotationEntry{\bk^\vee}
  {Hoffman dual of an index}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\bk^\dagger}
  {Dual of an admissible index}
  {\NotationRef{subsec:duality}}

\NotationEntry{\bk_{\up},\ \bk_{\to}}
  {Incrementing the last entry and appending $1$, respectively}
  {\NotationRef{subsec:kxy}}

\NotationEntry{{}_{\down}\bk,\ \bk_{\down}}
  {Decreasing the first or last entry by $1$}
  {\NotationRef{subsec:sym_kawashima}}

\NotationEntry{{}_{\up}\bk}
  {Increasing the first entry by $1$}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\bk_{\up^j}}
  {Increasing the last entry by $j$}
  {\NotationRef{subsec:dia_relations}}

\NotationEntry{I_+,\ I(k)}
  {All nonempty indices, and all indices of weight $k$}
  {\NotationRef{subsec:t-ohno-zagier}}

\NotationEntry{I(k,r),\ I(k,r,s)}
  {Indices of weight $k$ and depth $r$, with height $s$ specified in the second notation}
  {\NotationRef{subsec:t-ohno-zagier}}

\NotationEntry{I_0(k,r),\ I_0(k,r,s)}
  {Admissible indices of weight $k$ and depth $r$, with height $s$ specified in the second notation}
  {\NotationRef{subsec:derivation}}

\NotationEntry{I_0(k)}
  {Admissible indices of weight $k$}
  {\NotationRef{subsec:algebra}}

\NotationEntry{I_1(k,r,s)}
  {Elements of $I(k,r,s)$ with first entry at least $2$}
  {\NotationRef{subsec:t-ohno-zagier}}

\NotationEntry{I_i(k,r)}
  {Elements of $I(k,r)$ whose entry in position $i$ is at least $2$}
  {\NotationRef{subsec:sym_sum}}

\NotationEntry{I_0(k,*,s)}
  {Admissible indices of weight $k$ and height $s$}
  {\NotationRef{subsec:special_relations}}

\NotationEntry{I_1(k)}
  {Indices of weight $k$ with first entry at least $2$}
  {\NotationRef{subsec:special_algebra}}

\NotationEntry{[n]}
  {The set $\{1,\dots,n\}$}
  {\NotationRef{subsec:dia_drop1}}

\NotationGroup{Words, algebras, and products}

\NotationEntry{\mathfrak{X},\ z_{k,x}}
  {Free noncommutative algebra and generators for mixed multiple harmonic sums}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\mathfrak{X}_k}
  {Degree-$k$ part of $\mathfrak{X}$}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{z_k}
  {The generator $z_{k,0}$}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{z_{k,x,y}^{+},\ z_{k,x,y}^{-}}
  {Linear combinations of letters defining the two-variable functions $\xi^\pm$}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{z_{k,x,y}^{\calK}}
  {Letters defining the two-variable Kawashima-type function}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\mathfrak{H}=\QQ\langle X,Y\rangle}
  {Hoffman algebra}
  {\NotationRef{subsec:kxy}}

\NotationEntry{1_{\mathfrak{H}},\ 1_{\mathfrak{X}}}
  {Unit of each free noncommutative algebra}
  {\NotationRef{subsec:algebraic}, \NotationRef{subsec:kxy}}

\NotationEntry{\mathfrak{F},\ \mathfrak{F}_+}
  {Spaces spanned by indices of maximal height, with and without the empty index, respectively}
  {\NotationRef{subsec:kxy}, \NotationRef{subsec:sym_kawashima}}
  
\NotationEntry{\calI_0,\ \calT_0}{Harmonic algebra on admissible indices and its symmetric algebra, respectively}{\NotationRef{subsec:algebra}}

\NotationEntry{A_n(\bk)}{Index combination used in the conjecture on relations for the two-variable function $\xi$}{\NotationRef{subsec:algebra}}

\NotationEntry{\frakR}{Differential ideal in $\calT_0$ generated by the specified relations}{\NotationRef{subsec:algebra}}

\NotationEntry{\circ}
  {Operation merging the final letters}
  {\NotationRef{subsec:algebraic}, \NotationRef{subsec:alternating_mzv}}

\NotationEntry{*}
  {Harmonic product (quasi-shuffle product)}
  {\NotationRef{subsec:algebraic}, \NotationRef{subsec:alternating_mzv}}

\NotationEntry{\star}
  {Star harmonic product}
  {\NotationRef{subsec:kxy}}

\NotationEntry{*_t}
  {$t$-harmonic product}
  {\NotationRef{subsec:alternating_mzv}}

\NotationEntry{\sh}
  {Shuffle product}
  {\NotationRef{subsec:beta_regularization}}

\NotationEntry{\widetilde{\sh}}
  {Block shuffle product}
  {\NotationRef{subsec:block_shuffle}, \NotationRef{subsec:alternating_mzv}}

\NotationEntry{\overline{\sh}}
  {Shuffle-type product of indices}
  {\NotationRef{subsec:special_values}}

\NotationEntry{\circledast}
  {Harmonic-product-type operation merging the last entries}
  {\NotationRef{subsec:kxy}}

\NotationEntry{S,\ S_x,\ S_{x_1,\dots,x_r}}
  {Map describing the merger of adjacent letters}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{S^t}
  {Interpolation map}
  {\NotationRef{subsec:t-ohno-zagier}, \NotationRef{subsec:alternating_mzv}}

\NotationEntry{S_\eta^t}
  {Interpolation map for the specified letters}
  {\NotationRef{subsec:alternating_mzv}}

\NotationEntry{S^\sharp}
  {Map defined by $S^{\frac 12}\circ 2^{\dep}$}
  {\NotationRef{subsec:two-one}}

\NotationEntry{2^{\dep},\ 2^{\wt},\ (-1)^{\wt-\dep}}
  {Linear maps that scale by factors depending on depth or weight}
  {\NotationRef{subsec:alternating_mzv}--\NotationRef{subsec:two-one}, \NotationRef{subsec:rho_duality}}

\NotationEntry{\phi}
  {Isomorphism determined by $\phi(X)=X+Y$ and $\phi(Y)=-Y$}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\tau}
  {Anti-automorphism interchanging $X$ and $Y$}
  {\NotationRef{subsec:bailey}, \NotationRef{subsec:reg_duality}}

\NotationEntry{\sigma}
  {Isomorphism determined by $\sigma(X)=X$ and $\sigma(Y)=Y+X$}
  {\NotationRef{subsec:cyclic}}

\NotationEntry{\partial_n}
  {Derivation on the Hoffman algebra}
  {\NotationRef{subsec:derivation}}

\NotationEntry{\Delta_u}
  {Map defined by exponentiating the derivations $\partial_n$}
  {\NotationRef{subsec:derivation}}

\NotationEntry{d_X,\ d_Y}
  {Derivations specified by their values on the generators $X,Y$}
  {\NotationRef{subsec:li}}

\NotationEntry{z_{k,\calX},\ \psi_\calX,\ \phi_\calX}
  {Letters and maps used to formulate the harmonic relation}
  {\NotationRef{subsec:harmonic}}

\NotationEntry{\widehat z_k,\ \widehat\psi,\ \widehat\phi}
  {Letters and corresponding maps in the one-variable case}
  {\NotationRef{subsec:harmonic}}

\NotationGroup{Ordered sets and signs}

\NotationEntry{\ZZ_a}
  {Translate $\{n+a;n\in\ZZ\}$ of the integers}
  {\NotationRef{subsec:xi_definition}}

\NotationEntry{\ZZ_\calX,\ \prec}
  {Formal disjoint union of translates of the integers, with its total order}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\ZZ_{x,y}^{\pm},\ \prec^\pm}
  {Ordered sets for the two-variable functions $\xi^\pm$}
  {\NotationRef{subsec:xi_definition}}

\NotationEntry{\triangleleft^\pm}
  {Comparison allowing equality on specified components}
  {\NotationRef{subsec:xi_definition}}

\NotationEntry{\preceq^\pm,\ \preceq_{\calK}}
  {Reflexive versions of the given strict total orders}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\trianglelefteq^\pm,\ \trianglelefteq_{\calK}^{\pm}}
  {Comparisons allowing equality on specified components in connected sums}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\ZZ_{x,y}^{\calK},\ \prec_{\calK}}
  {Ordered set for the Kawashima-type function}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\epsilon_k^\pm,\ \epsilon_k^\calK}
  {Signs and weights on the respective ordered sets}
  {\NotationRef{subsec:xi_definition}, \NotationRef{subsec:kxy}}

\NotationEntry{\epsilon_k^\xi,\ \epsilon_k^{\lambda,\pm},
  \ \epsilon_k^{\chi,\pm}}
  {Signs and weights for one-variable connected sums}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\ZZ_{x,y}^{\calS,-},\ \prec_{\calS}^{-}}
  {Ordered set for the symmetric analogue}
  {\NotationRef{subsec:sym_definition}}

\NotationEntry{z_{k,x,y}^{\calS,-},\ \epsilon_k^{\calS,-}}
  {Letters and signs for the symmetric analogue}
  {\NotationRef{subsec:sym_definition}}

\NotationEntry{\ZZ_{x,y}^{\vee,\pm},\ \prec^{\vee,\pm}}
  {Ordered sets used in the Kawashima-type relation}
  {\NotationRef{subsec:sym_kawashima}}

\NotationEntry{z_{k,x,y}^{\vee,\pm},\ \epsilon_k^{\vee,\pm}}
  {Letters and signs used in the Kawashima-type relation}
  {\NotationRef{subsec:sym_kawashima}}

\NotationEntry{\ZZ_N^\sharp,\ \epsilon_k^\sharp}
  {Set and signs used in the two-one formula for finite sums}
  {\NotationRef{subsec:dia_two-one_formula}}

\NotationGroup{Multiple zeta values and their two-variable and one-variable analogues}

\NotationEntry{\zeta(\bk),\ \zeta^\star(\bk)}
  {Multiple zeta value and multiple zeta-star value}
  {\NotationRef{sec:introduction}, \NotationRef{subsec:kxy}}

\NotationEntry{\zeta_N^\prec}
  {Mixed multiple harmonic sum for an ordered set}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\zeta^\prec}
  {Harmonically regularized mixed multiple zeta value}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\zeta_N^\prec(w;t),\ \zeta^\prec(w;t)}
  {Hurwitz-type mixed multiple harmonic sum and its harmonically regularized value}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\zeta_{\calK}^\prec(w;t)}
  {Kawashima-type function defined from mixed multiple zeta values}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\xi_N^\pm(\bk|x,y)}
  {Finite truncations of the two-variable auxiliary functions}
  {\NotationRef{subsec:xi_definition}}

\NotationEntry{\xi^\pm(\bk|x,y)}
  {Two-variable auxiliary functions}
  {\NotationRef{subsec:xi_definition}}

\NotationEntry{\xi(\bk|x,y)}
  {Two-variable multiple zeta value}
  {\NotationRef{subsec:xi_definition}}

\NotationEntry{\xi_{\calK}^{+}(\bk|x,y),\ \xi_{\calK}^{-}(\bk|x,y;t)}
  {Auxiliary functions defining the two-variable Kawashima-type function}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\xi_{\calK}(\bk|x,y;t)}
  {Two-variable Kawashima-type function}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\xi(\bk|x)}
  {One-variable function $\xi$}
  {\NotationRef{subsec:xi_one_variable}}

\NotationEntry{\lambda^\pm(\bk|x),\ \chi^\pm(\bk|x)}
  {Auxiliary functions defining the one-variable functions $\lambda,\chi$}
  {\NotationRef{subsec:xi_one_variable}}

\NotationEntry{\lambda(\bk|x),\ \chi(\bk|x)}
  {One-variable functions $\lambda,\chi$}
  {\NotationRef{subsec:xi_one_variable}}
  
 \NotationEntry{\chi_{\alt}(\bk|x),\
  \chi_{\alt}^{\star}(\bk|x)}
  {Analogue of $\chi$ and its star version}
  {\NotationRef{subsec:beta_integrals}}

\NotationEntry{\lambda_{\alt}(\bk|x), \lambda_{\alt}^{\star}(\bk|x)}
  {Analogue of $\lambda$ and its star version}
  {\NotationRef{subsec:beta_integrals}}

\NotationEntry{f_{\calK}(\bk|x;t)}
  {One-variable Kawashima-type function}
  {\NotationRef{subsec:xi_one_variable}}

\NotationEntry{\xi(\bk|x;t),\
  \lambda^+(\bk|x;t),\ \chi^+(\bk|x;t)}
  {Functions with an additional Hurwitz-type variable $t$}
  {\NotationRef{subsec:xi_one_variable}}

\NotationEntry{f^\star,\ \xi^\star(\bk|x,y)}
  {Star versions obtained by summing over coarsenings of an index}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\xi^t,\ \xi^{\pm,t},\ f^t}
  {Interpolated versions with weight $t$ for each merger}
  {\NotationRef{subsec:t-ohno-zagier}}

\NotationEntry{\zeta(\bk|x)}
  {Parametrized multiple zeta value}
  {\NotationRef{subsec:derivation}}

\NotationEntry{\zeta^\pm_N(\bk|\calX;t),\
  \zeta^\pm(\bk|\calX;t)}
  {Unified formulation in four variables}
  {\NotationRef{subsec:unified_generalization}}

\NotationGroup{Connectors and connected sums}

\NotationEntry{C_t^\pm(n,m)}
  {Connectors for the Kaneko--Xu--Yamamoto-type identity}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\Gamma_0}
  {Gamma factor in the definition of $C_t^-$}
  {\NotationRef{subsec:kxy}}

\NotationEntry{Z^\star(\bk;\bl|x,y;t)}
  {Two-variable Kaneko--Xu--Yamamoto-type connected sum}
  {\NotationRef{subsec:kxy}}

\NotationEntry{C_t^\xi,\ C_t^{\lambda,\pm},\
  C_t^{\chi,\pm}}
  {Connectors for the one-variable boundary terms}
  {\NotationRef{subsec:kxy}}

\NotationEntry{C_{x,y}^{++},\ C_{x,y}^{-+},\
  C_{x,y}^{+-}}
  {Connectors used to prove duality for the symmetric analogue}
  {\NotationRef{subsec:sym_duality}}

\NotationEntry{Z^{\star}_{\calRS}(\bk;\bl|x,y)}
  {Connected sum used to prove duality for the symmetric analogue}
  {\NotationRef{subsec:sym_duality}}

\NotationEntry{D^{+-},\ D^{--},\ D^{++}}
  {Connectors for the Kawashima-type relation for the symmetric analogue}
  {\NotationRef{subsec:sym_kawashima}}

\NotationEntry{B^\pm(n)}
  {Boundary terms in the Kawashima-type relation}
  {\NotationRef{subsec:sym_kawashima}}

\NotationEntry{Z_p^\star,\ Z_\calA^\star}
  {Finite connected sums used to prove duality}
  {\NotationRef{subsec:fin_duality}}

\NotationEntry{Z_p^\vee,\ Z_\calA^\vee}
  {Finite connected sums used in the Kawashima-type relation}
  {\NotationRef{subsec:fin_kawashima}}

\NotationEntry{E_{u,v,x,y}^{++},\
  E_{u,v,x,y}^{-+},\ E_{u,v,x,y}^{+-}}
  {Connectors used to prove regularized duality}
  {\NotationRef{subsec:reg_duality}}

\NotationEntry{\Gamma_{u,v,x,y}}
  {Gamma factor in regularized duality}
  {\NotationRef{subsec:reg_duality}}

\NotationEntry{C_{u,v}^\pm,\ \Gamma_{u,v}}
  {Connectors and gamma factor in the regularized Kaneko--Xu--Yamamoto-type identity}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\Lambda_{u,v},\ \widetilde\Lambda_{u,v}}
  {Factors in the regularized Kaneko--Xu--Yamamoto-type identity}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{C_{u,v,x,y}^{++},\
  C_{u,v,x,y}^{-+},\ C_{u,v,x,y}^{+-}}
  {Connectors for the regularized symmetric analogue}
  {\NotationRef{subsec:reg_sym_duality}}

\NotationEntry{D_{u,v}^{+-},\ D_{u,v}^{--},\
  D_{u,v}^{++}}
  {Kawashima-type connectors for the regularized symmetric analogue}
  {\NotationRef{subsec:reg_sym_kxy}}

\NotationEntry{\Gamma_{u,v}^{+-},\
  \Gamma_v^{--},\ \Gamma_{u,v}^{++}}
  {Gamma factors in the Kawashima-type identity for the symmetric analogue}
  {\NotationRef{subsec:reg_sym_kxy}}

\NotationEntry{B_{u,v}^{\pm},\ a_{u,v}^{\pm}}
  {Boundary terms of the regularized Kawashima-type relation}
  {\NotationRef{subsec:reg_sym_kxy}}

\NotationGroup{Symmetric and finite analogues}

\NotationEntry{\zeta^*(\bk;T)}
  {Polynomial obtained by harmonic regularization of a multiple zeta value}
  {\NotationRef{sec:symmetric}}

\NotationEntry{\zeta_\calRS(\bk)}
  {Refined symmetric multiple zeta value}
  {\NotationRef{sec:symmetric}}

\NotationEntry{\xi_\calRS^-(\bk|x,y)}
  {Auxiliary function defining the two-variable refined symmetric analogue}
  {\NotationRef{subsec:sym_definition}}

\NotationEntry{\xi_\calRS(\bk|x,y)}
  {Refined symmetric analogue of the two-variable function $\xi$}
  {\NotationRef{subsec:sym_definition}}

\NotationEntry{f_\calRS(\bk|x)}
  {One-variable refined symmetric analogues}
  {\NotationRef{subsec:sym_definition}}

\NotationEntry{\xi_\calRS^\star,\ f_\calRS^\star}
  {Star versions of the refined symmetric analogues}
  {\NotationRef{subsec:sym_definition}}

\NotationEntry{\xi_\calRS^t,\ f_\calRS^t}
  {Interpolated versions of the refined symmetric analogues}
  {\NotationRef{subsec:sym_t-ohno-zagier}}

\NotationEntry{\xi_\calRS^{\vee,\pm},\
  \xi_\calRS^\vee}
  {Two-variable refined symmetric analogues in the Kawashima-type relation}
  {\NotationRef{subsec:sym_kawashima}}

\NotationEntry{\chi_\calRS^{\vee,+},\
  \chi_\calRS^\vee,\ \chi_\calRS^{\vee,\star}}
  {One-variable refined symmetric analogues in the Kawashima-type relation}
  {\NotationRef{subsec:sym_kawashima}}

\NotationEntry{\xi_\calS(\bk|x,y),\ f_\calS(\bk|x)}
  {Symmetric analogues modulo the specified subspace}
  {\NotationRef{subsec:sym_definition}}

\NotationEntry{\zeta_\calS(\bk)}
  {Symmetric multiple zeta value}
  {\NotationRef{subsec:sym_definition}, \NotationRef{sec:finite}}

\NotationEntry{\zeta_N(\bk)}
  {Multiple harmonic sum}
  {\NotationRef{sec:finite}}

\NotationEntry{\calA}
  {Product of the prime fields modulo their direct sum}
  {\NotationRef{sec:finite}}

\NotationEntry{\calA_x,\ \calA_{x,y},\
  \calA_{x_1,\dots,x_r}}
  {Extension of $\calA$ using rational function fields over finite fields}
  {\NotationRef{subsec:fin_definition}, \NotationRef{subsec:fin_t-ohno-zagier}}

\NotationEntry{\zeta_\calA(\bk)}
  {Finite multiple zeta value}
  {\NotationRef{sec:finite}}

\NotationEntry{\xi_\calA(\bk|x,y)}
  {Finite analogue of the two-variable function $\xi$}
  {\NotationRef{subsec:fin_definition}}

\NotationEntry{f_\calA(\bk|x)}
  {One-variable finite analogues}
  {\NotationRef{subsec:fin_definition}}

\NotationEntry{\xi_\calA^\star,\ f_\calA^\star}
  {Star versions of the finite analogues}
  {\NotationRef{subsec:fin_definition}}

\NotationEntry{\xi_\calA^t,\ f_\calA^t}
  {Interpolated versions of the finite analogues}
  {\NotationRef{subsec:fin_t-ohno-zagier}}

\NotationEntry{\xi_\calA^\vee,\
  \chi_\calA^\vee,\ \chi_\calA^{\vee,\star}}
  {Finite analogues in the Kawashima-type relation}
  {\NotationRef{subsec:fin_kawashima}}

\NotationEntry{\zeta_\calA(\bk|x)}
  {Parametrized finite multiple zeta value}
  {\NotationRef{subsec:fin_kawashima}}

\NotationEntry{\mathrm{ev}_{x=\infty}}
  {Evaluation of a rational function at infinity}
  {\NotationRef{subsec:fin_definition}}

\NotationEntry{\sum_{0<n}^{\calA}}
  {Notation for a sum obtained by reducing a finite sum at each prime}
  {\NotationRef{subsec:fin_sum}}

\NotationGroup{Regularization, coefficients, and bilateral analogues}

\NotationEntry{\xi^{\sh},\ \lambda^{\sh},\ \chi^{\sh}}
  {Regularizations extending the functions to arbitrary words}
  {\NotationRef{subsec:reg_duality}}

\NotationEntry{\zeta^{\sh}}
  {Shuffle-regularized multiple zeta value}
  {\NotationRef{subsec:reg_duality}}

\NotationEntry{f^{\star,\sh},\ f^{\sh,\star}}
  {Notation distinguishing the two orders of taking the star version and regularizing}
  {\NotationRef{subsec:kxy}, \NotationRef{subsec:special_relations}}

\NotationEntry{\xi_{\calK}^{\star,\vee},\
  f_{\calK}^{\star,\vee}}
  {Functions defined by boundary terms of the Kaneko--Xu--Yamamoto-type identity}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\xi^{\KY}}
  {Function occurring in the Kaneko--Yamamoto-type relation}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\zeta_{\calK}^{\star,\vee}}
  {Function on the multiple zeta value side of the Kaneko--Xu--Yamamoto-type identity}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\xi_{\calK,1},\ \zeta_{\calK,1}}
  {Coefficient of $t$ in the Kawashima-type functions}
  {\NotationRef{subsec:duality}}

\NotationEntry{\xi_\calK(\bk|x,y;u,v)}
  {Kawashima-type function with two regularization variables}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{f_\calK(\bk|x;u,v)}
  {One-variable functions with two regularization variables}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\xi_\calRS(\bk|x,y;u,v)}
  {Two-variable refined symmetric analogue with two regularization variables}
  {\NotationRef{subsec:reg_sym_duality}}

\NotationEntry{f_\calRS(\bk|x;u,v)}
  {One-variable refined symmetric analogues with two regularization variables}
  {\NotationRef{subsec:reg_sym_duality}}

\NotationEntry{\xi_\calRS^\vee(\bk|x,y;u,v),\
  \chi_\calRS^\vee(\bk|x;u,v)}
  {Regularized Kawashima-type symmetric analogues}
  {\NotationRef{subsec:reg_sym_kxy}}

\NotationEntry{\widehat\zeta(\bk;t)}
  {Multitangent function}
  {\NotationRef{subsec:bilateral}}
  
\NotationEntry{\widehat\zeta(n|t)}{Depth-one multitangent function}{\NotationRef{subsec:bilateral}}

\NotationEntry{\widehat\xi(\bk|x;t),\
  \widehat\xi^\star(\bk|x;t)}
  {Bilateral analogue of $\xi$ and its star version}
  {\NotationRef{subsec:bilateral}}

\NotationEntry{\widehat\lambda^+,\ \widehat\chi^+,\
  \widehat\lambda^{+,\star},\ \widehat\chi^{+,\star}}
  {Bilateral analogues of $\lambda^+,\chi^+$ and their star versions}
  {\NotationRef{subsec:bilateral}}

\NotationEntry{\widehat f_\calRS(\bk|x;t)}
  {Refined symmetric analogues defined from the bilateral analogues}
  {\NotationRef{subsec:bilateral}}

\NotationEntry{\widehat\lambda^\star,\
  \widehat\chi^\star}
  {Star versions of the bilateral analogues}
  {\NotationRef{subsec:bilateral}}

\NotationEntry{\xi_n^{\sh},\ \widehat\xi_{-n}^{\sh},\
  \widehat\xi_{-n}^{\sh,\star}}
  {Regularized coefficients for $\xi$ and coefficients in its bilateral expansions}
  {\NotationRef{subsec:bilateral}}

\NotationEntry{f_n^{\sh},\ \widehat f_{-n}^{\sh}}
  {Regularized coefficients and their bilateral counterparts for $f\in\{\lambda,\chi\}$}
  {\NotationRef{subsec:bilateral}}

\NotationEntry{\lambda_n^{+,*},\ \chi_n^{+,*},\
  \widehat f_{-n}^{+,*}}
  {Coefficients of Hurwitz-type functions and their bilateral analogues, with $f\in\{\lambda,\chi\}$}
  {\NotationRef{subsec:bilateral}}

\NotationEntry{\widehat\lambda_{\alt,-1}^{+},\
  \widehat\chi_{\alt,-n}^{+}}
  {Correction coefficients in a Bouillot-type representation}
  {\NotationRef{subsec:bilateral}}
  
\NotationEntry{\widehat\lambda(\bk|x;t),\ \widehat\chi(\bk|x;t)}{Bilateral analogues of $\lambda$ and $\chi$}{\NotationRef{subsec:bilateral}}

\NotationEntry{\lambda_{\calRS,n}^{\flat},\
  \lambda_{\calRS}^{\flat}}
  {Refined symmetric analogues indexed by positive integers $n$ and the case $n=1$}
  {\NotationRef{subsec:bilateral}}

\NotationEntry{\xi_{\calRS,n}^{\flat}}
  {The $\flat$ variant of the refined symmetric analogue of $\xi$}
  {\NotationRef{subsec:bilateral}}

\NotationEntry{\lambda_{\alt}^{+}, \lambda_{\alt}^{+,\star}}
  {Analogue of $\lambda^+$ and its star version}
  {\NotationRef{subsec:bilateral}, \NotationRef{subsec:beta_integrals}}

\NotationEntry{\widehat{\chi}_{\calRS,-n}^{\vee}(\bk|x)}{Coefficient in the multitangent expansion of $\widehat{\chi}$}{\NotationRef{subsec:bilateral}}

\NotationEntry{\lambda_{\alt,\calRS},\ \lambda_{\alt,\calRS}^{\star}}{Analogue of $\lambda_{\calRS}$ and its star version}{\NotationRef{subsec:beta_integrals}}

\NotationEntry{\lambda_{\alt}^{+}(\bk|x;t),\
  \lambda_{\alt}^{+,\star}(\bk|x;t)}
  {Hurwitz analogues of $\lambda_{\alt}^+$ and $\lambda_{\alt}^{+,\star}$}
  {\NotationRef{subsec:beta_regularization}}

\NotationEntry{\chi_n^{+,\natural},\
  \chi_n^{\natural},\
  \chi_{\calRS,n,m}^{\natural}}
  {Functions occurring in the regularized integral representations}
  {\NotationRef{subsec:beta_regularization}}

\NotationGroup{Finite-sum analogues and the Drop1 operators}

\NotationEntry{\xi_N^\diamondsuit(\bk|x),\
  \zeta_N^\diamondsuit(\bk)}
  {Finite-sum analogues}
  {\NotationRef{subsec:dia_definition}}

\NotationEntry{\xi^\diamondsuit(\bk|x),\
  \zeta^\diamondsuit(\bk)}
  {Finite-sum analogues viewed as families indexed by $N$}
  {\NotationRef{subsec:dia_isomorphism}}

\NotationEntry{\xi_{\calK,N}^\diamondsuit(\bk|x;t),\
  \xi_{\calK,N}^\diamondsuit(\bk;t)}
  {Finite-sum Kawashima-type functions}
  {\NotationRef{subsec:dia_relations}}

\NotationEntry{\xi_N^{\diamondsuit,\star},\
  \xi_{\calK,N}^{\diamondsuit,\star}}
  {Star versions of the finite-sum analogues}
  {\NotationRef{subsec:dia_relations}}

\NotationEntry{\zeta_N(k|x)}
  {Parametrized harmonic sum}
  {\NotationRef{subsec:dia_relations}}

\NotationEntry{\lambda_N^\diamondsuit,\
  \lambda_N^{\diamondsuit,\star}}
  {Finite-sum analogues in the two-one formula}
  {\NotationRef{subsec:dia_two-one_formula}}

\NotationEntry{\lambda^\diamondsuit}
  {$\lambda_N^\diamondsuit$ viewed as a family indexed by $N$}
  {\NotationRef{subsec:dia_algebra}}

\NotationEntry{C_N(n,m),\ c_N(n)}
  {Connector and coefficient in the two-one formula for finite sums}
  {\NotationRef{subsec:dia_two-one_formula}}

\NotationEntry{Z_N(\bk;\bl),\
  \widetilde Z_N(\bk;\bl)}
  {Connected sums in the two-one formula for finite sums}
  {\NotationRef{subsec:dia_two-one_formula}}

\NotationEntry{\zeta_N^{\sharp,\diamondsuit},\
  \widetilde\zeta_N^{\sharp,\diamondsuit}}
  {$\sharp$ versions of finite sums}
  {\NotationRef{subsec:dia_two-one_formula}}

\NotationEntry{\bl_{=1},\ \bl_{A,B}}
  {Operations on indices defining the Drop1 operators}
  {\NotationRef{subsec:dia_drop1}}

\NotationEntry{\mathrm{eo},\ \mathrm{oe},\
  \mathrm{eo}_{\times},\ \mathrm{oe}_{\times}}
  {Families of subsets satisfying parity conditions}
  {\NotationRef{subsec:dia_drop1}}

\NotationEntry{\mathfrak D,\ \mathcal D,\ \mathcal D^\star}
  {Drop1 operators and their star version}
  {\NotationRef{subsec:dia_drop1}}

\NotationGroup{Hypergeometric series and generating functions}

\NotationEntry{\Gamma,\ \psi,\ \gamma}
  {Gamma function, digamma function, and Euler's constant}
  {\NotationRef{subsec:algebraic}--\NotationRef{subsec:kxy}}

\NotationEntry{(a)_n,\ (a_1,\dots,a_r)_n}
  {Rising factorial and product of rising factorials}
  {\NotationRef{subsec:kxy}}

\NotationEntry{{}_{r+1}F_r}
  {Generalized hypergeometric series}
  {\NotationRef{subsec:t-ohno-zagier}}

\NotationEntry{{}_rH_r^+,\ {}_rH_r}
  {Unilateral and bilateral hypergeometric series}
  {\NotationRef{subsec:t-ohno-zagier}}

\NotationEntry{\Omega(a|b,c,d,e,f,g)}
  {Hypergeometric series in the Li-type theorem}
  {\NotationRef{subsec:li}}

\NotationEntry{\Phi_f^{+,t},\ \Phi_{f,0}^{+,t},\ \Phi_{f,1}^{-,t}}
  {Interpolated Ohno--Zagier-type generating functions in the one-variable case for $f\in\{\lambda,\chi\}$}
  {\NotationRef{subsec:t-ohno-zagier}}

\NotationEntry{\Phi_{f,0}^{t}}
  {Interpolated Ohno--Zagier-type generating function in the one-variable case}
  {\NotationRef{subsec:t-ohno-zagier}}

\NotationEntry{\Phi_{\xi}^{+,t},\
  \Phi_{\xi,0}^{+,t},\
  \Phi_{\xi,1}^{-,t},\
  \Phi_{\xi,0}^{t}}
  {Interpolated Ohno--Zagier-type generating functions in the two-variable case}
  {\NotationRef{subsec:t-ohno-zagier}}

\NotationEntry{\Phi_0^t}
  {Ohno--Zagier-type generating function for interpolated multiple zeta values}
  {\NotationRef{subsec:t-ohno-zagier}}

\NotationEntry{\Phi_{\calRS,f}^{t},\
  \Phi_{\calRS,f,0}^{t}}
  {Interpolated Ohno--Zagier-type generating functions for the symmetric analogues}
  {\NotationRef{subsec:sym_t-ohno-zagier}}

\NotationEntry{\Psi_{\calRS,\xi},\
  \Psi_{\calRS,f},\
  \Psi_\xi^+,\ \Psi_f^+}
  {Generating functions for the sum formula, with $f\in\{\lambda,\chi\}$ in $\Psi_f^+$}
  {\NotationRef{subsec:sym_sum}}

\NotationEntry{\Phi_{\calA,f}^{t},\
  \Phi_{\calA,f,0}^{t}}
  {Interpolated Ohno--Zagier-type generating functions for the finite analogues}
  {\NotationRef{subsec:fin_t-ohno-zagier}}

\NotationEntry{\Psi_{\calA,\xi},\
  \Psi_{\calA,f}}
  {Generating functions for the finite analogue of the sum formula}
  {\NotationRef{subsec:fin_sum}}

\NotationEntry{{}_{r+1}F_r^{\calA},\
  {}_rH_r^{\calA}}
  {Finite hypergeometric series}
  {\NotationRef{subsec:fin_t-ohno-zagier}}

\NotationEntry{\Omega_\calA}
  {Hypergeometric series in the finite analogue of the Li-type theorem}
  {\NotationRef{subsec:fin_t-ohno-zagier}}

\NotationEntry{\Phi_N^{\diamondsuit,t},\
  \Phi_N^{\diamondsuit,\star}}
  {Ohno--Zagier-type generating functions for the finite-sum analogues}
  {\NotationRef{subsec:dia_t-ohno-zagier}}

\NotationEntry{\Phi_{f,0}^{t},\
  \Phi_{\calRS,f}^{t},\
  \Phi_{\calRS,f,0}^{t}}
  {Generating functions specialized at $x=\frac 12$}
  {\NotationRef{subsec:special_relations}}

\NotationEntry{\Psi_{\calS,f}}
  {Generating functions for the symmetric analogues of special values}
  {\NotationRef{subsec:special_relations}}

\NotationEntry{\wp_p(x),\ \wp_\calA(x)}
  {$x^p-x$ and its reductions at each prime}
  {\NotationRef{subsec:fin_t-ohno-zagier}}

\NotationEntry{\phi_p}
  {Frobenius lift on a rational function field}
  {\NotationRef{subsec:fin_sum}}

\NotationEntry{\psi_{p,\phi},\ \psi_{\calA,\phi}}
  {Digamma analogue defined using a Frobenius lift}
  {\NotationRef{subsec:fin_sum}}

\NotationEntry{\wp_{p,\phi},\ \wp_{\calA,\phi}}
  {$\phi_p(a)-a$ and its reductions at each prime}
  {\NotationRef{subsec:fin_sum}}

\NotationGroup{Iterated integrals, paths, and differential forms}

\NotationEntry{v_p,\ w_q}
  {Tangential base point specified by a point and a nonzero tangent vector}
  {\NotationRef{subsec:beta_definition}}

\NotationEntry{\pi_1(M,v_p,w_q)}
  {Homotopy classes of paths between the specified tangential base points}
  {\NotationRef{subsec:beta_definition}}

\NotationEntry{I_\gamma}
  {Iterated integral along $\gamma$ and its regularization}
  {\NotationRef{subsec:beta_definition}, \NotationRef{subsec:beta_regularization}}

\NotationEntry{0',\ 1'}
  {Standard tangential base points}
  {\NotationRef{subsec:beta_definition}}

\NotationEntry{\dch}
  {Straight path from $0'$ to $1'$}
  {\NotationRef{subsec:beta_definition}}

\NotationEntry{\alpha,\ \beta}
  {Positively oriented path around $1$ and its conjugate}
  {\NotationRef{subsec:beta_definition}}

\NotationEntry{A_x,\ B_x,\ C_x}
  {Differential forms for iterated beta integrals}
  {\NotationRef{subsec:beta_definition}}

\NotationEntry{X,\ Y,\ Z,\ \overline Y}
  {Basic differential forms for iterated integrals}
  {\NotationRef{subsec:beta_definition}}

\NotationEntry{\left[\begin{smallmatrix}x,y\\a,b\end{smallmatrix}\right]}
  {General differential forms for iterated beta integrals}
  {\NotationRef{subsec:beta_definition}}

\NotationEntry{\mathrm B_\gamma,\
  \mathrm B_\gamma^{\bullet,\circ}}
  {Iterated beta integral and notation specifying the types of endpoints}
  {\NotationRef{subsec:beta_definition}}

\NotationEntry{\widehat{\mathrm B}_\gamma^{\bullet,\circ}}
  {Normalized iterated beta integral}
  {\NotationRef{subsec:beta_definition}}

\NotationEntry{B_{a,b}(u)}
  {Differential form $u^{a-1}(1-u)^{b-1}\,du$}
  {\NotationRef{subsec:beta_regularization}}

\NotationEntry{X_t,\ \widetilde B_{x,t},\ \widetilde C_{x,t}}
  {Differential forms for Hurwitz-type regularization}
  {\NotationRef{subsec:beta_regularization}}

\NotationEntry{A,\ B,\ C}
  {Specialization of $A_x,B_x,C_x$ at $x=\frac 12$}
  {\NotationRef{subsec:special_integrals}}

\NotationEntry{\overline A}
  {Differential form $\frac{dt}{\sqrt t(1+t)}$}
  {\NotationRef{subsec:two-one}}

\NotationEntry{\widetilde\alpha,\ \widetilde\beta}
  {Integration path in the proof of the symmetric block transform identities}
  {\NotationRef{subsec:sym_block_transform}}

\NotationEntry{E_z(t)}
  {Differential form $\frac{z}{1-zt}\,dt$}
  {\NotationRef{subsec:fin_sym_block_transform}}

\NotationEntry{\zeta_N(E_{z_1}X^{k_1-1}\cdots E_{z_r}X^{k_r-1})}
  {Finite sum for a word containing $E_z$}
  {\NotationRef{subsec:fin_sym_block_transform}}

\NotationEntry{\overline A_x,\ \overline C_x}
  {Differential forms used to prove the integral representation of the finite analogue}
  {\NotationRef{subsec:fin_sym_block_transform}}

\NotationGroup{Alternating multiple zeta values and special values}

\NotationEntry{\overline{\ZZ}_{\geq1},\ \DD}
  {Barred positive integers and set of signed entries}
  {\NotationRef{subsec:alternating_mzv}}

\NotationEntry{|k|,\ \sgn(k)}
  {Absolute value and sign of a signed entry}
  {\NotationRef{subsec:alternating_mzv}}

\NotationEntry{I^{(2)}(k),\ I_0^{(2)}(k)}
  {All signed indices and admissible signed indices of weight $k$, respectively}
  {\NotationRef{subsec:fin_special_definition}, \NotationRef{subsec:alternating_mzv}}

\NotationEntry{\mathfrak Y,\ y_{k,\epsilon}}
  {Algebra and generators for alternating multiple zeta values}
  {\NotationRef{subsec:alternating_mzv}}

\NotationEntry{\zeta(\bk;\bep),\ \zeta(\bk)}
  {Alternating multiple zeta value and its signed-index notation}
  {\NotationRef{subsec:alternating_mzv}}

\NotationEntry{Y_\epsilon}
  {Differential form equal to $Y$ or $\overline Y$ according to the sign}
  {\NotationRef{subsec:alternating_mzv}}

\NotationEntry{\zeta_N(w;t),\ \zeta^*(w;t;T)}
  {Alternating multiple harmonic sum and its harmonic regularization}
  {\NotationRef{subsec:alternating_mzv}}

\NotationEntry{\zeta^t(w;u)}
  {Hurwitz version of an interpolated alternating multiple zeta value}
  {\NotationRef{subsec:alternating_mzv}}

\NotationEntry{\zeta^\sharp(\bk;t),\ \zeta^\sharp(\bk)}
  {Alternating multiple zeta value interpolated at $t=\frac 12$ and scaled by a depth-dependent factor}
  {\NotationRef{subsec:alternating_mzv}}

\NotationEntry{\bk^\sharp}
  {$2^{\dep(\bk)}S^{\frac 12}(\bk)$ for a positive index}
  {\NotationRef{subsec:special_relations}}

\NotationEntry{\zeta_\od(\bk),\ \zeta_\od^\star(\bk)}
  {Parametrized multiple zeta value specialized at $x=\frac 12$}
  {\NotationRef{sec:specialization}}

\NotationEntry{t(\bk)}
  {Hoffman's multiple $t$-value}
  {\NotationRef{sec:specialization}}

\NotationEntry{f(\bk),\ f^\star(\bk)}
  {Values of the one-variable function $f$ and its star version at $x=\frac 12$}
  {\NotationRef{sec:specialization}}

\NotationEntry{f_\calRS(\bk),\ f_\calRS^\star(\bk)}
  {Values of the refined symmetric analogues at $x=\frac 12$}
  {\NotationRef{sec:specialization}}

\NotationEntry{f_\calS(\bk)}
  {Symmetric analogue of a special value taken modulo $\pi^2$}
  {\NotationRef{sec:specialization}}

\NotationEntry{\lambda_\od^+,\
  \lambda_\od^{+,\star}}
  {Values of $\lambda_{\alt}^{+}$ and its star version at $x=\frac 12$}
  {\NotationRef{sec:specialization}}

\NotationEntry{\chi_\od^+,\
  \chi_\od^{+,\star}}
  {Values of $\chi^-,\lambda^-$ at $x=\frac 12$}
  {\NotationRef{sec:specialization}}

\NotationEntry{\lambda_{\od,\calRS},\
  \lambda_{\od,\calRS}^{\star}}
  {Values of $\lambda_{\alt,\calRS}$ and its star version at $x=\frac 12$}
  {\NotationRef{sec:specialization}}

\NotationEntry{\chi_{\od,\calRS},\
  \chi_{\od,\calRS}^{\star}}
  {Special values of $\chi_\calRS^\vee$ and its star version}
  {\NotationRef{sec:specialization}}

\NotationEntry{\zeta_{\ev,\calK},\
  \zeta_{\ev,\calRS}}
  {Special values of the Kawashima function and of a parametrized symmetric analogue}
  {\NotationRef{sec:specialization}}

\NotationEntry{\overline\zeta,\ \overline\zeta_\od,\
  \overline\zeta^\sharp,\overline{\zeta}^{\sharp}_{\od}}
  {Values with an alternating sign on the last entry and their $\sharp$ versions}
  {\NotationRef{subsec:two-one}}

\NotationEntry{\zeta_\od^\sharp,\
  \zeta_{\ev,\calK}^\sharp}
  {$\sharp$ versions of special values}
  {\NotationRef{subsec:two-one}}

\NotationEntry{\zeta_{\calK,1}^\sharp,\
  \xi_{\calK,1}^\sharp,\
  \xi_\calRS^\sharp}
  {Values in the symmetric analogue of the two-one formula}
  {\NotationRef{subsec:two-one}}

\NotationEntry{\zeta_\calI(\bk|x),\
  \zeta_\calI^\star(\bk|x)}
  {Igarashi's parametrized multiple zeta value and its star version}
  {\NotationRef{subsec:two-one}}

\NotationEntry{\zeta_\calI(\bk),\
  \zeta_\calI^\star(\bk)}
  {Igarashi's parametrized multiple zeta values specialized at $x=\frac 12$}
  {\NotationRef{subsec:two-one}}
  
\NotationEntry{\zeta_\calJ(\bk)}
  {Analogue of $\zeta_\calI$ introduced in Section \ref{subsec:special_algebra}}
  {\NotationRef{subsec:special_algebra}}

\NotationEntry{\zeta_{\alt,\calK},\
  \zeta_{\alt,\calK,1}}
  {Parametrized Kawashima-type function and its coefficient of $t$}
  {\NotationRef{subsec:two-one}}

\NotationEntry{\zeta_{\od,\calK},\
  \zeta_{\od,\calK,1}^\sharp}
  {Analogue of a Kawashima-type function and the $\sharp$ version of its coefficient}
  {\NotationRef{subsec:two-one}}

\NotationEntry{\lambda_{\od,\calK},\
  \lambda_{\od,\calK}^{\star}}
  {Analogues of Kawashima-type functions}
  {\NotationRef{subsec:two-one}}

\NotationEntry{\widehat\xi^\sharp,\
  \widehat\xi_{-1}^{\sh,\sharp}}
  {$\sharp$ versions of the bilateral analogue and its coefficient}
  {\NotationRef{subsec:sym_block_transform}}

\NotationEntry{\xi^*,\ \xi_n^*,\
  \xi^*(\bk;t)}
  {Harmonic regularization with $\xi^*(1)=0$ and its coefficients}
  {\NotationRef{subsec:special_algebra}}

\NotationEntry{\zeta_n^*,\ \zeta_n^{*,\sharp}}
  {Coefficients of Hurwitz-type alternating multiple zeta values and their $\sharp$ versions}
  {\NotationRef{subsec:alt_descent}}

\NotationEntry{\zeta_n^{\sh}}
  {Shuffle regularization of the coefficients of alternating multiple zeta values}
  {\NotationRef{subsec:alt_descent}}

\NotationEntry{\zeta_\od(\bk;\bep),\ \zeta_\od(\bk)}
  {Special values corresponding to alternating multiple $t$-values}
  {\NotationRef{subsec:alt_t_descent}}

\NotationEntry{\zeta_\od^\sharp(\bk;\bep)}
  {$\sharp$ versions of special values corresponding to alternating multiple $t$-values}
  {\NotationRef{subsec:alt_t_descent}}

\NotationEntry{\zeta_{\od,1}}
  {Weighted sum of $\zeta_{\od}$-values}
  {\NotationRef{subsec:alt_t_descent}}

\NotationGroup{Finite analogues of special values}

\NotationEntry{\zeta_{\ev,\calA},\
  \zeta_{\ev,\calA}^{\star}}
  {Finite multiple zeta value of level $2$ and its star version}
  {\NotationRef{subsec:fin_special_definition}}

\NotationEntry{\lambda_\calA^\diamondsuit,\
  \lambda_\calA^{\diamondsuit,\star}}
  {Finite analogue defined from $\lambda_N^\diamondsuit$}
  {\NotationRef{subsec:fin_special_definition}}

\NotationEntry{\zeta_\calA^\diamondsuit,\
  \zeta_\calA^{\diamondsuit,\star}}
  {Finite analogue defined from $\zeta_N^\diamondsuit$}
  {\NotationRef{subsec:fin_special_definition}}

\NotationEntry{\zeta_\calA(\bk)\quad(\bk\text{ a signed index})}
  {Alternating finite multiple zeta value}
  {\NotationRef{subsec:fin_special_definition}}

\NotationEntry{\zeta_{\ev,\calS}}
  {Symmetric counterpart of a finite multiple zeta value of level $2$}
  {\NotationRef{subsec:fin_special_kz}}

\NotationEntry{\xi_\calKA(\bk;t),\
  \xi_\calKA^\star(\bk;t)}
  {Finite analogues defined from finite-sum Kawashima-type functions}
  {\NotationRef{subsec:fin_special_relations}}

\NotationEntry{B_n}
  {Bernoulli number}
  {\NotationRef{subsec:fin_special_relations}}

\NotationEntry{Z_\calA(k)}
  {Finite value defined in terms of Bernoulli numbers}
  {\NotationRef{subsec:fin_special_relations}}

\NotationEntry{\zeta_\calA^t,\
  \zeta_\calA^{\diamondsuit,t}}
  {Interpolated versions of finite special values}
  {\NotationRef{subsec:fin_special_relations}}

\NotationEntry{\zeta_{\ev,\calA}^\sharp,\
  \widetilde\zeta_{\ev,\calA}^\sharp}
  {$\sharp$ versions of finite multiple zeta values of level $2$}
  {\NotationRef{subsec:fin_two-one_formula}}

\NotationEntry{\xi_{\calKA,1},\
  \xi_{\calKA,1}^\sharp}
  {Coefficient of $t$ in $\xi_\calKA$ and its $\sharp$ version}
  {\NotationRef{subsec:fin_two-one_formula}}

\NotationEntry{\xi_N(\bk),\ \xi_N^\sharp(\bk)}
  {Finite truncation specialized at $x=\frac 12$ and its $\sharp$ version}
  {\NotationRef{subsec:fin_two-one_formula}}

\NotationEntry{\xi_{\calK,N}^{\diamondsuit,\sharp}}
  {$\sharp$ version of a finite-sum Kawashima-type function}
  {\NotationRef{subsec:fin_two-one_formula}}

\NotationGroup{Block transforms}

\NotationEntry{\block}
  {Block map including its sign}
  {\NotationRef{subsec:block_shuffle}}

\NotationEntry{\block^{-1}}
  {Inverse of the block map on the subspace specified in the text}
  {\NotationRef{subsec:two-one}}
  
\NotationEntry{\sblock,\ \sblock^{-1}}
  {Unsigned block map and its inverse on the restriction specified in the text}
  {\NotationRef{subsec:two-one}}

\NotationEntry{\mu,\ \mu^{-1}}
  {Bijection of indices in the two-one formula}
  {\NotationRef{subsec:block_shuffle}}

\NotationEntry{\rho}
  {Block transform}
  {\NotationRef{subsec:two-one}}

\NotationEntry{\widehat\rho,\ \widehat\varrho}
  {Symmetric block transforms}
  {\NotationRef{subsec:sym_block_transform}}

\NotationEntry{\rot}
  {Linear map describing duality for the block transform}
  {\NotationRef{subsec:rho_duality}}

\NotationEntry{\alpha\quad(\alpha(X)=-Y,\ \alpha(Y)=X)}
  {Isomorphism used in duality for the block transform}
  {\NotationRef{subsec:rho_duality}}

\NotationEntry{\overline\tau}
  {Hoffman dual map on indices}
  {\NotationRef{subsec:block_two-one}}

\NotationEntry{\widehat\rho^\star,\
  \widehat\varrho^\star}
  {Star version of the symmetric block transform}
  {\NotationRef{subsec:block_two-one}}

\NotationGroup{Cyclic operations and moulds}

\NotationEntry{C_X,\ C_Y,\ C_W}
  {Operator expressing the cyclic sum formula in terms of words}
  {\NotationRef{subsec:cyclic}}

\NotationEntry{\cyc}
  {Map summing the cyclic rotations of a word}
  {\NotationRef{subsec:block_cyclic}}

\NotationEntry{\alpha_W,\ \cyc_W}
  {Maps determined by the final letter, and cyclic operators}
  {\NotationRef{subsec:block_cyclic}}

\NotationEntry{\widetilde c,\ \overline c,\ c^\dagger}
  {Rotations involving signs or duality}
  {\NotationRef{subsec:block_cyclic}}

\NotationEntry{\widetilde{\cyc},\
  \overline{\cyc},\ \cyc^\dagger}
  {Cyclic operators defined from the respective rotations}
  {\NotationRef{subsec:block_cyclic}}

\NotationEntry{\widetilde{\cyc}_W,\
  \overline{\cyc}_W,\ \cyc_W^\dagger}
  {Cyclic operators with a prescribed final letter}
  {\NotationRef{subsec:block_cyclic}}

\NotationEntry{\widetilde C_W,\
  \overline C_W,\ C_W^\dagger}
  {Corresponding cyclic sum operators}
  {\NotationRef{subsec:block_cyclic}}

\NotationEntry{\sigma^t,\ \sigma^\sharp}
  {Isomorphism translating $Y$ and its $\sharp$ version}
  {\NotationRef{subsec:block_cyclic}}

\NotationEntry{\iota}
  {Isomorphism interchanging $X$ and $Y$}
  {\NotationRef{subsec:block_cyclic}}

\NotationEntry{D_X,\ D_Y}
  {Maps removing the final $X$ from the outputs of the cyclic operators}
  {\NotationRef{subsec:sym_block_cyclic}}

\NotationEntry{\overline\iota}
  {Isomorphism determined by $X\mapsto-Y$ and $Y\mapsto-X$}
  {\NotationRef{subsec:sym_block_cyclic}}

\NotationEntry{\beta_X,\ \beta_Y}
  {Linear maps determined by the initial letter}
  {\NotationRef{subsec:sym_block_cyclic}}

\NotationEntry{D_X^\dagger}
  {Map defined from the dual cyclic operator}
  {\NotationRef{subsec:sym_block_cyclic}}

\NotationEntry{\widehat X}
  {Linear combination $2X+Y$ of letters}
  {\NotationRef{subsec:sym_block_cyclic}}

\NotationEntry{\widetilde c^\dagger,\
  \widetilde{\cyc}^\dagger}
  {Rotation and cyclic operator defined using $\widehat X,Y$}
  {\NotationRef{subsec:sym_block_cyclic}}

\NotationEntry{\widetilde C_W^\dagger,\
  \widetilde D_W^\dagger}
  {Cyclic operator after the symmetric block transform}
  {\NotationRef{subsec:sym_block_cyclic}}

\NotationEntry{\sym(f)}
  {Mould obtained from an admissible mould using the symmetric block transform}
  {\NotationRef{subsec:sym_block_mould}}

\NotationEntry{f^\star\quad(f\text{ a mould})}
  {Mould precomposed with the star operation on indices}
  {\NotationRef{subsec:sym_block_mould}}
  
\NotationEntry{\eta\quad(\text{derivation})}{Derivation determined by $\eta(X)=-YX$ and $\eta(Y)=Y(2X+Y)$}{\NotationRef{subsec:sym_block_mould}}

\NotationGroup{Spaces spanned by values and their depth filtrations}

\NotationEntry{\calZ_k,\ \calZ}
  {Space spanned by multiple zeta values}
  {\NotationRef{subsec:algebra}}

\NotationEntry{\calZ_k^{x,y},\ \calZ^{x,y}}
  {Space spanned by values of the two-variable function $\xi$}
  {\NotationRef{subsec:algebra}}

\NotationEntry{\calZ_k^{f,x},\ \calZ^{f,x}}
  {Spaces spanned by values of the one-variable functions $f$}
  {\NotationRef{subsec:algebra}}
  
\NotationEntry{\calF_d\calZ_k^{f,x},\ \gr_d\calZ_k^{f,x}}{Depth filtration and associated graded quotient for $f\in\{\xi,\lambda\}$}{\NotationRef{subsec:algebra}}

\NotationEntry{\calZ_{\calRS,k}^{x,y},\
  \calZ_{\calRS,k}^{f,x}}
  {Spaces spanned by the parametrized refined symmetric analogues}
  {\NotationRef{subsec:sym_definition}}
  
\NotationEntry{\calZ_{\calRS}^{x,y},\ \calZ_{\calRS}^{f,x}}{Formal direct sums over the weights of the parametrized refined symmetric spaces}{\NotationRef{subsec:sym_algebra}}
\NotationEntry{\calF_d\calZ_{\calRS,k}^{f,x},\ \gr_d\calZ_{\calRS,k}^{f,x}}{Depth filtration and associated graded quotient for the one-variable refined symmetric analogues}{\NotationRef{subsec:sym_algebra}}

\NotationEntry{\calJ_{\calRS,k}^{x,y},\
  \calJ_{\calRS,k}^{f,x}}
  {Subspaces used to define the symmetric quotients}
  {\NotationRef{subsec:sym_definition}}

\NotationEntry{\calZ_{\calS,k}^{x,y},\
  \calZ_{\calS,k}^{f,x}}
  {Spaces spanned by the parametrized symmetric analogues}
  {\NotationRef{subsec:sym_definition}}

\NotationEntry{\calZ_{\calRS,k},\ \calZ_\calRS}
  {Space spanned by refined symmetric multiple zeta values}
  {\NotationRef{subsec:sym_algebra}, \NotationRef{sec:finite}}

\NotationEntry{\calZ_\calS}
  {Space spanned by symmetric multiple zeta values}
  {\NotationRef{sec:finite}}

\NotationEntry{\calZ_{\calA,k},\ \calZ_\calA}
  {Space spanned by finite multiple zeta values}
  {\NotationRef{sec:finite}, \NotationRef{subsec:fin_algebra}}

\NotationEntry{\calZ_{\calA,k}^{x,y},\
  \calZ_{\calA,k}^{f,x}}
  {Spaces spanned by the parametrized finite analogues}
  {\NotationRef{subsec:fin_kz}}

\NotationEntry{\calZ_k^{\diamondsuit,x},\
  \calZ_k^\diamondsuit}
  {Spaces spanned by the finite-sum analogues}
  {\NotationRef{subsec:dia_isomorphism}}

\NotationEntry{\calZ_k^{\lambda,\diamondsuit},\
  \calZ_{\adm,k}^{\lambda,\diamondsuit}}
  {Space spanned by $\lambda^\diamondsuit$}
  {\NotationRef{subsec:dia_algebra}}
  
  \NotationEntry{\calF_d\calZ_k^{\diamondsuit,x},\ \gr_d\calZ_k^{\diamondsuit,x}}{Depth filtration and associated graded quotient for $\xi^\diamondsuit$}{\NotationRef{subsec:dia_algebra}}
\NotationEntry{\calF_d\calZ_{\adm,k}^{\lambda,\diamondsuit},\ \gr_d\calZ_{\adm,k}^{\lambda,\diamondsuit}}{Depth filtration and associated graded quotient for $\lambda^\diamondsuit$ on admissible indices}{\NotationRef{subsec:dia_algebra}}

\NotationEntry{\calZ_k^f,\ \calZ_{\calRS,k}^f}
  {Spaces spanned by the special values at $x=\frac 12$}
  {\NotationRef{sec:specialization}}

\NotationEntry{\calR_k,\ \calR_{\calS,k}}
  {Space spanned by products of Riemann zeta values and its image on the symmetric side}
  {\NotationRef{subsec:special_relations}}

\NotationEntry{\calZ_k^{(2)},\ \calZ^{(2)}}
  {Space spanned by alternating multiple zeta values}
  {\NotationRef{subsec:alternating_mzv}}

\NotationEntry{\calF_d,\ \gr_d}
  {Depth filtration and associated graded quotient}
  {\NotationRef{subsec:special_values}--\NotationRef{subsec:special_algebra}}
  
  \NotationEntry{\calF_d\calZ_k,\ \gr_d\calZ_k}{Depth filtration and associated graded quotient for multiple zeta values}{\NotationRef{subsec:special_algebra}}

\NotationEntry{\calF_d\calZ_k^f,\
  \gr_d\calZ_k^f}
  {Depth filtration and associated graded quotient for the special values of $f$}
  {\NotationRef{subsec:special_algebra}}

\NotationEntry{\calF_d\calZ_{\calRS,k}^f,\
  \gr_d\calZ_{\calRS,k}^f}
  {Depth filtration and associated graded quotient for special values of the symmetric analogues}
  {\NotationRef{subsec:special_algebra}}

\NotationEntry{\calF_d\Re\,\calZ_{\calRS,k},\
  \gr_d\Re\,\calZ_{\calRS,k}}
  {Depth filtration and associated graded quotient for the real parts of refined symmetric multiple zeta values}
  {\NotationRef{subsec:special_algebra}}

\NotationEntry{\EE(u),\ \OO(u),\ \OO_1(u),\ \SS(u)}
  {Series in the dimension conjectures and in Broadhurst--Kreimer-type generating functions}
  {\NotationRef{subsec:algebra}, \NotationRef{subsec:special_algebra}}

\NotationEntry{\calZ_k^{\lambda,+},\
  \calZ_k^{\chi,+}}
  {Spaces spanned by the special values of $\lambda^+,\chi^+$}
  {\NotationRef{subsec:special_algebra}}

\NotationEntry{\calZ_{\od,k}^{\lambda,+},\
  \calZ_{\od,k}^{\chi,+}}
  {Spaces spanned, respectively, by the values of $\lambda_{\od}^+,\chi_{\od}^+$}
  {\NotationRef{subsec:special_algebra}}

\NotationEntry{\calZ_{\alt,k}^{\lambda},\
  \calZ_{\alt,k}^{\chi}}
  {Spaces spanned, respectively, by the values of $\lambda_{\alt},\chi_{\alt}$}
  {\NotationRef{subsec:special_algebra}}

\NotationEntry{\calZ_{\od,\calRS,k}^{\lambda},\
  \calZ_{\od,\calRS,k}^{\chi}}
  {Spaces spanned, respectively, by the values of $\lambda_{\od,\calRS},\chi_{\od,\calRS}$}
  {\NotationRef{subsec:special_algebra}}

\NotationEntry{\calZ_{\od,k},\
  \calZ_{\od,\adm,k},\
  \overline{\calZ}_{\od,k}}
  {Spaces spanned by $\zeta_{\od}$ on all indices, by its restriction to admissible indices, and by $\overline{\zeta}_{\od}$, respectively}
  {\NotationRef{subsec:special_algebra}}

\NotationEntry{\calZ_{\ev,\calK,k}}
  {Space spanned by $\zeta_{\ev,\calK}$}
  {\NotationRef{subsec:special_algebra}}

\NotationEntry{\calZ_{\calI,k},\ \calZ_{\calJ,k}}
  {Spaces spanned, respectively, by the values of $\zeta_\calI,\zeta_\calJ$}
  {\NotationRef{subsec:special_algebra}}
  
  \NotationEntry{\calF_d\calZ_{\calI,k},\ \gr_d\calZ_{\calI,k}}{Depth filtration and associated graded quotient for $\zeta_{\calI}$}{\NotationRef{subsec:special_algebra}}
\NotationEntry{\calF_d\calZ_{\calJ,k},\ \gr_d\calZ_{\calJ,k}}{Depth filtration and associated graded quotient for $\zeta_{\calJ}$}{\NotationRef{subsec:special_algebra}}

\NotationEntry{\calZ_{\ev,\calA,k},\
  \calZ_{\calA,k}^{(2)}}
  {Spaces of finite multiple zeta values of level $2$ and alternating finite multiple zeta values}
  {\NotationRef{subsec:fin_special_definition}}

\NotationEntry{\calZ_{\calA,k}^{\diamondsuit},\
  \calZ_{\calA,k}^{\lambda,\diamondsuit}}
  {Spaces of finite analogues obtained by specializing finite sums}
  {\NotationRef{subsec:fin_special_definition}}

\NotationEntry{\calR_{\calA,k}}
  {$\QQ$-span of products of $Z_\calA(j)$ with total weight $k$}
  {\NotationRef{subsec:fin_special_relations}}

\end{longtable}
\endgroup

\medskip
\noindent\textsc{Graduate School of Mathematics, Kyushu University,\\
744 Motooka, Nishi-ku, Fukuoka 819-0395, Japan}\par
\noindent\textit{Email address: }
\href{mailto:nozaki.takumi.912@s.kyushu-u.ac.jp}%
  {\nolinkurl{nozaki.takumi.912@s.kyushu-u.ac.jp}}\par

\end{document}